\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs}
\usepackage[margin=1in]{geometry}
\usepackage{microtype}
\usepackage{booktabs}
\usepackage{array}
\usepackage{enumitem}
\usepackage{xcolor}
\usepackage{needspace}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Periods of t-motives and Drinfeld modules at the infinite and the finite places},pdfauthor={},pdfsubject={},pdfkeywords={},pdfcreator={},pdfproducer={}}
\newcommand{\postingdate}{December 28, 2026}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{fact}[theorem]{Fact}
\newtheorem{introthm}{Theorem}

\newtheorem{introcor}{Corollary}[introthm]
\newtheorem{introprop}{Proposition}[introthm]
\newtheorem*{mainthm}{Theorem A}
\newtheorem*{thmB}{Theorem B}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}

\newcommand{\Fq}{\mathbb{F}_q}
\newcommand{\Fp}{\mathbb{F}_p}
\newcommand{\Fbar}{\overline{\mathbb{F}}_q}
\newcommand{\Ci}{\mathbb{C}_\infty}
\newcommand{\Cv}{\mathbb{C}_v}
\newcommand{\ki}{k_\infty}
\newcommand{\kbar}{\overline{k}}
\newcommand{\eC}{e_C}
\newcommand{\pit}{\tilde{\pi}}
\newcommand{\vth}{\vartheta}
\newcommand{\Tate}{\mathbb{T}}
\newcommand{\LL}{\mathbb{L}}
\newcommand{\cA}{\mathcal{A}}
\newcommand{\cC}{\mathcal{C}}
\newcommand{\cD}{\mathcal{D}}
\newcommand{\cG}{\mathcal{G}}
\newcommand{\cI}{\mathcal{I}}
\newcommand{\cL}{\mathcal{L}}
\newcommand{\cU}{\mathcal{U}}
\newcommand{\cZ}{\mathcal{Z}}
\newcommand{\Zbar}{\overline{\mathcal{Z}}}
\newcommand{\Ga}{\mathbb{G}_a}
\newcommand{\Aff}{\mathbb{A}}
\DeclareMathOperator{\trdeg}{trdeg}
\DeclareMathOperator{\Mat}{Mat}
\DeclareMathOperator{\Frac}{Frac}
\DeclareMathOperator{\GL}{GL}
\DeclareMathOperator{\ord}{ord}
\DeclareMathOperator{\rk}{rk}
\DeclareMathOperator{\Neg}{Neg}
\DeclareMathOperator{\BC}{BC}
\DeclareMathOperator{\vect}{vec}
\newcommand{\PP}{\mathbb{P}}
\newcommand{\Gm}{\mathbb{G}_m}
\newcommand{\OT}{\mathcal{O}_T}
\newcommand{\KT}{K_T}
\newcommand{\QT}{Q_T}
\newcommand{\OmT}{\Omega_T}
\newcommand{\cO}{\mathcal{O}}
\newcommand{\cF}{\mathcal{F}}
\newcommand{\cM}{\mathcal{M}}
\newcommand{\fa}{\mathfrak{a}}
\newcommand{\cB}{\mathcal{B}}
\newcommand{\cH}{\mathcal{H}}

\newcommand{\cP}{\mathcal{P}}
\newcommand{\cR}{\mathcal{R}}
\newcommand{\cT}{\mathcal{T}}
\newcommand{\cV}{\mathcal{V}}

\newcommand{\fg}{\mathfrak{g}}
\newcommand{\bG}{\mathbf{G}}
\newcommand{\bY}{\mathbf{Y}}
\DeclareMathOperator{\SL}{SL}
\DeclareMathOperator{\PGL}{PGL}
\DeclareMathOperator{\Gal}{Gal}
\DeclareMathOperator{\End}{End}
\DeclareMathOperator{\Aut}{Aut}
\DeclareMathOperator{\Loc}{Loc}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\diag}{diag}

\DeclareMathOperator{\pr}{pr}

\newcommand{\Cw}{\mathbb{C}_w}
\newcommand{\sC}{\mathscr{C}}
\newcommand{\sT}{\mathscr{T}}
\newcommand{\EE}{\mathbb{E}}
\newcommand{\TT}{\mathbb{T}}
\newcommand{\per}{\operatorname{per}}

\DeclareMathOperator{\height}{ht}
\DeclareMathOperator{\Spec}{Spec}
\DeclareMathOperator{\pp}{pp}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\Nm}{\operatorname{N}}
\newcommand{\Fb}{\overline{\mathbb{F}}_q}

\newcommand{\cS}{\mathcal{S}}

\DeclareMathOperator{\Tr}{Tr}

\DeclareMathOperator{\Cent}{Cent}

\begin{document}

\title{Periods of $t$-motives and Drinfeld modules at the infinite and the finite places}

\author{Dakota Charles Baker}
\email{dcb@dakotacharlesbaker.com}
\date{Version~1.1, \postingdate}

\begin{abstract}
Let $\Fq$ be a finite field, let $k=\Fq(\theta)$, and for a place $w$ of $k$
let $\Cw$ be the completion of an algebraic closure of the completion $k_w$;
thus $\Ci$ is $\Cw$ for $w=\infty$, and $\Fbar$ denotes an algebraic closure
of $\Fq$.
For rigid analytically trivial dual $t$-motives over the algebraic closure
$\kbar$ of $k$, at the infinite place, Papanikolas proved that the
transcendence degree of the periods equals the dimension of the difference
Galois group.
We prove results on algebraic relations among periods, among values of
exponential and quasi-periodic functions, and among formal periods, at the
infinite place and at the finite places, for the classes of objects named
below.  The main tool is a Frobenius incidence formula $\dim X=1+D+p_0$ for
Frobenius difference systems marked along a regular backward orbit, in which
the coefficients and the marking may be transcendental; we prove it at the
infinite place, and at every place for coherent Gauss branches.  At the
infinite place we deduce Denis's conjecture for the Carlitz module in the form
stated by Pellarin: if $u_1,\dots,u_n\in\Ci$ are linearly independent over
$k$, then
$\trdeg_kk(u_1,\dots,u_n,\eC(u_1),\dots,\eC(u_n))\ge n$; in particular
$\eC(1)$ and $\eC(\eC(1))$ are algebraically independent over $k$.  For a
Drinfeld $\Fq[T]$-module $\phi$ of rank $r\ge1$ over $\kbar$, with exponential
$e_\phi$, period lattice $\Lambda_\phi$, endomorphism field $E_\phi$ of degree
$s$ over $k$, and field $\cP_\phi$ generated over $\kbar$ by its periods and
quasi-periods, we prove that for all $u_1,\dots,u_n$ in $\Ci$
\[
  \trdeg_k k\bigl(\cP_\phi,u_1,\dots,u_n,e_\phi(u_1),\dots,e_\phi(u_n)\bigr)
  \ \ge\ \frac{r^2}{s}+\dim_{E_\phi}\frac{k\Lambda_\phi+\sum_iE_\phi u_i}
  {k\Lambda_\phi},
\]
that the bound is sharp, that the second term is multiplied by $r$ when the
quasi-logarithms of the $u_i$ are adjoined, and that the iterated values of
the exponential and of the quasi-periodic functions at algebraic points
linearly independent over $E_\phi$ form an algebraically independent family
over the algebraic closure of the field generated by the logarithms of
algebraic points and their quasi-logarithms.  For finite families of Drinfeld
modules over $\kbar$ we prove a sharp bound with period term the dimension of
the Zariski closure of the joint $T$-adic Galois image.  For every $z$ in the
Drinfeld upper half-plane, at least three of the values $u(z)$, $E(z)$,
$g(z)$, $h(z)$ of the parameter at infinity and of the generators of the
Drinfeld quasi-modular forms are algebraically independent over $k$; and for the Drinfeld modular function $j$ and its Hasse
derivatives we prove a modular Schanuel inequality and a modular
Lindemann--Weierstrass statement on nonempty tuples of free points.  At every
finite place $v$ we prove the $v$-adic analogue of Denis's conjecture for
inputs in the convergence disc of the $v$-adic Carlitz exponential, with no
exceptional place; the conjecture of Chang, Chen and Mishiba that the kernel
of their map from $\infty$-adic to $v$-adic multiple zeta values is generated
by $\zeta_A(q-1)$; for Drinfeld modules of every rank over $\Cv$, with no
hypothesis on reduction, an incidence formula for logarithms,
quasi-logarithms and their hyperderivatives with inputs in the domain of
convergence of the exponential; and, for a rigid analytically trivial
pre-$t$-motive over $\kbar$ with polynomial Frobenius matrix $\Phi$,
$\det\Phi=c(t-\theta)^s$, $c\ne0$, that admits an invertible Gauss-field
solution of the residual comparison equation with an invertible residual
matrix over $\Fbar(t)$, that the transcendence degree of its $v$-adic
comparison periods equals the dimension of its motivic Galois group.  For
Frobenius difference modules over $K(t)$ that are regular along the backward
Frobenius orbit $\theta^{1/q^i}$ of the characteristic point, where $K$ is an
algebraically closed subfield of $\Cw$ containing $\kbar$, we define formal
periods by additivity, functoriality and a Frobenius--Stokes rule.  At every
place the evaluation map is injective for all regular modules with algebraic
coefficients; if $K$ has transcendence degree $d$ over $\kbar$, there are
$h\le d$ formal elements from which every relation among the periods of all
modules over $K$ follows, up to radical and localization at elements of
nonzero value.  We also prove a functional Carlitz--Schanuel inequality for
the formal Carlitz exponential and the transcendence of the Carlitz
exponential of every regular factorial series, and, for algebraic
coefficients, give algorithms for the rational solutions of Frobenius equations and for the period relations of
bounded degree.
\end{abstract}

\maketitle

\section{Introduction}
\label{sec:1}

\subsection{Periods}
\label{sec:1.1}

Kontsevich and Zagier \cite[\S1.2, Conjecture~1]{KZ01} proposed that every algebraic relation
among periods over $\overline{\mathbb{Q}}$ follows from three rules:
additivity, change of variables, and Stokes's formula.  In Nori's
formulation, as presented by Huber and M\"uller-Stach \cite{HMS17}, the algebra of formal periods is the
coordinate ring of the torsor of tensor isomorphisms between the Betti and
de~Rham realizations \cite[Theorem~31]{Ayo14}, \cite[Proposition~4.11]{Hub20},
and the conjecture says that the period point of this torsor is generic
\cite[Proposition~29 and Corollary~32]{Ayo14}; see also André
\cite[\S7.5 and Chapter~23]{And04}.
The base field matters \cite[Remark~15]{Ayo14}.  Over
$K=\overline{\mathbb{Q}(\pi)}$ the formal period $Z$ of $\mathbb{G}_m$
satisfies the numerical relation $Z-2\pi i=0$, which no rule produces.
Indeed, let $M$ be the motive of $\mathbb{G}_m$ relative to $\{1\}$.  In Nori's
formulation the formal periods of $M$ form the coordinate ring of the torsor
$X(M)$ of the Tannakian category $\langle M\rangle$ that $M$ generates
\cite[Proposition~4.11]{Hub20}, \cite[Lemma~27]{Ayo14}, and this ring is a
subring of the algebra of all formal periods, because $\langle M\rangle$ is
closed under subquotients \cite[Proposition~5.2]{Hub20}.  The Tannakian group
of $\langle M\rangle$ is a closed subgroup of $\GL(H_B(M))=\mathbb{G}_m$
containing the Mumford--Tate group $\mathbb{G}_m$ of the Hodge realization
$\mathbb{Q}(-1)$, so it is $\mathbb{G}_m$, and $X(M)$ is the whole
$\mathbb{G}_m$-torsor $\operatorname{Isom}_K(H_{\mathrm{dR}}(M),H_B(M)\otimes K)$,
with coordinate ring $K[Z,Z^{-1}]$, in which $Z-2\pi i\neq0$ although
$2\pi i\in K$.
André's generalized period conjecture \cite[\S23.4]{And04} (see
\cite[Remark~24]{Ayo14}) and Ayoub's relative version
\cite[Th\'eor\`eme~1.8 and Remarque~1.9]{Ayo15} account for the transcendence
of the base.

In positive characteristic the analogous transcendence theory is much
further advanced.  Anderson, Brownawell and Papanikolas \cite[Theorem~3.1.1]{ABP04} proved
a linear independence criterion for special values of solutions of
Frobenius difference equations, and Papanikolas \cite[Theorem~1.1.7]{Pap08} proved that the
transcendence degree of the periods of a rigid analytically trivial dual
$t$-motive equals the dimension of its difference Galois group.
Papanikolas remarks that the statement of \cite[Theorem~1.1.7]{Pap08} can be
thought of as a function field version of Grothendieck's conjecture on periods
of algebraic varieties \cite[\S1.1.8]{Pap08}.  These
results have been developed by Chang and Papanikolas \cite{CP12}, Chang,
Papanikolas and Yu \cite{CPY11}, Maurischat \cite{Mau22}, Namoijam
\cite{Nam25} and others; Hartl and Juschka \cite{HJ20} survey the theory of
$t$-motives and their realizations.  At finite places Chen \cite[Theorem~2.2.2]{Che25}
proved a $v$-adic criterion of the same kind, used by Matsuzuki
\cite[Theorem~4.4]{Mat26}.  In concurrent work, Gezmi\c{s} and Green \cite[\S1.1 and Remark~1.12]{GG26} refer
to periods of Kontsevich--Zagier type in Anderson's setting.

This paper concerns algebraic relations among periods of $t$-motives and
Drinfeld modules, among values of the exponential and quasi-periodic functions
of Drinfeld modules at arbitrary arguments, among values of Drinfeld modular
and quasi-modular forms, and among formal periods of
Frobenius difference modules, at the infinite place of $k=\Fq(\theta)$ and at
its finite places.  Each result below is stated for the class of objects to
which it applies.

\subsection{Setting}
\label{sec:1.2}

Let $\Fq$ be a finite field with $q$ elements and characteristic $p$, let
$A=\Fq[\theta]$ and $k=\Fq(\theta)$, let $\ki=\Fq((1/\theta))$, and let
$\Ci$ be the completion of an algebraic closure of $\ki$, with
$\vth:=|\theta|>1$.  We write $\kbar$ for the algebraic closure of $k$ in
$\Ci$.  The Carlitz factorials are $D_0=1$ and
$D_h=(\theta^{q^h}-\theta)D_{h-1}^{\,q}$, and the Carlitz exponential is
\[
  \eC(z)=\sum_{h\ge0}\frac{z^{q^h}}{D_h}\qquad(z\in\Ci).
\]
It is entire, $\Fq$-linear, and its kernel is $A\pit$, where $\pit$ is the
Carlitz period \cite{Car35}; see \cite{Gos96,Tha04}.
The pair $(\Ci,\eC)$ is the positive-characteristic counterpart of
$(\mathbb{C},\exp)$; for the transcendence theory of the Carlitz module,
Drinfeld modules and Anderson $t$-motives see
\cite{Wad41,Yu86,Yu97,Thi95,ABP04,Pap08,CP12}.

Throughout, $t$ is a new variable.  For a power series or Laurent series
$f=\sum_i a_it^i$ with coefficients in $\Ci$ and an integer $j$ we write
$f^{(j)}=\sum_i a_i^{q^j}t^i$ (the coefficient twist; it is defined for
negative $j$ because $\Ci$ is perfect), and we apply it to matrices entry by
entry.  For $u\in\Ci$ the Anderson generating function
\[
  f_u(t)=\sum_{m\ge0}\eC\!\left(\frac{u}{\theta^{m+1}}\right)t^m
        =\sum_{h\ge0}\frac{u^{q^h}}{D_h\,(\theta^{q^h}-t)}
  \qquad(|t|<\vth)
\]
satisfies $f_u^{(1)}=(t-\theta)f_u+\eC(u)$.  It is the basic example of a
\emph{Frobenius system}: a column of functions $g$ with $g^{(1)}=\Phi g$ for
a matrix $\Phi$ that is rational in $t$ and in finitely many numerical
coefficients.  The point $t=\theta$, where $\Phi$ fails to be invertible,
is the \emph{leg}. Here the regularized function $g_u=(t-\theta)f_u$
has $g_u(\theta)=-u$, and $\eC(u)$ enters through the twist equation
(Section~\ref{sec:6.1}).

The conventions used throughout, for places, Drinfeld modules and
$t$-motives, are fixed in Section~\ref{sec:2}, which also
states the results of other authors on which several parts rely.  In
Theorems~\ref{thm:D}--\ref{thm:H} and~\ref{thm:J} and in
Section~\ref{sec:1.5}, $A=\Fq[T]$, as in Section~\ref{sec:2.4}; in
Theorem~\ref{thm:I} and Corollary~\ref{cor:I.1}, as in
Sections~\ref{sec:16}--\ref{sec:21}, $A=\Fq[\theta]$.

\subsection{The Frobenius incidence formula}
\label{sec:1.3}

The backward direction of the method has a general form, a statement about
Frobenius systems from which Theorem~\ref{thm:C} follows together with a
Kummer-type computation (Section~\ref{sec:6}).  We state it informally
here and precisely in Section~\ref{sec:4}.  Let $g$ be a solution of a
Frobenius system on a curve $C$ over a finite field whose matrix and its
inverse are regular at every point $a_i=a^{1/Q^i}$ of the backward orbit of
a marking $a$, where $Q$ is the number of elements of the finite field (a
\emph{good} marking, Definition~\ref{def:4.1}); let $\xi$
be any numerical tuple containing the marking, the coefficients of the
system, any further parameters and the observed value $y=g_\xi(a)$; let $X$
be the algebraic locus of $\xi$ over the finite field, and $D$ the
transcendence degree of the solution over $\Ci(C)$.  Keep the marking fixed
and vary the other coordinates of $\xi$ on $X$; the \emph{incidence} is the
analytic set of points $x$ near $\xi$ at which the observation $y(x)$ still
equals the value $g_x(a)$ of the solution branch.

\begin{introthm}[the Frobenius incidence formula; informal form, stated
precisely in Section~\ref{sec:4}]
\label{thm:A}
For a good marking, every local component through $\xi$ of the incidence
has dimension $\dim X-1-D$.  In particular $\dim X=1+D+p_0$, where $p_0$ is
the local dimension of the incidence at $\xi$.
\end{introthm}

For comparison: at an algebraic base, the transcendence degree of the
periods of a rigid analytically trivial $t$-motive equals the dimension of
its difference Galois group, by Papanikolas \cite[Theorem~1.1.7]{Pap08}, extended to
periods and logarithms of Drinfeld modules by Chang and Papanikolas
\cite{CP12}; for Carlitz zeta values see Chang, Papanikolas and Yu
\cite{CPY11}; for hyperderivatives of periods see Maurischat \cite{Mau22}, Namoijam \cite{Nam25}
and, under hypotheses on the Galois representation, Maurischat and
Namoijam \cite{MN26}.  In Theorem~A the coefficients and the marking may be
transcendental.

The incidence formula itself holds at every place, finite or infinite, for
solutions with a prescribed boundary behaviour at the Gauss point, the
\emph{coherent Gauss branches} of Section~\ref{sec:5}.

\begin{introthm}[the incidence formula at every place; informal form, stated
precisely in Section~\ref{sec:5}]
\label{thm:B}
Let $g$ be a coherent Gauss branch of a Frobenius system on a curve over a
finite field, with marking a geometric generic point of the curve, at a
place of the field of the marking, whose matrix and its
inverse are regular along the whole backward orbit of the marking.  Then
every local component through $\xi$ of the incidence has dimension
$\dim X-1-D$, and $\dim X=1+D+p_0$.
\end{introthm}

Theorem~B allows transcendental data.

Anderson, Brownawell and Papanikolas \cite[\S\S3.4.3--3.4.5]{ABP04} use a
block of backward-root zeros in their lifting argument.  Chang
\cite[Theorem~1.2]{Cha09} gives a backward-orbit determinant criterion for
lifting at a marking algebraic over $k$.  Theorem~A allows the coefficient
data to vary and to be transcendental over $k$, and includes local purity
and the incidence dimension term.

\subsection{The Carlitz module at the infinite place}
\label{sec:1.4}

Denis \cite[p.~76]{Den95} conjectured an analogue of Schanuel's conjecture
for the Carlitz exponential, for inputs algebraic over $\ki$ and with the
derivatives of $\eC$ in $\theta$; see \cite[Conjecture~2.2 and the paragraph
after it, p.~850]{Pel17}.  Pellarin \cite[Conjecture~2.1, p.~849]{Pel17}, attributing
it to Denis, states the following form, without derivatives and for
arbitrary elements of $\Ci$.
We deduce it from Theorem~A.

\begin{introthm}[Denis's conjecture for the Carlitz module, in Pellarin's
form]
\label{thm:C}
For every finite field $\Fq$, every integer $n\ge0$, and all
$u_1,\dots,u_n\in\Ci$ linearly independent over $k$,
\[
  \trdeg_k k\bigl(u_1,\dots,u_n,\eC(u_1),\dots,\eC(u_n)\bigr)\ge n .
\]
\end{introthm}

Applied to a $k$-basis of $\langle u_1,\dots,u_n\rangle_k$ chosen among the
$u_i$, Theorem~\ref{thm:C} gives, for every finite list
$u_1,\dots,u_n\in\Ci$,
$\trdeg_kk(u_1,\dots,u_n,\eC(u_1),\dots,\eC(u_n))\ge\dim_k\langle
u_1,\dots,u_n\rangle_k$, the form in which Theorem~\ref{thm:K} is stated.

\begin{introcor}\label{cor:C.1}
For every finite field $\Fq$, the numbers $\eC(1)$ and $\eC(\eC(1))$ are
algebraically independent over $k$.
\end{introcor}

Before Theorem~\ref{thm:C}, the following cases were known.  For $u_i$
algebraic over $k$ the statement is the analogue of the
Lindemann--Weierstrass theorem, due to Thiery \cite{Thi95}; for $n=1$ it
goes back to Wade \cite{Wad41} and Yu \cite{Yu86}; when the
$\eC(u_i)$ are algebraic it is Papanikolas's theorem on Carlitz logarithms
\cite[Theorem~1.2.6]{Pap08}, proved with the criterion of Anderson,
Brownawell and Papanikolas \cite{ABP04}; Denis had proved cases of it by
Mahler's method \cite{Den06}, and Estienne gave a proof of Papanikolas's
theorem by Mahler's method \cite{Est26}.  Denis proved that $\pit$ and
$\eC(1)$ are algebraically independent when $q\ge3$
\cite[Corollaire~2(a)]{Den95}.

\emph{Concurrent work.}  The December 11 revision of Todorov's preprint,
first circulated on December 9, proves that $\eC(1)$ and $\pit$ are algebraically
independent over $k$ for every $q$, including $q=2$
\cite[v2, Theorem~3]{Tod26}; that
$\trdeg_kk\bigl(\pit,\eC(\alpha_1),\dots,\eC(\alpha_t)\bigr)=t+1$ whenever
$\alpha_1,\dots,\alpha_t\in\kbar$ are linearly independent over $k$, which is
Denis's conjecture on the $k$-vector space $\kbar+k\pit$
\cite[v2, Theorem~4]{Tod26}; the corresponding statement with the Hasse
hyperderivatives of $\eC$ at algebraic arguments \cite[v2, Theorem~5,
Corollary~6]{Tod26}; and a criterion for the algebraic independence of
values of Carlitz factorial series, with the transcendence of $\pit$ over
the field they generate \cite[v2, Theorems~1 and~2]{Tod26}.  The case
$(u_1,u_2)=(1,\pit)$ of Theorem~\ref{thm:C}, and the case of inputs
$\pit,\alpha_1,\dots,\alpha_t$ with $\alpha_i\in\kbar$, are Todorov's
Theorems~3 and~4, and we do not claim them as new.  The statements of
\cite[v2]{Tod26} concern algebraic arguments together with $\pit$; they do not include
arbitrary arguments in $\Ci$, the incidence formula of Theorem~A, or
Corollary~\ref{cor:C.1} and its special case, the transcendence of
$\eC(\eC(1))$.  Conversely, Theorem~\ref{thm:C} does not cover the forms
with derivatives, Denis's \cite{Den95} or Todorov's.
After Version~1 (December~14, 2026) and Version~2 (December~21, 2026) of
\cite{Bak26a} and \cite{Bak26d} appeared, Todorov posted a further preprint
\cite{Tod26b} on December~22, 2026, which cites Version~2 of both; its
statements overlap Theorems~\ref{thm:C}, \ref{thm:D},
\ref{thm:F}, \ref{thm:G} and~\ref{thm:S} and
Corollary~\ref{cor:C.1}, and treat in addition the hyperderivatives
of~$\eC$ in~$\theta$ of every order and formal families of arguments.

Wade proved that $\pit$ is transcendental over $k$, and that
$\eC(\alpha)$ is transcendental over $k$ for every nonzero $\alpha\in\kbar$
\cite{Wad41}.\footnote{Wade states this for Carlitz's function
$\psi(t)=\sum_{j\ge0}(-1)^jt^{q^j}/D_j$; one has
$\eC(z)=\mu^{-1}\psi(\mu z)$ for $\mu^{q-1}=-1$.}

(Denis's own formulation \cite[p.~76]{Den95} also involves derivatives of
$\eC$, obtained by differentiating its coefficients in $\theta$, and is stated
for $u_i$ algebraic over $\ki$; for such $u_i$ it implies the statement of
Theorem~\ref{thm:C},
see \cite[\S2]{Pel17}.)

The proof of Theorem~\ref{thm:C} in Section~\ref{sec:6} applies the
inequality~\eqref{eq:4.4} of Theorem~A to the system of the Anderson
generating functions $(t-\theta)f_{u_i}$, with marking $\theta$; this gives
a comparison between the transcendence degree of the special values and that
of the functions (Theorem~\ref{thm:6.1}), and Proposition~\ref{prop:6.2}
computes the latter.

Theorem~\ref{thm:C} also determines the elements of the algebraic closure
of $k(\pit)$ in $\Ci$ that the Carlitz exponential maps into that closure
(Section~\ref{sec:6.5}).

For a subfield $K$ of $\Ci$ containing $k$ we write $\overline{K}$ for the
set of elements of $\Ci$ that are algebraic over $K$.  Since $\Ci$ is
algebraically closed, $\overline{K}$ is an algebraic closure of $K$.  It is
a subfield of $\Ci$ containing $K$, it has the same transcendence degree over $k$ as $K$, and every element
of $\Ci$ algebraic over $\overline{K}$ lies in $\overline{K}$.  In particular
$\overline{k}=\kbar$, and $\kbar(\pit)\subseteq\overline{k(\pit)}$.  The
inclusion is strict: $\pit$ is transcendental over $k$ (Wade \cite{Wad41}; it also follows from
Theorem~\ref{thm:C}, see the proof of Corollary~\ref{cor:6.3}),
so $\kbar(\pit)$ is a field of rational functions in $\pit$ over $\kbar$, in
which $\pit$ has no square root, because $\pit$ has order $1$ at the place
$\pit=0$; but a square root of $\pit$ lies in $\overline{k(\pit)}$.

\begin{introcor}[Corollary~\ref{cor:6.3}]
\label{cor:C.2}
For every finite field $\Fq$ the following hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $\{u\in\overline{k(\pit)}:\eC(u)\in\overline{k(\pit)}\}=k\pit$.
\item $\trdeg_kk\bigl(\pit,\eC(d\pit^2)\bigr)=2$ for every $d\in\kbar$ with
  $d\ne0$.
\item $\eC(\pit w)\notin\overline{k(\pit)}$ for every
  $w\in\overline{k(\pit)}$ with $w\notin k$; in particular for every
  $w\in\bigl(\ki\cap\overline{k(\pit)}\bigr)\setminus k$.
\item $\{u\in\kbar(\pit):\eC(u)\in\kbar(\pit)\}=k\pit$.
\end{enumerate}
\end{introcor}

Corollary~\ref{cor:C.2}(i) with $u=1$ shows again that $\pit$ and
$\eC(1)$ are algebraically independent over $k$, which is the result of
Denis for $q\ge3$ and of Todorov for every $q$ recalled above.

\subsection{Drinfeld modules of every rank}
\label{sec:1.5}

Let $\phi$ be a Drinfeld $A$-module of rank $r\ge1$ over $\kbar$, where
$A=\Fq[T]$ and the characteristic map is $T\mapsto\theta$.  We use the
notation of Section~\ref{sec:2.4}: $e_\phi$ is the exponential
of $\phi$ and $\Lambda_\phi$ its period lattice, $E_\phi\subset\kbar$ is the
fraction field of the differentials of its endomorphisms,
$s_\phi=[E_\phi:k]$, the $F_{\phi,j}$ $(1\le j<r)$ are its quasi-periodic
functions, and $\cP_\phi$ is the field generated over $\kbar$ by its periods
and quasi-periods; for $u=(u_1,\dots,u_n)\in\Ci^n$,
$\ell_\phi(u)=\dim_{E_\phi}\sum_iE_\phi u_i$ and
$d_\phi(u)=\dim_{E_\phi}(k\Lambda_\phi+\sum_iE_\phi u_i)/k\Lambda_\phi$.  A
list of quasi-periods or quasi-logarithms indexed by $1\le j<r$ is appended to
the other generators; for $r=1$ it is empty.  Where no confusion is possible
we write $s=s_\phi$.

\begin{introthm}
\label{thm:D}
Let $\phi$ be a Drinfeld $A$-module of rank $r\ge1$ over $\kbar$, let
$n\ge0$, and let $u_1,\dots,u_n\in\Ci$ be arbitrary.  Write $e=e_\phi$,
$F_j=F_{\phi,j}$, $s=s_\phi$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $\trdeg_{\kbar}\cP_\phi=r^2/s$.
\item $\trdeg_kk\bigl(u,e(u)\bigr)\ge\ell_\phi(u)$ and
$\trdeg_k k\bigl(u,e(u)\bigr)
 \bigl(F_j(u_i):1\le i\le n,\ 1\le j<r\bigr)\ge r\,\ell_\phi(u)$.
\item $\trdeg_k k\bigl(\cP_\phi,u,e(u)\bigr)\ge r^2/s+d_\phi(u)$.
\item $\trdeg_k k\bigl(\cP_\phi,u,e(u)\bigr)
 \bigl(F_j(u_i):1\le i\le n,\ 1\le j<r\bigr)\ge r^2/s+r\,d_\phi(u)$.
\end{enumerate}
In particular, if $u_1,\dots,u_n$ are linearly independent over $E_\phi$, then
$\trdeg_kk(\cP_\phi,u,e(u))\ge r^2/s+\max(0,n-r/s)$, and if they are linearly
independent over $E_\phi$ modulo $k\Lambda_\phi$, then
$\trdeg_kk(\cP_\phi,u,e(u))\ge r^2/s+n$.  The bounds in \textup{(iii)} and
\textup{(iv)} are sharp: for every $n$ and every $c$ with
$0\le c\le\min(n,r/s)$ there are $u_1,\dots,u_n$, linearly independent over
$E_\phi$ with $\dim_{E_\phi}(k\Lambda_\phi\cap\sum_iE_\phi u_i)=c$, for which
both are equalities.
\end{introthm}

The correction term $d_\phi(u)$ cannot be replaced by $n$ under linear
independence over $E_\phi$ alone: for one nonzero period $u_1=\lambda$ the
field $k(\cP_\phi,u_1,e(u_1))$ is $k(\cP_\phi)$.  The independence in (ii)
is independence for the action of the endomorphisms on $\Ci$ through their
differentials; independence of the $u_i$ as points of the module is a
different condition and is not sufficient (Remark~\ref{rem:10.5}).
There is no hypothesis on the arithmetic nature of the $u_i$, and no
separability hypothesis on $E_\phi/k$.  Theorem~\ref{thm:D}(ii) is part of an
exact formula: if the $u_i$ are linearly independent over $E_\phi$, then
$\trdeg_kk(u,e(u),F_j(u_i))=rn+p$, where $p\ge0$ is the local dimension of an
analytic incidence set (Theorem~\ref{thm:13.2}).

For $r=1$ every $\phi$ is isomorphic over $\kbar$ to the Carlitz module, and
Theorem~\ref{thm:D}(ii) is Denis's conjecture for the Carlitz module in the
form stated by Pellarin \cite[Conjecture~2.1, p.~849]{Pel17}, which is
Theorem~\ref{thm:C};
parts (iii) and (iv) follow from it in rank one
(Section~\ref{sec:14.2}).  In rank $r\ge2$,
Theorem~\ref{thm:D} treats arbitrary arguments, with the bounds both
with and without the period field.

For a Drinfeld module of rank two the field $\cP_\phi$ is generated by two
periods $\omega_1,\omega_2$ and their values under $F=F_{\phi,1}$, and
$s\in\{1,2\}$.  For a finite tuple $U$ in $\Ci$ and a subtuple $S\subseteq U$
write $r_U=\dim_{E_\phi}\langle U\rangle_{E_\phi}$ and
\[
  T(U;S)=\trdeg_kk\bigl(U,e_\phi(U),F(S)\bigr),
\]
where $e_\phi(U)$ and $F(S)$ denote the tuples of values.

\begin{introthm}
\label{thm:E}
Let $\phi$ be a Drinfeld $A$-module of rank two over $\kbar$, with $s=s_\phi$.
For every finite tuple $U$ in $\Ci$ there is an integer $p_U\ge0$, the local
dimension of an analytic incidence set \textup{(}Section~\ref{sec:14.3}\textup{)},
such that for every subtuple $S\subseteq U$
\[
  r_U+r_S+p_U\ \le\ T(U;S)\ \le\ r_U+r_S+\trdeg_kk\bigl(e_\phi(U)\bigr),
  \qquad T(U;U)=2r_U+p_U .
\]
Consequently, for $u=(u_1,\dots,u_n)$ with $b=d_\phi(u)$:
\begin{enumerate}[label=\textup{(\alph*)}]
\item $\trdeg_kk(\cP_\phi,u,e_\phi(u))\ge4/s+b$, and
$\trdeg_kk(\cP_\phi,u,e_\phi(u),F(u))=4/s+2b+p$ for an integer $p\ge0$;
\item if $J\subseteq\{1,\dots,n\}$ and
$b_J=\dim_{E_\phi}\bigl(k\Lambda_\phi+\sum_{j\in J}E_\phi u_j\bigr)/k\Lambda_\phi$,
then $\trdeg_kk(\cP_\phi,u,e_\phi(u),F(u_j):j\in J)\ge4/s+b+b_J$;
\item if $u_1,\dots,u_n$ are linearly independent over $E_\phi$, then
\begin{gather*}
  \trdeg_kk(u,e_\phi(u))\ge n,\qquad
  \trdeg_kk(u,e_\phi(u),F(u))\ge2n,\\
  \trdeg_kk(\cP_\phi,u,e_\phi(u))\ge 4/s+\max\bigl(0,n-2/s\bigr).
\end{gather*}
\end{enumerate}
\end{introthm}

Let $\cH_\phi=\{w\in\Ci:e_\phi(w)\in\kbar\}$, the space of logarithms of
algebraic points. It contains $k\Lambda_\phi$. Let $B_\phi$ be the
algebraic closure in $\Ci$ of
$\kbar(\cH_\phi)(F_{\phi,j}(w):w\in\cH_\phi,\ 1\le j<r)$.
It contains $\cP_\phi$.

\begin{introthm}
\label{thm:F}
Let $\phi$ be a Drinfeld $A$-module of rank $r$ over $\kbar$, and let
$a_1,\dots,a_n\in\kbar$ be linearly independent over $E_\phi$.  Form the
rooted trees with roots $a_1,\dots,a_n$ in which every vertex $x$ has the $r$
children $e_\phi(x),F_{\phi,1}(x),\dots,F_{\phi,r-1}(x)$.  Then the values at
all vertices other than the roots, at all finite depths, are algebraically
independent over $B_\phi$, in particular over $\cP_\phi$.
\end{introthm}

For the Carlitz module the tree with root $1$ is the chain $1$, $\eC(1)$,
$\eC(\eC(1))$, \dots.  The algebraic independence of its first two values
after the root over $k$ is Corollary~\ref{cor:C.1}, and
the arbitrary-argument inequality of Theorem~\ref{thm:C} supplies
the rank-one estimate for iteration. Todorov studied a first layer of
Carlitz values at independent algebraic arguments over the Carlitz
period field \cite[v2, Theorems~4--5]{Tod26}.  Theorem~\ref{thm:F} gives
algebraic independence over $B_\phi$ of the values of all nonempty
compositions of the exponential and quasi-periodic functions evaluated at
$a_1,\ldots,a_n$.

Let $\phi_1,\dots,\phi_n$ be Drinfeld $A$-modules over $\kbar$ of ranks
$r_1,\dots,r_n$, and let $\cP$ be the compositum of the fields
$\cP_{\phi_i}$.  Let $K_0\subset\kbar$ be a finite extension of $k$ over which
the $\phi_i$ and all their endomorphisms are defined, and let
\[
  \rho_T\colon\Gal(K_0^{\rm sep}/K_0)\longrightarrow
  \prod_i\GL_{r_i}\bigl(\Fq((t))\bigr)
\]
be the representation on the $T$-adic Tate modules, written in bases of the
period lattices.  Let $g_*$ be the dimension of the Zariski closure of its
image; it does not change under finite extensions of $K_0$.  The naive count
$\sum_ir_i^2/s_{\phi_i}$ for $\trdeg\cP$ is false for every family of at
least two modules, because the Carlitz period $\pit$ lies in
every $\cP_{\phi_i}$. Even after this correction, restriction along
$T=S^p$ followed by a $p$-th power comparison can identify logarithm
directions (Section~\ref{sec:15.1}).

\begin{introthm}
\label{thm:G}
With this notation, $\trdeg_{\kbar}\cP=g_*$. For every choice of
finite lists $u_{i\bullet}=(u_{ij})_{1\le j\le N_i}$ in $\Ci$,
$N_i\ge0$, we have
\[
  \trdeg_kk\bigl(\cP,u_{ij},e_{\phi_i}(u_{ij})\bigr)\ \ge\ g_*+d_*,
\]
where $d_*$ is the number of independent logarithm directions defined in
Section~\ref{sec:15.5}.  With the quasi-logarithms of the $u_{ij}$
adjoined the bound is $g_*+R_*$, where $R_*$ is defined there.  Both bounds are
sharp.  If every $E_{\phi_i}/k$ is separable and the $\phi_i$ are pairwise
non-isogenous, then $d_*=\sum_id_{\phi_i}(u_{i\bullet})$, where
$u_{i\bullet}$ is the tuple of arguments of $\phi_i$.
\end{introthm}

Here $d_*$ counts the arguments that stay independent modulo the rational
period spaces after each $\phi_i$ is replaced, by the normalization of
Lemma~\ref{lem:15.10}, by a module with separable endomorphism
field, and isogenous modules are identified; $R_*$ weights each such argument
by the rank of the module that carries it (Definition~\ref{def:15.11}).

\begin{introthm}
\label{thm:H}
If $n\ge1$, the modules $\phi_1,\dots,\phi_n$ are pairwise non-isogenous,
and $\End_{\kbar}(\phi_i)=A$ for every $i$, then $g_*=1+\sum_i(r_i^2-1)$.
Consequently $\trdeg_{\kbar}\cP=1+\sum_i(r_i^2-1)$, and for
every choice of finite lists $u_{i\bullet}=(u_{ij})_{1\le j\le N_i}$
in $\Ci$, $N_i\ge0$, we have
\[
  \trdeg_kk\bigl(\cP,u_{ij},e_{\phi_i}(u_{ij})\bigr)\ \ge\
  1+\sum_i(r_i^2-1)+\sum_id_{\phi_i}(u_{i\bullet}).
\]
\end{introthm}

For the empty family the product is trivial, $g_*=0$, and the compositum
over $\kbar$ is $\kbar$.  The displayed determinant formula would give $1$ in
that case.

The following paragraphs compare Theorems~\ref{thm:D}--\ref{thm:H}
with earlier work.

\emph{Algebraic arguments.} Yu's theorem on nonzero logarithms of
algebraic points \cite[Theorem~5.1, p.~514]{Yu86} gives the
transcendence of nonzero periods and of $e_\phi(a)$ for
$0\ne a\in\kbar$. For Yu's sub-$t$-module theorem \cite{Yu97}
see \cite[Theorem~5.1.1]{BP01}. For a $t$-module over $\kbar$
and a logarithm of an algebraic point, the smallest $\Ci$-linear
subspace defined over $\kbar$, stable under the differential of
the $t$-action and containing the logarithm, is the Lie algebra
of a sub-$t$-module.

In the Drinfeld case, let $u_1,\ldots,u_m$ be $E_\phi$-linearly
independent with $e_\phi(u_i)\in\kbar$. For biderivations
$\delta_1,\ldots,\delta_d$ defined over $\kbar$ whose classes
modulo inner biderivations are $\Ci$-linearly independent,
$1$, the $u_i$ and the $F_{\delta_j}(u_i)$ are linearly
independent over $\kbar$ (Brownawell and Yu \cite{Bro01,Yu97},
as stated in \cite[Theorem~1.2.1]{CP11}).
For $E_\phi$-linearly independent $a_1,\ldots,a_n\in\kbar$,
Thiery proved $r\,\trdeg_k k(e_\phi(a_1),\ldots,e_\phi(a_n))\ge ns$
\cite[p.~2]{Thi95}.

Papanikolas developed the Tannakian method for $t$-motives
\cite[\S\S3--5 and Theorem~1.1.7]{Pap08} using the linear
independence criterion of Anderson, Brownawell and Papanikolas
\cite[Theorem~3.1.1]{ABP04}, restated as \cite[Theorem~5.1.1]{Pap08}. In rank two, for odd characteristic and
without complex multiplication, Chang and Papanikolas proved
the period and logarithm results of
\cite[Theorems~1.1.1 and~1.2.4]{CP11}. Our references to \cite{CP12} use arXiv:1005.5120v2 throughout.
For all ranks see
\cite[Theorems~1.2.2 and~1.2.3]{CP12}, with Conrad's appendix.
Here the de Rham space is the quotient by \emph{strictly} inner
biderivations, and the basis is defined over $\kbar$.
For a Drinfeld module over $\kbar$ one has
$\trdeg_{\kbar}\cP_\phi=r^2/s$.  If logarithms of algebraic points are
linearly independent over $E_\phi$ modulo $k\Lambda_\phi$, adjoin to
them periods forming an $E_\phi$-basis of $k\Lambda_\phi$.  Apply
Theorem~1.2.3 of \cite{CP12} to the combined tuple with the de Rham
basis of \cite[\S3.1, (3.1.2)--(3.1.4)]{CP12}.  Its first coordinate
$u-e_\phi(u)$ differs from $u$ by an algebraic number.  The $r^2/s$
coordinates supplied by the chosen periods already account for the
full transcendence degree of $\cP_\phi$.  Thus the logarithms and
their quasi-logarithms are algebraically independent over $\cP_\phi$.
Theorem~\ref{thm:D}(i) recovers the period degree. For $m$
logarithms as in the preceding relative assertion, part~(iv)
gives transcendence degree at least $rm$ over $\cP_\phi$ by
the tower formula.
The endpoints are algebraic, so the $rm$ arguments and
quasi-logarithms give the reverse bound and are algebraically
independent over $\cP_\phi$. For $E_\phi$-independent logarithms
without the condition modulo periods, part~(ii) gives the same
independence over $\kbar$ by the same count. These proofs use
no Tannakian input. A separate application of the Tannakian
method by Chang, Papanikolas and Yu treats Carlitz zeta values
\cite[Theorem~1.2.1]{CPY11}.
When $s=r$, Thiery's theorem above already gives the lower bound for
the degree of the exponential values at independent algebraic arguments.
Theorem~\ref{thm:D} gives the full bounds for arbitrary arguments,
including the relative bounds over $\cP_\phi$.

For the projected degree in Theorem~\ref{thm:E}, the case
$e_\phi(U)\subseteq\kbar$ gives $T(U;S)=r_U+r_S$ by the rank-two
specialization of \cite[Theorem~1.2.3]{CP12}. Theorem~\ref{thm:E}
uses one incidence dimension for all subtuples of a given tuple $U$.

\emph{Galois images.}  The open image theorem for one Drinfeld module is due to
Pink \cite{Pin97} at finitely many places and to Pink and R\"utsche
\cite{PR09} adelically.  In generic characteristic, for a Drinfeld module $\phi$ over a
finitely generated field $K$ with $\End_{K^{\rm sep}}(\phi)=A$,
Pink proved openness of the adelic Kummer image for finitely
generated torsion-free $A$-submodules of $K$ under $\phi$
\cite[Theorem~1.6(c)]{Pin16}.
Pink's general theorem also treats points satisfying the independence
condition over the endomorphism ring after normalization
\cite[Proposition~4.3(c) and Theorem~6.7]{Pin16}.
Lemma~\ref{lem:12.1} gives the one-prime form used here. Pink's theorem
supplies the translation openness for a single module with separable
endomorphism field. Theorem~\ref{thm:15.19} determines the joint
translation kernel after normalization, including the different
inseparability levels.

\emph{Functional rank and specialization.} For the period and
algebraic-exponential cases of Theorem~\ref{thm:12.4}, compare the
functional rank calculations of Chang and Papanikolas
\cite[\S\S3.4, 4.2 and 5.1]{CP12}. The Carlitz functional independence
statement is Proposition~\ref{prop:6.2}(b).
Theorem~\ref{thm:12.4} obtains the exact rank for arbitrary arguments
by using the affine translations. The incidence formula and its
Carlitz application are Theorems~A and~\ref{thm:6.1},
and the numerical degree for independent logarithms of algebraic points
is given by \cite[Theorem~1.2.3]{CP12}. Theorem~\ref{thm:13.2} uses the
shifted system with its local incidence dimension in arbitrary rank.

\emph{Families.} For the direct sum of the $t$-motives of finitely
many Drinfeld modules over $\kbar$, Papanikolas's theorem
\cite[Theorem~1.1.7]{Pap08} gives the dimension of its motivic
Galois group as the transcendence degree of the compositum of
their period and quasi-period fields. First normalize the leading
coefficients as in \cite[\S3.3]{CP12}. Conjugating by a scalar
$a$ with $a^{q^r-1}=\kappa_r$ multiplies the periods by $a$
and their $j$-th quasi-periods by $a^{q^j}$, preserving the
field over $\kbar$. In the convention of \cite{Pap08}
the polynomial matrices have determinants
$c_i(t-\theta)^{s_i'}$ with $c_i\in\kbar^\times$, and their
direct sum has determinant $(\prod_i c_i)(t-\theta)^{\sum_i s_i'}$.
The rigid analytic trivializations, which have entire entries
and are invertible over the Tate algebra, likewise combine blockwise.
The identification of the specialized fields is
\cite[Proposition~3.4.7(c) and its proof]{CP12}, which also
explains the change to such a trivialization.
The same method has been applied to arithmetic gamma values, whose
$t$-motives have complex multiplication by constant field extensions,
taken together with Carlitz zeta values \cite[Theorem~4.2.2]{CPTY10},
and to the period symbols of CM fields and their applications to
CM abelian $t$-modules
\cite[Theorems~1.3.1, 1.3.3 and~1.5.1]{BCPW22}.
Theorem~\ref{thm:15.9} identifies the functional and specialized
period degrees with the dimension $g_*$ of the Zariski closure of the
$T$-adic Galois image by a direct argument.  Closely related are Stalder's
identification of the arithmetic monodromy group
\cite[Theorem~1.2(a)]{Sta10} and Papanikolas's specialization theorem
\cite[Theorem~1.1.7]{Pap08}.

Chen and Gezmi\c{s} give a period degree formula for families of CM modules
of ranks at least two whose endomorphism fields are Galois over $k$ and
have pairwise intersection $k$
\cite[Theorems~1.3.1 and~4.2.4]{CG25}. 
Maurischat and Namoijam consider finitely many Drinfeld modules over a finite
separable extension of $k$ whose $\mathfrak p$-power torsion fields, for some
nonzero prime $\mathfrak p$ of $A$, are linearly disjoint over the
$\mathfrak p$-power torsion field of the Carlitz module
\cite[\S6.1, Hypothesis~6.1]{MN26}.  For such families they identify the
motivic Galois group of the direct sum with the fibre product of the motivic
Galois groups of the modules over that of the Carlitz module, so that, by Theorem~\ref{thm:G}, the
dimension $g_*$ equals
$1+\sum_i(r_i^2/s_{\phi_i}-1)$ \cite[Theorem~6.3]{MN26}, and they show that the
only algebraic relations among the periods, quasi-periods and their
hyperderivatives are those within each module, the Legendre relation and the
relations obtained from these by hyperdifferentiation
\cite[Theorem~F and Corollary~6.5]{MN26}.  Theorem~\ref{thm:G} needs no
hypothesis on the family.  For endomorphism rings equal to $A$ (all $s_{\phi_i}=1$) their period
degree $1+\sum_i(r_i^2-1)$ is that of Theorem~\ref{thm:H}.  Their hypothesis fails when two
of the modules are isogenous over an extension of the base, and they note that
it is not clear whether this is the only obstruction
\cite[Remark~6.2]{MN26}; Theorem~\ref{thm:H} assumes only that the modules
are pairwise non-isogenous with $\End_{\kbar}(\phi_i)=A$.
For the image in Theorem~\ref{thm:H}, compare the adelic image theorem
of Duan and Fang for a pair of modules
\cite[Theorem~1.2]{DF26}.  Tubbs gives an earlier bound for scaled
arrays of arguments and exponential values of non-isogenous modules
\cite[Theorem~2]{Tub96}. Theorem~\ref{thm:G} gives sharp bounds with
the normalized counts $d_*$ and $R_*$, and Theorem~\ref{thm:H}
includes the contribution of arbitrary lists of arguments.
The inclusion $\pit\in\cP_\phi$ follows from the determinant
(Legendre) relation. See \cite[Corollary~6.4]{Gek89b} in rank two
after normalizing the leading coefficient to $-1$, and
\cite[(8.1.2), Proposition~8.2.1 and Corollary~8.2.3]{GP19}
for $r\ge2$ with constant coefficients. Rank one follows by
scaling the Carlitz module. Remark~\ref{rem:15.3} gives
the consequence used here.

For the pairing attributed to van der Heiden \cite{vdH04} and
its explicit construction, see
\cite[pp.~2--3, Remark~1.1 and Theorems~4.2--4.3]{Kat20}.
Write $\psi_T=\theta+(-1)^{r-1}\kappa_r\tau$. At each level
$T^a$, $a\ge1$, the alternating multilinear Galois-equivariant
pairing induces a surjection
\[
 \bigwedge\nolimits^r_{A/(T^a)}\phi[T^a]\longrightarrow\psi[T^a].
\]
Here $T^a$ is prime to the characteristic. Both modules are
free of rank one over $A/(T^a)$, so this is an isomorphism.
Compatibility in $a$ identifies the determinant character on
$T_T\phi$ with the character on $T_T\psi$.

\subsection{Quasi-modular values and the Drinfeld modular function}
\label{sec:1.6}

Let $C_\theta=\theta+\tau$ be the Carlitz module, $\eC$ its exponential and
$\pit$ a generator of its period lattice, and put $\Omega=\Ci\setminus\ki$.
For $z\in\Omega$ let $\phi^{(z)}$ be the Drinfeld module of rank two
attached to the lattice $\pit(A+Az)$, and write, in Gekeler's normalization
\cite{Gek88},
\[
\phi^{(z)}_\theta=\theta+g(z)\tau+\Delta(z)\tau^2,\qquad
h(z)^{q-1}=-\Delta(z),\qquad
E(z)=\sum_{a\in A_+}\frac{a}{\eC(\pit az)},\qquad
u(z)=\frac{1}{\eC(\pit z)},
\]
where $A_+$ is the set of monic polynomials, $h$ is Gekeler's Poincar\'e
series of weight $q+1$ and type one \cite[Section~9]{Gek88}, and $E$ is
Gekeler's false Eisenstein series \cite[Section~8]{Gek88}.  Put
$j=g^{q+1}/\Delta$.

\begin{introthm}[Drinfeld--Nesterenko bound]
\label{thm:I}
For every $z\in\Omega$,
\begin{equation}\label{eq:1.1}
\trdeg_k k\bigl(u(z),E(z),g(z),h(z)\bigr)\ \ge\ 3 .
\end{equation}
Moreover:
\begin{enumerate}[label=\textup{(\roman*)}]
\item if $z$ is not quadratic over $k$, then
$\trdeg_k k\bigl(\pit,z,u(z),E(z),g(z),h(z)\bigr)\ge 5$;
\item if $j(z)$ is algebraic over $k$, in particular if $z$ is quadratic
over $k$ (separable or not), the transcendence degree in \eqref{eq:1.1} is
exactly three;
\item if $u(z)$ is algebraic over $k$, then $E(z)$, $g(z)$, $h(z)$ are
algebraically independent over $k$;
\item the set of $z\in\Omega$ at which $u(z),E(z),g(z),h(z)$ are
algebraically dependent over $k$ is countable.
\end{enumerate}
\end{introthm}

\begin{introcor}
\label{cor:I.1}
Let $\zeta\in\mathbb{F}_{q^2}\setminus\Fq$.  Then $\pit$, $\eC(\pit\zeta)$
and $h(\zeta)$ are algebraically independent over $k$.
\end{introcor}

Dion \cite[p.~58, Conjecture~1]{Dio03} conjectured that at least three of
$t$, $E(t)$, $\bar g(t)$ and $\bar\Delta(t)$ are algebraically independent
for $0<|t|<q^{-1/(q-1)}$ in her cusp parameter $t$.  Her theorem gives
transcendence of at least one of $j(t)$ and $\bar\Delta(t)$.  She also
recalls the corresponding alternative for $t$ and $j(t)$ due to Ably,
Denis and Recher \cite[Proposition~2]{Dio03}.  In our notation the
discriminant satisfies $\Delta=-h^{q-1}$, so using $h$ in place of
$\Delta$ preserves the transcendence degree.  Bosser and Pellarin
\cite[Introduction, unnumbered conjecture]{BP08} conjectured
\eqref{eq:1.1} for every $z\in\Omega$.  Pellarin
\cite[Introduction]{Pel14} recalled the conjecture as the analogue
of Nesterenko's theorem \cite[Theorem~1]{Nes96}, which says that for $\tau$ in the complex upper half-plane at least three of
$e^{2\pi i\tau}$ and the values at $\tau$ of the Eisenstein series $E_2$,
$E_4$, $E_6$ are algebraically independent over $\mathbb{Q}$.
In characteristic zero, Goel \cite[Theorem~1.1]{Goe26a} proves, for every
non-CM $\tau$ in the upper half-plane, that
$\trdeg_{\mathbb Q}\overline{\mathbb Q}(e^{2\pi i\tau},\tau,\pi,E_2(\tau),E_4(\tau),E_6(\tau))\ge5$;
the bound of Theorem~\ref{thm:I} for $z$ not quadratic over $k$ is its
function-field analogue.
Nesterenko's proof rests on a multiplicity estimate for quasi-modular forms.
Bosser and Pellarin developed the theory of Drinfeld quasi-modular forms
\cite{BP08,BP09} and noted that even an analogue of the elementary
resultant bound for the order of vanishing at infinity was unavailable,
since infinitely many irreducible Drinfeld quasi-modular forms divide their
own derivative \cite[Section~1.2.1]{BP09}; they proved estimates for
forms of small depth \cite[Theorem~1.4 and Proposition~2.6]{BP09}.
Pellarin explains why
Nesterenko's scheme is hard to carry out here: the coefficients of
$u$-expansions grow too fast, and the hyperderivatives do not readily give
an analogue of the separation property \cite[Section~1]{Pel14}.  Pellarin
proved a first general multiplicity estimate by deforming quasi-modular forms with
Anderson's $t$-motives \cite[Theorem~1]{Pel14}, and Bosser and Pellarin
obtained the conjectured bound up to a logarithmic factor
\cite[Theorem~1.2]{BP11}.
The proof of Theorem~\ref{thm:I} avoids that scheme: it uses no
multiplicity estimate and bounds no order of vanishing at the cusp.  The countability assertion in Theorem~\ref{thm:I}(iv)
follows from Lemma~\ref{lem:17.1} and the finite-zero property of
Section~\ref{sec:16.1}, as shown in Section~\ref{sec:21}.

Using the criterion of \cite{ABP04}, Papanikolas proved a dimension
formula for periods.  For a $t$-motive represented by a polynomial
Frobenius matrix over $\kbar$ with determinant $c(t-\theta)^s$,
$c\in\kbar^\times$, suppose that a rigid analytic trivialization
$\Psi$ is invertible over the Tate algebra and has entire entries
in the sense of \cite[Section~2.2.3]{Pap08}, so the coefficients of
the entries generate a finite extension of $\ki$.  Then the transcendence degree
over $\kbar$ of the entries of $\Psi(\theta)$ equals the dimension
of the Galois group \cite[Theorems~1.1.7 and~4.5.10]{Pap08}.
He deduced that Carlitz logarithms of algebraic points which are
linearly independent over $k$ are algebraically independent over
$\kbar$ \cite[Theorem~1.2.6]{Pap08}.  Chang and Papanikolas obtained
corresponding results for periods, quasi-periods and logarithms of
Drinfeld modules with algebraic coefficients, taking account of the
endomorphism field \cite[Theorems~1.1.1, 1.2.2 and~1.2.3]{CP12}.
In Section~\ref{sec:19} the functional
transcendence degree is likewise computed from a Galois group, here the
image of a Galois representation on torsion, and Section~\ref{sec:20}
transfers it to the values.
Theorem~\ref{thm:I}(i) concerns six values at a single nonquadratic
point and includes the Carlitz exponential at $\pit z$.  The logarithm
theorems above require algebraic exponential images.
For values at CM points, see Chang's work on modular forms \cite{Cha12}
and on quasi-modular forms \cite{Cha12q}, and Chen and Gezmi\c{s}'s
results for meromorphic modular forms \cite[Theorems~1.2.1 and~1.3.4]{CG25}.
Yu's theorem \cite[Theorem~5.2]{Yu86} already gives the transcendence
of $\eC(\pit\zeta)$, since $\pit$ is a nonzero Carlitz period and
$\zeta$ lies outside the Carlitz multiplication field $k$.
Let $\omega$ generate the period lattice of the Carlitz module
for $\mathbb F_{q^2}[\theta]$.  Pellarin \cite[p.~214]{Pel08}
attributes the algebraic independence of the family of Carlitz
periods, including $\pit$ and $\omega$, to Denis \cite{Den98}
and notes that the pair also follows from work of Thi\'ery.
The homothety by $\pit/\omega$ carries
$\omega\mathbb F_{q^2}[\theta]$ onto $\pit(A+A\zeta)$.
The scaling rule of Section~\ref{sec:16} therefore gives
\[
 h(\zeta)^{q-1}=-(\omega/\pit)^{q^2-1}.
\]
Thus adjoining $h(\zeta)$ or $\omega$ to $\kbar(\pit)$ gives
fields with the same algebraic closure in $\Ci$, so $\pit$
and $h(\zeta)$ are algebraically independent over $k$.

For a second derivation take the rank-two module
$\rho_\theta=\theta+\tau^2$ over $k$.  Its lattice
$\Lambda=\omega\mathbb F_{q^2}[\theta]$ has multiplier ring
$\mathbb F_{q^2}[\theta]$, as is seen by testing a multiplier
on $\omega$.  Hence the endomorphism field has degree two over
$k$ by Lemma~\ref{lem:18.1}(a).  By \cite[Theorem~1.2.2]{CP12}
the field of its period matrix over $\kbar$ has transcendence
degree $2^2/2=2$.  In the basis $\omega,\zeta\omega$ its entries
are the two periods and $\eta,\zeta^q\eta$, where
$\eta=F_\Lambda(\omega)$.  Indeed \eqref{eq:16.2} and the absence
of a linear term identify the quasi-periodic function for $\tau$
in \cite[(3.1.2)--(3.1.4)]{CP12}, and \eqref{eq:16.1} with $G=0$
gives $\alpha_i=0$ for odd $i$.  Thus
$F_\Lambda(\zeta X)=\zeta^q F_\Lambda(X)$.
Proposition~\ref{prop:16.2} gives
$\pit=H(\zeta^q-\zeta)\omega\eta$ with $H^{q-1}=-1$ for this
basis.  The period field over $\kbar$ is therefore
$\kbar(\omega,\pit)$, giving the same independence.

Pellarin \cite[p.~236]{Pel08} reports that Denis's method adapts to the
pair $\pit,\eC(\pit\zeta)$.  He conjectures, at least for $q\ge4$ and
every $\zeta\in\mathbb F_{q^2}\setminus\mathbb F_q$, the joint algebraic
independence of $\pit$, $\eC(\pit\zeta)$ and the arithmetic gamma value
$\Gamma_{\rm arith}(1+1/(1-q^2))$.  By Thakur's formula
\cite[p.~234, (27)]{Pel08}, the $(q^2-1)$-st power of this gamma value
is a nonzero algebraic multiple of $\pit^q u_2^{1-q}$, where $u_2$ is
a nonzero period of $\theta+\tau^2$.  The ratio $u_2/\omega$ is
algebraic.  Thus, by the scaling identity above, adjoining the gamma
value or $h(\zeta)$ to $\kbar(\pit,\eC(\pit\zeta))$ gives fields with
the same algebraic closure in $\Ci$.  Corollary~\ref{cor:I.1} is
therefore equivalent to Pellarin's conjecture in the indicated range, and
so proves it for every $q\ge4$ and every
$\zeta\in\mathbb F_{q^2}\setminus\mathbb F_q$; Corollary~\ref{cor:I.1}
itself holds for every prime power $q$.

Let $j$ be the Drinfeld modular function on $\Omega$.  For $m\ge0$ let $\partial^{[m]}$ be the $m$-th Hasse
derivative in the variable $z\in\Omega$, and put
$J_m=s_0^{-m}\partial^{[m]}j$ with a fixed normalization $s_0\in\{1,-\pit\}$.
Call $z=(z_1,\dots,z_n)\in\Omega^n$ \emph{free} if no $z_i$ is quadratic over
$k$ (separable or not) and $z_i\ne\gamma z_l$ for $i\ne l$ and every
$\gamma\in\GL_2(k)$.

\begin{introthm}
\label{thm:J}
Let $n\ge1$ and let $z\in\Omega^n$ be free.
\begin{enumerate}[label=\textup{(\alph*)}]
\item Let $m_i\ge2$ be integers, and let $F(z)$ be any subtuple, of length $N$,
of the $3n$ numbers $j(z_i)$, $J_1(z_i)$, $J_{m_i}(z_i)$, together with $\pit$
or without it.
Then $\trdeg_kk(z,F(z))\ge N$.  More precisely, for every irreducible
variety $Z$ over $\kbar$ containing $(z,F(z))$, every local irreducible
component through $z$ of the analytic set
\[
  \cI_Z=\{w\in\Omega^n:(w,F(w))\in Z\}
\]
has dimension $\dim Z-N$.
\item If every $z_i$ is algebraic over $k$, then for any integers
$1\le a_i<b_i$ the $3n+1$ numbers $\pit$, $j(z_i)$, $J_{a_i}(z_i)$,
$J_{b_i}(z_i)$, $1\le i\le n$, are algebraically independent over $k$.
\end{enumerate}
\end{introthm}

In part (a), the length $N$ counts $\pit$ if selected, and the selected
subtuple may be empty.

Ordinary second derivatives cannot be used in characteristic two, where
$d^2/dz^2$ vanishes identically, and the freeness hypothesis cannot be
weakened to distinctness, since $j(z+1)=j(z)$.  As functions on $\Omega$,
the higher Hasse derivatives are algebraic over $j,J_1,J_2$
(Proposition~\ref{prop:22.4}).

\emph{The modular function.} In analogy with Nesterenko's theorem
\cite[Theorem~1]{Nes96}, Bosser and Pellarin conjectured that for every
$z\in\Omega$ at least three of $u(z),E(z),g(z),h(z)$
are algebraically independent over $k$
\cite[Introduction]{BP08}; see also \cite[arXiv v3, p.~3]{Pel14}. Here the modular generators use
the lattice $\pit(A+Az)$ as in Section~\ref{sec:1.6}.
For non-quadratic $z\in\Omega$, Theorem~\ref{thm:I}(i)
gives transcendence degree at least five over $k$ for
$\pit,z,u(z),E(z),g(z),h(z)$. For algebraic
such $z$ this gives independence of the five entries other than $z$.
Bosser and Pellarin give differential identities for the quasi-modular
generators \cite[(2)]{BP08}, which they recall from Gekeler \cite{Gek88}.
The functional Ax--Schanuel theorem of Binyamini, Novikov and Saettone
\cite[Theorem~A and Remark~1.1]{BNS26a} is in odd characteristic,
and its weakly special loci allow a $j$-coordinate to be fixed at
any constant. Theorem~\ref{thm:J} gives arithmetic bounds for free
tuples, including higher Hasse derivatives, and the dimension of each
local component of the incidence set.

\emph{Characteristic zero.}  Schanuel's conjecture is proved in the preprint \cite[Theorem~1.1]{OAI26},
and Ax proved its functional analogue \cite{Ax71}.
Nesterenko's theorem \cite[Theorem~1 and Corollary~2]{Nes96} concerns one nome.
Waldschmidt \cite[Conjectures~3.24--3.25, p.~278]{Wal04}
records two conjectures of Bertrand concerning algebraic nomes
and refers there to \cite{Ber97}.  In recent preprints, Goel proves the
bound for non-CM $\tau$ recalled above \cite[Theorem~1.1]{Goe26a}.  For non-CM points
$\tau_1,\ldots,\tau_m$ in distinct $\GL_2^+(\mathbb Q)$-orbits,
\cite[Theorem~1.2(a)]{Goe26b} gives
\[
 \trdeg_{\mathbb Q}\mathbb Q
 \bigl(\tau_i,j(\tau_i),j'(\tau_i),j''(\tau_i):1\le i\le m\bigr)
 \ge 3m .
\]
There are also bounds allowing CM points and additional exponential
data \cite[Theorems~1.1 and~1.2]{Goe26b}.  For pairwise
multiplicatively independent algebraic nomes $q_i$ with $0<|q_i|<1$,
\cite[Theorem~1.3(b)]{Goe26b} gives algebraic independence of
$\pi$, logarithms of a maximal multiplicatively independent subtuple,
and all the $J(q_i),DJ(q_i),D^2J(q_i)$, with $D=q\,d/dq$.
This and the two-nome relation in \cite[Theorem~1.3(c)]{Goe26b}
address the respective conjectures in
\cite[Conjectures~3.24--3.25]{Wal04}.
Theorem~\ref{thm:J} is a function-field counterpart of the displayed multi-point bound.
No result of these preprints, or of \cite{OAI26}, is used here.

\subsection{Finite places}
\label{sec:1.7}

Let $v$ be a finite place of $k$, given by a monic irreducible $P\in A$ of
degree $d$, normalized by $v(P)=1$, and let $\Cv$ be the completion of an
algebraic closure of $k_v$.  The $v$-adic Carlitz exponential
$e_{C,v}(u)=\sum_{i\ge0}u^{q^i}/D_i$ converges exactly on
$v(u)>c_v:=1/(q^d-1)$.

\begin{introthm}[$v$-adic Schanuel for the Carlitz module]
\label{thm:K}
For every finite place $v$ and every finite list $u_1,\dots,u_n\in\Cv$ with
$v(u_i)>c_v$,
\[
  \trdeg_k k\bigl(u_1,\dots,u_n,e_{C,v}(u_1),\dots,e_{C,v}(u_n)\bigr)
  \ \ge\ \dim_k\langle u_1,\dots,u_n\rangle_k .
\]
There is no exceptional finite place, and no exception for $q=2$.
\end{introthm}

For $v$-adic Carlitz logarithms of algebraic points, linear independence over
$\kbar$ is Bosser's $P$-adic Baker theorem \cite{Bos15}. In the weight-one
case of their preprint, Adam and Denis claim algebraic independence at
every finite place for $k$-linearly independent Carlitz logarithms of
algebraic points of positive valuation \cite[Th\'eor\`eme~2, p.~2]{AD25}.
On the inverse disc the logarithm of $e_{C,v}(u_i)$ is $u_i$, so their
claim covers the case of algebraic exponential images.
For algebraic data
at finite places, Chen proved a $v$-adic form of the criterion of Anderson,
Brownawell and Papanikolas \cite[Theorem~2.2.2]{Che25}, and Matsuzuki
derived from it the $v$-adic form of Papanikolas's equality between
functional and numerical transcendence degrees at every finite place
\cite[Theorem~4.4]{Mat26}, and proved algebraic independence results for
$v$-adic Carlitz multiple polylogarithms at places of degree one
\cite[Theorem~1.1]{Mat26}; Chang, Wei and Yu \cite{CWY25} proved the
algebraic independence of the $v$-adic crystalline--de~Rham periods of CM
Carlitz motives. Theorem~\ref{thm:K} gives the joint bound for the
inputs and their exponential images throughout the open disc.

For one Frobenius system over
$\kbar(t)$, the two-place comparison theorem
(Theorem~\ref{thm:24.2}) equates the functional transcendence degrees
of invertible Gauss-field comparison matrices satisfying the comparison
equation with invertible residual matrices over $\Fbar(t)$ at the two
places. Theorems~B and~\ref{thm:24.2} give the equality between the
transcendence degree of comparison periods and the motivic Galois group
dimension (Theorem~\ref{thm:24.3}). This applies to rigid analytically
trivial pre-$t$-motives with polynomial Frobenius matrix $\Phi$,
$\det\Phi=c(t-\theta)^s$, $c\in\kbar^\times$, and an invertible Gauss-field
solution of \eqref{eq:24.1} with $B_v\in\GL_r(\Fbar(t))$.

For a Drinfeld module of any rank over $\Cv$, with inputs in the domain
of convergence of its exponential and with no hypothesis on reduction,
Theorem~\ref{thm:25.1} computes the functional transcendence degree of
the logarithm and quasi-logarithm packet with hyperderivatives.
Theorems~B and~\ref{thm:25.1} give the corresponding incidence formula
(Theorem~\ref{thm:25.7}), which yields a second proof of
Theorem~\ref{thm:K} in the Carlitz case.

We state the two theorems.  In Theorems~\ref{thm:L} and~\ref{thm:M},
$\sigma$ raises
coefficients to the $q$-th power and fixes $t$, $\cG_v$ is the completion of
$\Cv(t)$ for the Gauss norm, $\Gamma_M$ is the Galois group of $M$ in the
sense of Papanikolas (Section~\ref{sec:2.5}), and the coherent
Gauss value is that of Section~\ref{sec:5}.

\begin{introthm}[comparison periods at a finite place;
Theorem~\ref{thm:24.3}]
\label{thm:L}
Let $M$ be a rigid analytically trivial pre-$t$-motive over $\kbar$ given by
$\Phi\in\Mat_r(\kbar[t])$ with $\det\Phi=c(t-\theta)^s$, $c\in\kbar^\times$,
and let $\Theta=(\sigma\Phi)^{-1}$.  Let $v$ be a finite place of $k$, and
suppose there are $Y_v\in\GL_r(\cG_v)$ and $B_v\in\GL_r(\Fbar(t))$ with
\begin{equation*}
  \sigma Y_v=\Theta\,Y_v\,B_v^{-1}.
\end{equation*}
Then
\[
  \trdeg_{\kbar}\kbar\bigl(Y_v^{\mathrm{coh}}(\theta)\bigr)=\dim\Gamma_M,
\]
where $Y_v^{\mathrm{coh}}(\theta)$ is the coherent Gauss value of $Y_v$ at
the marking $\theta$.
\end{introthm}

\begin{introthm}[Drinfeld incidence at every finite place; stated with its
notation in Section~\ref{sec:25} as
Theorem~\ref{thm:25.7}]
\label{thm:M}
Let $v$ be a finite place of $k$, let $\tau$ be the $q$-th power Frobenius,
and let $\phi_\theta=\theta+\kappa_1\tau+\dots+\kappa_r\tau^r$, $\kappa_r\ne0$,
be a Drinfeld module over $\Cv$, with no hypothesis on its reduction at $v$.
Write $\exp_\phi(z)=\sum_{m\ge0}\alpha_mz^{q^m}$, $\alpha_0=1$.  Let
$u_1,\dots,u_n$ lie in its domain of convergence, put
$z_i=\exp_\phi(u_i)$ and
$F_i(t)=\sum_{m\ge0}\alpha_mu_i^{q^m}/(\theta^{q^m}-t)$, and let $\eta\ge0$.
For $0\le j\le\eta$ and $1\le h\le r$ let $P_{i,j,h}$ be the value at
$t=\theta$ of the $j$-th Hasse derivative in $t$ of $\sigma^hF_i$.  Let $E_\phi$
be the fraction field of the linear coefficients of the endomorphisms of
$\phi$ over $\Cv$.  Let
$\xi=(\theta,\kappa_1,\dots,\kappa_r,u_1,\dots,u_n,z_1,\dots,z_n,(P_{i,j,h}))$,
to which any further numerical parameters may be added, let $X$ be its
$\Fbar$-locus, and let $p_{0,v}$ be the local dimension at $\xi$ of the
incidence set of Section~\ref{sec:25}.  Then
\[
  \dim X=1+r(\eta+1)\dim_{E_\phi}\langle u_1,\dots,u_n\rangle+p_{0,v}.
\]
Equivalently, for $\xi$ as displayed,
\[
  \trdeg_kk\bigl(\kappa,u,z,(P_{i,j,h})\bigr)
  =r(\eta+1)\dim_{E_\phi}\langle u_1,\dots,u_n\rangle+p_{0,v}.
\]
The incidence is locally pure, and is cut out set-theoretically by as many
linear combinations of comparison equations as the functional degree on the
right.
\end{introthm}

\subsection{Multiple zeta values at finite places}
\label{sec:1.8}

Throughout we include the empty index, with
$\zeta_A(\varnothing)=\zeta_A(\varnothing)_v=1$, in the spans and
algebras at both places.
Thakur's multiple zeta values $\zeta_A(\mathbf{s})$ at the infinite place
span a $k$-algebra $\cZ$, and the $v$-adic values $\zeta_A(\mathbf{s})_v$ of
Chang and Mishiba \cite{CM21} span a $k$-algebra $\cZ_v$; let $\Zbar$ and
$\Zbar_v$ be the $\kbar$-algebras they generate.  Chang, Chen and Mishiba
constructed a $\kbar$-algebra homomorphism $\phi_v\colon\Zbar\to\Zbar_v$
with $\phi_v(\zeta_A(\mathbf{s}))=\zeta_A(\mathbf{s})_v$, which restricts to
a $k$-algebra homomorphism $\cZ\to\cZ_v$, showed that its kernel contains
$\zeta_A(q-1)$ \cite[Theorem~1.2.3]{CCM22}, and conjectured that the kernel
is generated by $\zeta_A(q-1)$ over $\kbar$
\cite[Conjecture~5.4.1]{CCM22}. Tsui states the conjecture over $k$
\cite[v2, Conjecture~4.1]{Tsu26b}; for weight grading and scalar extension
at finite places see \cite{Tsu26a,AE26} (Section~\ref{sec:26}).

\begin{introthm}[the kernel of the finite-place map]
\label{thm:N}
For every finite place $v$ of $k$,
\[
  \ker\bigl(\phi_v\colon\cZ\to\cZ_v\bigr)=\zeta_A(q-1)\,\cZ
  \qquad\text{and}\qquad
  \ker\bigl(\phi_v\colon\Zbar\to\Zbar_v\bigr)=\zeta_A(q-1)\,\Zbar .
\]
\end{introthm}

The proof of Theorem~\ref{thm:N} uses the backward orbit in its Zariski
form and the classical lifting criterion at an algebraic point.

\subsection{Formal periods}
\label{sec:1.9}

Sections~\ref{sec:27}--\ref{sec:35} set up formal periods for Frobenius difference modules over an
arbitrary algebraically closed coefficient field $K$, at an arbitrary place
of $k=\Fq(\theta)$, and ask which relations among the numerical periods are
formal.

Let $\Fq$ be a finite field of characteristic $p$, let $k=\Fq(\theta)$, let
$w$ be a place of $k$ (the infinite place $\infty$ or a finite place), and
let $\Cw$ be the completion of an algebraic closure of $k_w$.  Let $K$ be an
algebraically closed subfield of $\Cw$ containing the algebraic closure
$\kbar$ of $k$ in $\Cw$.  Let $t$ be an independent variable, and for $f\in\Cw(t)$ let $f^{(1)}$
be obtained by raising the coefficients of $f$ to the $q$-th power, fixing
$t$.  Put $a_i=\theta^{1/q^i}$ for $i\ge0$.

A \emph{regular Frobenius module} over $K$ of rank $r$ is a matrix
$B\in\GL_r(K(t))$ such that $B$ and $B^{-1}$ have no pole at any $a_i$,
$i\ge0$; a morphism $B_V\to B_W$ is a rational matrix $H$ with
$HB_V=B_W\,H^{(1)}$.  Its \emph{Betti vectors} are the solutions
$\gamma=B\,\gamma^{(1)}$ in the completion $\cG$ of $\Cw(t)$ for the Gauss norm,
and its \emph{de~Rham covectors} are the elements of $(K^r)^\vee$.  A dual
$t$-motive with $\Psi^{(-1)}=\Phi\Psi$ gives the regular module
$B=\Phi^{(1)}$, and the columns of $\Psi$ are Betti vectors.  Every Betti
vector $\gamma$ has a value $\per_w(\gamma)\in\Cw^r$ at the characteristic
point, defined by Frobenius continuation along the backward orbit
(Section~\ref{sec:29}); for entire solutions at $\infty$ it is the
ordinary value at $t=\theta$ (Lemma~\ref{lem:29.6}).  The algebra $\widehat{\cP}_K(\sC,w)$ of formal periods
of a tensor category $\sC$ of such modules is generated by symbols
$[V,\omega,\gamma]$ subject to additivity and products, functoriality
under morphisms, and a Frobenius--Stokes rule
(Definition~\ref{def:28.1}); evaluation
$[V,\omega,\gamma]\mapsto\omega(\per_w(\gamma))$ defines
$\per_w\colon\widehat{\cP}_K(\sC,w)\to\Cw$.

We write $\widehat{\cP}_K$ for $\widehat{\cP}_K(\sC,w)$ with $\sC$ the class of
all regular Frobenius modules over $K$, and in Theorem~\ref{thm:O} $K[Z]$
is the polynomial ring with one variable for each coordinate of $g$.
The structural input is the following.

\begin{introthm}[Proposition~\ref{prop:30.2} and
Theorem~\ref{thm:30.3}]
\label{thm:O}
For a finite family $g$ of Betti vectors of regular Frobenius modules over
$K$, the subalgebra of $\widehat{\cP}_K$ generated by the coordinates of $g$ is a
geometrically integral $K$-algebra of dimension
$\trdeg_{\Cw(t)}\Cw(t)(g)$; it is the quotient of $K[Z]$ by the
specialization at $t=\theta$ of the ideal of functional relations of $g$
with coefficients regular at $\theta$; the point $\per_w(g)$ is a smooth
point of it; and $\widehat{\cP}_K$ is the directed union of these algebras, with
injective transition maps.  In particular $\widehat{\cP}_K$ is a domain.
\end{introthm}

For dual $t$-motives over $\kbar$ at $\infty$, injectivity of $\per_\infty$
is a reformulation of the criterion of Anderson, Brownawell and
Papanikolas, and we present it as such.

\begin{introprop}[Proposition~\ref{prop:31.4}; a reformulation of
{\cite[Theorem~3.1.1]{ABP04}}]
\label{prop:O.1}
Let $\sT$ be the class of regular Frobenius modules generated, with direct
sums, tensor products, duals and subquotients, by the dual $t$-motives $\Phi\in\Mat_r(\kbar[t])$ with
$\det\Phi=c(t-\theta)^s$ that admit $\Psi\in\GL_r(\TT)$ with
$\Psi^{(-1)}=\Phi\Psi$, where $\TT$ is the Tate algebra of the closed unit
disc.  Then $\per_\infty\colon\widehat{\cP}_{\kbar}(\sT,\infty)\to\Ci$ is injective.
\end{introprop}

Over a transcendental base the unchanged statement fails, by the expected
obstruction.

\begin{introprop}[Proposition~\ref{prop:31.6}]
\label{prop:O.2}
Let $\Omega_C$ be the Anderson--Thakur function of the Carlitz motive,
$u=\Omega_C(\theta)$, and let $K$ be the algebraic closure of $\kbar(u)$ in
$\Ci$.  Then $u$ is transcendental over $\kbar$, and the formal period $Z$ of
the Carlitz motive satisfies
$Z-u\neq0$ in $\widehat{\cP}_K$ and $\per_\infty(Z-u)=0$.  The same holds for the
module $u^{q-1}(t-\theta^q)$, whose coefficients generate $K$
algebraically over $\kbar$ and whose formal period has value~$1$.
\end{introprop}

The corrected statement attaches the missing information to the embedding
of the coefficient field, and it is finite.

\begin{introthm}[Theorems~\ref{thm:33.6}
and~\ref{thm:33.7}]
\label{thm:P}
Let $K\subset\Cw$ be algebraically closed, contain $\kbar$, and have finite
transcendence degree $d$ over $\kbar$, and let $\widehat{\cP}_K$ be the formal-period
algebra of all regular Frobenius modules over $K$ at $w$.  There are an
integer $h\le d$ and elements $\hat f_1,\dots,\hat f_h\in\widehat{\cP}_K$ such that
\[
  \ker(\per_w)=\widehat{\cP}_K\cap\sqrt{(\hat f_1,\dots,\hat f_h)\,\widehat{\cP}_K[\mathcal M^{-1}]},
  \qquad \mathcal M=\{s\in\widehat{\cP}_K:\per_w(s)\ne0\}.
\]
Equivalently, for every $R\in\widehat{\cP}_K$ with $\per_w(R)=0$ there are $m\ge1$,
$s$ with $\per_w(s)\neq0$, and $A_i\in\widehat{\cP}_K$ with
$sR^m=\sum_{i\le h}A_i\hat f_i$.  The integer $h$ is the largest height of
the kernel of $\per_w$ on a finite family, and the $\hat f_i$ may be taken
to be the formal equations of any coefficient presentation
(Definition~\ref{def:33.3}) of maximal length.
\end{introthm}

Both the radical and the localization are necessary
(Remark~\ref{rem:33.8}).  For explicit bases the equations are known in
advance.

\begin{introcor}[Corollary~\ref{cor:34.4}, Lemma~\ref{lem:34.5}
and Theorem~\ref{thm:34.6}]
\label{cor:P.1}
If $K$ is the algebraic closure in $\Cw$ of $\kbar(u_1,\dots,u_d)$, or of
$\kbar(u_1,u_2,\dots)$, where
each $u_i$ is transcendental over the closure of $k_w(u_1,\dots,u_{i-1})$ in
$\Cw$, then $\per_w$ is injective on $\widehat{\cP}_K$.  This holds for
$K=\overline{\kbar(u)}$ whenever $u$ is transcendental over $k_w$, and such
towers of every length, finite or infinite, exist.  If $K$ is generated by
algebraically independent periods $y_1,\dots,y_h$ of modules over $\kbar$
and such a tower, every relation follows from the formal rules and the $h$
assignments $Y_i=y_i$, up to radical and localization as above.
\end{introcor}

For the Carlitz example of Proposition~\ref{prop:O.2}, the single
assignment $Z=\Omega_C(\theta)$ repairs the statement for all modules over $K$
(Example~\ref{ex:34.7}).  At every place, algebraic coefficients
suffice.

\begin{introthm}[Theorem~\ref{thm:32.3}]
\label{thm:Q}
For every place $w$ of $k$, the evaluation map
$\per_w\colon\widehat{\cP}_{\kbar}\to\Cw$ on the formal periods of all regular
Frobenius modules over $\kbar$ is injective.
\end{introthm}

At a finite place this applies to all Betti vectors in the Gauss
completion, with no hypothesis that they form a full basis of solutions.
Finally the relations can be computed.

\begin{introthm}[Theorems~\ref{thm:35.2},
\ref{thm:35.3} and~\ref{thm:35.4}]
\label{thm:R}
Given exact algebraic data, there are algorithms that compute an
$\Fq(t)$-basis of the rational solutions of $x=C\,x^{(1)}$ for
$C\in\GL_n(\kbar(t))$; the least rational Frobenius-stable subspace
containing a given Betti vector of a regular module over $\kbar$; and, for a finite family of Betti vectors
of modules over $\kbar$ and an integer $d$, a $\kbar$-basis of all
polynomial relations of degree at most $d$ among their periods, each with a
Frobenius-stable subobject certificate.
\end{introthm}

Proposition~\ref{prop:O.1} is not a new transcendence result.  Its
arithmetic inputs are \cite[Proposition~3.1.3 and Theorem~3.1.1]{ABP04},
applied to tensor powers as in \cite[proof of Theorem~5.2.2]{Pap08}, and it
does not use Papanikolas's theorem.  What it adds is the observation that the three rules
are complete for these motives.  Proposition~\ref{prop:O.2} is the
function-field form of the obstruction recalled above for $\mathbb{G}_m$ over
$\overline{\mathbb{Q}(\pi)}$.

The results we regard as the content of
Sections~\ref{sec:27}--\ref{sec:35} are
Theorem~\ref{thm:O}, which holds for arbitrary families of Gauss
solutions at an arbitrary place and over an arbitrary algebraically closed
base, with no full matrix of solutions and no semisimplicity; the finite
presentation of Theorem~\ref{thm:P} and the explicit bases of
Corollary~\ref{cor:P.1}; Theorem~\ref{thm:Q} at the finite
places; and the algorithms of Theorem~\ref{thm:R}.

At a finite place, for entire solutions of polynomial systems with
algebraic coefficients, Chen's $v$-adic criterion
\cite[Theorem~2.2.2]{Che25} is the arithmetic input of the same kind as
\cite[Theorem~3.1.1]{ABP04} at $\infty$, and in that scope the isolated case
of the incidence formula used here is Matsuzuki's $v$-adic form of
Papanikolas's equality \cite[Theorem~4.4]{Mat26}, deduced from Chen's
criterion.  Earlier, Mishiba \cite[Theorem~1.1]{Mis12} proved a $v$-adic analogue of
\cite[Theorems~4.3.1 and~4.5.10]{Pap08}, at the level of functions, for the
field generated by the $v$-adic periods of a $t$-motive (with $v$ a place of
the variable $t$), and a $v$-adic criterion of
Anderson--Brownawell--Papanikolas type in rank one \cite[\S6]{Mis12}.
For a finite place $w$ of $k$, Chang, Wei and Yu
\cite[Theorem~1.4.1]{CWY25} prove that every $\kbar$-algebraic relation
among the $w$-adic arithmetic gamma values at rational $p$-adic integers
follows from their functional equations, the standard monomial relations
and Thakur's analogue of the Gross--Koblitz formula.  They express these values through
$w$-adic crystalline--de~Rham periods of Carlitz motives with complex
multiplication, and prove the needed algebraic independence by exchanging
the roles of $w$ and the infinite place and applying
Papanikolas's theorem \cite[\S\S5--6]{CWY25}.  Their theorem gives the
transcendence degree of one family of values;
Theorem~\ref{thm:Q} identifies the relations among the periods of
all regular modules over $\kbar$ with the formal ones and computes the
transcendence degree of no particular family, and neither result is deduced
from the other.

Polynomial solutions of particular Frobenius difference equations have been
used algorithmically before.  Chang, Papanikolas and Yu
\cite[Theorem~2.5.2 and \S3.1]{CPY19} express linear relations
among special values through the triviality of extensions of Frobenius
modules, that is, through polynomial solutions of a Frobenius difference
equation, and give an algorithm that decides whether a multizeta value is
Eulerian \cite[Theorem~6.1.1 and \S6.1.1]{CPY19}.  Chen, Huang and Namoijam
\cite[Theorems~1.1.3 and~1.2.1]{CHN26} identify the $\Fq[t]$-linear
relations among finitely many points of a $t$-module over a global function
field with the polynomial solutions of an associated inhomogeneous Frobenius
difference equation, and compute them.  Theorem~\ref{thm:R}
concerns the rational solutions of an arbitrary system $x=C\,x^{(1)}$ with
$C\in\GL_n(\kbar(t))$ and the polynomial relations of bounded degree among
periods; neither it nor these results contains the other.
As far as we know, the results named above as the content of these
sections are new.

The proofs of Theorems~\ref{thm:P} and~\ref{thm:Q} and
of Corollary~\ref{cor:P.1} use the Frobenius incidence formula, in the form of
Theorem~\ref{thm:32.2}: Theorem~A at the infinite place and
Theorem~B at the finite places.  Theorem~\ref{thm:O},
Propositions~\ref{prop:O.1} and~\ref{prop:O.2} and the algorithms
for rational solutions and supports do not use them.

\subsection{A functional inequality, and factorial series}
\label{sec:1.10}

The forward direction of the method (Section~\ref{sec:1.11}) also
gives a functional inequality for the formal Carlitz exponential, proved in
Section~\ref{sec:36} and Appendices~\ref{sec:F}
and~\ref{sec:G}.

\begin{introthm}[a functional Carlitz--Schanuel inequality;
Theorem~\ref{thm:36.1}]
\label{thm:S}
Let $B$ be an algebraically closed field containing $k$, let $R$ be a
complete equicharacteristic local domain with residue field $B$, containing
$B$ as a coefficient field and a quotient of a formal power series ring in
finitely many variables, and let $L=\Frac R$.  Let $x_1,\dots,x_n$ in the
maximal ideal of $R$ be linearly independent over $k$, and let
$y_i=\eC(x_i)$ formally.  If $K/B$ is generated by the $x_i$, the $y_i$ and
any further finite list of formal functions, then
$\trdeg_BK\ge n+\rho_L(K)$, where $\rho_L$ is the Frobenius rank of
Definition~\ref{def:36.2}.
\end{introthm}

For $n\ge1$ and $R=B[[s]]$ it gives $\trdeg_BK\ge n+1$, the analogue of Ax's
theorem \cite{Ax71} for the Carlitz exponential
(Section~\ref{sec:36}, where it is also compared with earlier work).

Schanuel's conjecture asserts that if $x_1,\dots,x_n\in\C$ are linearly
independent over $\Q$, then
$\trdeg_{\Q}\Q(x_1,\dots,x_n,e^{x_1},\dots,e^{x_n})\ge n$; see
\cite[Ch.~III, historical note]{Lang66}.
Schanuel's conjecture is proved in the preprint \cite[Theorem~1.1]{OAI26}.  Applied to
$x_1=1$ and $x_2=\mathrm e$, which are linearly independent over $\Q$, it gives that
$\mathrm e$ and $\mathrm e^{\mathrm e}$ are algebraically independent; in particular,
$\mathrm e^{\mathrm e}$ is transcendental.  Earlier, Waldschmidt \cite{Wal73} and Brownawell
\cite{Bro74} had proved independently that at least one of the two numbers
$\mathrm e^{\mathrm e}$ and $\mathrm e^{\mathrm e^2}$ is transcendental.  Waldschmidt's
paper presents its result as a solution of Schneider's eighth problem
\cite{Sch57}; see also the abstract of \cite{Dio00}.

Dion \cite{Dio00} proved an analogue of the theorem of Brownawell and
Waldschmidt for Drinfeld modules.  For a Drinfeld module of rank $d$ his
corollary concerns $2d$ numbers, at least one of which is transcendental
\cite[\S4, Corollaire~2]{Dio00}.  In the Carlitz case ($d=1$) it gives that
\emph{at least one of $\eC(\eC(1))$ and $\eC(\eC(1)^2)$ is transcendental
over $k$} \cite[\S4, Corollaire~2 and p.~90]{Dio00}.

The nearest earlier result on a tower of Carlitz exponentials that we know of
is due to Denis.  Put $e=\eC(1)$.  Denis proved that, if $p\ge5$, the numbers
$\pit\,\eC(e^{1/p})$ and $e\,\eC(e^{1/p})$ are transcendental over $k$
\cite[Corollaire~2]{Den94}.  (Denis normalises the period differently; his
period differs from $\pit$ by an algebraic factor, which does not affect this
statement.)  The theorem from which this is deduced, \cite[Th\'eor\`eme~4$'$]{Den94},
together with the linear independence over $\kbar$ of the first two
derivatives of $e$ with respect to $\theta$, which Denis proves for $p\ge5$
\cite[\S2 and proof of Corollaire~2]{Den94}, also gives the transcendence of
$\eC(e^{1/p})$ itself.  These are values of $\eC$ at a $p$-th root.  Denis's
method is differentiation with respect to $\theta$, for $\alpha$ and $\beta$ in a
finite separable extension of $\ki$: the continuous derivation $d/d\theta$ of
$\ki$ extends uniquely to every such extension, and so to the separable closure
of $\ki$, where Denis takes $\alpha$ and $\beta$
\cite[p.~274 and Th\'eor\`eme~4$'$]{Den94}.  If
$\beta\,\eC(\alpha^{1/p})$ were algebraic, so would be its $p$-th power, which
equals $\beta^p\sum_h\alpha^{q^h}/D_h^{\,p}$ \cite[Lemme~3]{Den94}.
The
coefficients $D_h^{-p}$ are $p$-th powers, so their derivatives vanish, and the
derivative of this number is $\beta^p\alpha'$.  Differentiating once more, one
finds that $\alpha'/\alpha''$ would be algebraic
\cite[proof of Th\'eor\`eme~4$'$, p.~281]{Den94}.  The $p$-th root is what
turns the coefficients into $p$-th powers.  For $\eC(\alpha)$ itself the
coefficients $1/D_h$ with $h\ge1$ have the nonzero derivatives $1/([h]D_h)$,
where $[h]=\theta^{q^h}-\theta$, while $1/D_0=1$ has derivative $0$.  The
derivative of $\eC(\alpha)$ is therefore
$\alpha'+\sum_{h\ge1}\alpha^{q^h}/([h]D_h)$, which involves a further number
of the same kind (compare the derivatives $e^{(n)}$ in \cite[\S2]{Den94}), and
the argument gives no contradiction.  So the method of \cite{Den94} does not
reach $\eC(\eC(1))$; and Denis's tower results require $p\ge5$, whereas the
results below hold for every $q$.

Series in the Carlitz factorials have long been studied for their own
transcendence.  Denis proved a criterion of Wade type for them
\cite[Th\'eor\`eme~1]{Den94}, recalled in Section~\ref{sec:2.6}.  This is a statement about
the value of a factorial series.  The criterion of the present paper,
Theorem~\ref{thm:T} below, is about a different number: the value of $\eC$ at a
factorial series.  Todorov \cite{Tod26} studies the values of Carlitz factorial
series and gives a criterion for the algebraic independence of finitely many
such values, and of these values with $\pit$; it also states the algebraic
independence of $\eC(1)$ and $\pit$ for every $q$, including $q=2$.
These, too, are statements about the values of the series themselves.  They
say nothing about $\eC$ evaluated at a factorial series.  For example, $\eC(1)$
is the value of the factorial series $\sum_h1/D_h$, whereas
Theorem~\ref{thm:7.2} below concerns $\eC$ of that value.

Section~\ref{sec:8} proves a transcendence criterion for the
Carlitz exponential at factorial series.  A \emph{regular factorial series} of
exponent $\ell\ge1$ is a series $\varpi=\sum_{h\ge0}\omega_h/D_h^{\,\ell}$
whose numerators $\omega_h$ lie in one finite extension of $k$
\textup{(Fld)}, become integral over $A$ when multiplied by $\gamma^{q^h}$,
for a fixed $\gamma\in A\setminus\{0\}$ \textup{(I)},
have conjugates of size at most exponential in $q^h$ \textup{(G)}, and have
valuations of the regular form $-\mu_0q^h+O(1)$ \textup{(R)}
(Definition~\ref{def:8.1}).  For
example, for nonzero $z\in\kbar$ the series $\eC(z)=\sum_hz^{q^h}/D_h$ is
regular of exponent $1$.

\begin{introthm}[Theorem~\ref{thm:8.2}]
\label{thm:T}
For every finite field $\Fq$, every integer $\ell\ge1$ and every regular
factorial series $\varpi\in\Ci$ of exponent $\ell$, the number $\eC(\varpi)$ is
transcendental over $k$.
\end{introthm}

From Theorem~\ref{thm:T}, Section~\ref{sec:8.3} deduces the
transcendence of $\eC\bigl(\varphi(\eC(z))^{p^c}\bigr)$ for nonzero $z\in\kbar$,
every integer $c\ge0$ and every nonzero polynomial $\varphi(X)=\sum_ir_iX^{q^i}$ with coefficients
in $\kbar$ (Corollary~\ref{cor:8.3}); Wade's theorem
(Corollary~\ref{cor:8.4}); that no element of $\cL+\kbar$, where
$\cL=\{u\in\Ci:\eC(u)\in\kbar\}$, is a regular factorial series
(Corollary~\ref{cor:8.5}); a statement on sums of regular factorial
series whose largest type is the type of exactly one of them
(Corollary~\ref{cor:8.6}); and the transcendence of $\eC(\eC(a))$ for
every nonzero $a\in\kbar$ (Theorem~\ref{thm:7.1}).
Section~\ref{sec:7} gives a self-contained proof that $\eC(\eC(1))$ is
transcendental over $k$ for every $q$ (Theorem~\ref{thm:7.2}), and
Section~\ref{sec:9} proves that $\eC$ maps no nonzero element of
$k+k\,\eC(1)$ to an element algebraic over $k$ (Theorem~\ref{thm:9.2}).
Theorem~\ref{thm:C} (Section~\ref{sec:6}; it first appeared in
\cite{Bak26a}) implies
Theorems~\ref{thm:7.1}, \ref{thm:7.2} and~\ref{thm:9.2} and
Corollaries~\ref{cor:8.3} and~\ref{cor:9.1}
(Remark~\ref{rem:6.7}); the proofs of these five results in
Sections~\ref{sec:7}--\ref{sec:9} do not use it.  By
Remark~\ref{rem:6.7}(4), Theorem~\ref{thm:C} also shows that
$\eC(\eC(1)^2)$ is transcendental over $k$ for every $q$; with
Corollary~\ref{cor:C.1}, both members of Dion's disjunction recalled
above are transcendental for every $q$.

We have not found Theorem~\ref{thm:T} in the literature.

\subsection{The method}
\label{sec:1.11}

Frobenius multiplies size by a fixed power $Q$ of $q$ at each step, while
the algebraic cost of one step grows more slowly.  Read backward along the
orbit $\theta,\theta^{1/Q},\theta^{1/Q^2},\dots$ of the leg, fix a
finitely generated coefficient field $E\supseteq k$. A nonzero
polynomial over $E$ of degree less than $Q^N/d_E$ cannot vanish at
$\theta^{1/Q^N}$, with $d_E$ as in Lemma~\ref{lem:3.2}. In the valued
form, the coefficients lie in the finite extension $M$ of the Gauss
field specified in Lemma~\ref{lem:3.3}. Under its bounds
$E_0D_t<Q^N$ and $L_0(D_z+1)\le Q^N$, the value at
$(\theta^{1/Q^N},b^{1/Q^N})$ has absolute value between the Gauss norm
and $|\theta|^{D_t/Q^N}$ times that norm.  A relation among special values at
the leg, transported along the orbit by the equation $g^{(1)}=\Phi g$, thus
becomes an approximate relation among the \emph{functions} at the Gauss
point.  Exceptionally small values at a transcendental point are not ruled
out by a Liouville inequality; instead they are organized into an
algebraic set, the approximate locus, on which every nonzero restriction is
moderate.  Read forward, the same fact says that a local contact is
multiplied by $q^l$ on the $l$-th Frobenius row while global height stays
flat, so that bounded additive data either are in general position, with a
quantitative gain, or satisfy an additive relation of bounded degree.  In
both directions, exact invariance under Frobenius is an additive condition,
and additive conditions are linear algebra over the skew field of the
Frobenius operator.

The lifting step of the backward direction uses no height and no Liouville
estimate at the transcendental point.  The proof of
Theorem~\ref{thm:K} does use heights of auxiliary algebraic data.

The proofs of Theorems~\ref{thm:D}--\ref{thm:H} and~\ref{thm:J}
have a functional half and a numerical half.  For $z\in\Ci$ let
$f_z(t)=\sum_{m\ge0}e_\phi(z/\theta^{m+1})t^m$ be the Anderson generating
function \cite[(3.4.1)]{CP12}.  Its Taylor coefficients at $t=0$ form a compatible
system of $T$-power division points of $e_\phi(z)$, so the Galois group of a
finitely generated field containing the data acts on them through the $T$-adic
Tate module and the Kummer cocycle of $e_\phi(z)$.  The open image theorem of
Pink \cite{Pin97} gives the linear part, and a Kummer argument at the prime
$T$ over finitely generated fields, with a Northcott finiteness statement in
place of heights over global fields, gives the translations; no continuity of
the Galois action for the $\infty$-adic topology is used.  The result
(Theorem~\ref{thm:12.4}) is that the twisted generating functions
$f_z^{(1)},\dots,f_z^{(r)}$ of arbitrary arguments $z_1,\dots,z_b$ have
transcendence degree $r\dim_{E_\phi}\sum_iE_\phi z_i$ over $\Ci(t)$.  The
numerical half is the Frobenius incidence formula, Theorem~A,
applied to the Frobenius system satisfied by $f_z^{(1)},\dots,f_z^{(r)}$ with
the marking $t=\theta$; the shift by one twist makes the system regular along
the backward orbit $\theta^{1/q^N}$, $N\ge0$.  The input specific to positive
characteristic is the genericity of this backward orbit
(Section~\ref{sec:3.1}).
For families the linear part is replaced
by the Zariski closure of the joint image, computed through a descent lemma for
rational Frobenius systems over finitely generated fields
(Lemma~\ref{lem:15.5}), and for the modular function the Galois action
is on the comparison matrices of a moving family of rank-two modules.

The proof of Theorem~\ref{thm:I} is a specialization argument for Frobenius difference systems,
modelled on the criterion of Anderson, Brownawell and Papanikolas
\cite[Theorem~3.1.1]{ABP04}, but with transcendental and moving
coefficients.
We attach to
$z$ a system of five Anderson generating functions in a comparison variable
$t$: the four entries of the rank-two period matrix of $\phi^{(z)}$ and one
Carlitz column for $\eC(\pit z)$, all in the spirit of Pellarin's vectorial
modular forms \cite{Pel14}.  The values of these functions at $t=\theta$ are
$\pit$, $z$, $u(z)$, $E(z)$, $g(z)$, $h(z)$ up to an explicit dictionary
(Section~\ref{sec:16}).  Their transcendence degree over $\Ci(t)$ is five
when $\phi^{(z)}$ has no complex multiplication and three when it does; this
is computed from the open image theorem of Pink and R\"utsche \cite{PR09}
and a Kummer argument (Section~\ref{sec:19}).  To transfer the functional
count to the values we replace the possibly transcendental coefficients by
algebraic ones at doubly exponential scales, transport relations along the
Frobenius orbit $\theta\mapsto\theta^{1/q^N}$, and use that at points
algebraic over $\ki$ the relevant polynomials cannot cancel at
$\theta^{1/q^N}$ (Section~\ref{sec:20}).  The approximating algebraic
models may have complex multiplication even when $\phi^{(z)}$ has none; this
case is excluded by producing actual nearby CM points that are zeros of a
fixed analytic relation (Section~\ref{sec:21}).

The specialization step rests on the backward Frobenius principle of
Section~\ref{sec:3}, where it is developed for general
Frobenius difference systems.  Two of its facts are used here: a polynomial
of degree small compared with $q^N$ does not cancel at the point
$\theta^{1/q^N}$ of the backward Frobenius orbit of $\theta$ over a field
of bounded ramification (Lemma~\ref{lem:3.3}), which is the step that
ends the proof of Lemma~\ref{lem:20.5}; and the contraction inequality
(Lemma~\ref{lem:3.5}), that a number $\alpha\ge0$ with
$\alpha\le K\alpha^Q$, $K>0$, $Q>1$, is either $0$ or at least $K^{-1/(Q-1)}$,
which Lemma~\ref{lem:20.4} applies to the values of a Frobenius-stable
space of approximate relations.  Theorem~\ref{thm:I}(i) also follows by applying the inequality~\eqref{eq:4.4} of
Theorem~A to the system of
Section~\ref{sec:21.1}; the proof of Theorem~A is in
Appendix~\ref{sec:B}, and the hypotheses are checked
at the end of Section~\ref{sec:21.5}.  Section~\ref{sec:6}
applies that inequality to Anderson generating functions of the Carlitz
module.  Section~\ref{sec:20} gives a self-contained proof of the case used
here, with transcendental and moving coefficients, together with the
assertions (a)--(c) of Proposition~\ref{prop:20.1} for the replacement
tuples, which Section~\ref{sec:21} needs in addition
to~\eqref{eq:20.1}.

The proofs in Sections~\ref{sec:7}--\ref{sec:9} are elementary;
they use no incidence formula.

\emph{The tower (Section~\ref{sec:7}).}  Write $y=\eC(\eC(1))$ and suppose
that $y$ is algebraic over $k$ of degree $b$.  For each large integer $n$ we
construct a polynomial $P\in A[T]$, written in the Newton basis as
$P=\sum_{r\le d}c_rK_r$ with $K_r(T)=\prod_{i<r}(T-\theta^{q^i})$, and an
element $X_n\in k$, such that
\[
  Z_n=\sum_{r\le d}c_r\,y^{q^r}-X_n\in k(y)
\]
is nonzero and very small at the infinite place, while its denominators and
the sizes of its coefficients are controlled.  With $N=nq^n$, the valuation of
$Z_n$ is at least about $(1-\lambda)q^{G+1}N$, where $G$ and $\lambda$ are
parameters, whereas a norm argument bounds it above by about $bN$.  Choosing
$q^{G+1}>4(b+1)$ gives the contradiction.  Three features of the construction
make the estimates work.

\emph{An aligned identity} (Proposition~\ref{prop:7.9}).  Expanding the
composition gives $y=\sum_hu_h$ with explicit $u_h\in k$.  For
$P=\sum_rc_rK_r$, the $r$-th Frobenius twist of $y$ acts on the inner index $s$
of this double series as multiplication by $K_r(\theta^{q^s})$, so that
$\sum_rc_ry^{q^r}=\sum_h\Phi_P(\theta^{q^h})/D_h$ with
$\Phi_P(\theta^{q^h})=\sum_{s\le h}P(\theta^{q^s})K_s(\theta^{q^h})/D_s\in A$.
If the $r$-th twist is truncated at level $n-r$, one obtains exactly the
levels $h\le n$.  Hence $X_n$ has denominator $D_n$, of degree $N$, however
large the degree of $P$ is; this is what allows $P$ to depend on $n$.

\emph{A filter} (Section~\ref{sec:7.5}).  We take $P=F\cdot B$, where $F$
vanishes at the nodes $\theta^{q^s}$ for $L\le s\le H$, with $L=\lfloor\lambda
n\rfloor$ and $H=n+J$.  The factor $K_s(\theta^{q^h})/D_s$ has degree
$s(q^h-q^s)$, which can be as large as $(h-O(\log h))q^h$ when $s$ is close to
$h$.  After the filter only the nodes $s<L$ contribute at the levels $h\le H$,
and each of them costs at most $Lq^h$; the nodes $s>H$ are paid for by the
size of $D_s$.

\emph{Cofactors and a unique leading term} (Proposition~\ref{prop:7.14}).
The $G+1$ coefficients of $B$ are the cofactors of the last row of a
$(G+1)\times(G+1)$ matrix $M$.  This makes the levels $n+1,\dots,n+G$ vanish
exactly and makes the level $n+G+1$ equal to $\det M$.  In the Cauchy--Binet
expansion of $\det M$ a single term has strictly the highest degree, so
$\det M\ne0$.  This gives an \emph{upper} bound for the valuation of the first
surviving term, and the tail estimates of Section~\ref{sec:7.8} show that no
later term can cancel it.

The integrality of $X_n$ (Corollary~\ref{cor:7.11}), which comes from the
arithmetic of the Carlitz factorials, is what makes the final norm argument
possible.

\emph{The criterion (Section~\ref{sec:8.2}).}  The proof of Theorem~\ref{thm:T}
follows Section~\ref{sec:7} step by step.  It starts from the identity
$\sum_rc_r\eC(\varpi)^{q^r}=\sum_sP(\theta^{q^s})\varpi^{q^s}/D_s$, valid for every
$\varpi\in\Ci$ (Lemma~\ref{lem:7.7}).  Inserting the expansion of $\varpi$ and grouping
by levels gives the analogue of the aligned identity for every factorial
series.  The numerators $\omega_h$ now enter every estimate.  Hypothesis (R)
gives the Cauchy--Binet expansion a unique term of smallest valuation; its error
terms are of size $O(q^n)$, against gaps of size $q^{n+1}$.  Hypothesis (G)
keeps all heights, at every embedding, within $O(q^n)$ of those of
Section~\ref{sec:7}.  Hypotheses (Fld) and (I) put the auxiliary element in
a fixed finite extension of $k$, with a denominator of degree $\ell N+O(q^n)$.
Since $\deg D_n=nq^n$, every cost of size $O(q^n)$ is negligible: the factor $n$
is what allows algebraic numerators.

\emph{The space $k+k\,\eC(1)$ (Section~\ref{sec:9}).}  The auxiliary
polynomial $P$ of Section~\ref{sec:7} gives, through the same identity, an
approximation of $\sum_rc_r\eC(z)^{q^r}$ for every algebraic $z$ at once, with
an error much smaller than $Z_n$.  A relation $y=\eC(z)+\xi$ with $z\in k$ and
$\xi$ algebraic then produces an element of a fixed finite extension of $k$
that is either zero, which contradicts the upper bound for $v(Z_n)$, or nonzero
and too small for its norm.  This proof uses Section~\ref{sec:7} only.
Theorem~\ref{thm:9.2} also follows from Corollary~\ref{cor:8.5}
(Remark~\ref{rem:9.5}).

\subsection{Credits}
\label{sec:1.12}

The comparisons with earlier work are given above, next to each group of
results, and in the sections where the results are proved.  Besides the
earlier cases recorded there (for Theorem~\ref{thm:C}, those of Wade, Yu,
Thiery, Papanikolas and Denis; for Theorems~A and~B with algebraic data, those
of Papanikolas and of Matsuzuki; for Theorems~\ref{thm:D} and~\ref{thm:E} at logarithms of
algebraic points, that of Chang and Papanikolas; for
Theorem~\ref{thm:D}\textup{(ii)} at algebraic arguments, those of Yu and,
when $s=r$, of Thiery), we note the following
statements that are not new, or not new in every case.
Proposition~\ref{prop:O.1} is a reformulation of
\cite[Theorem~3.1.1]{ABP04}, and Proposition~\ref{prop:O.2} is the
function-field form of the obstruction recalled in
Section~\ref{sec:1.1} (Section~\ref{sec:1.9}).  The case
$(u_1,u_2)=(1,\pit)$ of Theorem~\ref{thm:C}, and the case of inputs
$\pit,\alpha_1,\dots,\alpha_t$ with $\alpha_i\in\kbar$, are Todorov's
\cite[v2, Theorems~3 and~4]{Tod26}
(Section~\ref{sec:1.4}).  Corollary~\ref{cor:8.4} is Wade's
theorem \cite{Wad41}, included to show that Theorem~\ref{thm:T} recovers
it.  The statement $\pit\notin k+k\,\eC(1)$, which
Theorem~\ref{thm:9.2} contains, follows from the results of Denis and
Todorov recalled in Section~\ref{sec:1.4}
(Section~\ref{sec:9}).  In Corollary~\ref{cor:I.1}, the
algebraic independence of $\pit$ and $h(\zeta)$ follows from the results
recalled after it.  In Theorem~\ref{thm:K}, the case of algebraic
exponential images is covered by the claim of Adam and Denis
\cite[Th\'eor\`eme~2, p.~2]{AD25} (Section~\ref{sec:1.7}).
In Theorem~\ref{thm:H}, the period degree
$\trdeg_{\kbar}\cP=1+\sum_i(r_i^2-1)$ for families satisfying
\cite[\S6.1, Hypothesis~6.1]{MN26} is \cite[Theorem~6.3]{MN26}
(Section~\ref{sec:1.5}).
Theorem~\ref{thm:D}(i) recovers the period degree of Chang and
Papanikolas \cite[Theorem~1.2.2]{CP12} (Section~\ref{sec:1.5}).

\subsection{Organization}
\label{sec:1.13}

Section~\ref{sec:2} fixes the conventions and states the
results of other authors used in several parts.  Part~I
(Sections~\ref{sec:3}--\ref{sec:5}) sets out the method
and proves Theorems~A and~B, with the long proofs in
Appendices~\ref{sec:A} and~\ref{sec:B}.  Part~II
(Sections~\ref{sec:6}--\ref{sec:9}) treats the Carlitz module
at the infinite place: it proves Theorem~\ref{thm:C} and
Corollaries~\ref{cor:C.1} and~\ref{cor:C.2}, with the Kummer input
proved in Appendix~\ref{sec:C}, and then
Theorem~\ref{thm:T} and the results on the tower and on
$k+k\,\eC(1)$, by proofs that use no incidence formula.  Part~III
(Sections~\ref{sec:10}--\ref{sec:15}) proves
Theorems~\ref{thm:D}--\ref{thm:H}.  Part~IV
(Sections~\ref{sec:16}--\ref{sec:22}) proves
Theorem~\ref{thm:I}, Corollary~\ref{cor:I.1} and
Theorem~\ref{thm:J}.  Part~V
(Sections~\ref{sec:23}--\ref{sec:26}) treats the finite places
and proves Theorems~\ref{thm:K}, \ref{thm:L}, \ref{thm:M}
and~\ref{thm:N}, with the proofs of Theorems~\ref{thm:K}
and~\ref{thm:N} in Appendices~\ref{sec:D}
and~\ref{sec:E}.  Part~VI
(Sections~\ref{sec:27}--\ref{sec:35}) treats formal
periods and proves Theorems~\ref{thm:O}--\ref{thm:R},
Propositions~\ref{prop:O.1} and~\ref{prop:O.2} and
Corollary~\ref{cor:P.1}.  Part~VII (Section~\ref{sec:36}) proves
Theorem~\ref{thm:S}, with Appendices~\ref{sec:F}
and~\ref{sec:G}.

\subsection{Sources of this paper}
\label{sec:1.14}
This paper collects, in revised form, results of four earlier preprints of
the author: \cite{Bak26a} (Version~2), \cite{Bak26b} (Version~2),
\cite{Bak26c} (Version~1.1) and \cite{Bak26d} (Version~2).  Where a result is
taken from them, the proof given here is a revised version of the proof given
there.
Sections~\ref{sec:6.5} and~\ref{sec:6.6} and
Sections~\ref{sec:7}--\ref{sec:9}, among them
Corollary~\ref{cor:C.2} and Theorem~\ref{thm:T}, contain results that
do not appear in these preprints.
Theorem~\ref{thm:S} and Theorem~\ref{thm:36.3} are stated here without
the hypotheses under which Version~2 of \cite{Bak26a} states the
corresponding theorems (the Chebotarev, additive-subgroup and completion
hypotheses for the first, the Chebotarev hypothesis for the second); their proofs in Appendices~\ref{sec:F}
and~\ref{sec:G} use, in their place, published results cited there.

\subsection*{Versions}
Version~1.1 corrects the proof of Lemma~\ref{lem:25.4}; the statement
of the lemma is unchanged, and no statement of Version~1 changes.  Version~1
rescaled a linear map intertwining two semilinear maps, which need not
preserve the intertwining relation; the proof now shows that such a map, if
nonzero, already has norm~$1$ on an integral basis.  The numbering is that of
Version~1, which appeared on December~22, 2026
(DOI \href{https://doi.org/10.5281/zenodo.25554353}{10.5281/zenodo.25554353}).

\section{Conventions and results used}
\label{sec:2}

This section fixes the notation used throughout the paper and states the
results of other authors on which several parts rely.  Notation used in a
single part is introduced in that part.  Letters that some parts use in a
second, local sense are listed in Section~\ref{sec:2.9}.

\subsection{Fields, places and absolute values}
\label{sec:2.1}

Let $q$ be a power of a prime $p$, let $\Fq$ be the field with $q$ elements,
and let $\Fbar$ be an algebraic closure of $\Fq$.  Let $k=\Fq(\theta)$, with
$\theta$ transcendental over $\Fq$, let $\ki=\Fq((1/\theta))$, and let $\Ci$
be the completion of an algebraic closure of $\ki$.  We write $\kbar$ for the
algebraic closure of $k$ in $\Ci$.

We write $A=\Fq[\theta]$, except in Section~\ref{sec:2.4} and
in Sections~\ref{sec:10}--\ref{sec:15}
and~\ref{sec:22}, where, as is usual for Drinfeld modules,
$A=\Fq[T]$; there an element $a\in\Fq[T]$ is related to $k$ by the
characteristic map $T\mapsto\theta$, $a\mapsto a(\theta)$.
Section~\ref{sec:10.1} also identifies $\Fq[T]$ with
$\Fq[t]\subset\Fq[[t]]$ by $T\mapsto t$, for Tate modules; this is different
from the characteristic map.

Absolute values on $\Ci$ are normalized by $|\theta|=q$, and we write
$\vth:=|\theta|$.

A finite place $v$ of $k$ is given by a monic irreducible $P\in\Fq[\theta]$;
we write $\deg v=\deg P$ and normalize its valuation by $v(P)=1$.
Section~\ref{sec:23} writes $d$ for $\deg v$ and $|x|=\exp(-v(x))$.
The letter $w$ denotes an arbitrary place of $k$, the infinite place
$\infty$ or a finite place.  For a place $w$, $k_w$ is the completion of $k$
at $w$ (so $\ki=\Fq((1/\theta))$), $\Cw$ is the completion of an algebraic closure
of $k_w$, with the valuation extended, and $\kbar$ also denotes the algebraic
closure of $k$ in $\Cw$; for finite $v$ we write $\Cv$.  Where two places
occur together, $k$-embeddings of $\kbar$ into both completions are fixed, as
in the proof of Theorem~\ref{thm:24.3}.

Throughout, $t$ is a new variable, the \emph{comparison variable}.  For a power
series or Laurent series $f=\sum_ia_it^i$ with coefficients in $\Ci$ and an
integer $j$ we write $f^{(j)}=\sum_ia_i^{q^j}t^i$ (the coefficient twist; it
is defined for negative $j$ because $\Ci$ is perfect), and we apply it to
matrices entry by entry.  The same definition is used with coefficients in
$\Cw$.

For a complete non-archimedean field $\cA$ and variables
$t,z=(z_1,\dots,z_a)$, the Gauss norm of $\sum c_{\alpha\beta}t^\alpha
z^\beta$ is $\max|c_{\alpha\beta}|$; it is multiplicative
\cite[5.1.2, Proposition~1]{BGR84}.  The coefficient twist raises
coefficients to the $q$-th power and fixes $t$ and $z$, so it multiplies the
logarithm of the Gauss norm by $q$.  On tuples we use the maximum norm.  For a
place $w$, $\cG_w$ denotes the completion of $\Cw(t)$ for the Gauss norm
(Sections~\ref{sec:24} and~\ref{sec:27.1}, where it is
written $\cG$ when the place is fixed); Section~\ref{sec:5}
uses the analogous completion of $\Cw(C)$ for a curve $C$.  We write
$\Tate=\Ci\langle t\rangle$ for the Tate algebra of power series converging
on the closed unit disc and $\LL=\Frac\Tate$; the relation of $\LL$ with
$\Ci((t))$ and with $\cG_\infty$ is recorded in
Section~\ref{sec:10.1}.

\subsection{Twists, Frobenius and loci}
\label{sec:2.2}

\emph{The letter $\sigma$.}  The letter $\sigma$ denotes a coefficient twist,
fixing the comparison variable; its direction is stated where it is used.  In
Sections~\ref{sec:10}--\ref{sec:15},
\ref{sec:16}--\ref{sec:22} and~\ref{sec:24},
$\sigma f=f^{(1)}$.  In Lemma~\ref{lem:3.6}, $\sigma f=f^{(-1)}$; in
Lemma~\ref{lem:3.8} and in Section~\ref{sec:4}, $\sigma$ raises
coefficients to the $q$-th (there the $Q$-th) power; in
Appendix~\ref{sec:E}, $\sigma f=f^{(-1)}$, and the Anderson--Thakur
system is written $\sigma F=\mathsf A F$, that is $F^{(-1)}=\mathsf A F$.
Section~\ref{sec:2.5} follows Papanikolas, for whom $\sigma$ is
$f\mapsto f^{(-1)}$.  The letter also has other, local meanings in some
proofs, and in Sections~\ref{sec:7}--\ref{sec:9} it denotes an
embedding of a finite extension of $k$ into $\Ci$
(Section~\ref{sec:7.1}).

\emph{Twisted polynomials.}  For a field $L$ of characteristic $p$,
$L\{\tau\}$ is the ring of $\Fq$-linear polynomials $\sum c_i\tau^i$,
$\tau c=c^q\tau$, acting on $L$ by $\tau(x)=x^q$; its degree is the
$\tau$-degree.  For a vector or matrix $Z$ and an integer $R$, $Z^{[R]}$
denotes the entrywise $R$-th power.  In this sense $\tau$ is used for
Drinfeld modules (Section~\ref{sec:2.4},
Sections~\ref{sec:10}--\ref{sec:22} and
Section~\ref{sec:25}).  In
Sections~\ref{sec:27}--\ref{sec:35}, $\tau$ is instead
the coefficient twist on $\Cw(t)$ (Section~\ref{sec:27.1}), and in
Section~\ref{sec:36} and Appendices~\ref{sec:F}
and~\ref{sec:G} $\tau$ acts by $\tau u=u^p\tau$.

\emph{Frobenius orbits.}  For an element $a$ of a perfect field of
characteristic $p$ and a power $Q$ of $q$, the \emph{backward orbit} of $a$
is $a_N=a^{1/Q^N}$, $N\ge0$.  When $a=\theta$ we call it the backward orbit
of the leg.  For $a=\theta$ and $Q=q$ we write $a_i=\theta^{1/q^i}$
$(i\ge0)$, as in Section~\ref{sec:27.1}; these points are
pairwise distinct, because $\theta$ is transcendental over $\Fq$.

\emph{Loci and degrees.}  For a field $L$ containing a finite field
$\mathbb{F}$ and a tuple $\xi\in L^N$, the \emph{locus} of $\xi$ over
$\mathbb{F}$ is the smallest closed subset of $\Aff^N_{\mathbb{F}}$
containing $\xi$; it is $\mathbb{F}$-irreducible, and its dimension is
$\trdeg_{\mathbb{F}}\mathbb{F}(\xi)$.  The degree of a closed set is the sum
of the degrees of its geometric components; the degree of a polynomial is its
total degree.  Sections~\ref{sec:10}--\ref{sec:15}
and~\ref{sec:22} write $\Loc_B(\xi)$ for the locus of $\xi$ over a
field $B$.

\subsection{The Carlitz module}
\label{sec:2.3}

The Carlitz factorials are $D_0=1$ and $D_h=(\theta^{q^h}-\theta)D_{h-1}^{\,q}$;
for $h\ge1$ we write $[h]=\theta^{q^h}-\theta$, so that
$D_h=[h]\,D_{h-1}^{\,q}$.  The Carlitz exponential is
\[
  \eC(z)=\sum_{h\ge0}\frac{z^{q^h}}{D_h}\qquad(z\in\Ci).
\]
It is entire, $\Fq$-linear, and its kernel is $A\pit$, where $\pit$ is the
Carlitz period \cite{Car35}; see \cite{Gos96,Tha04}.  We fix such a generator
$\pit$ of the kernel, so that $\Lambda_C=A\pit$; the generators are the
$c\pit$ with $c\in\Fq^\times$.  Section~\ref{sec:7.1.4} writes $\pit$
by a product formula, which for each choice of the $(q-1)$-st root in it gives
a generator \cite[\S\S1.2.1 and~3.3.4]{Pap08} (the choices differ by factors
in $\mu_{q-1}=\Fq^\times$); the root is chosen so that the
product is the fixed $\pit$.
The Anderson generating function $f_u$ of $u\in\Ci$, Frobenius systems and
the leg $t=\theta$ are as in Section~\ref{sec:1.2}; for the Carlitz
module, $f_u$ is the function $f_z$, $z=u$, of
Section~\ref{sec:10.3}.

The Carlitz module is $C_\theta(X)=\theta X+X^q$, extended to an
$\Fq$-algebra map $a\mapsto C_a$ from $A$ to $\Fq$-linear polynomials.
Explicitly, for $a\in A$, $C_a\in A[X]$ is the $\Fq$-linear polynomial
determined by $C_\theta(X)=\theta X+X^q$, by
$C_{\theta^j}=C_\theta\circ\dots\circ C_\theta$ ($j$ factors, $C_1=X$) and by
$\Fq$-linearity in $a$ \cite{Car35}.  For $a\ne0$, $C_a$ has degree
$q^{\deg a}$ in $X$, so it is not constant, and it has no constant term.  A
row $a\in A^n$ acts by $[a]x=\sum_iC_{a_i}(x_i)$.  The formal Carlitz
logarithm is $\log_C(X)=\sum_{j\ge0}l_jX^{q^j}$ with $l_0=1$ and
$l_j=l_{j-1}/(\theta-\theta^{q^j})$.  At a finite place $v$ the same series
define the $v$-adic exponential $e_{C,v}$ and logarithm $\log_{C,v}$, whose
domains of convergence are given in Lemma~\ref{lem:23.1}.

The functional equation of $\eC$, the identity $\eC(az)=C_a(\eC(z))$ and the
$k$-vector space of the $u\in\Ci$ with $\eC(u)\in\kbar$ are treated in
Section~\ref{sec:7.1.4}
(Lemma~\ref{lem:7.6}).

\subsection{Drinfeld modules}
\label{sec:2.4}

In this subsection, as in Sections~\ref{sec:10}--\ref{sec:15}
and~\ref{sec:22}, $A=\Fq[T]$, and $\tau$ is the $q$-th power map.  A
Drinfeld $A$-module $\phi$ of rank $r\ge1$ over $\kbar$, with characteristic
map $T\mapsto\theta$, is given by
\[
  \phi_T=\theta+\kappa_1\tau+\dots+\kappa_r\tau^r,\qquad
  \kappa_1,\dots,\kappa_r\in\kbar,\quad \kappa_r\ne0 .
\]
Its exponential $e_\phi$ is an entire $\Fq$-linear function with
$e_\phi(\theta z)=\phi_T(e_\phi(z))$ and $e_\phi'=1$, and its kernel
$\Lambda_\phi$ is a discrete $A$-lattice of rank $r$ in $\Ci$
\cite[(2.1)--(2.6)]{Gek88}.  An endomorphism $b$ of $\phi$ acts on $\Ci$
through its differential $db$, the constant coefficient of the additive
polynomial $b$; we write
\[
  E_\phi=\Frac\bigl(d\End_{\kbar}(\phi)\bigr)\subset\kbar,\qquad
  s_\phi=[E_\phi:k],\qquad h_\phi=r/s_\phi .
\]
For $1\le j<r$ the function
\[
  F_{\phi,j}(z)=\sum_{m\ge0}\theta^m e_\phi\bigl(z/\theta^{m+1}\bigr)^{q^j}
\]
is the entire quasi-periodic function of the biderivation $T\mapsto\tau^j$:
it is $\Fq$-linear, has no linear term, and satisfies
$F_{\phi,j}(\theta z)-\theta F_{\phi,j}(z)=e_\phi(z)^{q^j}$
\cite[(2.1)--(2.2), Remark~2.7(iii) and Example~2.8]{Gek89},
\cite[\S3, p.~243]{Yu90}.
Let
\[
 \cP_\phi=\kbar(\Lambda_\phi)
   \bigl(F_{\phi,j}(\lambda):\lambda\in\Lambda_\phi,\ 1\le j<r\bigr)
\]
be the field of periods and quasi-periods.  For $u=(u_1,\dots,u_n)\in\Ci^n$
put
\[
  \ell_\phi(u)=\dim_{E_\phi}\sum_iE_\phi u_i,\qquad
  d_\phi(u)=\dim_{E_\phi}\frac{k\Lambda_\phi+\sum_iE_\phi u_i}{k\Lambda_\phi}.
\]
Here $k\Lambda_\phi$ is the $k$-vector space spanned by the periods; it is an
$E_\phi$-vector space of dimension $h_\phi$.  Throughout, a list of
quasi-periods or quasi-logarithms indexed by $1\le j<r$ is appended to the
other generators.  For $r=1$ this list is empty, and for the Carlitz module
$\Lambda_C=A\pit$ (Section~\ref{sec:2.3}).
Sections~\ref{sec:10}--\ref{sec:15}
and~\ref{sec:22} write $s=s_\phi$ and $h=h_\phi$.

The next paragraph applies to a Drinfeld module
$\phi_T=\theta+\kappa_1\tau+\dots+\kappa_r\tau^r$, $\kappa_r\ne0$, with
coefficients in any subfield of $\Ci$ containing $\theta$.
A point $x$ of a Drinfeld module $\phi$ is \emph{torsion} if $\phi_a(x)=0$
for some $0\ne a\in A$.  Because the coefficient of $\tau^0$ in $\phi_T$ is
$\theta\ne0$, every $\phi_a$ with $a\ne0$ is a separable polynomial, and
$x$ is non-torsion if and only if $x,\phi_T(x),\phi_{T^2}(x),\dots$ are
linearly independent over $\Fq$.  Since the coefficients of an additive
polynomial of $\tau$-degree $\ell$ vanishing on an $\Fq$-space of dimension
greater than $\ell$ are all zero, such a polynomial vanishing on more than
$\ell$ linearly independent elements is zero; we use this repeatedly.

Sections~\ref{sec:16}--\ref{sec:21} take $A=\Fq[\theta]$ and
write $\phi_\theta$ for $\phi_T$.  Section~\ref{sec:25} works with
Drinfeld modules over $\Cv$ and declares its notation there.  We write
$\Omega=\Ci\setminus\ki$ for the Drinfeld upper half-plane; the functions $u$, $E$, $g$, $\Delta$, $h$ and $j$ on $\Omega$ of
Sections~\ref{sec:16}--\ref{sec:21} are defined in
Section~\ref{sec:16}, for the lattice $\pit(A+Az)$; in
Section~\ref{sec:22}, $g$ and $\Delta$ are the coefficients of the
Drinfeld module of $A+Az$, which differ from these by the factors
$\pit^{\,q-1}$ and $\pit^{\,q^2-1}$, and $j=g^{q+1}/\Delta$ is the same function.

\subsection{\texorpdfstring{$t$}{t}-motives and the theorems of Anderson, Brownawell and Papanikolas}
\label{sec:2.5}

In this subsection $w=\infty$, and we follow \cite{ABP04,Pap08}.  We use two
rings of entire functions.  Let $\EE$ be the ring of power series
$\sum_ia_it^i$ with $a_i\in\kbar$, $\lim_i|a_i|^{1/i}=0$ and
$[\ki(a_0,a_1,\dots):\ki]<\infty$ \cite[\S2.4]{ABP04}, as in
Section~\ref{sec:31}.  Let $\EE^{\mathrm{ent}}$ be the ring of
\emph{entire power series} of \cite[\S2.2.3]{Pap08}: the
$\sum_ia_it^i\in\Ci[[t]]$ with $\lim_i|a_i|^{1/i}=0$ and
$[\ki(a_0,a_1,\dots):\ki]<\infty$.  Then $\EE\subseteq\EE^{\mathrm{ent}}\subseteq\Tate$.

\emph{Conventions of Papanikolas.}  In this subsection, as in \cite{Pap08},
$\sigma$ is the automorphism $f\mapsto f^{(-1)}$, and
$\kbar(t)[\sigma,\sigma^{-1}]$ is the ring of Laurent polynomials in $\sigma$
with coefficients in $\kbar(t)$ subject to $\sigma f=f^{(-1)}\sigma$
\cite[\S3.1.1]{Pap08}.  A \emph{pre-$t$-motive} is a left
$\kbar(t)[\sigma,\sigma^{-1}]$-module of finite dimension over $\kbar(t)$
\cite[\S3.2.1]{Pap08}.  If the column $\mathbf m$ of the entries of a
$\kbar(t)$-basis of a pre-$t$-motive $M$ is given, there is a unique
$\Phi\in\GL_r(\kbar(t))$ with $\sigma\mathbf m=\Phi\mathbf m$; we say that
$\Phi$ \emph{represents multiplication by $\sigma$} on $M$
\cite[\S3.2.3]{Pap08}.  Put $M^\dagger=\LL\otimes_{\kbar(t)}M$, with
$\sigma(f\otimes m)=f^{(-1)}\otimes\sigma m$, and let $M^B$ be the
$\Fq(t)$-vector space of the $\mu\in M^\dagger$ with $\sigma\mu=\mu$; the
pre-$t$-motive $M$ is \emph{rigid analytically trivial} if the natural map
$\LL\otimes_{\Fq(t)}M^B\to M^\dagger$ is an isomorphism \cite[\S3.3.1]{Pap08}.
This holds if and only if there is $\Psi\in\GL_r(\LL)$ with
$\Psi^{(-1)}=\Phi\Psi$, a \emph{rigid analytic trivialization} of $\Phi$
\cite[Proposition~3.3.9(a)]{Pap08}.  The rigid analytically trivial
pre-$t$-motives form a neutral Tannakian category $\mathcal R$ over $\Fq(t)$
with fibre functor $M\mapsto M^B$ \cite[Theorem~3.3.15]{Pap08}.

An \emph{Anderson $t$-motive} is a left module over the ring
$\kbar[t,\sigma]$ (with $ct=tc$, $\sigma t=t\sigma$ and $\sigma
c=c^{1/q}\sigma$ for $c\in\kbar$) that is free and finitely generated over
$\kbar[t]$ and over $\kbar[\sigma]$ and satisfies $(t-\theta)^nM\subseteq\sigma
M$ for all large $n$ \cite[\S\S1.1.2 and~3.4.1]{Pap08}.  The category
$\mathcal T$ of \emph{$t$-motives} is the strictly full Tannakian subcategory
of $\mathcal R$ generated by the pre-$t$-motives attached to rigid
analytically trivial Anderson $t$-motives \cite[\S3.4.10]{Pap08}.  For a
$t$-motive $M$, its \emph{Galois group} $\Gamma_M$ is the linear algebraic
group over $\Fq(t)$ of tensor automorphisms of the fibre functor
$N\mapsto N^B$ on the strictly full Tannakian subcategory $\mathcal T_M$ of
$\mathcal T$ generated by $M$, so that $\mathcal T_M$ is equivalent to
$\mathrm{Rep}(\Gamma_M,\Fq(t))$ \cite[\S\S3.5.1--3.5.2]{Pap08}.  For a rigid analytically trivial
pre-$t$-motive $M$, $\Gamma_M$ is defined in the same way from the strictly
full Tannakian subcategory of $\mathcal R$ generated by $M$; this is the
group in \cite[Remark~4.5.11]{Pap08} and in
Theorem~\ref{thm:24.3}.

\emph{The difference Galois group of a system} \cite[\S\S4.1--4.2]{Pap08}.
Let $F\subseteq K\subseteq L$ be fields with an automorphism $\sigma$ of $L$.
The triple $(F,K,L)$ is \emph{$\sigma$-admissible} if $\sigma$ restricts to
automorphisms of $F$ and $K$, the fixed fields satisfy
$F=F^\sigma=K^\sigma=L^\sigma$, and $L$ is separable over $K$.  The triple
$(\Fq(t),\kbar(t),\LL)$, with $\sigma(f)=f^{(-1)}$, is $\sigma$-admissible
\cite[\S4.1.1]{Pap08}.  For $\Phi\in\GL_r(K)$ and $\Psi\in\GL_r(L)$ with
$\sigma(\Psi)=\Phi\Psi$ put $\Sigma=K[\Psi,1/\det\Psi]\subseteq L$, let
$\Lambda$ be the fraction field of $\Sigma$, let $Z_\Psi=\operatorname{Spec}\Sigma$,
the smallest closed subscheme of $\GL_{r/K}$ with $\Psi\in Z_\Psi(L)$, and let
$\Gamma_\Psi$ be the smallest closed subscheme of $\GL_{r/F}$ with
$\Psi_1^{-1}\Psi_2\in\Gamma_\Psi(L\otimes_KL)$, where
$(\Psi_1)_{ij}=\Psi_{ij}\otimes1$ and $(\Psi_2)_{ij}=1\otimes\Psi_{ij}$
\cite[\S4.2.1]{Pap08}.

The following are the results of Anderson, Brownawell and Papanikolas used in
this paper.  In \cite{ABP04} the element $\theta$ is written $T$.

\begin{theorem}[{\cite[Theorem~3.1.1, pp.~245--246]{ABP04}}]
\label{thm:2.1}
Let $\Phi\in\Mat_{\ell\times\ell}(\kbar[t])$ be such that $\det\Phi$ is a
polynomial in $t$ vanishing, if at all, only at $t=\theta$, and let
$\psi\in\Mat_{\ell\times1}(\EE)$ satisfy $\psi^{(-1)}=\Phi\psi$.  Then for
every $\rho\in\Mat_{1\times\ell}(\kbar)$ with $\rho\,\psi(\theta)=0$ there is
$P\in\Mat_{1\times\ell}(\kbar[t])$ with $P(\theta)=\rho$ and $P\psi=0$.
\end{theorem}

\begin{proposition}[{\cite[Proposition~3.1.3, p.~247]{ABP04}}]
\label{prop:2.2}
Let $\Phi\in\Mat_{\ell\times\ell}(\kbar[t])$ with $\det\Phi(0)\ne0$, and let
$\psi\in\Mat_{\ell\times1}(\Tate)$ satisfy $\psi^{(-1)}=\Phi\psi$.  Then
$\psi\in\Mat_{\ell\times1}(\EE)$.
\end{proposition}

Theorem~\ref{thm:2.1} is also stated in \cite[Theorem~1.3.2,
p.~240]{ABP04}.  Theorem~\ref{thm:31.2} is the case
$\det\Phi=c(t-\theta)^s$, $c\in\kbar^\times$, of
Proposition~\ref{prop:2.2} and
Theorem~\ref{thm:2.1}: such a determinant vanishes at most at
$t=\theta$, and $\det\Phi(0)=c(-\theta)^s\ne0$.

\begin{theorem}[{\cite[Theorem~4.2.11, p.~26]{Pap08}}]
\label{thm:2.3}
Let $(F,K,L)$ be a $\sigma$-admissible triple for an automorphism $\sigma$ of
$L$, and let $\Phi\in\GL_r(K)$ and $\Psi\in\GL_r(L)$ satisfy
$\sigma(\Psi)=\Phi\Psi$.  Then $\Gamma_\Psi$ is a closed $F$-subgroup scheme
of $\GL_{r/F}$, and the closed $K$-subscheme $Z_\Psi$ of $\GL_{r/K}$ is stable
under right multiplication by $(\Gamma_\Psi)_K$ and is a
$(\Gamma_\Psi)_K$-torsor.
\end{theorem}

\begin{theorem}[{\cite[Theorem~4.3.1, p.~26]{Pap08}}]
\label{thm:2.4}
In the situation of Theorem~\ref{thm:2.3}, suppose that $K$ is
algebraically closed in $\Lambda$.  Then:
\begin{enumerate}[label=\textup{(\alph*)}]
\item the $K$-scheme $Z_\Psi$ is absolutely irreducible and is smooth over an
algebraic closure $\overline K$ of $K$;
\item the $F$-scheme $\Gamma_\Psi$ is absolutely irreducible and is smooth over
an algebraic closure $\overline F$ of $F$;
\item the dimension of $\Gamma_\Psi$ over $F$ equals $\trdeg_K\Lambda$.
\end{enumerate}
\end{theorem}

\begin{proposition}[{\cite[Proposition~4.3.3, p.~26]{Pap08}}]
\label{prop:2.5}
Let $(F,K,L)=(\Fq(t),\kbar(t),\LL)$, and let $\Phi\in\GL_r(\kbar(t))$ and
$\Psi\in\GL_r(\LL)$ satisfy $\Psi^{(-1)}=\Phi\Psi$.  Then $\kbar(t)$ is
algebraically closed in $\Lambda=\kbar(t)(\Psi)$.
\end{proposition}

\begin{theorem}[{\cite[Theorem~4.5.10 and Remark~4.5.11, p.~32]{Pap08}}]
\label{thm:2.6}
Let $M$ be a $t$-motive, let $\Phi\in\GL_r(\kbar(t))$ represent
multiplication by $\sigma$ on $M$, and let $\Psi\in\GL_r(\LL)$ be a rigid
analytic trivialization of $\Phi$.  Let $\Gamma_\Psi$ be formed for the triple
$(\Fq(t),\kbar(t),\LL)$.  Then the natural homomorphism
$\pi_M\colon\Gamma_\Psi\to\Gamma_M$ of \cite[\S4.5.5]{Pap08} is an
isomorphism over $\Fq(t)$; equivalently, the functor
$\xi_M$ of \cite[\S4.5.5]{Pap08} from the Tannakian subcategory generated by
$M$ to $\mathrm{Rep}(\Gamma_\Psi,\Fq(t))$ is an equivalence of Tannakian
categories.  The same holds if $M$ is a rigid analytically trivial
pre-$t$-motive.
\end{theorem}

\begin{theorem}[{\cite[Theorem~1.1.7, p.~3, restated as Theorem~5.2.2, p.~33]{Pap08}}]
\label{thm:2.7}
Let $M$ be a $t$-motive, and let $\Gamma_M$ be its Galois group.  Suppose that
$\Phi\in\GL_r(\kbar(t))\cap\Mat_r(\kbar[t])$ represents multiplication by
$\sigma$ on $M$ and that $\det\Phi=c(t-\theta)^s$, $c\in\kbar^\times$.  Let
$\Psi$ be a rigid analytic trivialization of $\Phi$ in
$\GL_r(\Tate)\cap\Mat_r(\EE^{\mathrm{ent}})$, and let $\kbar(\Psi(\theta))$
be the subfield of the algebraic closure of $\ki$ in $\Ci$ generated over
$\kbar$ by the entries of $\Psi(\theta)$.  Then
$\trdeg_{\kbar}\kbar(\Psi(\theta))=\dim\Gamma_M$.
\end{theorem}

\begin{remark}
\label{rem:2.8}
Let $M$ be a rigid analytically trivial pre-$t$-motive, let
$\Phi\in\GL_r(\kbar(t))$ represent multiplication by $\sigma$ on $M$, and let
$\Psi\in\GL_r(\LL)$ be a rigid analytic trivialization of $\Phi$.  For the
triple $(\Fq(t),\kbar(t),\LL)$, which is $\sigma$-admissible
\cite[\S4.1.1]{Pap08}, one has $\Sigma=\kbar(t)[\Psi,1/\det\Psi]$ and
$\Lambda=\kbar(t)(\Psi)$.  By Proposition~\ref{prop:2.5},
Theorem~\ref{thm:2.4}(c) applies, and with
Theorem~\ref{thm:2.6} it gives
\[
  \dim\Gamma_M=\dim\Gamma_\Psi=\trdeg_{\kbar(t)}\kbar(t)(\Psi).
\]
This is the form in which the proof of Theorem~\ref{thm:24.3} uses
these results.
\end{remark}

\emph{Conventions in the parts.}  Section~\ref{sec:24} uses the
same dual convention $\Psi^{(-1)}=\Phi\Psi$, with $\sigma f=f^{(1)}$, and
writes $\Theta=(\sigma\Phi)^{-1}$, so that $\sigma\Psi=\Theta\Psi$.
Section~\ref{sec:31} works with the matrices $\Phi$ of
Definition~\ref{def:31.1} and the regular Frobenius module
$B_\Phi=\tau(\Phi)$, with $\tau$ the coefficient twist of
Section~\ref{sec:27.1}.  We call $\Psi(\theta)$ a \emph{period
matrix} of $M$ in the situation of Theorem~\ref{thm:2.7}.  The
other periods of the paper are the elements of $\Lambda_\phi$ and the
quasi-periods $F_{\phi,j}(\lambda)$ (Section~\ref{sec:2.4}),
the formal periods and their values $\per_w$
(Sections~\ref{sec:28} and~\ref{sec:29}), and the
comparison periods of Theorem~\ref{thm:24.3}.

\subsection{Denis's criterion for factorial series}
\label{sec:2.6}

Series in the Carlitz factorials have long been studied for their own
transcendence.  Denis proved a criterion of Wade type for them; here $[h]$ is
as in Section~\ref{sec:2.3}, and degrees are degrees in
$\theta$.

\begin{theorem}[{\cite[Th\'eor\`eme~1]{Den94}}]
\label{thm:2.9}
Let $(a_h)$ be a sequence in $A$ infinitely many of whose terms are not
divisible by $[h]$, let $r\ge0$ be an integer, and suppose that
$\deg a_h\le u\,hq^h$ for all large $h$, where $u<1-(r+1)/q$.  Then
$\sum_{h\ge1}a_h/([h]^rD_h)$ is transcendental over $k$.
\end{theorem}

Denis prints the sum from $h=0$ but defines $[h]$ only for $h\ge1$
\cite[D\'efinition~3 and p.~275]{Den94}; for $r=0$, the only case used below,
the term $h=0$ is $a_0\in A$ and does not affect transcendence.

\subsection{Heights and the letter \texorpdfstring{$h$}{h}}
\label{sec:2.7}

Heights of algebraic numbers enter some proofs.  In
Section~\ref{sec:D.6} of Appendix~\ref{sec:D}, $h$ is the
height on $\kbar$ with $h(\theta)=1$ and $\widehat h$ the canonical height of
the Carlitz module; the rest of that appendix defines its heights where they
are used.  Section~\ref{sec:35}
uses a height on $\kbar$ with $h(\beta^{q^j})=q^jh(\beta)$ and $h(\beta)>0$ for
$\beta\notin\Fbar$.  The letter $h$ also denotes $h_\phi=r/s_\phi$
(Section~\ref{sec:2.4}), the quasi-modular form $h(z)$
(Section~\ref{sec:16}), the integer $h$ of
Section~\ref{sec:33}, and, as an index, the summation variable of
the Carlitz exponential; Section~\ref{sec:7.7} bounds degrees of
polynomials over $A$.

\subsection{Further results of other authors}
\label{sec:2.8}

The following results of other authors are stated in the parts, with their
locators: Koll\'ar's effective Nullstellensatz
(Theorem~\ref{thm:3.9}) and the properties of affinoid algebras from
\cite{BGR84} (Theorem~\ref{thm:3.11}) in Section~\ref{sec:3};
analytic uniformization of Drinfeld modules (Fact~\ref{fact:10.1}) and
Pink's theorem on the image of Galois (Fact~\ref{fact:10.6}) in
Section~\ref{sec:10}; the adelic open image theorem of Pink and
R\"utsche (Theorem~\ref{thm:19.1}) in Section~\ref{sec:19}; the
statements of Chang, Chen and Mishiba and of Chang and Mishiba on
$v$-adic multiple zeta values, Chang's criterion and Chen's criterion in
Appendix~\ref{sec:E}.  Other inputs, among them those of
Appendices~\ref{sec:F} and~\ref{sec:G}, are cited with their
locators at the steps where they are used.

\subsection{Letters with a local meaning}
\label{sec:2.9}

Besides the cases noted above, the following letters have a second, local
meaning in some parts.
\begin{itemize}[leftmargin=2em]
\item $A$ and $T$: in Sections~\ref{sec:10}--\ref{sec:15}
and~\ref{sec:22}, $A=\Fq[T]$ (Section~\ref{sec:2.1});
in Section~\ref{sec:4} and in the proof of Theorem~A
(Appendix~\ref{sec:B}), $T$ denotes the curve variable
(Section~\ref{sec:4.1}).
\item $a_i$: in Sections~\ref{sec:4} and~\ref{sec:5} and in
Appendix~\ref{sec:B}, $a_i=a^{1/Q^i}$ for the marking $a$
(Section~\ref{sec:4.1}); it is $\theta^{1/q^i}$ when $a=\theta$ and $Q=q$.
\item $v$ and $\sigma$: in Sections~\ref{sec:7}--\ref{sec:9},
$v$ is the valuation of $\Ci$ with $v(\theta)=-1$, $v_{\mathfrak p}$ is the
$\mathfrak p$-adic valuation of a monic irreducible $\mathfrak p\in A$, and
$\sigma$ is an embedding (Section~\ref{sec:7.1}).
\item $\Omega$: besides the upper half-plane, $\Omega$ denotes locally a field
(for instance in Sections~\ref{sec:3}, \ref{sec:15}
and~\ref{sec:25}, and the field of the numerators in
Sections~\ref{sec:7}--\ref{sec:9}) or a module of
differentials (Section~\ref{sec:3}), and $\Omega_C$ is the function
of Anderson, Brownawell and Papanikolas in Section~\ref{sec:31}.
\item $\tau$: see Section~\ref{sec:2.2}; in some proofs $\tau$
also has other local meanings.
\item $s$: in Sections~\ref{sec:10}--\ref{sec:15}
and~\ref{sec:22}, $s=s_\phi$; in Theorems~\ref{thm:2.7}
and~\ref{thm:24.3} and in Section~\ref{sec:31}, $s$ is the exponent
in $\det\Phi=c(t-\theta)^s$.
\end{itemize}

\part{The method and the Frobenius incidence formula}
\section{The method}
\label{sec:3}

The lemmas below, except Lemmas~R4 and~L, are used in the proofs that follow;
Table~\ref{tab:1} records where.  Lemma~R4 completes the forms of Lemma~R, and Lemma~L records the
linearization step of the method; neither is used below.  The section closes with a description, in words, of how the lemmas
combine in the backward and the forward direction.

\subsection{Lemma G: the backward orbit is generic}
\label{sec:3.1}

Lemma~G has three forms, in the Zariski topology, in degree, and in a
discretely valued field.

\begin{lemma}[G0, Zariski form]
\label{lem:3.1}
Let $\Omega$ be a perfect field of characteristic $p$ and $a\in\Omega$ an
element transcendental over $\Fp$.  For every power $Q>1$ of $p$ the
elements $a^{1/Q^N}$, $N\ge0$, are pairwise distinct.  Consequently a
nonzero polynomial over a subfield of $\Omega$ vanishes at only finitely
many of them, and a fixed matrix of rational functions over such a
subfield is regular and has its generic rank at all but finitely many of
them.
\end{lemma}

\begin{proof}
If $a^{1/Q^N}=a^{1/Q^M}$ with $N<M$, then raising to the power $Q^M$ gives
$a^{Q^{M-N}}=a$, so $a$ is a root of $X^{Q^{M-N}}-X$ and lies in a finite
field, a contradiction.  A nonzero polynomial has finitely many roots.  For
the last clause apply this to the common denominator of the entries and to
one nonzero minor of maximal size.
\end{proof}

\begin{lemma}[G1, degree form]
\label{lem:3.2}
Let $F$ be an algebraically closed field containing $k$, and let
$E\subseteq F$ be a finitely generated field containing $k$.  Choose a
transcendence basis $\mathcal B$ of $E/\Fq$ containing $\theta$, and let
$d_E=[E:\Fq(\mathcal B)]$.  Then for every $n\ge0$
\[
  [E(\theta^{q^{-n}}):E]\ \ge\ q^n/d_E .
\]
In particular a nonzero polynomial over $E$ of degree less than $q^n/d_E$
does not vanish at $\theta^{q^{-n}}$.
\end{lemma}

\begin{proof}
Since $\theta$ belongs to the transcendence basis $\mathcal B$, the
polynomial $X^{q^n}-\theta$ is irreducible over $\Fq(\mathcal B)$, so
$[\Fq(\mathcal B)(\theta^{q^{-n}}):\Fq(\mathcal B)]=q^n$.  In the compositum
$E(\theta^{q^{-n}})$ of $E$ and $\Fq(\mathcal B)(\theta^{q^{-n}})$ over
$\Fq(\mathcal B)$,
$q^n\le[E(\theta^{q^{-n}}):\Fq(\mathcal B)]=[E(\theta^{q^{-n}}):E]\,d_E$.
The last sentence follows because the minimal polynomial of
$\theta^{q^{-n}}$ over $E$ divides every polynomial over $E$ vanishing at
it.
\end{proof}

The valued form needs a Gauss field.  Fix $a\ge0$, let $L$ be the
completion of $\ki(b_1,\dots,b_a)$ for the Gauss norm in independent
variables $b=(b_1,\dots,b_a)$, and let $\cC$ be a completed algebraic
closure of $L$.  For a complete field $M$ with $L\subseteq M\subset\cC$ and
$[M:L]\le E_0<\infty$, let $\kappa_L=\mathbb{F}'(\bar b)$ and $\kappa_M$ be
the residue fields ($\mathbb{F}'$ the residue field of $\ki$), let
$\kappa_s$ be the separable closure of $\kappa_L$ in $\kappa_M$, and let
$L_0$ be the least power of $p$ with $\kappa_M^{L_0}\subseteq\kappa_s$; then
$L_0\le E_0$.

\begin{lemma}[G2, valued form]
\label{lem:3.3}
Let $N\ge0$, $B=q^N$ and $\delta_N=(\theta^{1/B},b^{1/B})$.  Let
$G=\sum c_{iJ}t^iz^J\in M[t,z]$, the sum over $0\le i\le D_t$ and
$J\in[0,D_z]^a$, with
\[
  E_0D_t<B\qquad\text{and}\qquad L_0(D_z+1)\le B .
\]
Then $|G(\delta_N)|=\max_i\vth^{i/B}\max_J|c_{iJ}|$.  In particular
$\|G\|\le|G(\delta_N)|\le\vth^{D_t/B}\|G\|$, where $\|G\|$ is the Gauss
norm.
\end{lemma}

\begin{proof}[Outline; the proof is in Appendix~\ref{sec:A}]
Three steps.  (1) Residue independence: $\bar b$ is a $p$-basis of the
separable extension $\kappa_s$ of $\kappa_L$, so the monomials
$\bar b^{K/B}$, $K\in[0,B)^a$, are a basis of $\kappa_s(\bar b^{1/B})$ over
$\kappa_s$; since $\kappa_M\subseteq\kappa_s(\bar b^{1/L_0})$, a mixed-radix
count shows that the $\bar b^{J/B}$ with $J\in[0,B/L_0)^a$ are linearly
independent over $\kappa_M$.  (2) Orthogonality in $z$: for $J$ in that
range, $|\sum_Jc_Jb^{J/B}|=\max_J|c_J|$.  (3) Separation in $t$: the value
group of $M(b^{1/B})$ has denominators at most $E_0$, and $E_0D_t<B$ keeps
the absolute values $|S_i|\vth^{i/B}$ of the coefficients of distinct powers
of $\theta^{1/B}$ apart, so no cancellation occurs.
\end{proof}

\begin{remark}\label{rem:3.4}
The condition $L_0(D_z+1)\le B$ cannot be dropped: for $a=1$ and
$M=L(b^{1/p})$ one has $E_0=L_0=p$, and $G=z^{B/p}-b^{1/p}$ has Gauss norm
$1$ and vanishes at $b^{1/B}$.  Over $M=L$ one has $L_0=1$.
\end{remark}

\subsection{Lemma R: Frobenius rigidity}
\label{sec:3.2}

Lemma~R says, in three metrics, that a quantity of bounded size under an
operator that multiplies size by $Q$ is zero.

\begin{lemma}[R1, contraction]
\label{lem:3.5}
Let $Q>1$ and $K>0$ be real numbers.  If a real number $\alpha\ge0$
satisfies $\alpha\le K\alpha^Q$, then $\alpha=0$ or
$\alpha\ge K^{-1/(Q-1)}$.
\end{lemma}

\begin{proof}
If $\alpha>0$, divide by $\alpha$: $1\le K\alpha^{Q-1}$.
\end{proof}

In the proofs, $\alpha$ is the supremum of $|P(g)|$ over the unit ball of a
space $\mathcal J$ of polynomial equations, $g$ a solution of a Frobenius
system and $\mathcal J$ stable under the system in the sense that every
$P\in\mathcal J$ is the twist of some $P'\in\mathcal J$ composed with the
system's matrix.  Then $|P(g)|=|P'(g)|^Q$ up to the norm of the matrix,
and Lemma~\ref{lem:3.5} turns ``approximately zero'' into ``exactly zero''.

\begin{lemma}[R2, descent {\cite[Lemma~3.3.2]{Pap08}}]
\label{lem:3.6}
Let $\Tate=\Ci\langle t\rangle$ be the Tate algebra of power series
converging on $|t|\le1$, and let $\sigma f=f^{(-1)}$ on $\Frac\Tate$.  The
fixed field of $\sigma$ on $\Frac\Tate$ is $\Fq(t)$.  Likewise, for any
field $F$ containing $\Fq$, the fixed field of the coefficientwise $q$-th
power on $F(T)$ is $\Fq(T)$.
\end{lemma}

For the second statement let $f\in F(T)$ with $\sigma f=f$, where
$\sigma$ is the coefficientwise $q$-th power, and write $f=P/R$ with
$P,R\in F[T]$ coprime and $R$ monic.  Then $\sigma f=\sigma P/\sigma R$
with $\sigma R$ monic, and $\sigma P,\sigma R$ are coprime because
$\operatorname{Res}(\sigma P,\sigma R)=\sigma(\operatorname{Res}(P,R))\ne0$.
By uniqueness of the reduced form, $\sigma P=P$ and $\sigma R=R$, so every
coefficient $c$ satisfies $c^q=c$, that is $c\in\Fq$.

\begin{lemma}[R4, powers]
\label{lem:3.7}
Let $D$ be a smooth projective curve over an algebraically closed field.
A nonconstant $p^k$-th power in the function field of $D$ has pole degree
at least $p^k$.  In particular a $p^k$-th power of pole degree less than
$p^k$ is constant.
\end{lemma}

\begin{proof}
If $u=w^{p^k}$ with $w$ nonconstant, then $w$ has a pole, and the polar
divisor of $u$ is $p^k$ times that of $w$.
\end{proof}

\subsection{Lemma L: linearization}
\label{sec:3.3}

Exact Frobenius invariance of an algebraic condition on a vector group is
an additive condition, and additive conditions are linear algebra over the
skew field of the Frobenius operator.  The form recorded here is the
following lemma.

\begin{lemma}[L, semilinear Casoratian]
\label{lem:3.8}
Let $F$ be an algebraically closed field containing $k$, and let $\sigma$
act on $F(T)$ by the $q$-th power on coefficients, fixing $T$.  Let $h$
run over a finite set of labels, let $R_h\in F(T)^\times$ have pairwise
distinct orders at $T=\infty$, and for each $h$ let
$z_{h,1},\dots,z_{h,d_h}\in F$ be linearly independent over $\Fq$.  Put
$\Lambda=\sum_hd_h$, let $\Psi$ be the semilinear map
$\Psi(w)_{h,j}=R_h\,\sigma(w_{h,j})$ on $F(T)^\Lambda$, and let
$w=(z_{h,j})$.  Then $w,\Psi w,\dots,\Psi^{\Lambda-1}w$ are linearly
independent over $F(T)$.
\end{lemma}

\begin{proof}
Otherwise the successive spans stabilize in fewer than $\Lambda$ steps at a
proper $\Psi$-stable subspace $U$.  Let $c$ be a nonzero vector annihilating
$U$ with support of least size.  Then $\sigma^{-1}(cR)$, with
$R=\mathrm{diag}(R_h)$, also annihilates $U$ and has the same support, so it
is proportional to $c$.  If two labels $h\ne h'$ met the support, the ratio
$R_h/R_{h'}$ would be of the form $\sigma(f)/f$, which has order $0$ at
infinity; so one label carries the support, and the coefficient ratios of
$c$ are $\sigma$-invariant, hence in $\Fq(T)$ by Lemma~\ref{lem:3.6}.  This
contradicts the independence of the $z_{h,j}$ over $\Fq$, which is
equivalent to their independence over $\Fq(T)$.
\end{proof}

\subsection{The approximate locus}
\label{sec:3.4}

A transcendental point need not satisfy a Liouville inequality.  The
approximate-locus lemma organizes the polynomials that are abnormally small
at a point into the ideal of an algebraic set, on which every nonzero
restriction is moderate.  It is stated along a scale $l\to\infty$ and a
fixed free ultrafilter $\cU$ on $\mathbb{N}$; ``$\cU$-eventually
$\varphi(l)$'' means $\{l:\varphi(l)\}\in\cU$.  For a sequence $x_l\ge0$:
$\Neg(x)$ means that for every $c\in\mathbb{N}$, $\cU$-eventually
$x_l\le\vth^{-l^c}$.  A sequence of polynomials $P_l$ over finite fields
$\mathbb{F}_{q^{m_l}}$ has \emph{bounded complexity}, $\BC(P)$, if for some
$c$, $\cU$-eventually $\deg P_l\le l^c$ and $m_l\le l^c$.

The proof uses Koll\'ar's effective Nullstellensatz in the following form.

\begin{theorem}[Koll\'ar {\cite[Theorem~1.5, Corollary~1.7]{Kol88}}]
\label{thm:3.9}
Let $\kappa$ be a field, $N\ge2$, $d\ge3$, and let
$f_1,\dots,f_m\in\kappa[x_1,\dots,x_N]$ have degrees at most $d$ and
different from $2$.  If $h\in\kappa[x]$ vanishes at every common zero of
the $f_i$ in $\overline\kappa^{\,N}$, then there are $s$ with
$1\le s\le d^N$ and $g_1,\dots,g_m\in\kappa[x]$ with $h^s=\sum_ig_if_i$ and
$\deg(g_if_i)\le(1+\deg h)\,d^N$ for every $i$.
\end{theorem}

A generator of degree $2$ is first replaced by $x_1f,\dots,x_Nf,(x_1+1)f$.

Two further standard facts are used in the proofs of Theorems~A and~B
(Appendix~\ref{sec:B} and Section~\ref{sec:5.1}).

\begin{theorem}[separating linear coordinates]
\label{thm:3.10}
Let $\kappa$ be an algebraically closed field, and let
$R\subseteq\Aff^n_\kappa$ be a reduced closed subscheme all of whose
irreducible components $R_1,\dots,R_c$ have dimension $b$.  For
$(\ell_1,\dots,\ell_b)$ in a nonempty Zariski-open subset of the space of
$b$-tuples of linear forms over $\kappa$, the restrictions of
$\ell_1,\dots,\ell_b$ to each $R_i$ form a separating transcendence basis
of $\kappa(R_i)$ over $\kappa$.
\end{theorem}

\begin{proof}
Since $\kappa$ is perfect, $\kappa(R_i)$ is separably generated over
$\kappa$, so $\Omega_{\kappa(R_i)/\kappa}$ has dimension $b$ over $\kappa(R_i)$,
and elements $z_1,\dots,z_b$ of $\kappa(R_i)$ form a separating transcendence
basis if and only if $dz_1,\dots,dz_b$ form a basis of
$\Omega_{\kappa(R_i)/\kappa}$ \cite[\S27]{Mat80}.
The differentials $dx_1,\dots,dx_n$ of the coordinates span
$\Omega_{\kappa(R_i)/\kappa}$.  Choose $b$ of them forming a basis, and write
the others in terms of them; for $\ell_j=\sum_k\lambda_{jk}x_k$ the condition
that $d\ell_1,\dots,d\ell_b$ be a basis is the nonvanishing of a $b\times b$
determinant that is a polynomial in the $\lambda_{jk}$ with coefficients in
$\kappa(R_i)$, and this polynomial is nonzero (take the $\ell_j$ to be the
chosen coordinates).  Expanding the coefficients of this polynomial in a $\kappa$-basis $(\varepsilon_\gamma)$ of $\kappa(R_i)$ writes it as $\sum_\gamma\Pi_\gamma(\lambda)\varepsilon_\gamma$ with $\Pi_\gamma\in\kappa[\lambda]$, not all zero; for $\lambda$ with entries in $\kappa$ it vanishes only if every $\Pi_\gamma(\lambda)$ does, so the bad $\lambda$ lie in the proper closed set $\{\Pi_\gamma=0\}$ for any $\gamma$ with $\Pi_\gamma\ne0$.  The
intersection of the $c$ nonempty open sets obtained for $R_1,\dots,R_c$ is
nonempty, because the $\lambda$-space is irreducible.
\end{proof}

\begin{theorem}[affinoid algebras]
\label{thm:3.11}
Let $K$ be a complete nontrivially valued non-archimedean field, let
$T_d=K\langle Z_1,\dots,Z_d\rangle$ be the Tate algebra, and let $A$ be an
affinoid $K$-algebra.
\begin{enumerate}[label=(\alph*)]
\item (Noether normalization.) If $A\ne0$, there are $d\ge0$ and
a finite injective homomorphism $T_d\to A$
\cite[6.1.2, Theorem~1 and Corollary~2]{BGR84}.
Then $d=\dim A$, and the normalizing coordinates
can be taken to be polynomials over the prime field in given affinoid
generators of $A$, as the argument below shows.
\item (Nullstellensatz.)  $A$ is noetherian and Jacobson, its maximal ideals
have residue fields finite over $K$, and for an ideal $\mathfrak a$ of $A$
the functions vanishing at every point of $V(\mathfrak a)$ over an
algebraically closed complete extension form $\sqrt{\mathfrak a}$
\cite[6.1.1/3, 6.1.2/3 and 7.1.3/1]{BGR84}.
\item (Spectral seminorm.)  The supremum seminorm on $\operatorname{Max}A$
equals the spectral seminorm, and an element of supremum seminorm less than
$1$ has powers tending to $0$ in any residue norm \cite[6.2.1/1--2 and 6.2.3/2--3]{BGR84}.
\item (Completions.)  If $U\subseteq\operatorname{Sp}A$ is
an affinoid subdomain with algebra $A_U$ and $y\in U$, then $A\to A_U$
induces an isomorphism of the completed local rings at $y$
\cite[7.3.2, Proposition~3]{BGR84}.
\end{enumerate}
\end{theorem}

For the second clause of~(a), write $A=T_n/\mathfrak a$ with $X_i$ mapping to the
given generators.  If $\mathfrak a\ne0$, choose $f\in\mathfrak a$, $f\ne0$;
for suitable integers $N_i$ the automorphism $\sigma$ of $T_n$ with
$\sigma(X_i)=X_i+X_n^{N_i}$ for $i<n$ and $\sigma(X_n)=X_n$
makes $\sigma(f)$ distinguished in $X_n$
\cite[5.2.4, Propositions~1--2]{BGR84}.
Weierstrass division by $\sigma(f)$
\cite[5.2.1, Theorem~2]{BGR84} makes $T_n/\sigma(\mathfrak a)\cong A$ finite over
$K\langle X_1,\dots,X_{n-1}\rangle$, with $X_j$ ($j<n$) mapping to the image
of $\sigma^{-1}(X_j)=X_j-X_n^{N_j}$.  Induction on $n$ gives a finite
injection $T_d\to A$ in which each $Z_j$ maps to the image of a composite
of such inverse automorphisms applied to a variable.  Each of them maps a
polynomial with coefficients in the prime field to another such
polynomial, so the $Z_j$ map to polynomials in the given generators with
prime-field coefficients.  Moreover $d=\dim A$, since finite injections
preserve Krull dimension (the next paragraph) and $\dim T_d=d$.  Indeed,
the ring $T_d$ is noetherian and factorial \cite[5.2.6, Theorem~1]{BGR84},
and so is $T_d/(Z_1,\dots,Z_i)\cong K\langle Z_{i+1},\dots,Z_d\rangle$
(set $Z_1,\dots,Z_i$ equal to $0$), in which $Z_{i+1}$ is nonzero for
$i<d$; so the ideals $(Z_1,\dots,Z_i)$, $0\le i\le d$, form a strictly
increasing chain of primes, and $\dim T_d\ge d$.  Every maximal ideal of $T_d$ is generated by $d$
elements \cite[7.1.1, Proposition~3]{BGR84}, so it has height at most $d$
\cite[Corollary~11.16]{AM69}, and $\dim T_d\le d$.

Let $f\colon A\to B$ be a finite homomorphism of affinoid
$K$-algebras. For any ideal $J$ of $B$, put $I=f^{-1}(J)$.
Then $A/I\hookrightarrow B/J$ is finite and hence integral.
By lying over and the maximal-ideal criterion for integral extensions
\cite[Corollary~5.8 and Theorem~5.10]{AM69}, the image of
$\operatorname{Sp}(B/J)$ in $\operatorname{Sp}A$ is exactly $V(I)$,
a closed analytic set by~(b). If $J=B$ both quotient rings are zero
and the image is empty. Otherwise lying over and going up lift every
finite chain of primes of $A/I$, and incomparability makes the
contraction of every strict chain strict
\cite[Corollary~5.9 and Theorems~5.10--5.11]{AM69}. Thus
\[
  \dim(B/J)=\dim(A/I)=\dim(A/\sqrt I)\le\dim A .
\]
Equality with $\dim A$ holds precisely when $V(I)$ contains an
irreducible component of $\operatorname{Sp}A$ of dimension $\dim A$.
Indeed, the first prime in a chain of length $\dim A$ must be minimal,
and conversely such a component supplies a chain of that length.
In particular, taking $J=0$ gives $\dim B=\dim(A/\ker f)$ for
$B\ne0$, and a finite injection preserves dimension.

\begin{lemma}[the approximate locus]
\label{lem:3.12}
Let $\cA$ be a non-archimedean valued field containing $\Fq$, with $|c|=1$
for $c\in\Fq^\times$.  Let $N\ge2$, let $\xi\in\cA^N$ with $\|\xi\|\le R$
for some $R\ge1$, and let $X\subseteq\Aff^N_{\Fq}$ be a closed set, cut out
by a fixed finite set of polynomials over $\Fq$, with $\xi\in X(\cA)$.
Then there are $e\in[0,\dim X]$, $c_V\in\mathbb{N}$ and
$\Fq$-irreducible closed sets $V_l\subseteq\Aff^N$ such that,
$\cU$-eventually, $V_l\subseteq X$, $\dim V_l=e$, $\deg V_l\le l^{c_V}$, and:
\begin{enumerate}[label=(\roman*)]
\item if $\BC(P)$ and $\cU$-eventually $P_l$ vanishes on $V_l$, then
$\Neg(|P_l(\xi)|)$; this holds uniformly: for each $c$,
$\Neg\bigl(\max\{|P(\xi)|:P\in I(V_l),\ \deg P\le l^c\}\bigr)$, and it holds
for $P_l$ over $\mathbb{F}_{q^{m_l}}$ with $m_l\le l^c$;
\item if $P_l\in\Fq[x]$, $\BC(P)$ and $\Neg(|P_l(\xi)|)$, then
$\cU$-eventually $P_l$ vanishes on $V_l$;
\item for every $c$ there is $c'$ such that, $\cU$-eventually, every
$P\in\Fq[x]$ with $\deg P\le l^c$ that does not vanish on $V_l$ satisfies
$|P(\xi)|\ge\vth^{-l^{c'}}$.
\end{enumerate}
\end{lemma}

\begin{proof}[Outline; the proof is in Appendix~\ref{sec:A}]
Call a sequence of finite sets $G_l\subset\Fq[x]$ of polynomially bounded
size and degree \emph{admissible} if it contains the equations of $X$ and
$\Neg(\max_{g\in G_l}|g(\xi)|)$.  The dimension of the zero set of $G_l$ is
$\cU$-eventually constant; fix an admissible sequence minimizing it.
Evaluating a certificate of Theorem~\ref{thm:3.9} at $\xi$ shows that
every bounded-complexity polynomial vanishing on the zero set is
negligible at $\xi$, because a polynomially bounded root of a negligible
quantity is negligible.  The number of $\Fq$-components is polynomially
bounded, so a product argument selects one component carrying the
smallness; this is $V_l$, and minimality gives (ii), since adding a
non-vanishing negligible equation would lower the dimension by Krull's
theorem.  Part (iii) follows from (ii) by a diagonal choice of witnesses
along $\cU$.  The exponents $e$, $c_V$ and the map $c\mapsto c'$ are not
effective.
\end{proof}

\subsection{How the lemmas combine}
\label{sec:3.5}

\emph{Backward direction.}  The proofs of Theorem~A and of
Theorem~\ref{thm:C} make four moves.
(1) The locus of
the numerical data is taken over the finite field, not over $k$; then a
polynomial relation $P$ with coefficients in the finite field commutes with
Frobenius.  (2) The Frobenius equation transports a relation at the leg to
the point $\theta^{1/Q^N}$ of the backward orbit, at algebraic cost of
degree $O(Q^N)$; for the Carlitz leg this is the identity
\eqref{eq:6.2} of Section~\ref{sec:6}.  (3) The backward orbit is
generic (Lemma~\ref{lem:3.3}), so the transported relation is an approximate relation
among functions at the Gauss point.  (4) The approximate locus
(Lemma~\ref{lem:3.12}) packages ``negligible'' into algebraic sets; a
dimension count and Lemma~\ref{lem:3.5} make the relevant one exactly
invariant under Frobenius; Lemma~\ref{lem:3.6} identifies
invariant data with data over $\Fq(t)$.  In these two proofs no height, no
product formula and no Liouville inequality at the transcendental point is
used.
The proof of Theorem~\ref{thm:K} also transports relations along the
backward orbit of the leg, at a finite place. It separates valuations using
the residue argument from the proof of Lemma~\ref{lem:3.3} and a finite-place
shift. It selects approximation loci at two scales by cutting dimension
until a test passes, and uses heights of auxiliary algebraic data
(Section~\ref{sec:23}). The joint slice uses the degree argument of
Lemma~\ref{lem:3.2}.

\emph{Classical inputs.}  The proof of Theorem~\ref{thm:N}
uses the backward orbit at an algebraic point, in its
Zariski form (Lemma~\ref{lem:3.1}), to propagate an integer rank along the
orbit.

\emph{Forward direction.}  The proof of Theorem~\ref{thm:36.1}
reads the same fact forward, through Theorem~\ref{thm:36.3}: a local
quantity multiplied by $q$ at each Frobenius step, against a global budget
that does not grow.

\begin{remark}[where characteristic $p$ enters]
\label{rem:3.13}
The backward direction uses three facts about characteristic~$p$.  (i) A
polynomial with coefficients in the finite field commutes with the $Q$-th
power map, so the coefficient twist carries a relation among the data at the
leg to a relation among the twisted data.  (ii) After $N$ twists, the value
of such a polynomial $P$ at the transported data is the $Q^N$-th power of
the value of the same polynomial $P$ at the point $\theta^{1/Q^N}$ of the
backward orbit (for the Carlitz leg this is~\eqref{eq:6.2}); the
degree of the relation evaluated there does not grow with $N$.  (iii) The
point $\theta^{1/Q^N}$ generates a purely inseparable extension of degree
$Q^N$ over a field in which $\theta$ belongs to a transcendence basis
(Lemma~\ref{lem:3.2}), and Lemma~\ref{lem:3.3} measures this genericity in a
discretely valued field.  Each of the three facts uses that the base has
characteristic~$p$.
\end{remark}

\begin{table}[ht]
\centering
\small
\caption{The lemmas of Section~\ref{sec:3}, and Theorem~\ref{thm:36.3},
cited by each proof.}
\label{tab:1}
\begin{tabular}{@{}lccccccc@{}}
\toprule
Result & G0 & G1 & G2 & R1 & R2 & approx. & skew \\
& \ref{lem:3.1} & \ref{lem:3.2} & \ref{lem:3.3} & \ref{lem:3.5} & \ref{lem:3.6}
& \ref{lem:3.12} & \ref{thm:36.3} \\
\midrule
Theorem~A; Theorem~\ref{thm:C} & & & $\bullet$ & $\bullet$ & $\bullet$ & $\bullet$ & \\
Theorem~\ref{thm:K} & & $\bullet$ & $\bullet^{*}$ & & & & \\
Theorem~\ref{thm:N} & $\bullet$ & & & & $\bullet$ & & \\
Theorem~\ref{thm:36.1} & & & & & & & $\bullet$ \\
\bottomrule
\end{tabular}
\par\smallskip
\textsuperscript{*}Residue steps in the proof, combined with a finite-place shift.
\end{table}

No lemma is cited by all four results.
Theorem~\ref{thm:36.1} shares no lemma of
Section~\ref{sec:3} with the backward results; what it shares with them is the
principle behind Lemma~R, a local quantity multiplied by $q$ at each
Frobenius step against a bounded global budget.

\section{The Frobenius incidence formula}
\label{sec:4}

\subsection{Setting}
\label{sec:4.1}

Let $\mathbb{F}$ be a finite field with $Q$ elements, and let $C/\mathbb{F}$
be a smooth projective geometrically integral curve with full constant
field $\mathbb{F}$.  Write $c=\mathbb{F}(C)$ and fix an embedding
$\iota\colon c\to\Ci$; the corresponding point $a$ of $C$ is generic over
$\mathbb{F}$, and in affine coordinates we put $a_i=a^{1/Q^i}$, $i\ge0$.  We
use an affine open of $C$ whose complement consists of closed points; all
the $a_i$ lie in it.  The letter $T$ denotes the curve variable, or the tuple
of its affine coordinates; it is distinct from the marking $a$.

For a complete field $M$ containing $\mathbb{F}$, let $\cG_M(C)$ be the
completion of $M(C)$ for the constant-curve Gauss norm.  When $M$ is
perfect, the coefficient twist $\sigma$ fixes $c$ and acts on $M$ by the
$Q$-th power; in particular $\|\sigma f\|=\|f\|^Q$.

An \emph{observation}, flattened into a column with $n$ coordinates,
satisfies
\begin{equation}\label{eq:4.1}
  g=\Phi(x,T)^{-1}\,\sigma g,\qquad \sigma g=\Phi(x,T)\,g .
\end{equation}
At the marked tuple $x=\xi$ the matrices are rational over the field of the
specified coefficient data.  Direct sums and rectangular lists of
solution columns, zero, repeated and dependent columns, affine comparison
equations (by appending the constant coordinate $1$), and rational changes
of comparison coordinates that are invertible and regular along the backward
orbit are allowed.

\begin{definition}\label{def:4.1}
The marking $a$ is \emph{good} for~\eqref{eq:4.1} at $\xi$ if both
$\Phi(\xi,T)$ and $\Phi(\xi,T)^{-1}$ are regular at every point $a_i$,
$i\ge0$, of the backward orbit.  For a closed subset $X_0$ of the affine
space of the tuples containing $\xi$, a \emph{regular parameter
presentation} of the branch on $X_0$ consists of matrices $\Phi(x,T)$ and
$\Phi^{-1}(x,T)$, rational in $x$ and $T$ over $\mathbb F$, inverse to each
other on $X_0$, with a common denominator $\Delta(x,T)$ such that
$\Delta(\xi,a_i)\ne0$ and $\Phi(\xi,a_i)$ is invertible for every $i\ge0$,
the branch $g_x$ on $X_0$ being given by the local continuation of
Definition~\ref{def:4.2}.
\end{definition}

When the marking is good, the ideal of common denominators of $\Phi$ and
$\Phi^{-1}$ has, at each $a_i$, a generator that does not vanish there; the
proof uses a presentation whose single denominator is nonzero along the
whole backward orbit.  The branch $g$ in~\eqref{eq:4.1} is a solution in
the Gauss field, evaluated at the good marking by the local Frobenius
continuation of Definition~\ref{def:4.2}; where an entire solution
is given, this is its ordinary value.  As the parameters vary, $g_x$ denotes the same
solution branch.  For a $q$-twist system on a curve with constant field
$\mathbb{F}_{q^b}$ one first takes the $b$-fold iterate and $Q=q^b$.

Fix an $\mathbb F$-basis $(e_k)_{k\ge1}$ of the function field
$\mathbb F(C)$.  For a complete field $M\supseteq\mathbb F$ and finitely many
distinct $e_{k}$ and $\alpha_k\in M$ one has
$\|\sum_k\alpha_ke_k\|=\max_k|\alpha_k|$ (Lemma~\ref{lem:B.1}).

\begin{definition}[local continuation]
\label{def:4.2}
Let $X_0$ carry a regular parameter presentation.  A \emph{seed} is a column
$H=\sum_kh_ke_k$, a finite sum with $h_k\in\Ci^n$.  For a tuple $x$ of
$X_0$ put
\[
  R_{0,x}=H,\qquad R_{j+1,x}=\Phi(x,T)^{-1}\,\sigma R_{j,x}\quad(j\ge0).
\]
Lemma~\ref{lem:B.4} shows that if $H$ is close enough to $g_\xi$ in the
Gauss norm, there is a neighbourhood $\mathcal P$ of $\xi$ in $X_0$, defined
by finitely many inequalities between absolute values of rational functions
of $x$, on which the limits
\begin{equation}\label{eq:4.2}
  g_x=\lim_{j\to\infty}R_{j,x}\ \text{(in $\cG_{\Ci}(C)^n$)},\qquad
  g_x(a_i)=\lim_{j\to\infty}R_{j,x}(a_i)\quad(i\ge0)
\end{equation}
exist, every $R_{j,x}$ being defined at every $a_i$; they do not depend on the seed among seeds within $\vth^{-L}$ of $g_\xi$ (Lemma~\ref{lem:B.4}(3)); $g_\xi$ is the given branch; $\sigma g_x=\Phi(x,T)g_x$; and
$g_x(a_{i+1})^{[Q]}=\Phi(x,a_i)\,g_x(a_i)$, where $[Q]$ is the
coordinatewise $Q$-th power.  We call $x\mapsto g_x$ the \emph{local
continuation} of the branch, and $g_x(a)=g_x(a_0)$ its value at the
marking.  If $C=\mathbb P^1$ and $g_\xi$ is given by power series converging
on a closed disc $|T|\le\rho$, $\rho\ge\max(1,|a|)$, on which
$\Phi(\xi,T)^{-1}$ has no pole, then $g_\xi(a_i)$ is the value of those series
(Lemma~\ref{lem:B.4}(7)).
\end{definition}

The \emph{fixed-marking fibre} $X_a$ of a closed set $X_0$ is the closed
subscheme of $X_0\otimes_{\mathbb F}c$ cut out by setting the marking
coordinates equal to those of $a$; it is defined over the field $c=\iota(c)$
of the marking.  We write $X_a^{\mathrm{an}}$ for the rigid analytic space over
$\Ci$ attached to $X_a\otimes_c\Ci$, whose points are the $x\in X_0(\Ci)$ with
marking coordinates $a$.  On $X_a^{\mathrm{an}}\cap\mathcal P$ the function
$x\mapsto g_x(a)$ is analytic (Lemma~\ref{lem:B.4}(1)).  For an analytic
subset $\cI$ of a neighbourhood of $\xi$ in $X_a^{\mathrm{an}}$, the
\emph{local irreducible components} of $\cI$ at $\xi$ correspond to the
minimal primes $\mathfrak p$ of the local ring $\mathcal O_{\cI,\xi}$ of the
reduced germ of $\cI$ at $\xi$; the dimension of such a component is the
Krull dimension of $\mathcal O_{\cI,\xi}/\mathfrak p$, and
$\dim_\xi\cI$ is the Krull dimension of $\mathcal O_{\cI,\xi}$, the largest of
them.

\subsection{Statement}

\begin{mainthm}[the Frobenius incidence formula]
\label{thm:A-body}
Assume the marking is good (Definition~\ref{def:4.1}).
Let $\xi$ be a finite numerical tuple containing the coordinates of the
marking, all the coefficient data in~\eqref{eq:4.1}, any finite list of
additional numerical parameters, and the observation $y=g_\xi(a)$.  Let $X$
be the locus of $\xi$ over $\mathbb{F}$, and put
\[
  m=\dim X,\qquad D=\trdeg_{\Ci(C)}\Ci(C)(g_\xi).
\]
Let $X_a$ be the fixed-marking fibre of $X$.  On a neighbourhood of $\xi$ in
$X_a$ put $E(x)=y(x)-g_x(a)$ and
$\cI=\{x\in X_a^{\mathrm{an}}:E(x)=0\}$.  Then every local irreducible
component of $\cI$ through $\xi$ has dimension $m-1-D$.  In particular, with
$p_0=\dim_\xi\cI$,
\begin{equation}\label{eq:4.3}
  m=1+D+p_0 .
\end{equation}
Moreover there is a set $I$ of $D$ observation coordinates such that
$\{E=0\}=\{E_I=0\}$ as germs of zero sets on $X_a^{\mathrm{an}}$ at $\xi$.
Finally, if $X_0$ is an algebraic locus over $\mathbb{F}$ containing the
point, with a regular parameter presentation of the branch, then
\begin{equation}\label{eq:4.4}
  \dim X_0\ \ge\ 1+D+\dim_\xi\{x\in(X_0)_a^{\mathrm{an}}:E(x)=0\}.
\end{equation}
\end{mainthm}

\begin{remark}\label{rem:4.3}
(1) The number $p_0$ is the Krull dimension of the local reduced analytic
incidence ring at $\xi$; Theorem~A does not identify it with the nullity of
the matrix of first derivatives of the observation equations.  (2) No Liouville
inequality is assumed for $\xi$, which may be transcendental in every
coordinate.  (3) At the marking $\theta^q$ of the Carlitz period system,
$\Phi^{-1}=t-\theta^q$ is not invertible, and the zero of the
Anderson--Thakur function there is genuine; such markings are excluded by
the regularity hypothesis.  (4) In~\eqref{eq:4.4} there is no
assertion of equality for an arbitrary $X_0$; the true locus in~\eqref{eq:4.3}
matters.
\end{remark}

\subsection{Outline of the proof}
\label{sec:4.3}

The complete proof is given in Appendix~\ref{sec:B}; this subsection
describes its structure.  The proof has an easy half, the lower bound
$m-1-D$ for the dimension of every local component together with the germ
statement (Appendix~\ref{sec:B.5}), and a hard half, the
inequality~\eqref{eq:4.4} (Appendices~\ref{sec:B.7}
and~\ref{sec:B.8}), applied to $X_0=X$.

\emph{Local continuation.}  The coefficient Frobenius contracts on the
Gauss field: a rational seed for $g$, with its coefficients made free
parameters, converges under the iteration $g\mapsto\Phi^{-1}\sigma g$
uniformly on a neighbourhood of the marking.  Working on the unit disc with
the residue discs of the finitely many poles of the twisted denominators
removed makes every twisted denominator a unit, so rational systems with
poles inside the unit disc are covered.  This defines $g_x$ for $x$ near
$\xi$ and identifies it with the ordinary value where one exists.

\emph{The easy half and the germ statement.}  Let $W$ be the locus over
$\mathbb{F}$ of the tuple of functions $(\xi,T,g_\xi(T))$.  It dominates
$X\times C$ and has dimension $m+1+D$; it is invariant under the Frobenius
map defined by~\eqref{eq:4.1}, and it contains the numerical section,
because an equation on $W$ is an identity at the Gauss point and hence at
the marking.  The equations of $W$, descended through a bounded power of
the characteristic (the vertical equations), satisfy the contraction of
Lemma~\ref{lem:3.5}, so they hold exactly on the deformed comparison
$g_x$ for $x$ near $\xi$.  A nonzero vertical minor on $W$ stays nonzero on
a late iterate of the section, because the absolute value of a fixed
nonzero rational function at $a_i$ tends to its Gauss norm.  This produces
$D$ coordinates $E_I$ with $\{E=0\}=\{E_I=0\}$ near $\xi$.  The fixed-marking
fibre has dimension $m-1$ at $\xi$, so cutting it by $D$ analytic functions
gives $p_0\ge m-1-D$ on every component.

\emph{The hard half.}  Suppose $m<1+D+p_0$.  The proof runs the four moves
of Section~\ref{sec:3.5} with two approximate loci at one scale.
Lemma~\ref{lem:3.12} applied to the numerical point gives $V_\ell\subseteq
X$, and applied to the point together with the functions at the Gauss point
it gives $W_\ell$.  Lemma~\ref{lem:3.3}, over a finite extension of the Gauss
field of an affinoid Noether normalization at the marking, transfers
vanishing at the backward orbit to vanishing at the Gauss point, and a
Hilbert-function count bounds $\dim W_\ell$ against $\dim V_\ell$.  If
$V_\ell=X$ this contradicts the value of $D$.  Otherwise the proof uses a
\emph{vertical Jacobian in Frobenius-power coordinates}: the equations of
$W_\ell$ descend through a bounded power of the characteristic, give a
nonsingular minor of the required size without assuming that a generic
fibre is geometrically reduced, and the minor is moved to an iterate of the
numerical section by the transport identity.  Lemma~\ref{lem:3.5}, applied to
the space of these equations, makes them vanish exactly on the actual
comparison near the approximation, which yields coordinates $E_I$ with
$|I|$ equal to the excess dimension and
\[
  \|E(x)\|\le\exp(\ell^{O(1)})\,\|E_I(x)\|
\]
near $\xi$ on the fixed-marking fibre of $V_\ell$.  An explicit contracting
identity, obtained from the Nullstellensatz identity at an isolated zero
raised to a $p$-power, shows that $E_I$ is a finite map near $\xi$; the
centre then lies on $V_\ell$, against $V_\ell\ne X$.  Finally an affinoid
normalization over the field of the marking, followed by a finite extension
at its Gauss point, introduces the analytic dimension $p_0$ into the count,
and the functional rank does not drop on passing to the new marking.

\emph{Inputs.}  Besides Lemmas~\ref{lem:3.3}, \ref{lem:3.5}
and~\ref{lem:3.12}, the proof uses Koll\'ar's theorem
(Theorem~\ref{thm:3.9}), separating linear coordinates over an
algebraically closed field (Theorem~\ref{thm:3.10}), the facts on affinoid
algebras collected in Theorem~\ref{thm:3.11}, and the dimension theory
of affine varieties and of noetherian local rings \cite{Har77,Mat80}.

\section{Coherent Gauss branches and the incidence formula at every place}
\label{sec:5}

Let $\mathbb F$ be a finite field with $Q$ elements, let $C/\mathbb F$ be a
smooth geometrically integral projective curve, let $a$ be a geometric
generic point of $C$ (the marking of $\xi$), and let $w$ be a place of
$\mathbb F(a)$, finite or infinite.  Write $\mathbb C_w$ for the completion of an algebraic closure of
the completion of $\mathbb F(a)$ at $w$.  We use a fixed affine chart of $C$
containing the finite orbit of the centre of the place (only finitely many
points have to be avoided), and write $a_i=a^{1/Q^i}$ in its coordinates.
Let $\cG_w$ be the completion of $\mathbb C_w(C)$ for the generic Gauss
valuation.  Its residue field is $\overline{\mathbb F}(C)$; the
automorphism $\sigma$ raises coefficients to the $Q$-th power, fixes
$\mathbb F(C)$, and satisfies $\|\sigma h\|=\|h\|^Q$.

Let $x$ be a tuple of parameters containing the coordinates $a(x)$ of the
marking, and let $\Phi(x,t)\in\GL_n(\overline{\mathbb F}(x)(C))$ be a
rational matrix, defined together with its inverse at the points used
below (that is, at $(\xi,t)$, hence generically on $X\times C$).  Fix a numerical tuple $\xi$, and let $g\in\cG_w^n$ satisfy
\begin{equation}\label{eq:5.1}
  \sigma g=\Phi(\xi,t)\,g .
\end{equation}
Assume that $\Phi(\xi,t)$ and its inverse are regular at every $a_i$,
including $i=0$.  The tuple $x$ may contain further independent or dependent
parameters; besides the marking and the coefficients needed to specify
$\Phi$, it contains an output $y(x)\in\Aff^n$.  Affine Frobenius equations
are included by adjoining a constant coordinate~$1$.

\emph{Coherent values.}  Take a rational vector $R_0$, with coefficients
algebraic over the marked function field, sufficiently close to $g$ in the
Gauss norm, and put $R_{j+1,x}(t)=\Phi(x,t)^{-1}\sigma R_{j,x}(t)$.  For $x$
near $\xi$ with $a(x)=a$ the limits
\begin{equation}\label{eq:5.2}
  g_x(t)=\lim_{j\to\infty}R_{j,x}(t),\qquad
  g_{x,i}=\lim_{j\to\infty}R_{j,x}(a_i)
\end{equation}
exist (for finitely many initial $j$ an expression may be undefined at a
given point, and the limits use the eventually defined ones), they do not
depend on the seed, and they satisfy $g_{x,i+1}^{[Q]}=\Phi(x,a_i)g_{x,i}$,
where $[Q]$ is the coordinatewise $Q$-th power; this is
Lemma~\ref{lem:5.4} below, which also makes ``sufficiently close''
and ``near $\xi$'' precise.  We call the $g_{x,i}$ the \emph{coherent Gauss
values}, and $g$ a \emph{coherent Gauss branch}.  The coherent values are
characterized by the recursion and a boundary condition: a sequence
$(\gamma_i)_{i\ge0}$ with $\gamma_{i+1}^{[Q]}=\Phi(x,a_i)\gamma_i$ and
$\|\gamma_i-g_{x,i}\|<K^{-1/(Q-1)}$ for all large $i$, with $K$ as in
Lemma~\ref{lem:5.4}, is the sequence of coherent values
(Lemma~\ref{lem:5.4}(4)).

\begin{thmB}[the incidence formula at every place]
\label{thm:B-body}
Suppose $y(\xi)=g_{\xi,0}$.  Let $X$ be the irreducible locus of $\xi$ over
$\overline{\mathbb F}$, and put
\[
  m=\dim X,\qquad D=\trdeg_{\mathbb C_w(C)}\mathbb C_w(C)(g).
\]
On the fixed-marking fibre $X_a$ put
$\cI=\{x:y(x)=g_{x,0}\}$.  Then every irreducible local analytic component
of $\cI$ through $\xi$ has dimension $m-1-D$.  In particular, if $p_0$ is
this local dimension, then
\begin{equation}\label{eq:5.3}
  \dim X=1+D+p_0 .
\end{equation}
Locally, the incidence is cut out, set-theoretically, by $D$ linear
combinations of the comparison equations.
\end{thmB}

\begin{remark}\label{rem:5.1}
(1) There is no hypothesis on whether the place $w$ is finite or infinite,
and none that the numerical parameters are algebraic.  (2) At the infinite
place, \eqref{eq:5.3} is the formula~\eqref{eq:4.3} of Theorem~A for
the same class of branches.  The proof in Section~\ref{sec:5.1} deduces Theorem~B from
Theorem~A, so the cut-out is in fact by $D$ observation coordinates, and,
when the coefficients of $\Phi$ lie in $\mathbb F$, the
inequality~\eqref{eq:4.4} holds at every place.
(3) Theorem~B concerns a given Gauss solution $g$, with
$D$ its functional transcendence degree; it says nothing about which $D$
occurs.  Theorems~\ref{thm:24.2}, \ref{thm:24.3}
and~\ref{thm:25.1} compute $D$ in the cases treated below.
\end{remark}

\subsection{Proof of Theorem~B}
\label{sec:5.1}

Theorem~B is Theorem~A at the place $w$.  Theorem~A is stated, and proved
in Appendix~\ref{sec:B}, for an arbitrary embedding of the field
$c=\mathbb F(C)$ of the marking into $\Ci$: the place of $c$ induced by the
embedding is an arbitrary closed point $P_a$ of $C$ (Lemma~\ref{lem:B.5}
and Lemma~\ref{lem:B.9} use only that the marking is generic and that
its residue field is finite).  The proof therefore consists of three
identifications: of the complete field $\mathbb C_w$ with $\Ci$, of the
coherent values with the local continuation, and of the locus over
$\overline{\mathbb F}$ with a locus over a finite field.

\begin{lemma}\label{lem:5.2}
Let $w$ be a place of $\mathbb F(a)$.  There are a field isomorphism
$\psi\colon\mathbb C_w\to\Ci$ and a real number $\lambda>0$ with
$|\psi(z)|=|z|^\lambda$ for all $z\in\mathbb C_w$.
\end{lemma}

\begin{proof}
Let $\pi\in\mathbb F(a)$ have $w(\pi)=1$.  Since $\pi$ is not constant,
$\mathbb F(a)$ is a finite extension of $\Fp(\pi)$, and $w$ restricts to the
$\pi$-adic valuation of $\Fp(\pi)$; so the completion $\mathbb F(a)_w$ is a
finite extension of the closure $\Fp((\pi))$ of $\Fp(\pi)$, and an
algebraic closure $\Omega_w$ of $\mathbb F(a)_w$ is an algebraic closure of
$\Fp((\pi))$.  Likewise $\ki=\Fq((1/\theta))$ is finite over
$\Fp((1/\theta))$, and an algebraic closure $\Omega_\infty$ of $\ki$ is one of
$\Fp((1/\theta))$.  The map $\pi\mapsto1/\theta$ is an isomorphism
$\Fp((\pi))\to\Fp((1/\theta))$ with $|\psi(z)|=|z|^\lambda$, where
$\lambda=\log\vth/\log|\pi|^{-1}$.  It extends to an isomorphism
$\psi\colon\Omega_w\to\Omega_\infty$ of algebraic closures, and
$z\mapsto|\psi(z)|^{1/\lambda}$ is an absolute value on $\Omega_w$ extending
that of $\Fp((\pi))$; since an absolute value of a complete field extends
uniquely to an algebraic extension \cite[Chapter~II, Theorem~4.8]{Neu99},
$|\psi(z)|=|z|^\lambda$ on $\Omega_w$.  So $\psi$ is uniformly continuous in
both directions and extends to the completions.
\end{proof}

Fix $\psi$ and $\lambda$.  Applied to coefficients, $\psi$ maps
$\mathbb C_w\otimes_{\mathbb F}\mathbb F(C)$ onto $\Ci\otimes_{\mathbb F}
\mathbb F(C)$, and by the definition of the Gauss norm
(Lemma~\ref{lem:B.1}) $\|\psi f\|=\|f\|^\lambda$; so it extends to a
ring isomorphism $\psi\colon\cG_w\to\cG_{\Ci}(C)$, and $\psi\sigma=\sigma\psi$,
because $\psi(z^Q)=\psi(z)^Q$.  We identify $\overline{\mathbb F}\subset\mathbb C_w$
with its image in $\Ci$ through $\psi$ (so in particular $\mathbb
F\subset\Ci$), so that $\iota'=\psi|_{\mathbb F(a)}$ is an embedding of
$c=\mathbb F(C)\cong\mathbb F(a)$ into $\Ci$ in the sense of
Section~\ref{sec:4.1}, with marking $a'=\psi(a)$, and
$\psi(a_i)=a'_i$, because $Q^i$-th roots are unique.  Polynomials over
$\mathbb F$ satisfy $P(\psi(x))=\psi(P(x))$, so a tuple and its image under
$\psi$ have the same locus over $\mathbb F$ and over $\overline{\mathbb F}$.
On analytic spaces, $\psi$ maps the Tate algebra $\mathbb C_w\langle
Z_1,\dots,Z_N\rangle$ isomorphically onto $\Ci\langle Z_1,\dots,Z_N\rangle$,
the closed unit polydisc onto the closed unit polydisc, and the rational
domain $\{|f_i|\le r_i|f_0|\}$ onto $\{|\psi f_i|\le r_i^\lambda|\psi
f_0|\}$; hence it induces ring isomorphisms between affinoid algebras of
corresponding affinoid neighbourhoods and between the analytic local rings
at corresponding points, which preserve Krull dimensions and minimal primes.

\emph{The coefficient field.}  The coefficients of $\Phi$ and $\Phi^{-1}$
lie in a finite extension $\mathbb F_1=\mathbb F(\beta)$ of $\mathbb F$; let
$\mu\in\mathbb F[Z]$ be the minimal polynomial of $\beta$.  Writing each
coefficient as $\sum_kc_k\beta^k$ with $c_k\in\mathbb F$ and replacing
$\beta$ by a new coordinate $x_\beta$ gives matrices $\Phi'(x,x_\beta,t)$
and $\Phi'^{-1}(x,x_\beta,t)$ rational over $\mathbb F$ with
$\Phi'(x,\beta,t)=\Phi(x,t)$.  Put $\xi'=(\xi,\beta)$, and let $X'$ be the
locus of $\xi'$ over $\mathbb F$.

\begin{lemma}\label{lem:5.3}
$\dim X'=\dim X$, and there is a Zariski open neighbourhood $U_0$ of $\xi'$
in the affine space such that $(X'\otimes_{\mathbb F}\overline{\mathbb
F})\cap U_0=(X\times\{\beta\})\cap U_0$ as reduced subschemes.  In particular, for every complete algebraically closed field
$\Omega\supseteq\mathbb C_w$ the points of $X'(\Omega)$ in $U_0$ are the
points $(x,\beta)$ with $x\in X(\Omega)$ and $(x,\beta)\in U_0$; since
$U_0$ is Zariski open and contains $\xi'$, the reduced analytic germs at
$\xi'$ of $X'_a$ and of $X_a\times\{\beta\}$ coincide.
\end{lemma}

\begin{proof}
Since $\beta$ is algebraic, $\trdeg_{\mathbb F}\mathbb F(\xi')=
\trdeg_{\overline{\mathbb F}}\overline{\mathbb F}(\xi)$.  The variety $X'$ is
geometrically reduced, $\mathbb F$ being perfect, and its geometric
components are the conjugates $\tau Z$, $\tau\in\mathrm{Gal}(\overline{\mathbb
F}/\mathbb F)$, of the locus $Z=X\times\{\beta\}$ of $\xi'$ over
$\overline{\mathbb F}$; all have dimension $\dim X$.  If $\xi'\in\tau Z$,
then $Z\subseteq\tau Z$, since $Z$ is the smallest closed set over
$\overline{\mathbb F}$ containing $\xi'$, and so $\tau Z=Z$.  The union $Y$
of the components other than $Z$ is therefore closed and misses $\xi'$; take
$U_0$ its complement.  A reduced analytic germ over an
algebraically closed complete field is determined by its set of points
(Theorem~\ref{thm:3.11}(b)), which gives the last assertion.
\end{proof}

\begin{lemma}[coherent values]\label{lem:5.4}
In the setting of Section~\ref{sec:5} there are $\rho>0$ and
$K\ge1$ such that, with $\kappa=K^{-1/(Q-1)}$ and
$U=\{x\in X(\mathbb C_w):\|x-\xi\|\le\rho\}$, the following holds.
\begin{enumerate}[label=(\arabic*)]
\item For $x\in U$ the matrices $\Phi(x,t)^{\pm1}$ are defined, regular at
every $a_i$, and $\|\Phi(x,t)^{-1}\|\le K$, $\|\Phi(x,a_i)^{-1}\|\le K$ for
all $i\ge0$.
\item For $x\in U$ there is $g_x\in\cG_w^n$ with $\sigma g_x=\Phi(x,t)g_x$,
$g_\xi=g$ and $\|g_x-g\|<\kappa$.  For every rational
$R_0\in\mathbb C_w(C)^n$ with $\|R_0-g\|<\kappa$ (such $R_0$ with
coefficients algebraic over $\mathbb F(a)$ exist), the iterates $R_{j,x}$
converge to $g_x$; for each $i$ the value $R_{j,x}(a_i)$ is defined for all
large $j$; and $g_{x,i}=\lim_jR_{j,x}(a_i)$ exists and does not depend on
$R_0$.
\item $g_{x,i+1}^{[Q]}=\Phi(x,a_i)g_{x,i}$ for $i\ge0$.
\item Let $\gamma'_{i+1}{}^{[Q]}=\Phi(x,a_i)\gamma'_i$ for $i\ge0$.  If
$\|\gamma'_i-g_{x,i}\|<\kappa$ for all large $i$, or if
$\limsup_k\|R_0(a_k)-\gamma'_k\|<\kappa$ for some rational $R_0$ with
$\|R_0-g\|<\kappa$, then $\gamma'_i=g_{x,i}$ for all $i$.
\item The coordinates of $g_x$ and the values $g_{x,i}$ are analytic on $U$,
Lipschitz with constants independent of $i$.  If $P(T,Y)$ is a polynomial in
$Y$ whose coefficients are finite sums $\sum_kc_ke_k$, $c_k\in\mathbb C_w$,
and $P(T,g)\ne0$, then $|P(a_i,g_{\xi,i})|\to\|P(T,g)\|$.
\end{enumerate}
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:5.2} we may replace $\mathbb C_w$ by $\Ci$, $a$ by
$a'=\psi(a)$, the data by their images under $\psi$, and every norm by its
$\lambda$-th power; every assertion is invariant under this replacement.  By
Lemma~\ref{lem:5.3}, points $x\in X$ near $\xi$ correspond to points
$(x,\beta)\in X'$ near $\xi'$, and $\Phi(x,t)=\Phi'(x,\beta,t)$.  Since
$\Phi'(\xi',T)$ and its inverse are regular at every $a_i$, the marking is
good for $\sigma g=\Phi'(\xi',T)g$, and Lemma~\ref{lem:B.3} gives a
regular parameter presentation $\Phi'^{\pm1}=\Delta^{-1}N^\pm$ on $X'$, with
$\Delta$ and the entries of $N^\pm$ finite sums $\sum_k\nu_k(x)e_k$,
$\nu_k\in\mathbb F[x]$, $e_k\in\mathbb F[C^{\mathrm{aff}}]$.  Let $\mathcal P$,
$w_0$, $M_0$, $c$, $s_\kappa$ and $\rho_{\mathcal P}$ be as in
Lemma~\ref{lem:B.4}, built at $\xi'$, and write $R_P$ for the constant
$R_0$ of (P1) there (here $R_0$ denotes a seed).

\emph{The two presentations agree.}  Write an entry of the given $\Phi$ (or
$\Phi^{-1}$) as $N_B/D_B$ with $N_B,D_B$ polynomial over $\mathbb F$ in
$(x,x_\beta)$ and the affine coordinates.  The polynomial
$N^\pm D_B-N_B\Delta$ vanishes at $(\xi',t)$, which is generic on $X'\times C$,
so it vanishes on $X'\times C$, and $N^\pm(x',T)D_B(x',T)=N_B(x',T)\Delta(x',T)$
in $\Ci\otimes\mathbb F[C^{\mathrm{aff}}]$ for every $x'\in X'(\Ci)$.  On
$\mathcal P$, $\|\Delta(x',T)\|=|\Delta_\kappa(x')|\ge s_\kappa$, and
$\|D_B(x',T)\|=\|D_B(\xi',T)\|\ne0$ for $\|x'-\xi'\|$ small.  So for such
$x'$ the two matrices coincide in $\GL_n(\Ci(C))$, and the iterations of
Section~\ref{sec:5} and of Lemma~\ref{lem:B.4} use the same
matrices.

\emph{Choice of $\rho$ and $K$.}  For $(x',w_0)\in\mathcal P$:
$\|\Phi'(x',T)^{\pm1}\|\le M_0$ by Lemma~\ref{lem:B.4}(1);
$|\Delta(x',a_i)|=|\Delta_\kappa(x')|\,|\widehat\Delta(x',a_i)|\ge
s_\kappa c^{-1}$ by (P2) and Lemma~\ref{lem:B.4}(2) with $N=1$; and each
entry of $N^-(x',a_i)$ is $\sum_k\nu_k(x')e_k(a_i)$ with
$|e_k(a_i)|=|e_k(a)|^{1/Q^i}\le\max(1,|e_k(a)|)$ and $|\nu_k(x')|\le
\max(1,R_P)^{\deg\nu_k}$ by (P1).  So $\Phi'(x',a_i)^{-1}$ is defined and bounded uniformly in $i$ and $x'$;
let $K_1\ge\max(1,M_0)$ bound it, and put $K=2K_1$.  The margin is used
only in~(4).  By
Lemma~\ref{lem:B.4}(0),(1),(4), there is $\rho\le\rho_{\mathcal P}$ such
that $\|x-\xi\|\le\rho$ implies $((x,\beta),w_0)\in\mathcal P$, the
agreement above, and $\|g_{(x,\beta),w_0}-g\|<\kappa$.  Put
$g_x=g_{(x,\beta),w_0}$ and $\gamma_i(x)=g_x(a_i)$, the local continuation
and its values.  This proves (1) and the first sentence of (2); the
recursion $\gamma_{i+1}^{[Q]}=\Phi(x,a_i)\gamma_i$ is
Lemma~\ref{lem:B.4}(6).  Seeds with algebraic coefficients exist because
$\overline{\mathbb F(a)}\otimes_{\mathbb F}\mathbb F(C)$ is dense in
$\cG_{\Ci}(C)$ (Lemma~\ref{lem:B.1}, and density of $\overline{\mathbb
F(a)}$ in $\Ci$).

\emph{Transport along the orbit.}  For $x\in U$ and $i\ge0$ put
$T_i(z)=\Phi(x,a_i)^{-1}z^{[Q]}$ on $\Ci^n$.  Each $T_i$ is additive, and
$\|T_i(z)\|\le K\|z\|^Q$.  If $S\in\Ci(C)^n$ is regular at $a_{i+1}$, then
$\sigma S$ is regular at $a_i$ and $(\sigma S)(a_i)=S(a_{i+1})^{[Q]}$, because
$f(a_{i+1})^Q=f(a_i)$ for $f\in\mathbb F[C^{\mathrm{aff}}]$.  By induction on
$j$, if $R_0$ is regular at $a_{i+j}$ then $R_{j,x}$ is regular at $a_i$ and
\begin{equation}\label{eq:5.4}
  R_{j,x}(a_i)=T_i\circ T_{i+1}\circ\dots\circ T_{i+j-1}\bigl(R_0(a_{i+j})\bigr),
  \qquad\gamma_i=T_i\circ\dots\circ T_{i+j-1}(\gamma_{i+j}).
\end{equation}
The points $a_k$ are pairwise distinct (Lemma~\ref{lem:3.1}) and $R_0$ has
finitely many poles, so $R_0$ is regular at $a_k$ for $k\ge k_0$.

\emph{Proof of (2).}  In the Gauss norm,
$R_{j,x}-g_x=\Phi^{-1}_{(j)}(x,T)\,\sigma^j(R_0-g_x)$ has norm at most
$K^{1+Q+\dots+Q^{j-1}}\|R_0-g_x\|^{Q^j}=\kappa(\|R_0-g_x\|/\kappa)^{Q^j}$, and
$\|R_0-g_x\|\le\max(\|R_0-g\|,\|g-g_x\|)<\kappa$; so $R_{j,x}\to g_x$.  For
the values, let $\varepsilon>0$ and choose $N$ with $\|G_{x,w_0,N}-g_x\|\le
\varepsilon$ and $\|G_{x,w_0,N}(a_k)-\gamma_k\|\le\varepsilon$ for all $k$
(\eqref{eq:B.2}).  Each coordinate of the rational vector
$f=R_0-G_{x,w_0,N}$ is $0$ or satisfies $|f_m(a_k)|\to\|f_m\|$
(Lemma~\ref{lem:B.5}), so
\[
  \limsup_{k\to\infty}\|R_0(a_k)-\gamma_k\|\le\max(\|R_0-g_x\|,\varepsilon).
\]
Taking $\varepsilon<\kappa$, there are $\kappa'<\kappa$ and $k_1\ge k_0$ with
$\|R_0(a_k)-\gamma_k\|\le\kappa'$ for $k\ge k_1$.  By~\eqref{eq:5.4}
and the additivity of the $T_k$, for $i+j\ge k_1$
\[
  \|R_{j,x}(a_i)-\gamma_i\|\le K^{1+Q+\dots+Q^{j-1}}(\kappa')^{Q^j}
  =\kappa(\kappa'/\kappa)^{Q^j}\longrightarrow0\quad(j\to\infty).
\]
So $g_{x,i}=\lim_jR_{j,x}(a_i)$ exists and equals $\gamma_i=g_x(a_i)$, for
every admissible $R_0$.

\emph{Proof of (3)--(5).}  (3) is the recursion of the $\gamma_i$.  For (4),
in the first case $\delta_i=\|\gamma'_i-g_{x,i}\|$ satisfies, by the same
transport with the bound $K_1=K/2$ for $\|\Phi(x,a_k)^{-1}\|$,
$\delta_i\le K_1^{1+Q+\dots+Q^{j-1}}\delta_{i+j}^{Q^j}
=2^{-(1+Q+\dots+Q^{j-1})}\kappa\,(\delta_{i+j}/\kappa)^{Q^j}
\le2^{-(1+Q+\dots+Q^{j-1})}\kappa$ for all large $j$, so $\delta_i=0$; in the
second case the estimate of the proof of (2), with $\gamma'$ in place of
$\gamma$, gives $\lim_jR_{j,x}(a_i)=\gamma'_i$, and this limit is $g_{x,i}$.  (5) is Lemma~\ref{lem:B.4}(1) and
Lemma~\ref{lem:B.5}, since $g_{x,i}=g_x(a_i)$.
\end{proof}

\begin{proof}[Proof of Theorem~B]
By Lemma~\ref{lem:5.4}(2), the hypothesis $y(\xi)=g_{\xi,0}$ says that
$y(\xi)$ is the value at the marking of the local continuation $g_x$ at
$x=\xi$, and on $U$ the incidence is $\cI\cap U=\{x\in X_a\cap U:\
y(x)=g_x(a_0)\}$.  Apply $\psi$ (Lemma~\ref{lem:5.2}) and pass to
$\xi'$ (Lemma~\ref{lem:5.3}).  The result is an instance of
Section~\ref{sec:4}: the finite field $\mathbb F$ with $Q$ elements, the
curve $C$, the embedding $\iota'$ of $c$ into $\Ci$ with marking $a'$, the
system $\sigma g=\Phi'(x',T)g$, rational over $\mathbb F$, with the given
branch $\psi(g)$, and the tuple $\psi(\xi')$, which contains the marking, all
the coefficient data, the further parameters and the observation
$y=\psi(g_{\xi,0})=\psi(g)(a')$.  The marking is good, by the hypothesis of
Theorem~B and $\Phi'(\xi',T)=\Phi(\xi,t)$.  The locus of $\psi(\xi')$ over
$\mathbb F$ is $X'$, of dimension $m$; the functional transcendence degree is
\[
  \trdeg_{\Ci(C)}\Ci(C)(\psi g)=\trdeg_{\mathbb C_w(C)}\mathbb C_w(C)(g)=D,
\]
because $\psi$ is a field isomorphism $\cG_w\to\cG_{\Ci}(C)$ carrying
$\mathbb C_w(C)$ onto $\Ci(C)$.  By Lemma~\ref{lem:5.4}(2) and the
agreement of presentations in its proof, $\psi$ carries the incidence
$\cI\cap U$ onto the incidence of Theorem~A on the fixed-marking fibre of
$X'$ near $\psi(\xi')$, and by Lemma~\ref{lem:5.3} and the paragraph
after Lemma~\ref{lem:5.2}, $\psi$ induces an isomorphism of the analytic local rings of the
reduced germs at $\xi$ and at $\psi(\xi')$.  Theorem~A now gives: every
local irreducible component of $\cI$ at $\xi$ has dimension $m-1-D$;
$m=1+D+p_0$; and there is a set $I$ of $D$ observation coordinates with
$\{y-g_{x,0}=0\}=\{(y-g_{x,0})_I=0\}$ as germs at $\xi$ on $X_a$.  A
coordinate is a linear combination of the comparison equations, which gives
the last sentence of Theorem~B.
\end{proof}

The proof gives more than the statement of Theorem~B: the cut-out is by
$D$ observation coordinates; and when the coefficients of $\Phi$ lie in
$\mathbb F$, the inequality~\eqref{eq:4.4} holds at $w$ for every
algebraic locus $X_0$ over $\mathbb F$ containing $\xi$ that carries a
regular parameter presentation, by Lemma~\ref{lem:5.2} and
Theorem~A.

\part{The Carlitz module at the infinite place}
In Sections~\ref{sec:7}--\ref{sec:9} capital letters such as
$B$, $C$, $E$, $F$, $G$, $N$ and $P$ also denote polynomials, integers and
constants of the proofs, and labels such as (Fld), (F1), (G), (I), (R),
(P1), (N1) and (U1) name conditions; they do not refer to the lettered
theorems of Section~\ref{sec:1}.

\section{Denis's conjecture for the Carlitz module}
\label{sec:6}

Theorem~\ref{thm:C} follows from two statements about the Anderson
generating functions $f_u$: a comparison at the leg, which bounds the
transcendence degree of the special values from below by that of the
functions, and a Kummer-type computation of the latter.  The comparison is
a case of Theorem~A.

\subsection{The leg system}
\label{sec:6.1}

For $u\in\Ci$ put $g_u=(t-\theta)f_u$.  It converges on $|t|<\vth^q$, and
\begin{equation}\label{eq:6.1}
  g_u^{(1)}=(t-\theta^q)\bigl(g_u+\eC(u)\bigr),\qquad g_u(\theta)=-u .
\end{equation}
Indeed $f_u^{(1)}=(t-\theta)f_u+\eC(u)$, and every term of
$f_u=\sum_hu^{q^h}/(D_h(\theta^{q^h}-t))$ with $h\ge1$ is regular at
$t=\theta$, while the term $h=0$ gives $(t-\theta)u/(\theta-t)=-u$.  The
map $u\mapsto g_u$ is $\Fq$-linear.  Iterating~\eqref{eq:6.1}, with
$\Lambda_N(t)=\prod_{i=1}^N(t-\theta^{q^i})$, gives
$g_u^{(N)}=\Lambda_N(t)\,g_u+(\text{a polynomial in }t\text{ and }
\eC(u)^{q^{i}})$, with no denominator, and at $t=\theta$
\begin{equation}\label{eq:6.2}
  g_u^{(N)}(\theta)=\bigl(g_u(\theta^{1/q^N})\bigr)^{q^N},
\end{equation}
because $\theta^{1/q^N}$ lies in the disc of convergence.  This is the
transport along the backward orbit of the leg (move~(2) of
Section~\ref{sec:3.5}).

\subsection{The leg comparison}

\begin{theorem}[comparison at the leg]
\label{thm:6.1}
For every finite field $\Fq$, every $n\ge0$ and every
$u=(u_1,\dots,u_n)\in\Ci^n$,
\[
  \trdeg_{\Ci(t)}\Ci(t)\bigl(f_{u_1},\dots,f_{u_n}\bigr)\ \le\
  \trdeg_k k\bigl(u_1,\dots,u_n,\eC(u_1),\dots,\eC(u_n)\bigr),
\]
where the left side is computed in the field of Laurent series
$\Ci((t))$.
\end{theorem}

No independence hypothesis on $u$ is needed.

\begin{proof}
For $n=0$ there is nothing to prove.  We apply Theorem~A of
Section~\ref{sec:4} with $\mathbb F=\Fq$, $Q=q$, $C=\mathbb P^1$ with
affine coordinate $t$ (the curve variable $T$ of Section~\ref{sec:4}), and
the embedding $\Fq(t)\to\Ci$, $t\mapsto\theta$;
the marking is $a=\theta$, which is transcendental over $\Fq$, so
$a_i=\theta^{1/q^i}$.

\emph{The system.}  Put $e=(\eC(u_1),\dots,\eC(u_n))$ and let
$G=(g_{u_1},\dots,g_{u_n},1)^{\mathrm t}$.  By~\eqref{eq:6.1},
$\sigma G=G^{(1)}=\Phi\,G$ with
\[
  \Phi(x,t)=\begin{pmatrix}(t-x_0^{\,q})\,I_n&(t-x_0^{\,q})\,x_Y\\0&1
  \end{pmatrix},\qquad
  \Phi(x,t)^{-1}=\begin{pmatrix}(t-x_0^{\,q})^{-1}I_n&-x_Y\\0&1
  \end{pmatrix},
\]
evaluated at $x_0=\theta$ and $x_Y=e$; this is an affine system, written with
the constant coordinate~$1$ as Section~\ref{sec:4.1} allows.  Both
matrices are regular at $t=a_i$ for every $i\ge0$, since
$a_i=\theta^{1/q^i}\ne\theta^q$; so the marking is good
(Definition~\ref{def:4.1}).  The single denominator $t-x_0^{\,q}$ does not
vanish at $(\theta,a_i)$ for any $i\ge0$, and $\Phi(\theta,a_i)$ is invertible,
so the matrices $\Phi^{\pm1}(x,t)$ form a regular parameter presentation of
the branch on the locus $X$ below.

\emph{The branch.}  Each $g_{u_i}$ converges on $|t|<\vth^q$, a disc
containing the closed unit disc and every $a_i$ (since
$|a_i|=\vth^{1/q^i}\le\vth$); so $G$ lies in the Gauss field of
$\mathbb P^1$ over $\Ci$.  Its branch values at the $a_i$ are its ordinary
values.  Indeed, write $\|h\|_\rho$ for the supremum of a power series $h$
on $|t|\le\rho$; for $\rho\ge1$ one has $\|\sigma h\|_\rho\le\|h\|_\rho^{\,q}$.
On $|t|\le\vth$ one has $|t-\theta^q|=\vth^q$, and the last coordinate of
$G$ is exact, so the iteration $H\mapsto\Phi^{-1}\sigma H$ of the local
continuation (Definition~\ref{def:4.2}) satisfies
$\|G-\Phi^{-1}\sigma H\|_\vth\le\vth^{-q}\|G-H\|_\vth^{\,q}$ for every column
$H$ whose last coordinate is $1$.  Started from a polynomial truncation of
$G$ of sufficiently high degree, so that $\|G-H\|_\vth<\vth^{q/(q-1)}$, it
therefore converges to $G$ uniformly on $|t|\le\vth$, and the value
of the branch at the marking is $G(\theta)=(-u_1,\dots,-u_n,1)$
by~\eqref{eq:6.1}.  The same estimate holds, with the same constant, for
$\Phi(x,t)$ at every point $x$ of the fixed-marking fibre, because the
denominator $t-\theta^q$ does not involve $x_Y$; so the branch $G_x$ is
defined by the local continuation (Definition~\ref{def:4.2}) on a
neighbourhood of $\xi$ in that fibre, as Definition~\ref{def:4.1} requires.

\emph{The tuple.}  Take $\xi=(\theta,e,-u)$: the coordinate of the marking,
the coefficient data $e$ of $\Phi$ (the entry $\theta^q$ is a polynomial in
$\theta$), and the observation $y=(-u_1,\dots,-u_n)$ (the last entry $1$ of $G(\theta)$ is the appended constant coordinate).  Its locus $X$ over
$\Fq$ has
\[
  \dim X=\trdeg_{\Fq}\Fq(\theta,u,e)=1+\trdeg_kk(u,\eC(u)),
\]
because $\theta$ is transcendental over $\Fq$.  The functional degree is
\[
  D=\trdeg_{\Ci(t)}\Ci(t)(g_{u_1},\dots,g_{u_n})
   =\trdeg_{\Ci(t)}\Ci(t)(f_{u_1},\dots,f_{u_n}),
\]
since $g_{u_i}=(t-\theta)f_{u_i}$; the field $\Ci(t)(f_{u_1},\dots,f_{u_n})$
lies in the fraction field of the Tate algebra, which is contained both in
the Gauss field and in $\Ci((t))$, so the two computations of $D$ agree.

\emph{Conclusion.}  The point $\xi$ lies in the incidence, since
$E(\xi)=y(\xi)-G_\xi(a)=0$, so the incidence germ at $\xi$ has dimension at
least $0$.  The inequality~\eqref{eq:4.4} of Theorem~A with $X_0=X$
gives $\dim X\ge1+D$, that is,
$\trdeg_kk(u,\eC(u))\ge\trdeg_{\Ci(t)}\Ci(t)(f_{u_1},\dots,f_{u_n})$.
\end{proof}

\subsection{The Kummer input}

Let $\omega=f_{\pit}$; it satisfies $\omega^{(1)}=(t-\theta)\omega$.

\begin{proposition}\label{prop:6.2}
Let $\Fq$ be a finite field, $n\ge0$, and $u_1,\dots,u_n\in\Ci$.
\begin{enumerate}[label=(\alph*)]
\item If $\pit,u_1,\dots,u_n$ are linearly independent over $k$, then
$\omega,f_{u_1},\dots,f_{u_n}$ are algebraically independent over
$\Ci(t)$.
\item If $u_1,\dots,u_n$ are linearly independent over $k$, then
$f_{u_1},\dots,f_{u_n}$ are algebraically independent over $\Ci(t)$.
\end{enumerate}
\end{proposition}

The proof is given in Appendix~\ref{sec:C}; we outline it.

\begin{proof}[Outline]
For (a) the base is a perfect field $F'\ni\theta$ containing the
$\eC(u_i)$, with the twist $\sigma$ on $F'(t)$; we take $F'=\Ci$.  A minimal algebraic
relation among $\omega,f_{u_1},\dots,f_{u_n}$ is a semi-invariant of an
affine twist; a semi-invariant of minimal degree is an additive polynomial
with twist-invariant coefficients; an inseparable additive relation is
reduced to a separable one because $t$ is a $p$-basis of $F'(t)$ fixed by
the twist; and an element of the fraction field of the Tate algebra fixed
by the twist lies in $\Fq(t)$ (Lemma~\ref{lem:3.6}).  A final residue
computation at the poles turns the resulting linear relation over $\Fq(t)$
into a $k$-linear relation among $\pit,u_1,\dots,u_n$, which the hypothesis
excludes.  The functional transcendence of $\omega$ is proved elementarily,
and no theorem on the transcendence of numbers is used.  Part (b) follows
from (a) by a case distinction on whether $\pit$ lies in the $k$-span of
the $u_i$.
\end{proof}

When the $\eC(u_i)$ are algebraic, the statement over $\kbar(t)$ is part of
Papanikolas's theory: for his functions $\Omega_C$ and $L_\alpha$
\cite[\S6.1]{Pap08} it is \cite[Theorem~4.3.1(c), Proposition~4.3.3 and
Theorem~6.3.2(c)]{Pap08}, with \cite[Lemma~6.4.1]{Pap08} for general
logarithms; Hardouin gave a Kummer-type criterion
for difference equations in positive characteristic in Tannakian form
\cite[Theorem~2.1 and \S3]{Har}.

\subsection{Proofs of \texorpdfstring{Theorem~\ref{thm:C} and
Corollary~\ref{cor:C.1}}{Theorem C and Corollary C.1}}

\begin{proof}[Proof of Theorem~\ref{thm:C}]
Let $u_1,\dots,u_n$ be linearly independent over $k$.  By
Proposition~\ref{prop:6.2}(b) the left side of Theorem~\ref{thm:6.1} is
$n$, so $\trdeg_kk(u,\eC(u))\ge n$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:C.1}]
Theorem~\ref{thm:C} with $n=1$ and $u_1=1$ gives that $\eC(1)$ is
transcendental over $k$; so $1$ and $\eC(1)$ are linearly independent over
$k$.  Theorem~\ref{thm:C} with $n=2$ and $(u_1,u_2)=(1,\eC(1))$ gives
$\trdeg_kk(\eC(1),\eC(\eC(1)))\ge2$.
\end{proof}

\subsection{The algebraic closure of \texorpdfstring{$k(\pit)$}{k(pi)}}
\label{sec:6.5}

For a subfield $K$ of $\Ci$ containing $k$ we write $\overline{K}$ for the
set of elements of $\Ci$ that are algebraic over $K$.  Since $\Ci$ is
algebraically closed, $\overline{K}$ is an algebraic closure of $K$.  It is
a subfield of $\Ci$ containing $K$, it has the same transcendence degree over $k$ as $K$, and every element
of $\Ci$ algebraic over $\overline{K}$ lies in $\overline{K}$.  In particular
$\overline{k}=\kbar$, and $\kbar(\pit)\subseteq\overline{k(\pit)}$.  The
inclusion is strict: $\pit$ is transcendental over $k$ (Wade \cite{Wad41}; it also follows from
Theorem~\ref{thm:C}, see the proof below),
so $\kbar(\pit)$ is a field of rational functions in $\pit$ over $\kbar$, in
which $\pit$ has no square root, because $\pit$ has order $1$ at the place
$\pit=0$; but a square root of $\pit$ lies in $\overline{k(\pit)}$.

\begin{corollary}\label{cor:6.3}
For every finite field $\Fq$ the following hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $\{u\in\overline{k(\pit)}:\eC(u)\in\overline{k(\pit)}\}=k\pit$.
\item $\trdeg_kk\bigl(\pit,\eC(d\pit^2)\bigr)=2$ for every $d\in\kbar$ with
  $d\ne0$.
\item $\eC(\pit w)\notin\overline{k(\pit)}$ for every
  $w\in\overline{k(\pit)}$ with $w\notin k$; in particular for every
  $w\in\bigl(\ki\cap\overline{k(\pit)}\bigr)\setminus k$.
\item $\{u\in\kbar(\pit):\eC(u)\in\kbar(\pit)\}=k\pit$.
\end{enumerate}
\end{corollary}

\begin{proof}
Put $F=\overline{k(\pit)}$.  We have $\eC(\pit)=0$ and $\pit\ne0$, since
$v(\pit)=-q/(q-1)$ (Section~\ref{sec:7.1.4}).
Theorem~\ref{thm:C} with $n=1$ and $u_1=\pit$ gives
$\trdeg_kk(\pit)=\trdeg_kk(\pit,\eC(\pit))\ge1$, so $\pit$ is transcendental
over $k$ and $\trdeg_kF=\trdeg_kk(\pit)=1$.

(i) Let $u\in F$ with $\eC(u)\in F$, and suppose that $u\notin k\pit$.  Since
$\pit\ne0$, the numbers $\pit,u$ are linearly independent over $k$, and
Theorem~\ref{thm:C} with $n=2$ gives
$\trdeg_kk\bigl(\pit,u,\eC(\pit),\eC(u)\bigr)\ge2$.  This field is contained in
$F$, whose transcendence degree over $k$ is $1$: a contradiction.  So
$u\in k\pit$.  Conversely, let $u=c\pit$ with $c=a/b$, where $a,b\in A$ and
$b\ne0$.  Then $u\in F$, and by Lemma~\ref{lem:7.6}(a)
\[
  C_b\bigl(\eC(u)\bigr)=\eC(bu)=\eC(a\pit)=C_a\bigl(\eC(\pit)\bigr)=C_a(0)=0 .
\]
Since $C_b$ is a polynomial with coefficients in $A$ of degree
$q^{\deg b}\ge1$ (Section~\ref{sec:7.1.4}), $\eC(u)$ is algebraic over
$k$, so $\eC(u)\in\kbar\subseteq F$.

(ii) Let $d\in\kbar$, $d\ne0$, and put $u=d\pit^2$; then $u\in F$.  If
$u=c\pit$ with $c\in k$, then $\pit=c/d$ would be algebraic over $k$; so
$u\notin k\pit$, and by (i) $\eC(u)\notin F$.  Thus $\eC(u)$ is transcendental
over $k(\pit)$, and since $\pit$ is transcendental over $k$,
$\trdeg_kk(\pit,\eC(u))=2$.

(iii) Let $w\in F$ with $w\notin k$, and put $u=\pit w\in F$.  If $u=c\pit$
with $c\in k$, then $w=c$, since $\pit\ne0$; so $u\notin k\pit$, and
$\eC(u)\notin F$ by (i).

(iv) Since $\kbar(\pit)\subseteq F$, (i) shows that the set in (iv) is
contained in $k\pit$.  Conversely, for $c\in k$ we have $c\pit\in\kbar(\pit)$,
and $\eC(c\pit)\in\kbar\subseteq\kbar(\pit)$ by the proof of (i).
\end{proof}

\subsection{Consequences of Theorem~\ref{thm:C} for values at algebraic
points}
\label{sec:6.6}

This subsection derives from Theorem~\ref{thm:C} a statement on the
fields generated by $\pit$ and by values of $\eC$ at algebraic points, and
compares it with the results of
Sections~\ref{sec:7}--\ref{sec:9}, whose proofs do not use
Theorem~\ref{thm:C}.  The notation $\overline{K}$ is that of
Section~\ref{sec:6.5}.

\begin{lemma}\label{lem:6.4}
Let $w_1,\dots,w_m\in\Ci$ and let $\alpha\in kw_1+\dots+kw_m$.  Then
$\eC(\alpha)$ is algebraic over $k\bigl(\eC(w_1),\dots,\eC(w_m)\bigr)$.  In
particular $\eC(c\pit)\in\kbar$ for every $c\in k$.
\end{lemma}

\begin{proof}
Write $\alpha=\sum_ic_iw_i$ with $c_i\in k$, and choose $D\in A$, $D\ne0$,
with $a_i=Dc_i\in A$ for every $i$.  Since $\eC$ is additive, and by
Lemma~\ref{lem:7.6}(a),
\[
  C_D\bigl(\eC(\alpha)\bigr)=\eC(D\alpha)=\sum_i\eC(a_iw_i)
  =\sum_iC_{a_i}\bigl(\eC(w_i)\bigr)=:\beta ,
\]
and $\beta\in K:=k(\eC(w_1),\dots,\eC(w_m))$ because each $C_{a_i}$ has
coefficients in $A$.  The polynomial $C_D(X)-\beta\in K[X]$ has degree
$q^{\deg D}\ge1$ (Section~\ref{sec:7.1.4}), so it is nonzero, and
$\eC(\alpha)$ is one of its roots.  For the last assertion take $m=1$ and
$w_1=\pit$, and use $\eC(\pit)=0$.
\end{proof}

We use the following elementary fact twice.  If $y_1,\dots,y_N\in\Ci$, and a
subfield $L\subseteq\Ci$ with $\trdeg_kL\ge N$ is algebraic over
$k(y_1,\dots,y_N)$, then $y_1,\dots,y_N$ are algebraically independent over
$k$.  Indeed $\trdeg_kk(y_1,\dots,y_N)=\trdeg_kk(y_1,\dots,y_N)L\ge\trdeg_kL
\ge N$, while some subset of $\{y_1,\dots,y_N\}$ is a transcendence basis of
$k(y_1,\dots,y_N)$ over $k$; so that subset is the whole set and has $N$
elements.

\begin{proposition}\label{prop:6.5}
Let $\Fq$ be a finite field, let $m\ge0$, let $z_1,\dots,z_m\in\kbar$, and put
$x_i=\eC(z_i)$, $V=kz_1+\dots+kz_m$,
\[
  F=\overline{k(\pit,x_1,\dots,x_m)},\qquad E=\overline{k(x_1,\dots,x_m)} .
\]
Let $z_{i_1},\dots,z_{i_r}$ be a basis of $V$ over $k$ chosen among
$z_1,\dots,z_m$ (so $r=\dim_kV$; $r=0$ if $V=0$).
\begin{enumerate}[label=\textup{(\alph*)}]
\item The $r+1$ numbers $\pit,x_{i_1},\dots,x_{i_r}$ are algebraically
  independent over $k$.  Moreover $F=\overline{k(\pit,x_{i_1},\dots,x_{i_r})}$,
  $E=\overline{k(x_{i_1},\dots,x_{i_r})}$, $\pit\notin E$, and
  $E\cap(\kbar+k\pit)=\kbar$.
\item If $u\in F$ and $u\notin V+k\pit$, then the $r+2$ numbers
  $\pit,x_{i_1},\dots,x_{i_r},\eC(u)$ are algebraically independent over $k$;
  in particular $\eC(u)\notin F$.
\item $\{u\in F:\eC(u)\in F\}=V+k\pit$, and
  $\{u\in F:\eC(u)\in\kbar\}=k\pit$.
\item $\{u\in E:\eC(u)\in E\}=V$, and $\{u\in E:\eC(u)\in\kbar\}=\{0\}$.
\end{enumerate}
\end{proposition}

\begin{proof}
Write $z_b=(z_{i_1},\dots,z_{i_r})$ and $x_b=(x_{i_1},\dots,x_{i_r})$.  As in
the proof of Corollary~\ref{cor:6.3}, $\pit\ne0$, $\eC(\pit)=0$, and
$\pit$ is transcendental over $k$.  Each $z_j$ lies in $V$, so by
Lemma~\ref{lem:6.4} each $x_j$ is algebraic over $k(x_b)$.  Hence
$k(\pit,x_1,\dots,x_m)$ is algebraic over $k(\pit,x_b)$ and
$k(x_1,\dots,x_m)$ is algebraic over $k(x_b)$, which gives the two equalities
of fields in (a), and shows that $F$ is algebraic over $k(\pit,x_b)$.

(a) The numbers $z_{i_1},\dots,z_{i_r},\pit$ are linearly independent over
$k$: in a relation $\sum_jc_jz_{i_j}+c\pit=0$ with coefficients in $k$, $c=0$
because $\pit\notin\kbar$, and then every $c_j=0$.  Theorem~\ref{thm:C}
with $n=r+1$ gives
$\trdeg_kk(z_b,\pit,x_b,\eC(\pit))\ge r+1$.  This field equals
$k(z_b,\pit,x_b)$, which is algebraic over $k(\pit,x_b)$ because the $z_{i_j}$
lie in $\kbar$.  By the elementary fact above, $\pit,x_b$ are algebraically
independent over $k$.  If $\pit$ lay in $E$, it would be algebraic over
$k(x_b)$, contradicting this independence; so $\pit\notin E$.  Finally, if
$\alpha+c\pit\in E$ with $\alpha\in\kbar$ and $c\in k$, $c\ne0$, then
$\pit=c^{-1}\bigl((\alpha+c\pit)-\alpha\bigr)\in E$, which is impossible; so
$E\cap(\kbar+k\pit)=\kbar$; the other inclusion holds because
$\kbar\subseteq E$.

(b) Let $u\in F$ with $u\notin V+k\pit$.  The $r+2$ numbers
$z_{i_1},\dots,z_{i_r},\pit,u$ are linearly independent over $k$: in a
relation $\sum_jc_jz_{i_j}+c\pit+c'u=0$, $c'=0$ because $u\notin V+k\pit$,
and then $c=0$ and every $c_j=0$ as in (a).  Theorem~\ref{thm:C} with
$n=r+2$ gives
$\trdeg_kk\bigl(z_b,\pit,u,x_b,\eC(\pit),\eC(u)\bigr)\ge r+2$.  This field is
algebraic over $k(\pit,x_b,\eC(u))$: the $z_{i_j}$ lie in $\kbar$, $\eC(\pit)=0$,
and $u\in F$ is algebraic over $k(\pit,x_b)$.  By the elementary fact,
$\pit,x_b,\eC(u)$ are algebraically independent over $k$.  So $\eC(u)$ is
transcendental over $k(\pit,x_b)$, and therefore does not lie in $F$, which is
algebraic over $k(\pit,x_b)$.

(c) Let $u=\alpha+c\pit$ with $\alpha\in V$ and $c\in k$.  Then $u\in F$, since
$V\subseteq\kbar$.  By additivity,
$\eC(u)=\eC(\alpha)+\eC(c\pit)$; here $\eC(\alpha)$ is algebraic over
$k(x_1,\dots,x_m)$ by Lemma~\ref{lem:6.4}, and $\eC(c\pit)\in\kbar$.  So
$\eC(u)$ is algebraic over $k(x_1,\dots,x_m)\subseteq F$, and $\eC(u)\in F$.
Conversely, if $u\in F$ and $\eC(u)\in F$, then $u\in V+k\pit$ by (b).  This
proves the first equality.  For the second, $k\pit\subseteq F$ and
$\eC(k\pit)\subseteq\kbar$ by Lemma~\ref{lem:6.4}.  Conversely, let
$u\in F$ with $\eC(u)\in\kbar$.  Since $\kbar\subseteq F$, the first equality
gives $u=\alpha+c\pit$ with $\alpha\in V$ and $c\in k$, and then
$\eC(\alpha)=\eC(u)-\eC(c\pit)\in\kbar$.  If $\alpha\ne0$, then
Theorem~\ref{thm:C} with $n=1$ and $u_1=\alpha$ gives
$\trdeg_kk(\alpha,\eC(\alpha))\ge1$, which is false because $\alpha$ and
$\eC(\alpha)$ lie in $\kbar$.  So $\alpha=0$ and $u\in k\pit$.

(d) Let $\alpha\in V$.  Then $\alpha\in\kbar\subseteq E$, and $\eC(\alpha)$ is
algebraic over $k(x_1,\dots,x_m)$ by Lemma~\ref{lem:6.4}, so
$\eC(\alpha)\in E$.  Conversely, let $u\in E$ with $\eC(u)\in E$.  Since
$E\subseteq F$, (c) gives $u=\alpha+c\pit$ with $\alpha\in V$ and $c\in k$; then
$u\in E\cap(\kbar+k\pit)=\kbar$ by (a), so $c\pit=u-\alpha\in\kbar$, and $c=0$.
So $u\in V$.  For the second equality, $\eC(0)=0\in\kbar$; and if $u\in E$ with
$\eC(u)\in\kbar\subseteq E$, then $u\in V\subseteq\kbar$ by the first equality,
and $u=0$ by the argument at the end of (c).
\end{proof}

For $m=0$ we have $V=0$, $F=\overline{k(\pit)}$ and $E=\kbar$, and (c) is
Corollary~\ref{cor:6.3}(i).  The first assertion of (a), for $r\ge1$,
is the statement of \cite[v2, Theorem~4]{Tod26}, recalled in
Section~\ref{sec:1.4}; without $\pit$ it is the analogue of the
Lindemann--Weierstrass theorem due to Thiery \cite{Thi95}.
We include the deduction of (a) from Theorem~\ref{thm:C} because (d) and
Corollary~\ref{cor:6.6} use it.

\begin{corollary}\label{cor:6.6}
Let $\Fq$ be a finite field, let $z\in\kbar$ with $z\ne0$, and let
$R\in\kbar(X)$ be a nonconstant rational function.  Then $R(\eC(z))$ is
defined, and the three numbers $\pit$, $\eC(z)$ and $\eC\bigl(R(\eC(z))\bigr)$
are algebraically independent over $k$.
\end{corollary}

\begin{proof}
Put $x=\eC(z)$, and apply Proposition~\ref{prop:6.5} with $m=1$ and
$z_1=z$; then $V=kz$, $r=1$, and by (a) $\pit$ and $x$ are algebraically
independent over $k$.  In particular $x$ is transcendental over $\kbar$.
Write $R=P/Q$ with $P,Q\in\kbar[X]$ coprime and $Q\ne0$.  Then $Q(x)\ne0$, so
$u=R(x)$ is defined, and $u\in\kbar(x)\subseteq E$.  If $u=\beta\in\kbar$, then
$x$ would be a root of $P-\beta Q$, which is a nonzero polynomial because $R$
is not constant; this contradicts the transcendence of $x$.  So $u\notin\kbar$,
and by Proposition~\ref{prop:6.5}(a), $u\notin\kbar+k\pit\supseteq
V+k\pit$.  Since $u\in E\subseteq F$, Proposition~\ref{prop:6.5}(b)
gives the assertion.
\end{proof}

\begin{remark}[Comparison with
Sections~\ref{sec:7}--\ref{sec:9}]\label{rem:6.7}
Theorem~\ref{thm:C}, through Proposition~\ref{prop:6.5} and
Corollary~\ref{cor:6.6}, implies several of the results of
Sections~\ref{sec:7}--\ref{sec:9} in stronger forms.  The proofs given in those sections use
neither Theorem~\ref{thm:C} nor the incidence formula, and we keep them
for that reason.  Let $\cL=\{u\in\Ci:\eC(u)\in\kbar\}$ be as in
Corollary~\ref{cor:8.5}.
\begin{enumerate}[label=\textup{(\arabic*)}]
\item \emph{Corollary~\ref{cor:8.4}} is Theorem~\ref{thm:C} with
  $n=1$ and $u_1=z$: since $z$ is algebraic over $k$, the inequality
  $\trdeg_kk(z,\eC(z))\ge1$ says that $\eC(z)$ is transcendental.
\item \emph{Theorems~\ref{thm:7.1} and~\ref{thm:7.2}.}  By
  Corollary~\ref{cor:6.6} with $R=X$, for every nonzero $a\in\kbar$ the
  numbers $\pit$, $\eC(a)$ and $\eC(\eC(a))$ are algebraically independent
  over $k$; Theorem~\ref{thm:7.2} is the case $a=1$, and this case also
  strengthens Corollary~\ref{cor:C.1} by the period $\pit$.
  Theorem~\ref{thm:F}, applied to the Carlitz module (rank $1$, with
  $E_C=k$), gives more: the iterates $\eC(a),\eC(\eC(a)),\dots$ are
  algebraically independent over the field $B_C\supseteq\kbar(\pit)$ defined
  there.
\item \emph{Corollary~\ref{cor:8.3}.}  Take $R=\varphi^{p^c}=\sum_i
  r_i^{\,p^c}X^{p^cq^i}$ in Corollary~\ref{cor:6.6}; it is not constant,
  because $\varphi\ne0$ and $\varphi$ has no constant term.  So $\pit$,
  $\eC(z)$ and $\eC\bigl(\varphi(\eC(z))^{p^c}\bigr)$ are algebraically
  independent over $k$.
\item \emph{Corollary~\ref{cor:9.1}.}  With $R=X^{p^c}$, the numbers
  $\pit$, $\eC(z)$ and $\eC(\eC(z)^{p^c})$ are algebraically independent over
  $k$.  With $z=1$ and $R=X^2$, the number $\eC(\eC(1)^2)$ is transcendental
  over $k$ for every $q$, odd or even, and is algebraically independent of
  $\pit$ and $\eC(1)$.
\item \emph{Proposition~\ref{prop:9.7}.}  Let $f\in A[X]$ be
  nonconstant.  With $z=1$ and $R=f$, the number $\eC(f(\eC(1)))$ is
  transcendental over $k$, and algebraically independent of $\pit$ and
  $\eC(1)$; so it is not algebraic over $k$ of any degree.  This needs neither
  the hypothesis $f'\ne0$ nor the bound on the degree in
  Proposition~\ref{prop:9.7}, and for odd $q$ it gives that
  $\eC(\eC(1)^2)$ is transcendental over $k$.
\item \emph{Theorem~\ref{thm:9.2}.}  Apply
  Proposition~\ref{prop:6.5} with $m=1$ and $z_1=1$, so that $V=k$.  By
  (d), $\overline{k(\eC(1))}\cap\cL=\{0\}$; since
  $k+k\,\eC(1)\subseteq\overline{k(\eC(1))}$, this implies
  $\bigl(k+k\,\eC(1)\bigr)\cap\cL=\{0\}$, which is
  Theorem~\ref{thm:9.2}.  By (c), moreover,
  $\overline{k(\pit,\eC(1))}\cap\cL=k\pit$.
\item \emph{The example after Corollary~\ref{cor:8.6}.}  Let
  $z_1,z_2\in\kbar$, let $\varphi\in\kbar[X]$, and put
  $u=\eC(z_1)+\varphi(\eC(z_2))$.  Then $u\in\overline{k(\eC(z_1),\eC(z_2))}$,
  and Proposition~\ref{prop:6.5}(d) with $m=2$ shows that $\eC(u)$ is
  transcendental over $k$ unless $u=0$.  If $z_1$ and $z_2$ are linearly
  independent over $k$, then $u\ne0$, because $\eC(z_1)$ and $\eC(z_2)$ are
  algebraically independent over $k$ by (a).
  If $z_1$ and $z_2$ are nonzero and linearly dependent over $k$, write
  $z_2/z_1=a/b$ with $a,b\in A\setminus\{0\}$ and put $w=z_1/b$, so that
  $z_1=bw$ and $z_2=aw$.  By Lemma~\ref{lem:7.6}(a), $u=P(y)$ with
  $y=\eC(w)$ and $P(Y)=C_b(Y)+\varphi\bigl(C_a(Y)\bigr)\in\kbar[Y]$, and $y$ is
  transcendental over $\kbar$ by item~(1); so $u\ne0$ if and only if $P\ne0$.
  For instance $u=0$ when $z_2=-z_1$ and $\varphi=X$.  If
  $\varphi=\sum_{i\le m}r_iX^{q^i}$ with $r_m\ne0$, the two terms of $P$ have
  degrees $q^{\deg b}$ and $q^{m+\deg a}$, and
  $v(z_2)-v(z_1)=\deg b-\deg a$; so $P\ne0$ whenever $m\ne v(z_2)-v(z_1)$.
  Thus Theorem~\ref{thm:C} implies the example after
  Corollary~\ref{cor:8.6} in full, and for $z_1,z_2$ linearly independent
  over $k$ it gives the conclusion for every $\varphi\in\kbar[X]$.
\end{enumerate}
We do not know a deduction of Theorem~\ref{thm:8.2}, or of
Corollaries~\ref{cor:8.5} and~\ref{cor:8.6}, from
Theorem~\ref{thm:C}.  By
Proposition~\ref{prop:6.5}(c), it gives the conclusion of
Theorem~\ref{thm:8.2} for those regular factorial series $w$ that lie in
some field $\overline{k(\pit,\eC(z_1),\dots,\eC(z_m))}$ with
$z_1,\dots,z_m\in\kbar$ and do not lie in $k\pit$; the series
$\eC(z)=\sum_hz^{q^h}/D_h$ with $z\in\kbar$, $z\ne0$, is of this kind
(take $m=1$ and $z_1=z$; by (a), $\eC(z)\notin k\pit$).  For a
transcendental $w$ that is not known to lie in such a field,
Theorem~\ref{thm:C} with $n=1$ gives only
$\trdeg_kk(w,\eC(w))\ge1$, which says nothing about $\eC(w)$.
Corollary~\ref{cor:8.5} states which numbers are not regular factorial
series; Theorem~\ref{thm:C} contains no statement of this kind.
\end{remark}

\section{The tower \texorpdfstring{$\eC(\eC(1))$}{eC(eC(1))}: a self-contained proof of Theorem~\ref{thm:7.2}}
\label{sec:7}

\begin{theorem}\label{thm:7.1}
For every finite field $\Fq$ and every nonzero $a\in\kbar$, the number
$\eC(\eC(a))$ is transcendental over $k$.
\end{theorem}

\begin{theorem}\label{thm:7.2}
For every finite field $\Fq$, the number $\eC(\eC(1))$, an element of
$\ki\subset\Ci$, is transcendental over $k$.
\end{theorem}

Theorem~\ref{thm:7.2} is the case $a=1$ of Theorem~\ref{thm:7.1}.  We give it a
separate, self-contained proof in Section~\ref{sec:7}.  That proof uses
only the preliminaries of Section~\ref{sec:7.1} and none of the estimates of
Section~\ref{sec:8.2}; every estimate on the auxiliary construction in it is a degree count in $A$ (the
tail and norm steps use the valuation of $\ki$ and of the conjugates of $y$ in
$\Ci$), and it is the model for the proof of Theorem~\ref{thm:8.2}.

Theorem~\ref{thm:7.2} is the Carlitz analogue of the transcendence of $e^e$.
Over $\C$ the transcendence of $e^e$ follows from Schanuel's conjecture,
which is proved in the preprint \cite[Theorem~1.1]{OAI26}.  Theorem~\ref{thm:7.2} is proved here
directly and unconditionally over $\Fq(\theta)$, and its proof does not depend
on the complex result.  It decides Dion's disjunction in favour of its first
member, for every $q$.

\subsection{Preliminaries}
\label{sec:7.1}

\subsubsection{Valuations and degrees}

Let $v$ be the valuation of $\ki=\Fq((1/\theta))$ normalised by
$v(\theta)=-1$.  For $x\in\ki$ put $\deg x=-v(x)$, so that $\deg0=-\infty$,
$\deg x$ is the usual degree in $\theta$ when $x\in A\setminus\{0\}$, and
$\deg(x/x')=\deg x-\deg x'$ for $x,x'\in A\setminus\{0\}$.  Since $\ki$ is
complete, $v$ extends uniquely to the algebraic closure of $\ki$ and then to
its completion $\Ci$, which is algebraically closed; the extension is again
written $v$ \cite[Theorem~3.2.4/2 and Proposition~3.4.1/3]{BGR84}.
For $x\in\Ci$ and $r\ge0$ the map $x\mapsto x^{q^r}$ is additive, continuous
and injective, and $v(x^{q^r})=q^rv(x)$.  The same holds for $x\mapsto x^{p^c}$.

We use the ultrametric inequality $v(\sum x_i)\ge\min v(x_i)$, also for
convergent series, and the fact that equality holds when the minimum is
attained by exactly one term.  For $c\in\mathbb R$ the closed ball
$\{x\in\Ci:v(x)\ge c\}$ is an additive group and is closed under limits.

Let $\Omega\subset\Ci$ be a finite extension of $k$.  An
\emph{embedding} of $\Omega$ is a $k$-embedding $\sigma\colon\Omega\to\Ci$; the
inclusion is one of them, the \emph{marked} embedding.  There are finitely many
embeddings; each fixes $k$ pointwise, is a ring
homomorphism, and commutes with $x\mapsto x^{q^r}$.  An element of $\Ci$ is
\emph{integral over $A$} if it is a root of a monic polynomial with
coefficients in $A$.  The elements of $\Omega$ integral over $A$ form a ring
containing $A$, and an embedding maps them to elements integral over $A$.  For
every $x\in\kbar$ there is $a\in A\setminus\{0\}$ such that $ax$ is integral over
$A$: if $x^b+a_{b-1}x^{b-1}+\dots+a_0=0$ with $a_i\in k$, take for $a$ a common
denominator of the $a_i$; then $ax$ satisfies a monic equation with
coefficients $a^{b-i}a_i\in A$.

\subsubsection{Algebraic tools}

We use the following standard facts.

\begin{enumerate}[label=\textup{(F\arabic*)},leftmargin=3em]
\item\label{item:F1} For $e\ge1$, $\theta^{q^e}-\theta$ is the product of
  all monic irreducible polynomials in $A$ whose degree divides $e$, each
  occurring once: its derivative is $-1$, so it is squarefree, and a monic
  irreducible $P$ of degree $m$ divides it if and only if the class of $\theta$
  in $A/P\cong\mathbb F_{q^m}$ is fixed by $x\mapsto x^{q^e}$, that is, if and
  only if $m\mid e$.
\item\label{item:F2} \emph{Newton and Lagrange interpolation.}  Let
  $x_0,\dots,x_d$ be distinct elements of a field and let $P$ be a polynomial
  of degree at most $d$.  Then $P=\sum_{r=0}^d\gamma_r\prod_{i<r}(T-x_i)$ with
  \[
    \gamma_r=\sum_{s=0}^{r}\frac{P(x_s)}{\prod_{0\le i\le r,\ i\ne s}(x_s-x_i)}.
  \]
  Indeed, $\sum_{r'\le r}\gamma_{r'}\prod_{i<r'}(T-x_i)$ has degree at most
  $r$, agrees with $P$ at $x_0,\dots,x_r$ (the Newton basis polynomials of
  index $>r$ vanish there), and has $\gamma_r$ as its coefficient of $T^r$;
  Lagrange's formula for the unique interpolating polynomial of degree at
  most $r$ gives that coefficient as displayed.
\item\label{item:F3} \emph{Cauchy--Binet.}  If $U$ is an $m\times L$ and $W$ an
  $L\times m$ matrix over a field, with $L\ge m$, then
  $\det(UW)=\sum_{\cI}\det U[\,\cdot\,,\cI]\det W[\cI,\,\cdot\,]$, the sum
  over the subsets $\cI\subset\{0,\dots,L-1\}$ of size $m$, where
  $U[\,\cdot\,,\cI]$ keeps the columns in $\cI$ and $W[\cI,\,\cdot\,]$ the rows
  in $\cI$, both in increasing order.
\item\label{item:F4} \emph{Norms.}  Let $K'/k$ be a finite extension of degree
  $b$ contained in $\Ci$, let $\sigma_1,\dots,\sigma_\nu$ be the distinct
  $k$-embeddings of $K'$ into $\Ci$, and let $\iota=[K':k]_{\mathrm i}$ be the
  inseparable degree, so that $b=\nu\iota$.  For $\alpha\in K'$,
  $\Nm_{K'/k}(\alpha)=\bigl(\prod_{j=1}^\nu\sigma_j(\alpha)\bigr)^{\iota}$
  \cite[Ch.~VI, \S5]{Lan02}.
  If $\alpha$ is integral over $A$, so is each $\sigma_j(\alpha)$, hence
  $\Nm_{K'/k}(\alpha)\in k$ is integral over $A$ and lies in $A$, because $A$
  is integrally closed.  If $\alpha\ne0$ then $\Nm_{K'/k}(\alpha)\ne0$.
\end{enumerate}

\subsubsection{Carlitz factorials}

Write $\theta_i=\theta^{q^i}$ for $i\ge0$ and
\[
  K_s(T)=\prod_{i=0}^{s-1}(T-\theta_i)\in A[T]\qquad(s\ge0),
\]
so that $K_0=1$ and $K_s$ is monic of degree $s$ in $T$.  The elements
$\theta_i$ will be called \emph{nodes}.

\begin{lemma}\label{lem:7.3}
\leavevmode
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2em]
\item $D_s=K_s(\theta_s)=\prod_{i<s}(\theta_s-\theta_i)$ for all $s\ge0$; it
  is monic of degree $sq^s$ in $\theta$.
\item $D_h=K_s(\theta_h)\,D_{h-s}^{\,q^s}$ for $0\le s\le h$.
\item $D_h$ divides $D_n$ in $A$ for $0\le h\le n$.
\item For $0\le s\le h$, $K_s(\theta_h)$ is monic of degree $sq^h$ in
  $\theta$.  For $s<r$, $K_r(\theta_s)=0$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Put $E_s=\prod_{i<s}(\theta_s-\theta_i)$.  Then $E_0=1$ and, for $s\ge1$,
\[
  E_s=(\theta_s-\theta_0)\prod_{1\le i<s}(\theta_s-\theta_i)
  =(\theta^{q^s}-\theta)\prod_{0\le i<s-1}(\theta_{s-1}-\theta_i)^q
  =(\theta^{q^s}-\theta)E_{s-1}^{\,q},
\]
which is the recursion defining $D_s$.  Each factor $\theta_s-\theta_i$
($i<s$) is monic of degree $q^s$.
(b) Split the product $\prod_{i<h}(\theta_h-\theta_i)$ at $i=s$.  The factors
with $i<s$ give $K_s(\theta_h)$, and those with $i=s+j$, $0\le j<h-s$, give
$\prod_{j<h-s}(\theta_{h-s}-\theta_j)^{q^s}=D_{h-s}^{\,q^s}$.
(c) $D_{h+1}=(\theta_{h+1}-\theta)D_h^{\,q}$ is divisible by $D_h$.
(d) Each factor $\theta_h-\theta_i$ with $i<s\le h$ is monic of degree $q^h$.
If $s<r$, the factor $T-\theta_s$ of $K_r$ vanishes at $\theta_s$.
\end{proof}

\begin{lemma}[Divisibility]\label{lem:7.4}
For $0\le s\le h$, $K_s(\theta_h)/D_s\in A$.
\end{lemma}

\begin{proof}
Let $\mathfrak p\in A$ be monic irreducible of degree $m\ge1$, and let
$v_{\mathfrak p}$ be the $\mathfrak p$-adic valuation.  For $i<h$,
$\theta_h-\theta_i=\bigl(\theta^{q^{h-i}}-\theta\bigr)^{q^i}$, so by
\ref{item:F1} $v_{\mathfrak p}(\theta_h-\theta_i)$ equals $q^i$ if $m$
divides $h-i$ and $0$ otherwise.  Hence
\[
  v_{\mathfrak p}\bigl(K_s(\theta_h)\bigr)
     =\sum_{\substack{0\le i<s\\ i\equiv h\ (\mathrm{mod}\ m)}}q^i,
  \qquad
  v_{\mathfrak p}(D_s)=v_{\mathfrak p}\bigl(K_s(\theta_s)\bigr)
     =\sum_{\substack{0\le i<s\\ i\equiv s\ (\mathrm{mod}\ m)}}q^i .
\]
So we compare the index sets
$\{i:0\le i<s,\ i\equiv h\}$ (numerator) and
$\{i:0\le i<s,\ i\equiv s\}$ (denominator), with weights $q^i$ that increase
with $i$.  It suffices to find in the numerator set as many elements as the
denominator set has, which, after sorting both increasingly, are termwise at
least as large as the elements of the denominator set.  Write $s=am+t$ with
$0\le t<m$, and let $\rho\in\{0,\dots,m-1\}$
be the residue of $h$.  The denominator set is
$\{t,t+m,\dots,t+(a-1)m\}$, with $a$ elements.  If $\rho=t$ the two sets
coincide.  If $\rho>t$, the numerator set is
$\{\rho,\rho+m,\dots,\rho+(a-1)m\}$, and $\rho+jm>t+jm$ for each $j$.  If
$\rho<t$, the numerator set is $\{\rho,\rho+m,\dots,\rho+am\}$, with $a+1$
elements, and its last $a$ elements satisfy $\rho+jm>t+(j-1)m$ for
$1\le j\le a$, because $\rho+m>t$.  In every case, including $a=0$,
$v_{\mathfrak p}(K_s(\theta_h))\ge v_{\mathfrak p}(D_s)$.
\end{proof}

\begin{lemma}[The filter]\label{lem:7.5}
Let $0\le L\le H$ be integers, and put
\[
  F(T)=\prod_{i=L}^{H}(T-\theta_i)\in A[T],\qquad S=\sum_{i=L}^{H}q^i .
\]
Then $F$ has degree $H-L+1$ in $T$, and:
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2em]
\item if $s<L$, then $\deg F(\theta_s)=S$, and the leading coefficient of
  $F(\theta_s)$ is $(-1)^{H-L+1}$;
\item if $L\le s\le H$, then $F(\theta_s)=0$;
\item if $s>H$, then $\deg F(\theta_s)=(H-L+1)q^s$.
\end{enumerate}
\end{lemma}

\begin{proof}
The element $\theta_s-\theta_i$ has degree $q^{\max(s,i)}$, with leading
coefficient $-1$ if $i>s$ and $1$ if $i<s$.
\end{proof}

\subsubsection{The Carlitz exponential, the Carlitz module and the period}
\label{sec:7.1.4}

Since $v(z^{q^h}/D_h)=q^h\bigl(v(z)+h\bigr)$, the series $\eC(z)$ converges for
every $z\in\Ci$.  The function $\eC$ is additive and $\Fq$-linear, because
$x\mapsto x^{q^h}$ is.  It satisfies
\begin{equation}\label{eq:7.1}
  \eC(\theta z)=\theta\,\eC(z)+\eC(z)^q\qquad(z\in\Ci):
\end{equation}
indeed $(\theta^{q^h}-\theta)/D_h=1/D_{h-1}^{\,q}$ for $h\ge1$, so
$\eC(\theta z)-\theta\eC(z)=\sum_{h\ge1}\bigl(z^{q^{h-1}}/D_{h-1}\bigr)^q
=\eC(z)^q$.  For $a\in A$ let $C_a\in A[X]$ be the Carlitz polynomial of
Section~\ref{sec:2.3}.
For $a\ne0$, $C_a$ has degree $q^{\deg a}$ in $X$, so it is not constant, and
it has no constant term.

\begin{lemma}\label{lem:7.6}
\leavevmode
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2em]
\item $\eC(az)=C_a(\eC(z))$ for all $a\in A$ and $z\in\Ci$.
\item The set $\cL=\{u\in\Ci:\eC(u)\in\kbar\}$ is a $k$-vector subspace of $\Ci$
  containing $A\pit$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) For $a=\theta^j$ this follows from \eqref{eq:7.1} by induction on $j$,
and the general case follows by $\Fq$-linearity of both sides in $a$.
(b) If $u,u'\in\cL$, then $\eC(u+u')=\eC(u)+\eC(u')\in\kbar$.  If $u\in\cL$ and
$a\in A$, then $\eC(au)=C_a(\eC(u))\in\kbar$ by (a), since $C_a$ has
coefficients in $A$.  If $u\in\cL$ and $b\in A\setminus\{0\}$, then
$C_b(\eC(u/b))=\eC(u)$ by (a), so $\eC(u/b)$ is a root of the nonconstant
polynomial $C_b(X)-\eC(u)$ with coefficients in $\kbar$, hence lies in $\kbar$.
So $\cL$ is a $k$-vector space.  Finally $\eC(a\pit)=C_a(\eC(\pit))=C_a(0)=0$
for $a\in A$.
\end{proof}

The Carlitz period may be written
$\pit=\theta(-\theta)^{1/(q-1)}\prod_{i\ge1}\bigl(1-\theta^{1-q^i}\bigr)^{-1}$
for a choice of $(q-1)$-st root \cite[\S1.2.1]{Pap08}.
It satisfies $\eC(\pit)=0$ and $v(\pit)=-q/(q-1)$: indeed
$v\bigl(\theta(-\theta)^{1/(q-1)}\bigr)=-1-1/(q-1)$, and each $1-\theta^{1-q^i}$ is a principal unit, since
$v(\theta^{1-q^i})=q^i-1>0$, so the convergent product has valuation~$0$.
It is transcendental over $k$ \cite{Wad41}.

\subsubsection{The outer identity}

Let $R$ be a subring of $\Ci$ containing $A$.  Since $K_0,\dots,K_d$ are monic
in $T$ with coefficients in $A$ and $K_r$ has degree $r$, successive removal of
leading terms shows that every $P\in R[T]$ of degree at most $d$ in $T$ can be
written uniquely as $P=\sum_{r=0}^dc_rK_r$ with $c_0,\dots,c_d\in R$.  We call
the $c_r$ the \emph{Newton coefficients} of $P$.  Conversely, for any
$c_0,\dots,c_d\in\Ci$ the polynomial $\sum_rc_rK_r$ has Newton coefficients
$c_r$.

\begin{lemma}[The outer identity]\label{lem:7.7}
Let $\varpi\in\Ci$, let $c_0,\dots,c_d\in\Ci$, and put $P(T)=\sum_{r=0}^dc_rK_r(T)$.
Then
\[
  \sum_{r=0}^dc_r\,\eC(\varpi)^{q^r}=\sum_{s\ge0}\frac{P(\theta_s)}{D_s}\,\varpi^{q^s},
\]
and the series on the right converges.
\end{lemma}

\begin{proof}
Since $x\mapsto x^{q^r}$ is additive and continuous,
$\eC(\varpi)^{q^r}=\sum_{i\ge0}\varpi^{q^{i+r}}D_i^{-q^r}$.  Put $s=i+r$.  By
Lemma~\ref{lem:7.3}(b), $D_s=K_r(\theta_s)D_{s-r}^{\,q^r}$, so
$D_{s-r}^{-q^r}=K_r(\theta_s)/D_s$.  The term of index $(r,s)$, $r\le\min(d,s)$,
is therefore $c_rK_r(\theta_s)\varpi^{q^s}/D_s$; its valuation is
$v(c_r)+q^s\bigl(v(\varpi)+s-r\bigr)$, which tends to $\infty$ with $s$ uniformly in
$r\le d$.  So the double family is summable, and summing first over $r$ gives
$\sum_{r\le\min(d,s)}c_rK_r(\theta_s)=P(\theta_s)$, because $K_r(\theta_s)=0$
for $r>s$ (Lemma~\ref{lem:7.3}(d)).
\end{proof}

This section proves Theorem~\ref{thm:7.2}.  It uses only
Section~\ref{sec:7.1}.  Throughout, $y=\eC(\eC(1))$.

\subsection{The double series and an aligned identity}
\label{sec:7.2}

\begin{lemma}\label{lem:7.8}
For $h\ge0$ put
\[
  u_h=\sum_{s=0}^{h}\frac{1}{D_s\,D_{h-s}^{\,q^s}}\in k,
\]
and put $u_h=0$ for $h<0$.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2em]
\item The term of index $s$ in $u_h$ has valuation $sq^s+(h-s)q^h\ge0$; in
  particular $v(u_h)\ge0$.
\item $y=\eC(\eC(1))=\sum_{h\ge0}u_h$, the series converging in $\ki$.
\item For $j\in\mathbb Z$ put $Y_j=\sum_{h=0}^ju_h$ \textup{(}so $Y_j=0$ for
  $j<0$\textup{)}.  Then $Y_j\in k$ and $v(Y_j)\ge0$.
\end{enumerate}
\end{lemma}

\begin{proof}
Put $e=\eC(1)=\sum_{i\ge0}1/D_i\in\ki$.  Since $x\mapsto x^{q^s}$ is additive
and continuous, $e^{q^s}=\sum_iD_i^{-q^s}$, and so
\[
  y=\sum_{s\ge0}\frac{e^{q^s}}{D_s}=\sum_{s\ge0}\sum_{i\ge0}
    \frac{1}{D_sD_i^{\,q^s}} .
\]
The term of index $(s,i)$ has valuation $sq^s+iq^{s+i}$, by
Lemma~\ref{lem:7.3}(a).  With $h=s+i$, this valuation is at least
$(h/2)q^{h/2}$ if $s\ge h/2$ and at least $(h/2)q^h$ if $s<h/2$.  Hence only
finitely many terms have valuation below any given bound, the double series
is summable in the complete field $\ki$, and it may be summed in any order and
with any grouping.  Grouping by $h$ gives (b); (a) and (c) follow.
\end{proof}

Let $P\in A[T]$ have degree at most $d$ in $T$.  By
Section~\ref{sec:7.1} (with $R=A$) there are unique $c_0,\dots,c_d\in A$ with
\begin{equation}\label{eq:7.2}
  P=\sum_{r=0}^{d}c_rK_r .
\end{equation}
For $h\ge0$ put
\begin{equation}\label{eq:7.3}
  \Phi_P(\theta_h)=\sum_{s=0}^{h}P(\theta_s)\,\frac{K_s(\theta_h)}{D_s}\in k .
\end{equation}
(This is the value at $\theta_h$ of the formal Newton series
$\sum_{s\ge0}P(\theta_s)K_s(T)/D_s$, all of whose terms with $s>h$ vanish at
$\theta_h$.)  For $n\ge0$ put
\begin{equation}\label{eq:7.4}
  X_n=\sum_{r=0}^{d}c_r\,Y_{n-r}^{\,q^r}\in k .
\end{equation}

\begin{proposition}[Aligned identity]\label{prop:7.9}
For every $P\in A[T]$ of degree at most $d$ in $T$ and every $n\ge0$,
\begin{align}
  \sum_{r=0}^{d}c_r\,y^{q^r}&=\sum_{h\ge0}\frac{\Phi_P(\theta_h)}{D_h},
  \label{eq:7.5}\\
  X_n&=\sum_{h=0}^{n}\frac{\Phi_P(\theta_h)}{D_h},
  \label{eq:7.6}
\end{align}
and the series in \eqref{eq:7.5} converges.
\end{proposition}

\begin{proof}
Fix $r\le d$.  For $h'\ge0$,
\[
  u_{h'}^{\,q^r}=\sum_{s'=0}^{h'}\frac{1}{D_{s'}^{\,q^r}D_{h'-s'}^{\,q^{s'+r}}}.
\]
Substitute $s=s'+r$ and $h=h'+r$; the term becomes
$1/\bigl(D_{s-r}^{\,q^r}D_{h-s}^{\,q^s}\bigr)$ with $r\le s\le h$.  By
Lemma~\ref{lem:7.3}(b), $D_s=K_r(\theta_s)D_{s-r}^{\,q^r}$ and
$D_h=K_s(\theta_h)D_{h-s}^{\,q^s}$, so the term equals
$K_r(\theta_s)K_s(\theta_h)/(D_sD_h)$.  Since $K_r(\theta_s)=0$ for $s<r$
(Lemma~\ref{lem:7.3}(d)), we obtain for every $h\ge0$
\begin{equation}\label{eq:7.7}
  u_{h-r}^{\,q^r}=\frac{1}{D_h}\sum_{s=0}^{h}K_r(\theta_s)\,
    \frac{K_s(\theta_h)}{D_s},
\end{equation}
both sides being zero when $h<r$.  Frobenius is additive, so
$Y_{n-r}^{\,q^r}=\sum_{h=0}^{n}u_{h-r}^{\,q^r}$; this holds also when $n<r$,
both sides then being zero.  Multiplying \eqref{eq:7.7} by $c_r$, summing over
$h\le n$ and over $r$, and using $\sum_rc_rK_r(\theta_s)=P(\theta_s)$ gives
\eqref{eq:7.6}.  As $n\to\infty$, $Y_{n-r}\to y$ by
Lemma~\ref{lem:7.8}, so $X_n\to\sum_rc_ry^{q^r}$ by continuity of
Frobenius.  Thus the partial sums of the series in \eqref{eq:7.5}
converge to its left-hand side.
\end{proof}

\begin{remark}\label{rem:7.10}
Two features of Proposition~\ref{prop:7.9} are used below.  First, the
$r$-th twist acts on the inner index $s$ as multiplication by
$K_r(\theta_s)$; this rests on the exact shape of the coefficients $1/D_s$ of
$\eC$, through Lemma~\ref{lem:7.3}(b).  Second, the truncation in
\eqref{eq:7.4} is \emph{aligned}: the $r$-th twist is truncated at level
$n-r$, not at level $n$, so that $X_n$ is exactly the sum of the levels
$h\le n$.  Its denominator is therefore $D_n$ whatever the degree of $P$
(Corollary~\ref{cor:7.11}), and we may use a different $P$ for each $n$.
Truncating every twist at the same level $n$ and then raising to the power
$q^r$ would instead introduce the denominators $D_n^{\,q^r}$.  The identity
\eqref{eq:7.5} is also the case $\varpi=\eC(1)$ of Lemma~\ref{lem:7.7},
with the expansion of $\eC(1)$ inserted.
\end{remark}

\begin{corollary}\label{cor:7.11}
For every $P\in A[T]$ and all $h,n\ge0$: $\Phi_P(\theta_h)\in A$, and
$D_nX_n\in A$.
\end{corollary}

\begin{proof}
The first claim follows from \eqref{eq:7.3} and
Lemma~\ref{lem:7.4}, since $P(\theta_s)\in A$.  By
\eqref{eq:7.6},
$D_nX_n=\sum_{h\le n}\Phi_P(\theta_h)\,(D_n/D_h)$, and $D_h\mid D_n$ by
Lemma~\ref{lem:7.3}(c).
\end{proof}

\subsection{Parameters}\label{sec:7.3}

Fix an integer $b\ge1$.  In Sections~\ref{sec:7.3}--\ref{sec:7.8}
the integer $b$ is arbitrary, and nothing is assumed about $y$.  In
Section~\ref{sec:7.9} it will be the degree of $y$ over $k$, and in
Section~\ref{sec:9} the degree of another field.

We choose, in this order:
\begin{enumerate}[label=\textup{(P\arabic*)},leftmargin=3em]
\item\label{item:P1} an integer $G\ge1$ with $Q:=q^{G+1}>4(b+1)$, and
  $\varepsilon:=1/(100(b+1))$;
\item\label{item:P2} a real number $\lambda$ with
  $0<\lambda<\min\{1/8,\ \varepsilon/(2Gq^G)\}$;
\item\label{item:P3} an integer $J>G+1$ with $\lambda q^{J+1}>4Q$;
\item\label{item:P4} a real number $\delta>0$ with
  $Q+3\delta<\min\{q(1-\lambda)Q-\varepsilon,\ \lambda q^{J+1}-\varepsilon\}$.
\end{enumerate}
The minimum in \ref{item:P4} exceeds $Q$: since $q\ge2$ and $\lambda<1/8$ we
have $q(1-\lambda)Q-\varepsilon\ge\frac74Q-\varepsilon>Q$, and
$\lambda q^{J+1}-\varepsilon>4Q-\varepsilon>Q$.  Then $n$ runs through the
positive integers, and we put
\[
  m=G+1,\quad L=\lfloor\lambda n\rfloor,\quad H=n+J,\quad h_*=n+G+1,\quad
  N=nq^n,\quad S=\sum_{i=L}^{H}q^i,\quad d=H-L+1+G .
\]
By \ref{item:P3}, $n<h_*<H$.  Since $\lambda<1/8$, $L<n$.  Implied constants
below depend only on $q,b,G,\lambda,J$, and in Section~\ref{sec:7.9} also on
$y$.  Since $S\le q^{H+1}/(q-1)$, $L/n\to\lambda$, $0<\lambda<1$, and
$q^d/N=q^{J+G+1-L}/n$, we have, as $n\to\infty$,
\begin{equation}\label{eq:7.8}
\begin{gathered}
  \frac SN\to0,\quad \frac{q^L}N\to0,\quad \frac{q^d}N\to0,\quad
  \frac{Lq^{n+G}}N\to\lambda q^G,\quad \frac{h_*q^{h_*}}N\to Q,\\
  \frac{(h_*-L)q^{h_*}}N\to(1-\lambda)Q,\quad
  \frac{(h_*+1-L)q^{h_*+1}}N\to q(1-\lambda)Q,\quad
  \frac{(L-G)q^{H+1}}N\to\lambda q^{J+1}.
\end{gathered}
\end{equation}
These limits use only $0<\lambda<1$ and the definitions of $L$, $H$, $h_*$, $d$;
they hold for every choice of $G$, $\lambda$ and $J$.

\subsection{\texorpdfstring{The conditions on $n$}{The conditions on n}}\label{sec:7.4}

Every statement below made ``for large $n$'' refers to the following
conditions.  Once the parameters are fixed, each is an explicit
inequality in $n$.
\begin{enumerate}[label=\textup{(N\arabic*)},leftmargin=3em]
\item\label{item:N1} $L\ge G+1$.  Equivalently $d\le H$; and then
  $H+1-d=L-G\ge1$.  (Used in Proposition~\ref{prop:7.14} and in
  Lemmas~\ref{lem:7.16} and~\ref{lem:7.18}.)
\item\label{item:N2} $mLq^{L-1}<q^{n+1}$.  (Used in
  Proposition~\ref{prop:7.14}.)
\item\label{item:N3} $h_*q^{h_*}\le(Q+\delta)N$.  (Used in
  Proposition~\ref{prop:7.19}.)
\item\label{item:N4} $(h_*+1-L)q^{h_*+1}-C\ge(Q+2\delta)N$, with $C$ as in
  Lemma~\ref{lem:7.16}.  (Used in Proposition~\ref{prop:7.19}.)
\item\label{item:N5} $(L-G)q^{H+1}-E\ge(Q+2\delta)N$, with $E$ as in
  Lemma~\ref{lem:7.15}.  (Used in Proposition~\ref{prop:7.19}.)
\end{enumerate}
Each holds for all large $n$: \ref{item:N1} because $L\to\infty$; \ref{item:N2}
because $L\le\lambda n<n/8$, so that $mLq^{L-1}\le mnq^{n/8}$; \ref{item:N3}
by \eqref{eq:7.8}; and \ref{item:N4}, \ref{item:N5} by \eqref{eq:7.8},
\ref{item:P4} and the bounds $\limsup C/N<\varepsilon$ and
$\limsup E/N<\varepsilon/2$ of Lemmas~\ref{lem:7.15} and
\ref{lem:7.16}.  We fix $n_0$ such that \ref{item:N1}--\ref{item:N5} hold for all
$n\ge n_0$.  The proof ends by comparing a lower bound for
$\liminf v(Z_n)/N$ (Proposition~\ref{prop:7.19}) with an upper bound for
$\limsup v(Z_n)/N$ (Proposition~\ref{prop:7.23}) by means of the inequality
\begin{equation}\label{eq:7.9}
  (1-\lambda)Q-\varepsilon>b+(b-1)\varepsilon ,
\end{equation}
which follows from \ref{item:P1} and \ref{item:P2}:
$(1-\lambda)Q-\varepsilon>\frac78\cdot4(b+1)-\varepsilon
=\frac72(b+1)-\varepsilon>b+1>b+(b-1)\varepsilon$.

\begin{remark}\label{rem:7.12}
Two conditions that are true but not needed: (i) the hypothesis $J>G+1$ in
\ref{item:P3} is used only through $h_*\le H$, for which $J\ge G+1$ suffices (and
\ref{item:P1}, \ref{item:P2} and $\lambda q^{J+1}>4Q$ already force $J>G+1$: since
$\lambda<\varepsilon/(2Gq^G)<1/(2Gq^G)$, they give $q^{J+1}>4Q/\lambda>8Gq^{2G+1}$,
so $J\ge2G+1>G+1$); (ii) $d<n$
holds for large $n$ (it is equivalent to $L>J+G+1$) but is never used, the
convention $Y_j=0$ for $j<0$ covering the twists with $r>n$.
\end{remark}

\subsection{The cofactor polynomial}\label{sec:7.5}

Let $F(T)=\prod_{i=L}^{H}(T-\theta_i)\in A[T]$ be the filter of
Lemma~\ref{lem:7.5}, for the present $L$ and $H$; its degree is $H-L+1$, and
$S$ is the number of Lemma~\ref{lem:7.5}.

Let $M$ be the $m\times m$ matrix with rows indexed by $j=1,\dots,m$, columns
indexed by $t=0,\dots,G$, and entries
\begin{equation}\label{eq:7.10}
  M_{j,t}=\sum_{s=0}^{L-1}\frac{K_s(\theta_{n+j})}{D_s}\,F(\theta_s)\,
    \theta_s^{\,t}.
\end{equation}
Its entries lie in $A$ by Lemma~\ref{lem:7.4}, since $s<L<n+j$.  For
$t=0,\dots,G$ let $\beta_t\in A$ be the signed cofactor of the entry $(m,t)$,
that is, $(-1)^{m+t+1}$ times the determinant of the matrix obtained from $M$
by deleting its last row and the column of index $t$.  Put
\[
  B(T)=\sum_{t=0}^{G}\beta_tT^t,\qquad P(T)=F(T)B(T)\in A[T].
\]
Then $P$ has degree at most $H-L+1+G=d$ in $T$, and we write
$P=\sum_{r=0}^dc_rK_r$ as in \eqref{eq:7.2}.  We use this $P$ (which depends
on $n$) in \eqref{eq:7.3} and \eqref{eq:7.4}.

\begin{lemma}\label{lem:7.13}
$\Phi_P(\theta_{n+j})=0$ for $1\le j\le G$, and
$\Phi_P(\theta_{h_*})=\det M$.
\end{lemma}

\begin{proof}
Let $1\le j\le m$; then $n+j\le h_*\le H$.  In \eqref{eq:7.3} with $h=n+j$,
the terms with $L\le s\le n+j$ vanish by Lemma~\ref{lem:7.5}(b), and the
remaining terms are those with $s<L$, for which
$P(\theta_s)=F(\theta_s)\sum_t\beta_t\theta_s^{\,t}$.  Hence
$\Phi_P(\theta_{n+j})=\sum_t\beta_tM_{j,t}$.  By the Laplace expansion along
the last row, $\sum_t\beta_tM_{j,t}$ is the determinant of the matrix obtained
from $M$ by replacing its last row with its row $j$.  This is $\det M$ for
$j=m$, and $0$ for $j<m$, when two rows are equal.
\end{proof}

\subsection{Nonvanishing of the first surviving level}

\begin{proposition}\label{prop:7.14}
Assume \ref{item:N1} and \ref{item:N2}.  Then $\det M$ is a nonzero element of $A$.
More precisely, for each subset $\cI=\{s_1<\dots<s_m\}\subset\{0,\dots,L-1\}$
put
\begin{equation}\label{eq:7.11}
  \Delta(\cI)=mS+\sum_{j=1}^{m}\Bigl[s_jq^{n+j}-(s_j-j+1)q^{s_j}\Bigr];
\end{equation}
then the subset $\cI^*=\{L-m,\dots,L-1\}$ is the unique maximiser of
$\Delta$, and $\deg\det M=\Delta(\cI^*)$.  In particular $B\ne0$ and
$P\ne0$.
\end{proposition}

\begin{proof}
Factor $M=U\,\mathrm{diag}\bigl(F(\theta_s)/D_s\bigr)_{0\le s<L}\,V$, where
$U$ is the $m\times L$ matrix with entries $U_{j,s}=K_s(\theta_{n+j})$ and
$V$ is the $L\times m$ matrix with entries $V_{s,t}=\theta_s^{\,t}$.  By
\ref{item:F3}, applied over the field $k$,
\[
  \det M=\sum_{\cI}\det U[\,\cdot\,,\cI]\cdot
     \prod_{s\in\cI}\frac{F(\theta_s)}{D_s}\cdot\det V[\cI,\,\cdot\,],
\]
the sum over the $m$-element subsets $\cI\subset\{0,\dots,L-1\}$; these exist
by \ref{item:N1}.  Fix $\cI=\{s_1<\dots<s_m\}$.

\emph{The first minor.}
$\det U[\,\cdot\,,\cI]=\sum_{\sigma}\operatorname{sgn}(\sigma)
\prod_{j=1}^mK_{s_{\sigma(j)}}(\theta_{n+j})$, the sum over the permutations
$\sigma$ of $\{1,\dots,m\}$.  Since $s<L<n+j$, each $K_s(\theta_{n+j})$ is
monic of degree $sq^{n+j}$ (Lemma~\ref{lem:7.3}(d)), so the term of
$\sigma$ is $\pm1$ times a monic polynomial of degree
$\sum_js_{\sigma(j)}q^{n+j}$.  This degree is uniquely maximised by the
identity: if $\sigma$ has an inversion $a<a'$ with $\sigma(a)>\sigma(a')$,
exchanging the values $\sigma(a)$ and $\sigma(a')$ changes the degree by
$(s_{\sigma(a)}-s_{\sigma(a')})(q^{n+a'}-q^{n+a})>0$, because both
$(s_j)$ and $(q^{n+j})$ are strictly increasing.  Hence
$\det U[\,\cdot\,,\cI]$ is monic of degree $\sum_js_jq^{n+j}$.

\emph{The last minor.}  $\det V[\cI,\,\cdot\,]$ is the Vandermonde
determinant $\prod_{1\le i<j\le m}(\theta_{s_j}-\theta_{s_i})$, which is
monic of degree $\sum_j(j-1)q^{s_j}$.

\emph{The diagonal factor.}  By Lemmas~\ref{lem:7.3}(a) and
\ref{lem:7.5}(a), $\prod_{s\in\cI}F(\theta_s)/D_s$ has degree
$mS-\sum_js_jq^{s_j}$ and leading coefficient $(-1)^{m(H-L+1)}$.

Hence the summand of $\cI$ is a nonzero element of $k$ of degree exactly
$\Delta(\cI)$, with leading coefficient $(-1)^{m(H-L+1)}$.

\emph{Uniqueness of the top degree.}  For every $\cI$ and every $j$ we have
$j-1\le s_j\le L-m+j-1$, the latter because $s_j<s_{j+1}<\dots<s_m\le L-1$.
Thus $s_j\le s^*_j$, where $s^*_j=L-m+j-1$ are the elements of $\cI^*$.  If
$\cI\ne\cI^*$, then $s_j\le s^*_j-1$ for at least one $j$, and the leading sum
drops:
$\sum_js_jq^{n+j}\le\sum_js^*_jq^{n+j}-q^{n+1}$.  The correction terms
$(s_j-j+1)q^{s_j}$ in \eqref{eq:7.11} lie in $[0,Lq^{L-1}]$, so the total
corrections of two subsets differ by at most $mLq^{L-1}$.  Therefore
\[
  \Delta(\cI)\le\Delta(\cI^*)-q^{n+1}+mLq^{L-1}<\Delta(\cI^*)
  \qquad(\cI\ne\cI^*),
\]
by \ref{item:N2}.  The summand of $\cI^*$ thus has strictly larger degree than
every other summand, so no cancellation can affect its leading term, in any
characteristic.  Consequently $\det M\ne0$ and $\deg\det M=\Delta(\cI^*)$.
Since $\det M=\sum_t\beta_tM_{m,t}$, some $\beta_t$ is nonzero.
\end{proof}

\subsection{Heights}
\label{sec:7.7}

\begin{lemma}\label{lem:7.15}
Let $E=\max_t\deg\beta_t$.  Then
\[
  E\le G\bigl(S+Lq^{n+G}+Gq^L\bigr),\qquad
  \limsup_{n\to\infty}\frac EN\le G\lambda q^G<\frac\varepsilon2 .
\]
\end{lemma}

\begin{proof}
For $j\le G$, each term of the sum \eqref{eq:7.10} has degree
$sq^{n+j}-sq^s+S+tq^s\le S+Lq^{n+G}+Gq^L$: the three contributions come from
$K_s(\theta_{n+j})$, $F(\theta_s)$ and $\theta_s^{\,t}$, and division by $D_s$
can only lower the degree.  So every entry of the first $G$ rows of $M$ has
degree at most $S+Lq^{n+G}+Gq^L$.  Each $\beta_t$ is, up to sign, a $G\times G$
minor taken from these rows, hence has degree at most $G$ times that bound.
The limit follows from \eqref{eq:7.8} and \ref{item:P2}.
\end{proof}

\begin{lemma}\label{lem:7.16}
Assume \ref{item:N1}, and put $C=S+E+Gq^L$.  Then the coefficients in
$P=\sum_{r\le d}c_rK_r$ satisfy $c_r\in A$ and $\deg c_r\le C$ for every
$r\le d$.  Moreover $\limsup C/N<\varepsilon$ and $q^d/N\to0$.
\end{lemma}

\begin{proof}
We already know that $c_r\in A$ (see \eqref{eq:7.2}).  Fix $r\le d$.  By
\ref{item:F2}, applied to the distinct nodes $\theta_0,\dots,\theta_d$,
\[
  c_r=\sum_{s=0}^{r}\frac{P(\theta_s)}{\prod_{0\le i\le r,\ i\ne s}
      (\theta_s-\theta_i)} .
\]
Each denominator is a nonzero element of $A$, hence of degree at least $0$.
By \ref{item:N1}, $r\le d\le H$, so for $L\le s\le r$ the numerator vanishes
(Lemma~\ref{lem:7.5}(b)).  For $s<L$,
$\deg P(\theta_s)=\deg F(\theta_s)+\deg B(\theta_s)\le S+E+Gq^s\le C$.  Hence
$\deg c_r\le C$.  The limits follow from \eqref{eq:7.8} and
Lemma~\ref{lem:7.15}.
\end{proof}

The large degree $d$ of $P$ in $T$ thus has two separate costs, which enter
Section~\ref{sec:7.9}: the bound $C$ for the coefficients, and the factor
$q^d$ from the highest Frobenius twist applied to the conjugates of $y$.  The
first is at most about $\varepsilon N$, and the second is $o(N)$.

\subsection{The first surviving level}
\label{sec:7.8}

Put
\[
  Z_n=\sum_{r=0}^{d}c_r\,y^{q^r}-X_n\in\ki .
\]
By \eqref{eq:7.5}, \eqref{eq:7.6} and
Lemma~\ref{lem:7.13},
\begin{equation}\label{eq:7.12}
  Z_n=\sum_{h\ge n+1}\frac{\Phi_P(\theta_h)}{D_h}
     =\sum_{h\ge h_*}\frac{\Phi_P(\theta_h)}{D_h},
\end{equation}
and the first term of the last series is
\[
  w_*=\frac{\Phi_P(\theta_{h_*})}{D_{h_*}}=\frac{\det M}{D_{h_*}} .
\]

\begin{lemma}\label{lem:7.17}
Assume \ref{item:N1} and \ref{item:N2}.  Then $w_*\ne0$ and
$v(w_*)\le h_*q^{h_*}$.  Moreover $h_*q^{h_*}/N\to Q$.
\end{lemma}

\begin{proof}
By Proposition~\ref{prop:7.14}, $\det M\in A\setminus\{0\}$, so
$v(\det M)\le0$, while $v(1/D_{h_*})=h_*q^{h_*}$ by
Lemma~\ref{lem:7.3}(a).  The limit is in \eqref{eq:7.8}.
\end{proof}

For $0\le s\le h$ put
\[
  \tau_{h,s}=\frac{P(\theta_s)\,K_s(\theta_h)}{D_s\,D_h},
  \qquad\text{so that}\qquad
  \frac{\Phi_P(\theta_h)}{D_h}=\sum_{s=0}^{h}\tau_{h,s}.
\]
We call $\tau_{h,s}$ the \emph{pair} $(h,s)$.  When $P(\theta_s)\ne0$,
Lemma~\ref{lem:7.3} gives
\begin{equation}\label{eq:7.13}
  v(\tau_{h,s})=(h-s)q^h+sq^s-\deg P(\theta_s).
\end{equation}

\begin{lemma}\label{lem:7.18}
Assume \ref{item:N1}, and let $0\le s\le h$.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2em]
\item If $L\le s\le H$, then $\tau_{h,s}=0$.
\item \textup{(Low pairs.)} If $s<L$, then
  \begin{equation}\label{eq:7.14}
    v(\tau_{h,s})\ge(h-L)q^h-C .
  \end{equation}
\item \textup{(High pairs.)} If $s>H$, then
  \begin{equation}\label{eq:7.15}
    v(\tau_{h,s})\ge(h-s)q^h+(s-d)q^s-E\ge(L-G)q^{H+1}-E .
  \end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
(a) is Lemma~\ref{lem:7.5}(b).  (b) In \eqref{eq:7.13},
$(h-s)q^h\ge(h-L)q^h$, $sq^s\ge0$, and $\deg P(\theta_s)\le C$ as in the proof
of Lemma~\ref{lem:7.16}.  (c) Every root $\theta_i$ of $F$ has $i\le H<s$,
so $\deg F(\theta_s)=(H-L+1)q^s$ by Lemma~\ref{lem:7.5}(c), and
$\deg B(\theta_s)\le E+Gq^s$.  Hence $\deg P(\theta_s)\le E+dq^s$, which gives
the first inequality.  For the second, $(h-s)q^h\ge0$; and $s\ge H+1>d$ by
\ref{item:N1}, so, since $x\mapsto(x-d)q^x$ is increasing for $x\ge d$,
$(s-d)q^s\ge(H+1-d)q^{H+1}=(L-G)q^{H+1}$.
\end{proof}

\begin{proposition}\label{prop:7.19}
For $n\ge n_0$, $Z_n\ne0$ and $v(Z_n)=v(w_*)$.  Moreover
\begin{equation}\label{eq:7.16}
  \liminf_{n\to\infty}\frac{v(Z_n)}{N}\ge(1-\lambda)Q-\varepsilon .
\end{equation}
\end{proposition}

\begin{proof}
\emph{The level $h_*$.}  Since $h_*\le H$, the level $h_*$ contains no high
pairs, and its pairs with $L\le s\le h_*$ vanish; so only low pairs occur
there.  By \eqref{eq:7.14},
$v(w_*)\ge(h_*-L)q^{h_*}-C$, and by \eqref{eq:7.8} and
Lemma~\ref{lem:7.16},
$\liminf v(w_*)/N\ge(1-\lambda)Q-\varepsilon$.

\emph{Later low pairs.}  Let $h\ge h_*+1$ and $s<L$.  Since
$x\mapsto(x-L)q^x$ is increasing for $x\ge L$ and $h_*+1>L$, the lower bound
\eqref{eq:7.14} is smallest at $h=h_*+1$, so that
$v(\tau_{h,s})\ge(h_*+1-L)q^{h_*+1}-C\ge(Q+2\delta)N$ by \ref{item:N4}.  (In
the limit this lower bound divided by $N$ has limit inferior at least
$q(1-\lambda)Q-\varepsilon>Q$.)

\emph{High pairs.}  These occur only at levels $h\ge s\ge H+1>h_*$.  By
\eqref{eq:7.15} and \ref{item:N5}, $v(\tau_{h,s})\ge(Q+2\delta)N$.  (In the
limit this lower bound divided by $N$ has limit inferior at least
$\lambda q^{J+1}-\varepsilon>Q$.)

\emph{Conclusion.}  Let $n\ge n_0$.  Every pair at a level $h>h_*$ is zero, a
later low pair or a high pair, so it lies in the closed ball
$\cB=\{x:v(x)\ge(Q+2\delta)N\}$.  Each level term
$\Phi_P(\theta_h)/D_h$ is a finite sum of pairs, hence lies in $\cB$,
and $Z_n-w_*=\sum_{h>h_*}\Phi_P(\theta_h)/D_h$ is a convergent series of such
terms (Proposition~\ref{prop:7.9}); therefore $Z_n-w_*\in\cB$.  On
the other hand, $w_*\ne0$ and $v(w_*)\le h_*q^{h_*}\le(Q+\delta)N$ by
Lemma~\ref{lem:7.17} and \ref{item:N3}.  Hence
$v(Z_n-w_*)\ge(Q+2\delta)N>(Q+\delta)N\ge v(w_*)$, which gives
$v(Z_n)=v(w_*)<\infty$.  The bound \eqref{eq:7.16} follows from the bound
for $v(w_*)$ proved first.
\end{proof}

\begin{remark}\label{rem:7.20}
The upper bound $v(w_*)\le h_*q^{h_*}$, which rests on the nonvanishing of
$\det M$ (Proposition~\ref{prop:7.14}), is essential.  A lower bound for
$v(w_*)$ alone would not exclude the possibility that later levels cancel the
first surviving one.
\end{remark}

\subsection{The norm, and the end of the proof}
\label{sec:7.9}

Suppose now, to obtain a contradiction, that $y=\eC(\eC(1))$ is algebraic over
$k$, and that the integer $b$ fixed in Section~\ref{sec:7.3} is its
degree: $b=[k(y):k]$.  The field $k(y)\subset\ki$ then has degree $b$ over $k$.
Fix $a\in A\setminus\{0\}$ such that $ay$ is integral over $A$
(Section~\ref{sec:7.1}).  Let
$\sigma_1,\dots,\sigma_\nu$ be the distinct $k$-embeddings of $k(y)$ into
$\Ci$, with $\sigma_1$ the inclusion $k(y)\subset\ki\subset\Ci$, let $\iota$ be
the inseparable degree of $k(y)/k$, so that $b=\nu\iota$, and put
$y_j=\sigma_j(y)$ and
\[
  B_0=\max_{1\le j\le\nu}\max\bigl(0,-v(y_j)\bigr).
\]
Then $a$ and $B_0$ depend only on $y$, not on $n$.

\begin{lemma}[Integrality]\label{lem:7.21}
Let $n\ge n_0$.  The element
\[
  W_n=a^{q^d}D_nZ_n
     =\sum_{r=0}^{d}c_rD_n\,a^{q^d-q^r}(ay)^{q^r}-a^{q^d}D_nX_n
\]
lies in $k(y)$, is integral over $A$, and is nonzero.
\end{lemma}

\begin{proof}
$Z_n=\sum_{r\le d}c_ry^{q^r}-X_n$ is a finite expression with $c_r\in A$ and
$X_n\in k$, so $Z_n\in k(y)$; the displayed equality uses
$a^{q^d}y^{q^r}=a^{q^d-q^r}(ay)^{q^r}$ for $r\le d$.  Each term
$c_rD_na^{q^d-q^r}(ay)^{q^r}$ is integral over $A$, because $c_r,D_n,a\in A$ and
$ay$ is integral; and $a^{q^d}D_nX_n\in A$ by Corollary~\ref{cor:7.11}.
Finally $W_n\ne0$ because $a\ne0$, $D_n\ne0$ and $Z_n\ne0$
(Proposition~\ref{prop:7.19}).
\end{proof}

\begin{lemma}[Conjugates]\label{lem:7.22}
For each $j$, put $Z_{n,j}=\sum_{r=0}^dc_ry_j^{\,q^r}-X_n$.  Then
$\sigma_j(W_n)=a^{q^d}D_nZ_{n,j}$ and $v(Z_{n,j})\ge-C-B_0q^d$.
\end{lemma}

\begin{proof}
The embedding $\sigma_j$ is a ring homomorphism fixing $k$; applied to the
finite expression for $W_n$ it fixes $a$, $D_n$, $c_r$ and $X_n$ and sends
$y^{q^r}$ to $y_j^{\,q^r}$.  Next,
$v(c_ry_j^{\,q^r})=v(c_r)+q^rv(y_j)\ge-C-q^rB_0\ge-C-q^dB_0$ by
Lemma~\ref{lem:7.16}.  Finally, from the definition \eqref{eq:7.4},
$v(X_n)\ge\min_r\bigl(v(c_r)+q^rv(Y_{n-r})\bigr)\ge-C$, because
$v(Y_{n-r})\ge0$ (Lemma~\ref{lem:7.8}(c)) and $\deg c_r\le C$.
\end{proof}

\begin{proposition}\label{prop:7.23}
For $n\ge n_0$,
\begin{equation}\label{eq:7.17}
  v(Z_n)\le b\bigl(N+q^d\deg a\bigr)+(b-1)\bigl(C+B_0q^d\bigr),
\end{equation}
and consequently
\begin{equation}\label{eq:7.18}
  \limsup_{n\to\infty}\frac{v(Z_n)}{N}\le b+(b-1)\varepsilon .
\end{equation}
\end{proposition}

\begin{proof}
By Lemma~\ref{lem:7.21} and \ref{item:F4}, the norm of $W_n$ is a nonzero element
of $A$, so its valuation is at most $0$:
\[
  0\ge v\bigl(\Nm_{k(y)/k}(W_n)\bigr)=\iota\sum_{j=1}^{\nu}v\bigl(\sigma_j(W_n)\bigr).
\]
The right-hand side is a sum of $b=\nu\iota$ terms, of which $\iota$ come from
the inclusion $\sigma_1$, for which $\sigma_1(W_n)=W_n$.  Keep one of these
copies as it is, and bound each of the other $b-1$ terms, including the
$\iota-1$ further copies of $\sigma_1$, from below by Lemma~\ref{lem:7.22},
which applies to every $j$:
$v(\sigma_j(W_n))=-q^d\deg a-N+v(Z_{n,j})\ge-q^d\deg a-N-C-B_0q^d$, using
$v(D_n)=-N$.  Since $v(W_n)=-q^d\deg a-N+v(Z_n)$, we obtain
\[
  0\ge v(Z_n)-N-q^d\deg a-(b-1)\bigl(N+q^d\deg a+C+B_0q^d\bigr),
\]
which is \eqref{eq:7.17}.  Dividing by $N$ and using $q^d/N\to0$ and
$\limsup C/N<\varepsilon$ (Lemma~\ref{lem:7.16}) gives \eqref{eq:7.18}.
(In fact $\ki/k$ is separable, so $\iota=1$; the argument does not need
this.)
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:7.2}]
Suppose that $y=\eC(\eC(1))$ is algebraic over $k$, of degree $b$, and make
the choices of Section~\ref{sec:7.3} with this $b$.  By
Propositions~\ref{prop:7.19} and~\ref{prop:7.23} and the inequality
\eqref{eq:7.9},
\[
  \liminf_{n\to\infty}\frac{v(Z_n)}N\ge(1-\lambda)Q-\varepsilon
  >b+(b-1)\varepsilon\ge\limsup_{n\to\infty}\frac{v(Z_n)}N,
\]
which is impossible.  Hence $y$ is transcendental over $k$.  Nothing in the
argument depends on $q$ beyond $q\ge2$: the cases $q=2$, $b=1$, and $q$ a
proper prime power are included.
\end{proof}

\subsection{Remarks on the proof}
\label{sec:7.10}

The arithmetic of $A$ is used in three places: the divisibility
$K_s(\theta_h)/D_s\in A$ (Lemma~\ref{lem:7.4}), which gives
$D_nX_n\in A$ (Corollary~\ref{cor:7.11}); the integrality $c_r\in A$ of the
Newton coefficients; and the fact that a nonzero element of $A$ has degree at
least $0$, applied to a norm in Proposition~\ref{prop:7.23}.

\emph{The role of the parameters.}  Each parameter condition is used:
$Q>4(b+1)$ in \eqref{eq:7.9};
$\lambda<\varepsilon/(2Gq^G)$ in Lemma~\ref{lem:7.15};
$\lambda<1/8$ in \eqref{eq:7.9} (the factor $7/8$), in
$q(1-\lambda)Q-\varepsilon>Q$, and to verify \ref{item:N2} (for which
$\lambda<1$ would suffice);
$\lambda q^{J+1}>4Q$ in the estimate for the high pairs; and $J\ge G+1$ in
Lemma~\ref{lem:7.13} and Proposition~\ref{prop:7.19}.  The order of the
choices matters: $J$ is chosen after $\lambda$, and all parameters are fixed
before $n\to\infty$.  The small computations of
Remark~\ref{rem:9.8} illustrate that the smallness of $\lambda$
and the size of $J$ are not merely technical.

\section{Carlitz exponentials of regular factorial series}
\label{sec:8}

\subsection{Results}
\label{sec:8.1}

Let $v$ be the
valuation of $\Ci$ with $v(\theta)=-1$ (Section~\ref{sec:7.1}).

\begin{definition}\label{def:8.1}
Let $\ell\ge1$ be an integer.  A \emph{regular factorial series of exponent
$\ell$} is a series
\[
  \varpi=\sum_{h\ge0}\frac{\omega_h}{D_h^{\,\ell}}
\]
whose numerators $\omega_h\in\Ci$ satisfy the following conditions.
\begin{enumerate}[label=\textup{(\textsc{\roman*})},leftmargin=3em]
\item[\textup{(Fld)}] There is a finite extension $\Omega$ of $k$, contained in
  $\Ci$, such that $\omega_h\in\Omega$ for every $h\ge0$.
\item[\textup{(I)}] There is $\gamma\in A\setminus\{0\}$ such that
  $\gamma^{q^h}\omega_h$ is integral over $A$ for every $h\ge0$.
\item[\textup{(G)}] There is a real number $\mu\ge0$ such that
  $v(\sigma(\omega_h))\ge-\mu(q^h+1)$ for every embedding $\sigma$ of $\Omega$
  and every $h\ge0$.
\item[\textup{(R)}] There are real numbers $\mu_0$ and $\kappa\ge0$ and an
  integer $h_0\ge0$ such that $|v(\omega_h)+\mu_0q^h|\le\kappa$ for every
  $h\ge h_0$.
\end{enumerate}
\end{definition}

By (G), $v(\omega_h/D_h^{\,\ell})\ge\ell hq^h-\mu(q^h+1)\to\infty$, so the
series converges in $\Ci$; we use the same letter $\varpi$ for its sum, and we call
an element of $\Ci$ a regular factorial series of exponent $\ell$ if it is the
sum of one.  Condition (R) says that at the marked embedding the numerators
have exactly exponential size in $q^h$, up to a bounded error; in particular
$\omega_h\ne0$ for $h\ge h_0$.  The number $\mu_0$ is determined by the
numerators; we call it the \emph{type} of the series.  For example, for
nonzero $z\in\kbar$ the series $\eC(z)=\sum_hz^{q^h}/D_h$ is regular of
exponent $1$ and type $-v(z)$, with $\Omega=k(z)$ and $\omega_h=z^{q^h}$.

\begin{theorem}\label{thm:8.2}
For every finite field $\Fq$, every integer $\ell\ge1$ and every regular
factorial series $\varpi\in\Ci$ of exponent $\ell$, the number $\eC(\varpi)$ is
transcendental over $k$.
\end{theorem}

Section~\ref{sec:8.2.9} shows where each hypothesis is used, and
Remark~\ref{rem:8.15} records how (G) and (R) are related.

\begin{corollary}\label{cor:8.3}
Let $z\in\kbar$ be nonzero, let $\varphi(X)=\sum_{i=0}^{m}r_iX^{q^i}$ be a
nonzero polynomial with coefficients $r_i\in\kbar$, and let $c\ge0$ be an
integer.  Then $\eC\bigl(\varphi(\eC(z))^{p^c}\bigr)$ is transcendental over
$k$.
\end{corollary}

\begin{corollary}\label{cor:8.4}
For every nonzero $z\in\kbar$, the number $\eC(z)$ is transcendental over $k$.
\end{corollary}

Corollary~\ref{cor:8.4} is Wade's theorem \cite{Wad41}.
It is included to show that the criterion recovers this known result without
using it.

\begin{corollary}\label{cor:8.5}
Let $\cL=\{u\in\Ci:\eC(u)\in\kbar\}$.  No element of $\cL+\kbar$ is a regular
factorial series, of any exponent.  In particular, every regular factorial
series is transcendental over $k$, and no $u\in\Ci$ with $\eC(u)$ algebraic is
a regular factorial series; for instance, no element of $A\pit$ is.
\end{corollary}

For $\ell=1$ and numerators in $A$, the transcendence of $\varpi$ itself also
follows from Denis's criterion \cite[Th\'eor\`eme~1]{Den94}, recalled in
Section~\ref{sec:2.6}, whenever infinitely many of the
numerators are not divisible by $[h]$.

\begin{corollary}\label{cor:8.6}
Let $\varpi_i=\sum_h\omega^{(i)}_h/D_h^{\,\ell}$, for $1\le i\le t$, be regular
factorial series of the same exponent $\ell$, given with their numerators, and
suppose that the largest of the types of these series is the type of exactly
one of them.  Then $\eC(\varpi_1+\dots+\varpi_t)$ is transcendental over $k$.
\end{corollary}

For instance, $\eC\bigl(\eC(z_1)+\varphi(\eC(z_2))\bigr)$ is transcendental for
nonzero $z_1,z_2\in\kbar$ and $\varphi=\sum_{i\le m}r_iX^{q^i}$ as in
Corollary~\ref{cor:8.3} with $r_m\ne0$, whenever $m\ne v(z_2)-v(z_1)$
(Section~\ref{sec:8.3}).

\subsection{Proof of Theorem~\ref{thm:8.2}}
\label{sec:8.2}

Throughout this section we fix $\Fq$, an integer $\ell\ge1$, and a regular
factorial series $\varpi=\sum_h\omega_h/D_h^{\,\ell}$ of exponent $\ell$, with data
$\Omega,\gamma,\mu,\mu_0,\kappa,h_0$ as in Definition~\ref{def:8.1}.  We put
$y=\eC(\varpi)$ and $c_\mu=\mu+\mu q^\mu$.  The proof follows
Section~\ref{sec:7} step by step.  The numerators $\omega_h$ are carried
through every step, degrees in $A$ are replaced by valuations in $\Ci$, and the
norm is taken from the field $\Omega(y)$.  Each step is written out in full.
We shall use the elementary bound
\begin{equation}\label{eq:8.1}
  \min_{t\ge0}\,(\ell t-\mu)q^t\ge-\mu q^\mu ,
\end{equation}
which holds because the terms with $\ell t\ge\mu$ are nonnegative, while those
with $t<\mu/\ell\le\mu$ are at least $-\mu q^t\ge-\mu q^\mu$.

\subsubsection{The level expansion}

\begin{lemma}\label{lem:8.7}
Let $c_0,\dots,c_d\in\Omega$ and $P=\sum_{r=0}^dc_rK_r$.  For $g\ge0$ put
\[
  \Lambda_g=\sum_{s=0}^{g}P(\theta_s)\,\frac{K_s(\theta_g)^{\ell}}{D_s}\,
  \omega_{g-s}^{\,q^s}\in\Omega,
\]
and for $j\in\mathbb Z$ put $\varpi_j=\sum_{0\le h\le j}\omega_h/D_h^{\,\ell}\in\Omega$
\textup{(}so $\varpi_j=0$ for $j<0$\textup{)}.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2em]
\item $\sum_{r=0}^dc_ry^{q^r}=\sum_{g\ge0}\Lambda_g/D_g^{\,\ell}$, the series
  converging.
\item For every $n\ge0$,
  $X_n:=\sum_{g=0}^{n}\Lambda_g/D_g^{\,\ell}
  =\sum_{s=0}^{n}\bigl(P(\theta_s)/D_s\bigr)\,\varpi_{n-s}^{\,q^s}$.
\item If $c_0,\dots,c_d$ are integral over $A$, then $\gamma^{q^g}\Lambda_g$ is
  integral over $A$ for every $g$, and $\gamma^{q^n}D_n^{\,\ell}X_n$ is integral
  over $A$ for every $n$.
\item For every embedding $\sigma$ of $\Omega$ and every $j$,
  $v(\sigma(\varpi_j))\ge-c_\mu$.
\end{enumerate}
\end{lemma}

\begin{proof}
For $h,s\ge0$, Lemma~\ref{lem:7.3}(b) applied to $h+s$ gives
$D_{h+s}=K_s(\theta_{h+s})D_h^{\,q^s}$, so
$D_h^{-\ell q^s}=K_s(\theta_{h+s})^\ell/D_{h+s}^{\,\ell}$.  Since
$x\mapsto x^{q^s}$ is additive and continuous, Lemma~\ref{lem:7.7} gives
\[
  \sum_rc_ry^{q^r}=\sum_{s\ge0}\frac{P(\theta_s)}{D_s}\varpi^{q^s}
  =\sum_{s\ge0}\sum_{h\ge0}\tau'_{s,h},\qquad
  \tau'_{s,h}=\frac{P(\theta_s)}{D_s}\,\frac{\omega_h^{\,q^s}}{D_h^{\,\ell q^s}} .
\]
If all $c_r$ vanish there is nothing to prove; otherwise put
$c'=\min_rv(c_r)$.  Since $v(K_r(\theta_s))=-rq^s$ for $r\le s$ and
$K_r(\theta_s)=0$ for $r>s$, we have $v(P(\theta_s))\ge c'-dq^s$.  By (G) at the
marked embedding, $q^sv(\omega_h)\ge-\mu(q^{h+s}+q^s)$.  Hence
$v(\tau'_{s,h})\ge c'+(s-d-\mu)q^s+(\ell h-\mu)q^{h+s}$.  If $\ell h\ge\mu$ this
is at least $c'+(s-d-c_\mu)q^s+(\ell h-\mu)q^{h+s}$; if $\ell h<\mu$, then
$(\ell h-\mu)q^{h+s}\ge-\mu q^\mu q^s$ by \eqref{eq:8.1}, and it is at least
$c'+(s-d-c_\mu)q^s$.  So
\[
  v(\tau'_{s,h})\ge c'+(s-d-c_\mu)q^s+\max(0,\ell h-\mu)\,q^{h+s},
\]
and only finitely many terms have valuation below any given bound.  The double
family is therefore summable and may be regrouped.  The term $(s,h)$ with
$s+h=g$ equals
$P(\theta_s)\bigl(K_s(\theta_g)^\ell/D_s\bigr)\omega_{g-s}^{\,q^s}/D_g^{\,\ell}$,
and grouping by $g$ gives (a).  The same regrouping of the finite family
$s+h\le n$ gives (b), since
$\bigl(P(\theta_s)/D_s\bigr)\varpi_{n-s}^{\,q^s}=\sum_{h\le n-s}\tau'_{s,h}$.

(c) Since the $K_r(\theta_s)$ lie in $A$, each $P(\theta_s)$ is integral over
$A$.  For $s\le g$,
$K_s(\theta_g)^\ell/D_s=\bigl(K_s(\theta_g)/D_s\bigr)K_s(\theta_g)^{\ell-1}\in A$
by Lemma~\ref{lem:7.4}, and
$\gamma^{q^g}\omega_{g-s}^{\,q^s}=\bigl(\gamma^{q^{g-s}}\omega_{g-s}\bigr)^{q^s}$
is integral over $A$ by (I).  Hence $\gamma^{q^g}\Lambda_g$ is integral over
$A$.  Finally
$\gamma^{q^n}D_n^{\,\ell}X_n=\sum_{g\le n}\gamma^{q^n-q^g}
\bigl(\gamma^{q^g}\Lambda_g\bigr)\bigl(D_n/D_g\bigr)^\ell$, and $D_g\mid D_n$
(Lemma~\ref{lem:7.3}(c)).

(d) $\sigma(\varpi_j)=\sum_{h\le j}\sigma(\omega_h)/D_h^{\,\ell}$, and by (G) and
\eqref{eq:8.1},
$v\bigl(\sigma(\omega_h)/D_h^{\,\ell}\bigr)\ge\ell hq^h-\mu(q^h+1)
=(\ell h-\mu)q^h-\mu\ge-c_\mu$.
\end{proof}

\subsubsection{Parameters}\label{sec:8.2.2}

Suppose, to obtain a contradiction, that $y$ is algebraic over $k$.  Put
$\mathcal K=\Omega(y)\subset\Ci$ and $b=[\mathcal K:k]$.  Fix $a\in A\setminus\{0\}$ such that
$ay$ is integral over $A$, and put
$B_0=\max_\sigma\max\bigl(0,-v(\sigma(y))\bigr)$, the maximum over the
embeddings $\sigma$ of $\mathcal K$.  We choose, in this order:
\begin{enumerate}[label=\textup{(P\arabic*$'$)},leftmargin=3em]
\item\label{item:P1p} an integer $G\ge1$ with $Q:=q^{G+1}>4(b+1)$, and
  $\varepsilon:=1/(100(b+1))$;
\item\label{item:P2p} a real number $\lambda$ with
  $0<\lambda<\min\{1/8,\ \varepsilon/(4\ell Gq^G)\}$;
\item\label{item:P3p} an integer $J>G+1$ with $\lambda q^{J+1}>8\ell Q$.
\end{enumerate}
Put $\delta=\ell Q/8$.  Then $n$ runs through the positive integers, and we put
$m$, $L$, $H$, $h_*$, $N$, $S$ and $d$ as in Section~\ref{sec:7.3},
and
\begin{gather*}
  E_1=\ell Lq^{n+G}+S+Gq^L+\mu\bigl(q^{n+G}+q^L\bigr),\qquad
  E=GE_1+Gq^{n+G}\deg\gamma,\qquad C=S+E+Gq^L,\\
  R_n=|\mu_0|\sum_{j=1}^{m}q^{n+j}+m(L+\kappa)q^L .
\end{gather*}
These depend only on $n$ and on constants fixed before $n$.  The limits
\eqref{eq:7.8} hold for the present $G$, $\lambda$, $J$.  Since $S$,
$q^{n+G}$ and $q^L$ are $O(q^n)$, and $Lq^{n+G}/N\to\lambda q^G$, we have
moreover
\begin{equation}\label{eq:8.2}
  \frac EN\to\ell G\lambda q^G,\qquad\frac CN\to\ell G\lambda q^G,\qquad
  \frac{R_n}N\to0,\qquad\frac{q^n}N\to0,
\end{equation}
and $\ell G\lambda q^G<\varepsilon/4$ by \ref{item:P2p}.  The proof will end
with the inequality
\begin{equation}\label{eq:8.3}
  \ell(1-\lambda)Q-\varepsilon/4>\ell b+(b-1)\varepsilon/4 ,
\end{equation}
which holds because $\ell(1-\lambda)Q>\frac78\cdot4\ell(b+1)=\frac72\ell(b+1)$
and $\frac72\ell(b+1)-\ell b=\frac52\ell b+\frac72\ell>b\varepsilon/4$; this is \eqref{eq:8.3}, rearranged.

\subsubsection{The conditions on \texorpdfstring{$n$}{n}}\label{sec:8.2.3}

\begin{enumerate}[label=\textup{(N\arabic*$'$)},leftmargin=3em]
\item\label{item:N1p} $L>G+c_\mu$.  (Then $L\ge G+1=m$, $d\le H$ and
  $H+1-d=L-G>c_\mu$.)
\item\label{item:N2p} $n+1-L\ge h_0$.
\item\label{item:N3p} $2m\kappa q^L<\ell(q-1)q^{n+1}$.
\item\label{item:N4p} $2m(L+\kappa)q^L<\ell q^{n+1}$.
\item\label{item:N5p} $\ell(n-L)\ge\mu$.
\item\label{item:N6p} $\ell h_*q^{h_*}+R_n\le(\ell Q+\delta)N$.
\item\label{item:N7p}
  $\bigl(\ell(h_*+1-L)-\mu\bigr)q^{h_*+1}-C-\mu q^L\ge(\ell Q+2\delta)N$.
\item\label{item:N8p} $(L-G-c_\mu)q^{H+1}-E\ge(\ell Q+2\delta)N$.
\end{enumerate}
Each holds for all large $n$: \ref{item:N1p}, \ref{item:N2p} and \ref{item:N5p} because
$L\to\infty$ and $n-L\to\infty$; \ref{item:N3p} and \ref{item:N4p} because
$L\le\lambda n<n/8$, so that their left-hand sides are $O(nq^{n/8})$;
\ref{item:N6p} because its left-hand side divided by $N$ tends to
$\ell Q<\ell Q+\delta$; \ref{item:N7p} because, by \eqref{eq:7.8} and
\eqref{eq:8.2}, its left-hand side divided by $N$ tends to
$\ell q(1-\lambda)Q-\ell G\lambda q^G\ge\frac74\ell Q-\varepsilon/4
>\frac54\ell Q=\ell Q+2\delta$; and \ref{item:N8p} because its left-hand side
divided by $N$ tends to
$\lambda q^{J+1}-\ell G\lambda q^G>8\ell Q-\varepsilon/4>\ell Q+2\delta$.  We
fix $n_1$ such that \ref{item:N1p}--\ref{item:N8p} hold for all $n\ge n_1$.

\subsubsection{The cofactor polynomial}

Let $F(T)=\prod_{i=L}^H(T-\theta_i)$ be the filter of Lemma~\ref{lem:7.5},
for the present $L$ and $H$.  For $1\le j\le m$ and $0\le t\le G$ put
\begin{equation}\label{eq:8.4}
  M_{j,t}=\sum_{s=0}^{L-1}\frac{K_s(\theta_{n+j})^{\ell}}{D_s}\,F(\theta_s)\,
  \theta_s^{\,t}\,\omega_{n+j-s}^{\,q^s}\in\Omega,
\end{equation}
and let $M=(M_{j,t})$.  For $t=0,\dots,G$ let $\beta_t$ be $\gamma^{Gq^{n+G}}$
times the signed cofactor of the entry $(m,t)$ of $M$, that is,
$\gamma^{Gq^{n+G}}(-1)^{m+t+1}$ times the determinant of the matrix obtained
from $M$ by deleting its last row and the column of index $t$.  Put
\[
  B(T)=\sum_{t=0}^{G}\beta_tT^t,\qquad P(T)=F(T)B(T)\in\Omega[T].
\]
Then $P$ has degree at most $d$ in $T$; let $c_0,\dots,c_d\in\Omega$ be its
Newton coefficients.  We use this $P$ in Lemma~\ref{lem:8.7}.

\begin{lemma}\label{lem:8.8}
Let $n\ge n_1$.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2em]
\item The $\beta_t$ and the $c_r$ are integral over $A$.
\item $\Lambda_{n+j}=0$ for $1\le j\le G$, and
  $\Lambda_{h_*}=\gamma^{Gq^{n+G}}\det M$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) For $s<L<n+j$, $K_s(\theta_{n+j})^\ell/D_s\in A$ by
Lemma~\ref{lem:7.4}, $F(\theta_s)\theta_s^{\,t}\in A$, and
$\gamma^{q^{n+j}}\omega_{n+j-s}^{\,q^s}=\bigl(\gamma^{q^{n+j-s}}\omega_{n+j-s}\bigr)^{q^s}$
is integral over $A$ by (I).  So $\gamma^{q^{n+j}}M_{j,t}$ is integral over $A$.
The cofactor of $(m,t)$ is, up to sign, a sum of products of $G$ entries, one
from each of the rows $1,\dots,G$; since $\sum_{j=1}^Gq^{n+j}\le Gq^{n+G}$,
each $\beta_t$ is integral over $A$.  The coefficients of $P$ are then integral
over $A$, and so are its Newton coefficients, by Section~\ref{sec:7.1}
applied to the ring of elements of $\Omega$ integral over $A$.

(b) Let $1\le j\le m$; then $n+j\le h_*\le H$ by \ref{item:P3p}.  In $\Lambda_{n+j}$
the terms with $L\le s\le n+j$ vanish by Lemma~\ref{lem:7.5}(b), and for
$s<L$ we have $P(\theta_s)=F(\theta_s)\sum_t\beta_t\theta_s^{\,t}$.  Hence
$\Lambda_{n+j}=\sum_t\beta_tM_{j,t}$, which by the Laplace expansion along the
last row is $\gamma^{Gq^{n+G}}$ times the determinant of the matrix obtained
from $M$ by replacing its last row with its row $j$.  This is $0$ for $j<m$,
when two rows are equal, and $\gamma^{Gq^{n+G}}\det M$ for $j=m$.
\end{proof}

\subsubsection{Nonvanishing of the first surviving level}

\begin{proposition}\label{prop:8.9}
Let $n\ge n_1$.  Then $\det M\ne0$ and $v(\det M)\le R_n$.  Consequently
$w_*:=\Lambda_{h_*}/D_{h_*}^{\,\ell}$ is nonzero, and
$v(w_*)\le\ell h_*q^{h_*}+R_n$.
\end{proposition}

\begin{proof}
Factor $M=U\,\mathrm{diag}\bigl(F(\theta_s)/D_s\bigr)_{0\le s<L}\,V$, where $U$
is the $m\times L$ matrix with entries
$U_{j,s}=K_s(\theta_{n+j})^\ell\,\omega_{n+j-s}^{\,q^s}$ and $V$ is the
$L\times m$ matrix with entries $V_{s,t}=\theta_s^{\,t}$.  By \ref{item:F3}, applied
over the field $\Omega$,
\[
  \det M=\sum_{\cI}\det U[\,\cdot\,,\cI]\cdot
     \prod_{s\in\cI}\frac{F(\theta_s)}{D_s}\cdot\det V[\cI,\,\cdot\,],
\]
the sum over the $m$-element subsets $\cI\subset\{0,\dots,L-1\}$; these exist
by \ref{item:N1p}.

\emph{The entries of $U$.}  Let $1\le j\le m$ and $0\le s<L$.  Then
$n+j-s\ge n+1-L\ge h_0$ by \ref{item:N2p}, so by (R),
$v(\omega_{n+j-s})=-\mu_0q^{n+j-s}+\eta$ with $|\eta|\le\kappa$; and
$v(K_s(\theta_{n+j}))=-sq^{n+j}$ by Lemma~\ref{lem:7.3}(d).  Hence
\[
  v(U_{j,s})=-(\ell s+\mu_0)q^{n+j}+\eta_{j,s}q^s,\qquad|\eta_{j,s}|\le\kappa .
\]

\emph{The first minor.}  Fix $\cI=\{s_1<\dots<s_m\}$.  Then
$\det U[\,\cdot\,,\cI]=\sum_\pi\operatorname{sgn}(\pi)\prod_{j=1}^m
U_{j,s_{\pi(j)}}$, the sum over the permutations $\pi$ of $\{1,\dots,m\}$, and
the term of $\pi$ has valuation
\[
  v_\pi=-\ell\Sigma(\pi)-\mu_0\sum_{j=1}^mq^{n+j}
  +\sum_{j=1}^m\eta_{j,s_{\pi(j)}}q^{s_{\pi(j)}},\qquad
  \Sigma(\pi)=\sum_{j=1}^ms_{\pi(j)}q^{n+j}.
\]
Suppose that $\pi$ has an adjacent descent, $\pi(i)>\pi(i+1)$ for some $i$, and
let $\pi'$ be obtained from $\pi$ by exchanging the values at the positions $i$
and $i+1$.  Then
\[
  \Sigma(\pi')-\Sigma(\pi)=\bigl(s_{\pi(i)}-s_{\pi(i+1)}\bigr)
  \bigl(q^{n+i+1}-q^{n+i}\bigr)\ge(q-1)q^{n+i}\ge(q-1)q^{n+1},
\]
since $s_{\pi(i)}-s_{\pi(i+1)}$ is a positive integer.  Every permutation other
than the identity has an adjacent descent.  Exchanging adjacent descents
repeatedly lowers the number of inversions by one at each step, so it reaches
the identity after finitely many steps, and $\Sigma$ increases strictly at each
step.  Hence, for every $\pi\ne\mathrm{id}$, with $\pi'$ the result of the first
step,
$\Sigma(\mathrm{id})\ge\Sigma(\pi')\ge\Sigma(\pi)+(q-1)q^{n+1}$.  Each of the
sums $\sum_j\eta_{j,s_{\pi(j)}}q^{s_{\pi(j)}}$ is at most $m\kappa q^L$ in
absolute value.  Therefore, for $\pi\ne\mathrm{id}$,
\[
  v_\pi-v_{\mathrm{id}}\ge\ell(q-1)q^{n+1}-2m\kappa q^L>0
\]
by \ref{item:N3p}.  The identity term is thus the unique term of smallest
valuation, so no cancellation can affect it, in any characteristic, and
\[
  v\bigl(\det U[\,\cdot\,,\cI]\bigr)=-\ell\sum_js_jq^{n+j}-\mu_0\sum_jq^{n+j}
  +\sum_j\eta_{j,s_j}q^{s_j}.
\]

\emph{The other two factors.}  By Lemmas~\ref{lem:7.3}(a)
and~\ref{lem:7.5}(a), $v(F(\theta_s)/D_s)=sq^s-S$ for $s<L$.  The minor
$\det V[\cI,\,\cdot\,]=\prod_{1\le i<j\le m}(\theta_{s_j}-\theta_{s_i})$ has
valuation $-\sum_j(j-1)q^{s_j}$.

Hence the summand of $\cI$ is nonzero, of valuation
\[
  V(\cI)=-\ell\sum_js_jq^{n+j}-\mu_0\sum_jq^{n+j}-mS
  +\sum_j\bigl[(s_j-j+1)+\eta_{j,s_j}\bigr]q^{s_j}.
\]

\emph{The unique smallest valuation.}  As in the proof of
Proposition~\ref{prop:7.14}, $s_j\le s^*_j=L-m+j-1$ for every $\cI$ and
every $j$, where $\cI^*=\{L-m,\dots,L-1\}$; and if $\cI\ne\cI^*$ then
$\sum_js_jq^{n+j}\le\sum_js^*_jq^{n+j}-q^{n+1}$.  The terms
$-\mu_0\sum_jq^{n+j}$ and $-mS$ do not depend on $\cI$, and, since
$0\le s_j-j+1\le L$ and $s_j<L$, each term of the last sum is at most
$(L+\kappa)q^L$ in absolute value.  Hence, for $\cI\ne\cI^*$,
\[
  V(\cI)-V(\cI^*)\ge\ell q^{n+1}-2m(L+\kappa)q^L>0
\]
by \ref{item:N4p}.  So the summand of $\cI^*$ has strictly smaller valuation than
every other summand, $\det M\ne0$, and $v(\det M)=V(\cI^*)$.

\emph{The upper bound.}  In $V(\cI^*)$ the first and third terms are at most
$0$, so
\[
  v(\det M)=V(\cI^*)\le-\mu_0\sum_{j=1}^mq^{n+j}+m(L+\kappa)q^L\le R_n .
\]
(The valuation $V(\cI^*)$ itself is of order $-N$, because of its first term;
only this upper bound, which is $O(q^n)$, is used.)  Finally
$\Lambda_{h_*}=\gamma^{Gq^{n+G}}\det M$ by Lemma~\ref{lem:8.8}(b),
$v(\gamma)=-\deg\gamma\le0$, and $v(D_{h_*}^{-\ell})=\ell h_*q^{h_*}$.  Hence
$w_*\ne0$ and $v(w_*)\le\ell h_*q^{h_*}+R_n$.
\end{proof}

Unlike Proposition~\ref{prop:7.14}, this argument does not use leading
coefficients, which need not be units here.  It uses only that a unique term of
smallest valuation cannot cancel.

\subsubsection{Heights at every embedding}

\begin{lemma}\label{lem:8.10}
Let $n\ge n_1$, and let $\sigma$ be an embedding of $\Omega$.  Then
$v(\sigma(\beta_t))\ge-E$ for $0\le t\le G$, $v(\sigma(P(\theta_s)))\ge-C$ for
$0\le s<L$, and $v(\sigma(c_r))\ge-C$ for $0\le r\le d$.  Moreover $d\le H$ and
$q^d/N\to0$.
\end{lemma}

\begin{proof}
Since $\sigma$ fixes $k$,
$\sigma(M_{j,t})=\sum_{s<L}\bigl(K_s(\theta_{n+j})^\ell/D_s\bigr)F(\theta_s)
\theta_s^{\,t}\,\sigma(\omega_{n+j-s})^{q^s}$.  For $j\le G$, by
Lemmas~\ref{lem:7.3} and~\ref{lem:7.5}(a) and by (G), the summand of
$s$ has valuation at least
\[
  -\ell sq^{n+j}+sq^s-S-tq^s-\mu\bigl(q^{n+j}+q^s\bigr)\ge-E_1,
\]
because $s<L$, $j\le G$, $t\le G$ and $sq^s\ge0$.  So every entry of the first
$G$ rows of $\sigma(M)$ has valuation at least $-E_1$.  The image under $\sigma$
of the cofactor of $(m,t)$ is the corresponding cofactor of $\sigma(M)$, a
signed $G\times G$ minor of these rows, so it has valuation at least $-GE_1$;
and $\sigma(\gamma)=\gamma$ has valuation $-\deg\gamma$.  Hence
$v(\sigma(\beta_t))\ge-GE_1-Gq^{n+G}\deg\gamma=-E$.

For $s<L$, $\sigma(P(\theta_s))=F(\theta_s)\sum_t\sigma(\beta_t)\theta_s^{\,t}$
has valuation at least $-S-E-Gq^s\ge-C$.  By \ref{item:N1p}, $d\le H$.  Fix
$r\le d$.  By \ref{item:F2}, applied over $\Omega$ to the distinct nodes
$\theta_0,\dots,\theta_d$, and then by $\sigma$,
\[
  \sigma(c_r)=\sum_{s=0}^{r}\frac{\sigma(P(\theta_s))}
  {\prod_{0\le i\le r,\ i\ne s}(\theta_s-\theta_i)} .
\]
The terms with $L\le s\le r$ vanish, since $r\le d\le H$
(Lemma~\ref{lem:7.5}(b)), and each denominator is a nonzero element of $A$,
of valuation at most $0$.  Hence $v(\sigma(c_r))\ge-C$.  Finally
$q^d/N=q^{J+1+G-L}/n\to0$.
\end{proof}

\subsubsection{The first surviving level}

Put $Z_n=\sum_{r=0}^dc_ry^{q^r}-X_n\in \mathcal K$.  By Lemmas~\ref{lem:8.7}(a), (b)
and~\ref{lem:8.8}(b),
\begin{equation}\label{eq:8.5}
  Z_n=\sum_{g\ge n+1}\frac{\Lambda_g}{D_g^{\,\ell}}
  =w_*+\sum_{g\ge h_*+1}\frac{\Lambda_g}{D_g^{\,\ell}} .
\end{equation}
For $0\le s\le g$ put
\[
  \tau_{g,s}=P(\theta_s)\,\frac{K_s(\theta_g)^\ell}{D_s}\,
  \frac{\omega_{g-s}^{\,q^s}}{D_g^{\,\ell}},
  \qquad\text{so that}\qquad
  \frac{\Lambda_g}{D_g^{\,\ell}}=\sum_{s=0}^g\tau_{g,s}.
\]
We call $\tau_{g,s}$ the \emph{pair} $(g,s)$.  By Lemma~\ref{lem:7.3},
\[
  v(\tau_{g,s})=v(P(\theta_s))+sq^s+\ell(g-s)q^g+q^sv(\omega_{g-s}).
\]

\begin{lemma}\label{lem:8.11}
Let $n\ge n_1$ and $0\le s\le g$.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2em]
\item If $L\le s\le H$, then $\tau_{g,s}=0$.
\item \textup{(Low pairs.)} If $s<L$, then
  $v(\tau_{g,s})\ge\bigl(\ell(g-L)-\mu\bigr)q^g-C-\mu q^L$.
\item \textup{(High pairs.)} If $s>H$, then
  $v(\tau_{g,s})\ge(L-G-c_\mu)q^{H+1}-E$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) is Lemma~\ref{lem:7.5}(b).  (b) We have $v(P(\theta_s))\ge-C$
(Lemma~\ref{lem:8.10}, at the marked embedding), $sq^s\ge0$,
$\ell(g-s)q^g\ge\ell(g-L)q^g$, and, by (G),
$q^sv(\omega_{g-s})\ge-\mu(q^g+q^s)\ge-\mu q^g-\mu q^L$.  (c) Every root
$\theta_i$ of $F$ has $i\le H<s$, so $v(F(\theta_s))=-(H-L+1)q^s$ by
Lemma~\ref{lem:7.5}(c); and
$v(B(\theta_s))\ge\min_t\bigl(v(\beta_t)-tq^s\bigr)\ge-E-Gq^s$.  So
$v(P(\theta_s))\ge-E-dq^s$.  Write $g=s+t$ with $t\ge0$.  By (G),
$q^sv(\omega_t)\ge-\mu(q^{s+t}+q^s)$, and $\ell tq^g=q^s\cdot\ell tq^t$.  Hence,
by \eqref{eq:8.1},
\[
  v(\tau_{g,s})\ge q^s\bigl[(s-d-\mu)+(\ell t-\mu)q^t\bigr]-E
  \ge(s-d-c_\mu)q^s-E .
\]
Since $s\ge H+1$, we have $s-d\ge H+1-d=L-G>c_\mu$ by \ref{item:N1p}.  As
$x\mapsto(x-d-c_\mu)q^x$ is increasing for $x\ge d+c_\mu$, the bound is at least
$(L-G-c_\mu)q^{H+1}-E$.
\end{proof}

\begin{proposition}\label{prop:8.12}
For $n\ge n_1$, $Z_n\ne0$ and $v(Z_n)=v(w_*)$.  Moreover
\[
  \liminf_{n\to\infty}\frac{v(Z_n)}N\ge\ell(1-\lambda)Q-\varepsilon/4 .
\]
\end{proposition}

\begin{proof}
\emph{The level $h_*$.}  Since $h_*\le H$, only low pairs occur at the level
$h_*$, the pairs with $L\le s\le h_*$ being zero.  So
Lemma~\ref{lem:8.11}(b) gives
$v(w_*)\ge\bigl(\ell(h_*-L)-\mu\bigr)q^{h_*}-C-\mu q^L$.  By \eqref{eq:7.8}
and \eqref{eq:8.2}, the right-hand side divided by $N$ tends to
$\ell(1-\lambda)Q-\ell G\lambda q^G>\ell(1-\lambda)Q-\varepsilon/4$.

\emph{Later low pairs.}  Let $g\ge h_*+1$ and $s<L$.  The bound of
Lemma~\ref{lem:8.11}(b) is increasing in $g$ as long as
$\ell(g-L)\ge\mu$, which holds for $g\ge h_*+1$ by \ref{item:N5p}.  So
$v(\tau_{g,s})\ge\bigl(\ell(h_*+1-L)-\mu\bigr)q^{h_*+1}-C-\mu q^L
\ge(\ell Q+2\delta)N$, by \ref{item:N7p}.

\emph{High pairs.}  These occur only at levels $g\ge s\ge H+1>h_*$, and
$v(\tau_{g,s})\ge(\ell Q+2\delta)N$ by Lemma~\ref{lem:8.11}(c) and
\ref{item:N8p}.

\emph{Conclusion.}  Every pair at a level $g>h_*$ is zero, a later low pair or
a high pair, so it lies in the closed ball
$\cB=\{x\in\Ci:v(x)\ge(\ell Q+2\delta)N\}$.  Each level term
$\Lambda_g/D_g^{\,\ell}$ is a finite sum of pairs, hence lies in $\cB$, and
$Z_n-w_*=\sum_{g>h_*}\Lambda_g/D_g^{\,\ell}$ is a convergent series of such
terms (Lemma~\ref{lem:8.7}(a)); so $Z_n-w_*\in\cB$.  On the other hand
$w_*\ne0$ and $v(w_*)\le\ell h_*q^{h_*}+R_n\le(\ell Q+\delta)N$, by
Proposition~\ref{prop:8.9} and \ref{item:N6p}.  Hence
$v(Z_n-w_*)>v(w_*)$, which gives $Z_n\ne0$ and $v(Z_n)=v(w_*)$.  The bound for
the limit inferior follows from the first paragraph.
\end{proof}

\subsubsection{The norm, and the end of the proof}

\begin{lemma}\label{lem:8.13}
Let $n\ge n_1$.  The element $W_n=a^{q^d}\gamma^{q^n}D_n^{\,\ell}Z_n$ lies in
$\mathcal K$, is integral over $A$, and is nonzero.  For every embedding $\sigma$ of $\mathcal K$,
\[
  v(\sigma(Z_n))\ge-C-q^dB_0-c_\mu q^L,\qquad\text{where}\qquad
  \sigma(Z_n)=\sum_{r=0}^d\sigma(c_r)\sigma(y)^{q^r}-\sigma(X_n).
\]
\end{lemma}

\begin{proof}
$Z_n=\sum_rc_ry^{q^r}-X_n$ is a finite expression with $c_r,X_n\in\Omega$, so
$Z_n\in \mathcal K$, and
\[
  W_n=\sum_{r=0}^d\gamma^{q^n}D_n^{\,\ell}c_r\,a^{q^d-q^r}(ay)^{q^r}
  -a^{q^d}\bigl(\gamma^{q^n}D_n^{\,\ell}X_n\bigr).
\]
Each term is integral over $A$: the $c_r$ by Lemma~\ref{lem:8.8}(a),
$ay$ by the choice of $a$, and $\gamma^{q^n}D_n^{\,\ell}X_n$ by
Lemma~\ref{lem:8.7}(c).  And $W_n\ne0$ by Proposition~\ref{prop:8.12}.

Let $\sigma$ be an embedding of $\mathcal K$.  It restricts to an embedding of $\Omega$,
it fixes $k$, and it commutes with $x\mapsto x^{q^r}$; applied to the finite
expression for $Z_n$, it gives the displayed formula.  By
Lemma~\ref{lem:8.10},
$v\bigl(\sigma(c_r)\sigma(y)^{q^r}\bigr)\ge-C-q^rB_0\ge-C-q^dB_0$.  For
$\sigma(X_n)$ we use Lemma~\ref{lem:8.7}(b).  Since $P(\theta_s)=0$ for
$L\le s\le n$ (as $n\le H$),
$\sigma(X_n)=\sum_{s<L}\bigl(\sigma(P(\theta_s))/D_s\bigr)\sigma(\varpi_{n-s})^{q^s}$.
Here $v\bigl(\sigma(P(\theta_s))/D_s\bigr)\ge-C+sq^s\ge-C$ by
Lemma~\ref{lem:8.10}, and
$v\bigl(\sigma(\varpi_{n-s})^{q^s}\bigr)\ge-c_\mu q^s\ge-c_\mu q^L$ by
Lemma~\ref{lem:8.7}(d).  So $v(\sigma(X_n))\ge-C-c_\mu q^L$.
\end{proof}

\begin{proposition}\label{prop:8.14}
For $n\ge n_1$,
\[
  v(Z_n)\le b\bigl(\ell N+q^d\deg a+q^n\deg\gamma\bigr)
  +(b-1)\bigl(C+q^dB_0+c_\mu q^L\bigr),
\]
and consequently $\limsup_{n\to\infty}v(Z_n)/N\le\ell b+(b-1)\varepsilon/4$.
\end{proposition}

\begin{proof}
Let $\sigma_1,\dots,\sigma_\nu$ be the distinct embeddings of $\mathcal K$, with
$\sigma_1$ the inclusion, and let $\iota$ be the inseparable degree of $\mathcal K/k$,
so that $b=\nu\iota$.  By Lemma~\ref{lem:8.13} and \ref{item:F4}, the norm of
$W_n$ is a nonzero element of $A$, so
\[
  0\ge v\bigl(\Nm_{\mathcal K/k}(W_n)\bigr)=\iota\sum_{j=1}^\nu v\bigl(\sigma_j(W_n)\bigr).
\]
The right-hand side is a sum of $b$ terms, of which $\iota$ come from
$\sigma_1$.  Keep one of these as it is, and bound each of the other $b-1$
terms from below by Lemma~\ref{lem:8.13}: since $v(D_n)=-N$,
\[
  v(\sigma_j(W_n))=-q^d\deg a-q^n\deg\gamma-\ell N+v(\sigma_j(Z_n))
  \ge-q^d\deg a-q^n\deg\gamma-\ell N-C-q^dB_0-c_\mu q^L .
\]
Since $v(W_n)=-q^d\deg a-q^n\deg\gamma-\ell N+v(Z_n)$, this gives the
inequality.  Dividing by $N$, and using $q^d/N\to0$, $q^n/N\to0$, $q^L/N\to0$
and $C/N\to\ell G\lambda q^G<\varepsilon/4$, gives the bound for the limit
superior.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:8.2}]
Suppose that $y=\eC(\varpi)$ is algebraic over $k$, and make the choices of
Section~\ref{sec:8.2.2}.  By Propositions~\ref{prop:8.12}
and~\ref{prop:8.14} and the inequality \eqref{eq:8.3},
\[
  \liminf_{n\to\infty}\frac{v(Z_n)}N\ge\ell(1-\lambda)Q-\frac\varepsilon4
  >\ell b+(b-1)\frac\varepsilon4\ge\limsup_{n\to\infty}\frac{v(Z_n)}N,
\]
which is impossible.  Hence $\eC(\varpi)$ is transcendental over $k$.
\end{proof}

\subsubsection{The hypotheses}\label{sec:8.2.9}

Each hypothesis of Definition~\ref{def:8.1} is used as follows.
\begin{itemize}[leftmargin=2em]
\item (Fld) makes $\mathcal K=\Omega(y)$ a finite extension of $k$, of degree $b$ fixed
  before $n$ (Section~\ref{sec:8.2.2}), so that the norm of
  Proposition~\ref{prop:8.14} exists.
\item (I) gives the integrality of $\gamma^{q^n}D_n^{\,\ell}X_n$
  (Lemma~\ref{lem:8.7}(c)) and of the $\beta_t$ and $c_r$
  (Lemma~\ref{lem:8.8}(a)), hence of $W_n$.  Its cost is the factor
  $\gamma^{q^n}$, of degree $q^n\deg\gamma$, in Proposition~\ref{prop:8.14},
  and the factor $\gamma^{Gq^{n+G}}$ in the $\beta_t$, which enters $E$.
\item (G) is used at every embedding in Lemmas~\ref{lem:8.10}
  and~\ref{lem:8.13}, and at the marked embedding in
  Lemmas~\ref{lem:8.7} and~\ref{lem:8.11}.  It contributes
  $\mu(q^{n+G}+q^L)$ to $E_1$, and $c_\mu q^L$ to the bounds at the
  conjugates.
\item (R) is used only in Proposition~\ref{prop:8.9}, to find the
  unique term of smallest valuation in the Cauchy--Binet expansion.
\end{itemize}
The costs of (I) and (G) are $O(q^n)$, against $\deg D_n=nq^n$.  This is why
algebraic numerators can be afforded.

\begin{remark}\label{rem:8.15}
At the marked embedding, (R) implies (G): if $\mu\ge\max(\mu_0,\kappa,0)$, then
$-\mu_0q^h-\kappa\ge-\mu(q^h+1)$ for $h\ge h_0$, and the finitely many
$h<h_0$ can be covered by enlarging $\mu$.  In particular, when $\Omega=k$ the
only embedding is the inclusion, and (G) follows from (R).  In general (G)
adds only the bounds at the embeddings other than the inclusion, which are
used in Lemmas~\ref{lem:8.10} and~\ref{lem:8.13}.  Some condition on the
size of the numerators cannot be dropped altogether.  Since
$1/D_{h-1}-1/D_h=(D_h/D_{h-1}-1)/D_h$, the series of exponent $1$ with
$\omega_0=-1$ and $\omega_h=D_h/D_{h-1}-1\in A$ for $h\ge1$ has sum
$-1+\sum_{h\ge1}(1/D_{h-1}-1/D_h)=0$, and $\eC(0)=0$ is algebraic.  This series
satisfies (Fld) and (I) with $\Omega=k$ and $\gamma=1$, but
$v(\omega_h)=-\bigl(hq^h-(h-1)q^{h-1}\bigr)$ for $h\ge1$, so it satisfies
neither (R) nor (G).
\end{remark}

\subsection{Consequences of Theorem~\ref{thm:8.2}}
\label{sec:8.3}

\begin{proof}[Proof of Corollary~\ref{cor:8.3}]
We may assume $r_m\ne0$.  Put $R(T)=\sum_{i=0}^mr_iK_i(T)\in\kbar[T]$ and write
$R(T)=\sum_{j=0}^m\rho_jT^j$; then $\rho_j\in k(r_0,\dots,r_m)$ and
$\rho_m=r_m$, because $K_m$ is monic of degree $m$.  By Lemma~\ref{lem:7.7},
with $\varpi=z$ and $c_i=r_i$,
\[
  \varphi(\eC(z))=\sum_{i=0}^mr_i\eC(z)^{q^i}=\sum_{h\ge0}\frac{z^{q^h}R(\theta_h)}{D_h}.
\]
Since $x\mapsto x^{p^c}$ is additive and continuous on $\Ci$,
\[
  \varphi(\eC(z))^{p^c}=\sum_{h\ge0}\frac{\omega_h}{D_h^{\,p^c}},\qquad
  \omega_h=\bigl(z^{q^h}R(\theta_h)\bigr)^{p^c}.
\]
We show that this is a regular factorial series of exponent $\ell=p^c$; then
Theorem~\ref{thm:8.2} gives the corollary.

(Fld) Take $\Omega=k(z,r_0,\dots,r_m)$.

(I) Choose $\beta_1,\beta_2\in A\setminus\{0\}$ such that $\beta_1z$ and all
$\beta_2\rho_j$ are integral over $A$.  Then
$\beta_2^{q^h}R(\theta_h)=\sum_j\beta_2^{q^h-1}(\beta_2\rho_j)\theta_h^{\,j}$ is
integral, so $(\beta_1\beta_2)^{q^h}z^{q^h}R(\theta_h)$ is integral, and (I)
holds with $\gamma=(\beta_1\beta_2)^{p^c}$.

(G) Let $\sigma$ be an embedding of $\Omega$.  Then
$\sigma(\omega_h)=\bigl(\sigma(z)^{q^h}\,\sigma(R)(\theta_h)\bigr)^{p^c}$ with
$\sigma(R)=\sum_j\sigma(\rho_j)T^j$, and
$v(\sigma(R)(\theta_h))\ge\min_j\bigl(v(\sigma(\rho_j))-jq^h\bigr)\ge-\rho'-mq^h$,
where $\rho'=\max_{\sigma,j}\max(0,-v(\sigma(\rho_j)))$.  With
$z'=\max_\sigma\max(0,-v(\sigma(z)))$ we get
$-v(\sigma(\omega_h))\le p^c\bigl((z'+m)q^h+\rho'\bigr)\le\mu(q^h+1)$ for
$\mu=p^c\max(z'+m,\rho')$.

(R) At the marked embedding, for $h$ large the term $\rho_m\theta_h^{\,m}$ of
$R(\theta_h)$ has valuation $v(r_m)-mq^h$, strictly smaller than
$v(\rho_j)-jq^h$ for each $j<m$ with $\rho_j\ne0$.  So
$v(R(\theta_h))=v(r_m)-mq^h$, and
$v(\omega_h)=-p^c\bigl(m-v(z)\bigr)q^h+p^cv(r_m)$.  Thus (R) holds with
$\mu_0=p^c(m-v(z))$ and $\kappa=p^c|v(r_m)|$.
\end{proof}

The proof shows that $\varphi(\eC(z))^{p^c}$ has type $p^c(m-v(z))$ when
$r_m\ne0$.

\begin{proof}[Proof of Corollary~\ref{cor:8.4}]
Suppose that $x=\eC(z)$ is algebraic, of degree $b$ over $k$.  The $b+1$
elements $x,x^q,\dots,x^{q^b}$ of $k(x)$ are linearly dependent over $k$, so
there is a nonzero $\varphi=\sum_{i\le b}r_iX^{q^i}$ with $r_i\in k$ and
$\varphi(x)=0$.  Then $\eC(\varphi(\eC(z)))=\eC(0)=0$ is algebraic, against
Corollary~\ref{cor:8.3} with $c=0$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:8.5}]
Let $\varpi=\sum_h\omega_h/D_h^{\,\ell}$ be a regular factorial series, and suppose
that $\varpi=u+c$ with $u\in\cL$ and $c\in\kbar$.  Since $D_0=1$, the series with
numerators $\omega_0-c,\omega_1,\omega_2,\dots$ has sum $u$.  It is again
regular of exponent $\ell$: (Fld) holds over $\Omega(c)$; (I) holds with
$\gamma$ replaced by $\gamma\gamma_c$, where $\gamma_c\in A\setminus\{0\}$ makes
$\gamma_cc$ integral; (G) holds after enlarging $\mu$ to cover $h=0$, since
every embedding of $\Omega(c)$ restricts to an embedding of $\Omega$; and (R)
holds with $h_0$ replaced by $\max(h_0,1)$.  By Theorem~\ref{thm:8.2},
$\eC(u)$ is transcendental, which contradicts $u\in\cL$.  The particular cases
are $u=0$, and $c=0$; by Lemma~\ref{lem:7.6}(b), $A\pit\subset\cL$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:8.6}]
Let $\varpi_i$ have data $\Omega_i,\gamma_i,\mu_i,\mu_0^{(i)},\kappa_i,h_0^{(i)}$
and numerators $\omega^{(i)}_h$, and let $\Omega\subset\Ci$ be the compositum
of the $\Omega_i$.  Every embedding of $\Omega$ restricts to an embedding of
each $\Omega_i$, so each $\varpi_i$ is also regular with $\Omega$ in place of
$\Omega_i$.  Put $\omega_h=\sum_i\omega^{(i)}_h$, so that
$\varpi_1+\dots+\varpi_t=\sum_h\omega_h/D_h^{\,\ell}$.  Then (Fld) holds over $\Omega$,
(I) with $\gamma=\prod_i\gamma_i$, and (G) with $\mu=\max_i\mu_i$.  Let $i_0$ be
the index whose type $\mu_0^{(i_0)}$ is the largest.  For $h$ large and every
$i\ne i_0$, $(\mu_0^{(i_0)}-\mu_0^{(i)})q^h>\kappa_{i_0}+\kappa_i$, so that
$v(\omega_h^{(i_0)})\le-\mu_0^{(i_0)}q^h+\kappa_{i_0}
<-\mu_0^{(i)}q^h-\kappa_i\le v(\omega_h^{(i)})$.  Hence
$v(\omega_h)=v(\omega_h^{(i_0)})$ for $h$ large, and (R) holds with
$\mu_0=\mu_0^{(i_0)}$ and $\kappa=\kappa_{i_0}$.  Theorem~\ref{thm:8.2} applies.
\end{proof}

In the example after Corollary~\ref{cor:8.6}, $\eC(z_1)$ has type $-v(z_1)$
and $\varphi(\eC(z_2))$ has type $m-v(z_2)$, by the remark after the proof of
Corollary~\ref{cor:8.3}; the types differ exactly when
$m\ne v(z_2)-v(z_1)$.

\begin{proof}[Proof of Theorem~\ref{thm:7.1}]
This is Corollary~\ref{cor:8.3} with $z=a$, $\varphi(X)=X$ and $c=0$.
\end{proof}

\section{The space \texorpdfstring{$k+k\,\eC(1)$}{k + k eC(1)}: proof of Theorem~\ref{thm:9.2}}
\label{sec:9}

\begin{corollary}\label{cor:9.1}
If $q$ is even, the number $\eC(\eC(1)^2)$ is transcendental over $k$.  More
generally, for every $q$, every nonzero $z\in\kbar$ and every integer $c\ge0$,
the number $\eC\bigl(\eC(z)^{p^c}\bigr)$ is transcendental over $k$.
\end{corollary}

Together with Theorem~\ref{thm:7.2}, Corollary~\ref{cor:9.1} shows that for
even $q$ both members of Dion's disjunction are transcendental.  For odd $q$,
Proposition~\ref{prop:9.7} shows that $\eC(\eC(1)^2)$ is not algebraic of
degree less than $q/2$; in particular it does not lie in $k$.

\begin{theorem}\label{thm:9.2}
For every finite field $\Fq$ and all $c,c'\in k$: if $\eC\bigl(c+c'\eC(1)\bigr)$
is algebraic over $k$, then $c+c'\eC(1)=0$.  Equivalently, with $\cL$ as in
Corollary~\ref{cor:8.5}, $\bigl(k+k\,\eC(1)\bigr)\cap\cL=\{0\}$.
\end{theorem}

Since $\eC(1)\notin k$ (Corollary~\ref{cor:8.4}), $c+c'\eC(1)=0$ only when
$c=c'=0$.  So $\eC\bigl(c+c'\eC(1)\bigr)$ is transcendental over $k$ whenever
$c$ and $c'$ are not both zero.  For $a,b\in A$ one has
$\eC(a+b\,\eC(1))=C_a(\eC(1))+C_b(\eC(\eC(1)))$, where $C$ is the Carlitz
module (Section~\ref{sec:7.1.4}).  So Theorem~\ref{thm:9.2} says, for
instance, that $C_a(\eC(1))+C_b(\eC(\eC(1)))$ is transcendental unless
$a=b=0$.  Since $A\pit\subset\cL$, Theorem~\ref{thm:9.2} contains the
statement $\pit\notin k+k\,\eC(1)$.  That statement is not new.  For $q\ge3$ it
follows from Denis's theorem that $\pit$ and $\eC(1)$ are algebraically
independent \cite[Corollaire~2(a)]{Den95}, and for every $q$, including $q=2$,
from the algebraic independence of $\eC(1)$ and $\pit$ stated in \cite{Tod26}:
a relation $\pit=c+c'\eC(1)$ with $c'\ne0$ would be an algebraic relation
between them, and $c'=0$ is excluded by the transcendence of $\pit$
\cite{Wad41}.  The new content of Theorem~\ref{thm:9.2} is the statement for
all of $\cL$, that is, for every $u$ with $\eC(u)$ algebraic.

\begin{proof}[Proof of Corollary~\ref{cor:9.1}]
Corollary~\ref{cor:8.3} with $\varphi(X)=X$ gives the general statement.
If $q$ is even then $p=2$, and $z=1$, $c=1$ give $\eC(\eC(1)^2)$.
\end{proof}

In this section $x=\eC(1)$ and $y=\eC(x)=\eC(\eC(1))$.  We deduce
Theorem~\ref{thm:9.2} from the construction of Section~\ref{sec:7} alone.

\subsection{What Section~\ref{sec:7} provides}

In Sections~\ref{sec:7.3}--\ref{sec:7.8} the integer $b\ge1$ is
arbitrary and nothing is assumed about $y$: the hypothesis that $y$ is
algebraic enters Section~\ref{sec:7} only in Section~\ref{sec:7.9}.  So for
every integer $b\ge1$, with the choices \ref{item:P1}--\ref{item:P4} for this $b$
and every $n\ge n_0$, Section~\ref{sec:7} provides the polynomial
$P=FB\in A[T]$, its Newton coefficients $c_0,\dots,c_d\in A$, and the elements
$X_n\in k$ and $Z_n=\sum_rc_ry^{q^r}-X_n$, with the following properties.
\begin{enumerate}[label=\textup{(U\arabic*)},leftmargin=3em]
\item\label{item:U1} $P(\theta_s)=0$ for $L\le s\le H$
  (Lemma~\ref{lem:7.5}(b)).
\item\label{item:U2} $\deg P(\theta_s)\le C$ for $s<L$, $\deg P(\theta_s)\le
  E+dq^s$ for $s>H$, and $\deg c_r\le C$ for $r\le d$ (the proofs of
  Lemmas~\ref{lem:7.16} and~\ref{lem:7.18}).
\item\label{item:U3} $q^d/N\to0$ and $q^L/N\to0$ \eqref{eq:7.8};
  $\limsup C/N<\varepsilon$ and $\limsup E/N<\varepsilon/2$
  (Lemmas~\ref{lem:7.15} and~\ref{lem:7.16}).
\item\label{item:U4} $D_nX_n\in A$ (Corollary~\ref{cor:7.11}), and
  $v(X_n)\ge-C$ (the last sentence of the proof of Lemma~\ref{lem:7.22}, which
  uses only the definition \eqref{eq:7.4}).
\item\label{item:U5} $Z_n\ne0$, $v(Z_n)=v(w_*)\le h_*q^{h_*}$, and
  $\liminf v(Z_n)/N\ge(1-\lambda)Q-\varepsilon$
  (Lemma~\ref{lem:7.17} and Proposition~\ref{prop:7.19}).
\end{enumerate}

\subsection{Joint approximation}

\begin{proposition}\label{prop:9.3}
Let $b\ge1$ and $n\ge n_0$, and let $P$ and $c_r$ be as above.  For $z\in\Ci$
put
\[
  g_n(z)=\sum_{s<L}\frac{P(\theta_s)}{D_s}z^{q^s},\qquad
  t_n(z)=\sum_{s>H}\frac{P(\theta_s)}{D_s}z^{q^s}.
\]
Then $\sum_{r=0}^dc_r\eC(z)^{q^r}=g_n(z)+t_n(z)$.  If moreover
$B_z:=\max(0,-v(z))<L-G$, then $v(t_n(z))\ge(L-G-B_z)q^{H+1}-E$.
\end{proposition}

\begin{proof}
The identity is Lemma~\ref{lem:7.7} together with \ref{item:U1}.  Let $s>H$.  By
\ref{item:U2},
$v\bigl((P(\theta_s)/D_s)z^{q^s}\bigr)\ge-E-dq^s+sq^s-B_zq^s=(s-d-B_z)q^s-E$.
Since $s-d\ge H+1-d=L-G>B_z$, and $x\mapsto(x-d-B_z)q^x$ is increasing for
$x\ge d+B_z$, each term of $t_n(z)$ has valuation at least
$(L-G-B_z)q^{H+1}-E$; the series converges (Lemma~\ref{lem:7.7}), and the
closed ball of that radius contains its sum.
\end{proof}

\begin{proposition}\label{prop:9.4}
For all $z,\xi\in\kbar$, $\eC(\eC(1))\ne\eC(z)+\xi$.
\end{proposition}

\begin{proof}
Suppose that $y=\eC(z)+\xi$.  Put $\mathcal K'=k(z,\xi)\subset\Ci$ and $b=[\mathcal K':k]$, and
make the choices \ref{item:P1}--\ref{item:P4} with this $b$.  Let $n\ge n_0$ be so
large that $B_z<L-G$, with $B_z$ as in Proposition~\ref{prop:9.3}.  Put
$f_n(u)=\sum_{r\le d}c_ru^{q^r}$ for $u\in\Ci$.  By the definition of $Z_n$, the
additivity of $u\mapsto u^{q^r}$ and Proposition~\ref{prop:9.3},
\[
  X_n+Z_n=f_n(y)=f_n(\eC(z))+f_n(\xi)=g_n(z)+t_n(z)+f_n(\xi).
\]
Hence
\begin{equation}\label{eq:9.1}
  W_n:=X_n-g_n(z)-f_n(\xi)=t_n(z)-Z_n .
\end{equation}
The middle expression is finite, so $W_n\in \mathcal K'$.

\emph{Integrality.}  Choose $a_z,a_\xi\in A\setminus\{0\}$ with $a_zz$ and
$a_\xi\xi$ integral over $A$, and put $\Gamma_n=D_na_z^{q^L}a_\xi^{q^d}$.  Then
$\Gamma_nX_n=a_z^{q^L}a_\xi^{q^d}(D_nX_n)\in A$ by \ref{item:U4};
$\Gamma_ng_n(z)=a_\xi^{q^d}\sum_{s<L}P(\theta_s)(D_n/D_s)\,
a_z^{q^L-q^s}(a_zz)^{q^s}$ is integral over $A$, since $D_s\mid D_n$ and
$q^s<q^L$; and
$\Gamma_nf_n(\xi)=D_na_z^{q^L}\sum_rc_r\,a_\xi^{q^d-q^r}(a_\xi\xi)^{q^r}$ is
integral over $A$.  So $\Gamma_nW_n$ is integral over $A$, and
$\deg\Gamma_n=N+q^L\deg a_z+q^d\deg a_\xi$.

\emph{Conjugates.}  Let $\sigma$ be an embedding of $\mathcal K'$.  It fixes $k$ and the
coefficients of $g_n$ and $f_n$, so
$\sigma(W_n)=X_n-g_n(\sigma(z))-f_n(\sigma(\xi))$.  Put
$B'=\max_\sigma\max\bigl(0,-v(\sigma(z)),-v(\sigma(\xi))\bigr)$; it does not
depend on $n$.  By \ref{item:U4}, $v(X_n)\ge-C$.  By \ref{item:U2},
$v(P(\theta_s)/D_s)=sq^s-\deg P(\theta_s)\ge-C$ for $s<L$, so
$v(g_n(\sigma(z)))\ge-C-q^LB'$; and $v(f_n(\sigma(\xi)))\ge-C-q^dB'$.  Hence
$v(\sigma(W_n))\ge-C-q^LB'-q^dB'$ for every $\sigma$.

\emph{The norm.}  Suppose that $W_n\ne0$.  Then $\Gamma_nW_n$ is a nonzero
element of $\mathcal K'$ integral over $A$, so by \ref{item:F4} its norm is a nonzero
element of $A$.  With $\nu$ and $\iota$ as in \ref{item:F4}, $b=\nu\iota$, and
\[
  0\ge\iota\sum_\sigma v\bigl(\sigma(\Gamma_nW_n)\bigr)
  =\iota\sum_\sigma\bigl(-\deg\Gamma_n+v(\sigma(W_n))\bigr).
\]
Keeping one copy of the inclusion and bounding the other $b-1$ terms from
below, we get
\begin{equation}\label{eq:9.2}
  v(W_n)\le b\deg\Gamma_n+(b-1)\bigl(C+q^LB'+q^dB'\bigr).
\end{equation}

\emph{The marked valuation.}  By \eqref{eq:9.1},
$v(W_n)\ge\min\{v(Z_n),v(t_n(z))\}$.  By \ref{item:U5},
$\liminf v(Z_n)/N\ge(1-\lambda)Q-\varepsilon$.  By
Proposition~\ref{prop:9.3}, \eqref{eq:7.8} and \ref{item:U3}, with $B_z$ fixed,
$\liminf v(t_n(z))/N\ge\lambda q^{J+1}-\varepsilon/2>4Q-\varepsilon/2
>(1-\lambda)Q-\varepsilon$.  Hence $\liminf v(W_n)/N\ge(1-\lambda)Q-\varepsilon$.

If $W_n\ne0$ for infinitely many $n$, then along these $n$, by
\eqref{eq:9.2} and \ref{item:U3},
$\limsup v(W_n)/N\le b+(b-1)\varepsilon$, which contradicts
\eqref{eq:7.9}.  So $W_n=0$ for all large $n$.

\emph{Conclusion.}  For such $n$, $Z_n=t_n(z)$ by \eqref{eq:9.1}.  By
\ref{item:U5}, $Z_n\ne0$ and $v(Z_n)\le h_*q^{h_*}$; by
Proposition~\ref{prop:9.3}, $v(Z_n)=v(t_n(z))\ge(L-G-B_z)q^{H+1}-E$.
Dividing by $N$ and letting $n\to\infty$ gives, by \eqref{eq:7.8} and
\ref{item:U3}, $Q\ge\lambda q^{J+1}-\varepsilon/2>4Q-\varepsilon/2$, which is false
because $Q\ge4$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:9.2}]
The two statements are the same, by the definition of $\cL$.  Let $c,c'\in k$
with $c+c'x\in\cL$.  Suppose first that $c'\ne0$.  Then $x+c/c'\in\cL$ by
Lemma~\ref{lem:7.6}(b), so $\xi:=\eC(x+c/c')$ is algebraic, and by
additivity $y=\eC(x)=\eC(-c/c')+\xi$.  This contradicts
Proposition~\ref{prop:9.4} with $z=-c/c'$.  Hence $c'=0$, and $\eC(c)$ is
algebraic.  By Wade's theorem \cite{Wad41},
$\eC(c)$ is transcendental when $c\ne0$; so $c=0$, and $c+c'x=0$.
\end{proof}

The theorem of Wade used here is also Corollary~\ref{cor:8.4}; we quote the
classical result so that this proof does not depend on Section~\ref{sec:8.2}.

\begin{remark}\label{rem:9.5}
Theorem~\ref{thm:9.2} also follows from Corollary~\ref{cor:8.5}.  The
series $x=\sum_h1/D_h$ is regular of exponent $1$, with $\Omega=k$,
$\omega_h=1$, $\gamma=1$, $\mu=\mu_0=\kappa=0$ and $h_0=0$, so
$x\notin\cL+\kbar$.  If $c+c'x\in\cL$ with $c'\ne0$, then $x\in\cL+k$ by
Lemma~\ref{lem:7.6}(b), which is impossible; and if $c'=0$, then $c=0$ by
Corollary~\ref{cor:8.4}.  The same argument, with $z\in\kbar$ in place of
$-c/c'$, gives Proposition~\ref{prop:9.4}: if $y=\eC(z)+\xi$ with
$z,\xi\in\kbar$, then $\eC(x-z)=\xi$ is algebraic, so $x\in\cL+\kbar$.
\end{remark}

\begin{remark}\label{rem:9.6}
By Lemma~\ref{lem:7.6}(b), $A\pit\subset\cL$, so Theorem~\ref{thm:9.2}
gives $A\pit\cap\bigl(k+k\,\eC(1)\bigr)=\{0\}$; in particular
$\pit\notin k+k\,\eC(1)$.  As explained after Theorem~\ref{thm:9.2}, this
consequence is not new: it follows from \cite[Corollaire~2(a)]{Den95} for
$q\ge3$ and from \cite{Tod26} for every $q$.  Theorem~\ref{thm:9.2} concerns
every element $u$ of $\cL$, not only the multiples of $\pit$.
\end{remark}

\subsection{A degree bound for odd \texorpdfstring{$q$}{q}}

\begin{proposition}\label{prop:9.7}
Let $f\in A[X]$ be a polynomial of degree $m\ge1$ whose derivative $f'$ is not
zero.  Then $\eC(f(\eC(1)))$ is not algebraic over $k$ of any degree $b$ with
$bm<q$.  In particular, if $q$ is odd, then $\eC(\eC(1)^2)$ is not algebraic
over $k$ of degree less than $q/2$, and it does not lie in $k$.
\end{proposition}

\begin{proof}
Put $x=\eC(1)$ and $y_f=\eC(f(x))$.  We use that $x$ is transcendental over $k$,
which is Wade's theorem \cite{Wad41} (and also Corollary~\ref{cor:8.4}), and
that $v(x)=0$, since $x=1+\sum_{h\ge1}1/D_h$.  Suppose that
$b=[k(y_f):k]$ satisfies $bm<q$.  Fix, before $n$, a real number $\lambda$ with
$0<\lambda<1/8$ and $(1-\lambda)q>bm$, and an integer $J\ge1$ with
$\lambda q^J>2$.  For $n\ge1$ put $L=\lfloor\lambda n\rfloor$, $H=n+J$,
$N=nq^n$, $S=\sum_{i=L}^Hq^i$ and $d=H-L+1$; let $F$ be the filter of
Lemma~\ref{lem:7.5}, and let $c_0,\dots,c_d\in A$ be its Newton coefficients.
Let $n$ be so large that $L\ge1$, so that $d\le H$.  By \ref{item:F2} and
Lemma~\ref{lem:7.5}, $\deg c_r\le S$ for every $r\le d$, as in the proof of
Lemma~\ref{lem:7.16}.  Write $f=\sum_{i=0}^mp_iX^i$, put
$h_f=\max_i\deg p_i$, and put $f^{(s)}=\sum_ip_i^{\,q^s}X^i$, so that
$f(x)^{q^s}=f^{(s)}(x^{q^s})$.

By Lemma~\ref{lem:7.7} and Lemma~\ref{lem:7.5}(b),
\[
  \sum_{r=0}^dc_ry_f^{\,q^r}=\sum_{s<L}\frac{F(\theta_s)}{D_s}f^{(s)}(x^{q^s})
  +\sum_{s>H}\frac{F(\theta_s)}{D_s}f^{(s)}(x^{q^s}).
\]
\emph{Approximations.}  By Lemma~\ref{lem:7.3}(b),
$x^{q^s}=\sum_iD_i^{-q^s}=\sum_{g\ge s}K_s(\theta_g)/D_g$.  For $s\le n$ put
$\xi_s=\sum_{g=s}^nK_s(\theta_g)/D_g$ and
$\delta_s=x^{q^s}-\xi_s=\sum_{g>n}K_s(\theta_g)/D_g$.  Since
$v(K_s(\theta_g)/D_g)=(g-s)q^g$ increases strictly with $g$, we have
$v(\xi_s)\ge0$ and $v(\delta_s)=(n+1-s)q^{n+1}$.  Put
\[
  X_n=\sum_{s<L}\frac{F(\theta_s)}{D_s}f^{(s)}(\xi_s)\in k,\qquad
  Z_n=\sum_{r=0}^dc_ry_f^{\,q^r}-X_n .
\]

\emph{The denominator.}  We have $\xi_s\in D_n^{-1}A$, since $D_g\mid D_n$,
and $\xi_s/D_s=\sum_g\bigl(K_s(\theta_g)/D_s\bigr)/D_g\in D_n^{-1}A$ by
Lemma~\ref{lem:7.4}.  For $i\ge1$,
$p_i^{\,q^s}\xi_s^{\,i}/D_s=p_i^{\,q^s}(\xi_s/D_s)\xi_s^{\,i-1}\in D_n^{-i}A$,
and $p_0^{\,q^s}/D_s\in D_n^{-1}A$ since $D_s\mid D_n$.  Hence
$D_n^{\,m}X_n\in A$.

\emph{The low terms.}  Let $s<L$.  Expanding $f^{(s)}$ at $x^{q^s}$ with Hasse
derivatives, which is exact for polynomials,
\[
  f^{(s)}(x^{q^s})-f^{(s)}(\xi_s)=(f^{(s)})'(x^{q^s})\,\delta_s
  -\sum_{j\ge2}(f^{(s)})^{[j]}(x^{q^s})\,(-\delta_s)^j .
\]
Since $i^{q^s}=i$ for $i\in\mathbb F_p$, we have
$(f^{(s)})'(x^{q^s})=\sum_i(ip_i)^{q^s}x^{(i-1)q^s}=f'(x)^{q^s}$.  Put
$\nu=v(f'(x))$; it is finite, because $f'\ne0$ and $x$ is transcendental.  The
Hasse derivatives $(f^{(s)})^{[j]}$ have coefficients
$\binom ij p_i^{\,q^s}\in A$ of degree at most $q^sh_f$, and $v(x^{q^s})=0$, so
for $j\ge2$ the $j$-th term has valuation at least
$-q^sh_f+jv(\delta_s)$.  This exceeds $v(f'(x)^{q^s}\delta_s)=q^s\nu+v(\delta_s)$
by at least $v(\delta_s)-q^s(h_f+|\nu|)\ge(n+1-L)q^{n+1}-q^L(h_f+|\nu|)$, which
is positive for large $n$.  Since $\deg F(\theta_s)=S$
(Lemma~\ref{lem:7.5}(a)), the term
$\zeta_s=\bigl(F(\theta_s)/D_s\bigr)\bigl(f^{(s)}(x^{q^s})-f^{(s)}(\xi_s)\bigr)$
therefore has valuation exactly
\[
  V_s=sq^s-S+q^s\nu+(n+1-s)q^{n+1}.
\]
For $s+1<L$,
$V_s-V_{s+1}=q^{n+1}+sq^s-(s+1)q^{s+1}-(q^{s+1}-q^s)\nu
\ge q^{n+1}-(L+|\nu|)q^L$, which is positive for large $n$.  So $V_{L-1}$ is the
unique smallest of the $V_s$, and $v\bigl(\sum_{s<L}\zeta_s\bigr)=V_{L-1}$.

\emph{The high terms.}  For $s>H$, $v(F(\theta_s)/D_s)=(s-d)q^s$ by
Lemma~\ref{lem:7.5}(c), and $v(f^{(s)}(x^{q^s}))\ge-q^sh_f$.  Since
$s-d\ge H+1-d=L$, for $L>h_f$ each high term has valuation at least
$(L-h_f)q^{H+1}$.  As $n\to\infty$, $V_{L-1}/N\to(1-\lambda)q$, while
$(L-h_f)q^{H+1}/N\to\lambda q^{J+1}>2q$.  So for large $n$ every high term, and
hence (by the closed-ball argument) their convergent sum, has valuation larger
than $V_{L-1}$.  Therefore $Z_n\ne0$, $v(Z_n)=V_{L-1}$, and
$v(Z_n)/N\to(1-\lambda)q$.

\emph{The norm.}  Let $a\in A\setminus\{0\}$ be such that $ay_f$ is integral
over $A$.  The element
$W=a^{q^d}D_n^{\,m}Z_n=\sum_rc_rD_n^{\,m}a^{q^d-q^r}(ay_f)^{q^r}-a^{q^d}D_n^{\,m}X_n$
lies in $k(y_f)$, is integral over $A$ and is nonzero.  Let $\sigma$ be an
embedding of $k(y_f)$, and put
$B_0=\max_\sigma\max(0,-v(\sigma(y_f)))$.  Then
$\sigma(Z_n)=\sum_rc_r\sigma(y_f)^{q^r}-X_n$, with
$v(c_r\sigma(y_f)^{q^r})\ge-S-q^dB_0$ and
$v(X_n)\ge\min_{s<L}\bigl(v(F(\theta_s)/D_s)+v(f^{(s)}(\xi_s))\bigr)\ge-S-q^Lh_f$,
because $v(F(\theta_s)/D_s)=sq^s-S\ge-S$ and $v(\xi_s)\ge0$.  As in the proof
of Proposition~\ref{prop:7.23},
\[
  v(Z_n)\le b\bigl(mN+q^d\deg a\bigr)+(b-1)\bigl(S+q^dB_0+q^Lh_f\bigr).
\]
Since $S$, $q^d=q^{n+J+1-L}$ and $q^L$ are $o(N)$, this gives
$\limsup v(Z_n)/N\le bm$.  Hence $(1-\lambda)q\le bm$, which contradicts the
choice of $\lambda$.

For the last assertion take $f=X^2$: for odd $q$, $f'=2X\ne0$, $m=2$, and
$b=1$ satisfies $2b<q$.
\end{proof}

\begin{remark}[computations used as sanity checks]
\label{rem:9.8}

The following exact computations were made.  They are not part of the proofs; none of them reaches the range of
$n$ in which the asymptotic inequalities hold.

\begin{enumerate}[leftmargin=2em]
\item \emph{Identities.}  In exact polynomial arithmetic over $\mathbb F_2$
  and $\mathbb F_3$, with $(q,n,L,G,H)=(2,5,4,2,8)$ and $(3,2,2,1,4)$: the
  identity \eqref{eq:7.6} at all levels $h\le9$ and $h\le5$
  respectively, the vanishing of the levels $n+1,\dots,n+G$, the equality of
  the next level with $\det M\ne0$, and the agreement of $\deg\det M$
  ($2562$ and $315$) with $\Delta(\cI^*)$.  These parameters have $J=G+1$ and
  $d>n$, so they test the identities only.
\item \emph{Structure, over many fields.}  For $28$ parameter sets with
  $q\in\{2,3,4,5,7,8,9\}$ and $n\le10$: Lemma~\ref{lem:7.4} for all
  $s\le h\le H+2$; Lemma~\ref{lem:7.13}; the degree of every
  Cauchy--Binet summand, with $\cI^*$ the unique maximiser and
  $\deg\det M=\Delta(\cI^*)$ in every case; the bounds of
  Lemmas~\ref{lem:7.15} and~\ref{lem:7.16} (the latter nearly sharp, for
  instance $\max_r\deg c_r=1144$ against $C=1148$); and the aligned identity,
  with $D_nX_n$ computed from the definition \eqref{eq:7.4}.
\item \emph{The true series.}  Expanding $y$ in powers of $1/\theta$ to finite
  precision and computing $Z_n$ directly from its definition, without using
  Proposition~\ref{prop:7.9}: in all $22$ of the above parameter sets in
  which the computed later pairs have larger valuation than $w_*$, one finds
  $v(Z_n)=v(w_*)$.  In the remaining $6$, in which $J$ is too small, $v(Z_n)$
  equals the smallest valuation of a high pair; for example, for
  $(q,n,L,G,J)=(2,10,2,1,3)$, $v(w_*)=12296$ but $v(Z_n)=-2042$.  An
  independent computation over $\mathbb F_2$ with $(n,L,G,J)=(5,4,2,3)$ gave
  $v(Z_n)=v(w_*)=-514$.
\item \emph{The threshold.}  Taking $G$ minimal in \ref{item:P1}, $\lambda$ equal
  to half its upper bound in \ref{item:P2} and $J$ minimal in \ref{item:P3}, and
  illustrative values of $\deg a$ and $B_0$, the least $n_0$ from which all the
  conditions of Section~\ref{sec:7.4} and the final comparison hold
  was computed exactly; for example $n_0=559314$ for $(q,b)=(2,1)$, where
  $G=3$, $\lambda=1/19200$ and $J=20$, and $n_0=11653$ for $(q,b)=(4,1)$.  The
  binding condition is always the final comparison of \eqref{eq:7.16} with
  \eqref{eq:7.18}.
\item \emph{The smallness of $\lambda$.}  At $L=n$, far outside
  $\lambda<1/8$, the subset $\cI^*$ stops being the unique maximiser of
  $\Delta$ at $n=17$ for $(q,G)=(2,1)$, at $n=34$ for $(2,2)$ and at $n=42$ for
  $(3,1)$; in the last case the top degree is attained three times, and since all summands
  have the same leading coefficient, such a tie would cancel in characteristic
  $3$.  With $L=\lfloor n/8\rfloor$ no failure occurs for $n<400$ in these
  three families.
\item \emph{The criterion.}  For Theorem~\ref{thm:8.2}, the identities of
  Lemma~\ref{lem:8.7}, the vanishing $\Lambda_{n+1}=\dots=\Lambda_{n+G}=0$,
  the equality $\Lambda_{h_*}=\gamma^{Gq^{n+G}}\det M\ne0$, and the uniqueness
  of the extremal subset in the Cauchy--Binet expansion, with the predicted
  valuation, were checked in small cases with $q\in\{2,3\}$ and
  $\ell\in\{1,2,3\}$.  The numerators were of three kinds: $z^{q^h}R(\theta_h)$
  with $z\in A$ and $R\in A[T]$; numerators in the extension
  $k(\theta^{1/2})$, with half-integral valuations; and numerators in $A$ of
  prescribed degree $\mu_0q^h+\eta_h$ with random $|\eta_h|\le3$.  In four
  cases with $q=2$, among them $\eC(\eC(1)^2)$ with $\ell=2$, the valuation of
  $Z_n$ computed from the series of $\eC(\varpi)$ itself agreed with the prediction
  of Lemma~\ref{lem:8.7}.  Only prime $q$ was used, so the case $\ell=p^c$
  with $q$ not prime was not tested.
\item \emph{The degree bound.}  For $q=3$, $f=X^2$, $n=4$ and $L\in\{2,3\}$, the
  valuation of each low term $\zeta_s$ in the proof of
  Proposition~\ref{prop:9.7} was computed from the series of $\eC(1)$ and
  agreed with $V_s$.
\end{enumerate}
\end{remark}

\part{Drinfeld modules of every rank at the infinite place}
\section{Preliminaries}
\label{sec:10}

\subsection{Notation}
\label{sec:10.1}

We normalize the absolute value of $\Ci$ by $|\theta|=q$.  For a field $M$
containing $\Fq$, an integer $j\ge0$ and $f=\sum_ma_mt^m\in M((t))$ we write
$f^{(j)}=\sum_ma_m^{q^j}t^m$ and $\sigma f=f^{(1)}$; when $M$ is perfect the
same formula defines $f^{(j)}$ for $j<0$.  The twist $\sigma$ fixes $t$, is
applied entrywise to vectors and matrices, and on $\Ci$ it is the $q$-th power
map.  Let $\Tate=\Ci\langle t\rangle$ be the Tate algebra of power series
converging on the closed unit disc and $\LL=\Frac\Tate$; then $\LL$ is
contained in $\Ci((t))$ and in the completion $\cG$ of $\Ci(t)$ for the Gauss
norm, and a transcendence degree of a finitely generated extension of $\Ci(t)$
inside $\LL$ does not depend on which of the two embeddings is used.

On the coefficient side we write $\OT=\Fq[[t]]$, $\KT=\Fq((t))$,
$\QT=\Fq(t)$, and $\OmT$ for an algebraic closure of $\KT$.  We identify $A$
with $\Fq[t]\subset\OT$ by $T\mapsto t$; this is the identification used for
Tate modules, and it is different from the characteristic map
$T\mapsto\theta$.  Accordingly a finite extension $E$ of $k=\Fq(\theta)$ gives
the $\KT$-algebra $E_T=E\otimes_k\KT$, where $k\to\KT$ is $\theta\mapsto t$.
For a field $K\subset\Ci$ we write $K^{\rm sep}$ for its separable closure in
$\Ci$ and $G_K=\Gal(K^{\rm sep}/K)$.  For a field $B$ and a point $\xi$ with
coordinates in an extension of $B$, $\Loc_B(\xi)$ is the Zariski closure of
$\xi$ over $B$, and $\dim\Loc_B(\xi)=\trdeg_BB(\xi)$.

\subsection{Drinfeld modules}

\begin{fact}[analytic uniformization
{\cite[Theorems~2.2 and~3.11, Proposition~2.3]{Poo21}}]
\label{fact:10.1}
Let $\phi$ be a Drinfeld $A$-module of rank $r$ over $\Ci$ with characteristic
map $T\mapsto\theta$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item The exponential $e_\phi$ is an entire, surjective, $\Fq$-linear function
with $e_\phi(z)=z+O(z^q)$ and $e_\phi(a(\theta)z)=\phi_a(e_\phi(z))$ for
$a\in A$, and its kernel $\Lambda_\phi$ is a discrete $A$-submodule of $\Ci$,
free of rank $r$.  For $0\ne a\in A$,
$\phi[a]=e_\phi\bigl(a(\theta)^{-1}\Lambda_\phi\bigr)$.
\item Let $\psi$ be a second Drinfeld module of rank $r$.  The morphisms
$b\colon\phi\to\psi$, that is the $b\in\Ci\{\tau\}$ with
$b\phi_T=\psi_Tb$, correspond bijectively to the $c\in\Ci$ with
$c\Lambda_\phi\subseteq\Lambda_\psi$, by $c=db$ and
$e_\psi(cz)=b(e_\phi(z))$.  Every discrete $A$-submodule of $\Ci$ that is free
of rank $r$ is the period lattice of a Drinfeld module of rank $r$.
\end{enumerate}
\end{fact}

For the formulation over a finite extension of $\ki$ with
Galois-stable lattices, see \cite[\S3, Proposition~3.1]{Dri74}.

\begin{lemma}
\label{lem:10.2}
Let $\phi$ be a Drinfeld $A$-module of rank $r$ over $\kbar$ and
$R=\End_{\kbar}(\phi)$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item The differential $d\colon R\to\kbar$ is an injective ring homomorphism,
every endomorphism of $\phi$ over $\Ci$ has its coefficients in $\kbar$, and
the same holds for every morphism between Drinfeld modules over $\kbar$.
\item $R$ is a free $A$-module of finite rank, $E_\phi=dR\otimes_Ak$ is a field
acting on $k\Lambda_\phi$, and $r=s_\phi h_\phi$ with
$h_\phi=\dim_{E_\phi}k\Lambda_\phi$.
\item The $\ki$-algebra $E_\phi\otimes_k\ki$ is a field.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Let $b=\sum_{\ell\ge0}b_\ell\tau^\ell$ be a nonzero morphism from $\phi$
to a Drinfeld module $\psi$, $\psi_T=\theta+\sum_i\kappa'_i\tau^i$.  Comparing
the coefficients of $\tau^\ell$ in $b\phi_T=\psi_Tb$ gives
\begin{equation}\label{eq:10.1}
  (\theta^{q^\ell}-\theta)\,b_\ell
  =\sum_{i=1}^{\min(r,\ell)}\bigl(\kappa'_i\,b_{\ell-i}^{q^i}
     -b_{\ell-i}\,\kappa_i^{q^{\ell-i}}\bigr).
\end{equation}
If $b_0=0$ and $\ell$ is the least index with $b_\ell\ne0$, then
\eqref{eq:10.1} gives $(\theta^{q^\ell}-\theta)b_\ell=0$ with $\ell>0$,
which is impossible because $\theta$ is transcendental over $\Fq$.  So
$db=b_0\ne0$, and $d$ is injective.  For algebraicity, let $n$ be the
$\tau$-degree of $b$ and compare the coefficients of $\tau^{n+r-i}$ in
$b\phi_T=\psi_Tb$ for $i=0,1,\dots,n$.  For $i=0$ this gives
$b_n\kappa_r^{q^n}=\kappa'_rb_n^{q^r}$, so $b_n$ is algebraic over
$\kbar$; for $i\ge1$ it gives
$\kappa'_rb_{n-i}^{q^r}-\kappa_r^{q^{n-i}}b_{n-i}=c_i$, where $c_i$ is a
polynomial in $b_{n-i+1},\dots,b_n$ and the coefficients of $\phi,\psi$, a
nonzero polynomial equation for $b_{n-i}$ over the field generated by the
previous coefficients.  Hence every $b_\ell$ is algebraic over $\kbar$, that is,
lies in $\kbar$.  The same argument applies to endomorphisms over $\Ci$.

(b) By Fact~\ref{fact:10.1}(b), $dR$ is a subring of
$\{c\in\Ci:c\Lambda_\phi\subseteq\Lambda_\phi\}$, which acts faithfully on
$\Lambda_\phi\cong A^r$; so $R$ is an $A$-submodule of a free $A$-module of
finite rank, hence free of finite rank.  As $dR$ is a domain finite over $A$,
$dR\otimes_Ak$ is a field $E_\phi$, and it acts on $k\Lambda_\phi$, which is
therefore an $E_\phi$-vector space; comparing dimensions over $k$ gives
$r=s_\phi h_\phi$.

(c) An $A$-basis $\lambda_1,\dots,\lambda_r$ of $\Lambda_\phi$ is linearly
independent over $\ki$.  Otherwise its $\ki$-span $W$ has dimension $b<r$; the
$q^{Nr}$ elements $\sum_ia_i\lambda_i$ with $\deg a_i<N$ lie in a ball of
radius $O(q^N)$ of $W$, which is covered by $O(q^{Nb})$ balls of any fixed
radius $\epsilon>0$, so for large $N$ two of them are within $\epsilon$, and
their difference is a nonzero period of absolute value less than $\epsilon$,
against discreteness.  Hence $k\Lambda_\phi\otimes_k\ki\to\Ci$ is injective.
For $0\ne\lambda\in\Lambda_\phi$ we have $E_\phi\lambda\subseteq k\Lambda_\phi$,
so the ring homomorphism $E_\phi\otimes_k\ki\to\Ci$,
$x\otimes c\mapsto cx$, is injective after multiplication by $\lambda$; its
source is therefore a domain, finite over $\ki$, hence a field.
\end{proof}

\subsection{Anderson generating functions}
\label{sec:10.3}

Fix $\phi$ as above, write $e=e_\phi$, $\Lambda=\Lambda_\phi$, and for
$z\in\Ci$ put
\[
  f_z(t)=\sum_{m\ge0}e\bigl(z/\theta^{m+1}\bigr)t^m,\qquad
  \bG_z=\bigl(f_z^{(1)},\dots,f_z^{(r)}\bigr)^{\mathsf t},\qquad
  F_j(z)=f_z^{(j)}(\theta)\quad(j\ge1).
\]

\begin{lemma}
\label{lem:10.3}
Let $z\in\Ci$ and $\alpha=e(z)$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item For $j\ge0$ the series $f_z^{(j)}$ converges on $|t|<|\theta|^{q^j}$,
locally uniformly in $z$; in particular every $f_z^{(j)}$ lies in $\Tate$, and
for $j\ge1$ it is analytic on a disc of radius larger than $|\theta|$.
\item $(t-\theta)f_z=\sum_{j=1}^r\kappa_jf_z^{(j)}-\alpha$, and for $j\ge1$
\begin{equation}\label{eq:10.2}
  \kappa_r^{q^j}f_z^{(r+j)}=(t-\theta^{q^j})f_z^{(j)}+\alpha^{q^j}
  -\sum_{\ell=1}^{r-1}\kappa_\ell^{q^j}f_z^{(\ell+j)} .
\end{equation}
\item For $j\ge1$, $F_j(z)=\sum_{m\ge0}\theta^me(z/\theta^{m+1})^{q^j}$; $F_j$
is an entire $\Fq$-linear function without linear term,
$F_j(\theta z)-\theta F_j(z)=e(z)^{q^j}$, and $F_j=F_{\phi,j}$ for $1\le j<r$.
\item $\sum_{j=1}^r\kappa_jF_j(z)=e(z)-z$.
\item Put $\bY(z)=(z,F_1(z),\dots,F_{r-1}(z))$.  Then
$\kbar(\alpha,\bG_z(\theta))=\kbar(\alpha,\bY(z))$; more precisely the passage
between $\bG_z(\theta)=(F_1(z),\dots,F_r(z))$ and $\bY(z)$ is an invertible
affine map with coefficients in $\kbar(\alpha)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) For $z\ne0$, $e(w)=w+O(w^q)$ gives $|e(z/\theta^{m+1})|=|z|q^{-m-1}$ for
large $m$, so the coefficients of $f_z^{(j)}$ have absolute value
$|z|^{q^j}q^{-(m+1)q^j}$ for large $m$, uniformly for $z$ in a bounded set.

(b) Since $e(\theta w)=\phi_T(e(w))$,
\[
  f_{\theta z}=\sum_{m\ge0}e(z/\theta^m)t^m=\alpha+tf_z,\qquad
  f_{\theta z}=\sum_{m\ge0}\phi_T\bigl(e(z/\theta^{m+1})\bigr)t^m
  =\theta f_z+\sum_{j=1}^r\kappa_jf_z^{(j)} .
\]
Comparing the two expressions gives the first identity, and twisting it $j$
times gives \eqref{eq:10.2}.

(c) Evaluating the series of $f_z^{(j)}$ at $t=\theta$, inside its disc of
convergence, gives the formula.  The terms converge locally uniformly in $z$,
and each is a power series in $z$ whose exponents are powers $q^n$ with $n\ge
j\ge1$; this gives the first assertions.  The functional equation is
\[
  F_j(\theta z)=\sum_{m\ge0}\theta^me(z/\theta^m)^{q^j}
  =e(z)^{q^j}+\theta\sum_{m\ge0}\theta^me(z/\theta^{m+1})^{q^j}.
\]
An entire $\Fq$-linear function $G$ without linear term with
$G(\theta z)=\theta G(z)$ vanishes, since its coefficient $c_n$ of $z^{q^n}$
satisfies $c_n\theta^{q^n}=\theta c_n$; hence $F_j=F_{\phi,j}$.

(d) Since $\sum_j\kappa_je(w)^{q^j}=e(\theta w)-\theta e(w)$, the partial sums
telescope:
\[
  \sum_{m=0}^N\theta^m\sum_{j=1}^r\kappa_je(z/\theta^{m+1})^{q^j}
  =e(z)-\theta^{N+1}e(z/\theta^{N+1}),
\]
and the right side tends to $e(z)-z$.

(e) This is (d) solved for $F_r(z)$, using $\kappa_r\ne0$.
\end{proof}

\needspace{5\baselineskip}
\begin{lemma}
\label{lem:10.4}
\leavevmode
\begin{enumerate}[label=\textup{(\alph*)}]
\item For $b=\sum_\ell b_\ell\tau^\ell\in\End(\phi)$ and $z\in\Ci$,
$f_{db\cdot z}=\sum_\ell b_\ell f_z^{(\ell)}$, and
$\bG_{db\cdot z}=M_b(t)\bG_z+P_b\bigl(t,e(z)\bigr)$, where $M_b$ has entries in
$\kbar[t]$ and $P_b$ is polynomial in $t$ and in the powers $e(z)^{q^i}$,
with coefficients in $\kbar$.  The same holds for a morphism $b\colon\phi\to\psi$
of Drinfeld modules over $\kbar$, with $f^\psi_{db\cdot z}=\sum_\ell
b_\ell(f^\phi_z)^{(\ell)}$.
\item For $a=\sum_{i=0}^ma_iT^i\in A$,
$f_{a(\theta)z}=a(t)f_z+R_a\bigl(t;e(z)\bigr)$ with
\[
  R_a(t;X)=\sum_{j=0}^{m-1}t^j\sum_{i=j+1}^ma_i\,\phi_{T^{i-1-j}}(X);
\]
hence $\bG_{a(\theta)z}=a(t)\bG_z+P_a(t,e(z))$.
\item Let $z_1,\dots,z_b\in\Ci$ and $w\in\sum_iE_\phi z_i$.  Then $e(w)$ is
algebraic over $\kbar(e(z_i):i)$, $\bG_w\in\Ci(t)(\bG_{z_i}:i)$, and
$\bY(w)$ is algebraic over $\kbar\bigl(e(w),e(z_i),\bY(z_i):i\bigr)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) By Fact~\ref{fact:10.1}(b), $e(db\cdot w)=b(e(w))$; applied to
$w=z/\theta^{m+1}$ this gives the first identity coefficientwise.  After
$j\ge1$ twists every index on the right is at least one, and the indices
larger than $r$ are removed by repeated use of \eqref{eq:10.2}.  The same
computation applies to a morphism.

(b) By induction on $i$, $f_{\theta^iz}=t^if_z+\sum_{j=0}^{i-1}t^je(\theta^{i-1-j}z)$,
from $f_{\theta w}=e(w)+tf_w$; and $e(\theta^cz)=\phi_{T^c}(e(z))$.  The map
$z\mapsto f_z$ is $\Fq$-linear.

(c) Clearing denominators, there are $0\ne a\in A$ and $b_i\in\End(\phi)$ with
$a(\theta)w=\sum_idb_i\cdot z_i$.  Then $\phi_a(e(w))=\sum_ib_i(e(z_i))$, so
$e(w)$ is algebraic over $\kbar(e(z_i))$.  By (a), (b) and additivity of
$z\mapsto\bG_z$,
\[
  a(t)\bG_w+P_a\bigl(t,e(w)\bigr)=\sum_i\Bigl(M_{b_i}(t)\bG_{z_i}
  +P_{b_i}\bigl(t,e(z_i)\bigr)\Bigr),
\]
which gives $\bG_w\in\Ci(t)(\bG_{z_i})$, and at $t=\theta$, where
$a(\theta)\ne0$, it gives $\bG_w(\theta)$ in
$\kbar(e(w),e(z_i),\bG_{z_i}(\theta))$.  Lemma~\ref{lem:10.3}(e) converts
this into the statement for $\bY$.
\end{proof}

By Lemma~\ref{lem:10.4}(c) applied to periods, for an $E_\phi$-basis
$\omega_1,\dots,\omega_h$ of $k\Lambda_\phi$ consisting of periods,
\begin{equation}\label{eq:10.3}
  \cP_\phi\subseteq\kbar\bigl(\bY(\omega_1),\dots,\bY(\omega_h)\bigr)^{\rm alg},
\end{equation}
so $\trdeg_{\kbar}\cP_\phi\le rh=r^2/s$.

\begin{remark}
\label{rem:10.5}
Linear independence over $E_\phi$ in Theorem~\ref{thm:D} is independence for
the action of endomorphisms through their differentials.  Independence of
the $u_i$ as points of the module $\phi$, that is $\sum_ib_i(u_i)=0$ with
$b_i\in\End(\phi)$ only for $b_i=0$, is not sufficient.  For the Carlitz
module and the fixed generator $\pit$, the numbers $u_i=\theta^{i-1}\pit$,
$1\le i\le n$, are periods, so $k(u,\eC(u))=k(\pit)$ has transcendence degree
one; but a relation $\sum_iC_{a_i}(u_i)=0$ with $m=\max_i\deg a_i$ would be a
polynomial equation for $\pit$ over $k$ with leading coefficient
$\sum_{\deg a_i=m}\mathrm{lc}(a_i)\theta^{(i-1)q^m}\ne0$, which is impossible
since $\pit$ is transcendental.
\end{remark}

\subsection{Galois images}
\label{sec:10.4}

For a Drinfeld module $\phi$ over a field $K\subset\Ci$ let
$T_T\phi=\varprojlim_m\phi[T^m]$, with transition maps $\phi_T$, and
$V=V_T\phi=T_T\phi\otimes_{\OT}\KT$.  The group $G_K$ acts on $T_T\phi$ through
$\rho_T\colon G_K\to\Aut_{\OT}(T_T\phi)$, and endomorphisms defined over $K$
act on it commuting with $\rho_T$.  By Fact~\ref{fact:10.1}(a) the map
$\lambda\mapsto(e(\lambda/\theta^m))_{m\ge1}$ identifies $\Lambda\otimes_A\OT$
with $T_T\phi$, compatibly with endomorphisms, so that by
Lemma~\ref{lem:10.2}(b) $V$ is a free $E_T$-module of rank $h$, where
$E_T=E_\phi\otimes_k\KT$.  The ring $E_T$ is reduced, since $\KT/\QT$ is
separable.  We write elements of $T_T\phi$ as sequences $v=(v_m)_{m\ge1}$; then
$(av)_m=\phi_a(v_m)$ for $a\in A$, and an element of $R\otimes_A\OT$ acts on
$v_m$ through any representative in $R$ modulo $T^mR$.

\begin{fact}[Pink {\cite[Theorem~0.2, pp.~393--394]{Pin97}}]
\label{fact:10.6}
Let $K$ be a field finitely generated over $k$ and $\phi$ a Drinfeld $A$-module
over $K$ with characteristic map $T\mapsto\theta$, all of whose endomorphisms
over an algebraic closure of $K$ are defined over $K$.  Then $\rho_T(G_K)$ is
open in the centralizer of $\End_K(\phi)$ in $\Aut_{\KT}(V_T\phi)$.
\end{fact}

These are the hypotheses of \cite[Theorem~0.2]{Pin97} as we use them.  Pink
works with a Drinfeld module of generic characteristic over a finitely
generated field, that is, one whose characteristic homomorphism from $A$ to
the field is injective; here it is $T\mapsto\theta$, which is injective
because $\theta$ is transcendental over $\Fq$.  His theorem concerns the image
of Galois on the Tate modules at any finite set of primes of $A$, and we use it
for the single prime $(T)$, for which the completed local ring and field are
$\OT$ and $\KT$.  Once the geometric endomorphisms are defined over $K$, neither
$\End_K(\phi)=A$ nor separability of its fraction field over $k$ is
required.  The transcendence degree of $K$ over $k$ may be any
nonnegative integer.

For $\End=A$ this is also contained in the adelic theorem of Pink and R\"utsche
\cite[Theorem~0.1]{PR09}, and for the Carlitz module over $k$ the image is all of
$\OT^\times$, by projecting the surjective adelic character to
the factor at $(T)$ \cite[\S\S1.4 and~5.0.1]{Zyw11}.
For the historical contributions of Carlitz and Hayes see
\cite[\S1.1]{Zyw11}.

\begin{corollary}
\label{cor:10.7}
Let $\phi$ be a Drinfeld module over $\kbar$, and let $K\subset\Ci$ be a field
finitely generated over $k$ that contains the coefficients of $\phi$ and of an
$A$-basis of $\End(\phi)$.  Then $\Gamma=\rho_T(G_K)$ is open in
$\Aut_{E_T}(V)$, there is $b\ge1$ with $(1+t^b\OT)\cdot I\subseteq\Gamma$, and
the same holds for every finitely generated extension of $K$.  The field $K$
may have any transcendence degree over $k$.
\end{corollary}

\begin{proof}
The centralizer of $\End(\phi)$ in $\Aut_{\KT}(V)$ is $\Aut_{E_T}(V)$, and
Fact~\ref{fact:10.6} applies to $K$ and to every finitely generated extension
of it.  An open subgroup of $\Aut_{E_T}(V)$ contains every element congruent to
the identity modulo a high power of $t$ on $T_T\phi$, in particular the scalars
$1+t^bc$, $c\in\OT$, for large $b$.
\end{proof}

\subsection{The Frobenius incidence formula}
\label{sec:10.5}

We use Theorem~A (Section~\ref{sec:4}), the Frobenius incidence formula, in the
case of the projective line; the curve variable, written $T$ there, is written $t$ here.
We use the theorem only for
$\mathbb F=\Fq$, $C=\PP^1$ with affine coordinate $t$, the embedding
$\Fq(t)\to\Ci$, $t\mapsto\theta$, and the marking $a=\theta$, so that
$a_i=\theta^{1/q^i}$; this is the setting of Theorem~\ref{thm:6.1}.  By
the remark in Section~\ref{sec:10.1}, $D$ may be computed in
$\LL\subset\Ci((t))$.

Of this theorem we use exactly two assertions: the formula
\eqref{eq:4.3} for the locus $X$ of the tuple itself, in the proofs of
Theorems~\ref{thm:13.2} and~\ref{thm:15.9} and of Theorem~\ref{thm:J}; and the
inequality \eqref{eq:4.4} with $X_0=X$, in the proof of
Theorem~\ref{thm:G}.  The statement of Theorem~A contains a
further assertion, that near $\xi$ the incidence set is cut out by $D$ of the
observation coordinates, which we do not use.  The proof of the theorem is
given in full in Appendix~\ref{sec:B}.

\section{Bounded division over finitely generated fields}
\label{sec:11}

Throughout this section $K$ is a field finitely generated over $\Fq$, of any
transcendence degree.  Choose a transcendence basis $Z_1,\dots,Z_N$ of
$K/\Fq$ and put $K_b=\Fq(Z_1,\dots,Z_N)$; the extension $K/K_b$ is finite, and
need not be separable. For $N=0$ take $\cV=\varnothing$.
For $N>0$ let $\cV$ consist of the valuations of $K_b$ attached to
irreducible affine hypersurfaces and the hyperplane at infinity in
$\PP^N_{\Fq}$, normalized to have group $\mathbb Z$. For each
$v\in\cV$ fix an extension $|\cdot|_v$ of $\exp(-v)$ to an algebraic
closure $\overline{K_b}$.  For $x\in\overline{K_b}$ put
$h_v(x)=\log^+|x|_v$.  By the \emph{conjugates} of $x\in K$ we mean the images
$\iota(x)$ under the $K_b$-embeddings $\iota\colon K\to\overline{K_b}$.

\begin{lemma}
\label{lem:11.1}
Let $S\subset\cV$ be finite and $c_v\ge0$ for $v\in S$.  The set of $y\in K$
all of whose conjugates satisfy $h_v\le c_v$ for $v\in S$ and $h_v=0$ for
$v\notin S$ is finite.
\end{lemma}

\begin{proof}
If $N=0$, then $K$ is a finite extension of the finite field $\Fq$,
so the assertion is immediate. Assume $N>0$.
The monic minimal polynomial of such a $y$ over $K_b$ has degree at most
$n_0=[K:K_b]$, and its coefficients are symmetric functions of the conjugates
counted with their inseparable multiplicities.  Each coefficient $a\in K_b$
therefore satisfies $v(a)\ge-n_0c_v$ for $v\in S$ and $v(a)\ge0$ for
$v\notin S$.  The affine conditions show that $a\prod_PP^{\lceil
n_0c_{v_P}\rceil}$ is a polynomial, the product running over the affine
hypersurfaces $P$ in $S$, and the condition at infinity bounds its total
degree.  As $\Fq$ is finite there are finitely many such $a$, hence finitely
many minimal polynomials and finitely many $y$.
\end{proof}

\begin{lemma}[bounded division]
\label{lem:11.2}
Let $\phi$ be a Drinfeld $A$-module of rank $r$ whose coefficients lie in $K$,
put $Q=q^r$, and fix $\beta_1,\dots,\beta_M\in K$ and $b\ge0$.  Then the set of
$y\in K$ for which there are $m\ge1$ and $d_{\ell j}\in\Fq$ with
\begin{equation}\label{eq:11.1}
  \phi_{T^m}(y)=\sum_{\ell=1}^M\sum_{j=0}^{m-1}d_{\ell j}\,
  \phi_{T^{j+b}}(\beta_\ell)
\end{equation}
is finite.
\end{lemma}

\begin{proof}
For a conjugate $\iota$ write $\phi^\iota$ for the module with conjugate
coefficients.  For every $v\in\cV$ there is $C_v\ge0$ with
\begin{equation}\label{eq:11.2}
  \bigl|h_v(\phi^\iota_T(x))-Q\,h_v(x)\bigr|\le C_v
  \qquad(x\in\overline{K_b},\ \text{all }\iota):
\end{equation}
for $|x|_v$ large the term of degree $Q$ dominates, on the complementary
bounded range both quantities are bounded, and there are finitely many
$\iota$.  Moreover $C_v=0$ outside a finite set $S\subset\cV$, namely where all
conjugate coefficients are integral and the leading one is a unit; enlarge
$S$ so that every conjugate of every $\beta_\ell$ is integral outside $S$.
Iterating \eqref{eq:11.2},
\[
  \bigl|h_v(\phi^\iota_{T^m}(x))-Q^mh_v(x)\bigr|\le C_v\frac{Q^m-1}{Q-1}.
\]
The terms on the right of \eqref{eq:11.1} have index $j+b\le m-1+b$, so by
the ultrametric inequality the conjugates of the right side have $h_v$ at most
$C'_vQ^m$, with $C'_v$ independent of $m$ and of the digits $d_{\ell j}$.
Hence every conjugate of $y$ satisfies $h_v(\iota y)\le C''_v$, independently
of $m$.  For $v\notin S$ the right side is integral, and an element $x$ with
$|x|_v>1$ has $|\phi^\iota_{T^m}(x)|_v=|x|_v^{Q^m}>1$; so $h_v(\iota y)=0$.
Lemma~\ref{lem:11.1} concludes.
\end{proof}

No height theory over global fields is used, and the argument does not reduce
a transcendental $y$ to an algebraic one.

\section{Kummer theory at the prime \texorpdfstring{$T$}{T} and the functional rank}
\label{sec:12}

In this section, except in Lemma~\ref{lem:12.2} and its setup,
$\phi$ is a Drinfeld module of rank $r$ over $\kbar$,
$R=\End(\phi)$, $E=E_\phi$, $s=[E:k]$, $h=r/s$, $V_0=T_T\phi$, $V=V_T\phi$ and
$E_T=E\otimes_k\KT$, so that $V\cong E_T^h$ (Section~\ref{sec:10.4}).  We
fix an $A$-basis $b_1,\dots,b_s$ of $R$ and put $R_T=R\otimes_A\OT$, a free
$\OT$-module with basis $b_1,\dots,b_s$.

\subsection{The Kummer lemma}

\begin{lemma}
\label{lem:12.1}
Let $K\subset\Ci$ be finitely generated over $k$ and contain the coefficients
of $\phi$ and of $b_1,\dots,b_s$, and let $\alpha_1,\dots,\alpha_d\in K$ satisfy
\begin{equation}\label{eq:12.1}
  \sum_ic_i(\alpha_i)=0,\ c_i\in R\quad\Longrightarrow\quad c_i=0
  \text{ for all }i .
\end{equation}
Choose $x_{i,m}\in K^{\rm sep}$ with $\phi_{T^m}(x_{i,m})=\alpha_i$ and
$\phi_T(x_{i,m+1})=x_{i,m}$, and for $\gamma\in G_K$ put
$c_i(\gamma)=(\gamma x_{i,m}-x_{i,m})_{m\ge1}\in V_0$ and
$c(\gamma)=(c_i(\gamma))_i\in V_0^d$.  Then
$W=c(\ker\rho_T)$ contains an open $\OT$-lattice of $V^d$.
\end{lemma}

The division points are separable over $K$ because the derivative of
$\phi_{T^m}$ is $\theta^m\ne0$.  Compare
\cite[Proposition~4.3(c) and Theorem~6.7]{Pin16}, recalled in
Section~\ref{sec:1.5}.

\begin{proof}
Let $\Gamma=\rho_T(G_K)$, open in $\Aut_{E_T}(V)$ by Corollary~\ref{cor:10.7}.
The map $c$ is a continuous cocycle, $c(\gamma\eta)=c(\gamma)+\rho_T(\gamma)c(\eta)$,
and its restriction to $\ker\rho_T$ is a homomorphism.  For $\eta\in\ker\rho_T$
one has $c(\gamma\eta\gamma^{-1})=\rho_T(\gamma)c(\eta)$, so $W$ is a
$\Gamma$-stable subgroup.

\emph{Step 1: a deficient span gives a relation.}  Let $S$ be the $\KT$-span of
$W$ in $V^d$.  For $X\in\cD=\End_{E_T}(V)$ the element $1+t^NX$ lies in $\Gamma$
for large $N$, so $(1+t^NX)S\subseteq S$ and $XS\subseteq S$.  Suppose
$S\ne V^d$.  Choose a nonzero $k$-linear map $l\colon E\to k$; the pairing
$(x,y)\mapsto l(xy)$ on $E$ is nondegenerate, since for $x\ne0$ one may take
$y=x^{-1}z$ with $l(z)\ne0$, and so is its extension $l_T(xy)$ to $E_T$.
Writing elements of $V^d$ as matrices $Z=(Z_{ji})\in M_{h,d}(E_T)$, a nonzero
$\KT$-linear form vanishing on $S$ has the shape
$Z\mapsto\sum_{j,i}l_T(c_{ji}Z_{ji})$ with $(c_{ji})\ne0$.  Choose $j_0$ with
$(c_{j_0i})_i\ne0$ and apply the form to $xe_{j_0j}Z\in S$, where $e_{j_0j}$ is a
matrix unit and $x\in E_T$: this gives $l_T\bigl(x\sum_ic_{j_0i}Z_{ji}\bigr)=0$
for all $x$, hence $\sum_ic_{j_0i}Z_{ji}=0$ for all $j$.  With
$a_i=c_{j_0i}$ we obtain $a_i\in E_T$, not all zero, with
\begin{equation}\label{eq:12.2}
  \sum_ia_iw_i=0\qquad\text{for every }(w_i)_i\in W .
\end{equation}
Multiplying by a power of $t$ we may assume $a_i\in R_T$.  No trace form is used,
so this step applies when $E/k$ is inseparable.

\emph{Step 2: a central element converts the relation into divisibility.}
Since endomorphisms commute with $\Gamma$, $z=\sum_ia_ic_i$ is a cocycle; by
\eqref{eq:12.2} it vanishes on $\ker\rho_T$ and so factors through
$\Gamma$.  Let $g_0=(1+t^b)I\in\Gamma$ (Corollary~\ref{cor:10.7}).  Comparing
$z(g_0g)$ and $z(gg_0)$ for $g\in\Gamma$ gives
\begin{equation}\label{eq:12.3}
  t^bz(g)=(g-1)z(g_0).
\end{equation}
Write $a_i=\sum_\ell p_{i\ell}(t)b_\ell$ with $p_{i\ell}\in\OT$, and let
$a_{i,m}=\sum_\ell P_{i\ell,m}(T)b_\ell\in R$, where $P_{i\ell,m}$ is the
truncation of $p_{i\ell}$ in degrees less than $m$.  Then $a_{i,m}$ acts on
$\phi[T^m]$ as $a_i$ does.  Let $\zeta_m\in\phi[T^m]$ be the $m$-th component of
$z(g_0)$.  The $m$-th component of \eqref{eq:12.3} for $g=\rho_T(\gamma)$ says
that
\[
  y_m=\phi_{T^b}\Bigl(\sum_ia_{i,m}(x_{i,m})\Bigr)-\zeta_m
\]
is fixed by $G_K$, so $y_m\in K$, and applying $\phi_{T^m}$,
\begin{equation}\label{eq:12.4}
  \phi_{T^m}(y_m)=\phi_{T^b}\Bigl(\sum_ia_{i,m}(\alpha_i)\Bigr)
  =\sum_{i,\ell}\sum_{j<m}d_{i\ell j}\,\phi_{T^{j+b}}\bigl(b_\ell(\alpha_i)\bigr),
\end{equation}
where $d_{i\ell j}\in\Fq$ are the coefficients of $P_{i\ell,m}$.

\emph{Step 3: bounded division.}  The right side of \eqref{eq:12.4} has the form
\eqref{eq:11.1} with the fixed elements $\beta=b_\ell(\alpha_i)$ of $K$.
By Lemma~\ref{lem:11.2} the $y_m$ take finitely many values.

\emph{Step 4: contradiction.}  Choose $i$ with $a_i\ne0$ and let $c$ be the
$t$-adic order of $a_i$ in $R_T$.  Choose $c<m'<m''$ with $y_{m'}=y_{m''}$.
Applying \eqref{eq:12.4} at the two indices and subtracting
$\phi_{T^{m''-m'}}$ of the first from the second gives
$\sum_i\bigl[T^b\bigl(a_{i,m''}-T^{m''-m'}a_{i,m'}\bigr)\bigr](\alpha_i)=0$, so by
\eqref{eq:12.1}, and since $R$ has no $A$-torsion,
$a_{i,m''}=T^{m''-m'}a_{i,m'}$ for every $i$.  But for our $i$ both truncations
have $t$-adic order exactly $c$, while the right side has order
$c+m''-m'>c$.  This contradiction shows $S=V^d$.

\emph{Step 5: an open lattice.}  Choose a $\KT$-basis $w_1,\dots,w_{rd}$ of
$V^d$ inside $W$.  For $c\in\OT$, $(1+t^bc)I\in\Gamma$, so
$t^bcw_j=(1+t^bc)w_j-w_j\in W$.  Hence $\sum_jt^b\OT w_j\subseteq W$, an open
lattice.
\end{proof}

In rank one, after a finite extension $K'/K$ defining a Carlitz
isomorphism, the openness input also follows from the surjective
Carlitz character \cite[\S\S1.4 and~5.0.1]{Zyw11}.
Indeed, for a transcendence basis $\mathbf u$ of $K'/k$,
every finite extension $L/k$ in $K'\cap k^{\rm sep}$ satisfies
$[L:k]=[L(\mathbf u):k(\mathbf u)]\le[K':k(\mathbf u)]$.
Thus $K'\cap k^{\rm sep}$ is finite over $k$. It is the fixed
field in $k^{\rm sep}$ of the compact restriction image of
$G_{K'}$, which consequently has finite index in $G_k$.
The restricted character therefore has compact finite-index
image in $\OT^\times$, hence open image. The original image
contains this open subgroup.

\subsection{Taylor coefficients as division towers}

For this subsection alone allow any Drinfeld $A$-module $\phi$
over $\Ci$ with characteristic $T\mapsto\theta$, and write
$e=e_\phi$, $\Lambda=\Lambda_\phi$. The convergence estimate
of Lemma~\ref{lem:10.3}(a) and the calculation
$f_{\theta z}=e(z)+tf_z$ apply over $\Ci$ by
Fact~\ref{fact:10.1}(a). In particular Lemma~\ref{lem:10.4}(b)
for periods holds in this generality.
Choose an $A$-basis $\lambda_1,\dots,\lambda_r$ of $\Lambda$ and put
$U(t)=(\bG_{\lambda_1}(t)\ \cdots\ \bG_{\lambda_r}(t))$, an $r\times r$ matrix
with entries in $\Tate$.  We write $\rho_T(\gamma)\in\GL_r(\OT)$ for the matrix
of $\gamma$ in the basis of $T_T\phi$ attached to $\lambda_1,\dots,\lambda_r$.

\needspace{5\baselineskip}
\begin{lemma}
\label{lem:12.2}
\leavevmode
\begin{enumerate}[label=\textup{(\alph*)}]
\item $U(0)=\bigl(e(\lambda_j/\theta)^{q^i}\bigr)_{1\le i,j\le r}$ is invertible,
so $U\in\GL_r(\Ci[[t]])$ and $\det U$ is a unit of $\LL$.
\item Let $K\subset\Ci$ contain the coefficients of $\phi$, let $\nu\in\Ci$ with
$e(\nu)\in K$, and put $\bG=\bG_\nu$.  All Taylor coefficients at $t=0$ of the
entries of $U$ and $\bG$ lie in $K^{\rm sep}$, and for $\gamma\in G_K$, acting
on coefficients,
\[
  \gamma U=U\rho_T(\gamma),\qquad \gamma\bG=\bG+U\,c_\nu(\gamma),
\]
where $c_\nu(\gamma)$ is the torsion tower
$(\gamma x_m-x_m)_{m\ge1}$ for $x_m=e(\nu/\theta^m)$,
written in the basis attached to the $\lambda_j$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The points $e(\lambda_j/\theta)$ form an $\Fq$-basis of $\phi[T]$.  If the
rows of the Moore matrix were dependent, taking a $q$-th root of a row
relation would give a nonzero additive polynomial of degree at most $q^{r-1}$
vanishing on the $q^r$ elements of $\phi[T]$.

For part (b), the polynomials $\phi_{T^m}(W)$ and
$\phi_{T^m}(W)-e(\nu)$ over $K$ have derivative $\theta^m\ne0$.
Thus the tower entries and their positive $q$-power twists
belong to $K^{\rm sep}$.
(b) The coefficient of $t^m$ in $f_\lambda$ is $e(\lambda/\theta^{m+1})$, the
$(m+1)$-st term of the tower of $\lambda$ in $T_T\phi$.  For
$\lambda=\sum_ja_j(\theta)\lambda_j$ with $a_j\in A$, Lemma~\ref{lem:10.4}(b)
gives $f_\lambda=\sum_ja_j(t)f_{\lambda_j}$, since $e(\lambda_j)=0$; and an
element $a=\sum_ic_it^i$ of $\OT$ acts on a tower $(v_m)$ by
$(av)_m=\sum_{i<m}c_iv_{m-i}$, which is the convolution of generating series.
Hence the action of $\gamma$ on the coefficients of $f_{\lambda_j}$ is the
matrix $\rho_T(\gamma)$ acting on generating series, and the twists, which fix
the digits in $\Fq$, commute with it.  For $\nu$, the two towers
$(\gamma x_m)_m$ and $(x_m)_m$ above $e(\nu)$ differ by the torsion tower
$c_\nu(\gamma)$, whose generating series is $\sum_jc_{\nu,j}(\gamma)(t)f_{\lambda_j}$.
\end{proof}

These are identities of formal power series with coefficients in
$K^{\rm sep}$; no continuity of the Galois action for the $\infty$-adic
topology is used.

\subsection{Descent of functional relations}

\begin{lemma}
\label{lem:12.3}
Let $Y$ be a finite tuple of power series in $t$ whose coefficients lie in
$K^{\rm sep}$, for a field $K\subset\Ci$.  For every finite set of monomials in
$t$ and the entries of $Y$, the $\Ci$-vector space of linear relations among
them is spanned by relations with coefficients in $K^{\rm sep}$.  In
particular, if the entries of $Y$ are algebraically dependent over $\Ci(t)$,
there is a nonzero polynomial relation among them whose coefficients lie in
$K'[t]$ for a finite separable extension $K'$ of $K$ inside $K^{\rm sep}$.
\end{lemma}

\begin{proof}
The coefficients of an unknown relation supported on the given monomials
satisfy a homogeneous system of linear equations, one for each power of $t$,
with entries in $K^{\rm sep}$.  The number of unknowns is finite, so finitely
many equations span the row space, and the solution space over $\Ci$ is the
extension of scalars of the solution space over $K^{\rm sep}$.  A polynomial
relation over $\Ci(t)$ becomes one over $\Ci[t]$ after clearing denominators.
\end{proof}

\subsection{The functional rank theorem}

\begin{theorem}
\label{thm:12.4}
For all $z_1,\dots,z_b\in\Ci$, inside $\LL$,
\[
  \trdeg_{\Ci(t)}\Ci(t)\bigl(\bG_{z_1},\dots,\bG_{z_b}\bigr)
  =r\,\dim_E\sum_{i=1}^bEz_i .
\]
In particular, if $z_1,\dots,z_b$ are linearly independent over $E$, the $rb$
functions $f_{z_i}^{(j)}$, $1\le i\le b$, $1\le j\le r$, are algebraically
independent over $\Ci(t)$.
\end{theorem}

The field $\Ci(t)(\bG_{z_i})$ lies in $\LL$, which is contained in $\Ci((t))$
and in the Gauss field $\cG$; the transcendence degree is the same in both.

\begin{proof}
Let $B=\sum_iEz_i$.  By Lemma~\ref{lem:10.4}(c) the field
$\Ci(t)(\bG_{z_i}:i)$ depends only on $B$ and is generated by the entries of
$\bG_w$ for $w$ in an $E$-basis of $B$; this gives the upper bound.

For the lower bound choose periods $\omega_1,\dots,\omega_c$ forming an
$E$-basis of $B\cap k\Lambda$, complete them to an $E$-basis
$\omega_1,\dots,\omega_h$ of $k\Lambda$ by periods, and choose
$\nu_1,\dots,\nu_d\in B$ whose images form an $E$-basis of $B/(B\cap k\Lambda)$.
Then $\omega_1,\dots,\omega_c,\nu_1,\dots,\nu_d$ is an $E$-basis of $B$, and it
suffices to show that the entries of
\[
  U_\omega=(\bG_{\omega_1}\ \cdots\ \bG_{\omega_h}),\qquad
  H=(\bG_{\nu_1}\ \cdots\ \bG_{\nu_d})
\]
are $r(h+d)$ algebraically independent functions over $\Ci(t)$.

Put $\alpha_i=e(\nu_i)$.  These satisfy \eqref{eq:12.1}: a relation
$\sum_ic_i(\alpha_i)=0$ gives $e(\sum_idc_i\cdot\nu_i)=0$, so
$\sum_idc_i\cdot\nu_i\in\Lambda$, and independence modulo $k\Lambda$ forces
$c_i=0$.  Let $K\subset\Ci$ be finitely generated over $k$ and contain the
$\alpha_i$ and the coefficients of $\phi$ and of an $A$-basis of $R$.  Write
$\omega_a=\sum_jc_{ja}(\theta)\lambda_j$ with $c_{ja}\in A$; by
Lemma~\ref{lem:10.4}(b), $U_\omega=UC$ with $C=(c_{ja}(t))$, and in
$V=V_T\phi$ the columns of $C$ form an $E_T$-basis.

Suppose $P(t,U_\omega,H)=0$ for a nonzero polynomial $P$ over $\Ci(t)$.  By
Lemmas~\ref{lem:12.2}(b) and~\ref{lem:12.3} we may assume that the
coefficients of $P$ lie in $K'[t]$ for a finite separable extension $K'$ of
$K$; replace $K$ by $K'$, which keeps Corollary~\ref{cor:10.7} and
Lemma~\ref{lem:12.1} available.  Every $\gamma\in G_K$ then fixes the
coefficients of $P$.

\emph{The point block.}  For $\gamma\in\ker\rho_T$, Lemma~\ref{lem:12.2}(b)
gives $P(t,U_\omega,H+Uc(\gamma))=0$.  By Lemma~\ref{lem:12.1} the
$c(\gamma)$ contain an open lattice of $M_{r,d}(\KT)$, which contains
$t^NM_{r,d}(\OT)$ for some $N$, a product of infinite sets in the matrix
coordinates; repeated use of the one-variable zero bound shows that a
polynomial over $\Ci((t))$ vanishing on it vanishes identically.  Hence
$P(t,U_\omega,H+UZ)=0$ as a polynomial in a matrix of indeterminates $Z$, and
since $U$ is invertible, $P(t,U_\omega,Z)=0$ identically in $Z$.  Writing
$P(t,X,Z)=\sum_\beta P_\beta(t,X)Z^\beta$, some $P_\beta\ne0$ satisfies
$P_\beta(t,U_\omega)=0$.

\emph{The period block.}  The map $\End_{E_T}(V)\to V^h$, $X\mapsto XC$, is a
$\KT$-linear isomorphism, since an $E_T$-linear map is determined by its values
on an $E_T$-basis; both sides have dimension $sh^2=rh$ over $\KT$, the number of
entries of $U_\omega$.  For $\gamma\in G_K$, Lemma~\ref{lem:12.2}(b) gives
$P_\beta(t,U\rho_T(\gamma)C)=0$.  Since $\rho_T(G_K)$ is open in
$\Aut_{E_T}(V)$, the matrices $\rho_T(\gamma)C$ fill an open subset of
$V^h=M_{r,h}(\KT)$, so the polynomial $Y\mapsto P_\beta(t,UY)$ vanishes
identically, and so does $P_\beta$, because $U$ is invertible.  This
contradiction proves the lower bound.
\end{proof}

\begin{remark}
\label{rem:12.5}
For $r=1$, Theorem~\ref{thm:12.4} is the statement that the Anderson
generating functions of arguments linearly independent over $k$ are
algebraically independent over $\Ci(t)$, which is
Proposition~\ref{prop:6.2}(b), proved in Appendix~\ref{sec:C} by a
difference-algebra argument.  The proof above is a different one, by Kummer theory at $T$.  Its
new content is the case $r\ge2$.
\end{remark}

\section{From functions to numbers}
\label{sec:13}

We keep the notation of Section~\ref{sec:12}.

\subsection{The shifted system}

Let $z_1,\dots,z_b\in\Ci$, $\alpha_i=e(z_i)$, and form the column
\[
  \fg(t)=\bigl(1,\bG_{z_1}(t)^{\mathsf t},\dots,\bG_{z_b}(t)^{\mathsf t}
  \bigr)^{\mathsf t}.
\]
By \eqref{eq:10.2} with $j=1$ we have $\sigma\fg=\cA(t)\fg$.
The augmented matrix is block lower triangular with initial
diagonal block $(1)$ and block diagonal linear part on the other
coordinates. In the block for $z_i$ the first $r-1$ rows are
$\sigma G_\ell=G_{\ell+1}$. In its last row the first column of
the augmented matrix contributes $\kappa_r^{-q}\alpha_i^q$ times
the constant coordinate, giving
\begin{equation}\label{eq:13.1}
  \sigma G_r=\kappa_r^{-q}\Bigl((t-\theta^q)G_1
  -\sum_{\ell=1}^{r-1}\kappa_\ell^qG_{\ell+1}+\alpha_i^q\Bigr).
\end{equation}

\needspace{5\baselineskip}
\begin{proposition}
\label{prop:13.1}
\leavevmode
\begin{enumerate}[label=\textup{(\alph*)}]
\item The entries of $\cA$ are polynomials in $t$ with coefficients in
$\kbar(\alpha_1,\dots,\alpha_b)$, the determinant of the linear part of each
block is $(-1)^{r-1}\kappa_r^{-q}(t-\theta^q)$, and $\det\cA$ is their product.
Both $\cA$ and $\cA^{-1}$ are regular and invertible at every
$\theta^{1/q^N}$, $N\ge0$; so the marking $\theta$ is good.
\item The entries of $\fg$ lie in $\Tate$, so $\fg$ lies in the Gauss field,
and the value at the marking of the branch defined by the local Frobenius
continuation is the ordinary value $\fg(\theta)$.
\item On the locus $X$ over $\Fq$ of the tuple
$\xi=(\theta,\kappa_1,\dots,\kappa_r,\alpha_1,\dots,\alpha_b,\bG_{z_1}(\theta),
\dots,\bG_{z_b}(\theta))$, the matrices $\cA^{\pm1}$, with $\theta,\kappa,\alpha$
replaced by the corresponding coordinates, form a regular parameter
presentation of the branch. We suppress the constant observation
coordinate $1$ in $\xi$. Adjoining it identifies the locus with
its graph under the constant function $1$ and adds the identically
zero incidence equation $1-1=0$.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) The linear part of a block is a companion matrix whose last row is
\[
  \kappa_r^{-q}\bigl(t-\theta^q,-\kappa_1^q,\dots,-\kappa_{r-1}^q\bigr),
\]
so its determinant is $(-1)^{r-1}\kappa_r^{-q}(t-\theta^q)$.  The entries of $\cA^{-1}$
lie in $\kbar(\alpha)[t,(t-\theta^q)^{-1}]$, and $\theta^{1/q^N}\ne\theta^q$
because $\theta$ is transcendental over $\Fq$.

(b) The first assertion is Lemma~\ref{lem:10.3}(a).  Put $R_0=|\theta|$ and
write $\|\cdot\|$ for the supremum norm on the closed disc $|t|\le R_0$; for a
power series $h$ converging there, $\|\sigma^jh\|\le\|h\|^{q^j}$, since $R_0\ge1$.
The entries of $\fg$ converge on a larger disc, and so do those of
$\cB=\cA^{-1}$ and of all $\sigma^j\cB$, whose only poles are at
$\theta^{q^{j+1}}$. Let $M_0=\max(1,\|\cB\|)$ and choose a polynomial
truncation $H$ of $\fg$, with first coordinate $1$, sufficiently
close for Definition~\ref{def:4.2} and with
$\delta=\|\fg-H\|<M_0^{-1/(q-1)}$. This is possible since convergence
in the disc norm implies convergence in the Gauss norm, and we may
include the monomials in the chosen $\Fq$-basis of $\Fq(t)$.
From $\fg=\cB\,\sigma\fg$,
\[
  \fg-\cB\,\sigma\cB\cdots\sigma^{N-1}\cB\,\sigma^NH
  =\cB\,\sigma\cB\cdots\sigma^{N-1}\cB\,\sigma^N(\fg-H),
\]
whose norm is at most $M_0^{(q^N-1)/(q-1)}\delta^{q^N}\to0$.  So the iteration
started at the rational seed $H$ converges to $\fg$ uniformly on the disc of
radius $|\theta|$, which contains every $\theta^{1/q^N}$, and the branch value
at $\theta$ is $\fg(\theta)$.

The same estimate holds at the points $x$ near $\xi$ on the fixed-marking
fibre, so the iteration defines the branch $g_x$ there.  Indeed, on that fibre
the marking coordinate is $\theta$, and the entries of
$\cB_x=\cA(x,t)^{-1}$ are polynomials in $t$ and $(t-\theta^q)^{-1}$ whose
coefficients are polynomials in the coordinates of $x$ and in the inverse of
the coordinate $\kappa_r$; as each entry is a finite sum of such coefficients
times fixed functions of $t$, the number $M_x=\max(1,\|\cB_x\|)$ depends
continuously on $x$. Use $H_x=H$ on the original locus. On the
enlarged locus below take $H_x$ with the same monomials and the
corresponding seed coordinates as coefficients. Put
$\Delta_x=\cB_x\,\sigma H_x-H_x$, which also depends continuously on $x$.  At
$x=\xi$ the
identity $\fg=\cB\,\sigma\fg$ gives $\Delta_\xi=\cB\,\sigma(H-\fg)+(\fg-H)$, so
$\|\Delta_\xi\|\le\max(M_0\delta^q,\delta)=\delta<M_0^{-1/(q-1)}$, and by
continuity $\|\Delta_x\|<M_x^{-1/(q-1)}$ for $x$ near $\xi$.  The iterates
$g_{x,N}=\cB_x\,\sigma\cB_x\cdots\sigma^{N-1}\cB_x\,\sigma^NH_x$ satisfy
\[
  g_{x,N+1}-g_{x,N}=\cB_x\,\sigma\cB_x\cdots\sigma^{N-1}\cB_x\,\sigma^N\Delta_x,
\]
of norm at most
$M_x^{(q^N-1)/(q-1)}\|\Delta_x\|^{q^N}
=M_x^{-1/(q-1)}\bigl(M_x^{1/(q-1)}\|\Delta_x\|\bigr)^{q^N}\to0$.  So they
converge uniformly on the disc of radius $|\theta|$ to a solution $g_x$ of
$g_x=\cB_x\,\sigma g_x$. Write $d_x=M_x^{-1/(q-1)}$.
The ultrametric inequality gives $\|g_x-H_x\|\le\|\Delta_x\|<d_x$.
For two solutions $g,g'$ at distance less than $d_x$ we have
$\|g-g'\|\le M_x\|g-g'\|^q$, hence $g=g'$. Thus the solution
in this open ball about $H_x$ is unique. Any other seed at
distance less than $d_x$ from $H_x$ is within $d_x$ of $g_x$,
and iteration from it converges to $g_x$ by the same estimate.

Apart from the constants $0,1$, the coefficients of $H$ are
$e(z_i/\theta^{m+1})^{q^j}$. They are separable algebraic over the
field generated by the marked coordinates, by the equations below.
Carrying them as
additional parameters replaces $\xi$ by a tuple $\xi'$ whose extra
coordinates are algebraic over the field generated by the coordinates of
$\xi$, so the locus $X'$ of $\xi'$ over $\Fq$ has the same dimension as $X$.
The point $\xi$ is a generic point of $X$ over $\Fq$, so it lies outside the
singular locus of $X$, which is a proper closed subset defined over $\Fq$; the
same holds for $\xi'$ and $X'$.

To treat the actual seed coordinates, write $x_0$ for the marking
coordinate and
\[
 \phi_{T^{m+1},x}(W)=\sum_{\ell\ge0}a_\ell(x)W^{q^\ell},
 \qquad a_0(x)=x_0^{m+1},
\]
where the coefficients are obtained by composition from the
coordinates of $x$.  For a seed coordinate $Y$ with marked value
$e(z_i/\theta^{m+1})^{q^j}$ the equation
\[
 P_Y(x,Y)=\sum_{\ell\ge0}a_\ell(x)^{q^j}Y^{q^\ell}
            -\alpha_i(x)^{q^j}=0
\]
holds on $X'$ because it is defined over $\Fq$ and holds at $\xi'$.
Its derivative in $Y$ at the marked point is
$\theta^{(m+1)q^j}\ne0$.  Collect these equations in $P$, omitting
the constant entries $0,1$.  The map $(x,Y)\mapsto(x,P(x,Y))$ in ambient affine
coordinates has invertible derivative there, with diagonal lower
right block.  On a sufficiently small ball its inverse is analytic
\cite[Theorem~2.4 and Remark~2.5(d)]{Glo08}.  Thus the simultaneous
zero germ over $X$ is the graph of analytic functions of $x$.
It contains $X'$ as a germ at $\xi'$.  The graph is smooth of
dimension $\dim X$, and $X'$ is smooth of the same dimension there,
so the germs coincide.  Indeed a proper closed subgerm of the smooth
graph would have smaller dimension.

Projection preserves the marking coordinate and therefore identifies
the fixed-marking fibres locally.  On this fibre compare the seed
$H_{x'}$ on the graph with the fixed seed $H$.  After shrinking,
$\|H_{x'}-H\|<M_x^{-1/(q-1)}$ by continuity.  For either seed the
successive-difference estimate above bounds the distance of its limit
from that seed by the norm of its first difference, strictly less than
$M_x^{-1/(q-1)}$.  The two limits are therefore within this same
strict bound of one another and coincide by uniqueness.  Projection
thus identifies the incidence germs as well, preserving their local
dimensions.

(c) In tuple coordinates with marking $x_0$, the entries of
$\cA^{\pm1}$ are rational over $\Fq$. Solving the shift rows and
then the last row for the first entry of each block gives a
two-sided inverse over the localization inverting $\kappa_r$ and
$t-x_0^q$. A product of powers of these two factors is a common
denominator nonzero at every $(\xi,\theta^{1/q^N})$. Part (a)
gives invertibility there and (b) identifies the required branch.
\end{proof}

The choice of the twisted functions $f^{(1)},\dots,f^{(r)}$ rather than
$f,\dots,f^{(r-1)}$ is what makes the marking good: the unshifted system has
determinant proportional to $t-\theta$, which vanishes at the marking.

\subsection{The exact formula}

\begin{theorem}
\label{thm:13.2}
Let $z_1,\dots,z_b\in\Ci$ be linearly independent over $E$, and let $\xi$ and
$X$ be as in Proposition~\ref{prop:13.1}(c).  Let $p(z)$ be the local
dimension at $\xi$ of the incidence set $\cI$ of
Theorem~A for the system $\sigma\fg=\cA\fg$.  Then
\[
 \trdeg_k k\bigl((z_i,e(z_i))_{i=1}^b\bigr)
 \bigl(F_j(z_i):1\le i\le b,\ 1\le j<r\bigr)=rb+p(z).
\]
In particular the left side is at least $rb$.
\end{theorem}

\begin{proof}
By Proposition~\ref{prop:13.1}, Theorem~A applies.  Its
functional degree is
\[
  D=\trdeg_{\Ci(t)}\Ci(t)(\fg)
  =\trdeg_{\Ci(t)}\Ci(t)(\bG_{z_1},\dots,\bG_{z_b})=rb
\]
by Theorem~\ref{thm:12.4}.  Since $\theta$ is transcendental over $\Fq$ and
the $\kappa_\ell$ are algebraic over $k$,
\[
  m=\dim X=1+\trdeg_kk\bigl(\alpha,\bG_{z_i}(\theta):i\bigr)
  =1+\trdeg_kk\bigl(\alpha,\bY(z_i):i\bigr),
\]
the last step by Lemma~\ref{lem:10.3}(e).  Formula \eqref{eq:4.3}
gives $m=1+rb+p(z)$.
\end{proof}

\begin{corollary}
\label{cor:13.3}
For all $u_1,\dots,u_n\in\Ci$,
\[
 \trdeg_k k(u,e(u))\bigl(F_j(u_i):1\le i\le n,\ 1\le j<r\bigr)
 \ge r\,\ell_\phi(u),\qquad
  \trdeg_kk\bigl(u,e(u)\bigr)\ge\ell_\phi(u).
\]
\end{corollary}

\begin{proof}
Choose a subtuple $z$ of $u$ forming an $E$-basis of $\sum_iEu_i$, so that
$z$ has $b=\ell_\phi(u)$ entries.  The field on the left of the first
inequality contains the field of Theorem~\ref{thm:13.2} for $z$.  Forgetting
the $(r-1)b$ quasi-logarithms $F_j(z_i)$ lowers the transcendence degree by at
most $(r-1)b$, so $\trdeg_kk(z,e(z))\ge b$, and $k(u,e(u))$ contains $k(z,e(z))$.
\end{proof}

This deduction uses the functional rank of the list $z$ itself; no period
matrix that is not observed is inserted.

\begin{proposition}
\label{prop:13.4}
Let $\omega_1,\dots,\omega_h$ be periods forming an $E$-basis of $k\Lambda$.
Then $\cP_\phi$ is generated over $\kbar$ by the coordinates of
$\bY(\omega_1),\dots,\bY(\omega_h)$, and these $rh=r^2/s$ numbers are
algebraically independent over $\kbar$.  In particular $\trdeg_{\kbar}\cP_\phi=r^2/s$.
\end{proposition}

\begin{proof}
For a period $w$, the identity in the proof of Lemma~\ref{lem:10.4}(c), with
all exponentials equal to zero and $P_a(t,0)=P_b(t,0)=0$, expresses
$\bG_w(\theta)$ as a $\kbar$-linear combination of the $\bG_{\omega_a}(\theta)$;
with Lemma~\ref{lem:10.3}(e) this gives the equality of fields.
Theorem~\ref{thm:13.2} for $z=(\omega_1,\dots,\omega_h)$ gives transcendence
degree at least $rh$ for a field generated over $\kbar$ by $rh$ elements.
\end{proof}

The transcendence-degree assertion of Proposition~\ref{prop:13.4}
is \cite[Theorem~1.2.2, arXiv v2]{CP12}. Our proof also identifies
the indicated generators and is independent of that theorem.

\section{Proofs of Theorems~\ref{thm:D}, \ref{thm:E} and~\ref{thm:F}}
\label{sec:14}

\subsection{Theorem~\ref{thm:D}}

\begin{proof}[Proof of Theorem~\ref{thm:D}]
Part (i) is Proposition~\ref{prop:13.4} and part (ii) is
Corollary~\ref{cor:13.3}.  For (iii) and (iv), let $u=(u_1,\dots,u_n)$,
choose a subtuple $\nu_1,\dots,\nu_d$ of $u$ whose images form an $E$-basis of
$(k\Lambda+\sum_iEu_i)/k\Lambda$, so that $d=d_\phi(u)$, and choose periods
$\omega_1,\dots,\omega_h$ forming an $E$-basis of $k\Lambda$.  The list
$\omega_1,\dots,\omega_h,\nu_1,\dots,\nu_d$ is linearly independent over $E$,
so by Theorem~\ref{thm:13.2} and Proposition~\ref{prop:13.4}
\[
 \trdeg_k k(\cP_\phi,\nu,e(\nu))
 \bigl(F_j(\nu_i):1\le i\le d,\ 1\le j<r\bigr)\ge r(h+d).
\]
Forgetting the $(r-1)d$ quasi-logarithms at the $\nu_i$, and none of the
quasi-periods, gives
\[
  \trdeg_kk\bigl(\cP_\phi,\nu,e(\nu)\bigr)\ge rh+d .
\]
The fields in
(iii) and (iv) contain these, which proves the two bounds.  If the $u_i$ are
linearly independent over $E$ and $U=\sum_iEu_i$, then
\[
  d=n-\dim_E(U\cap k\Lambda)\ge\max(0,n-h),
\]
and $d=n$ if they are independent modulo $k\Lambda$.  Sharpness is Proposition~\ref{prop:14.2} below.
\end{proof}

The same argument shows that the fields in (iii) and (iv) are algebraic over
the fields generated by $\cP_\phi$ and the data at the $\nu_i$, by
Lemma~\ref{lem:10.4}(c).

\begin{corollary}[Yu]
\label{cor:14.1}
If $z\in\kbar$ is nonzero, then $e_\phi(z)$ is transcendental over $k$; that is,
$\cH_\phi\cap\kbar=\{0\}$.
\end{corollary}

\begin{proof}
By Theorem~\ref{thm:13.2} with $b=1$,
$\trdeg_kk(z,e(z),F_1(z),\dots,F_{r-1}(z))\ge r$; if $z$ and $e(z)$ were both
algebraic, only $r-1$ coordinates would remain.
\end{proof}

This is a theorem of Yu \cite[Theorem~5.1, p.~514]{Yu86}; here it is a consequence of
Theorem~\ref{thm:13.2}.  The set $\cH_\phi$ is an $E$-vector space: for
$c=db/a(\theta)$ with $b\in\End(\phi)$ and $0\ne a\in A$, $e(db\cdot w)=b(e(w))$,
and $e(w/a(\theta))$ is a root of $\phi_a(X)=e(w)$.  It contains $k\Lambda$.

\begin{proposition}
\label{prop:14.2}
Let $n\ge0$ and $0\le c\le\min(n,h)$.  Let $\omega_1,\dots,\omega_c$ be periods
linearly independent over $E$, let $a_1,\dots,a_{n-c}\in\kbar$ be linearly
independent over $E$, and let $u=(\omega_1,\dots,\omega_c,a_1,\dots,a_{n-c})$.
Then $u$ is linearly independent over $E$,
$\dim_E(k\Lambda\cap\sum_iEu_i)=c$, and equality holds in
Theorem~\ref{thm:D}\textup{(iii)} and \textup{(iv)}.
\end{proposition}

\begin{proof}
If $\sum_ax_a\omega_a+\sum_iy_ia_i$ lies in $k\Lambda$ with $x_a,y_i\in E$, then
$\sum_iy_ia_i\in k\Lambda\cap\kbar\subseteq\cH_\phi\cap\kbar=\{0\}$ by
Corollary~\ref{cor:14.1}, so all $y_i$ vanish.  This gives the independence and
the overlap $c$, so $d_\phi(u)=n-c$.  The field $k(\cP_\phi,u,e(u))$ is
generated over $\cP_\phi$ by the $n-c$ values $e(a_i)$, and the field with the
quasi-logarithms by the $r(n-c)$ values $e(a_i)$, $F_j(a_i)$; so the upper
bounds $r^2/s+(n-c)$ and $r^2/s+r(n-c)$ hold.  Elements as in the statement
exist because $\kbar$ has infinite dimension over $E$.
\end{proof}

\subsection{Rank one}
\label{sec:14.2}

Let $r=1$.  Then $\phi_T=\theta+\kappa_1\tau$, and for $c\in\kbar$ with
$c^{q-1}=\kappa_1$ the scalar $c$ is an isomorphism from $\phi$ to the Carlitz
module $C$, $C_T=\theta+\tau$, so that $e_\phi(z)=c^{-1}\eC(cz)$ and
$\Lambda_\phi=c^{-1}A\pit$ since $\Lambda_C=A\pit$. Here
$E_\phi=k$, $s=h=1$, the list of quasi-periods is empty and
$\cP_\phi=\kbar(\pit)$.
Theorem~\ref{thm:D}(ii) for $\phi$ is therefore the statement that
$\trdeg_kk(u,\eC(u))\ge\dim_k\sum_iku_i$ for all $u_i\in\Ci$, which is
Theorem~\ref{thm:C} (Denis's conjecture for the Carlitz module, in
Pellarin's form).  Part (i) is the transcendence of $\pit$, and parts (iii)
and (iv), which coincide, follow from Theorem~\ref{thm:C} applied,
through the isomorphism $c$, to the tuple $(\pit,c\nu_1,\dots,c\nu_d)$, which
is linearly independent over
$k$.  For $r=1$ the proof given here differs from that of
Theorem~\ref{thm:C} only in the functional step
(Remark~\ref{rem:12.5}).

\subsection{Rank two}
\label{sec:14.3}

Let $r=2$, so that $F=F_1$, $h=2/s$ and $\cP_\phi=\kbar(\omega_1,\omega_2,
F(\omega_1),F(\omega_2))$ for an $A$-basis $\omega_1,\omega_2$ of $\Lambda$.
For a finite tuple $U$ choose a subtuple $w$ of $U$ that is an $E$-basis of
$\langle U\rangle_E$, and put $p_U=p(w)$, with $p$ as in
Theorem~\ref{thm:13.2}.  By Lemma~\ref{lem:10.4}(c) the field
$k(U,e(U),F(U))$ is algebraic over $k(w,e(w),F(w))$, so
Theorem~\ref{thm:13.2} gives $T(U;U)=2r_U+p_U$; in particular $p_U$ does not
depend on the choice of $w$.

\begin{proof}[Proof of Theorem~\ref{thm:E}]
\emph{Upper bound.}  By Lemma~\ref{lem:10.4}(c), $U$ is algebraic over $\kbar$
and the $r_U$ entries of $w$, since $E\subset\kbar$; and if $w'$ is a subtuple
of $S$ forming an $E$-basis of $\langle S\rangle_E$, then $F(S)$ is algebraic over
$\kbar(e(U),U,F(w'))$.  Hence $T(U;S)\le\trdeg_kk(e(U))+r_U+r_S$.

\emph{Lower bound.}  Extend $w'$ to a subtuple $w$ of $U$ forming an $E$-basis of
$\langle U\rangle_E$.  By Lemma~\ref{lem:10.4}(c), $k(U,e(U),F(U))$ is algebraic
over $k(U,e(U),F(S),F(w_i):w_i\notin w')$, so
$T(U;U)\le T(U;S)+(r_U-r_S)$, and therefore
$T(U;S)\ge2r_U+p_U-(r_U-r_S)=r_U+r_S+p_U$.  Comparing with the upper bound for
$S=U$ gives $0\le p_U\le\trdeg_kk(e(U))$.

\emph{Consequences.}  For (a) take $U=(\omega_1,\omega_2,u_1,\dots,u_n)$, so that
$r_U=h+b$; with $S=(\omega_1,\omega_2)$, $r_S=h$ and $T(U;S)=\trdeg_kk(\cP_\phi,
u,e(u))\ge2h+b+p_U\ge4/s+b$; with $S=U$, $T(U;U)=4/s+2b+p_U$.  For (b) take
$S=(\omega_1,\omega_2,u_j:j\in J)$, so that $r_S=h+b_J$.  For (c) take $U=u$,
with $r_U=n$, and $S=\varnothing$ or $S=U$; the last inequality of (c) is
Theorem~\ref{thm:D}(iii).
\end{proof}

For a tuple $u$ of length $n$ put $c=\dim_E(\langle u\rangle_E\cap
k\Lambda)$ and $b=d_\phi(u)$. The attainable pairs are exactly
\[
 b,c\ge0,\qquad c\le 2/s,\qquad b+c\le n
 \qquad (b,c\text{ integers}).
\]
Indeed $b+c=\dim_E\langle u\rangle_E$, with equality to $n$
precisely for independent tuples. Conversely apply
Proposition~\ref{prop:14.2} at length $b+c$ with $c$ independent
periods and $b$ independent algebraic arguments, then append
$n-b-c$ zeros. Padding changes neither the spans nor the generated
fields, since $e(0)=F(0)=0$. Thus for
$U=(\omega_1,\omega_2,u_1,\dots,u_n)$ the two degrees in
Theorem~\ref{thm:E}(a) are $4/s+b$ and $4/s+2b$, respectively,
and $p_U=0$. In fact for every $J$ the same tuple attains
$4/s+b+b_J$ in (b). Only the $b$ endpoints of algebraic
arguments and the $b_J$ selected quasi-logarithms at those
arguments need be adjoined to $\cP_\phi$, giving the reverse bound.
For $s=1,2$ the two bounds in (a) are respectively
$(4+b,4+2b)$ and $(2+b,2+2b)$. Independence modulo periods
gives $b=n$. The case $s=2$ includes inseparable quadratic
multiplication in characteristic two.

\subsection{Iterated values}

\begin{lemma}
\label{lem:14.3}
Let $z_1,\dots,z_N\in\Ci$ be linearly independent over $E$ modulo $\cH_\phi$.
Then
\[
  \trdeg_{B_\phi}B_\phi\bigl(e(z_i),\bY(z_i):1\le i\le N\bigr)\ge rN .
\]
\end{lemma}

\begin{proof}
\emph{Step 1: finitely many logarithms.}  Let $w_1,\dots,w_a\in\cH_\phi$ be
linearly independent over $E$.  The list $w_1,\dots,w_a,z_1,\dots,z_N$ is
linearly independent over $E$: in a relation
$\sum_ic_iw_i+\sum_ld_lz_l=0$ with $c_i,d_l\in E$, the element
$\sum_ld_lz_l=-\sum_ic_iw_i$ lies in the $E$-vector space $\cH_\phi$, so all
$d_l$ vanish by the hypothesis on the $z_l$, and then all $c_i$ vanish.  By
Theorem~\ref{thm:13.2},
\[
  \trdeg_kk\bigl(e(w),\bY(w),e(z),\bY(z)\bigr)\ge r(a+N).
\]
The $e(w_i)$ lie in $\kbar$, and $\kbar(\bY(w))$ is generated over $\kbar$ by
$ra$ elements, so it has transcendence degree at most $ra$.  Hence
\begin{equation}\label{eq:14.1}
  \trdeg_{\kbar(\bY(w))}\kbar\bigl(\bY(w),e(z),\bY(z)\bigr)\ge rN .
\end{equation}

\emph{Step 2: passage to $B_\phi$.}  The field $B_\phi(e(z),\bY(z))$ is
generated over $B_\phi$ by the $(r+1)N$ numbers $e(z_l)$, $z_l$,
$F_j(z_l)$.  Suppose that its transcendence degree over $B_\phi$ is less than
$rN$.  Then each of the finitely many $rN$-element subsets of these $(r+1)N$
numbers satisfies a nonzero polynomial with coefficients in $B_\phi$.  The
coefficients of these finitely many polynomials generate a finitely generated
subfield $B_0$ of $B_\phi$, and every $rN$-element subset is algebraically
dependent over $B_0$, so $B_0(e(z),\bY(z))$ has transcendence degree less
than $rN$ over $B_0$; the same then holds over every field containing $B_0$.
Taking the union of the finite sets of logarithms occurring in
algebraic equations for these generators, we obtain a single
finite $F_0\subset\cH_\phi$ over whose field
\[
 \kbar(F_0)\bigl(F_j(w'):w'\in F_0,\ 1\le j<r\bigr)
 =\kbar\bigl(\bY(w'):w'\in F_0\bigr)
\]
all the generators of $B_0$ are algebraic.
Choose elements $w_1,\dots,w_a$ of $F_0$ forming an
$E$-basis of the $E$-span of $F_0$, which lies in $\cH_\phi$.  For $w'\in F_0$,
Lemma~\ref{lem:10.4}(c) makes $\bY(w')$ algebraic over
$\kbar(e(w'),e(w_i),\bY(w_i):i)$, and the exponentials $e(w')$, $e(w_i)$ lie
in $\kbar$; so $B_0$ is contained in the algebraic closure of
$\kbar(\bY(w))$.  Since a transcendence degree does not change when the base
field is replaced by its algebraic closure, $\kbar(\bY(w))(e(z),\bY(z))$ has
transcendence degree
less than $rN$ over $\kbar(\bY(w))$, against \eqref{eq:14.1}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:F}]
Write $B=B_\phi$.  By Corollary~\ref{cor:14.1}, $\cH_\phi\cap\kbar=\{0\}$, so the
roots $a_1,\dots,a_n$, being linearly independent over $E$, are linearly
independent over $E$ modulo $\cH_\phi$.  We show by induction on $m\ge0$ that
the values at all vertices of depths $1,\dots,m+1$ are algebraically
independent over $B$.

Assume this for depths $1,\dots,m$ (for $m=0$ there is nothing to assume).
The list of all vertices of depths $0,\dots,m$ is linearly independent over
$E$ modulo $\cH_\phi$: in a relation $\sum_xc_xx\in\cH_\phi$ with $c_x\in E$,
the coefficients and the element of $\cH_\phi$ lie in $B$, as do the roots, so
the induction hypothesis forces $c_x=0$ for every non-root vertex $x$; what
remains is $\sum c_aa\in\cH_\phi\cap\kbar=\{0\}$, so all $c_a=0$.  Let $N$ be the
number of these vertices.  By Lemma~\ref{lem:14.3} the field they generate
over $B$ together with their values under $e_\phi,F_1,\dots,F_{r-1}$ has
transcendence degree at least $rN$.  Every vertex of depth $0,\dots,m$ is a root,
which lies in $B$, or a child of an earlier vertex; so this field is generated
over $B$ by the values at the $rN$ vertices of depths $1,\dots,m+1$.  These are
therefore algebraically independent over $B$.  Every finite set of vertices
lies in some finite depth.
\end{proof}

For $r=2$ and the single root $1$, Theorem~\ref{thm:F} says that all nonempty
compositions of $e_\phi$ and $F$ evaluated at $1$ are algebraically independent
over $B_\phi$, hence over $\cP_\phi$; in particular $e_\phi(1)$,
$e_\phi(e_\phi(1))$, \dots\ are algebraically independent over $\cP_\phi$.

\section{Families of Drinfeld modules}
\label{sec:15}

Earlier work related to Theorems~\ref{thm:G} and~\ref{thm:H}, by
Stalder \cite{Sta10}, Tubbs \cite{Tub96}, Chen and Gezmi\c{s} \cite{CG25},
Maurischat and Namoijam \cite{MN26} and Duan and Fang \cite{DF26}, is
compared with them in Section~\ref{sec:1.5}.

For a Drinfeld module $\phi$ over $\Ci$ of characteristic
$T\mapsto\theta$ with an $A$-basis $\lambda_1,\dots,\lambda_r$
of $\Lambda_\phi$, put $U_\phi=(\bG_{\lambda_1}\ \cdots\ \bG_{\lambda_r})$.
Write $\cA_\phi$ for the companion block in
Proposition~\ref{prop:13.1}. The coefficient identity
\eqref{eq:10.2}, obtained from the exponential equation, works
over $\Ci$ and gives
$\sigma U_\phi=\cA_\phi U_\phi$ and
$\det\cA_\phi=(-1)^{r-1}\kappa_r^{-q}(t-\theta^q)$.
For $\phi$ over $\kbar$, by
Lemma~\ref{lem:10.3}(e) and Proposition~\ref{prop:13.4},
$\cP_\phi=\kbar(U_\phi(\theta))$.  For the Carlitz module $C$ with the fixed generator $\pit$ put
$G_C=f_{\pit}^{(1)}$; then $\sigma G_C=(t-\theta^q)G_C$ and $G_C(\theta)=-\pit$, by
Lemma~\ref{lem:10.3}(b) and (d).

\subsection{Two counterexamples}
\label{sec:15.1}

\begin{lemma}
\label{lem:15.1}
The fields $\KT$ and $\LL$ are linearly disjoint over $\QT$ inside $\Ci((t))$.
In particular the elements of $\LL$ fixed by $\sigma$ form the field $\QT$.  For
every field $K\supseteq\Fq$, the fields $\KT$ and $K(t)$ are linearly disjoint
over $\QT$ inside $K((t))$.
\end{lemma}

\begin{proof}
Let $c_1,\dots,c_N\in\KT$ be linearly independent over $\QT$ and suppose
$\sum_ia_ic_i=0$ with $a_i\in\LL$ not all zero.  Clearing a common denominator
we may take $a_i\in\Tate$ with maximal Gauss norm $1$.  The reductions
$\bar a_i$ modulo the maximal ideal of the valuation ring of $\Ci$ are
polynomials over the residue field $\Fbar$, not all zero, and since each $c_i$
has coefficients in $\Fq$ and finitely many negative powers, reduction gives
$\sum_i\bar a_ic_i=0$ in $\Fbar((t))$.  Expanding the finitely many
coefficients of the $\bar a_i$ in an $\Fq$-basis of the finite field they
generate gives a nontrivial relation over $\Fq[t]$, a contradiction.  An element
of $\LL$ fixed by $\sigma$ has its Laurent coefficients in $\Fq$, so lies in
$\LL\cap\KT$, which is $\QT$ by disjointness.  The last assertion is proved in
the same way, expanding the coefficients of a relation over $K[t]$ in an
$\Fq$-basis of the space they span.
\end{proof}

\begin{proposition}
\label{prop:15.2}
Let $\phi_T=\theta+\tau^2$.  Then $\phi$ has rank two, $E_\phi=\mathbb
F_{q^2}(\theta)$ and $s_\phi=2$, so that $1+r_\phi^2/s_\phi=3$ for the pair
$(C,\phi)$.  But $\pit\in\cP_\phi$, so
$\trdeg_{\kbar}\cP_C\cP_\phi=\trdeg_{\kbar}\cP_\phi=2$.
\end{proposition}

\begin{proof}
Every $\zeta\in\mathbb F_{q^2}$ commutes with $\phi_T$, so
$E_\phi\supseteq\mathbb F_{q^2}(\theta)$, and $s_\phi$ divides $r=2$.  By
Proposition~\ref{prop:13.1}(a), $\sigma\det U_\phi=-(t-\theta^q)\det U_\phi$.
Let $c\in\kbar$ with $c^{q-1}=-1$; then $\det U_\phi/(cG_C)\in\LL$ is fixed by
$\sigma$, hence lies in $\QT$ by Lemma~\ref{lem:15.1}, and it is nonzero by
Lemma~\ref{lem:12.2}(a).  Its zeros and poles lie in $\Fbar$, and $\theta$ is
transcendental, so evaluating at $t=\theta$ gives $\pit\in\kbar(U_\phi(\theta))
=\cP_\phi$.  By Proposition~\ref{prop:13.4}, $\trdeg\cP_\phi=r^2/s=2$.
Explicitly, $\phi$ is the Carlitz module of $\mathbb F_{q^2}[T]$, its lattice is
$\mathbb F_{q^2}[\theta]\omega$, and $\cP_\phi=\kbar(\omega,F_1(\omega))$, since
$F_1(\zeta\omega)=\zeta^qF_1(\omega)$.
\end{proof}

\begin{remark}
\label{rem:15.3}
The argument applies to every Drinfeld module $\phi$ over $\kbar$: with
$c^{q-1}=(-1)^{r-1}\kappa_r^{-q}$, the quotient $\det U_\phi/(cG_C)$ lies in
$\QT^\times$, and so $\pit\in\cP_\phi$.  Hence for every family of $n\ge2$
Drinfeld modules over $\kbar$,
$\trdeg_{\kbar}\cP\le\sum_ir_i^2/s_{\phi_i}-(n-1)$; for example, for the Carlitz
module and a rank-two module without complex multiplication the naive count is
$5$ and the true value is at most $4$.  On Tate modules the same computation
says that the determinant characters of all Drinfeld modules agree on an open
subgroup (Section~\ref{sec:15.8}).
\end{remark}

\begin{proposition}
\label{prop:15.4}
Let $\Psi_S=\theta^{1/p}+\tau$, a Drinfeld $\Fq[S]$-module of rank one with
characteristic map $S\mapsto\theta^{1/p}$, and let $\chi$ be its restriction
to $A$ along $T=S^p$, so that $\chi_T=\Psi_S^{\circ p}$.  Then $\chi$ has rank
$p$, $E_\chi=k^{1/p}$, $e_\chi(z)^p=\eC(z^p)$, and
$\Lambda_\chi=\Fq[\theta^{1/p}]\,\pit^{1/p}$.  For every nonzero $z\in\kbar$,
$d_C(z^p)=d_\chi(z)=1$, but the four numbers $z^p$, $\eC(z^p)$, $z$, $e_\chi(z)$
generate over $\cP_C\cP_\chi$ a field of transcendence degree at most one.
\end{proposition}

\begin{proof}
The constant term of $\chi_T$ is $\theta$, its $\tau$-degree is $p$, and
$\Psi_S$ commutes with it, so $E_\chi\supseteq k(\theta^{1/p})$, of degree $p$
over $k$, and $s_\chi$ divides $p$.  The exponential of $\Psi$ satisfies
$e_\Psi(\theta z)=\chi_T(e_\Psi(z))$, so $e_\chi=e_\Psi$.  The $p$-th power of
the polynomial $\Psi_S(x)=\theta^{1/p}x+x^q$ is $\theta x^p+x^{qp}=C_T(x^p)$;
hence $w\mapsto e_\Psi(w^{1/p})^p$ is an $\Fq$-linear entire function with
derivative one satisfying the functional equation of $\eC$, and equals $\eC$.
Thus $e_\chi(z)^p=\eC(z^p)$ and $\Lambda_\chi=\{z:z^p\in A\pit\}$.  For
$0\ne z\in\kbar$, $z^p\notin k\pit$ and $z\notin k\Lambda_\chi=k^{1/p}\pit^{1/p}$
because $\pit$ is transcendental; so $d_C(z^p)=d_\chi(z)=1$.  The field in
question is generated over $\cP_C\cP_\chi$ by $e_\chi(z)$.
\end{proof}

So the inequality $\trdeg_kk(\cP,u,e(u))\ge\trdeg\cP+\sum_id_{\phi_i}(u_{i\bullet})$
fails for the pair $(C,\chi)$, which is not isogenous since the ranks differ;
the directions $z^p$ and $z$ coincide under the comparison
$P(x)=x^p$. Indeed $P\circ\Psi_S=C_T\circ P$, so iteration gives
$P\circ\chi_T=C_{T^p}\circ P$. On constants the comparison sends
$a\in\Fq$ to $a^p$. Thus it changes the coefficient action and
does not give an $A$-morphism $\chi\to C$.
Also $\pit\in\cP_\chi$, so the pure part
of the naive count for $(C,\chi)$ is $1+p$, while
$\trdeg\cP_C\cP_\chi=\trdeg\cP_\chi=p$ by Proposition~\ref{prop:13.4}.

\subsection{A descent lemma for rational Frobenius systems}

\begin{lemma}
\label{lem:15.5}
Let $K$ be a field finitely generated over $\Fq$, and let $\sigma$ act on
$K((t))$ by the $q$-th power on coefficients, fixing $t$.  Let
$M\in\Mat_N(K(t))$ be regular at $t=0$, and let $Y\in K((t))^N$, with its
coefficients in $K$ itself, satisfy $\sigma Y=MY$.  Then there are a finite
extension $K'/K$, vectors $Y_1,\dots,Y_b\in K'(t)^N$ and elements
$c_1,\dots,c_b\in\KT$, linearly independent over $\QT$, such that
\[
  Y=\sum_{\ell=1}^bc_\ell Y_\ell\qquad\text{and}\qquad
  \sigma Y_\ell=MY_\ell\quad(1\le\ell\le b).
\]
\end{lemma}

The conclusion is not that $Y$ is rational: a nonrational $h\in\OT$ satisfies
$\sigma h=h$.

\begin{proof}
Multiplying by a power of $t$, which $\sigma$ fixes, we may assume
$Y\in K[[t]]^N$.  Write $M=P/D$ with $P\in\Mat_N(K[t])$, $D\in K[t]$ and
$D(0)=1$, so that
\begin{equation}\label{eq:15.1}
  D\,\sigma Y=PY ,
\end{equation}
and enlarge $K$ by a finite extension so that $D$ splits over $K$.  We use the
valuations $v\in\cV$ and the conjugates of Section~\ref{sec:11}, for
this enlarged field.

\emph{Step 1: growth of coefficients.}  Write $Y=\sum_{n\ge0}y_nt^n$ and let
$y^{[q]}$ denote the entrywise $q$-th power.  By \eqref{eq:15.1},
$y_n^{[q]}=\sum_{i\ge0}P_iy_{n-i}-\sum_{j\ge1}D_jy_{n-j}^{[q]}$.  For a fixed
valuation and conjugate put $L_n=\log^+\|y_n\|$ and
$L^*_{n-1}=\max_{k<n}L_k$ (zero for $n=0$).  Then
$qL_n\le C_v+\max(L_n,qL^*_{n-1})$ with $C_v$ independent of $n$, so
$L_n\le L^*_{n-1}+C_v/(q-1)$.  Hence $Y$ has a positive radius of convergence at
every valuation and conjugate, and at the valuations where all coefficients of
$D$ and $P$ are integral in every conjugate, $C_v=0$ and every $y_n$ is
integral.  It remains to treat the finitely many other valuations.

\emph{Step 2: continuation to the open unit disc.}  Fix such a valuation and a
conjugate, and work in the completion of an algebraic closure, which is
perfect.  From $\sigma Y=MY$ we get $Y=M^{(-1)}Y^{(-1)}$, and by iteration
\begin{equation}\label{eq:15.2}
  Y=M^{(-1)}M^{(-2)}\cdots M^{(-j)}\,Y^{(-j)} .
\end{equation}
If $\rho>0$ is a radius of convergence of $Y$, then $Y^{(-j)}$ converges on
$|t|<\rho^{1/q^j}$, and the right side is meromorphic there, with possible poles
only at the points $b^{1/q^i}$, $1\le i\le j$, where $D(b)=0$; note $b\ne0$ since
$D(0)=1$.  The identities for different $j$ agree as formal series, so $Y$
extends meromorphically to the open unit disc.  For a given point $a$ with
$|a|<1$ and a given root $b$, at most one $i$ satisfies $b^{1/q^i}=a$, since the
absolute values $|b|^{1/q^i}$ are distinct when $0<|b|<1$.  Hence every pole of
an entry of $Y$ in the open unit disc has order at most $\deg D$.

\emph{Step 3. Exclusion of late poles.} Let $K_v$ be the completion
at the chosen prolongation and conjugate. Its value group for the
extended base valuation is discrete, since the extension is finite.
Write $w$ for the positive rescaling with $w(K_v^\times)=\mathbb Z$.
For a root $b\in K$ of $D$ with $0<|b|<1$ put $a_j=b^{1/q^j}$
and $e_j=[K_v(a_j):K_v]$. This is a purely inseparable degree,
so $e_j$ is a power of $p$ and $a_j^{e_j}\in K_v$. Hence
\[
 0<w(a_j^{e_j})=e_j w(b)/q^j\in\mathbb Z,\qquad
 e_j\ge q^j/w(b)\longrightarrow\infty .
\]
A nonzero power series $G$ over $K_v$ converging at $a_j$ and
vanishing there has order at $a_j$ divisible by $e_j$: write
$G(t)=\sum_{i<e_j}t^iG_i(t^{e_j})$, let $l$ be the least order of the nonzero
$G_i$ at $a_j^{e_j}$, and use $t^{e_j}-a_j^{e_j}=(t-a_j)^{e_j}$ and the linear
independence of $1,a_j,\dots,a_j^{e_j-1}$ over $K_v$; the order is $e_jl$.
Multiply $Y$ by a polynomial $J_0$ over $K$ clearing all the finitely many
candidate poles $b'^{1/q^i}$ of absolute value at most $|a_j|$; then $J_0Y$
converges on a disc containing $a_j$ and has coefficients in $K_v$, and $J_0$,
a polynomial over $K_v$, also has order at $a_j$ divisible by $e_j$.  Hence a
pole of $Y$ at $a_j$ has order divisible by $e_j$; by Step 2 it is at most
$\deg D$, so there is no pole at $a_j$ once $e_j>\deg D$.  So $Y$ has only
finitely many poles in the open unit disc at this valuation and conjugate.

\emph{Step 4: one denominator.}  There are finitely many valuations and
conjugates to consider, so a single nonzero polynomial $J\in K[t]$, a product
of powers of polynomials $t^{q^i}-b$, clears all these poles.  Then $Z=JY$ is
analytic on the open unit disc at each of them, its coefficients are integral
at all but finitely many valuations, and $\sigma Z=NZ$ with $N=(\sigma J/J)M$
rational over $K$.

\emph{Step 5: bounded coefficients.}  For $0<\varrho<1$ let $\|\cdot\|_\varrho$ be
the Gauss norm on the disc of radius $\varrho$.  Write $N=N_1/N_0$ with
polynomial $N_1$ and scalar polynomial $N_0$.  Then
$\|Z\|_\varrho^q=\|\sigma Z\|_{\varrho^q}$ and
$\|N_0\|_{\varrho^q}\|\sigma Z\|_{\varrho^q}=\|N_1Z\|_{\varrho^q}\le
\|N_1\|_{\varrho^q}\|Z\|_\varrho$, so for $Z\ne0$
\[
  \|Z\|_\varrho^{q-1}\le\|N_1\|_{\varrho^q}/\|N_0\|_{\varrho^q},
\]
which is bounded as $\varrho\to1$; zeros of $N_0$ inside the disc do not matter
for Gauss norms.  Letting $\varrho\to1$ bounds all Taylor coefficients of $Z$ at
this valuation and conjugate.

\emph{Step 6: conclusion.}  By Steps 1 and 5 and Lemma~\ref{lem:11.1}, the
entries of all Taylor coefficients of $Z$ lie in a finite subset of $K$.  Let
$\varepsilon_1,\dots,\varepsilon_\mu$ be an $\Fq$-basis of its span; then every
entry of $Z$ is $\sum_\nu\varepsilon_\nu h_\nu(t)$ with $h_\nu\in\OT$.  Dividing by
$J$ and by the preliminary power of $t$, and choosing a $\QT$-basis
$c_1,\dots,c_b$ of the span of the finitely many series $h_\nu$ so obtained, we
get $Y=\sum_\ell c_\ell Y_\ell$ with $Y_\ell\in K(t)^N$.  Then
$\sum_\ell c_\ell(\sigma Y_\ell-MY_\ell)=0$, and Lemma~\ref{lem:15.1} gives
$\sigma Y_\ell=MY_\ell$.
\end{proof}

\begin{remark}
\label{rem:15.6}
The hypothesis that the coefficients of $Y$ lie in a finitely generated field
cannot be dropped.  The function $f=f_{\pit}$ of the Carlitz module satisfies
$\sigma f=(t-\theta)f$, and $t-\theta$ is regular at $0$.  If $y\in K'(t)$
satisfied $\sigma y=(t-\theta)y$ and $y\ne0$, then $g(a)=\ord_ay$ would satisfy
$g(a^{1/q})-g(a)=\delta_{a,\theta}$, so $g$ would be constant on each half of the
infinite orbit of $\theta$ under $a\mapsto a^q$, with constants differing by one,
and $y$ would have infinitely many zeros or poles.  So the lemma would force
$f=0$; it does not apply because the coefficients
$\eC(\pit/\theta^{m+1})$ generate an infinite extension of $k$.
\end{remark}

\subsection{Intertwiners and isogenies}

\begin{lemma}
\label{lem:15.7}
Let $\phi$ and $\phi'$ be Drinfeld $A$-modules of ranks $r$ and $r'$ defined over
a field $K\subset\Ci$ finitely generated over $k$.  Suppose that there is a
nonzero $D\in M_{r',r}(\OmT)$ with $D\rho_\phi(\gamma)=\rho_{\phi'}(\gamma)D$ for
all $\gamma$ in an open subgroup of $G_K$.  Then there is a nonzero morphism
$\phi\to\phi'$ defined over a finite extension of $K$; in particular $r=r'$.
\end{lemma}

\begin{proof}
The intertwining conditions are linear equations over $\KT$ in the entries of
$D$, so there is a nonzero solution over $\KT$; and replacing $K$ by a finite
separable extension we may assume the open subgroup is $G_K$.  Put
$Z=U_{\phi'}DU_\phi^{-1}$.  By Lemma~\ref{lem:12.2}, $\gamma Z=Z$ for
$\gamma\in G_K$, so $Z$ has its coefficients in $K$, and
$\sigma Z=\cA_{\phi'}Z\cA_\phi^{-1}$.  The matrices $\cA_\phi^{\pm1}$,
$\cA_{\phi'}^{\pm1}$ are regular at $t=0$, since $\theta^q\ne0$.  By
Lemma~\ref{lem:15.5} applied to the vectorized equation there is a nonzero
$Z_0$ over $K'(t)$, $K'/K$ finite, with $\sigma Z_0=\cA_{\phi'}Z_0\cA_\phi^{-1}$.

Let $\cA^0_\phi$ be the companion matrix whose first $r-1$ rows are shifts and
whose last row is $\kappa_r^{-1}(t-\theta,-\kappa_1,\dots,-\kappa_{r-1})$, so that
$\cA_\phi=\sigma\cA^0_\phi$, and similarly for $\phi'$.  Then
$B=(\cA^0_{\phi'})^{-1}Z_0\cA^0_\phi$ is nonzero and
\begin{equation}\label{eq:15.3}
  \sigma B=\cA^0_{\phi'}B(\cA^0_\phi)^{-1}.
\end{equation}
Let $a\notin\Fbar$ be a finite point.  The order of $\sigma B$ at $a^q$, the
minimum of the orders of the entries, equals the order of $B$ at $a$; and if
$a^q\ne\theta$, the matrices $\cA^0$ and their inverses are regular and
invertible at $a^q$, so the right side of \eqref{eq:15.3} has the same
order at $a^q$ as $B$.  Hence the order of $B$ is constant on each of the two
infinite halves of the orbit $\{a^{q^n}:n\in\mathbb Z\}$ separated by the edge
ending at $\theta$, and since $B$ is rational it has no pole at $a$.  So the
poles of $B$ lie in $\Fbar$, and multiplying by a nonzero element of $\Fq[t]$,
which $\sigma$ fixes, we may assume $B$ is a polynomial matrix.

Let $M_\phi=K'\{\tau\}$, with $K'[t]$ acting by $c\,t^j\cdot m=c\,m\,\phi_{T^j}$.
Comparing $\tau$-degrees shows that $M_\phi$ is a free $K'[t]$-module with basis
$1,\tau,\dots,\tau^{r-1}$, and from
$\tau^r=\kappa_r^{-1}(t-\theta)\cdot1-\sum_{i<r}\kappa_r^{-1}\kappa_i\tau^i$ the
matrix of left multiplication by $\tau$ in this basis, in row convention, is
$\cA^0_\phi$.  The relation \eqref{eq:15.3} for the polynomial matrix $B$
says exactly that $B$ is the matrix of a $K'[t]$-linear map
$\mathsf f\colon M_{\phi'}\to M_\phi$ commuting with left multiplication by
$\tau$.  Such a map is left $K'\{\tau\}$-linear, so $\mathsf f(m)=mb$ with
$b=\mathsf f(1)\ne0$, and $K'[t]$-linearity at $m=1$ reads $\phi'_Tb=b\phi_T$.
So $b$ is a nonzero morphism $\phi\to\phi'$ over $K'$.
\end{proof}

Alternatively, after passage to the finite extension corresponding
to the open subgroup, with corresponding field $L$, descend the linear system to $\KT$ as above.
Multiplication by a sufficiently large power of $t$ gives a
nonzero integral intertwiner. The Tate homomorphism comparison
identifies $\operatorname{Hom}_{\OT[G_L]}(T_T\phi,T_T\phi')$ with
the scalar extension to $\OT$ of the module of morphisms over
that field. Thus there is a nonzero morphism. The field is
finitely generated and $(T)$ is away from the characteristic.
For the comparison, the credit to Taguchi and the Drinfeld
corollary see \cite[\S0, pp.~154--155, Remark~(ii), and
\S2, p.~157, Corollary]{Tam94}. We use the direct proof above.

\subsection{The pure comparison}

Let $\phi_1,\dots,\phi_n$ be Drinfeld modules over $\kbar$ of ranks $r_i$, with
chosen lattice bases, let $K_0\subset\kbar$ be finite over $k$ and contain the
coefficients of the $\phi_i$ and of their endomorphisms, and let
\[
  \rho=(\rho_1,\dots,\rho_n)\colon G_{K_0}\to\cG_{\rm amb}(\KT),\qquad
  \cG_{\rm amb}=\prod_i\GL_{r_i}.
\]
Let $H\subseteq\cG_{\rm amb}$ be the identity component of the Zariski closure of
$\rho(G_{K_0})$ over $\OmT$, and $g_*=\dim H$.  A finite-index subgroup of
$\rho(G_{K_0})$ has the same identity component of its closure, so $H$ and
$g_*$ do not change if $K_0$ is replaced by a finite extension, and they do not
change, up to conjugation, if the lattice bases are changed or a $\phi_i$ is
replaced by an isogenous module.  We replace $K_0$ by a finite extension so that
the Zariski closure of $\rho(G_{K_0})$ is connected.

\begin{lemma}
\label{lem:15.8}
Let $\phi_1,\dots,\phi_n$ be Drinfeld modules defined over a field
$K\subset\Ci$ finitely generated over $k$, and let $H_K$ be the Zariski closure
of $\rho(G_K)$.  Then
$\trdeg_{\Ci(t)}\Ci(t)(U_{\phi_1},\dots,U_{\phi_n})\ge\dim H_K$.
\end{lemma}

\begin{proof}
Let $\fa\subset\Ci(t)[X]$ be the ideal of polynomial relations of
$U=(U_{\phi_i})_i$, in matrix indeterminates $X$.  By
Lemmas~\ref{lem:12.2} and~\ref{lem:12.3}, and since $\fa$ is finitely
generated, $\fa$ is generated by polynomials with coefficients in $K_1(t)$ for a
finite separable extension $K_1$ of $K$.  For $\gamma\in G_{K_1}$ these are
satisfied by $\gamma U=U\rho(\gamma)$.  So the locus of $U$ over $\Ci(t)$,
extended to an algebraic closure $\mathfrak M$ of $\Ci((t))$, contains
$U\rho(\gamma)$ for all $\gamma\in G_{K_1}$, hence $U\cdot H'$, where $H'$ is the
Zariski closure of $\rho(G_{K_1})$, of dimension $\dim H_K$.  Since $U$ is
invertible, this has dimension $\dim H_K$.
\end{proof}

\begin{theorem}
\label{thm:15.9}
$\trdeg_{\Ci(t)}\Ci(t)(U_{\phi_1},\dots,U_{\phi_n})=g_*$, and
$\trdeg_{\kbar}\cP=g_*$ for the compositum $\cP$ of the $\cP_{\phi_i}$.
\end{theorem}

\begin{proof}
The lower bound is Lemma~\ref{lem:15.8}.  For the upper bound we first describe
$H$.  For each $i$ put $E_i=E_{\phi_i}$, let $m_i$ be the inseparable degree of
$E_i/k$, and $h_i=r_i/s_{\phi_i}$.  The separable closure $E_i^{\rm s}$ of $k$ in
$E_i$ has $E_i=E_i^{\rm s}(\theta^{1/m_i})$ (Lemma~\ref{lem:15.10}(a) below), so
\[
  E_i\otimes_k\OmT\cong\prod_\eta\OmT[\epsilon]/(\epsilon^{m_i}),
\]
the product over the $k$-embeddings $\eta$ of $E_i^{\rm s}$ into $\OmT$, with
$\epsilon=\theta^{1/m_i}\otimes1-1\otimes t^{1/m_i}$.  Accordingly
$V_i\otimes\OmT=\bigoplus_\eta V_{i,\eta}$, each $V_{i,\eta}$ free of rank $h_i$
over $\OmT[\epsilon]/(\epsilon^{m_i})$, and the centralizer of $\End(\phi_i)$ is
$\prod_\eta\GL_{h_i}(\OmT[\epsilon]/(\epsilon^{m_i}))$.  The projection of $H$
to this centralizer is onto.  Indeed, the centralizer is obtained by extension
of scalars from the group $\Aut_{E_{i,T}}(V_i)$ of units of the
$\KT$-algebra $\End_{E_{i,T}}(V_i)$, where $E_{i,T}=E_i\otimes_k\KT$; this group
is the complement of the hypersurface $\det=0$ in the affine space
$\End_{E_{i,T}}(V_i)$ over $\KT$.  By Corollary~\ref{cor:10.7},
$\rho_i(G_{K_0})$ is open in $\Aut_{E_{i,T}}(V_i)$, so it contains a set
$1+t^NL$ for an $\OT$-lattice $L$ of $\End_{E_{i,T}}(V_i)$; in the linear
coordinates of an $\OT$-basis of $L$ this set is a product of infinite sets,
and by the one-variable zero bound, as in the proof of
Theorem~\ref{thm:12.4}, no nonzero polynomial over $\OmT$ vanishes on it.
Hence the Zariski closure of $\rho_i(G_{K_0})$ over $\OmT$ is the whole
centralizer.  The projection of $H$, the Zariski closure of $\rho(G_{K_0})$,
is a closed subgroup of the centralizer containing $\rho_i(G_{K_0})$, so it is
the whole centralizer.
Let
$H_0$ be the image of $H$ in the product of the reduced blocks
$\GL_{h_i}(\OmT)$, obtained by $\epsilon\mapsto0$, indexed by $j=(i,\eta)$.  The
kernel of $H\to H_0$ is unipotent; $H_0$ is connected, maps onto every
$\GL_{h_i}(\OmT)$, and is reductive, since its unipotent radical maps to a
connected normal unipotent subgroup of each $\GL_{h_i}$, which is trivial.

We use the construction in Chevalley's theorem
\cite[Chapter~II, Theorem~5.1 and the following lemma, pp.~89--90]{Bor91}.
Let $V_L$ be the $\Fq$-space of polynomials of total degree at most
$L$ in all the matrix entries of $\cG_{\rm amb}$, acted on by
$(R_g f)(X)=f(Xg)$.  This is a representation over $\Fq$ since the
substitution is linear in $X$.  The coordinate ring over $\OmT$ is
obtained from the polynomial ring by inverting the block determinants.
Clear these unit denominators in finitely many generators of $I(H)$
and take $L$ at least the maximum of the resulting degrees, taking
$L=0$ for the zero ideal.  Then
\[
 U_H=I(H)\cap(V_L\otimes_{\Fq}\OmT)
\]
generates $I(H)$.  Right translation by $H$ preserves $U_H$.
Conversely, if $R_g$ preserves $U_H$, then
$f(g)=(R_g f)(1)=0$ for every $f\in U_H$, so $g\in H$.
This argument works over every extension of $\OmT$.

Put $d=\dim_{\OmT}U_H$, $W=\bigwedge^d V_L$ and choose
$0\ne v\in\bigwedge^d U_H\subset W\otimes_{\Fq}\OmT$.
The line $\OmT v$ has stabilizer $H$, since $u\in U_H$ exactly
when $u\wedge v=0$.  For $d=0$ the line is the zeroth exterior power
and $H=\cG_{\rm amb}$.

Write $\chi$ for the character of $H$ on this line and $\delta_j$
for the determinant on reduced block $j=(i,\eta)$.  We show that
$\chi^c=\prod_j\delta_j^{a_j}$ for some $c>0$ and $a_j\in\mathbb Z$.
Let $Z_0$ be the maximal central torus of $H_0$.  Its coordinates
are scalars $\varsigma_j$, since $H_0$ projects onto each block group.
The block scalar map $s$ that acts by $\varsigma_j$ on the whole
$V_{i,\eta}$ takes $Z_0$ into $H$.  Indeed, take $p^u\ge m_i$ for all $i$.
For $z\in Z_0(\OmT)$ choose a $p^u$-th root $z'$ in the torus and
lift $z'$ to $g\in H(\OmT)$.  On block $j$ the difference
$g-\varsigma_j(z')I$ has entries in $(\epsilon)$, so its $p^u$-th
power is zero and $g^{p^u}=s(z)$.  This proves the assertion since
$Z_0$ is reduced.

As $Z_0$ is a closed subtorus of the product of scalar tori, its
characters are generated by the $\varsigma_j$.  Thus $\chi\circ s$
is a product of powers of these coordinates.  Since
$\delta_j\circ s=\varsigma_j^{h_i}$, taking $c$ divisible by all
$h_i$ gives the desired equality on $s(Z_0)$.  It holds on the
kernel of $H(\OmT)\to H_0(\OmT)$ because every element there has
$p$-power order, and on commutators because both sides are characters.
The subgroup where the characters agree has closed image in $H_0$
\cite[Proposition~1.68]{Mil17}.  Its image contains $Z_0$ and all
commutators, hence the derived group.  These generate $H_0$ by
reductivity \cite[Proposition~21.60 and its proof]{Mil17}.  Since
the subgroup also contains the kernel on points, equality holds on
all of $H(\OmT)$ and thus on the reduced group $H$.

Let $D_i$ be the standard $\Fq$-representation of the $i$-th factor,
so that $D_i\otimes_{\Fq}\OmT$ identifies in our basis with
$\bigoplus_\eta V_{i,\eta}$.  The subspace
$\epsilon^{m_i-1}V_{i,\eta}$ and the quotient
$V_{i,\eta}/\epsilon V_{i,\eta}$ both carry reduced block $j$.
Taking the top exterior power of the former and of the dual of the
latter realizes $\delta_j$ and $\delta_j^{-1}$ on lines in
$\bigwedge^{h_i}D_i$ and $\bigwedge^{h_i}(D_i^\vee)$ after scalar
extension.  Here we dualize the projection from the full standard
space onto the indicated quotient.
Let $W'$ be the tensor product over $\Fq$ of the corresponding
ambient exterior powers, with repetitions and with the trivial
representation for the empty product.  In $W'\otimes_{\Fq}\OmT$ take
$0\ne b_0$ in the tensor product of the indicated lines, so that $H$
acts on $b_0$ by $\chi^{-c}$.
In $\cR=W^{\otimes c}\otimes W'$ the vector
$v^{\otimes c}\otimes b_0$ is fixed by $H$.  Every element fixing this
nonzero pure tensor preserves its first factor line $\OmT v$, so
its stabilizer is exactly $H$.

The fixed space after scalar extension is the common kernel of
$\cR(\rho(\gamma))-1$ for $\gamma\in G_{K_0}$, by density.
These matrices are over $\KT$ and finitely many rows span their row
space.  Choose a basis $w_1,\ldots,w_N$ of the kernel over $\KT$.
It remains a basis after scalar extension.  Its pointwise
stabilizer is $H$, since fixing the basis
fixes the tensor above.  Put $Y_\nu=\cR(U)w_\nu$ for
$U=(U_{\phi_i})_i$.  By Lemma~\ref{lem:12.2},
$\gamma Y_\nu=\cR(U)\cR(\rho(\gamma))w_\nu=Y_\nu$.
The Laurent coefficients lie in $K_0^{\rm sep}$ by that lemma and
the invertibility of the constant matrices $U_{\phi_i}(0)$.  Being
fixed, they lie in $K_0$.
Since $\cR$ is defined over $\Fq$ and $\sigma$ fixes $\KT$,
$\sigma Y_\nu=\cR(\cA)Y_\nu$ for $\cA=(\cA_{\phi_i})_i$.
The matrix $\cR(\cA)$ is rational over $K_0$ and regular at $t=0$,
even for the dual factors, since every $\cA_{\phi_i}$ is regular
and invertible there.
By Lemma~\ref{lem:15.5}, after a finite extension $K'$ of $K_0$ and
the choice of a common $\QT$-basis $c_1,\dots,c_b$ of the elements needed for all
$\nu$ and of the entries of the $w_\nu$, we have $w_\nu=\sum_\ell c_\ell w_{\nu\ell}$
with $w_{\nu\ell}\in\QT^{\dim\cR}$ and $Y_\nu=\sum_\ell c_\ell B_{\nu\ell}$ with
$B_{\nu\ell}\in K'(t)^{\dim\cR}$.  Then
$\sum_\ell c_\ell(\cR(U)w_{\nu\ell}-B_{\nu\ell})=0$ with coefficients in $\LL$,
and Lemma~\ref{lem:15.1} gives
\begin{equation}\label{eq:15.4}
  \cR(U)w_{\nu\ell}=B_{\nu\ell}(t)\qquad\text{for all }\nu,\ell .
\end{equation}
These are algebraic equations over $\Ci(t)$ satisfied by $U$.  Every invertible
$X$ over $\mathfrak M$ satisfying them has $\cR(X)w_\nu=\cR(U)w_\nu$ for all
$\nu$, so $U^{-1}X\in H$.  Hence the locus of $U$ over $\Ci(t)$, whose
invertible points are dense in it, has dimension at most $\dim H$.

For the second assertion apply \eqref{eq:4.3} to the system
$\sigma U=\cA U$, flattened, with the tuple $\xi$ consisting of $\theta$, the
coefficients of the $\phi_i$ and the entries of $U(\theta)$; by
Proposition~\ref{prop:13.1} the marking is good and the branch value is
$U(\theta)$.  All coordinates of $\xi$ other than $\theta$ and $U(\theta)$ are
algebraic over $k$, so on the fixed-marking fibre they are locally constant, the
observations are then determined, and the incidence is the point $\xi$; so
$p_0=0$ and $\trdeg_kk(U(\theta))=g_*$.  Finally $\cP=\kbar(U(\theta))$.
\end{proof}

\subsection{Removing the inseparable part of the endomorphism field}
\label{sec:15.5}

For a Drinfeld module $\psi$ and a power $m$ of $p$ we write $\psi^{[m]}$ and
$\psi^{[1/m]}$ for the modules obtained by raising the coefficients of $\psi_T$
to the powers $m$ and $1/m$.  Raising coefficients to a power of $p$ is a ring
homomorphism of $\kbar\{\tau\}$.

\begin{lemma}
\label{lem:15.10}
Let $\phi$ be a Drinfeld module of rank $r$ over $\kbar$, $E=E_\phi$, and let $m$
be the inseparable degree of $E/k$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item $\theta^{1/m}\in E$; the field $E^m=\{x^m:x\in E\}$ is the separable
closure $E^{\rm s}$ of $k$ in $E$; and $E=E^{\rm s}(\theta^{1/m})$.
\item Let $\cO_E$ be the integral closure of $\Fq[\theta]$ in $E$.  Then
$\Lambda^*=\cO_E\Lambda_\phi$ is the period lattice of a Drinfeld module
$\phi^*$ over $\kbar$, there is an isogeny $\phi\to\phi^*$ with differential
$1$, and $d\End(\phi^*)=\cO_E$.  The stabilizer of $k\Lambda_\phi$ in $\Ci$ is
$E$.
\item There is a Drinfeld $\Fq[S]$-module $\Psi$ over $\kbar$ of rank $r/m$, with
characteristic map $S\mapsto\theta^{1/m}$, such that $\phi^*_T=\Psi_S^{\circ m}$.
The module $\psi=\Psi^{[m]}$, with $\psi_T=(\Psi_S)^{[m]}$, is a Drinfeld
$A$-module over $\kbar$ of rank $r/m$ with $e_\psi(z^m)=e_{\phi^*}(z)^m$,
$\Lambda_\psi=\{\lambda^m:\lambda\in\Lambda^*\}$ and $E_\psi=E^m$, which is
separable over $k$.
\item Conversely, if $\psi$ is a Drinfeld module of rank $n$ over $\kbar$ with
$E_\psi/k$ separable and $m$ is a power of $p$, then
$\chi_{\psi,m}=(\psi^{[1/m]})^{\circ m}$, the restriction to $A$ along $T=S^m$
of the $\Fq[S]$-module $S\mapsto\psi_T^{[1/m]}$, is a Drinfeld $A$-module of rank
$mn$ with $e_{\chi_{\psi,m}}(w)^m=e_\psi(w^m)$ and
$E_{\chi_{\psi,m}}=E_\psi^{1/m}$.  In \textup{(c)}, $\phi^*=\chi_{\psi,m}$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Let $C$ be the full constant field of $E$.  It is finite over
$\Fq$, since adjoining any finite subextension of the constants to
$\Fq(\theta)$ preserves its degree, which is bounded by $[E:k]$.
In particular $C$ is perfect.  By
\cite[Proposition~3.10.2(c)(1), (d), p.~144]{Sti09},
$[E:E^{p^j}]=p^j$ for $j\ge1$, and for nonconstant $x\in E$
the extension $E/C(x)$ is separable exactly when $x\notin E^p$.
The same test holds over $\Fq(x)$ since $C(x)/\Fq(x)$ is finite
separable.

Write $m=p^a$ and $x_j=\theta^{1/p^j}$.  Starting with $x_0=\theta$,
we show that $x_j\in E$ and that $E/\Fq(x_j)$ has inseparable degree
$p^{a-j}$ for $0\le j\le a$.  If $j<a$, this degree is greater
than one, so the test gives $x_j\in E^p$ and hence $x_{j+1}\in E$.
The purely inseparable step $\Fq(x_{j+1})/\Fq(x_j)$ has degree $p$,
so multiplicativity of inseparable degrees gives the next assertion.
Thus $E/k^{1/m}$ is separable, also when $a=0$.  The $m$-th power
isomorphism now gives $E^m/k$ separable, so $E^m\subseteq E^{\rm s}$.
Both subfields have index $m$ in $E$, giving equality.  Finally
$E^{\rm s}/k$ is separable and $k^{1/m}/k$ purely inseparable, so
they are linearly disjoint over $k$.  Their compositum in $E$ has
degree $m$ over $E^{\rm s}$, whence $E=E^{\rm s}(\theta^{1/m})$.

(b) The ring $\cO_E$ is a finitely generated $A$-module containing $dR$, so
$a\cO_E\subseteq dR$ for some $0\ne a\in A$ and
$a\Lambda^*\subseteq\Lambda_\phi\subseteq\Lambda^*$; hence $\Lambda^*$ is a
discrete $A$-lattice of rank $r$, and Fact~\ref{fact:10.1}(b) gives $\phi^*$ and
the isogeny with differential $1$, whose kernel $e_\phi(\Lambda^*)\subseteq
\phi[a]$ consists of algebraic points; so $\phi^*$ is defined over $\kbar$.  If
$ck\Lambda_\phi\subseteq k\Lambda_\phi$, then $ac\Lambda_\phi\subseteq
\Lambda_\phi$ for some $0\ne a\in A$, so $ac\in dR$ and $c\in E$.  A scalar
preserving $\Lambda^*$ therefore lies in $E$ and is integral over $A$, so lies in
$\cO_E$; conversely $\cO_E\Lambda^*=\Lambda^*$.

(c) Since $\theta^{1/m}\in\cO_E$, there is an endomorphism $\Psi_S$ of $\phi^*$ with
differential $\theta^{1/m}$, and $\Psi_S^{\circ m}=\phi^*_T$ because both have
differential $\theta$ (Lemma~\ref{lem:10.2}(a)); its $\tau$-degree is $r/m$.  The
exponential of $\Psi$ is that of $\phi^*$.  The $m$-th power of the polynomial
$\Psi_S(x)$ is $\psi_T(x^m)$, so $w\mapsto e_{\phi^*}(w^{1/m})^m$ is an entire
$\Fq$-linear function with derivative one satisfying the functional equation of
$e_\psi$, hence equals $e_\psi$; this gives the formula for $\Lambda_\psi$.  The
ring $\End(\phi^*)$ is commutative and contains $\Psi_S$, so it equals the ring
of endomorphisms of $\Psi$, and raising coefficients to the $m$-th power
identifies it with $\End(\psi)$; so $E_\psi=E^m$.

(d) Let $\Psi'$ be the $\Fq[S]$-module over $\kbar$ with
$\Psi'_S=\psi_T^{[1/m]}$.  Its constant term $\theta^{1/m}$ is transcendental
over $\Fq$ and its $\tau$-degree is $n$, so it is a Drinfeld $\Fq[S]$-module of
rank $n$.  Write $\chi=\chi_{\psi,m}$, so that $\chi_T=(\Psi'_S)^{\circ m}$; its
constant term is $\theta$ and its $\tau$-degree is $mn$, so $\chi$ is a
Drinfeld $A$-module of rank $mn$ over $\kbar$.  The exponential of $\Psi'$
satisfies $e_{\Psi'}(\theta^{1/m}z)=\Psi'_S(e_{\Psi'}(z))$, hence
$e_{\Psi'}(\theta z)=\chi_T(e_{\Psi'}(z))$, and as an entire $\Fq$-linear
function with derivative one is determined by this functional equation,
$e_{\Psi'}=e_\chi$.  Raising to the $m$-th power is additive and
$(\kappa^{1/m}x^{q^i})^m=\kappa\,(x^m)^{q^i}$, so the $m$-th power of the
polynomial $\Psi'_S(x)$ is $\psi_T(x^m)$.  If $e_\chi(z)=\sum_lc_lz^{q^l}$, the
function $G(w)=e_\chi(w^{1/m})^m=\sum_lc_l^mw^{q^l}$ is entire and
$\Fq$-linear with derivative one, and
\[
  G(\theta w)=\Psi'_S\bigl(e_\chi(w^{1/m})\bigr)^m=\psi_T\bigl(G(w)\bigr);
\]
so $G=e_\psi$, that is, $e_\chi(w)^m=e_\psi(w^m)$.  Hence
$\Lambda_\chi=\{w:w^m\in\Lambda_\psi\}$, the image of $\Lambda_\psi$ under the
field automorphism $w\mapsto w^{1/m}$ of $\Ci$, which carries $k$ onto
$k^{1/m}=k(\theta^{1/m})$.  Since $\theta^{1/m}\lambda^{1/m}=(\theta\lambda)^{1/m}$,
the lattice $\Lambda_\chi$ is stable under multiplication by $\theta^{1/m}$, so
$k\Lambda_\chi=k^{1/m}\Lambda_\chi=(k\Lambda_\psi)^{1/m}$.  By the last
assertion of (b), whose proof uses only Fact~\ref{fact:10.1}(b) and applies to
every Drinfeld module over $\kbar$, the field $E_\chi$ is the stabilizer of
$k\Lambda_\chi$ in $\Ci$ and $E_\psi$ is that of $k\Lambda_\psi$; applying
$w\mapsto w^{1/m}$ gives $E_\chi=E_\psi^{1/m}$.  Finally, in (c) we have
$\psi_T^{[1/m]}=\Psi_S$, so $(\chi_{\psi,m})_T=\Psi_S^{\circ m}=\phi^*_T$.
\end{proof}

\begin{definition}
\label{def:15.11}
Let $\phi_1,\dots,\phi_n$ be Drinfeld modules over $\kbar$ and for
each $i$ take a finite list $u_{i1},\ldots,u_{iN_i}\in\Ci$,
possibly empty. For each $i$ let $m_i$ be the inseparable degree of
$E_{\phi_i}/k$ and $\psi_i$ the module of Lemma~\ref{lem:15.10}(c).  Group the
$\psi_i$ into isogeny classes $\lambda$ over $\kbar$, choose a representative
$\psi_\lambda$ in each, and isogenies $\psi_i\to\psi_\lambda$, with differentials
$\beta_i$.  Put $n_\lambda=\rk\psi_\lambda$, $E_\lambda=E_{\psi_\lambda}$,
$s_\lambda=[E_\lambda:k]$, $h_\lambda=n_\lambda/s_\lambda$,
$M_\lambda=\max_{i\mapsto\lambda}m_i$, and $\chi_{\lambda,m}=\chi_{\psi_\lambda,m}$.
The \emph{normalized arguments} are $x_{ij}=\beta_iu_{ij}^{m_i}$.  Put
\[
  d_\lambda=\dim_{E_\lambda}\frac{k\Lambda_{\psi_\lambda}
  +\sum_{i\mapsto\lambda,\,j}E_\lambda x_{ij}}{k\Lambda_{\psi_\lambda}},
  \qquad d_*=\sum_\lambda d_\lambda .
\]
Within each class order the $x_{ij}$ by decreasing $m_i$ and \emph{retain} an
argument when it does not lie in the $E_\lambda$-span of $k\Lambda_{\psi_\lambda}$
and the arguments retained before it.  Write $x_{\lambda a}$ for the retained
arguments, $m_{\lambda a}$ for their levels, and put
\[
  R_*=\sum_{\lambda,a}n_\lambda m_{\lambda a},\qquad
  w_{\lambda a}=x_{\lambda a}^{1/m_{\lambda a}},\qquad
  \alpha_{\lambda a}=e_{\chi_{\lambda,m_{\lambda a}}}(w_{\lambda a}).
\]
The number of retained arguments in the class $\lambda$ is $d_\lambda$.
\end{definition}

At every threshold $M$ the retained classes of level at least $M$
are a basis for the span modulo periods of all classes of level
at least $M$, by the rule for retention. Their number is therefore
independent of tie order, and successive differences determine
the number at each level. Changing an isogeny to the same
representative multiplies its differential by an element of
$E_\lambda^\times$, since the ratio preserves the rational period
space. Changing representatives transports the space and all
these spans by a common homothety, up to such factors. Thus both
counts are intrinsic.

An isogeny $\psi_i\to\psi_\lambda$ with differential $\beta_i$ gives, by taking
$m_i$-th roots of coefficients, an isogeny
$\chi_{\psi_i,m_i}\to\chi_{\lambda,m_i}$ with differential $\beta_i^{1/m_i}$; with
Lemma~\ref{lem:15.10}(b) and (d) we get an isogeny
$\phi_i\to\chi_{\lambda,m_i}$, $\lambda=\lambda(i)$, with differential
$\beta_i^{1/m_i}$, which carries $u_{ij}$ to $x_{ij}^{1/m_i}$.  If every
$E_{\phi_i}/k$ is separable and the $\phi_i$ are pairwise non-isogenous, then all
$m_i=1$, the classes are the single modules, one may take $\beta_i=1$, and
$d_*=\sum_id_{\phi_i}(u_{i\bullet})$.

\begin{lemma}
\label{lem:15.12}
Let $\psi$ have separable endomorphism field, let $m=m'b'$ with $m',b'$ powers
of $p$, let $\chi_m=\chi_{\psi,m}$, $\chi_{m'}=\chi_{\psi,m'}$, and let
$z\in\Ci$.  Then for every $j\ge0$
\[
  \bigl(f^{\chi_{m'}}_{z^{b'}}\bigr)^{(j)}(t)
  =\sum_{s=0}^{b'-1}t^{b'-1-s}\Bigl(\bigl(f^{\chi_m}_{\theta^{s/b'}z}\bigr)^{(j)}(t)
  \Bigr)^{b'},
\]
where the outer power is the ordinary power of a series.  Consequently
$e_{\chi_{m'}}(z^{b'})=e_{\chi_m}(z)^{b'}$, the packet $\bY_{\chi_{m'}}(z^{b'})$
is algebraic over $\kbar(e_{\chi_m}(z),\bY_{\chi_m}(z))$, and
$\cP_{\chi_{m'}}\subseteq\cP_{\chi_m}^{\rm alg}$.
\end{lemma}

\begin{proof}
Put $x=z^m$.  The coefficient of $t^{K-1}$ in $f^{\chi_{m'}}_{z^{b'}}$ is
$e_{\chi_{m'}}(z^{b'}/\theta^K)=e_\psi(x/\theta^{m'K})^{1/m'}$.  Write $K=b'k-s$ with
$k\ge1$ and $0\le s<b'$; since $m'K=mk-m's$ and $1/m'=b'/m$, this equals
$e_\psi\bigl((\theta^{s/b'}z)^m/\theta^{mk}\bigr)^{b'/m}=
e_{\chi_m}(\theta^{s/b'}z/\theta^k)^{b'}$, which is the $b'$-th power of the
coefficient of $t^{k-1}$ in $f^{\chi_m}_{\theta^{s/b'}z}$.  Since $b'$ is a power
of $p$, $(\sum_ka_kt^k)^{b'}=\sum_ka_k^{b'}t^{b'k}$, and the identity follows for
$j=0$; twisting gives it for all $j$.  The first consequence is
$e_{\chi_{m'}}(z^{b'})^{m'}=e_\psi(z^m)=e_{\chi_m}(z)^m$.  For the second evaluate
at $t=\theta$ for $j\ge1$ and use Lemma~\ref{lem:10.4}(c) for $\chi_m$, noting
that $\theta^{s/b'}\in E_{\chi_m}$.  For the third, every period $w$ of
$\chi_{m'}$ is $(w^{1/b'})^{b'}$ with $w^{1/b'}\in\Lambda_{\chi_m}$.
\end{proof}

\begin{lemma}
\label{lem:15.13}
In the situation of Definition~\ref{def:15.11}, let $\cF$ be the family of the
modules $\chi_{\lambda(i),m_i}$, $1\le i\le n$, without repetitions.
\begin{enumerate}[label=\textup{(\alph*)}]
\item $\cP^{\rm alg}$ is the algebraic closure of the compositum of the
$\cP_\chi$, $\chi\in\cF$, and the number $g_*$ of the family $(\phi_i)$ equals
that of $\cF$.
\item $\kbar\bigl(\cP,u_{ij},e_{\phi_i}(u_{ij})\bigr)^{\rm alg}
=\kbar\bigl(\cP,w_{\lambda a},\alpha_{\lambda a}\bigr)^{\rm alg}$.
\item $\kbar\bigl(\cP,u_{ij},e_{\phi_i}(u_{ij}),F_{\phi_i,\ell}(u_{ij})\bigr)^{\rm alg}
=\kbar\bigl(\cP,\alpha_{\lambda a},\bY_{\chi_{\lambda,m_{\lambda a}}}(w_{\lambda a})
\bigr)^{\rm alg}$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) An isogeny with differential $c$ carries periods to periods multiplied by
$c$ and, by Lemma~\ref{lem:10.4}(a) for morphisms, the period packets of one
module linearly into those of the other; a reverse isogeny gives the reverse
inclusion.  So $\cP_{\phi_i}^{\rm alg}=\cP_{\chi_{\lambda(i),m_i}}^{\rm alg}$.  The
Galois representations of isogenous modules are conjugate over $\KT$, and
repeating a module does not change the dimension of the Zariski closure.

(b), (c) The isogeny $\phi_i\to\chi_{\lambda,m_i}$ carries $u_{ij}$ to
$w_{ij}=x_{ij}^{1/m_i}$ and $e_{\phi_i}(u_{ij})$ to $e_{\chi_{\lambda,m_i}}(w_{ij})$,
and by Lemma~\ref{lem:10.4}(a) and a reverse isogeny the packets correspond
algebraically.  The retained arguments are among the $x_{ij}$.  If $x_{ij}$ is not
retained, then $x_{ij}=\sum_ac_ax_{\lambda a}+\varpi$ with $c_a\in E_\lambda$,
$\varpi\in k\Lambda_{\psi_\lambda}$, and the sum over retained arguments of level
$m_{\lambda a}\ge m_i$.  Taking $m_i$-th roots,
\[
  w_{ij}=\sum_ac_a^{1/m_i}\,w_{\lambda a}^{m_{\lambda a}/m_i}+\varpi^{1/m_i},
\]
with $c_a^{1/m_i}\in E_{\chi_{\lambda,m_i}}$ and $\varpi^{1/m_i}\in
k^{1/m_i}\Lambda_{\chi_{\lambda,m_i}}\subseteq k\Lambda_{\chi_{\lambda,m_i}}$.
So $w_{ij}$ is algebraic over $\kbar(\cP,w_{\lambda a})$, and
$e_{\chi_{\lambda,m_i}}(w_{ij})^{m_i}=e_{\psi_\lambda}(x_{ij})$ is algebraic over
$\kbar(e_{\psi_\lambda}(x_{\lambda a}))=\kbar(\alpha_{\lambda a}^{m_{\lambda a}})$ by
Lemma~\ref{lem:10.4}(c).  For the packets, Lemma~\ref{lem:10.4}(c) for
$\chi_{\lambda,m_i}$ makes $\bY_{\chi_{\lambda,m_i}}(w_{ij})$ algebraic over the
field generated by $\cP$, the endpoints, and the packets
$\bY_{\chi_{\lambda,m_i}}(w_{\lambda a}^{m_{\lambda a}/m_i})$, and these are algebraic
over $\kbar(\alpha_{\lambda a},\bY_{\chi_{\lambda,m_{\lambda a}}}(w_{\lambda a}))$ by
Lemma~\ref{lem:15.12}.
\end{proof}

\subsection{Joint Kummer density}
\label{sec:15.6}

We keep the notation of Definition~\ref{def:15.11} and let $\cF$ be as in
Lemma~\ref{lem:15.13}. Choose $K_0$ for $\cF$ as in the pure
comparison, with connected image closure. Let $K\subset\Ci$ be
finitely generated over $k$, containing $K_0$, the coefficients
of all modules of $\cF$ and of the $\psi_\lambda$, their
endomorphisms and the isogenies used, and the points
$\alpha_{\lambda a}$. Adjoining $K_0$ to a field containing
the other data is a finite extension, preserving the dimension
of the image closure. Let $\rho$ be the representation of $G_K$ on the Tate
modules of the modules of $\cF$, and for each retained $(\lambda,a)$ let
$c_{\lambda a}\colon G_K\to T_T\chi_{\lambda,m_{\lambda a}}$ be the cocycle of the tower
$e_{\chi_{\lambda,m_{\lambda a}}}(w_{\lambda a}/\theta^l)$, $l\ge1$.  Put
\[
  \cV=\bigoplus_{\lambda,a}V_T\chi_{\lambda,m_{\lambda a}}\otimes_{\KT}\OmT,
\]
of dimension $R_*$. After a finite extension of $K$ the Zariski
closure $\widetilde H$ of the image of
$\gamma\mapsto(\rho(\gamma),c(\gamma))$ in
$\cG_{\rm amb}\ltimes\cV$ is connected. Indeed the preimage of
the identity component is closed of finite index and hence open.
Put $L=K\cap K_0^{\rm sep}$. For a transcendence basis $\mathbf u$
of $K/K_0$ and each finite $L_0/K_0$ inside $L$ we have
\[
 [L_0:K_0]=[L_0(\mathbf u):K_0(\mathbf u)]
 \le [K:K_0(\mathbf u)]<\infty .
\]
Thus $L/K_0$ is finite. Restriction of $G_K$ to $K_0^{\rm sep}$
has closed image by compactness, with fixed field $L$, hence
finite index in $G_{K_0}$. Its linear image is therefore dense
in the connected group $H$ of $\cF$. Projection of
$\widetilde H$ onto the linear factors has closed image
\cite[Proposition~1.68]{Mil17}, so its image is $H$.
Let $U_{\rm tr}=\{v\in\cV:(1,v)\in\widetilde H\}$, a closed
subgroup of $\cV$, stable under $H$ by conjugation.

For $\psi$ with separable endomorphism field, $E_\psi\otimes_k\OmT\cong\OmT^{s_\psi}$
and $V_T\psi\otimes\OmT=\bigoplus_\eta V_{\psi,\eta}$ over the $k$-embeddings $\eta$
of $E_\psi$ into $\OmT$; by Corollary~\ref{cor:10.7} and the density argument
in the proof of Theorem~\ref{thm:15.9}, the image of every open subgroup of
$G_K$ is Zariski dense in $\prod_\eta\GL(V_{\psi,\eta})$, so each
$V_{\psi,\eta}$ is an absolutely irreducible representation of it.  For a
representation $V$ over $\OmT$ and an integer $a$ we write $V^{[p^a]}$ for the
representation whose matrices have their entries raised to the power $p^a$.

For $\psi$ as above and a power $m$ of $p$ there is a bijection
\begin{equation}\label{eq:15.5}
  \Theta_m\colon T_T\psi\to T_T\chi_{\psi,m},\qquad
  (y_j)_{j\ge1}\longmapsto\bigl(y_{ml}^{1/m}\bigr)_{l\ge1},
\end{equation}
since a $T$-power tower of $\chi_{\psi,m}$ is the subsequence of an $S$-power
tower of $\psi^{[1/m]}$, and $m$-th roots carry $T$-towers of $\psi$ to $S$-towers
of $\psi^{[1/m]}$. This additive $G_K$-equivariant homeomorphism
is semilinear for $\sum c_nt^n\mapsto\sum c_n^{1/m}s^n$, with
$T_T\chi_{\psi,m}$ viewed over $\Fq[[s]]$, $s^m=t$.
For $m=1$ it is the identity. For $m>1$ it sends multiplication
by $t$ to multiplication by $s$, which differs from multiplication
by $s^m$ on this nonzero free $\Fq[[s]]$-module. Thus only at
level one is it $\OT$-linear for the original actions. The same formula carries
the $\psi$-towers above a point $y$ to $\chi_{\psi,m}$-towers above $y^{1/m}$, and
the analytic towers $e_\psi(x/\theta^j)$ to the analytic towers
$e_{\chi_{\psi,m}}(x^{1/m}/\theta^l)$.

\begin{lemma}
\label{lem:15.14}
Let $\psi$ have separable endomorphism field and $m$ be a power of $p$.  Then
$V_T\chi_{\psi,m}\otimes_{\KT}\OmT$ is a free module of rank $\rk\psi$ over
$\OmT[\epsilon]/(\epsilon^m)$, compatibly with the Galois action, and each layer
$\epsilon^iV/\epsilon^{i+1}V$, in particular the socle $\epsilon^{m-1}V$, is
isomorphic to $(V_T\psi\otimes\OmT)^{[1/m]}=\bigoplus_\eta V_{\psi,\eta}^{[1/m]}$.
\end{lemma}

\begin{proof}
As an $\Fq((s))$-space $V_T\chi_{\psi,m}$ is the $S$-adic rational Tate module of
$\psi^{[1/m]}$, and $\Fq((s))\otimes_{\KT}\OmT=\OmT[s]/(s^m-t)
\cong\OmT[\epsilon]/(\epsilon^m)$ with $s=t^{1/m}+\epsilon$.  By \eqref{eq:15.5},
if $\rho_\psi(\gamma)$ has entries $a(t)=\sum c_nt^n$ in a basis of $T_T\psi$, then
in the transported basis $\gamma$ acts on $T_T\chi_{\psi,m}$ by the matrix with
entries $\sum c_n^{1/m}s^n$; modulo $\epsilon$ these become
$\sum c_n^{1/m}t^{n/m}=a(t)^{1/m}$.  The action is
$\OmT[\epsilon]/(\epsilon^m)$-linear, so multiplication by $\epsilon^i$ identifies
the head with each layer.
\end{proof}

\begin{lemma}
\label{lem:15.15}
Let $\psi,\psi'$ be Drinfeld modules over $\kbar$ with separable endomorphism
fields that are not isogenous over $\kbar$.  Then for no integers $a,b$, no
embeddings $\eta,\eta'$ and no open subgroup of $G_K$ is there an isomorphism of
representations $V_{\psi,\eta}^{[p^a]}\cong V_{\psi',\eta'}^{[p^b]}$.
\end{lemma}

\begin{proof}
Replacing $K$ by a finite extension containing the coefficients of the modules
$\chi_{\psi',m}$ used below, which replaces the open subgroup by an open
subgroup, we may apply Lemma~\ref{lem:15.7}.
Twisting by a common power of the inverse Frobenius, which is legitimate over
the perfect field $\OmT$, and interchanging the modules if necessary, we reach
$V_{\psi,\eta}\cong V_{\psi',\eta'}^{[1/m]}$ with $m$ a power of $p$.  If $m=1$,
projecting $V_T\psi\otimes\OmT$ to the summand $V_{\psi,\eta}$ and including the
isomorphic image as a summand gives a nonzero intertwiner $V_T\psi\otimes\OmT\to
V_T\psi'\otimes\OmT$, and Lemma~\ref{lem:15.7} gives an isogeny, a
contradiction.  If $m>1$, Lemma~\ref{lem:15.14} lets us include the image in the
socle of $V_T\chi_{\psi',m}\otimes\OmT$, giving a nonzero intertwiner
$V_T\psi\otimes\OmT\to V_T\chi_{\psi',m}\otimes\OmT$; by
Lemma~\ref{lem:15.7} there is a nonzero morphism $\psi\to\chi_{\psi',m}$.
A nonzero morphism identifies the stabilizers of the rational period spaces, so by
Lemma~\ref{lem:15.10}(b) $E_\psi=E_{\chi_{\psi',m}}=E_{\psi'}^{1/m}$, which contains
$\theta^{1/m}$ and is not separable over $k$, a contradiction.
\end{proof}

\begin{lemma}
\label{lem:15.16}
For every class $\lambda$ there is $z\in H(\OmT)$ which acts on every block
$V_{i,\eta}$ of every module of $\cF$ as multiplication by a scalar $z_j\in\OmT^\times$,
with $z_j\ne1$ for the blocks of the modules $\chi_{\lambda,m}$.
\end{lemma}

\begin{proof}
With the notation of the proof of Theorem~\ref{thm:15.9}, the central torus $Z_0$
of $H_0$ lies in the product of the scalar tori of the reduced blocks and
projects nontrivially to each of them, since each determinant $\delta_j$ is
nontrivial on $H_0$ and trivial on its derived group.  Choose $z_0\in Z_0$ with
all coordinates of the $\lambda$-blocks different from $1$, a $p^e$-th root
$z_0'\in Z_0$ with $p^e$ at least every nilpotence length $m_i$, and a lift
$g\in H$ of $z_0'$.  In each block $g$ is the scalar $z'_{0,j}$ plus a matrix with
entries in the nilpotent ideal, and the two commute, so $g^{p^e}$ is the scalar
$z_{0,j}$ in each block.  Put $z=g^{p^e}$.
\end{proof}

\begin{lemma}
\label{lem:15.17}
For every class $\lambda$, the projection of $U_{\rm tr}$ to the
$\lambda$-part $\cV_\lambda=\bigoplus_aV_T\chi_{\lambda,m_{\lambda a}}\otimes\OmT$
of $\cV$ is all of $\cV_\lambda$.
\end{lemma}

\begin{proof}
The normalized endpoints $e_{\psi_\lambda}(x_{\lambda a})=\alpha_{\lambda a}^{m_{\lambda a}}$
satisfy \eqref{eq:12.1} for $\psi_\lambda$, since the $x_{\lambda a}$ are linearly
independent over $E_\lambda$ modulo $k\Lambda_{\psi_\lambda}$.  By
Lemma~\ref{lem:12.1} for $\psi_\lambda$, the Kummer cocycle of these endpoints,
restricted to $N_\lambda=\ker\rho_{\psi_\lambda}$, has image containing an open
lattice of $(V_T\psi_\lambda)^{d_\lambda}$.  By \eqref{eq:15.5} the group
$N_\lambda$ acts trivially on every $T_T\chi_{\lambda,m}$, and the cocycles
$c_{\lambda a}$ are the images of the Kummer cocycles under $\Theta_{m_{\lambda a}}$.
So $\{\pr_\lambda c(\gamma):\gamma\in N_\lambda\}$ contains an open subgroup of
$\bigoplus_aT_T\chi_{\lambda,m_{\lambda a}}$, hence an open lattice.

Let $z$ be as in Lemma~\ref{lem:15.16} and $(z,v)\in\widetilde H$ a lift.  For
$\gamma\in G_K$, $z$ commutes with $\rho(\gamma)$, and comparing the products of
$(z,v)$ and $(\rho(\gamma),c(\gamma))$ in the two orders gives
\[
  (z-1)c(\gamma)-(\rho(\gamma)-1)v\in U_{\rm tr}.
\]
For $\gamma\in N_\lambda$ the second term has zero $\lambda$-projection.  Since
$z-1$ is invertible on $\cV_\lambda$, the projection of $U_{\rm tr}$ to
$\cV_\lambda$ contains the image of an open lattice under an invertible linear
map; an open lattice contains a product of infinite sets in suitable linear
coordinates, so this set is Zariski dense in $\cV_\lambda$.  The projection of
the closed subgroup $U_{\rm tr}$ is closed.
\end{proof}

\begin{lemma}
\label{lem:15.18}
A proper Zariski-closed additive subgroup of a finite-dimensional vector space
over an algebraically closed field of characteristic $p$ is contained in the
zero set of a nonzero additive polynomial $\sum_{i,j}a_{ij}X_i^{p^j}$.
\end{lemma}

\begin{proof}
Let $P\ne0$ be of least total degree vanishing on the subgroup $W$.  For
$w\in W$, $P(X+w)-P(X)$ has smaller degree and vanishes on $W$, hence is zero.
The coefficients of the monomials $X^\beta$, $\beta\ne0$, in
$P(X+Y)-P(X)-P(Y)$ are polynomials in $Y$ of degree less than $\deg P$ vanishing
on $W$, hence zero, and the remaining coefficient is zero as well; so $P$ is
additive.  An additive polynomial is a sum of additive polynomials in the
separate variables, and in one variable its exponents are powers of $p$.
\end{proof}

\begin{theorem}
\label{thm:15.19}
$U_{\rm tr}=\cV$.
\end{theorem}

\begin{proof}
If not, by Lemma~\ref{lem:15.18} the space of additive polynomials of degree
at most some $p^J$ vanishing on $U_{\rm tr}$ is nonzero; it is an $H$-submodule of
$\bigoplus_{j\le J}(\cV^\vee)^{[p^j]}$.  Let $\cM$ be a simple submodule.  It is
not supported on the coordinates of a single class $\lambda$, since a nonzero
additive polynomial in the $\lambda$-coordinates alone would vanish on
$\pr_\lambda U_{\rm tr}=\cV_\lambda$ (Lemma~\ref{lem:15.17}).  So $\cM$ has
nonzero projections to two different classes $\lambda\ne\lambda'$, and as $\cM$ is
simple these are isomorphic to $\cM$: the duals of the two $\lambda$-parts, after
Frobenius twists, share a simple constituent.  By Lemma~\ref{lem:15.14} the
simple constituents of $V_T\chi_{\lambda,m}\otimes\OmT$ are the
$V_{\psi_\lambda,\eta}^{[1/m]}$; so after dualizing we obtain an isomorphism
$V_{\psi_\lambda,\eta}^{[p^a]}\cong V_{\psi_{\lambda'},\eta'}^{[p^b]}$ of
representations of an open subgroup of $G_K$, against Lemma~\ref{lem:15.15}.
\end{proof}

\begin{proposition}
\label{prop:15.20}
Let $U$ be the tuple of the matrices $U_\chi$, $\chi\in\cF$, and $J$ the tuple of
the columns $\bG^{\chi_{\lambda,m_{\lambda a}}}_{w_{\lambda a}}$.  Then
$\trdeg_{\Ci(t)}\Ci(t)(U,J)=g_*+R_*$.
\end{proposition}

\begin{proof}
The upper bound is Theorem~\ref{thm:15.9} and the count of the $R_*$ entries of
$J$.  By Lemma~\ref{lem:12.2}, $\gamma U=U\rho(\gamma)$ and
$\gamma J_{\lambda a}=J_{\lambda a}+U_{\chi_{\lambda,m_{\lambda a}}}c_{\lambda a}(\gamma)$.
As in Lemma~\ref{lem:15.8}, the ideal of relations of $(U,J)$ is generated over a
finite separable extension of $K$, so the locus of $(U,J)$, extended to an
algebraic closure of $\Ci((t))$, contains $(Uh,J+Uv)$ for all $(h,v)\in\widetilde
H$, where $Uv$ means the tuple of the $U_{\chi_{\lambda,m_{\lambda a}}}v_{\lambda a}$.
By Theorem~\ref{thm:15.19}, $\dim\widetilde H=\dim H+\dim\cV=g_*+R_*$, and
the map $(h,v)\mapsto(Uh,J+Uv)$ is injective.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:G}}

By Lemma~\ref{lem:15.13}(a) and Theorem~\ref{thm:15.9} applied to $\cF$,
$\trdeg_{\kbar}\cP=g_*$.  Apply \eqref{eq:4.4} with $X_0=X$ to the direct sum
of the systems of Proposition~\ref{prop:13.1} for the pure columns of the
modules of $\cF$, with endpoints $0$, and for the retained columns
$\bG^{\chi_{\lambda,m_{\lambda a}}}_{w_{\lambda a}}$, with endpoints
$\alpha_{\lambda a}$.  By Proposition~\ref{prop:13.1}, applied to each block, the
marking is good, the branch value is the ordinary value, and the matrices give a
regular parameter presentation; by Proposition~\ref{prop:15.20},
$D=g_*+R_*$.  Since the coefficients of the modules are algebraic over $k$, and
by Lemma~\ref{lem:10.3}(e), $\dim X-1$ is the transcendence degree over $k$ of
$k(\cP,\alpha_{\lambda a},\bY_{\chi_{\lambda,m_{\lambda a}}}(w_{\lambda a}))$, and
\eqref{eq:4.4} gives
\begin{equation}\label{eq:15.6}
  \trdeg_kk\bigl(\cP,\alpha_{\lambda a},
  \bY_{\chi_{\lambda,m_{\lambda a}}}(w_{\lambda a})\bigr)\ge g_*+R_* .
\end{equation}
By Lemma~\ref{lem:15.13}(c) this is the bound with quasi-logarithms.  The
packet of the retained argument $(\lambda,a)$ has $n_\lambda m_{\lambda a}$ entries,
the argument $w_{\lambda a}$ and $n_\lambda m_{\lambda a}-1$ quasi-logarithms;
forgetting all the quasi-logarithms, $R_*-d_*$ coordinates in all, and none of the
quasi-periods, gives $\trdeg_kk(\cP,\alpha_{\lambda a},w_{\lambda a})\ge g_*+d_*$,
which is the first bound by Lemma~\ref{lem:15.13}(b).  The case of separable
endomorphism fields and pairwise non-isogenous modules was noted after
Definition~\ref{def:15.11}.

\emph{Sharpness.}  If all $u_{ij}$ are algebraic over $k$, then so are the
$w_{\lambda a}$, and by Lemma~\ref{lem:15.13} the two fields are, up to algebraic
extension, generated over $\cP$ by the $d_*$ numbers $\alpha_{\lambda a}$, and by the
$R_*$ numbers $\alpha_{\lambda a}$ and quasi-logarithms
$F_{\chi_{\lambda,m_{\lambda a}},\ell}(w_{\lambda a})$; so both bounds are equalities.
\qed

The bounds also hold for arbitrary indexed families of arguments
for the same finite list of modules, with dimensions and sums
read as cardinals. In each class extend a basis modulo periods
from each higher level to the next lower level using arguments
of that level. There are only finitely many levels. If $d_*$
is finite, the resulting finite selection realizes both counts
and the finite bounds apply to it. If $d_*$ is infinite then
$R_*=d_*$, since the weights are positive bounded integers.
Each finite sublist of the selected positions is independent
after normalization modulo periods in each class. By the finite
case of Theorem~\ref{thm:G}, its original argument and endpoint
pairs have transcendence degree over $\cP$ at least the length
of the sublist, since $\trdeg_k\cP=g_*$ is finite.
Over $\cP$ take a transcendence basis of the field
generated by all original arguments and endpoints. Each selected
original pair is algebraic over the field generated over $\cP$
by a finite subset of this basis. At most $d$ selected pairs
can use the same subset of size $d$, since any $d+1$ of them
would contradict this finite bound. A finite basis is thus impossible,
and an infinite basis has only its own cardinality of finite
subsets. This gives the desired lower bound also with
quasi-logarithms. For algebraic arguments the upper counts
follow as before, since each individual dependence uses only
finitely many selected arguments and Lemma~\ref{lem:15.13}
applies to that finite list.

\subsection{Modules without extra endomorphisms}
\label{sec:15.8}

The family in Theorem~\ref{thm:H} has size $n\ge1$.  We use two facts from the theory of algebraic groups over an algebraically
closed field $\Omega$ of characteristic $p$.

\begin{fact}
\label{fact:15.21}
Let $S_1,\dots,S_n$ be nonabelian simple groups and $G\subseteq\prod_iS_i$ a
subgroup projecting onto every $S_i$.  If $G\ne\prod_iS_i$, there are $i\ne l$
such that the projection of $G$ to $S_i\times S_l$ is the graph of an isomorphism
$S_i\to S_l$.
\end{fact}

This is a form of Goursat's lemma; we include the proof.

\begin{proof}
For $i\ne l$ let $G_{il}$ be the projection of $G$ to $S_i\times S_l$, and
$N_{il}=\{x\in S_i:(x,1)\in G_{il}\}$.  Since $G_{il}$ projects onto $S_i$,
conjugating $(x,1)$ by elements of $G_{il}$ shows that $N_{il}$ is normal in
$S_i$, so $N_{il}$ is trivial or all of $S_i$.  If $N_{il}$ is trivial for
some pair, then for each $y\in S_l$ there is exactly one $x\in S_i$ with
$(x,y)\in G_{il}$, so $G_{il}$ is the graph of a surjective homomorphism
$S_l\to S_i$; its kernel $N_{li}$ is normal in $S_l$ and not all of $S_l$,
since $S_i$ is nontrivial, so it is trivial, and $G_{il}$ is the graph of an
isomorphism.

So we may assume $N_{il}=S_i$ for all $i\ne l$, which gives
$G_{il}=S_i\times S_l$, and we show by induction on $n$ that
$G=\prod_iS_i$.  For $n\le2$ this is clear.  Let $n\ge3$.  The projections of
$G$ to $\prod_{i<n}S_i$ and to $\prod_{i>1}S_i$ satisfy the same hypotheses,
so they are onto by induction.  Let $x,y\in S_1$.  Choose $g\in G$ with
$g_1=x$ and $g_i=1$ for $1<i<n$, and $h\in G$ with $h_1=y$ and $h_n=1$.  Then
the commutator $ghg^{-1}h^{-1}$ has first component $xyx^{-1}y^{-1}$ and all
other components equal to $1$.  A nonabelian simple group is perfect, so $G$
contains $S_1\times\{1\}\times\dots\times\{1\}$; together with the surjection
of $G$ onto $\prod_{i>1}S_i$ this gives $G=\prod_iS_i$.
\end{proof}

\begin{fact}
\label{fact:15.22}
For $h,h'\ge2$, an isomorphism of abstract groups $\PGL_h(\Omega)\to\PGL_{h'}(\Omega)$
whose graph is Zariski closed exists only for $h=h'$, and is then, up to
conjugation, of the form $g\mapsto g^{[p^e]}$ or $g\mapsto(g^{-\mathsf t})^{[p^e]}$
for some $e\in\mathbb Z$, where $[p^e]$ raises the matrix entries to the power
$p^e$.
\end{fact}

\begin{proof}
Give the closed graph $\Gamma$ its reduced structure in
$\PGL_h\times\PGL_{h'}$.  It is an algebraic subgroup, smooth since
$\Omega$ is perfect.  Each projection $\pi_i$ is bijective on
$\Omega$-points, hence surjective with finite, possibly nonreduced,
kernel.  Thus
\[
 \dim\Gamma=h^2-1=(h')^2-1,
\]
so $h=h'$.  The image of $\Gamma^\circ$ under $\pi_1$ is closed
\cite[Proposition~1.68]{Mil17} and has the full dimension of $\PGL_h$.
It is therefore all of $\PGL_h$.  Injectivity on points gives
$\Gamma=\Gamma^\circ$.  Its connected solvable radical maps trivially
to both semisimple factors, so $\Gamma$ is semisimple.

Choose a maximal torus $S$ of $\Gamma$ and conjugate in the two factors
so that $\pi_i(S)$ lies in the diagonal torus $D$ of $\PGL_h$.
Both projections are now isogenies of split reductive groups with
chosen maximal tori.  By \cite[Definition~23.1 and Proposition~23.5]{Mil17},
the pullbacks $u_i\colon X^*(D)\to X^*(S)$ are injective with finite
cokernel.  Each matches the roots of $\PGL_h$ bijectively with those
of $\Gamma$, pulling a root back to a nonnegative power of $p$ times
the corresponding root.  Consequently
$L=u_1^{-1}u_2$ on $X^*(D)\otimes\mathbb Q$ sends every root to
$p^e$ times a root, with $e\in\mathbb Z$ initially depending on the root.

Identify $X^*(D)$ with the sum-zero lattice in $\mathbb Z^h$.
The roots are the differences $e_s-e_t$ for $s\ne t$, as seen
by conjugating the elementary matrices by diagonal matrices.
For the basis $\beta_i=e_i-e_h$, $i<h$, write
$L\beta_i=c_i(e_{s_i}-e_{t_i})$, $c_i\in p^{\mathbb Z}$.
For $i\ne j$, the difference $L\beta_i-L\beta_j$ is again a multiple
of a root.  The two vectors are independent, so their supports cannot
coincide.  To leave just two nonzero coordinates they must share one
index, with cancellation there.  Thus $c_i=c_j$ and either $s_i=s_j$
or $t_i=t_j$.  If two pairs share their first index, their second
indices differ, so every other pair must share that first index.
The same argument applies with the indices reversed.  The other
indices are distinct and exhaust the remaining $h-1$ positions.
Thus $L$ is $p^e$ times a coordinate permutation, possibly followed by
negation.  For $h=2$ this follows from the single basis vector.

Hence $L=p^e\delta^*$ for an automorphism $\delta$ given by permutation
conjugation, possibly composed with inverse transpose.  Write $e=a-b$
with $a,b\ge0$ and let $F$ denote entrywise $p$-th power on $\PGL_h$.
On characters of $D$ the isogeny $F$ acts by multiplication by $p$.
Thus $F^b\circ\pi_2$ and $F^a\circ\delta\circ\pi_1$ induce the
same map on root data, since $p^bu_2=p^au_1\delta^*$.
By \cite[Proposition~23.7]{Mil17} they differ by an inner automorphism.
On $\Omega$-points $F^b$ is bijective, and its inverse carries
conjugations to conjugations.  Undoing the two initial conjugations
therefore gives the asserted forms.
\end{proof}

For $h=2$ a direct argument is given in Lemma~\ref{lem:22.6} below,
which is not used in this section; for $h=2$ the transpose-inverse is inner.

\begin{proof}[Proof of Theorem~\ref{thm:H}]
Let $\phi_1,\dots,\phi_n$ be pairwise non-isogenous with $\End(\phi_i)=A$, so that
$E_{\phi_i}=k$, $s_i=1$, the normalized classes are the single modules, and
$d_*=\sum_id_{\phi_i}(u_{i\bullet})$.  We show $g_*=1+\sum_i(r_i^2-1)$; the rest
follows from Theorem~\ref{thm:G}.  Let $K\supseteq K_0$ be finitely generated, as
above, and also contain the coefficients of the Carlitz module and the elements
$f_i$ below; replace $K$ by a finite extension so that the closure of $\rho(G_K)$ is
the connected group $H$.

\emph{Upper bound: the determinant characters agree.}  Let
$c_i=(-1)^{r_i-1}\kappa_{i,r_i}^{-q}$ and $f_i\in\kbar^\times$ with
$f_i^{q-1}=c_i$.  As in Remark~\ref{rem:15.3}, $\det U_{\phi_i}/(f_iG_C)$ is a
nonzero element of $\QT$.  By Lemma~\ref{lem:12.2}, for $\gamma\in G_K$,
$\gamma\det U_{\phi_i}=\det U_{\phi_i}\det\rho_i(\gamma)$ and
$\gamma(f_iG_C)=f_iG_C\,\rho_C(\gamma)$, while $\gamma$ fixes the element of $\QT$.
Hence $\det\rho_i(\gamma)=\rho_C(\gamma)$ for every $i$, and $H$ lies in the group
$\{(g_i):\det g_1=\dots=\det g_n\}$, of dimension $1+\sum_i(r_i^2-1)$.

\emph{The determinant has dense image.}  If $\rho_C^b$ were trivial on an open
subgroup for some $b\ne0$, then $G_C^b$ would have its coefficients in a finite
extension $K_1$ of $K$ and satisfy $\sigma(G_C^b)=(t-\theta^q)^bG_C^b$, and
Lemma~\ref{lem:15.5} would give a nonzero $y\in K'(t)$ with
$\sigma y=(t-\theta^q)^by$.  The order of $y$ at the points of the orbit of
$\theta$ would then change by $b$ across one edge of the orbit and be constant
elsewhere, as in Remark~\ref{rem:15.6}, which is impossible.  So the
image of $\rho_C$ has Zariski closure $\Gm$.
(Alternatively, the Carlitz character over $k$ maps onto
$\OT^\times$ by projection of the adelic character
\cite[\S1.4]{Zyw11}.  Its restriction to $G_K$ still has finite-index
image.  Indeed, inside $\Ci$ put $L=K\cap k^{\rm sep}$ and choose a
transcendence basis $\mathbf u$ of $K/k$.  For every finite
subextension $L_0/k$ of $L/k$,
\[
 [L_0:k]=[L_0(\mathbf u):k(\mathbf u)]\le [K:k(\mathbf u)]<\infty,
\]
since adjoining indeterminates preserves degree.  Thus $L/k$ is
finite.  As $k^{\rm sep}\subseteq K^{\rm sep}$, the restriction
of $G_K$ to $k^{\rm sep}$ has compact, hence closed, image in $G_k$
with fixed field $L$.  Its index is therefore $[L:k]$ by Galois
correspondence.  The image under the Carlitz character has at most
this index in $\OT^\times$, so it is infinite and Zariski dense in
$\Gm$.)

\emph{The projective parts are independent.}  For $r_i\ge2$ the
projection of $H$ onto $\PGL_{r_i}$ is surjective by
Corollary~\ref{cor:10.7} and the density argument in the proof of
Theorem~\ref{thm:15.9}.  Suppose the image in
$\prod_{r_i\ge2}\PGL_{r_i}(\OmT)$ is proper.  By
Fact~\ref{fact:15.21} applied to these simple groups, two factors
$i\ne l$ are linked by the graph of an isomorphism from the $i$-th
factor to the $l$-th.  This graph
is closed as the image of the algebraic group $H$ under the two-factor
projection \cite[Proposition~1.68]{Mil17}.  By
Fact~\ref{fact:15.22} we have $r_i=r_l=h$.  Put
$a=\max(e,0)$ and $b=\max(-e,0)$ for the exponent of this isomorphism.
After conjugation, the projectivizations of $\rho_i^{[p^a]}$ and
$\rho_l^{[p^b]}$ agree on $G_K$, with $\rho_l$ replaced by its
contragredient in the inverse-transpose case.
The representation
$\cT(V)=V^{\otimes h}\otimes(\det V)^{-1}$ factors through $\PGL_h$, so we obtain an
isomorphism of representations of $G_K$ over $\OmT$ between
$\cT(V_i)^{[p^a]}$ and $\cT(V_l)^{[p^b]}$ or $\cT(V_l^\vee)^{[p^b]}$, and,
taking $a,b\ge0$ so that the matrices have entries in $\KT$, the intertwiners
form the extension of scalars of a $\KT$-space on which the determinant does
not vanish identically; as $\KT$ is infinite, there is an invertible
intertwiner $D$ over $\KT$.  The matrix
$Z=\cT(U_{\phi_l})^{p^b}D\,(\cT(U_{\phi_i})^{p^a})^{-1}$ (respectively with
$\cT(U_{\phi_l}^{-\mathsf t})$), where powers of matrices are entrywise, is fixed
by $G_K$, has coefficients in $K$, and satisfies
$\sigma Z=\cA_2Z\cA_1^{-1}$ with $\cA_1=\cT(\cA_{\phi_i})^{p^a}$ and
$\cA_2=\cT(\cA_{\phi_l})^{p^b}$ (respectively $\cT(\cA_{\phi_l}^{-\mathsf t})^{p^b}$),
rational and regular at $t=0$.  By Lemma~\ref{lem:15.5},
$Z=\sum_\ell c_\ell Z_\ell$ with rational $Z_\ell$ satisfying the same equation; since
$\det Z\ne0$, the polynomial $\det(\sum_\ell x_\ell Z_\ell)$ is not identically zero,
and as $\QT$ is infinite we find $x_\ell\in\QT$ with $Z_0=\sum_\ell x_\ell Z_\ell$
invertible and $\sigma Z_0=\cA_2Z_0\cA_1^{-1}$.

Compare elementary divisors on the orbit of $\theta$.  The entries of
$\cA_1^{\pm1},\cA_2^{\pm1}$ lie in $\kbar[t,(t-\theta^q)^{-1}]$, so these
matrices are invertible over the local ring at every finite point other than
$\theta^q$.
From $\sigma Z_0=\cA_2Z_0\cA_1^{-1}$, the elementary divisors of $Z_0$
at $P^q$ equal those at $P$ whenever $P\ne\theta$.  Since $Z_0$ is rational, its
elementary divisors vanish at all but finitely many points, and propagating
along the orbit from both ends shows that $Z_0$ is invertible over the local rings
at $\theta$ and at $\theta^q$; so is $\sigma Z_0$ at $\theta^q$.  Hence
$\cA_1$ and $\cA_2$ have the same elementary divisors at $\theta^q$.  The companion
matrix $\cA_{\phi}$ has elementary exponents $(0,\dots,0,1)$ at $\theta^q$, since its
first $r-1$ rows are independent and its determinant has a simple zero there.
Hence $\cT(\cA_\phi)$ has extreme exponents $-1$ and $h-1$, $\cT(\cA_\phi^{-\mathsf t})$
has extreme exponents $1-h$ and $1$, and the entrywise power $p^a$ multiplies all
exponents by $p^a$.  In the first case this forces $a=b$.  In the second it forces
$p^a=(h-1)p^b$ and $p^b=(h-1)p^a$, so $h=2$, where the contragredient is inner.
So after cancelling the common Frobenius power, which is legitimate over the
perfect field $\OmT$, the projective representations of $\rho_i$ and $\rho_l$ are
conjugate: $\rho_l(\gamma)=\omega(\gamma)Q\rho_i(\gamma)Q^{-1}$ with a scalar
character $\omega$.  Taking determinants and using the upper bound step,
$\omega^h=1$, so $\omega$ is trivial on an open subgroup (it is continuous,
since $\omega(\gamma)I=\rho_l(\gamma)Q\rho_i(\gamma)^{-1}Q^{-1}$ with $Q$ over a
finite extension of $\KT$, and it takes values in the finite group of $h$-th
roots of unity), where $\rho_i$ and $\rho_l$
are then isomorphic over $\OmT$.  Lemma~\ref{lem:15.7} gives an isogeny
$\phi_i\to\phi_l$, a contradiction.

\emph{Conclusion.}  The image of $H$ in $\prod_{r_i\ge2}\PGL_{r_i}$ is the full
product.  Lifting elements supported in a single factor, whose components in the
other factors are scalars, and taking commutators shows that $H$ contains
$\prod_{r_i\ge2}\SL_{r_i}$, since the commutators of lifts of elements of
$\PGL_h$ generate $\SL_h$.  Together with the density of the common determinant,
$\dim H\ge\sum_i(r_i^2-1)+1$.
\end{proof}

At most one of the $\phi_i$ in Theorem~\ref{thm:H} has rank one, since every Drinfeld
module of rank one over $\kbar$ is isomorphic to the Carlitz module.  For one
module the theorem is $g_*=r^2$, the case $s=1$ of Proposition~\ref{prop:13.4}.

\part{Quasi-modular values and the Drinfeld modular function}
\section{Anderson generating functions and the modular packet}
\label{sec:16}

In Sections~\ref{sec:16}--\ref{sec:21}, $F=\Fq$, $A=F[\theta]$, $k=F(\theta)$, and $t$ is a variable
independent of all numerical quantities, the \emph{comparison variable}.  We
write $\sigma$ for the automorphism of $\Ci((t))$, of the Tate algebra in
$t$ and of their completions which raises the coefficients of a series in
$t$ to the $q$-th power and fixes $t$; thus $(\sigma f)(x^q)=f(x)^q$
whenever both sides are defined.  The Gauss norm on $\Ci[t]$ is
$\|\sum c_it^i\|=\max|c_i|$; it is multiplicative, and
$\|\sigma f\|=\|f\|^q$.

Let $C_\theta=\theta+\tau$ be the Carlitz module, $\eC$ its exponential and
$\pit$ a generator of its period lattice, and put $\Omega=\Ci\setminus\ki$.
For $z\in\Omega$ let $\phi^{(z)}$ be the Drinfeld module of rank two
attached to the lattice $\pit(A+Az)$, and write, in Gekeler's normalization
\cite{Gek88},
\[
\phi^{(z)}_\theta=\theta+g(z)\tau+\Delta(z)\tau^2,\qquad
h(z)^{q-1}=-\Delta(z),\qquad
E(z)=\sum_{a\in A_+}\frac{a}{\eC(\pit az)},\qquad
u(z)=\frac{1}{\eC(\pit z)},
\]
where $A_+$ is the set of monic polynomials, $h$ is Gekeler's Poincar\'e
series of weight $q+1$ and type one \cite[Section~9]{Gek88}, and $E$ is
Gekeler's false Eisenstein series \cite[Section~8]{Gek88}.  Put
$j=g^{q+1}/\Delta$.

\subsection{Rigid analysis}
\label{sec:16.1}
We use Weierstrass preparation over a complete non-archimedean
field \cite[Section~2.2, Corollary~9]{Bos14}.  A nonzero restricted
series in one variable factors as a unit times a monic polynomial,
whose degree is the largest index at which the coefficient norm
is maximal.  On a closed disc whose centre and rescaling factor
belong to a finite extension of the complete coefficient field,
a nonzero convergent series over that field has finitely many
zeros, all algebraic over it.  Indeed, translate and rescale over
the extension and apply preparation there.  Over $\Ci$ the degree
counts the zeros with multiplicity, since the polynomial has
Gauss norm one.  At a simple zero in the last variable, translate
to the origin and shrink that variable's disc until its linear
term strictly dominates higher terms at the central parameter.
Then shrink the parameter polydisc so the linear coefficient
remains a unit of constant norm and the constant and higher
terms are strictly smaller in the rescaled Gauss norm.
This is possible by convergence on the original polydisc.
Preparation of order one gives the unique nearby zero as an
analytic function of the parameters.

For the identity theorem we use the nested connected affinoids
\[
 \Omega_n=\{x\in\Ci:|x|\le q^n,\quad
               |x-a|\ge q^{-n}\ \text{for every }a\in\ki\},
 \qquad n\ge1 .
\]
Only finitely many distinct open discs are removed from the
closed disc, by compactness of $\{a\in\ki:|a|\le q^n\}$.
Thus these are connected affinoids in the rigid sense
\cite[Section~2.1, p.~14]{FvdP04}.
They exhaust $\Omega$
since $\ki$ is closed.  By \cite[Theorem~2.2.9(1)]{FvdP04}
a nonzero analytic function on any one of them has only
finitely many zeros there.  Consequently an analytic function
on $\Omega$ vanishing on a disc of positive radius vanishes
identically.  Indeed, a smaller closed disc lies in some
$\Omega_n$, so the function vanishes on every $\Omega_m$
with $m\ge n$.  The same argument with the infinite subset
$\Omega_n$ shows that a function nonzero on $\Omega$ has
only finitely many zeros on each $\Omega_n$.

In this paper a function $f\colon\Omega\to\Ci$ is called \emph{analytic} if for
every $n$ its restriction to $\Omega_n$ lies in $O(\Omega_n)$, the
completion of the algebra of rational functions without poles in
$\Omega_n$ for the supremum norm on $\Omega_n$ (denoted $A_F$ for
$F=\Omega_n$ in \cite[Chapter~8, p.~32]{Ked04}).  If such an $f$ has no
zero on $\Omega$, then $1/f$ is analytic.  Indeed, by
\cite[Theorem~8.1(b)]{Ked04} every maximal ideal of $O(\Omega_n)$ is the
kernel of evaluation at a point of $\Omega_n$, so the restriction of $f$
to $\Omega_n$ lies in no maximal ideal and is a unit; as evaluation at a
point is a ring homomorphism, its inverse is $1/f$ on $\Omega_n$ (see
also \cite[Theorem~2.2.9(2)]{FvdP04}).  The functions
$b$, $G$, $\Delta$ and $H$ of Section~\ref{sec:16}, and
Gekeler's $E$ and $h$, are analytic on $\Omega$.  Indeed, $b(z)=\eC(\pit z)$ is a power
series in $z$ that converges on $\Ci$, hence a uniform limit of
polynomials on $|z|\le q^n$.  For $z\in\Omega_n$ and
$(a,b_0)\in A^2\setminus\{(0,0)\}$ we have
$|a+b_0z|\ge q^{-2n}\max(|a|,|b_0|)$: this is clear if $b_0=0$; if $b_0\ne0$, then
$|a+b_0z|=|b_0|\,|z+a/b_0|\ge q^{-n}|b_0|$ as $a/b_0\in\ki$, and
$|a|\le\max(|a+b_0z|,q^n|b_0|)\le q^{2n}|a+b_0z|$.  Hence the series
$S_i=\sum_{0\ne\lambda\in\Lambda_z}\lambda^{1-q^i}$ ($i=1,2$) of the proof
of Corollary~\ref{cor:17.2}, whose terms
$\pit^{1-q^i}(a+b_0z)^{1-q^i}$ are rational functions of $z$ with poles
in $k$, converge uniformly on $\Omega_n$, and by the same bound so do the
series of their termwise derivatives for $\pit^{-1}d/dz$, with terms
$b_0\pit^{-q^i}(a+b_0z)^{-q^i}$.  A closed disc $\{z_c+sU:|U|\le1\}$ in
$\Omega$ lies in some $\Omega_m$, and on it uniform convergence is
convergence in the Gauss norm in $U$, since the supremum norm on the
disc is the spectral norm of $\Ci\langle U\rangle$
\cite[Chapter~8, p.~32, and Theorem~8.1(c)]{Ked04}, which is the Gauss
norm \cite[Chapter~5, p.~24]{Ked04}.  As $d/dU$ does not increase the
Gauss norm, the second series is the derivative of the first.  Write $'$ for $\pit^{-1}d/dz$, the derivative used in the proof of
Proposition~\ref{prop:16.3}.  By the proof of
Corollary~\ref{cor:17.2}, $G=(\theta^q-\theta)S_1$ and
$\Delta=(\theta^{q^2}-\theta)S_2+G^qS_1$, so $G$, $\Delta$,
$G'=(\theta^q-\theta)S_1'$ and
$\Delta'=(\theta^{q^2}-\theta)S_2'+G^qS_1'$ are analytic.  As $\Delta$ has
no zero on $\Omega$, the functions $E=\Delta'/\Delta$ (by
\eqref{eq:16.9}) and $H=GE-G'$ (by the proof of Proposition~\ref{prop:16.3}, which
establishes this identity before, and independently of, the constancy of
$H/h$) are analytic, and so is $h=G'-GE$
\cite[(8.5) and Theorem~9.1]{Gek88}.

\subsection{Scales}
\label{sec:16.2}
In Sections~\ref{sec:20}--\ref{sec:21} we fix a nonprincipal
ultrafilter $\cU$ on the positive integers; statements about sequences
indexed by $n$ are meant on a set in $\cU$.  A sequence of nonnegative
integers is \emph{moderate} if it is at most $q^{Cn}$ for some fixed $C$.  A
sequence $x_n$ in a normed field is \emph{of bounded size} if
$\log^+|x_n|\le q^{Cn}$ for some fixed $C$, and \emph{negligible} if
$|x_n|\le\exp(-q^{Cn})$ for every fixed $C>0$.  Sums and products of
bounded size are of bounded size; a negligible sequence times one of bounded
size is negligible; a root of moderate order of a negligible sequence is
negligible; a nonzero sequence of bounded size that is not negligible has
reciprocal of bounded size.  For the last assertion we use that $\cU$ is an
ultrafilter: for each fixed $C>0$, exactly one of the set of $n$ with
$|x_n|\le\exp(-q^{Cn})$ and its complement lies in $\cU$.  So a sequence
that is not negligible satisfies $|x_n|>\exp(-q^{Cn})$ on a set in $\cU$
for some fixed $C>0$, and there $\log^+|x_n^{-1}|<q^{Cn}/\ln q\le
q^{(C+1)n}$; the reciprocal has bounded size.  The same dichotomy is used
whenever a sequence is said to be negligible or not.

\subsection{Lattices}
A rank-two $A$-lattice is a discrete $A$-submodule $\Lambda\subset\Ci$
free of rank two.  Its exponential
$e_\Lambda(X)=X\prod_{0\ne\lambda\in\Lambda}(1-X/\lambda)
=\sum_{i\ge0}\alpha_iX^{q^i}$, $\alpha_0=1$, is entire, $\Fq$-linear and
surjective, with zero set $\Lambda$, and there is a unique Drinfeld module
\[
\phi^\Lambda_\theta=\theta+G\tau+\Delta\tau^2,\qquad\Delta\ne0,
\qquad\text{with}\qquad e_\Lambda(\theta X)=\phi^\Lambda_\theta(e_\Lambda(X))
\]
\cite{Dri74}, \cite[(2.1)--(2.6)]{Gek88}.
Indeed the finite-ball condition on lattices there holds here.
The $\ki$-span of $\Lambda$ is finite-dimensional over the locally
compact field $\ki$, so its closed bounded balls are compact.
Distinct lattice points are uniformly separated by discreteness
at zero, whence only finitely many lie in any such ball.
The product is normalized by $e_\Lambda'(0)=1$.
Comparing coefficients gives
\begin{equation}\label{eq:16.1}
(\theta^{q^i}-\theta)\alpha_i=G\alpha_{i-1}^q+\Delta\alpha_{i-2}^{q^2}
\qquad(i\ge1),
\end{equation}
with $\alpha_{-1}=0$.  Thus each $\alpha_i$ is a polynomial in $G$, $\Delta$
with coefficients in $k$.  For $c\in\Ci^\times$ one has
$e_{c\Lambda}(cX)=ce_\Lambda(X)$, so the coefficients of $\phi^{c\Lambda}$
are $c^{1-q}G$ and $c^{1-q^2}\Delta$.  The Carlitz module $C_\theta=\theta+\tau$ has exponential
$\eC=e_{\pit A}$ with period lattice $\pit A$
\cite[(4.1)]{Gek88}.  If $|x|,|y|<|\pit|$, then
$|x-y|<|\pit|\le|\pit a|$ for every $0\ne a\in A$.
Thus every factor $1-(x-y)/(\pit a)$ has absolute value one.
By the product formula for the exponential and additivity,
\[
 |\eC(x)-\eC(y)|=|\eC(x-y)|=|x-y|.
\]

Put
\[
F_\Lambda(X)=\sum_{i\ge0}\frac{\alpha_i^q\,X^{q^{i+1}}}{\theta^{q^{i+1}}-\theta}.
\]
Then $F_\Lambda$ is entire, $\Fq$-linear, without linear term, and
\begin{equation}\label{eq:16.2}
F_\Lambda(\theta X)-\theta F_\Lambda(X)=e_\Lambda(X)^q ,
\end{equation}
since the coefficient of $X^{q^{i+1}}$ on the left is
$\alpha_i^q(\theta^{q^{i+1}}-\theta)/(\theta^{q^{i+1}}-\theta)=\alpha_i^q$,
the coefficient of $X^{q^{i+1}}$ in $e_\Lambda(X)^q$, and neither side has
a linear term.  In particular $F_\Lambda$ is
$A$-linear on $\Lambda$, and $F_{c\Lambda}(cX)=c^qF_\Lambda(X)$.  The value
$\eta=F_\Lambda(w)$ at a period $w$ is its \emph{quasi-period}.

\subsection{Anderson generating functions}
For $w\in\Ci$ put
\begin{equation}\label{eq:16.3}
s_w(t)=\sum_{n\ge0}e_\Lambda\Bigl(\frac{w}{\theta^{n+1}}\Bigr)t^n
=\sum_{i\ge0}\frac{\alpha_iw^{q^i}}{\theta^{q^i}-t}.
\end{equation}
The first series converges for $|t|<q$, because $e_\Lambda$ is an isometry
near $0$; the second equality follows by expanding $1/(\theta^{q^i}-t)$ as a
geometric series, and the second expression is the meromorphic continuation
of $s_w$ to $\Ci$, with at most simple poles at the points $\theta^{q^i}$.

\begin{lemma}\label{lem:16.1}
\textup{(a)} $s_{\theta w}=e_\Lambda(w)+t\,s_w$; hence $s_{a(\theta)w}=
a(t)s_w$ for $w\in\Lambda$ and $a\in A$.
\textup{(b)} $G\,\sigma s_w+\Delta\,\sigma^2s_w=(t-\theta)s_w+e_\Lambda(w)$.
\end{lemma}

\begin{proof}
(a) By the first expression in \eqref{eq:16.3},
$s_{\theta w}=\sum_{n\ge0}e_\Lambda(w/\theta^{n})t^n
=e_\Lambda(w)+t\,s_w$.  For $w\in\Lambda$ all $\theta^jw$ lie in
$\Lambda$, so $s_{\theta^{j+1}w}=t\,s_{\theta^jw}$ and
$s_{\theta^jw}=t^js_w$; as $w\mapsto s_w$ is $\Fq$-linear,
$s_{a(\theta)w}=a(t)s_w$.  For (b),
apply $\phi^\Lambda_\theta$ to the coefficients:
$\phi_\theta(e_\Lambda(w/\theta^{n+1}))=e_\Lambda(w/\theta^n)$, so
$\theta s_w+G\sigma s_w+\Delta\sigma^2s_w=\sum_{n\ge0}e_\Lambda(w/\theta^n)
t^n=e_\Lambda(w)+ts_w$.
\end{proof}

Let $w_1,w_2$ be an $A$-basis of $\Lambda$ and put
\[
S=\begin{pmatrix}s_{w_1}&s_{w_2}\\ \sigma s_{w_1}&\sigma s_{w_2}\end{pmatrix},
\qquad Y=\begin{pmatrix}t-\theta&0\\0&1\end{pmatrix}S .
\]
By Lemma~\ref{lem:16.1}(b) with $e_\Lambda(w_i)=0$,
\begin{equation}\label{eq:16.4}
\sigma S=\begin{pmatrix}0&1\\ (t-\theta)/\Delta&-G/\Delta\end{pmatrix}S,
\qquad
\sigma Y=A_2Y,\qquad
A_2=\begin{pmatrix}0&t-\theta^q\\ 1/\Delta&-G/\Delta\end{pmatrix}.
\end{equation}
The first row of $Y$ is
$-w_i+\sum_{i'\ge1}(t-\theta)\alpha_{i'}w_i^{q^{i'}}/(\theta^{q^{i'}}-t)$ and
the second row has poles only at the points $\theta^{q^{i+1}}$, $i\ge0$.
Hence $Y$ is analytic on $|t|<q^q$, in particular on the closed disc
$|t|\le q$, and
\begin{equation}\label{eq:16.5}
M:=Y(\theta)=\begin{pmatrix}-w_1&-w_2\\ \eta_1&\eta_2\end{pmatrix},
\qquad \eta_i=F_\Lambda(w_i).
\end{equation}
For the Carlitz module and $\ell\in\Ci$ write $s_{C,\ell}$ for the series
\eqref{eq:16.3} of $\eC$ and put $b=\eC(\ell)$,
$V=(t-\theta)s_{C,\ell}$ and $V_0=(t-\theta)s_{C,\pit}$.  Lemma~\ref{lem:16.1}
for $C$ gives $\sigma s_{C,\ell}=(t-\theta)s_{C,\ell}+b$, hence
\begin{equation}\label{eq:16.6}
\sigma V=(t-\theta^q)(V+b),\qquad \sigma V_0=(t-\theta^q)V_0,\qquad
V(\theta)=-\ell,\qquad V_0(\theta)=-\pit .
\end{equation}

\subsection{The determinant}

\begin{proposition}\label{prop:16.2}
There is a unique $H\in\Ci$ with $H^{q-1}=-\Delta$ and
$H\det S=s_{C,\pit}$.  In particular $H\det Y=V_0$ and $H\det M=-\pit$.
\end{proposition}

\begin{proof}
By \eqref{eq:16.4}, $\sigma(\det S)=-((t-\theta)/\Delta)\det S$.  Let
$H_0^{q-1}=-\Delta$.  Since $\sigma s_{C,\pit}=(t-\theta)s_{C,\pit}$, the
quotient $f_0=H_0\det S/s_{C,\pit}$ satisfies $\sigma f_0=f_0$.  The
coefficients of $s_{C,\pit}$ are $\eC(\pit/\theta^{n+1})$, of absolute value
$|\pit|q^{-n-1}$, so the constant coefficient strictly dominates and
$s_{C,\pit}$ is a unit of the Tate algebra $\Ci\langle t\rangle$; the entries
of $S$ lie in that algebra.  Hence $f_0\in\Ci\langle t\rangle$, and
$\sigma f_0=f_0$ forces its coefficients into $F$; being null sequences,
they are eventually zero, so $f_0\in F[t]$.

We show that $\det S$ has no zero in $\Fb$.  Let $a\in\Fb$ have degree $d$
over $F$, with minimal polynomial $\mu$, and suppose $S(a)u=0$ with $u\ne0$.
Evaluating \eqref{eq:16.4} at $a^q$ and using $(\sigma S)(a^q)=S(a)^{[q]}$
gives $S(a)^{[q]}=\Phi(a^q)S(a^q)$ with $\Phi(a^q)$ invertible, so
$u^{[q]}\in\ker S(a^q)$.  Going around the orbit, $u^{[q^d]}\in\ker S(a)$;
normalizing a coordinate of $u$ to $1$ (or taking $u=(1,0)$ if $S(a)=0$), $u\in\mathbb{F}_{q^d}^2$.  Write
$u=(c_1(a),c_2(a))$ with $c_i\in F[t]$ of degree $<d$, not both zero.  Then
$S(a^{q^j})(c_1(a^{q^j}),c_2(a^{q^j}))^{\mathsf T}=0$ for $0\le j<d$.  Put
$v_0=c_1(\theta)w_1+c_2(\theta)w_2\in\Lambda$; by Lemma~\ref{lem:16.1}(a)
the first row gives $s_{v_0}(a^{q^j})=0$ for all $j$, so $s_{v_0}$ vanishes
at the $d$ distinct roots of $\mu$.  Iterating Lemma~\ref{lem:16.1}(a), for
every $x\in\Ci$ the series $s_{\mu(\theta)x}-\mu(t)s_x$ is a polynomial of
degree at most $d-1$ in $t$ with coefficient $e_\Lambda(x)$ at $t^{d-1}$.
Taking $x=v_0/\mu(\theta)$, this polynomial vanishes at $d$ points, so
$e_\Lambda(x)=0$ and $x\in\Lambda$, i.e.\ $c_i(\theta)\in\mu(\theta)A$ for
$i=1,2$.  This contradicts $\deg c_i<d$.

Hence $f_0$ has no zero in $\Fb$ and is a nonzero constant of $F$.  Put
$H=H_0/f_0$; then $H^{q-1}=-\Delta$ and $H\det S=s_{C,\pit}$.  Uniqueness
is clear.  Multiplying by $t-\theta$ and evaluating at $\theta$ gives the
other two identities.
\end{proof}

\subsection{The dictionary}
For $z\in\Omega$ let $\Lambda_z=\pit(A+Az)$, with basis $w_1=\pit$,
$w_2=\pit z$, and let $G=g(z)$, $\Delta=\Delta(z)$.  Write $H(z)$ for the
element of Proposition~\ref{prop:16.2} for this basis and put
$b(z)=\eC(\pit z)=u(z)^{-1}$.  By Proposition~\ref{prop:16.2},
\begin{equation}\label{eq:16.7}
H\det M=M_{11},\qquad \eta_2-z\eta_1=\frac1H .
\end{equation}

\begin{proposition}\label{prop:16.3}
For $z\in\Omega$,
\[
E(z)=-\frac{H(z)\eta_1}{\pit},\qquad
M=\begin{pmatrix}-\pit&-\pit z\\ -\pit E/H&-\pit zE/H+1/H\end{pmatrix}.
\]
Consequently, for
$\xi=(\theta,G,H,b,M_{11},M_{12},M_{21},M_{22})$ we have
$k(\xi)=k(\pit,z,b,G,H,E)$.  Moreover $H/h$ is a constant of $F^\times$ on
$\Omega$, and $H$ is analytic on $\Omega$.
\end{proposition}

\begin{proof}
Write $\varsigma=\pit z$ and regard $G$, $\Delta$ and $e_\Lambda$ as
functions of $\varsigma$ with $\pit$ fixed; denote $\partial/\partial
\varsigma$ by a prime.  Grouping the product for $e_\Lambda$ by the cosets
$a\varsigma+\pit A$ and using the product for $\eC$ and its additivity,
\begin{equation}\label{eq:16.8}
e_\Lambda(X)=\eC(X)\prod_{0\ne a\in A}\Bigl(1-\frac{\eC(X)}{\eC(a\varsigma)}
\Bigr).
\end{equation}
For $z$ in a disc of $\Omega$ the distance from $az$ to $A$ is at least a
fixed multiple of $|a|$, so $|\eC(a\varsigma)|$ grows faster than any power
of $|a|$, and the products here and below converge locally uniformly and may
be differentiated term by term.  The leading coefficient of
$\phi_\theta(X)=\theta X\prod_{0\ne\omega\in\phi[\theta]}(1-X/\omega)$ is
$\Delta=\theta\prod_{(i,j)\ne(0,0)}(-1/e_\Lambda(\lambda_{ij}))$ with
$\lambda_{ij}=(i\pit+j\varsigma)/\theta$, $i,j\in F$.  Since
$e_\Lambda'(X)=1$ for the derivative in $X$, the logarithmic derivative of
$e_\Lambda(\lambda_{ij})$ with respect to $\varsigma$ is, by
\eqref{eq:16.8} and the additivity of $\eC$,
\[
\frac{j/\theta}{\eC(\lambda_{ij})}+\sum_{a\ne0}\Bigl(
\frac{a-j/\theta}{\eC(a\varsigma-\lambda_{ij})}-\frac{a}{\eC(a\varsigma)}
\Bigr)
=\sum_{a\in A}\frac{a-j/\theta}{\eC(a\varsigma-\lambda_{ij})}
-\sum_{a\ne0}\frac{a}{\eC(a\varsigma)} .
\]
Sum over $(i,j)\ne(0,0)$.  The last terms contribute
$-(q^2-1)\sum_{a\ne0}a/\eC(a\varsigma)=\sum_{a\ne0}a/\eC(a\varsigma)$.  In
the first terms put $c=a\theta-j$, which runs over $A$ exactly once as
$(a,j)$ runs over $A\times F$, so that the term is
$(c/\theta)/\eC((c\varsigma-i\pit)/\theta)$; the pairs with $c=0$ have
numerator $0$, and the excluded pair $(i,j)=(0,0)$ corresponds to $i=0$,
$c\in\theta A$, whose terms sum to $\sum_{a\ne0}a/\eC(a\varsigma)$.  Hence
the total is
\[
\sum_{c\ne0}\frac c\theta\sum_{i\in F}\frac{1}{\eC((c\varsigma+i\pit)/\theta)}
=\sum_{c\ne0}\frac{c}{\eC(c\varsigma)}=-E(z).
\]
Here the inner sum is $\theta/\eC(c\varsigma)$, the sum of the reciprocals
of the roots of $X^q+\theta X-\eC(c\varsigma)$, and the last equality
groups $c=\epsilon a$, $\epsilon\in F^\times$, $a$ monic, and uses $q-1=-1$
in $F$.  Taking the logarithmic derivative of the product for $\Delta$ we
obtain
\begin{equation}\label{eq:16.9}
\Delta'/\Delta=E(z).
\end{equation}
Now put $D_\Lambda(X)=\partial e_\Lambda(X)/\partial\varsigma$ at fixed
$X$.  Differentiating $e_\Lambda(\theta X)=\theta e_\Lambda(X)+Ge_\Lambda(X)^q
+\Delta e_\Lambda(X)^{q^2}$ and using that $q$-th powers have zero
derivative,
$D_\Lambda(\theta X)-\theta D_\Lambda(X)=G'e_\Lambda(X)^q+\Delta'
e_\Lambda(X)^{q^2}$.  The series
$R(X)=(G'-GE)F_\Lambda(X)+E(e_\Lambda(X)-X)$ satisfies the same equation,
by \eqref{eq:16.2}, \eqref{eq:16.9} and the functional equation of
$e_\Lambda$.  Both $D_\Lambda$ and $R$ are $\Fq$-linear series without
linear term, and such a series $U$ with $U(\theta X)=\theta U(X)$ is zero,
because its coefficient at $X^{q^i}$ is multiplied by
$\theta^{q^i}-\theta\ne0$.  So $D_\Lambda=R$.  Differentiating
$e_\Lambda(\pit)=0$ and $e_\Lambda(\varsigma)=0$ gives
\[
(G'-GE)\eta_1=E\pit,\qquad (G'-GE)\eta_2=E\varsigma-1 .
\]
Subtracting $z$ times the first identity from the second and using
\eqref{eq:16.7} gives $G'-GE=-H$, hence $E=-H\eta_1/\pit$, and then
$\eta_2=z\eta_1+1/H$ gives the matrix $M$.

From the matrix, $z=M_{12}/M_{11}$, $\pit=-M_{11}$ and $E=HM_{21}/M_{11}$
lie in $k(\xi)$, and conversely the entries of $M$ are polynomials in
$\pit,z,E,1/H$; this proves $k(\xi)=k(\pit,z,b,G,H,E)$.  Evaluating
$H\det S=s_{C,\pit}$ at $t=0$ gives
$H(z)=\eC(\pit/\theta)/(e_\Lambda(w_1/\theta)e_\Lambda(w_2/\theta)^q
-e_\Lambda(w_2/\theta)e_\Lambda(w_1/\theta)^q)$, an analytic function of
$z$ on $\Omega$ (the denominator is $\det S(0)\ne0$).
In the sense of Section~\ref{sec:16.1}, $H=GE-G'$ is analytic on $\Omega$ by
the last paragraph of Section~\ref{sec:16.1}, which uses only \eqref{eq:16.9} and the
identity $G'-GE=-H$ proved above.  Finally
$(H/h)^{q-1}=1$ because $h^{q-1}=-\Delta$ \cite[Section~9]{Gek88}, so the analytic function $H/h$ takes values in $F^\times$.
On each $\Omega_n$ some value is taken infinitely often,
hence identically by Section~\ref{sec:16.1} applied to the
difference from that value.  Nestedness gives the same constant
on all of $\Omega$.
\end{proof}

\section{Functional independence and local discreteness}
\label{sec:17}

For $\gamma=\begin{pmatrix}a&b_0\\c&d_0\end{pmatrix}\in\GL_2(A)$ put
$J_\gamma=cz+d_0$.  Since $\Lambda_{\gamma z}=J_\gamma^{-1}\Lambda_z$ and the
basis $(\pit,\pit\gamma z)$ of $\Lambda_{\gamma z}$ is $J_\gamma^{-1}$ times
the basis $(d_0w_1+cw_2,\ b_0w_1+aw_2)$ of $\Lambda_z$, whose change of
basis matrix has determinant $\det\gamma$, the scaling rules of
Section~\ref{sec:16}, Lemma~\ref{lem:16.1}(a) and Proposition~\ref{prop:16.3}
give
\begin{equation}\label{eq:17.1}
G(\gamma z)=J_\gamma^{q-1}G(z),\quad
H(\gamma z)=\frac{J_\gamma^{q+1}}{\det\gamma}H(z),\quad
E(\gamma z)=\frac{J_\gamma^2E(z)-cJ_\gamma/\pit}{\det\gamma}.
\end{equation}
In detail, put $c_1=J_\gamma^{-1}$ and $(w_1',w_2')=(d_0w_1+cw_2,\,
b_0w_1+aw_2)$, so that $\Lambda_{\gamma z}=c_1\Lambda_z$ with basis
$(c_1w_1',c_1w_2')=(\pit,\pit\gamma z)$.  From
$e_{c_1\Lambda}(c_1X)=c_1e_\Lambda(X)$ we get $G(\gamma z)=c_1^{1-q}G(z)$
and $s^{c_1\Lambda}_{c_1w}=c_1s^{\Lambda}_w$, hence
$\sigma s^{c_1\Lambda}_{c_1w}=c_1^q\sigma s^\Lambda_w$.  By
Lemma~\ref{lem:16.1}(a), $(s_{w_1'},s_{w_2'})=(s_{w_1},s_{w_2})\Gamma(t)$
with $\Gamma=\begin{pmatrix}d_0&b_0\\ c&a\end{pmatrix}$, and $\sigma$
fixes $\Gamma(t)$; so the matrix $S$ of $\Lambda_{\gamma z}$ is
$\diag(c_1,c_1^q)\,S_z\,\Gamma(t)$ and, as $\det\Gamma=\det\gamma\in
\Fq^\times$, $\det S=c_1^{q+1}\det\gamma\,\det S_z$.
Proposition~\ref{prop:16.2} for both bases gives
$H(\gamma z)=J_\gamma^{q+1}H(z)/\det\gamma$.  Next,
$F_{c_1\Lambda}(c_1X)=c_1^qF_\Lambda(X)$ and the $A$-linearity of
$F_\Lambda$ on $\Lambda_z$ give
$\eta_1(\gamma z)=J_\gamma^{-q}(d_0\eta_1+c\eta_2)$, and by
\eqref{eq:16.7} and Proposition~\ref{prop:16.3},
$d_0\eta_1+c\eta_2=J_\gamma\eta_1+c/H=(c-J_\gamma\pit E)/H$.  Hence
$E(\gamma z)=-H(\gamma z)\eta_1(\gamma z)/\pit
=(J_\gamma^2E(z)-cJ_\gamma/\pit)/\det\gamma$.

For the translation argument that adjoins $z$ to $E,g,h$, see
Binyamini, Novikov and Saettone \cite[Lemma~3.7]{BNS26a}.

\begin{lemma}\label{lem:17.1}
The five functions $z$, $b(z)=\eC(\pit z)$, $G(z)$, $H(z)$, $E(z)$ are
algebraically independent over $\Ci$ as analytic functions on $\Omega$.
\end{lemma}

\begin{proof}
\emph{The functions $G$, $H$, $E$.}  Suppose $P(G,H,E)=0$ identically, with
$P\in\Ci[X_1,X_2,X_3]$.  Fix $z$ and apply \eqref{eq:17.1} to
$\gamma\in\SL_2(A)$.  The pairs $(c,1+cx)$ with $0\ne c\in A$ and $x\in A$
are bottom rows of elements of $\SL_2(A)$, and they are Zariski dense in
the plane: a polynomial vanishing on them vanishes, for each such $c$, at
infinitely many values of the second variable.  As $(c,J)=(c,cz+d_0)$ is
an affine change of variables, $P(J^{q-1}G,J^{q+1}H,J^2E-cJ/\pit)=0$ for
independent variables $c,J$; for $J\ne0$ the third argument takes every
value, so $P(J^{q-1}G(z),J^{q+1}H(z),X_3)=0$ for all $J$ and $X_3$.  Hence
every weighted homogeneous component $p_w(X_1,X_2)$, for the weights
$q-1$ and $q+1$, of every coefficient of $P$ in $X_3$ satisfies
$p_w(G(z),H(z))=0$ for all $z$.  If $p_w\ne0$, then away from the zeros of
$G$ the ratio $G^{q+1}/H^{q-1}=-j$ takes only finitely many values.  But
two rank-two modules $\theta+g_1\tau+\Delta_1\tau^2$ and
$\theta+g_2\tau+\Delta_2\tau^2$ over $\Ci$ are isomorphic as soon as they have
the same $j$: they are isomorphic exactly when $g_2=\lambda^{q-1}g_1$ and
$\Delta_2=\lambda^{q^2-1}\Delta_1$ for some $\lambda\in\Ci^\times$
\cite[Section~7.2]{Poo21}, and such a $\lambda$ exists, with
$\lambda^{q-1}=g_2/g_1$, whence
$\lambda^{q^2-1}=(g_2/g_1)^{q+1}=\Delta_2/\Delta_1$, if $g_1\ne0$ (then
$g_2\ne0$, as the common value of $j$ is nonzero), and with
$\lambda^{q^2-1}=\Delta_2/\Delta_1$ if $g_1=g_2=0$.  As isomorphism classes of
rank-two modules over $\Ci$ correspond to homothety classes of rank-two
lattices \cite[Theorem~3.11 and the remark following it]{Poo21}, the lattices
$A+Az$ with a given $j(z)$ are homothetic and form one $\GL_2(A)$-orbit, a
countable set; and $G(z)=0$ exactly when $j(z)=0$.  Since $\Omega$ is
uncountable, $p_w=0$, and $P=0$.

\emph{Adding $z$.}  If $P(z,G,H,E)=0$ identically, the translations
$z\mapsto z+a$, $a\in A$, fix $G$, $H$, $E$ by \eqref{eq:17.1}, so
$P(X,G(z),H(z),E(z))$ has the infinitely many roots $z+a$ in $X$, and each
coefficient vanishes identically; by the previous step $P=0$.

\emph{Adding $b$.}  Suppose $\sum_\nu p_\nu(z,G,H,E)\,b^\nu=0$ identically
with not all $p_\nu$ zero.  Choose $z_0\in\Omega$ at which some
$p_\nu(z_0,G(z_0),H(z_0),E(z_0))\ne0$.  For
$\gamma_a=\begin{pmatrix}1&0\\a&1\end{pmatrix}$ put $X_a=\gamma_az_0$; then
$J=z_0/X_a$ and $a=1/X_a-1/z_0$, so by \eqref{eq:17.1} the values of
$z,G,H,E$ at $X_a$ are rational functions of $X_a$.  Clearing denominators
gives $R\in\Ci[X,Y]$ with $R(X_a,\eC(\pit X_a))=0$ for all $a\in A$, and
$R\ne0$ because its specialization at $X=z_0$ (that is, $a=0$) is
nonzero.  The points $X_a$ are distinct and tend to $0$, and
$X\mapsto R(X,\eC(\pit X))$ is entire, so it vanishes identically.  Write
$R=Y^\mu R_1$ with $R_1(X,0)\ne0$.  Then $R_1(X,\eC(\pit X))=0$
identically, and evaluating at $X\in A$, where $\eC(\pit X)=0$, gives
$R_1(X,0)=0$ for infinitely many $X$, a contradiction.
\end{proof}

\begin{corollary}\label{cor:17.2}
Let $z\in\Omega$ and suppose $d:=\trdeg_FF(\xi)\le5$.  Then $z$ is
algebraic over $\ki$; there is a finite extension $K_0/\ki$ containing the
coordinates of $\xi$ and all coefficients of the series $Y$ and $V$ (with
$\ell=\pit z$); and there is a nonzero $P\in F[T,Z,B,X_1,X_2,X_3]$ with
\begin{equation}\label{eq:17.2}
P\bigl(\theta,z,b(z),G(z),H(z),E(z)\bigr)=0
\end{equation}
such that $z$ is an isolated zero in $\Omega$ of the analytic function
$z'\mapsto P(\theta,z',b(z'),G(z'),H(z'),E(z'))$.
\end{corollary}

\begin{proof}
By Proposition~\ref{prop:16.3} the six numbers $\theta,z,b,G,H,E$ lie in
$F(\xi)$, so there is a nonzero $P$ over $F$ with \eqref{eq:17.2}.
As $\theta$ is transcendental over $F$, $P(\theta,\cdot)$ is a nonzero
polynomial over $\Ci$, and by Lemma~\ref{lem:17.1} the analytic function
$f(z')=P(\theta,z',b(z'),G(z'),H(z'),E(z'))$ is not identically zero on
$\Omega$, hence not on any disc in $\Omega$ by the identity theorem.
The Carlitz functional equation gives the coefficients of $\eC$ in
$k$ by successive comparison.  Thus $\pit$ is algebraic over $\ki$ by
Weierstrass preparation applied to $\eC$ on a closed disc about zero
of radius in $|\ki^\times|$ containing $\pit$.

Choose $s\in\ki^\times$ with $|s|<\inf_{a\in\ki}|z-a|$ and, by density,
$z_c$ algebraic over $\ki$ with $|z-z_c|<|s|$.  Put
$K_1=\ki(z_c,\pit)$ and write $z'=z_c+sU$ on the closed disc
$\cD$ given by $|U|\le1$.  For $i=1,2$ put
\[
 S_i(z')=\sum_{0\ne\lambda\in\Lambda_{z'}}\lambda^{1-q^i},
 \qquad \Lambda_{z'}=\pit(A+Az').
\]
These sums belong to $K_1\langle U\rangle$.  Indeed, for
$(a,b_0)\in A^2\setminus\{(0,0)\}$ we have
$|b_0s|<|a+b_0z_c|$, so the reciprocal of $a+b_0z'$ has Gauss
norm $|a+b_0z_c|^{-1}$.  The latter tends to zero as
$\max(|a|,|b_0|)$ tends to infinity, since $|a+b_0z_c|$ bounds
$|b_0|\inf_{x\in\ki}|z_c-x|$ from below and
$|a|\le\max(|a+b_0z_c|,|b_0z_c|)$.

For this lattice, writing $G=G(z')$ and $\Delta=\Delta(z')$, we have
\[
 G=(\theta^q-\theta)S_1,\qquad
 \Delta=(\theta^{q^2}-\theta)S_2+G^qS_1 .
\]
Indeed, comparing the coefficients of $X^{q-1}$ and $X^{q^2-1}$
in the expansion of $X/e_{\Lambda_{z'}}(X)$ from \cite[(2.8)]{Gek88} gives
$\alpha_1=S_1$ and $\alpha_2=S_2+S_1^{q+1}$, so the formulas
follow from \eqref{eq:16.1}.  Since $\Delta$ has no zero on $\cD$,
it is a unit in $K_1\langle U\rangle$ by Weierstrass preparation
and algebraic closedness of $\Ci$.  With
$D=(\pit s)^{-1}d/dU$, \eqref{eq:16.9} and the proof of
Proposition~\ref{prop:16.3} give
\[
 E=D\Delta/\Delta,\qquad H=GE-DG .
\]
Thus $E,H$ also belong to $K_1\langle U\rangle$, as does
$b(z')=\eC(\pit z')$ by entire convergence.  The restriction of
$f$ is therefore a nonzero element of this same algebra.
Weierstrass preparation makes its zeros on $\cD$ finite in number
and algebraic over $K_1$.  In particular $z$ is isolated and
algebraic over $\ki$.  Evaluating in the complete field
$K_0=K_1(z)$ gives $b,G,H,E$ there, hence all of $\xi$ by
Proposition~\ref{prop:16.3}.  Both basis periods lie in $K_0$.
By \eqref{eq:16.1} and \eqref{eq:16.3} all the exponential values
defining the coefficients of $S$ and $s_{C,\pit z}$ lie there as
well, and so do all coefficients of $Y$ and $V$.
\end{proof}

\begin{remark}\label{rem:17.3}
If $z$ is transcendental over $\ki$, Corollary~\ref{cor:17.2} already
gives $\trdeg_FF(\xi)\ge6$, which is Theorem~\ref{thm:I}(i) by
Proposition~\ref{prop:16.3}.  The substance of Theorem~\ref{thm:I} lies at
the points of $\Omega$ algebraic over $\ki$, where the discreteness of $K_0$
is used in Section~\ref{sec:20}.
\end{remark}

\section{Lattices with complex multiplication}
\label{sec:18}

Let $\Lambda$ be a rank-two lattice with basis $w_1,w_2$ and put
$z_0=w_2/w_1$; then $z_0\notin\ki$, because a discrete rank-two lattice is
spanned by elements linearly independent over $\ki$.  We say $\Lambda$ has
\emph{complex multiplication} (CM) if $\End_{\Ci}(\phi^\Lambda)\ne A$.

\begin{lemma}\label{lem:18.1}
\textup{(a)} Every endomorphism $U$ of $\phi^\Lambda$ over $\Ci$ satisfies
$U(e_\Lambda(X))=e_\Lambda(\alpha X)$, where $\alpha$ is its coefficient of
$\tau^0$, and $\alpha\Lambda\subseteq\Lambda$; conversely every $\alpha$
with $\alpha\Lambda\subseteq\Lambda$ arises from a unique endomorphism
$U_\alpha$.  If $\alpha\in k$, then $\alpha\in A$.

\textup{(b)} $\Lambda$ has CM if and only if $[k(z_0):k]=2$; no separability
is required.

\textup{(c)} If $\Lambda$ has CM, then $j(\phi^\Lambda)$ is algebraic over
$k$.

\textup{(d)} Suppose $\Lambda$ has CM, let $\alpha\notin k$ with
$\alpha\Lambda\subseteq\Lambda$, write
$\alpha(w_1,w_2)=(w_1,w_2)B(\theta)$ with $B(t)\in\Mat_2(F[t])$, and let
$K'=k(G,\Delta,\alpha)$.  Then $B_{21}(\theta)\ne0$, and there is
$T(t)\in\Mat_2(K'(t))$, regular at $t=\theta$, with $T(t)Y(t)=Y(t)B(t)$.
The spaces
\[
\cL(t)=\{N\in\Mat_2(\Ci(t)):T(t)N=NB(t)\},\qquad
\cL(\theta)=\{N\in\Mat_2(\Ci):T(\theta)N=NB(\theta)\}
\]
have dimension two, and the linear system defining $\cL(t)$ has rank two at
$t=\theta$.

\textup{(e)} If $\Lambda=\Lambda_z$ with its basis $(\pit,\pit z)$ has CM,
then $\pit$ is algebraic over $k(G,H,E)$.
\end{lemma}

\begin{proof}
(a) $U(e_\Lambda(X))$ and $e_\Lambda(\alpha X)$ are entire $\Fq$-linear
solutions of $f(\theta X)=\phi_\theta(f(X))$ with linear coefficient
$\alpha$; such a solution is unique by coefficient comparison, as in
\eqref{eq:16.1}.  Comparing zero sets gives $\alpha\Lambda\subseteq\Lambda$.
Conversely, take $U_0=0$.  If $\alpha\ne0$ and
$\alpha\Lambda\subseteq\Lambda$, multiplication by $\alpha$
identifies $\alpha^{-1}\Lambda/\Lambda$ with $\Lambda/\alpha\Lambda$.
The latter is finite, since the injective map on the free $A$-module
$\Lambda$ has nonzero determinant and its cokernel is killed by that
determinant.  Put
\[
 U_\alpha(X)=\alpha X
 \prod_{0\ne\bar\lambda\in\alpha^{-1}\Lambda/\Lambda}
 \left(1-\frac{X}{e_\Lambda(\lambda)}\right).
\]
The denominators are nonzero and independent of the representatives.
For each such class the product formula and additivity give
\[
 \prod_{\mu\in\Lambda}\left(1-\frac{X}{\lambda+\mu}\right)
 =\frac{e_\Lambda(\lambda-X)}{e_\Lambda(\lambda)}
 =1-\frac{e_\Lambda(X)}{e_\Lambda(\lambda)} .
\]
Grouping the convergent product for $e_\Lambda(\alpha X)$ by these
cosets, with the zero coset contributing $\alpha e_\Lambda(X)$,
gives $U_\alpha(e_\Lambda(X))=e_\Lambda(\alpha X)$
\cite[proof of Proposition~2.3 and Theorem~3.11]{Poo21}.
This identity also holds for $\alpha=0$.  Since $e_\Lambda$ is
surjective, it determines $U_\alpha$ uniquely and makes it
$\Fq$-linear.  Applying it at $aX$ for $a\in A$ gives
$U_\alpha\phi_a=\phi_a U_\alpha$ by the same surjectivity.
Its linear coefficient is $\alpha$.
If $\alpha\in k$ and $\alpha w_1=aw_1+cw_2$ with $a,c\in A$,
then $c=0$ since $z_0\notin k$, and $\alpha=a$.

(b) If $\alpha\notin k$ and $\alpha w_1=aw_1+cw_2$, $\alpha w_2=b_0w_1+d_0w_2$,
then $c\ne0$ and $cz_0^2+(a-d_0)z_0-b_0=0$.  Conversely, if
$cz_0^2+ez_0+f=0$ with $c,e,f\in A$, $c\ne0$, then $\alpha=cz_0$ satisfies
$\alpha w_1=cw_2$ and $\alpha w_2=-fw_1-ew_2$.

(c) After a homothety, $\Delta=1$; put $G_0=G$, so $G_0^{q+1}=j$.  Fix
$\alpha\notin k$ as in (b) and write $U_\alpha=\sum_{n\le n_0}c_n\tau^n$.
The coefficient of $\tau^n$ in $U_\alpha\phi_\theta=\phi_\theta U_\alpha$
gives
$c_n(\theta^{q^n}-\theta)=G_0c_{n-1}^q+c_{n-2}^{q^2}-c_{n-1}G_0^{q^{n-1}}
-c_{n-2}$, so with $c_0=\alpha$ each $c_n$ is a polynomial in $G_0$ with
coefficients in $k(\alpha)$, and the module $\theta+X\tau+\tau^2$ has an
endomorphism with linear coefficient $\alpha$ exactly when the polynomials
$c_{n_0+1}(X)$ and $c_{n_0+2}(X)$ vanish at $X$ (then all later $c_n$
vanish).  If $G_0$ were transcendental over $\kbar$, these polynomials would
be zero, and every module $\theta+X\tau+\tau^2$ would have CM by $\alpha$;
but by (b) every lattice with $z_0$ transcendental over $k$ is without CM.
Hence $G_0$ and $j$ are algebraic over $k(\alpha)$, which is algebraic over
$k$.

(d) $B_{21}(\theta)=c\ne0$ by the proof of (b).  Write
$U_\alpha=\sum_ic_i\tau^i$; its
coefficients lie in $K'$ by the recursion of (c) without the
normalization $\Delta=1$, namely $c_n(\theta^{q^n}-\theta)=Gc_{n-1}^q
+\Delta c_{n-2}^{q^2}-c_{n-1}G^{q^{n-1}}-c_{n-2}\Delta^{q^{n-2}}$,
$c_0=\alpha$.  For every $w$ the first
expression in \eqref{eq:16.3} gives $s_{\alpha w}=\sum_ic_i\sigma^i(s_w)$,
and Lemma~\ref{lem:16.1}(a) gives
$(s_{\alpha w_1},s_{\alpha w_2})=(s_{w_1},s_{w_2})B(t)$.  Reducing the
$\sigma^i s_w$ by Lemma~\ref{lem:16.1}(b) to combinations of $s_w$ and
$\sigma s_w$ with coefficients in $K'(t)$, and applying $\sigma$ (which
fixes $B(t)$) for the second row, we find $R(t)\in\Mat_2(K'(t))$ with
$R(t)S=SB(t)$; then $T=\diag(t-\theta,1)R\,\diag(t-\theta,1)^{-1}$
satisfies $TY=YB$.  As $T=YBY^{-1}$ near $\theta$ and $Y(\theta)=M$ is
invertible (Proposition~\ref{prop:16.2}), $T$ is regular at $\theta$.  Now
$N\in\cL(t)$ if and only if $Y^{-1}N$ commutes with $B(t)$, and $N\in
\cL(\theta)$ if and only if $M^{-1}N$ commutes with $B(\theta)$.  Both
$B(t)$ and $B(\theta)$ are nonscalar, since their $(2,1)$ entries are
nonzero, and the centralizer of a nonscalar $2\times2$ matrix is spanned
by the matrix and the identity (use a cyclic vector; this holds also for a
single Jordan block).  So both spaces have dimension two and the system has
rank two at $\theta$.

(e) The first column of $TM=MB$ at $t=\theta$ gives
$M_{\cdot2}=B_{21}(\theta)^{-1}(T(\theta)-B_{11}(\theta))M_{\cdot1}$, and
$M_{\cdot1}=-\pit(1,E/H)^{\mathsf T}$ by Proposition~\ref{prop:16.3}.  So
$M=-\pit M_0$ with $M_0$ algebraic over $k(G,H,E)$, since $K'$ is (by (c),
$\Delta=-H^{q-1}$, and $[k(\alpha):k]=2$).  Proposition~\ref{prop:16.2}
gives $H\pit^2\det M_0=-\pit$, so $\pit=-1/(H\det M_0)$.
\end{proof}

\section{The functional degree}
\label{sec:19}

We use one published theorem.

\begin{theorem}[Pink--R\"utsche {\cite[Theorem~0.1]{PR09}}]
\label{thm:19.1}
Let $F_0$ be a global function field, $A_0\subset F_0$ the ring of functions
regular away from a fixed place, $K$ a finitely generated field containing
$F_0$, and $\psi$ a Drinfeld $A_0$-module of rank $r$ over $K$ of generic
characteristic.  If $\End_{K^{\mathrm{sep}}}(\psi)=A_0$, then the image of
$\Gal(K^{\mathrm{sep}}/K)$ acting on the torsion of $\psi$ is open in
$\GL_r(\widehat A_0)$, where $\widehat A_0$ is the profinite completion
of $A_0$.
\end{theorem}

We apply it with $r=2$ to a module without CM, where in fact
$\End_{\Ci}(\psi)=A$, and with $r=1$ to a rank-one module, where the
hypothesis on endomorphisms always holds.
For $r=2$ we take $F_0=k$ and $A_0=A$.  For $r=1$ the module is the
Drinfeld $A'$-module $\psi$ of the proof of Proposition~\ref{prop:19.2}
below, and the hypotheses of Theorem~\ref{thm:19.1} hold as follows, whether
or not the quadratic extension $L=k(z_0)$ of $k$ is separable.  We take
$F_0=L$, a finite extension of $k$ and hence a global function field, and
$A_0=A'$, the integral closure of $A$ in $L$; as shown there, $L$ has a
unique place above the place $\infty$ of $k$, and $A'$ is the ring of
functions on $L$ regular away from it.  The module $\psi$ has generic
characteristic: the coefficient of $\tau^0$ in $\psi_{a'}$ is $a'$, because
$e_{\Lambda'}(a'X)=\psi_{a'}(e_{\Lambda'}(X))$ and $e_{\Lambda'}$ has linear
coefficient $1$, so the characteristic map is the inclusion
$A'\subset L\subset K$.  It has rank one, because for $0\ne a'\in A'$,
$q^{\deg_\tau\psi_{a'}}=|\Lambda'/a'\Lambda'|=|A'/a'A'|$.  Finally $\End_{\Ci}(\psi)=A'$: an
endomorphism of $\psi$ is an endomorphism of the rank-two $A$-module
$\psi|_A=\phi^{\Lambda'}$, so by Lemma~\ref{lem:18.1}(a) it is determined by
its coefficient $\alpha$ of $\tau^0$, which satisfies
$\alpha\Lambda'\subseteq\Lambda'$; writing $\Lambda'=c\,\mathfrak a$ with
$\mathfrak a$ a fractional $A'$-ideal, $\alpha$ lies in $L$ (it maps a
nonzero element of $\mathfrak a$ into $\mathfrak a\subset L$) and in
$(\mathfrak a:\mathfrak a)=A'$, as $A'$ is a Dedekind domain.  So
$\End_{K^{\mathrm{sep}}}(\psi)=A'$.  In both cases we use only the
projection to the primes above $\theta$, and we use openness, not only
Zariski density: the image then contains a scalar $1+t^a$ for some $a>0$.

\begin{proposition}\label{prop:19.2}
Let $\Lambda$ be a rank-two lattice with basis $w_1,w_2$, let $\ell\in\Ci$,
and suppose $b=\eC(\ell)$ is not a torsion point of $C$.  Put
\[
\cD(\Lambda,\ell)=\trdeg_{\Ci(t)}\Ci(t)(Y_{11},Y_{21},Y_{12},Y_{22},V).
\]
Then $\cD(\Lambda,\ell)=5$ if $\Lambda$ has no CM, and $\cD(\Lambda,\ell)=3$
if $\Lambda$ has CM.
\end{proposition}

\begin{proof}
\emph{The Galois representation.}  Let $K\subset\Ci$ be a finitely
generated extension of $k$ containing $G$, $\Delta$, $H$ and $b$; in the
CM case enlarge it as described below.  Put
$\Gamma_K=\Gal(K^{\mathrm{sep}}/K)$, acting on series in $t$ coefficientwise.
The coefficients $e_\Lambda(w_i/\theta^{n+1})$ of $s_{w_i}$ are
$\theta^{n+1}$-torsion points of $\phi^\Lambda$, separable over $K$, and the
two compatible systems form a basis of the $\theta$-adic Tate module, which
we identify with $F[[t]]^2$ by $\theta\mapsto t$.  Writing the action of
$\gamma$ on $\phi[\theta^{n+1}]\cong(A/\theta^{n+1})^2$ in this basis and
using Lemma~\ref{lem:16.1}(a) and $e_\Lambda(\theta^mw/\theta^{n+1})=0$ for
$m>n$, we get
\begin{equation}\label{eq:19.1}
\gamma(Y)=Y\rho(\gamma),\qquad\rho(\gamma)\in\GL_2(F[[t]]),
\end{equation}
since $\gamma$ commutes with $\sigma$ and fixes $\theta$.  Likewise the
coefficients $\eC(\ell/\theta^{n+1})$ of $s_{C,\ell}$ are compatible
Carlitz division points of $b$, and their differences under $\gamma$ are
Carlitz torsion, so
\begin{equation}\label{eq:19.2}
\gamma(V)=V+V_0\kappa(\gamma),\qquad
\gamma(V_0)=\chi(\gamma)V_0,\qquad
\kappa(\gamma\delta)=\kappa(\gamma)+\chi(\gamma)\kappa(\delta),
\end{equation}
with $\kappa(\gamma)\in F[[t]]$ and $\chi$ the Carlitz $\theta$-adic
character.  Applying $\gamma$ to $H\det Y=V_0$ (Proposition~\ref{prop:16.2})
gives $\chi=\det\rho$.

\emph{The image of $\rho$.}  If $\Lambda$ has no CM, then
$\End_{\Ci}(\phi^\Lambda)=A$, and Theorem~\ref{thm:19.1} shows that
$\rho(\Gamma_K)$ is open in $\GL_2(F[[t]])$.  Let $\mathcal{M}$ denote the
four-dimensional space of $2\times2$ matrices.

If $\Lambda$ has CM, let $L=k(z_0)$ and let $A'$ be the integral closure of
$A$ in $L$.  The quadratic polynomial of $z_0$ is irreducible over $\ki$,
because $z_0\notin\ki$, so $L$ has a unique place over the place $\infty$
of $k$ and $A'$ is the ring of functions regular away from it; this holds
whether or not $L/k$ is separable.  The lattice $\Lambda'=A'\Lambda$ contains
$\Lambda$ with finite index and is homothetic to a fractional $A'$-ideal; its
module $\psi$ is a Drinfeld $A'$-module of rank one, and the isogeny
$P(X)=e_{\Lambda'}(e_\Lambda^{-1}(X))$ from $\phi^\Lambda$ to the
restriction $\psi|_A$ is a polynomial.  Enlarge $K$ by $L$, the
coefficients of $\psi_{a'}$ for generators $a'$ of $A'$, the coefficients
of $P$, and those of an endomorphism $U_\alpha$ as in Lemma~\ref{lem:18.1}(d).
The rational $\theta$-adic Tate module of $\psi|_A$ is free of rank one over
$A'\otimes_AF((t))\cong\prod_{\mathfrak P\mid\theta}A'_{\mathfrak P}[1/\theta]$.
Indeed, write $\Lambda'=c\,\mathfrak a$ with $\mathfrak a$ a fractional
$A'$-ideal.  Then $\psi[\theta^n]=e_{\Lambda'}(\theta^{-n}\Lambda')$ is
isomorphic, as an $A'$-module through $\psi$, to
$\theta^{-n}\Lambda'/\Lambda'\cong\mathfrak a/\theta^n\mathfrak a$,
compatibly in $n$, so the $\theta$-adic Tate module is
$\varprojlim\nolimits_n\mathfrak a/\theta^n\mathfrak a\cong
\mathfrak a\otimes_{A'}\prod_{\mathfrak P\mid\theta}A'_{\mathfrak P}$.  Each
factor $\mathfrak a\otimes_{A'}A'_{\mathfrak P}$ is free of rank one over the
discrete valuation ring $A'_{\mathfrak P}$, as $\mathfrak a$ is invertible;
now invert $\theta$.  The isogeny $P$ identifies this module
$\Gamma_K$-equivariantly with that of $\phi^\Lambda$.
Theorem~\ref{thm:19.1} for $\psi$ shows that the image of $\Gamma_K$ is an
open subgroup of $\prod_{\mathfrak P\mid\theta}(A'_{\mathfrak P})^\times$,
acting by multiplication.  Hence $\rho(\Gamma_K)$ is conjugate to an open
subgroup of the units of a two-dimensional commutative $F((t))$-algebra; as
$\Gamma_K$ commutes with $U_\alpha$, which acts on the Tate module by
$B(t)$, this algebra is $\Cent(B(t))$, and we let $\mathcal{M}$ be this
two-dimensional space of matrices.

In both cases, for every open subgroup $\Gamma'\subseteq\Gamma_K$:
$\rho(\Gamma')$ contains a scalar matrix $\lambda I$ with $\lambda=1+t^a$,
$a>0$; and $\rho(\Gamma')$ is Zariski dense in $\mathcal{M}$ over any field
containing $F((t))$, since an open subset of an $F((t))$-linear space
contains a product of infinite sets in linear coordinates, and a polynomial
vanishing on such a product is zero.

\emph{The Kummer layer.}  On $\ker\rho$ we have $\chi=1$, so $\kappa$ is a
homomorphism there, and $\kappa(\gamma\delta\gamma^{-1})=\chi(\gamma)
\kappa(\delta)$ for $\delta\in\ker\rho$.  We claim $\kappa(\ker\rho)\ne0$.
Otherwise $\kappa$ factors through $\rho(\Gamma_K)$.  Choose $\gamma_0$ with
$\rho(\gamma_0)=\lambda I$; since $\lambda I$ is central,
$\kappa(\gamma_0\gamma)=\kappa(\gamma\gamma_0)$, that is
\[
(\lambda^2-1)\kappa(\gamma)=(\chi(\gamma)-1)\kappa(\gamma_0)
\qquad(\gamma\in\Gamma_K),
\]
and $\lambda^2-1\ne0$, also in characteristic two.  Hence there are $d_0\ge0$
and $r_0\in F[[t]]$ with $t^{d_0}\kappa(\gamma)=(\chi(\gamma)-1)r_0$, and
the series $t^{d_0}s_{C,\ell}-r_0s_{C,\pit}$ is fixed by $\Gamma_K$, so its
coefficients lie in $K$.  For $n>d_0$ its coefficient $y_n$ at $t^{n-1}$
satisfies $C_{\theta^n}(y_n)=C_{\theta^{d_0}}(b)=:c_0$, because the
contribution of $r_0s_{C,\pit}$ is $\theta^n$-torsion.  Let $X$ be a normal
projective model of $K$ over its finite field of constants.  For a prime
divisor $v$ of $X$, if
$v(y)<\min\{0,v(c_0),v(\theta)/(q-1)\}$ then $v(C_\theta(y))=qv(y)<v(y)$,
and by induction $v(C_{\theta^n}(y))<v(c_0)$, so $C_{\theta^n}(y)\ne c_0$.
Hence all $y_n$ lie in the space of sections of one fixed divisor on $X$,
which is finite.  Two of them coincide, $y_n=y_{n'}$ with $n<n'$, and then
$C_{\theta^{n'-n}}(c_0)=c_0$, so $c_0$ and hence $b$ are torsion, a
contradiction.  So $\kappa(\ker\rho)$ is a nonzero additive group stable
under multiplication by the infinite group $\chi(\Gamma_K)\ni\lambda^2$, hence
infinite; and the same holds for $\kappa(\ker\rho\cap\Gamma')$ for every
open $\Gamma'$, which has finite index in $\ker\rho$.

\emph{From the orbit to the functions.}  Suppose
$P\in\Ci(t)[X_{11},X_{21},X_{12},X_{22},X_5]$ is nonzero and
$P(Y,V)=0$.  The relations with prescribed monomial support and bounded
degree in $t$ form the solution space of a linear system with coefficients in
$K^{\mathrm{sep}}$ (the coefficients of the series involved) and finitely
many unknowns; such a solution space is spanned by its $K^{\mathrm{sep}}$-points.
So we may take $P$ with coefficients in $K^{\mathrm{sep}}[t]$, fixed by an
open subgroup $\Gamma'$.  For $\gamma\in\Gamma'$ and $\delta\in
\ker\rho\cap\Gamma'$, \eqref{eq:19.1} and \eqref{eq:19.2} give
$P(Y\rho(\gamma),V+V_0(\kappa(\gamma)+\chi(\gamma)\kappa(\delta)))=0$.  As
$\kappa(\delta)$ takes infinitely many values and $V_0\ne0$,
$P(Y\rho(\gamma),X_5)=0$ as a polynomial in $X_5$; by density,
$P(YN,X_5)=0$ for all $N\in\mathcal{M}$.  If $\Lambda$ has no CM,
$Y\mathcal{M}$ is the whole matrix space ($Y$ is invertible), so $P=0$.  If
$\Lambda$ has CM, $Y\mathcal{M}=\cL(t)$ by Lemma~\ref{lem:18.1}(d); choosing
two matrix coordinates that restrict to an isomorphism on $\cL(t)$, no
nonzero polynomial in these two coordinates and $X_5$ vanishes on
$\cL(t)\times\Aff^1$.  Hence $\cD\ge5$, respectively $\cD\ge3$.  The bound
$\cD\le5$ is trivial, and in the CM case $Y\in\cL(t)$ (take $N=I$) gives two
independent linear relations among the $Y_{ij}$ over $\Ci(t)$, so $\cD\le3$.
\end{proof}

\begin{lemma}\label{lem:19.3}
For $z\in\Omega$, $b(z)=\eC(\pit z)$ is not Carlitz torsion, and it has a
neighbourhood in $\Ci$ containing no Carlitz torsion.
\end{lemma}

\begin{proof}
If $\eC(\pit az)=0$ for some $a\ne0$, then $az\in A$ and $z\in k$.  All
Carlitz torsion lies in $\eC(\pit\ki)$, which is compact because
$\ki=A+\theta^{-1}F[[1/\theta]]$, and $\eC(\pit z)=\eC(\pit z_1)$ with
$z_1\in\ki$ would give $z-z_1\in A$.
\end{proof}

\section{Specialization of affine Frobenius systems}
\label{sec:20}

Let $\cG$ be the completion of $\Ci(t)$ for the Gauss norm, with the
extension of $\sigma$; then $\sigma$ is an automorphism of $\cG$ and
$\|\sigma x\|=\|x\|^q$.  We fix an extension of the norm to an algebraic
closure of $\cG$, and use the scales of Section~\ref{sec:16.2}.  A tuple
$\mathbf b$ of fixed length in $\Ci$ or in $\cG$ is \emph{independent at the
scales} if there is no sequence of nonzero polynomials $P_n$ over $F$ of
moderate degree with $|P_n(\mathbf b)|$ negligible.  Such a tuple is
algebraically independent over $F$.  The element $\theta$ is independent at
the scales, since $|P(\theta)|=q^{\deg P}\ge1$ for $0\ne P\in F[X]$; and if
$\mathbf b$ in $\Ci$ is independent at the scales, so is $(\mathbf b,t)$ in
$\cG$, because the Gauss norm of a polynomial in $t$ is the maximum of the
absolute values of its coefficients.

\subsection{The statement}
Let $\nu\ge1$, let $x$ be a tuple of variables, and let
$A(x,t)\in\Mat_\nu(F(x,t))$ and $a(x,t)\in F(x,t)^\nu$.  For a tuple $v$ in
$\Ci$ at which they are defined put
$C_{\rm aff}(v,t)=\begin{pmatrix}A(v,t)&a(v,t)\\0&1\end{pmatrix}$.  Let $s$
be a tuple in $\Ci$ with $\theta$ among its coordinates such that $A(s,t)$
is defined and invertible over $\Ci(t)$, let $f_s\in\cG^\nu$ satisfy
\[
\sigma f_s=A(s,t)f_s+a(s,t),
\]
and let $y(x)$ be a tuple of rational functions over $F$, defined at $s$.
Write $\theta_j=\theta^{1/q^j}$.  We assume:

\begin{enumerate}[label=\textup{(\Alph*)}]
\item[(G)] \emph{Good orbit.}  The entries of $A$ and $a$ have a common
denominator $\mathfrak d(x,t)$ with $\mathfrak d(s^{[q^j]},\theta)\ne0$ for
all $j\ge0$; the coordinates of $f_s$ are analytic on the disc $|t|\le q$;
and $f_s(\theta)=y(s)$.
\item[(D)] \emph{Discreteness.}  The coordinates of $s$ and the coefficients
of the coordinates of $f_s$ lie in a finite extension $K_0$ of $\ki$.
\item[(R)] \emph{Rapid approximation.}  There are $c>0$, $L_0$ and $j_0$
and, for $L\ge L_0$, a vector $g_L$ and a polynomial $d_L$ over $K_0$ of
degrees $O(L)$ in $t$, with $\|d_L\|=1$ and $|d_L(\theta_j)|=1$ for
$j\ge j_0$, such that for all $L\ge L_0$ and all $j\ge j_0$
\[
\|d_Lf_s-g_L\|\le\exp(-q^{cL}),\qquad
|d_L(\theta_j)f_s(\theta_j)-g_L(\theta_j)|\le\exp(-q^{cL}).
\]
\item[(C)] \emph{Nearby solutions.}  There are a neighbourhood of $s$ and
constants $c_5,\alpha>0$ such that for every tuple $v$ in it with the same
$\theta$-coordinate, $A(v,t)$ and $a(v,t)$ are defined and there is
$f_v\in\cG^\nu$ with $\sigma f_v=A(v,t)f_v+a(v,t)$ and
$\|f_v-f_s\|\le c_5|v-s|^\alpha$.
\end{enumerate}

\begin{proposition}\label{prop:20.1}
Assume \textup{(G)}, \textup{(D)}, \textup{(R)}, \textup{(C)}, and put
$d=\trdeg_FF(s)$.  Choose a subtuple $U$ of $s$ containing $\theta$, of
maximal size $e$ among those independent at the scales, and a set $J$ of
coordinate indices of maximal size $m$ such that
$(U,t,(f_{s,j})_{j\in J})$ is independent at the scales in $\cG$.  Then
$1\le e\le d$ and $m\le e-1$, and there are tuples $v=v_n$, with $U$ and the
$\theta$-coordinate unchanged, such that:
\begin{enumerate}[label=\textup{(\alph*)}]
\item $v-s$ is negligible, $\trdeg_FF(v)=e$, and every polynomial relation
over $F$ satisfied by $s$ is satisfied by $v$;
\item $\trdeg_{\Ci(t)}\Ci(t)(f_v)\le m$;
\item for every sequence of polynomials $P_n$ over $F$ of moderate degree,
if $\|P_n(v,t,f_v)\|$ is negligible then $P_n(v,t,f_v)=0$.
\end{enumerate}
If $e=d$ one may take $v=s$; in that case
\begin{equation}\label{eq:20.1}
d\ \ge\ 1+\trdeg_{\Ci(t)}\Ci(t)(f_s).
\end{equation}
\end{proposition}

\subsection{Algebraic replacement}

\begin{lemma}\label{lem:20.2}
Let $\mathbf b$ be a tuple of fixed length, of bounded size and independent
at the scales, in $\Ci$ or $\cG$.  Let $z=(z_1,\dots,z_a)$, $a$ fixed, where
$z_i$ is a root of $P_i(\mathbf b,X)=\sum_{j\le d_i}p_{ij}(\mathbf b)X^j$,
with $p_{ij}$ polynomials over $F$ of moderate degree and
$p_{i,d_i}(\mathbf b)\ne0$.  Then every nonzero value $Q(\mathbf b,z)$ of a
polynomial $Q$ over $F$ of moderate degree has reciprocal of bounded size,
uniformly over families of such $Q$ with a common moderate degree bound.
\end{lemma}

\begin{proof}
Let $h$ bound the degrees of the $P_i$, put $\lambda_i=p_{i,d_i}$ and
$\lambda=\prod\lambda_i$, and consider the finite free algebra
$\cA=F(\mathbf b)[X_1,\dots,X_a]/(P_i/\lambda_i)$ with its monomial basis of
size $d_*\le h^a$.  Multiplication by $X_i$ has a matrix with denominator
$\lambda$ and numerators of degree at most $ah$ in $\mathbf b$, so
multiplication by $Q$ of degree $D_Q$ has a matrix $N/\lambda^{D_Q}$ with
$\deg_{\mathbf b}N\le(ah+1)D_Q$.  The roots $z$ define a homomorphism from
$\cA$ to a field, so $c=Q(\mathbf b,z)$ is a root of
$\det(X\lambda^{D_Q}I-N)\in F[\mathbf b,X]$, a nonzero polynomial of degree
at most $d_*((ah+1)D_Q+1)$, which is moderate.  If $c\ne0$, remove the
largest power of $X$; the constant coefficient $c_0$ that remains is a
nonzero polynomial in $\mathbf b$ of moderate degree, hence not negligible,
and all coefficients $c_i$ have bounded size.  The bound
$|c|^{-1}\le\max(1,\max_i|c_i/c_0|)$ for a root of $\sum c_iX^i$ with
$c_0\ne0$ gives the assertion.  Uniformity follows by choosing a violating
$Q$ at each index of a set in $\cU$.
\end{proof}

In particular, a negligible value of moderate complexity at such a tuple is
exactly zero.

\subsection{Numerical and functional replacements}
\label{sec:20.3}
Let $U$, $e$, $J$, $m$ be as in Proposition~\ref{prop:20.1}.  For each
coordinate $s_i$ of $s$ outside $U$, maximality gives nonzero
$P_{i,n}(U,X)$ over $F$ of moderate degree with $|P_{i,n}(U,s_i)|$
negligible.  Its leading coefficient in $X$ is a nonzero polynomial in $U$,
hence not negligible, so $P_{i,n}$ has positive degree in $X$, and factoring
it over $\Ci$ shows that one of its roots $v_i$ satisfies
$|v_i-s_i|\le(|P_{i,n}(U,s_i)|/|\lambda_{i,n}(U)|)^{1/\deg}$, which is
negligible.  Keeping $U$, this defines $v$ with $v-s$ negligible and
$\trdeg_FF(v)=e$.  A fixed relation of $s$ takes a negligible value at $v$,
which vanishes by Lemma~\ref{lem:20.2}; as the ideal of relations of $s$ is
finitely generated, (a) holds.  If $e=d$, every coordinate of $s$ is
algebraic over $F(U)$, and using fixed equations and the coordinates of $s$
themselves we may take $v=s$.

Likewise, for $i\notin J$ maximality gives nonzero $P_{i,n}(U,t,X_J,Z)$ of
moderate degree with negligible value at $(U,t,f_{s,J},f_{s,i})$; its
leading coefficient in $Z$ is not negligible there, and a root
$\widetilde y_i$ in an algebraic closure of $\cG$ is negligibly close to
$f_{s,i}$.  Put $\widetilde y_j=f_{s,j}$ for $j\in J$.  Then
Lemma~\ref{lem:20.2} applies to the tuple $(v,t,\widetilde y)$ over the base
$(U,t,X)$, $X=f_{s,J}$, which is independent at the scales and of bounded
size.

\subsection{A basis of bounded complexity for truncated equation spaces}

\begin{proposition}\label{prop:20.3}
Let $\mathbf B=(B_1,\dots,B_b)$ and $X=(X_1,\dots,X_\mu)$ be algebraically
independent over $F$, put $K=F(\mathbf B,X)$, and let $z_1,\dots,z_a$ be
algebraic over $K$, each a root of a polynomial of degree at most $h\ge2$
over $F[\mathbf B,X]$ with nonzero leading coefficient; among them let
$v_1,\dots,v_c$ have equations over $F[\mathbf B]$, and let
$y_1,\dots,y_\nu$ be distinguished.  The numbers $a,b,c,\mu,\nu$ are fixed.
Let $R$ be a power of $q$ with $h\le R<qh$.  Put
$L=F(\mathbf B,v_1^R,\dots,v_c^R)$ and $Z_*=(y_1^R,\dots,y_\nu^R)$.  For
$D\ge0$ the $L$-space
\[
\cI_D=\{P\in L[Z_1,\dots,Z_\nu]:\deg P\le D,\ P(Z_*)=0\}
\]
has a basis whose coefficients are rational functions of
$\mathbf B,v^R$ over $F$ with numerators and denominators of degree bounded
by a polynomial in $h$ and $D+1$ depending only on $a,b,\mu,\nu$.  If the
fields are embedded in a valued field, the basis can be normalized to
contain an identity block, with all coefficients of norm at most one.
\end{proposition}

\begin{proof}
\emph{Separability.}  Each $z_i$ has minimal polynomial
$g_i(X^{p^{a_i}})$ with $g_i$ separable and $p^{a_i}\le h\le R$; since $R$
is a power of $p$, $\zeta_i:=z_i^R$ is separable over $K$, and
$E=K(\zeta_1,\dots,\zeta_a)$ is a finite separable extension of degree at
most $h^a$.  Raising the equation of $z_i$ to the $R$-th power (an ordinary
power) gives an equation for $\zeta_i$ of degree at most $h$ in the new
variable with coefficients $p_{ij}^R$ of degree at most $H:=Rh$.

\emph{Monomial bases.}  Choose a monomial basis $b_1,\dots,b_{d}$ of $E/K$
and a monomial basis $e_1,\dots,e_l$ of $L/F(\mathbf B)$ in the $\zeta_i$,
with exponents less than $h$; so $d,l\le h^a$.  We must express the
$W\le h^a\binom{D+\nu}{\nu}$ elements $w_{i,\alpha}=e_iZ_*^\alpha$,
$|\alpha|\le D$, in the basis $(b_j)$.

\emph{Integral traces.}  Let $\lambda\in F[\mathbf B,X]$ be the product of
the leading coefficients, of degree at most $aH$.  Each $\lambda\zeta_i$ is
integral over $F[\mathbf B,X]$, so $\lambda^Su$ is integral for every
monomial $u$ of degree at most $S:=2ah+D+1$ in the $\zeta_i$.  Hence the
entries of $\mathsf T=(\lambda^S\Tr_{E/K}(b_jb_{j'}))$ and of
$\mathsf T^{(i,\alpha)}=(\lambda^S\Tr_{E/K}(b_jw_{i,\alpha}))_j$ are
integral over $F[\mathbf B,X]$ and lie in $K$, hence lie in $F[\mathbf B,X]$,
which is integrally closed.

\emph{Degrees.}  On $K$ the function $v_\infty(P/P')=\deg P'-\deg P$ is a
valuation.  Every conjugate of $\zeta_i$ has $v_\infty\ge-H$, since
otherwise the leading term of its monic equation would strictly dominate.
So every conjugate of the integral elements above has $v_\infty\ge-(a+1)HS$,
and the entries of $\mathsf T$, $\mathsf T^{(i,\alpha)}$ are polynomials of
degree at most $(a+1)HS$.

\emph{Cramer.}  As $E/K$ is separable, the trace form is nondegenerate, so
$\det\mathsf T\ne0$ (also when $p$ divides $[E:K]$).  The coordinates
$w_{i,\alpha}=\sum_jc_{j,i,\alpha}b_j$ solve
$\mathsf T(c_{j,i,\alpha})_j=\mathsf T^{(i,\alpha)}$, and Cramer's rule gives
them with common denominator $\det\mathsf T$ and numerators and
denominators of degree at most $T_0:=h^a(a+1)HS$.

\emph{Linear algebra over $F(\mathbf B)$.}  Write
$P=\sum_{|\alpha|\le D}(\sum_i c_{i,\alpha}e_i)Z^\alpha$ with
$c_{i,\alpha}\in F(\mathbf B)$.  Then $P(Z_*)=0$ if and only if
$\sum_{i,\alpha}c_{i,\alpha}c_{j,i,\alpha}=0$ for all $j$.  After clearing
$\det\mathsf T$ these are equations with coefficients in $F[\mathbf B,X]$
of degree at most $T_0$, and since $X$ is algebraically independent over
$F(\mathbf B)$ they are equivalent to the vanishing of the coefficient of
every monomial in $X$: a linear system over $F[\mathbf B]$ with at most
$h^a\binom{T_0+\mu}{\mu}$ rows, at most $W$ columns and entries of degree
at most $T_0$.  Cramer's rule applied to a maximal nonzero minor gives a
basis of the solution space over $F(\mathbf B)$ with numerators and denominators of degree
at most $WT_0$; combined with the $e_i$ it spans $\cI_D$ over $L$, and we
select an $L$-basis.  All bounds are polynomial in $h$ and $D+1$.

\emph{Normalization.}  Arrange the basis as the rows of a matrix $\mathsf P$
of rank $s_0$, choose an $s_0\times s_0$ minor of largest norm with column
selection $\mathsf J$, and replace $\mathsf P$ by $(\mathsf P\mathsf
J)^{-1}\mathsf P$.  Its entries are ratios of minors, of norm at most one,
and $\mathsf P\mathsf J=I$; the degree bounds multiply by at most $s_0$.
\end{proof}

\subsection{The transfer}

\begin{lemma}\label{lem:20.4}
In the situation of Section~\ref{sec:20.3}, with $v$ the numerical
replacement and $f_v$ as in \textup{(C)}: if $P_n$ over $F$ has moderate
degree and $P_n(v,t,\widetilde y)=0$, then $P_n(v,t,f_v)=0$.  Consequently
assertion \textup{(c)} of Proposition~\ref{prop:20.1} holds.
\end{lemma}

\begin{proof}
Let $h$ be a moderate bound for the degrees of the equations of the
replacements, let $R$ be the power of $q$ of Proposition~\ref{prop:20.3},
and apply that proposition with $\mathbf B=(U,t)$, $X=f_{s,J}$,
$L=F(U,t,v^{[R]})$ and $Z_*=\widetilde y^{[R]}$.  Since $\sigma$ fixes $t$
and raises the numerical coordinates to the $q$-th power,
$\sigma(L)\subseteq L$.  Let $D$ be moderate and let $\mathsf P$ be the
normalized basis matrix of $\cI_D$.

For an invertible $r\times r$ matrix $C_1$ let $S_D(C_1)$ be the matrix of
the substitution $Z\mapsto C_1Z$ on the monomials of degree $D$ in $r$
variables; then $S_D(C_1C_2)=S_D(C_1)S_D(C_2)$ and
$\|S_D(C_1)\|\le\max(1,\|C_1\|)^D$.  Put
$C_D=S_D(C_{\rm aff}(v,t)^{[R]})$ and let $\mathsf w$ be the vector of
monomials of degree $D$ in $(f_v^{[R]},1)$.  Because $R$ is a power of $q$,
entrywise $R$-th powers are multiplicative and $\sigma\mathsf w=C_D\mathsf w$.

\emph{The basis equations are nearly satisfied.}  As $f_v-f_s$ and
$f_s-\widetilde y$ are negligible and all quantities have bounded size,
$\delta:=\mathsf P\mathsf w$ is negligible.

\emph{The transformed rows lie in $\cI_D$.}  The rows of
$\sigma(\mathsf P)C_D$, evaluated at $f_v^{[R]}$, give
$\sigma(\mathsf P)\sigma(\mathsf w)=\sigma(\delta)$, which is negligible
since $\|\sigma\delta\|=\|\delta\|^q$; evaluated at $Z_*$ they differ by a
negligible amount.  Their coefficients are rational functions of moderate
degree in $(U,t,v)$ with nonzero denominators, so after clearing
denominators these values are moderate polynomial values at
$(v,t,\widetilde y)$; by Lemma~\ref{lem:20.2} they vanish.  The rows of
$\sigma(\mathsf P)C_D$ are $L$-linearly independent, because $\sigma$
preserves a nonzero maximal minor and $C_D$ is invertible.  Hence
$\sigma(\mathsf P)C_D=B_0\mathsf P$ with $B_0$ invertible over $L$.

\emph{Contraction.}  Since $\mathsf J$ is a $0$--$1$ matrix,
$\sigma(\mathsf P)\mathsf J=\sigma(\mathsf P\mathsf J)=I$; multiplying
$\sigma(\mathsf P)C_D=B_0\mathsf P$ on the right by $C_D^{-1}\mathsf J$
gives $B_0^{-1}=\mathsf PC_D^{-1}\mathsf J$, so
$\|B_0^{-1}\|\le\|C_D^{-1}\|\le c_0^{RD}$, where $c_0\ge1$ bounds the Gauss
norms of $C_{\rm aff}(v,t)^{-1}$ uniformly near $s$.  From
$\sigma\delta=\sigma(\mathsf P)C_D\mathsf w=B_0\delta$ we get
$\|\delta\|\le c_0^{RD}\|\delta\|^q$, so either $\delta=0$ or
$\|\delta\|\ge c_0^{-RD/(q-1)}$, which is not negligible.  Hence $\delta=0$:
every element of $\cI_D$ vanishes at $f_v^{[R]}$.

\emph{Conclusion.}  If $P_n(v,t,\widetilde y)=0$, then, as $R$ is a power of
$q$ and $P_n$ has coefficients in $F$, $P_n(v,t,Y)^R=P_n(v^{[R]},t^R,Y^{[R]})$
is a polynomial in $Z=Y^{[R]}$ with coefficients in $L$ vanishing at $Z_*$.
Taking $D$ at least its degree, it lies in $\cI_D$, so
$P_n(v,t,f_v)^R=0$ and $P_n(v,t,f_v)=0$.  For (c): if
$\|P_n(v,t,f_v)\|$ is negligible, so is $\|P_n(v,t,\widetilde y)\|$, which
then vanishes by Lemma~\ref{lem:20.2}, and the first part applies.
\end{proof}

\subsection{The dimension count}

\begin{lemma}\label{lem:20.5}
In the situation of Proposition~\ref{prop:20.1}, $e+1+m\le 2e$.
\end{lemma}

\begin{proof}
Consider the rational map $\cF(x,t,Y)=(x^{[q]},t,A(x,t)Y+a(x,t))$ and the
starting point $\iota(x)=(x,\theta,y(x))$, where the middle entry is the
$\theta$-coordinate of $x$.
Multiplied by $\mathfrak d(s,t)$, the identity $\sigma f_s=A(s,t)f_s+a(s,t)$
is an identity between functions analytic on $|t|\le q$ which holds on
$|t|\le1$, hence on $|t|\le q$; as $\mathfrak d(s,\theta_j)\ne0$ by (G), it
may be evaluated at $t=\theta_j$.
By (G) and $(\sigma f)(\theta_j)=
f(\theta_{j+1})^{[q]}$, induction on $N$ gives
\begin{equation}\label{eq:20.2}
\bigl(\cF^N(\iota(s))\bigr)^{[1/q^N]}=\bigl(s,\theta_N,f_s(\theta_N)\bigr).
\end{equation}
The iterates $\cF^N(\iota(x))$ are rational in $x$ with numerators and a
common denominator of degree at most $c_6q^N$, the denominator being a
product of $\mathfrak d(x^{[q^j]},\theta)$, $j<N$, and of the denominator
of $y$.  At $s$ it is nonzero by (G), and its reciprocal has logarithmic size
$O(q^N)$: writing $\mathfrak d(s,t)=\sum\mathfrak d_it^i$, for large $j$ a
term of largest norm and largest index among those dominates at
$t=\theta_j$, so $\log^+|\mathfrak d(s,\theta_j)|^{-1}=O(1)$, and
$\mathfrak d(s^{[q^j]},\theta)=\mathfrak d(s,\theta_j)^{q^j}$.

Suppose $w:=e+1+m>2e$, choose $0<\delta<1$ with $(1-\delta)w>(2-\delta)e$,
and put $N=Bn$ and $M=\lfloor q^{(1-\delta)N}\rfloor$ with $B$ fixed below.
The iterate $\cF^N(\iota(v))$ is defined: its common denominator is a
polynomial over $F$ of degree $O(q^N)$, which is of bounded size, and its
value at $s$ is nonzero with reciprocal of bounded size; as $v-s$ is
negligible, its value at $v$ differs from that at $s$ by a negligible amount,
so it is nonzero.
Select the $w$ coordinates of $\cF^N(\iota(v))$ corresponding to $U$, $t$ and
$f_J$, and consider their monomials of degree at most $M$; there are
$\binom{M+w}{w}$ of them.  After multiplication by the $M$-th power of the
common denominator each is a polynomial over $F$ of degree at most
$c_7Mq^N$ in $v$.  The coordinates of $v$ outside $U$ satisfy equations of
degree at most $h_v\le q^{C_vn}$ over $F[U]$; reducing by these equations
as in Lemma~\ref{lem:20.2}, the $F$-span of these values has dimension at
most
\[
h_v^{a_1}\binom{(a_1h_v+1)c_7Mq^N+e}{e}\le q^{C_0n}(Mq^N)^e,
\]
with $a_1$ the number of coordinates outside $U$ and $C_0$ independent of
$B$.  Choose $B$ with $B((1-\delta)w-(2-\delta)e)>C_0$.  Then for large $n$
the number of monomials exceeds this dimension, and there is a nonzero
polynomial $P_n$ over $F$ in $w$ variables, of degree at most $M$, vanishing
at the selected coordinates of $\cF^N(\iota(v))$.  Since $v-s$ is negligible
and the degrees and the reciprocal of the denominator at $s$ have bounded
size, its value at the selected coordinates of $\cF^N(\iota(s))$ is
negligible; taking $q^N$-th roots and using \eqref{eq:20.2} and that $P_n$
has coefficients in $F$,
\[
|P_n(U,\theta_N,f_{s,J}(\theta_N))|\ \text{is negligible}.
\]
Now take $L=n^2$ in (R) and put
$R_n(t)=d_L(t)^MP_n(U,t,g_{L,J}(t)/d_L(t))\in K_0[t]$, of degree
$O(M(L+1))=o(q^N)$.  By (R) and $|d_L(\theta_N)|=1$, $|R_n(\theta_N)|$ is
negligible.  Let $e_0$ be the ramification index of $K_0/\ki$, so that the
valuations of nonzero elements of $K_0$, normalized by $\ord\theta=-1$, lie
in $e_0^{-1}\mathbb Z$.  For two nonzero coefficients $r_i$, $r_{i'}$ of
$R_n$ with $i\ne i'$, equality of $\ord(r_i\theta_N^i)$ and
$\ord(r_{i'}\theta_N^{i'})$ would give
$\ord r_i-\ord r_{i'}=(i-i')/q^N$, a nonzero number of absolute value less
than $1/e_0$ for large $n$, which is impossible.  So no cancellation occurs
in $R_n(\theta_N)$, and since $|\theta_N|>1$,
\[
\|R_n\|\le|R_n(\theta_N)| .
\]
Thus $\|R_n\|$ is negligible; dividing by $\|d_L\|^M=1$ and replacing
$g_{L,J}/d_L$ by $f_{s,J}$ with the first estimate of (R), we find that
$\|P_n(U,t,f_{s,J})\|$ is negligible, contradicting the independence of
$(U,t,f_{s,J})$.
\end{proof}

\subsection{Proof of Proposition~\ref{prop:20.1}}
Assertion (a) was proved in Section~\ref{sec:20.3}, and (c) in
Lemma~\ref{lem:20.4}.  For (b), let $i\notin J$ and let $P_{i,n}$ be the
polynomial of Section~\ref{sec:20.3}.  As $f_v-f_s$ is negligible,
$\|P_{i,n}(U,t,f_{v,J},f_{v,i})\|$ is negligible, hence zero by (c), while
its leading coefficient in the last variable stays nonzero.  So $f_{v,i}$ is
algebraic over $\Ci(t)(f_{v,J})$ and $\trdeg\le m$.  Lemma~\ref{lem:20.5}
gives $m\le e-1$, and $e\ge1$ because $\theta\in U$.  If $e=d$, take $v=s$;
then (b) and $m\le e-1=d-1$ give \eqref{eq:20.1}.  \qed

\section{Proof of Theorem~\ref{thm:I}}
\label{sec:21}

\subsection{The modular packet as an affine system}
\label{sec:21.1}
Let $x=(x_\theta,x_G,x_H,x_b,x_{11},x_{12},x_{21},x_{22})$ be variables, put
$x_\Delta=-x_H^{q-1}$, and let $A(x,t)$ be the block diagonal matrix with
blocks $A_2(x_G,x_\Delta)$, $A_2(x_G,x_\Delta)$ (the matrix of
\eqref{eq:16.4} with $\theta$ replaced by $x_\theta$) and
$(t-x_\theta^q)$, and $a(x,t)=(0,0,0,0,(t-x_\theta^q)x_b)$.  Put
$y(x)=(x_{11},x_{21},x_{12},x_{22},x_{12})$.  For $z\in\Omega$ let $\xi$ be
the tuple of Proposition~\ref{prop:16.3} and
\[
f_\xi=(Y_{11},Y_{21},Y_{12},Y_{22},V),
\]
built from $\Lambda_z$, its basis $(\pit,\pit z)$ and $\ell=\pit z$.  By
\eqref{eq:16.4} and \eqref{eq:16.6}, $\sigma f_\xi=A(\xi,t)f_\xi+a(\xi,t)$,
and $f_\xi(\theta)=y(\xi)$ because $V(\theta)=-\pit z=M_{12}$.  We verify
the hypotheses of Proposition~\ref{prop:20.1} for $s=\xi$, assuming
$\trdeg_FF(\xi)\le5$.

\emph{(G).}  A common denominator is $\mathfrak d=x_H^{q-1}$, and
$\mathfrak d(\xi^{[q^j]},\theta)=H^{(q-1)q^j}\ne0$.  The matrix $A(\xi,t)$ has
determinant $(t-\theta^q)^3/\Delta^2\ne0$.  The entries of $f_\xi$ are
analytic on $|t|\le q$ (Section~\ref{sec:16}).

\emph{(D).}  This is Corollary~\ref{cor:17.2}.

\emph{(R).}  Write $\log$ for $\log_q$ and $a_i=q^{-i}\log|\alpha_i|$
($-\infty$ if $\alpha_i=0$).  As $|\theta^{q^i}-\theta|=q^{q^i}$,
\eqref{eq:16.1} gives $a_i\le\max(a_{i-1},a_{i-2})-1+c_8q^{-i}$ with
$c_8=\max(\log^+|G|,\log^+|\Delta|)$; for $b_i=a_i+i/2$ this reads
$b_i\le\max(b_{i-1},b_{i-2})+c_8q^{-i}$, so
\[
a_i\le C_9-i/2\qquad(i\ge0),
\]
uniformly for $(G,\Delta)$ in a bounded neighbourhood.  Truncate the second
expression in \eqref{eq:16.3} for the entries of $Y$ and for $V$ after the
terms with poles at $\theta^{q},\dots,\theta^{q^L}$, and put
$d_L=\prod_{i=1}^L(1-t/\theta^{q^i})$.  Then $\|d_L\|=1$ and
$|d_L(\theta_j)|=1$ for all $j\ge0$, $d_Lf_\xi$ is approximated by
polynomials $g_L$ over $K_0$ of degree $O(L)$, and the omitted terms have
absolute value at most $q^{q^i(C_9+\log^+|w|+1-i/2)}$ on $|t|\le q$, which
for $i>L\ge L_0:=2(C_9+\max_w\log^+|w|)+4$ is at most
$q^{-q^i}\le q^{-q^{L+1}}$; by the ultrametric inequality the omitted
part has absolute value at most $q^{-q^{L+1}}\le\exp(-q^{L})$ on
$|t|\le q$, so (R) holds with $c=1$.  This holds for all $j\ge0$.

\emph{(C).}  For $v=(\theta,G',H',b',M')$ near $\xi$, let $\phi'$ be the
module $\theta+G'\tau+\Delta'\tau^2$ with $\Delta'=-H'^{q-1}$.  Its
exponential depends analytically on $(G',\Delta')$, uniformly on bounded
discs, by \eqref{eq:16.1} and the bound on $a_i$.  The zeros $\pit,\pit z$ of $e_\Lambda$ are simple, so there
are analytic choices $w_1',w_2'$ of nearby zeros of $e_{\phi'}$.
The two points $e_{\phi'}(w_i'/\theta)$ remain independent over
$F$, since the finitely many nontrivial combinations are nonzero
at the original parameter.  They form a basis of $\phi'[\theta]$,
which has $q^2$ elements.  In particular the $w_i'$ are
$A$-independent, since dividing any nontrivial relation by the
largest power of $\theta$ common to its coefficients and applying
$e_{\phi'}$ after division by $\theta$ would contradict this basis
property.

Fix $R\in|\Ci^\times|$ larger than both original period norms,
and shrink the parameter neighbourhood so that $|w_i'|<R$.
On $|X|\le R$ the rescaled series for $e_{\phi'}$ is arbitrarily
close in Gauss norm to that for $e_\Lambda$, by the uniform
coefficient bound above.  A perturbation smaller than the latter
norm preserves all indices attaining it.  Thus preparation gives
the same number of zeros counted with multiplicity.  The finitely
many zeros $a_1\pit+a_2\pit z$ there are simple, and their
deformations $a_1w_1'+a_2w_2'$ remain distinct and in the disc
after shrinking once more.  These exhaust its zeros.
For any period $w$ outside the disc, express $e_{\phi'}(w/\theta)$
in the torsion basis.  Subtracting the corresponding $F$-combination
of $w_i'$ from $w$ and dividing by $\theta$ gives a period of
norm $|w|/q$.  Repeating reaches the disc, proving that the
$w_i'$ generate the period lattice $\Lambda'$.  As $\eC'=1$, there is an
analytic local inverse $\ell_{b'}$ of $\eC$ near $\ell$ with
$\eC(\ell_{b'})=b'$.  Define $f_v=(Y',V')$ from $\phi'$, $(w_1',w_2')$ and
$\ell_{b'}$.  Then $\sigma f_v=A(v,t)f_v+a(v,t)$ (the coordinates $M'$ do not
enter $A$).

We show that, on a sufficiently small neighbourhood of $\xi$,
\begin{equation}\label{eq:21.1}
\sup_{|t|\le q}|f_v(t)-f_\xi(t)|\ \le\ C_{10}\,|v-\xi| ,
\end{equation}
where $|v-\xi|$ is the largest absolute value of a coordinate difference.
The entries of $f_v-f_\xi$ lie in the Tate algebra $\Ci\langle t\rangle$,
whose Gauss norm is the supremum on $|t|\le1$, and $|\theta|=q$; so
\eqref{eq:21.1} gives both $\|f_v-f_\xi\|\le C_{10}|v-\xi|$, which is
(C) with $\alpha=1$, and $|f_v(\theta)-f_\xi(\theta)|\le C_{10}|v-\xi|$.

\emph{The inputs are Lipschitz.}  Fix $\rho_0\in|\Ci^\times|$ with
$0<\rho_0\le1$ such that the closed polydisc $\cP_0$ of radius $\rho_0$
about $(G,\Delta)$ lies in the neighbourhood on which the bound $a_i\le
C_9-i/2$ of (R) holds, and contains no point with $\Delta'=0$.  Each
$\alpha_i$ is a polynomial in $(G',\Delta')$ over $k$, of supremum at most
$q^{q^i(C_9-i/2)}$ on $\cP_0$.  Expand $\alpha_i$ about $(G,\Delta)$.  Over
the algebraically closed field $\Ci$ the supremum on $\cP_0$ is the Gauss
norm of this expansion, so a coefficient of a monomial of degree $\kappa\ge1$
has absolute value at most $q^{q^i(C_9-i/2)}\rho_0^{-\kappa}$, and for
$(G',\Delta')\in\cP_0$
\[
|\alpha_i(G',\Delta')-\alpha_i(G,\Delta)|\ \le\
\rho_0^{-1}q^{q^i(C_9-i/2)}\,|(G',\Delta')-(G,\Delta)| .
\]
Moreover $|\Delta'-\Delta|=|H'^{q-1}-H^{q-1}|\le|H'-H|\max(|H|,|H'|)^{q-2}$.
The periods $w_1',w_2'$ are analytic functions of $(G',\Delta')$, so by the
same expansion argument on a smaller polydisc they satisfy $|w_i'-w_i|\le
c\,|v-\xi|$, and $|w_i'|\le c_w$ for a constant $c_w\ge1$.  Finally
$\eC(\ell_{b'}-\ell)=b'-b$ by additivity, and $\ell_{b'}-\ell$ is small, so
$|\ell_{b'}-\ell|=|b'-b|$ because $\eC$ is an isometry on $|x|<|\pit|$.
After shrinking the neighbourhood, all the differences above are at most
$c\,|v-\xi|\le1$.

\emph{The series.}  Write $\alpha_i'=\alpha_i(G',\Delta')$ and let
$\alpha_i^C$ be the coefficients of $\eC$.  By \eqref{eq:16.3}, each entry of
the first row of $Y_v$ is
$-w'+\sum_{i\ge1}(t-\theta)\alpha_i'w'^{q^i}/(\theta^{q^i}-t)$, each entry
of the second row is
$\sum_{i\ge0}(\alpha_i'w'^{q^i})^q/(\theta^{q^{i+1}}-t)$, with $w'=w_1'$ or
$w_2'$, and
$V_v=-\ell_{b'}+\sum_{i\ge1}(t-\theta)\alpha_i^C\ell_{b'}^{q^i}/(\theta^{q^i}-t)$;
the entries of $f_\xi$ are the same expressions at $\xi$.  On $|t|\le q$ we
have $|t-\theta|\le q$ and $|\theta^{q^i}-t|=q^{q^i}$ for $i\ge1$.  Put
$T_i(v)=\alpha_i'w'^{q^i}$.  As $w'^{q^i}-w^{q^i}=(w'-w)^{q^i}$,
\[
T_i(v)-T_i(\xi)=(\alpha_i'-\alpha_i)w'^{q^i}+\alpha_i(w'-w)^{q^i},
\]
so, as $c|v-\xi|\le1$,
\[
|T_i(v)-T_i(\xi)|\ \le\ c'\,q^{q^i(C_9+\log c_w-i/2)}\,|v-\xi| ,
\]
and the factor $q^{q^i(C_9+\log c_w-i/2)}$ is bounded uniformly in $i$ by a
constant $B_1$ and tends to $0$ doubly exponentially.  Shrinking the
neighbourhood so that $c'B_1|v-\xi|\le1$, also
$|T_i(v)^q-T_i(\xi)^q|=|T_i(v)-T_i(\xi)|^q\le|T_i(v)-T_i(\xi)|$.  Likewise
$|\alpha_i^C(\ell_{b'}^{q^i}-\ell^{q^i})|=|\alpha_i^C|\,|b'-b|^{q^i}\le
|\alpha_i^C|\,|v-\xi|$, and $|\alpha_i^C|\le1$.  Hence every term of the
difference of the two series is analytic on $|t|\le q$ (its pole lies at
$\theta^{q^i}$ or $\theta^{q^{i+1}}$, of absolute value at least $q^q>q$),
with supremum there at most $C_{10}|v-\xi|$, where
$C_{10}=q\max(c,c'B_1,1)$; the terms with $i=0$ are $-(w'-w)$,
$-(\ell_{b'}-\ell)$ and $(w'^q-w^q)/(\theta^q-t)$, which obey the same
bound.  Both series converge uniformly on $|t|\le q$, by the bound on the
$a_i$ in (R), so the ultrametric inequality gives~\eqref{eq:21.1}.

Finally, Proposition~\ref{prop:16.2} for $\phi'$ gives
$H''$ with $H''^{q-1}=-\Delta'=H'^{q-1}$ and $H''\det Y_v(\theta)=-\pit$;
the ratio $H''/H'=-\pit/(H'\det Y_v(\theta))$ lies in $F^\times$, is
continuous at $\xi$ by \eqref{eq:21.1}, and equals $1$ at $\xi$; as
distinct elements of $F^\times$ are at distance $1$, it equals $1$ near
$\xi$, so
\begin{equation}\label{eq:21.2}
H'\det Y_v(\theta)=-\pit .
\end{equation}
By Lemma~\ref{lem:19.3} we may shrink the neighbourhood so that every
$b'$ in it is not Carlitz torsion.

\subsection{Reduction to one case}
Let $z\in\Omega$ and $d=\trdeg_FF(\xi)$.  Suppose $d\le5$, apply
Proposition~\ref{prop:20.1} to $s=\xi$, and let $e,m,v$ be as there.  The
lattice $\Lambda'$ attached to $v$ and the logarithm $\ell_{b'}$ satisfy the
hypotheses of Proposition~\ref{prop:19.2}, so
$\cD(v):=\trdeg_{\Ci(t)}\Ci(t)(f_v)\in\{3,5\}$, with $\cD(v)=5$ unless
$\Lambda'$ has CM.  Hence
\begin{equation}\label{eq:21.3}
3\le\cD(v)\le m\le e-1\le d-1 .
\end{equation}

\emph{CM points.}  If $z$ is quadratic over $k$, then $j(z)$ is algebraic
(Lemma~\ref{lem:18.1}(c)), so $G$ and $H$ contribute at most one to the
transcendence degree, and $\pit$ is algebraic over $k(G,H,E)$
(Lemma~\ref{lem:18.1}(e)); by Proposition~\ref{prop:16.3}, $d\le4$.  By
\eqref{eq:21.3}, $e\ge4$, so $e=d=4$.  Thus at a CM point the case $e<d$
does not occur, and
\begin{equation}\label{eq:21.4}
\trdeg_kk(\pit,z,b,G,H,E)=3 .
\end{equation}

\emph{Non-CM points.}  If $z$ is not quadratic and $d\le5$: if $e=d$, then
$v=\xi$ and \eqref{eq:20.1} with $\cD(\xi)=5$ gives $d\ge6$, a
contradiction.  If $e<d$, \eqref{eq:21.3} forces
\begin{equation}\label{eq:21.5}
d=5,\qquad e=4,\qquad m=3,\qquad \cD(v)=3,
\end{equation}
and every nearby lattice $\Lambda'=\Lambda'_n$ has CM.  We now show that
\eqref{eq:21.5} is impossible.

\subsection{The CM plane at the leg}
Assume \eqref{eq:21.5}.  Write $v=(\theta,G',H',b',M')$, where $M'$ are
the replacement coordinates, and $M^{\rm an}=Y_v(\theta)$.  Both $M'-M$
and $M^{\rm an}-M$ are negligible, the first by
Proposition~\ref{prop:20.1}(a) and the second by \eqref{eq:21.1}, as
$v-\xi$ is negligible; and
\begin{equation}\label{eq:21.6}
H'\det M'=M'_{11},\qquad H'\det M^{\rm an}=-\pit:
\end{equation}
the first is a polynomial relation of $\xi$ (by \eqref{eq:16.7}),
transferred by Proposition~\ref{prop:20.1}(a), and the second is
\eqref{eq:21.2}.  Let $\cL'(t)$ and $\cL'(\theta)$ be the planes of
Lemma~\ref{lem:18.1}(d) for $\phi'$.

\begin{lemma}\label{lem:21.1}
$M'\in\cL'(\theta)$.
\end{lemma}

\begin{proof}
\emph{A projection.}  The five functions $f_v$ lie in the three-dimensional
space $\cL'(t)\times\Aff^1$ and have transcendence degree three over
$\Ci(t)$.  As the linear system defining $\cL'(t)$ has rank two at
$\theta$, there are two matrix coordinates, together with the fifth
coordinate forming a set $J_0$ of three indices, such that projection to
$J_0$ is an isomorphism on $\cL'(t)\times\Aff^1$ near $t=\theta$; the
other two coordinates satisfy
$f_{v,i}=\sum_{j\in J_0}l_{ij}(t)f_{v,j}$ with $l_{ij}\in\Ci(t)$ regular at
$\theta$, by Lemma~\ref{lem:18.1}(d).  As there are finitely many choices we
fix $J_0$ along $\cU$; the $f_{v,j}$, $j\in J_0$, are algebraically
independent over $\Ci(t)$.

\emph{Independence at the scales.}  The tuple $(U,t,(f_{\xi,j})_{j\in J_0})$
is independent at the scales: otherwise a nonzero moderate $P_n$ would
have $\|P_n(U,t,f_{\xi,J_0})\|$ negligible, hence
$\|P_n(U,t,f_{v,J_0})\|$ negligible, hence $P_n(U,t,f_{v,J_0})=0$ by
Proposition~\ref{prop:20.1}(c); but $P_n$ is nonzero as a polynomial over
$F[U,t]$, and $U,t$ are algebraically independent, contradicting the
algebraic independence of $f_{v,J_0}$.

\emph{Equations for the linear forms.}  Since $m=3$ is maximal, for each
$i\notin J_0$ there is a nonzero moderate
$P_i(U,t,X_{J_0},X_i)$ with negligible value at $f_\xi$; by
Proposition~\ref{prop:20.1}(c) it vanishes at $f_v$, and substituting
$f_{v,i}=\sum l_{ij}f_{v,j}$ gives the identity
$P_i(U,t,X_{J_0},\sum_jl_{ij}(t)X_j)=0$ in $\Ci(t)[X_{J_0}]$.  Divide the
coefficients of $P_i$ (a polynomial in the $X$-variables over $F[U,t]$) by
the largest power of $t-\theta$ dividing all of them; this is legitimate
because $\theta$ is one of the independent coordinates of $U$, so $t-\theta$
is prime in $F[U,t]$.  Setting $t=\theta$, which is allowed as the $l_{ij}$
are regular there, gives a nonzero $\overline P_i\in F[U][X_{J_0},X_i]$ of
moderate degree with
\[
\overline P_i\Bigl(U,X_{J_0},\sum_jl_{ij}(\theta)X_j\Bigr)=0 .
\]
Choose three linearly independent vectors $a_1,a_2,a_3\in F[\theta]^3$ of
moderate degree with $\overline P_i(U,a_\rho,X_i)\ne0$ as a polynomial in
$X_i$: a nonzero coefficient of $\overline P_i$ in $X_i$ cannot vanish on a
grid of distinct powers of $\theta$ larger than its degree, and at each
step one multiplies it by a linear form vanishing on the span of the vectors
already chosen.  Then $y_\rho=\sum_jl_{ij}(\theta)(a_\rho)_j$ is a root of
the nonzero polynomial $\overline P_i(U,a_\rho,X_i)$ over $F[U]$, and
inverting the matrix of the $a_\rho$ (whose determinant is a nonzero element
of $F[\theta]$) expresses the $l_{ij}(\theta)$ as moderate rational
expressions in $U$ and the $y_\rho$.  So Lemma~\ref{lem:20.2} applies to
$(v,y_1,y_2,y_3)$ over $U$.

\emph{Exactness.}  The linear forms $X_i-\sum_jl_{ij}(\theta)X_j$ vanish at
the true leg values $f_v(\theta)=(M^{\rm an},-\ell_{b'})$, since
$f_v(t)\in\cL'(t)\times\Aff^1$.  The replacement leg values $(M',M'_{12})$
differ from these by a negligible amount, because $M'_{12}-M_{12}$,
$M^{\rm an}-M$ and $\ell_{b'}-\ell$ are negligible and $M_{12}=-\ell$ (for
the last two see \eqref{eq:21.1} and $|\ell_{b'}-\ell|=|b'-b|$ in
Section~\ref{sec:21.1}).
The coefficients $l_{ij}(\theta)$ have bounded size: each $y_\rho$ is a root
of a polynomial of moderate degree over $F[U]$ whose leading coefficient is
a nonzero polynomial in $U$, hence not negligible, so $|y_\rho|$ has bounded
size, and the matrix of the $a_\rho$ has determinant a nonzero element of
$F[\theta]$, of absolute value at least $1$.  So the linear forms take
negligible values at $(M',M'_{12})$; multiplied by that determinant these
are moderate polynomial values at $(v,y_1,y_2,y_3)$ over $U$, and they vanish
by Lemma~\ref{lem:20.2}.  These are the equations of $\cL'(\theta)\times
\Aff^1$.
\end{proof}

\subsection{An actual nearby CM point}
The module $\phi'$ has CM, so $j(\phi')$ is algebraic over $k$.  Choose
$r\in\Ci^\times$ with $r^{q+1}=H'$ and put $D_r=\diag(r,r^q)$,
$G_*=r^{1-q}G'$ and $\cL_*=D_r\cL'(\theta)$.  The module $\phi'$ scaled by
$r$ is $\theta+G_*\tau-\tau^2$, with $G_*^{q+1}=-j(\phi')$, so $G_*\in\kbar$.
For a lattice scaled by $r$ the matrix $Y$ is multiplied on the left by
$D_r$, so its plane is $D_r\cL'$; as this module has algebraic coefficients
and CM by an algebraic multiplier, its matrix $T(t)$ has entries in
$\kbar(t)$ and $\cL_*$ is defined over $\kbar$.  Put $M_*=rD_rM'$.  By
Lemma~\ref{lem:21.1}, $M_*\in\cL_*$, and by the first identity in
\eqref{eq:21.6},
\[
\det M_*=r^2\cdot r^{q+1}\det M'=r^2H'\det M'=r^2M'_{11}=(M_*)_{11}.
\]
Consider
\[
\cS_*=\{N\in\cL_*:\ \det N=N_{11},\ N_{11}\ne0\}.
\]
On the open subset of $\mathbb{P}(\cL_*)\cong\mathbb{P}^1$ where
$N_{11}\det N\ne0$, each line contains exactly one point of $\cS_*$, namely
$(N_{11}/\det N)N$; so $\cS_*$ is an irreducible curve over $\kbar$,
nonempty because $M_*\in\cS_*$.  The morphism
\[
\Phi\colon\Gm\times\Aff^1\times\cS_*\to\Aff^8,\qquad
(r,b',N)\mapsto\bigl(\theta,\ r^{q-1}G_*,\ r^{q+1},\ b',\ r^{-1}D_{1/r}N\bigr)
\]
is defined over $\kbar$ and maps $(r,b',M_*)$ to $v$.  Since
$\trdeg_FF(v)=e=4$ and $\theta\in v$, we have $\trdeg_{\kbar}\kbar(v)=3$;
and $\kbar(r,b',M_*)$ is algebraic over $\kbar(v)$.  So $(r,b',M_*)$ is a
generic point over $\kbar$ of the irreducible threefold
$\Gm\times\Aff^1\times\cS_*$, and every polynomial relation over $\kbar$
satisfied by $v$, pulled back by $\Phi$, is a regular function on the threefold vanishing at a
generic point, hence vanishes identically on it.

Let $P$ be the polynomial of Corollary~\ref{cor:17.2}.  Since
$z=M_{12}/M_{11}$ and $E=HM_{21}/M_{11}$, the relation \eqref{eq:17.2}
is, after multiplication by a power of $M_{11}$, a polynomial relation of
$\xi$; it holds at $v$ by Proposition~\ref{prop:20.1}(a), and as
$M'_{11}\ne0$,
\begin{equation}\label{eq:21.7}
P\Bigl(\theta,\frac{M'_{12}}{M'_{11}},b',G',H',\frac{H'M'_{21}}{M'_{11}}
\Bigr)=0 .
\end{equation}
Now put $z'=w_2'/w_1'$ and $\lambda=\pit/w_1'$.  The lattice $\Lambda'$ has
CM, so $z'$ is quadratic over $k$, and $z'\in\Omega$; as $w_i'-w_i$ is
negligible, $z'-z$ is negligible.  The lattice $\lambda\Lambda'=
\pit(A+Az')$ has normalized data
\[
G^0=\lambda^{1-q}G',\quad H^0=\lambda^{-q-1}H',\quad M^0=D_\lambda M^{\rm an},
\quad b^0=\eC(\pit z'),
\]
and the second identity in \eqref{eq:21.6} gives
$H^0\det M^0=H'\det M^{\rm an}=-\pit=M^0_{11}$; so these are exactly
$G(z')$, $H(z')$, $M(z')$ and $b(z')$.  Put $r_0=r/\lambda$ and
$N_0=r_0D_{r_0}M^0=r_0D_rM^{\rm an}\in\cL_*$.  Then $r_0^{q+1}=H^0$, and
$\det N_0=r_0^2H^0\det M^0=r_0^2M^0_{11}=(N_0)_{11}\ne0$, so
$N_0\in\cS_*$, and $\Phi(r_0,b^0,N_0)=(\theta,G^0,H^0,b^0,M^0)$.  Pulling
back \eqref{eq:21.7} and evaluating at this point, then using
Proposition~\ref{prop:16.3} at $z'$, gives
\[
P\bigl(\theta,z',b(z'),G(z'),H(z'),E(z')\bigr)=0 .
\]
As $z'$ is quadratic and $z$ is not, $z'\ne z$; and $z'=z'_n$ tends to $z$.
This contradicts the isolation of $z$ in Corollary~\ref{cor:17.2}.  So
\eqref{eq:21.5} is impossible, and $d\ge6$ at every non-CM point.

\subsection{Conclusion}
\label{sec:21.5}
\emph{Proof of Theorem~\ref{thm:I}.}  At a non-CM point, $d\ge6$ means
$\trdeg_kk(\pit,z,b,G,H,E)\ge5$, which is (i); removing $\pit$ and $z$
lowers the transcendence degree by at most two, so
$\trdeg_kk(b,G,H,E)\ge3$.  At a CM point, \eqref{eq:21.4} holds, and
$z$ and (by Lemma~\ref{lem:18.1}(e)) $\pit$ are algebraic over $k(b,G,H,E)$,
so $\trdeg_kk(b,G,H,E)=3$.  As $b=u^{-1}$, $G=g$ and $H/h\in F^\times$, this
proves \eqref{eq:1.1}.  If $j(z)$ is algebraic, the relation
$G^{q+1}=-jH^{q-1}$ gives the upper bound three, proving (ii).  If $u(z)$
is algebraic, \eqref{eq:1.1} forces $E(z),g(z),h(z)$ to be algebraically
independent, proving (iii).  For (iv): by Lemma~\ref{lem:17.1} every
nonzero polynomial over $k$ in $b,G,H,E$ gives an analytic function on
$\Omega$ that is not identically zero, with finitely many zeros on each
$\Omega_n$; as $k$ is countable, the union of these zero sets is countable.
\qed

\emph{Proof of Corollary~\ref{cor:I.1}.}  The field
$\mathbb{F}_{q^2}$ is not contained in $\ki$, so $\zeta\in\Omega$, and the
lattice $\Lambda=\pit(A+A\zeta)$ is stable under multiplication by $\zeta$.
By Lemma~\ref{lem:18.1}(a),
$U_\zeta(e_\Lambda(X))=e_\Lambda(\zeta X)=\zeta e_\Lambda(X)$, the last
equality because $\zeta\Lambda=\Lambda$; as $e_\Lambda$ is surjective,
$U_\zeta$ is the scalar $\zeta$.  So
$\phi_\theta$ commutes with the scalar $\zeta$, which gives
$G(\zeta^q-\zeta)=0$, hence $g(\zeta)=0$.  Then \eqref{eq:16.1} gives
$\alpha_i=0$ for odd $i$, so only the exponents $q^{i+1}$ with $i+1$ odd
occur in $F_\Lambda$, and $\zeta^{q^{i+1}}=\zeta^q$ for those; hence
$F_\Lambda(\zeta X)=\zeta^qF_\Lambda(X)$ and $\eta_2=\zeta^q\eta_1$.  By
\eqref{eq:16.7} and Proposition~\ref{prop:16.3},
$E(\zeta)=-1/(\pit(\zeta^q-\zeta))$.  By Theorem~\ref{thm:I}(ii),
$\trdeg_kk(u,E,g,h)(\zeta)=3$; as $g(\zeta)=0$ and $E(\zeta)$ and $\pit$
are algebraic over each other, $\trdeg_kk(\pit,u(\zeta),h(\zeta))=3$.
\qed

\emph{A second route to Theorem~\ref{thm:I}(i).}  For the system of Section~\ref{sec:21.1}, append the
constant coordinate $1$ to $f_\xi$ and use the matrix
$C_{\rm aff}(x,t)$ of Section~\ref{sec:20}.  Its determinant
at $\xi$ is $(t-\theta^q)^3/\Delta^2$.  By inverting the blocks
in \eqref{eq:16.4} and the last affine block, the matrix and
its inverse have common denominator
$x_H^{q-1}(t-x_\theta^q)$.  At $\xi$ this is nonzero for every
$t=\theta^{1/q^i}$, $i\ge0$, since $H\ne0$ and $|\theta|>1$.
Thus the marking is good and we have a regular parameter
presentation in the sense of Definition~\ref{def:4.1}.
Our solution is analytic on $|t|\le q$, which contains the
whole backward orbit, so its continuation gives the ordinary
values there.  The observations at $\theta$ are
$(M_{11},M_{21},M_{12},M_{22},M_{12},1)$ by
\eqref{eq:16.5} and \eqref{eq:16.6}.  Adjoining them to $\xi$
does not change the dimension of its locus over $\Fq$.
Apply the inequality~\eqref{eq:4.4} of Theorem~A on the projective
line with this locus as $X_0$; the proof of Theorem~A is in
Appendix~\ref{sec:B}.  The incidence germ contains the
given point, so its dimension is nonnegative.  Dropping this
term gives \eqref{eq:20.1} at $s=\xi$ for every $z\in\Omega$,
without requiring $e=d$.  Together with
Lemma~\ref{lem:19.3}, Proposition~\ref{prop:19.2} and the
non-CM criterion of Lemma~\ref{lem:18.1}(b), this gives
Theorem~\ref{thm:I}(i) by a second route.

\section{The Drinfeld modular function}
\label{sec:22}

Besides Theorem~A, Fact~\ref{fact:10.6} and the
results of Sections~\ref{sec:10} to~\ref{sec:15}, we use the
analytic description of $\Omega$ and the lattices $A+Az$
\cite[(2.1)--(2.6), (5.1)--(5.2), Proposition~5.4 and
Examples~5.9--5.10]{Gek88}.  For the analytic implicit function theorem
over $\Ci$, apply the inverse function theorem to
$(x,y)\mapsto(x,F(x,y))$ at a point where the derivative in $y$
is invertible, shrinking the ball as in
\cite[Theorem~2.4 and Remark~2.5(d)]{Glo08}.
On the connected normal rigid space $\Omega$, the identity theorem
applies on any nonempty admissible open
\cite[Lemma~2.1.4]{Con99}.

In a pure $d$-dimensional analytic germ, every component cut out by
$\ell$ equations has dimension at least $d-\ell$.  Indeed the local
rings are excellent \cite[Theorem~1.1.3]{Con99}, so this follows on
each component by catenarity and Krull's height theorem
\cite[Tag~0BBZ]{Stacks}.  At a $\Ci$-point of an algebraic variety
the analytic and algebraic local dimensions agree by comparison of
completions \cite[Lemma~5.1.2(2)]{Con99}.

\subsection{Normalized rank-two modules}

For $z\in\Omega$ the lattice $\Lambda_z=A+Az$ is discrete of rank two, and its
Drinfeld module is $\theta+g(z)\tau+\Delta(z)\tau^2$ with $g,\Delta$ analytic on
$\Omega$ and $\Delta$ nowhere zero; $j=g^{q+1}/\Delta$.  Near a given point choose
an analytic $c(z)$ with $c^{q^2-1}=\Delta(z)$, possible because $q^2-1$ is prime
to $p$.  The lattice $c\Lambda_z$ has the module
\[
  \phi_b=\theta+b\tau+\tau^2,\qquad b=b(z)=g(z)c(z)^{1-q},\qquad
  b^{q+1}=j(z),
\]
with the period basis $\lambda=c$, $\mu=cz$.  For $b\in\Ci$ we write $e_b$,
$F_{b,1}$ for the exponential and the quasi-periodic function of $\phi_b$, and
for a period $\omega$ put $\eta_\omega=F_{b,1}(\omega)$, $\eta=\eta_\lambda$,
$\nu=\eta_\mu$.
We use Lemma~\ref{lem:12.2} over the coefficient field in question.
For $\phi_b$ the series calculations of Lemma~\ref{lem:10.3}
and the shifted system of Proposition~\ref{prop:13.1} apply with
$b$ among the coefficient data. The affine change of variables is
over $\kbar(b,\alpha)$, and the convergence and inverse calculations
use only $\kappa_2=1$ and the prescribed marking. In
Lemma~\ref{lem:10.4}(a)--(b) one includes the coefficients of
any morphism and its target in the coefficient field, as is clear
from the substitution and elimination in \eqref{eq:10.2}.
From Remark~\ref{rem:15.3} we use only the determinant identity.
Indeed, for $c_0^{q-1}=-1$ the quotient
$\det U_{\phi_b}/(c_0G_C)$ is fixed by $\sigma$ and nonzero by
Lemma~\ref{lem:12.2}(a), hence lies in $\QT^\times$ by
Lemma~\ref{lem:15.1}.

\begin{lemma}
\label{lem:22.1}
Let $z\in\Omega$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item $\End(\phi_{b(z)})=A$ if and only if $z$ is not quadratic over $k$.
\item For non-quadratic $z,z'\in\Omega$ the modules $\phi_{b(z)}$, $\phi_{b(z')}$
are isogenous if and only if $z'=\gamma z$ for some $\gamma\in\GL_2(k)$.
\item If $z$ is not quadratic, then $b(z)\ne0$.
\end{enumerate}
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:15.10}(b), whose proof of the last assertion uses only
Fact~\ref{fact:10.1}(b) and so applies over $\Ci$, $E_{\phi_b}$ is the
stabilizer of $k+kz$ in $\Ci$.
If
$x\notin k$ stabilizes it, then $x=a+\beta z$ and $xz=c'+dz$ with $a,\beta,c',d\in k$
and $\beta\ne0$, so $\beta z^2+(a-d)z-c'=0$; conversely, if $z$ is quadratic,
$k(z)$ stabilizes $k+kz$.  If $E_{\phi_b}=k$, then $\End(\phi_b)=A$, since it is
integral over the integrally closed ring $A$.  This gives (a).  By
Fact~\ref{fact:10.1}(b), isogenous modules have homothetic rational period
spaces, and $x(k+kz)=k+kz'$ means $z=\gamma z'$ with $\gamma\in\GL_2(k)$; this gives
(b).  If $b=0$, then $\phi_b=\theta+\tau^2$ has endomorphisms by $\mathbb F_{q^2}$
(Proposition~\ref{prop:15.2}), so $z$ is quadratic by (a).
\end{proof}

Write $U_b=(\bG_\lambda\ \bG_\mu)$, with $\bG=(f^{(1)},f^{(2)})^{\mathsf t}$ for
$\phi_b$, and $\cA_b=\begin{pmatrix}0&1\\t-\theta^q&-b^q\end{pmatrix}$.  Then
$\sigma U_b=\cA_bU_b$, and by Lemma~\ref{lem:10.3}(d), with $e_b(\omega)=0$,
\begin{equation}\label{eq:22.1}
  U_b(\theta)=\begin{pmatrix}\eta&\nu\\-\lambda-b\eta&-\mu-b\nu\end{pmatrix},
  \qquad k\bigl(b,U_b(\theta)\bigr)=k(b,\lambda,\mu,\eta,\nu).
\end{equation}

\emph{Continuation in the coefficient.}  The coefficients $c_l(b)$ of
$e_b(x)=\sum_lc_l(b)x^{q^l}$ are determined by
$(\theta^{q^l}-\theta)c_l=bc_{l-1}^q+c_{l-2}^{q^2}$, and the series converge locally
uniformly in $b$.  Indeed, for $B>0$ put $M_l=\sup_{|b|\le B}|c_l(b)|$, with
$c_0=1$ and $c_{-1}=0$.  Since $|\theta^{q^l}-\theta|=q^{q^l}$ for $l\ge1$, the
recursion gives $M_l\le q^{-q^l}\max(BM_{l-1}^q,M_{l-2}^{q^2})$.  Put
$\gamma_l=q^{-l}\log_qM_l$, with $\log_q0=-\infty$, and
$\beta=\log_q^+(B)/(q-1)$.  Then
$\gamma_l\le-1+\max(q^{-l}\log_q^+B+\gamma_{l-1},\gamma_{l-2})$, and induction on
$l\ge1$, from $\gamma_0=0$ and $\gamma_{-1}=-\infty$, gives $\gamma_l\le\beta(1-q^{-l})-\lceil l/2\rceil$, so
$\gamma_l\le\beta-\lceil l/2\rceil$.  Hence $\sum_lM_lR^{q^l}$ converges for
every $R>0$, so $\sum_lc_l(b)x^{q^l}$ converges uniformly on $|b|\le B$,
$|x|\le R$.  As each $c_l$ is a polynomial in $b$, the map
$(b,x)\mapsto e_b(x)$ is analytic.  Since $\partial_xe_b(x)=1$, a period $\omega$ of $\phi_b$
continues by the implicit function theorem to an analytic family $\omega(b')$ of
periods of $\phi_{b'}$ for $b'$ near $b$.  Since
$f_\omega(t)=\sum_lc_l(b)\omega^{q^l}/(\theta^{q^l}-t)$ for $|t|<|\theta|$, the
twisted functions $f^{(j)}_{\omega(b')}$, $j\ge1$, depend analytically on $b'$,
uniformly on the closed disc of radius $|\theta|$.  Consequently the estimate in
the proof of Proposition~\ref{prop:13.1}(b) holds uniformly for $b'$ near $b$,
and the branch of the system $\sigma U=\cA_{b'}U$ defined by the local Frobenius
continuation at the parameter $b'$ is $U_{b'}$, built from the continued periods,
since $U_{b'}$ is a solution within $M_{b'}^{-1/(q-1)}$ of the seed for $b'$
near $b$, and the proof of Proposition~\ref{prop:13.1}(b) shows that the
solution in that ball is unique.  In detail, with $M_{b'}$, $\Delta_{b'}$ and
the seed $H_{b'}$ at the parameter $b'$ as in that proof, and $H=H_b$: the norm
$\|U_{b'}-H_{b'}\|$ tends to $\|U_b-H\|<M_b^{-1/(q-1)}$ as $b'\to b$, by the
uniform dependence just stated, and $M_{b'}$ depends continuously on $b'$, so
$\|U_{b'}-H_{b'}\|<M_{b'}^{-1/(q-1)}$ for $b'$ near $b$.  The estimate in that
proof gives $\|g_{b'}-H_{b'}\|\le\|\Delta_{b'}\|<M_{b'}^{-1/(q-1)}$ for the
branch $g_{b'}$.  So the two solutions $U_{b'}$ and $g_{b'}$ of
$g=\cA_{b'}^{-1}\sigma g$ are at distance less than $M_{b'}^{-1/(q-1)}$, and by
the uniqueness proved there they coincide.

\begin{lemma}
\label{lem:22.2}
Put $L=\lambda\nu-\mu\eta$.  Then $L=\det U_b(\theta)=\kappa\pit$ with
$\kappa\in\kbar^\times$, and for two modules $\phi_b,\phi_{b'}$ the quotient
$\det U_b/\det U_{b'}$ lies in $\QT^\times$.  If the period basis is continued
analytically as $b$ varies, $\kappa$ is locally constant.
\end{lemma}

\begin{proof}
The first equality is \eqref{eq:22.1}.  By Remark~\ref{rem:15.3},
$\det U_b=c_0Q_b(t)G_C$ with $c_0^{q-1}=-1$ and $Q_b\in\QT^\times$; evaluating at
$\theta$ gives $L=-c_0Q_b(\theta)\pit$ with $Q_b(\theta)\in k^\times$.
Fix $c_0$ once for the neighbourhood. Along the continued periods
the entries of $U_{b'}$ vary continuously in the Gauss norm
by uniform convergence on the larger closed disc above.
Thus $\det U_{b'}/(c_0G_C)$ varies continuously in the Gauss field,
since the divisor is fixed and nonzero. Each quotient lies in
$\QT^\times$ after shrinking so that the determinants remain
nonzero. Every nonzero polynomial over $\Fq$ has Gauss norm one,
and the same holds for each nonzero rational function over $\Fq$.
Distinct elements of $\QT$ therefore have distance one.
It follows that $Q_{b'}=Q_b$ near $b$, and hence that $\kappa$
is locally constant.
\end{proof}

\subsection{The jet of the modular function in period coordinates}

\begin{lemma}
\label{lem:22.3}
There are $A_b(u),B_b(u)\in k(b)[[u]]$ with $A_b(0)=1$, $B_b(0)=0$, $[u]A_b=0$ and
$[u]B_b=-1$, such that for every period $\omega$ of $\phi_b$, continued
analytically,
\[
  \omega(b+u)=A_b(u)\,\omega+B_b(u)\,\eta_\omega .
\]
\end{lemma}

\begin{proof}
Write $f_{\omega(b+u)}(t)=\sum_{m\ge0}F_m(t)u^m$ for the generating function of the
continued period on $\phi_{b+u}$.  Its coefficient twist sends $u^a$ to $u^{qa}$, so
the identity $(t-\theta)f_\omega=bf^{(1)}_\omega+f^{(2)}_\omega$ of
Lemma~\ref{lem:10.3}(b) on $\phi_{b+u}$ gives
\[
  (t-\theta)F_m=b\,\mathbf 1_{q\mid m}F_{m/q}^{(1)}
  +\mathbf 1_{q\mid m-1}F_{(m-1)/q}^{(1)}+\mathbf 1_{q^2\mid m}F_{m/q^2}^{(2)},
\]
and for $m\ge1$ the indices on the right are smaller than $m$.  By induction,
each positive twist of each $F_m$ is a combination of positive twists of
$F_0=f_\omega$ with coefficients rational in $t$ and $b$ over $k$ and regular at
$t=\theta$, and each $F_m$, $m\ge1$, is $(t-\theta)^{-1}$ times such a
combination.  The function
$(\theta-t)f_{\omega(b+u)}(t)=\omega(b+u)+(\theta-t)\sum_{l\ge1}c_l(b+u)\,
\omega(b+u)^{q^l}/(\theta^{q^l}-t)$ is analytic in $(t,u)$ near $(\theta,0)$, so
its Taylor coefficients in $u$ may be evaluated at $t=\theta$.
Since $\omega=\lim_{t\to\theta}(\theta-t)f_\omega(t)$, the coefficient of
$u^m$ in $\omega(b+u)$ is the value at $\theta$ of $(\theta-t)F_m$, a $k(b)$-linear
combination of values $F_{b,j}(\omega)=f^{(j)}_\omega(\theta)$, $j\ge1$.  These lie in
$k(b)\omega+k(b)\eta_\omega$, by Lemma~\ref{lem:10.3}(d) and the twists of the
identity above at $t=\theta$, and the coefficients do not depend on $\omega$.  For
$m=1$, $(t-\theta)F_1=F_0^{(1)}$, which gives $[u]\omega(b+u)=-\eta_\omega$.
\end{proof}

For $q=2$ the recursion gives $F_2=bF_0^{(2)}/((t-\theta)(t-\theta^q))$ and
$[u^2]B_b=-b^2/(\theta^q-\theta)$, while for $q>2$, $F_2=0$; the extra term in
characteristic two is genuine, and the proof does not use its vanishing.

Put $X=\eta/\lambda$, $R=\lambda^2/(s_0L)$ and $T_b(u)=B_b(u)/A_b(u)=-u+O(u^2)$.
Applying Lemma~\ref{lem:22.3} to $\lambda$ and $\mu$ and taking the ratio gives
\begin{equation}\label{eq:22.2}
  z(b+u)-z(b)=\frac{L}{\lambda^2}\,\frac{T_b(u)}{1+XT_b(u)},\qquad
  \frac{dz}{db}=-\frac{L}{\lambda^2}\ne0 ,
\end{equation}
so $b\mapsto z(b)=\mu(b)/\lambda(b)$ is a local analytic isomorphism.  For $z'$
near $z$ the period basis $c(z'),c(z')z'$ of $\phi_{b(z')}$ is near
$(\lambda,\mu)$, so by the uniqueness in the implicit function theorem it is
the continued basis at $b(z')$, and $z(b(z'))=z'$; hence $z\mapsto b(z)$ and
$b\mapsto z(b)$ are inverse local branches, and $b$ is a local analytic
coordinate on $\Omega$.

\begin{proposition}
\label{prop:22.4}
Let $T_b^{-1}$ denote the compositional inverse and define $C_\ell(b)$ by
\[
 (b+T_b^{-1}(V))^{q+1}=b^{q+1}+\sum_{\ell\ge1}C_\ell(b)V^\ell .
\]
Then $C_\ell(b)\in k[b]$ and for every $m\ge1$
\[
 J_m(z)=R^mP_m(b,X),\qquad
 P_m(b,X)=\sum_{\ell=1}^m\binom{m-1}{\ell-1}C_\ell(b)X^{m-\ell}.
\]
The coefficient of $X^{m-1}$ is $-b^q$. Thus the degree in $X$ is
$m-1$ over the rational function field $k(b)$ and at every
specialization with $b\ne0$. At $b=0$ the first $q$ polynomials
vanish and $P_{q+1}(0,X)=1$. For $m\ge q+1$ the degree there is at
most $m-q-1$, with equality precisely when $\binom{m-1}{q}\ne0$ in $k$
(taking the degree of zero to be $-\infty$).
In particular $J_1=-b^qR$. As functions on $\Omega$, all $J_m$
are algebraic over $k(j,J_1,J_2)$.
\end{proposition}

\begin{proof}
In the recursion of Lemma~\ref{lem:22.3}, positive twists introduce
only denominators $t-\theta^{q^a}$ with $a\ge1$. For the untwisted
residue the factor $t-\theta$ cancels. At $t=\theta$ the reduction
to $\omega,\eta_\omega$ uses $f_\omega^{(2)}(\theta)=-\omega-b\eta_\omega$
and solves each twisted equation for its highest twist, of coefficient
one. Thus the coefficients of $A_b,B_b$ can be taken in $k[b]$.
Division by $A_b$ and reversion of $T_b$ use only the units $1$ and
$-1$ as constant and linear coefficients, respectively.
Put $w=z+\epsilon/s_0$ and let $u$ be the corresponding increment of $b$.  By
\eqref{eq:22.2}, $\epsilon/s_0=(L/\lambda^2)T/(1+XT)$ with $T=T_b(u)$, that is,
$T=R\epsilon/(1-XR\epsilon)$.  Hence
$j(w)=(b+T_b^{-1}(T))^{q+1}=b^{q+1}+\sum_\ell C_\ell(b)\,(R\epsilon)^\ell
(1-XR\epsilon)^{-\ell}$, and the coefficient of $\epsilon^m$ is
$R^m\sum_\ell\binom{m-1}{m-\ell}C_\ell X^{m-\ell}$.  Since $J_m(z)$ is the coefficient
of $\epsilon^m$ in $j(z+\epsilon/s_0)$, this proves the formula.
The term $\ell=1$ gives $C_1=-b^q$. At $b=0$ the quadratic term
computed after Lemma~\ref{lem:22.3} vanishes even for $q=2$.
Thus $T_0^{-1}(V)=-V+O(V^3)$ and
$(T_0^{-1}(V))^{q+1}=V^{q+1}+O(V^{q+3})$.
This gives the asserted bound and equality criterion. More precisely,
the degree is $m-\ell$ for the least $1\le\ell\le m$ with
$\binom{m-1}{\ell-1}C_\ell(0)\ne0$, and the polynomial is zero if
there is no such index. In particular $J_1=J_2=0$ there, whereas
$J_{q+1}=R^{q+1}$ and $J_{q+2}=R^{q+2}X$ recover $R$
algebraically and then $X$, since $q+1=1$ in $k$.

On a nonempty coordinate disc with $b\ne0$, we have
\[
 R=-J_1/b^q,\qquad X=(C_2(b)-J_2/R^2)/b^q,\qquad b^{q+1}=j .
\]
Here $R\ne0$ by Lemma~\ref{lem:22.2}. Thus $J_m$ is algebraic
over the restriction of $k(j,J_1,J_2)$ to the disc. Restriction to
meromorphic germs is injective by the identity theorem at the start
of this section. Clear denominators and apply the same theorem to
the resulting analytic identity on $\Omega$.
\end{proof}

For $1\le m<q$ the formula is $J_m=-b^qR^mX^{m-1}$; so for $q>3$,
$J_1J_3=J_2^2$, and the higher Hasse derivatives are not independent.

\begin{lemma}
\label{lem:22.5}
Let $n\ge0$, let $z\in\Omega^n$ be free, and take $m_i\ge2$.
Write $\mathcal J_i=(j(z_i),J_1(z_i),J_{m_i}(z_i))$,
$\mathbf P_i=(b_i,\lambda_i,\mu_i,\eta_i,\nu_i)$ and
$L_i=\kappa_i\pit$ as in Lemma~\ref{lem:22.2}. Then
\[
 \kbar(\pit,z,\mathcal J_1,\dots,\mathcal J_n)^{\rm alg}
 =\kbar(\pit,\mathbf P_1,\dots,\mathbf P_n)^{\rm alg}.
\]
On the variety $\lambda_i\nu_i-\mu_i\eta_i=\kappa_i\Pi$ restrict
to $\Pi\prod_i(b_i\lambda_i)\ne0$. In the target restrict to
$\Pi\prod_i(j_iJ_{1,i})\ne0$, with $j_i,J_{1,i}$ the corresponding
output coordinates. Between these opens the map
\[
  \alpha\colon\bigl((\mathbf P_i)_i,\Pi\bigr)\longmapsto
  \Bigl(\Pi,\ \bigl(\mu_i/\lambda_i,\ b_i^{q+1},\ -b_i^qR_i,\
  R_i^{m_i}P_{m_i}(b_i,\eta_i/\lambda_i)\bigr)_i\Bigr),
  \qquad R_i=\frac{\lambda_i^2}{s_0\kappa_i\Pi},
\]
with $s_0=1$ or $-\Pi$ according to the normalization, is finite
and sends the actual tuple to $(\pit,z,\mathcal J)$. In particular
\[
 \trdeg_k k\bigl(\pit,(b_i,U_{b_i}(\theta))_{i=1}^n\bigr)
 =\trdeg_k k(\pit,z,\mathcal J_1,\dots,\mathcal J_n).
\]
For $n\ge1$ one may omit $\pit$ on the period side of both equalities.
For $n=0$ the map is the identity on $\Gm$, and omitting $\pit$
on that side would lower its transcendence degree from one to zero.
\end{lemma}

\begin{proof}
The inverse steps are $b_i^{q+1}=j_i$, $R_i=-J_{1,i}/b_i^q$,
$\lambda_i^2=s_0\kappa_i\Pi R_i$, $P_{m_i}(b_i,X_i)=J_{m_i,i}/R_i^{m_i}$, which is an
equation of degree $m_i-1\ge1$ in $X_i$ with invertible leading coefficient, and
$\mu_i=z_i\lambda_i$, $\eta_i=X_i\lambda_i$, $\nu_i=z_i\eta_i+\kappa_i\Pi/\lambda_i$.
Over the target open, adjoining $b_i$ is integral and
$b_i^{-1}=b_i^q/j_i$. Thus $R_i$ is a unit. Adjoining $\lambda_i$
is integral and $\lambda_i^{-1}=\lambda_i/(s_0\kappa_i\Pi R_i)$.
By Proposition~\ref{prop:22.4} the coefficients of $P_{m_i}$ are
regular here and division by $-b_i^q$ makes the equation for $X_i$
monic. All remaining coordinates are given by the displayed
substitutions. These finitely many integral generators prove
finiteness, including for $p=2$. The actual point belongs to the
opens by Lemmas~\ref{lem:22.1}(c) and~\ref{lem:22.2}.
The parametrizations agree by \eqref{eq:22.2} and
Proposition~\ref{prop:22.4}, with the $\kappa_i$ locally constant.
The inverse steps give the field equality, and \eqref{eq:22.1}
gives the equality of degrees. For $n\ge1$ use
$\pit=(\lambda_1\nu_1-\mu_1\eta_1)/\kappa_1$.
For $n=0$ only $\Pi$ remains, and $\pit$ is transcendental by
Theorem~\ref{thm:D}(i) for the Carlitz module.
\end{proof}

In characteristic two the step $\lambda_i^2=s_0\kappa_i\Pi R_i$ is purely inseparable;
only its finiteness is used.

\subsection{Joint monodromy}

\begin{lemma}
\label{lem:22.6}
Let $\Omega'$ be an algebraically closed field of characteristic $p$ and
$\alpha$ an automorphism of the abstract group $\PGL_2(\Omega')$ whose graph is
Zariski closed.  Then, after composing with an inner automorphism and possibly
replacing $\alpha$ by $\alpha^{-1}$, $\alpha$ is $g\mapsto g^{[p^e]}$ for some $e\ge0$.
\end{lemma}

\begin{proof}
The nontrivial elements of order $p$ are the nontrivial unipotent elements; each
fixes a unique point of $\PP^1(\Omega')$, and its centralizer is the root group at
that point.  So $\alpha$ permutes the root groups, which gives a permutation $\pi$ of
$\PP^1(\Omega')$ with $\alpha(g)\pi(x)=\pi(gx)$.  After an inner automorphism $\pi$
fixes $\infty,0,1$.  The translations show that $\pi$ is additive on $\Omega'$ and
the diagonal group that it is multiplicative; so $\pi|_{\Omega'}$ is a field
automorphism $\varsigma$, and since $\PGL_2$ acts faithfully on $\PP^1$, $\alpha$ is
entrywise $\varsigma$.  The graph of $\varsigma$, the intersection of the graph of
$\alpha$ with the product of the translation groups, is closed in $\Aff^2$ and not
dense, since it has one point over each first coordinate; so a nonzero polynomial
relation $\sum c_{ab}x^a\varsigma(x)^b=0$ holds on $\Omega'$.  By the linear
independence of distinct characters of $\Omega'^\times$, two of the characters
$x^a\varsigma(x)^b$ coincide, so $\varsigma(x)^d=x^c$ for nonzero integers $c,d$,
which we may take coprime because $\Omega'^\times$ is divisible.  Comparing orders of
roots of unity of prime order $\ell\ne p$ shows that $c$ and $d$ are prime to every
such $\ell$, so they are $\pm$ powers of $p$; and $c/d<0$ is impossible because
$\varsigma$ is additive.  So $\varsigma(x)=x^{p^e}$ with $e\in\mathbb Z$.
\end{proof}

\begin{proposition}
\label{prop:22.7}
Let $n\ge0$ and let $z\in\Omega^n$ be free, $b_i=b(z_i)$, and let $K\subset\Ci$ be finitely
generated over $k$ and contain the $b_i$.  Let $H$ be the identity component of the
Zariski closure of the image of $G_K$ in $\prod_i\GL_2(\KT)$ on the Tate modules of
the $\phi_{b_i}$. Then
\[
 \dim H=D=\trdeg_{\Ci(t)}\Ci(t)\bigl(U_{b_1},\dots,U_{b_n}\bigr)
 =\begin{cases}0& n=0,\\3n+1& n\ge1.\end{cases}
\]
\end{proposition}

\begin{proof}
For $n=0$ the empty product is the trivial group and the field of
functions is $\Ci(t)$ itself. Assume henceforth that $n\ge1$.
By Lemma~\ref{lem:22.1} the $\phi_{b_i}$ have endomorphism
ring $A$ and are pairwise non-isogenous. By Fact~\ref{fact:10.6}
each $\rho_i(G_K)$ is open in $\GL_2(\OT)$. Write
$\rho=(\rho_i)_i$ and take the identity component $H$ over $\OmT$.
Put $\Gamma=\rho^{-1}(H(\OmT))$. It has finite index since there
are finitely many components. It is closed since polynomial
equations over $\OmT$ are continuous on $\KT$-points, and hence
open since its complement is a finite union of closed cosets.
Each $\rho_i(\Gamma)$ is compact of finite index in $\rho_i(G_K)$
and by the same argument is open in $\GL_2(\OT)$. It is Zariski
dense in $\GL_2$ by the product-of-infinite-sets argument in
Theorem~\ref{thm:15.9}. Thus $H$ projects onto every $\GL_2$
and its projective image is a subdirect product of the simple
groups $\PGL_2(\OmT)$. Here and for the two-factor projections
we use closedness of the image \cite[Proposition~1.68]{Mil17}.
By Lemmas~\ref{lem:22.2} and~\ref{lem:12.2}, the quotients
of determinants of the comparison matrices are fixed under
$G_K$, so $\det\rho_i=\det\rho_l$ on $G_K$ for all $i,l$.

If the projective image of $H$ is proper, Fact~\ref{fact:15.21}
gives a pair with closed graph. By Lemma~\ref{lem:22.6},
after possibly interchanging $i,l$, there are $e\ge0$ and
$Q\in\GL_2(\OmT)$ such that for every $\gamma\in\Gamma$
\[
 [\rho_l(\gamma)]=[Q\rho_i(\gamma)^{[p^e]}Q^{-1}]
 \quad\text{in }\PGL_2(\OmT).
\]
The function $\upsilon(M)=(\tr M)^2/\det M$ is invariant under
scalars and conjugation and commutes with entrywise Frobenius.
If $e>0$, all its values on $\rho_l(\Gamma)$ lie in
$\KT^p=\Fq((t^p))$. By openness choose a sufficiently large
$a$ prime to $p$ with $D_a=\diag(1+t^a,1)\in\rho_l(\Gamma)$.
Then $\upsilon(D_a)=4+t^{2a}/(1+t^a)$. For $p\ne2$ its first
nonconstant exponent $2a$ is prime to $p$. For $p=2$ the
coefficient at the odd exponent $3a$ is one. Both contradict
membership in $\KT^p$. Thus $e=0$ and on $\Gamma$ we have
$\rho_l(\gamma)=\omega(\gamma)Q\rho_i(\gamma)Q^{-1}$ for a
scalar character $\omega$. The common determinant gives
$\omega^2=1$. The matrix
$\omega(\gamma)I=\rho_l(\gamma)Q\rho_i(\gamma)^{-1}Q^{-1}$
varies continuously over a finite extension of $\KT$ containing
the entries of $Q$. Its image is finite, so $\ker\omega$ is
open in $\Gamma$ and hence in $G_K$. Applying
Lemma~\ref{lem:15.7} on this kernel gives an isogeny,
a contradiction.

Hence the projective image is the full product, and as at the end of the proof of
Theorem~\ref{thm:H}, $H\supseteq\SL_2^n$.  The common determinant on $\rho(\Gamma)$ contains the determinants
of all sufficiently small diagonal perturbations of the identity
in the first projection, hence is Zariski dense in $\Gm$.
So $H=\{(g_i):\det g_1=\dots=\det g_n\}$ and
$\dim H=3n+1$.  By Lemma~\ref{lem:15.8}, $D\ge3n+1$; and by
Lemma~\ref{lem:22.2} the $n-1$ quotients $\det U_{b_i}/\det U_{b_1}$ lie in
$\QT$, which gives $D\le4n-(n-1)$.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:J}}

\begin{lemma}
\label{lem:22.8}
Let $B\subset\Ci$ be an algebraically closed field, $W\subseteq\Ci^n$ open, and
$G\colon W\to\Ci^N$ analytic; put $x=(z,G(z))$ for a point $z\in W$, and
$X=\Loc_B(x)$.  Suppose that the germ at $z$ of $\{w:(w,G(w))\in X\}$ has dimension
$\dim X-N$.  Then for every irreducible variety $V$ over $B$ containing $x$, every
local irreducible component through $z$ of $\{w:(w,G(w))\in V\}$ has dimension
$\dim V-N$.
\end{lemma}

\begin{proof}
Replace $V$ by its Zariski closure.  A locally closed $V$ is open
in its closure and contains $x$, so this preserves its dimension
and its germ at $x$.

Put $d=\dim V$.  Since $B$ is algebraically closed, $V_{\Ci}$ is
integral of dimension $d$.  At its closed point $x$, let $R$ and
$S$ be the algebraic and analytic local rings, respectively.  The
ring $R$ is a universally catenary local domain of dimension $d$,
being the local ring at a closed point of an integral variety over
a field.  Its completion is equidimensional by
\cite[Tags~0AW6 and~0AW2]{Stacks}, applied to the minimal prime
$(0)$.  By \cite[Lemma~5.1.2(2)]{Con99}, $\widehat S\simeq\widehat R$.
Completion preserves local dimension, so
$\dim S=\dim\widehat S=d$.

For each minimal prime $\mathfrak q$ of $S$, faithful flatness gives
a prime of $\widehat S$ above it.  A minimal prime $\mathfrak Q$
contained in that prime still contracts to $\mathfrak q$.  Hence
\[
 d=\dim(\widehat S/\mathfrak Q)
 \le\dim(\widehat S/\mathfrak q\widehat S)
 =\dim(S/\mathfrak q)\le d,
\]
where the middle equality uses completion of the quotient.
Thus the analytic germ is pure of dimension $d$.  Cutting it by
the $N$ equations $y_i-G_i(w)=0$ gives, by projection to $w$, the
incidence germ for $V$.  The height bound at the start of this
section gives dimension at least $d-N$ on every component.

For the reverse bound, $X\subseteq V$ and the local ring of $V$ at
the generic point of $X$ has dimension $c=d-\dim X$.  Choose a
system of $c$ parameters there.  On a Zariski open neighbourhood
of that generic point in $V$ defined over $B$, they are regular
and cut out $X$ setwise.
Indeed, locally at the generic point their ideal is contained in
the ideal of $X$ and contains a power of it.  Both inclusions hold
on such a neighbourhood by clearing finitely many denominators.
It contains $x$ by the definition of $\Loc_B(x)$, and the inclusions
persist after extension to $\Ci$ and passage to analytic germs.

Take any irreducible component of the incidence germ for $V$ through
$z$, of dimension $e$.  The $c$ functions pulled back along the
graph vanish at $z$.  Their zero germ on this component has dimension
at least $e-c$ by the same height bound and is contained in the
incidence germ for $X$.  The hypothesis gives
$e-c\le\dim X-N$, or $e\le d-N$, proving equality.
\end{proof}

In Theorem~\ref{thm:J} the input tuple has length $n\ge1$.  The selected
output subtuple in part (a) can have length zero.

\begin{proof}[Proof of Theorem~\ref{thm:J}]
(a) Let $b_i=b(z_i)$ and $Y_i=U_{b_i}(\theta)$, let
$\xi=(\theta,b_1,\dots,b_n,Y_1,\dots,Y_n)$ and $X=\Loc_{\Fq}(\xi)$.  The direct sum of the
systems $\sigma U=\cA_{b_i}U$ has good marking $\theta$, its branch value is
$(Y_i)_i$, and its branch at nearby parameters is the continued comparison
(Proposition~\ref{prop:13.1} and the continuation paragraph above).  By
Proposition~\ref{prop:22.7}, $D=3n+1$, and \eqref{eq:4.3} gives
\begin{equation}\label{eq:22.3}
  \trdeg_kk(b,Y_1,\dots,Y_n)=3n+1+p,
\end{equation}
where $p$ is the local dimension at $\xi$ of the incidence
$\cI_X=\{x\in X_\theta:Y(x)=U_{b(x)}(\theta)\}$.  The projection to the
$b$-coordinates identifies $\cI_X$ with $\{b'\text{ near }b:(\theta,b',U_{b'}(\theta))
\in X\}$.  Near $\xi$ the fibre $X_\theta$ agrees, as a reduced germ, with
$X'=\Loc_{\kbar}(b,Y)$: every component of $X_\theta\otimes\kbar$ through $\xi$
contains $X'$, and all have dimension $\dim X-1=\dim X'$.

Let $Z_*=\Loc_{\kbar}(\pit,z,\mathcal J(z))$ and $P_*=\Loc_{\kbar}(\mathbf P,\pit)$.
In the following comparison restrict $P_*$ and $Z_*$ to the source
and target opens of Lemma~\ref{lem:22.5}, respectively, and $X'$
to the corresponding open under \eqref{eq:22.1} and
$\Pi=(\lambda_1\nu_1-\mu_1\eta_1)/\kappa_1$.
These restrictions preserve the germs at the actual points.
By
\eqref{eq:22.1} and Lemma~\ref{lem:22.2}, $X'$ and $P_*$ correspond under
an invertible algebraic change of coordinates.  By Lemma~\ref{lem:22.5}, $\alpha$
maps $P_*$ into $Z_*$, is finite, and $\dim P_*=\dim Z_*$; so $P_*$ is a component of
$\alpha^{-1}(Z_*)$, and every component of $\alpha^{-1}(Z_*)$ through the actual point
contains its $\kbar$-locus $P_*$, hence equals it.  For $w$ near $z$ let $\mathbf
P(w)$ be the period data of $\phi_{b(w)}$ on the continued branch; then
$\alpha(\mathbf P(w),\pit)=(\pit,w,\mathcal J(w))$ by Proposition~\ref{prop:22.4}.
Hence $\{w:(\pit,w,\mathcal J(w))\in Z_*\}=\{w:(\mathbf P(w),\pit)\in P_*\}$ near
$z$, which is the image of $\cI_X$ under the local isomorphism $b\mapsto w$ of
\eqref{eq:22.2}.  With Lemma~\ref{lem:22.5} we obtain
\begin{equation}\label{eq:22.4}
  \trdeg_kk(\pit,z,\mathcal J(z))=3n+1+\dim_z\{w:(\pit,w,\mathcal J(w))\in Z_*\}.
\end{equation}
By Lemma~\ref{lem:22.8} with $B=\kbar$ and $G(w)=(\pit,\mathcal J(w))$, every
irreducible $V$ over $\kbar$ containing $(z,\pit,\mathcal J(z))$ has every local
incidence component of dimension $\dim V-(3n+1)$.  For a subtuple $F$ of length $N$
and an irreducible $Z$ containing $(z,F(z))$, apply this to the cylinder over $Z$ in
the omitted coordinates, of dimension $\dim Z+3n+1-N$, whose incidence is that of
$Z$.  Taking $Z=\Loc_{\kbar}(z,F(z))$ gives $\trdeg_kk(z,F(z))=N+\dim_z\{\dots\}\ge N$.

(b) If all $z_i\in\kbar$, then $Z_*$ lies in $\{w=z\}$, so the incidence in
\eqref{eq:22.4} is the point $z$, and $\trdeg_kk(\pit,\mathcal J(z))=3n+1$.
By Lemma~\ref{lem:22.5}, $\kbar(\pit,b_i,R_i,X_i:i)^{\rm alg}=
\kbar(\pit,\mathcal J(z))^{\rm alg}$, so the $3n+1$ numbers $\pit,b_i,R_i,X_i$ are
algebraically independent.  Let $1\le a<b'$.  By Proposition~\ref{prop:22.4},
$J_a^{b'}/J_{b'}^a=P_a(b,X)^{b'}/P_{b'}(b,X)^a$, a rational function of $X$ over
$k(b)$ whose numerator and denominator have degrees $(a-1)b'$ and $(b'-1)a$, which
differ; so it is not constant, and $X$ is algebraic over $k(b,J_a,J_{b'})$.  Since
$P_a(b,X)\ne0$, $R$ is algebraic over $k(b,X,J_a)$, and $b$ is algebraic over
$k(j)$.  Hence $\kbar(\pit,j(z_i),J_{a_i}(z_i),J_{b_i}(z_i):i)$ has transcendence
degree $3n+1$, and its $3n+1$ generators are algebraically independent.
\end{proof}

For $n=1$ and $z\in\Omega$ algebraic and non-quadratic over $k$,
Theorem~\ref{thm:J}(b) gives independence of $\pit,j(z)$ and
the two values $J_a(z),J_b(z)$ for any $1\le a<b$. Under the same hypotheses,
Theorem~\ref{thm:I}(i) gives independence of
$\pit,u(z),E(z),g_{\rm mod}(z),h_{\rm mod}(z)$ by dropping the
algebraic coordinate $z$ from its degree bound. In that normalization
$u(z)=1/\eC(\pit z)$, $E$ is the false Eisenstein series, and
\[
 g_{\rm mod}=\pit^{1-q}g,\qquad
 h_{\rm mod}^{q-1}=-\pit^{1-q^2}\Delta .
\]
Indeed, scaling $A+Az$ by $\pit$ conjugates its module by
multiplication by $\pit$. With $\pit$ included these changes
preserve transcendence degree.

\part{Periods at the finite places}
\section{The finite places}
\label{sec:23}

\subsection{Setting}
Let $P\in A$ be monic irreducible of degree $d$, let $v$ be the place it
defines, with $v(P)=1$ and $|x|=\exp(-v(x))$, and let $\Cv$ be the
completion of an algebraic closure of $k_v$, with the valuation extended.
Put $c_v=1/(q^d-1)$ and $L_i=\prod_{j=1}^i(\theta-\theta^{q^j})$, $L_0=1$.

\begin{lemma}\label{lem:23.1}
$v(D_i)=(q^i-q^{i\bmod d})/(q^d-1)$ and $v(L_i)=\lfloor i/d\rfloor$.
Consequently $e_{C,v}(u)=\sum_iu^{q^i}/D_i$ converges exactly on $v(u)>c_v$
and $\log_{C,v}(y)=\sum_iy^{q^i}/L_i$ exactly on $v(y)>0$; on $v>c_v$ they
are mutually inverse additive isometries, and $e_{C,v}$ has no nonzero
period.
\end{lemma}

\begin{proof}
$X^{q^i}-X$ is square-free, so $v(\theta^{q^i}-\theta)$ is $1$ if $d\mid i$
and $0$ otherwise; sum the recurrences $D_i=(\theta^{q^i}-\theta)D_{i-1}^q$
and $L_i=(\theta-\theta^{q^i})L_{i-1}$.  On $v>c_v$ the first term of each
series strictly dominates the others.

As formal series, $\log_C$ is the compositional inverse of $\eC$
\cite[\S1.2.2]{Pap08}.  Indeed, the $\Fq$-linear series with linear
coefficient $1$ form a group under composition (solve for the coefficients
recursively), so $\eC$ has an inverse $m(X)=\sum_im_iX^{q^i}$ with
$m_0=1$.  The first recurrence says $\eC(\theta X)=\theta\eC(X)+\eC(X)^q$;
applying $m$ and substituting $X=m(Y)$ gives $m(\theta Y+Y^q)=\theta m(Y)$,
that is, $m_i(\theta-\theta^{q^i})=m_{i-1}$ for $i\ge1$, so $m_i=1/L_i$.
Next, $v(D_i)\le(q^i-1)c_v$ by the formula above, and
$v(L_i)\le(q^i-1)c_v$ because $q^i-1\ge(q^d-1)\lfloor i/d\rfloor$.  Hence, for $v(u)>c_v$ and
$v(y)>c_v$, the terms of the double series
\[
  \sum_{i,j\ge0}L_j^{-1}D_i^{-q^j}u^{q^{i+j}}
  \qquad\text{and}\qquad
  \sum_{i,j\ge0}D_j^{-1}L_i^{-q^j}y^{q^{i+j}}
\]
have valuations at least $q^{i+j}(v(u)-c_v)+c_v$ and
$q^{i+j}(v(y)-c_v)+c_v$, which tend to infinity.  Summing over $i$ first
gives $\log_{C,v}(e_{C,v}(u))$ and $e_{C,v}(\log_{C,v}(y))$, and summing
over each diagonal $i+j=N$ gives $u$ and $y$, by the two formal identities.
\end{proof}

Theorem~\ref{thm:K} is stated in Section~\ref{sec:1.7}.
The independence field there is $k$, not $k_v$ or $\Fq$: for an algebraic
$u\ne0$ of large valuation, $u$ and $\theta u$ are linearly independent over
$\Fq$, but $e_{C,v}(\theta u)=\theta e_{C,v}(u)+e_{C,v}(u)^q$, so the
two-term list has transcendence degree at most one.

\subsection{Outline of the proof}

The complete proof is given in Appendix~\ref{sec:D}; this subsection
describes its structure.
The backward argument at $v$ selects approximation loci at two
scales in place of Lemma~\ref{lem:3.12}. It uses the residue
argument of Steps~1 and~2 of the proof of Lemma~\ref{lem:3.3}
and a finite-place separation estimate. Choose a $k$-basis among
the $u_i$. The rank-zero case is immediate, so we may assume
this basis is the given list and $n\ge1$.

\emph{A Gauss point at $v$.}  As in Section~\ref{sec:6}, an affinoid Noether
normalization at the numerical point and an embedding over its Gauss point
produce a point $p_*$ whose evaluation kernel is a prescribed minimal prime,
isolated over every complete field containing the completed algebraic
closure, with a finite and explicit number of points over the Gauss
parameters.

\emph{A sharp effective distance lemma.} Let $Y$ be irreducible
of degree $H$ over a finite field $\kappa$, dominant over the
coordinates $B$ of the marked base $\mathbf b=(\theta,z_1,\ldots,z_h)$,
with Gauss variables $z_i$. Let $X$ denote the remaining coordinates
and $f\in\kappa[B,X]$ have degree at most $D\ge1$ and be nonzero
on $Y$. For $p=(\mathbf b,x)\in Y$ put $M=HD$ and
$R=\max(0,-v(x))$. If $T=v(f(p))>M+(M-1)R$, there is a point
$(\mathbf b,x')\in Y\cap V(f)$ with $v(x'-x)\ge(T-(M-1)R)/M$
on a $\kappa$-irreducible component of degree at most $HD$
dominant over the base.
The denominator is $HD$, and the lemma requires neither smoothness
nor separability. Each failed test cuts the dimension until a stage
passes.

\emph{Transfer between two scales.} Put $Q=q^N$ with
$[\kappa:\Fq]\mid N$, and let $\zeta$ be the residue lift of
$\theta$ in $\kappa$. Residue independence in the Gauss variables
first gives the valuation of each nonzero coefficient sum.
Since $v(\theta^{1/Q}-\zeta)=1/Q$, the short range of shifted
powers gives distinct valuations modulo the value group of the
field of $p_*$. This bounds each coefficient of the cleared
polynomial.
At $\theta^{1/q^s}$, $s=N^5$,
the same powers are integral.  After we divide out the common
denominator and restore the tails, the $q^s$-th power passes the test
for vanishing on the approximation locus (Lemma~\ref{lem:D.3}).

\emph{Stabilization.} Cartier operators bound the spaces of equations at
each scale. Take the components of the absolute models over $\kappa$
before passing to the generic fibre. Successive closed cuts using
Heintz's corrected binary B\'ezout inequality bound the degree uniformly
in the number of equations. Coordinate projections of the absolute
models bound the relative closed-point degrees, and a plateau lemma
stabilizes the models.

\emph{Carlitz arithmetic.}  Heights over the function field, a polynomial
small-height obstruction, cyclotomic inertia at auxiliary primes of large
degree, and the fullness of Kummer translations exclude short Carlitz
relations along the orbit.

\emph{The joint slice.}  Both isolated slices are placed in one algebraic
model of bounded degree, omitting the equation that relates their
coordinates by the long Frobenius power, which is imposed only at the
selected point.  A purely inseparable coordinate projection of degree
$q^\ell$ cannot lie in a model of smaller degree (Lemma~\ref{lem:3.2}, in
the form of a hypersurface whose equation is $U'=U^{q^\ell}$), so
$q^\ell\le q^{O(N^2)}$ with $\ell=N^4$, a contradiction for large $N$.
In the joint slice the projection and degree are taken over $\Fbar$,
and in the stabilization they are taken over $\kappa$
\cite[Remark~2 and Lemma~2]{Hei83}.

\emph{Inputs.}  Affinoid Noether normalization, the affinoid
Nullstellensatz and the description and dimension of the image of a finite
affinoid morphism (Theorem~\ref{thm:3.11} and the discussion
following it), elementary commutative
algebra \cite{AM69}, and Heintz's degree theory
\cite[Theorem~1, Remark~2, Lemma~2]{Hei83}, with the correction \cite{Hei85}.  For the Carlitz module the
coefficient curve is the line, and an elementary count of the elements of
$\mathbb F_{q^m}$ of degree $m$ replaces the Weil bound for curves over finite
fields \cite[Theorem~5.10]{Ros02} that a general coefficient curve would
need.

\subsection{Credit for \texorpdfstring{Theorem~\ref{thm:K}}{Theorem K}}
Theorem~\ref{thm:K} is a $v$-adic analogue of Denis's conjecture
\cite{Den95,Pel17}. For algebraic exponential images on the inverse disc,
Bosser's $P$-adic Baker theorem \cite{Bos15} gives linear independence over
$\kbar$. Adam and Denis claim algebraic independence in this case for
$k$-linearly independent weight-one logarithms at every finite place
\cite[Th\'eor\`eme~2, p.~2]{AD25}. Their algebraic arguments are the
exponential images $e_{C,v}(u_i)$. Theorem~\ref{thm:K} bounds the
joint transcendence degree for arbitrary inputs in the stated disc.
For algebraic data, the $v$-adic criterion of Chen \cite{Che25} and Matsuzuki's
$v$-adic form of Papanikolas's equality \cite[Theorem~4.4]{Mat26} hold at
every finite place; Matsuzuki also proves algebraic independence for
$v$-adic Carlitz multiple polylogarithms at places of degree one
\cite[Theorem~1.1]{Mat26}.  Chang, Wei and Yu \cite{CWY25} treat $v$-adic
periods of CM Carlitz motives. For weight grading at finite places,
see Adam and Estienne \cite[viXra:2609.0043v1, \S1.2]{AE26}.

\section{Two places, and \texorpdfstring{$t$}{t}-motives}
\label{sec:24}

Let $K=\kbar(t)$ and $k_c=\Fbar(t)$, let $\Theta\in\GL_r(K)$, and let $\sigma$
raise coefficients to the $q$-th power.  For a place $w$ of $k$ let $\cG_w$
be the Gauss completion of $\mathbb C_w(t)$, with the embedding of the common
algebraic coefficient field into $\mathbb C_w$ understood.

\begin{lemma}\label{lem:24.1}
Let $\cG$ be the Gauss completion of $\mathbb C_w(t)$; its residue field is
$k_c$, canonically lifted to a subfield.  Let $T(v)=C\sigma(v)$ on $\cG^m$
with $C\in\GL_m(k_c)$.  Every finite-dimensional $\cG$-subspace $U$ of
$\cG^m$ with $T(U)=U$ is defined over $k_c$.
\end{lemma}

\begin{proof}
Both $C$ and $C^{-1}$ have operator norm one.  Represent $U$ by a
normalized Plücker vector, using a maximal minor of a basis matrix to put
it in a unit-norm affine chart of the Grassmannian.  Reduction gives a
subspace $\overline U$ of the same dimension, invariant under the reduced
transformation, and its constant-coefficient lift $U_0$ is invariant under
$T$.  For the projective exterior-product distance of the two Plücker
points, $C$ preserves the distance and $\sigma$ raises it to the $q$-th
power; hence $d(U,U_0)=d(U,U_0)^q$.  The common reduction gives
$d(U,U_0)<1$, so $d(U,U_0)=0$.
\end{proof}

No finite-order hypothesis on $C$ is made.

\begin{theorem}[two-place comparison]
\label{thm:24.2}
Suppose that at two places $w_1,w_2$ of $k$ there are matrices
$Y_i\in\GL_r(\cG_{w_i})$ and $B_i\in\GL_r(k_c)$ with
\[
  \sigma Y_i=\Theta\,Y_i\,B_i^{-1}\qquad(i=1,2).
\]
Then $\trdeg_KK(Y_1)=\trdeg_KK(Y_2)$, and for each $i$ this is also
$\trdeg_{\mathbb C_{w_i}(t)}\mathbb C_{w_i}(t)(Y_i)$.
\end{theorem}

\begin{proof}
Let $I_i$ be the ideal of $Y_i$ over $K$ in matrix coordinates and $V_i$
its variety.  For each degree $h$ the bounded-degree part $I_{i,\le h}$ is
stable with equality under $P(X)\mapsto(\sigma P)(\Theta XB_i^{-1})$.  Extend
scalars to $\cG_{w_j}$ and substitute $X=Y_jZ$; since
$\sigma Y_j=\Theta Y_jB_j^{-1}$, the resulting space of polynomials in $Z$ is
stable under $P(Z)\mapsto(\sigma P)(B_jZB_i^{-1})$.  This transformation has
constant rational coefficients, and its inverse has Gauss norm one, because
the entries of $B_i$ and $B_j$ lie in $k_c$ and their determinants are
nonzero elements of $k_c$.  By Lemma~\ref{lem:24.1} the transformed space
of equations has a basis over $k_c$ in every degree, so the transformed
variety $Y_j^{-1}(V_i)_{\cG_{w_j}}$ is defined over $k_c$.  It has an
invertible geometric point, since $V_i$ does, hence an invertible point
$Z_0$ over an algebraic extension of $k_c$, and so over an algebraic
extension of $K$.  Then $Y_jZ_0\in V_i$ over a common extension, and since
$Z_0$ is algebraic over $K$ and invertible,
\[
  \trdeg_KK(Y_j)=\trdeg_KK(Y_jZ_0)\le\dim V_i=\trdeg_KK(Y_i).
\]
Exchanging $i$ and $j$ gives equality.  For the last assertion, the
vectorized equation $\sigma\vect Y_i=(B_i^{-\mathrm t}\otimes\Theta)\vect Y_i$
has its matrix in $\GL_{r^2}(\kbar(t))$, because $\Fbar\subseteq\kbar$.
Lemma~\ref{lem:B.2} (functional descent), whose proof uses only that the
coefficient field of the Gauss completion is complete, algebraically closed
and perfect and that $\sigma$ is the $q$-th power on it, applies verbatim with
$\mathbb C_{w_i}$ in place of $\Ci$, $C=\mathbb P^1$ and $K=\kbar$, and gives
$\trdeg_{\kbar(t)}\kbar(t)(Y_i)=\trdeg_{\mathbb C_{w_i}(t)}\mathbb
C_{w_i}(t)(Y_i)$.
\end{proof}

We use the dual $t$-motive convention: $\Psi^{(-1)}=\Phi\Psi$, so that
$\Theta=(\sigma\Phi)^{-1}$, and a rigid analytic trivialization $\Psi_\infty$
at the infinite place satisfies $\sigma\Psi_\infty=\Theta\Psi_\infty$.  For
a rigid analytically trivial pre-$t$-motive $M$ over $\kbar(t)$ write
$\Gamma_M$ for its Galois group in the sense of Papanikolas \cite{Pap08}.

\begin{theorem}[comparison periods at a finite place]
\label{thm:24.3}
Let $M$ be a rigid analytically trivial pre-$t$-motive over $\kbar$ given by
$\Phi\in\Mat_r(\kbar[t])$ with $\det\Phi=c(t-\theta)^s$, $c\in\kbar^\times$,
and let $\Theta=(\sigma\Phi)^{-1}$.  Let $v$ be a finite place of $k$, and
suppose there are $Y_v\in\GL_r(\cG_v)$ and $B_v\in\GL_r(\Fbar(t))$ with
\begin{equation}\label{eq:24.1}
  \sigma Y_v=\Theta\,Y_v\,B_v^{-1}.
\end{equation}
Then
\[
  \trdeg_{\kbar}\kbar\bigl(Y_v^{\mathrm{coh}}(\theta)\bigr)=\dim\Gamma_M,
\]
where $Y_v^{\mathrm{coh}}(\theta)$ is the coherent Gauss value of $Y_v$ at
the marking $\theta$.
\end{theorem}

\begin{proof}
Fix embeddings of $\kbar$ into $\Ci$ and into $\Cv$ over $k$; the matrices
$\Phi$ and $\Theta=(\sigma\Phi)^{-1}\in\GL_r(\kbar(t))$ are the same in both.
Rigid analytic triviality gives $\Psi_\infty\in\GL_r(\Ci\langle t\rangle)$
with $\Psi_\infty^{(-1)}=\Phi\Psi_\infty$ \cite[Proposition~3.3.9(c)]{Pap08}; twisting once,
$\sigma\Psi_\infty=\Theta\Psi_\infty$, and $\Ci\langle t\rangle\subseteq\cG_\infty$
isometrically.  Theorem~\ref{thm:24.2} with $w_1=\infty$,
$Y_1=\Psi_\infty$, $B_1=1$, $w_2=v$, $Y_2=Y_v$, $B_2=B_v$ gives
\[
  \trdeg_{\Cv(t)}\Cv(t)(Y_v)=\trdeg_{\kbar(t)}\kbar(t)(Y_v)
  =\trdeg_{\kbar(t)}\kbar(t)(\Psi_\infty)=\dim\Gamma_M,
\]
the last equality by Papanikolas's theorem
\cite[Theorems~4.3.1 and~4.5.10, Proposition~4.3.3, Remark~4.5.11]{Pap08}
(Remark~\ref{rem:2.8}).

\emph{The hypotheses of Theorem~B.}  Take $\mathbb F=\Fq$, $Q=q$,
$C=\mathbb P^1$ with coordinate $t$, the marking $a=\theta$ (so that
$\mathbb F(a)=k$ and $w=v$), and the system
$\sigma\vect Y=\mathfrak A\,\vect Y$ with
$\mathfrak A=B_v^{-\mathrm t}\otimes\Theta$, which is satisfied by
$g=\vect Y_v$.  Since $\det\sigma\Phi=c^q(t-\theta^q)^s$, the entries of
$\Theta$ and of $\Theta^{-1}=\sigma\Phi$ are regular at every point other
than $\theta^q$; and $\theta^{1/q^i}\ne\theta^q$ for $i\ge0$, because
$\theta$ is transcendental over $\Fq$.  The entries of $B_v^{\pm1}$ lie in
$\Fbar(t)$, so their poles are algebraic over $\Fq$, and they are regular at
the transcendental points $\theta^{1/q^i}$.  So $\mathfrak A$ and
$\mathfrak A^{-1}$ are regular at every $a_i=\theta^{1/q^i}$, $i\ge0$.
Let $\varphi_1,\dots,\varphi_M\in\kbar$ be the coefficients of $\Phi$; the
coefficients of $\mathfrak A$ are rational over $\Fbar$ in $\varphi$, and
$\mathfrak A$ is rational over $\Fbar$ in $(\varphi,t)$.  Let $y$ be the
coherent value $\vect Y_v^{\mathrm{coh}}(\theta)=g_{\xi,0}$ of
Lemma~\ref{lem:5.4}, and $\xi=(\theta,\varphi,y)$.

\emph{The two dimensions.}  The locus $X$ of $\xi$ over $\Fbar$ has
dimension
\[
  m=\trdeg_{\Fbar}\Fbar(\theta,\varphi,y)
  =1+\trdeg_{\Fbar(\theta,\varphi)}\Fbar(\theta,\varphi,y)
  =1+\trdeg_{\kbar}\kbar(y),
\]
since $\Fbar(\theta,\varphi)$ is algebraic over $k$.  On the fixed-marking
fibre $X_\theta$ each $\varphi_l$ is a root of a fixed nonzero polynomial
over $\Fq(\theta)$ (an equation of $X$); it has finitely many roots, so near
$\xi$ every point of $X_\theta$ has $\varphi$-coordinates $\varphi$.  For
such $x=(\theta,\varphi,y')$ the system is the system at $\xi$, so
$g_{x,0}=g_{\xi,0}=y$ by Lemma~\ref{lem:5.4}(2), and the incidence is
$\{y'=y\}$: near $\xi$ it is the point $\xi$, and $p_0=0$.  Theorem~B gives
$m=1+D+0$ with
$D=\trdeg_{\Cv(t)}\Cv(t)(\vect Y_v)=\dim\Gamma_M$, which is the claim.

\emph{Invertibility} (not needed for the statement).  The coherent value matrix
$Y_i=Y_v^{\mathrm{coh}}(\theta^{1/q^i})$ is invertible.  By
Lemma~\ref{lem:5.4}(5) applied to $P=\det$, and $\det Y_v\ne0$,
$\det Y_i\ne0$ for all large $i$.  The recursion
$Y_{i+1}^{[q]}=\Theta(a_i)\,Y_i\,B_v(a_i)^{-1}$
(Lemma~\ref{lem:5.4}(3)) gives
$(\det Y_{i+1})^q=\det\Theta(a_i)\det Y_i/\det B_v(a_i)$, with both factors
nonzero; so $\det Y_i\ne0$ for every $i\ge0$.
\end{proof}

For the crystalline--de~Rham comparison for rigidified local shtukas,
see Hartl and Kim \cite[arXiv v3, Lemma~5.8 and Theorem~5.18]{HK20}.
Here \eqref{eq:24.1} is a separate hypothesis.
For CM Carlitz motives, Chang, Wei and Yu
\cite[arXiv v3, Theorem~1.3.1 and \S1.3.2]{CWY25} prove algebraic
independence of their $v$-adic periods by exchanging the roles of
$v$ and $\infty$.

\section{Drinfeld modules of every rank}
\label{sec:25}

Let $v$ be a finite place, let $\tau$ be the $q$-th power Frobenius, and let
\[
  \phi_\theta=\theta+\kappa_1\tau+\dots+\kappa_r\tau^r,\qquad\kappa_r\ne0,
\]
be a Drinfeld module over $\Cv$; no hypothesis on its reduction at $v$ is
made.  Write $\exp_\phi(z)=\sum_{m\ge0}\alpha_mz^{q^m}$, $\alpha_0=1$.  Let
$u_1,\dots,u_n$ lie in its domain of convergence, put $z_i=\exp_\phi(u_i)$,
and define
\[
  F_i(t)=\sum_{m\ge0}\frac{\alpha_mu_i^{q^m}}{\theta^{q^m}-t},\qquad
  G_i=(\sigma F_i,\dots,\sigma^rF_i),\qquad
  G_{i,j}=\partial_t^{(j)}G_i\quad(0\le j\le \eta),
\]
where $\partial_t^{(j)}$ is the $j$-th Hasse derivative in $t$ and $\eta\ge0$.
Let $E_\phi$ be the fraction field of the linear coefficients $\partial b$
of the endomorphisms $b\in\mathrm{End}_{\Cv}(\phi)$, and
$\ell_\phi(u)=\dim_{E_\phi}\langle u_1,\dots,u_n\rangle$, where $u=(u_1,\dots,u_n)$.

\begin{theorem}[the logarithm and quasi-logarithm packet]
\label{thm:25.1}
\[
  \trdeg_{\Cv(t)}\Cv(t)\bigl(G_{i,j}(t):1\le i\le n,\ 0\le j\le \eta\bigr)
  =r(\eta+1)\ell_\phi(u) .
\]
\end{theorem}

The proof of Theorem~\ref{thm:25.1} is given after
Proposition~\ref{prop:25.6}.

For $g\in\cG_v$ and $b=\sum_k\beta_k\tau^k\in\Cv\{\tau\}$ put
$b(g)=\sum_k\beta_k\sigma^k(g)$; then $(bc)(g)=b(c(g))$.  Let $\mathfrak D$
be the domain of convergence of $\exp_\phi$, the set of $u\in\Cv$ with
$|\alpha_m||u|^{q^m}\to0$; it depends only on $|u|$, so it is a disc, and it
is closed under addition and under multiplication by elements of absolute
value at most~$1$.

\needspace{5\baselineskip}
\begin{lemma}[the affine packet]\label{lem:25.2}
\leavevmode
\begin{enumerate}[label=(\arabic*)]
\item The Hasse derivatives $\partial_t^{(j)}$ satisfy
$\|\partial_t^{(j)}f\|\le\|f\|$ on $\Cv(t)$; they extend by continuity to a
higher derivation of $\cG_v$ that commutes with $\sigma$.
\item For $u\in\mathfrak D$ the series
$F_u(t)=\sum_{m\ge0}\alpha_mu^{q^m}/(\theta^{q^m}-t)$ converges in $\cG_v$;
$F_{u+u'}=F_u+F_{u'}$; and with $z=\exp_\phi(u)$,
\begin{equation}\label{eq:25.1}
  (t-\theta)F_u=-z+\sum_{j=1}^r\kappa_j\sigma^jF_u .
\end{equation}
\item Put $X_u=(F_u,\sigma F_u,\dots,\sigma^{r-1}F_u)^{\mathrm t}$ and
$X_u^{(j)}=\partial_t^{(j)}X_u$.  Then $\sigma X_u^{(0)}=HX_u^{(0)}+c_u$ and
$\sigma X_u^{(j)}=HX_u^{(j)}+H'X_u^{(j-1)}$ for $j\ge1$, where $H$ is the
companion matrix
\[
  H=\begin{pmatrix}0&1&&\\&\ddots&\ddots&\\&&0&1\\
  \frac{t-\theta}{\kappa_r}&-\frac{\kappa_1}{\kappa_r}&\cdots&
  -\frac{\kappa_{r-1}}{\kappa_r}\end{pmatrix},
\]
$c_u=(0,\dots,0,z/\kappa_r)^{\mathrm t}$, and $H'=\partial_t^{(1)}H$ has the
single nonzero entry $1/\kappa_r$ in the lower left corner.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) On $\Cv[t]$, $\partial_t^{(j)}t^k=\binom kjt^{k-j}$, so
$\|\partial_t^{(j)}f\|\le\|f\|$.  If $\|v\|=1$, the Leibniz rule
\[
  \sum_{a=0}^j\partial_t^{(a)}v\,\partial_t^{(j-a)}(1/v)=0\qquad(j\ge1)
\]
gives
$\|\partial_t^{(j)}(1/v)\|\le1$ by induction on $j$, and the Leibniz rule
again gives $\|\partial_t^{(j)}(u/v)\|\le\|u/v\|$.  So each
$\partial_t^{(j)}$ is uniformly continuous and extends; the Leibniz rule and
$\partial_t^{(j)}\sigma=\sigma\partial_t^{(j)}$, true on $\Cv(t)$ because
$\sigma$ acts on coefficients and fixes $t$, persist.

(2) Since $|\theta|_v\le1$, $\|1/(\theta^{q^m}-t)\|=1$, so the $m$-th term
has Gauss norm $|\alpha_mu^{q^m}|\to0$.  Additivity holds termwise.  For
\eqref{eq:25.1} write
$(t-\theta)/(\theta^{q^m}-t)=(\theta^{q^m}-\theta)/(\theta^{q^m}-t)-1$.
Summing, and using $\sum_m\alpha_mu^{q^m}=z$ and the recursion
$(\theta^{q^m}-\theta)\alpha_m=\sum_{j=1}^{\min(r,m)}\kappa_j\alpha_{m-j}^{q^j}$
($m\ge1$; the term $m=0$ vanishes),
\[
  (t-\theta)F_u=-z+\sum_{j=1}^r\kappa_j\sum_{m'\ge0}
  \frac{\alpha_{m'}^{q^j}u^{q^{m'+j}}}{\theta^{q^{m'+j}}-t}
  =-z+\sum_{j=1}^r\kappa_j\sigma^jF_u ;
\]
the rearrangement is legitimate because the double family is a null family
in $\cG_v$.

(3) The first $r-1$ rows of $\sigma X_u=HX_u+c_u$ are tautological, and the
last is~\eqref{eq:25.1} solved for $\sigma^rF_u$.  Apply
$\partial_t^{(j)}$: by the Leibniz rule, since $H$ is linear in $t$ and $c_u$
is constant, $\partial_t^{(j)}(HX_u)=HX_u^{(j)}+H'X_u^{(j-1)}$ and
$\partial_t^{(j)}c_u=0$ for $j\ge1$; and $\partial_t^{(j)}$ commutes with
$\sigma$.
\end{proof}

\begin{lemma}[endomorphisms]\label{lem:25.3}
Let $\Omega$ be an algebraically closed complete field containing $k$, and
$\phi$ a Drinfeld module over $\Omega$ as above.
\begin{enumerate}[label=(\arabic*)]
\item $\partial\colon\mathrm{End}_\Omega(\phi)\to\Omega$ is an injective ring
homomorphism, and $\mathrm{End}_\Omega(\phi)$ is a commutative, finitely
generated $A$-module.  In particular every $\partial b$ is integral over $A$,
and if $\Omega=\Cv$ then $|\partial b|_v\le1$.
\item For $b\in\mathrm{End}_{\Cv}(\phi)$ and $u\in\mathfrak D$:
$b(\exp_\phi u)=\exp_\phi(\partial b\,u)$, and $b(F_u)=F_{\partial b\,u}$.
\item $\exp_\phi$ is injective on $\mathfrak D$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) $\partial(bc)=\partial b\,\partial c$ because the constant term of a
composite is the product of the constant terms.  If $b\ne0$ and $\partial
b=0$, let $\beta_j\tau^j$, $j\ge1$, be the lowest term of $b$.  The
coefficient of $\tau^j$ in $b\phi_\theta=\phi_\theta b$ gives
$\beta_j\theta^{q^j}=\theta\beta_j$, so $\theta^{q^j}=\theta$, which is
impossible since $\theta$ is transcendental over $\Fq$.  So $\partial$ is
injective, and $\mathrm{End}(\phi)$, embedded in a field, is commutative.
For finite generation, let $L_m\subseteq\Omega$ be the set of leading
coefficients of the endomorphisms of $\tau$-degree $m$, together with $0$.
Comparing the coefficients of $\tau^{m+r}$ gives
$\beta_m\kappa_r^{q^m}=\kappa_r\beta_m^{q^r}$; the roots of this equation form
an $\Fq$-space of dimension $r$, and $L_m$ is an $\Fq$-subspace of it.
Since $\phi_\theta b$ has leading coefficient $\kappa_r\beta_m^{q^r}$, the
map $\beta\mapsto\kappa_r\beta^{q^r}$ injects $L_m$ into $L_{m+r}$.  So along
each residue class of $m$ modulo $r$ the dimensions do not decrease and are
at most $r$; hence there is $m_0$ with $\dim L_{m+r}=\dim L_m$ for $m\ge m_0$.
For $m\ge m_0+r$, every endomorphism of degree $m$ therefore differs from
some $\phi_\theta b'$, with $\deg b'=m-r$, by an endomorphism of lower
degree.  By induction on the degree, $\mathrm{End}(\phi)$ is generated as an
$A$-module by the endomorphisms of degree less than $m_0+r$, which form an
$\Fq$-space of dimension at most $r(m_0+r)$.  A finitely generated faithful
$A$-module on which $b$ acts gives integrality of $b$ over $A$
(Cayley--Hamilton), and applying $\partial$, with $\partial\phi_a=a$, gives
integrality of $\partial b$.  Elements of $\Cv$ integral over
$A\subseteq\mathcal O_v$ have absolute value at most $1$.

(2) An $\Fq$-linear power series $E=\sum_me_mz^{q^m}$ with
$E(\theta z)=\phi_\theta(E(z))$ is determined by $e_0$, since
$(\theta^{q^m}-\theta)e_m=\sum_{j=1}^{\min(r,m)}\kappa_je_{m-j}^{q^j}$.  Both
$b\circ\exp_\phi$ and $\exp_\phi\circ\partial b$ have this property and
linear coefficient $\partial b$, so they are equal as series; evaluating
both convergent series at $u\in\mathfrak D$, with $\partial b\,u\in\mathfrak
D$ by (1), gives the first identity.  For the second, the coefficient of
$1/(\theta^{q^M}-t)$ in $b(F_u)=\sum_k\beta_k\sigma^kF_u$ is
$\sum_k\beta_k\alpha_{M-k}^{q^k}u^{q^M}$, which is $u^{q^M}$ times the
coefficient of $z^{q^M}$ in $b\circ\exp_\phi$, that is
$\alpha_M(\partial b\,u)^{q^M}$.

(3) If $\exp_\phi(u)=0$, let $P$ be the monic irreducible element defining
$v$; then $\exp_\phi(P^Nu)=\phi_{P^N}(\exp_\phi u)=0$ for all $N$.  If
$u_0\in\mathfrak D\smallsetminus\{0\}$, then $\sup_m|\alpha_m||u_0|^{q^m}<
\infty$, so $|\alpha_m|\varepsilon^{q^m-1}<1$ for all $m\ge1$ once
$\varepsilon$ is small, and on $|y|<\varepsilon$ the linear term dominates:
$|\exp_\phi(y)|=|y|$.  Since $|P^Nu|\to0$, this forces $P^Nu=0$, so $u=0$.
\end{proof}

In the next two lemmas $w$ is a finite place of $k$, $\cG_w$ the Gauss
completion of $\mathbb C_w(t)$, $\mathcal O_w$ its valuation ring, and
$\mathfrak k=\Fbar(t)$ its residue field, lifted canonically.  Let $T$ be an
$r$-th root of $t$, and $\mathfrak k_\infty=\Fbar((1/T))$ with the absolute value
$|T|=\varrho>1$; the residual twist $\bar\sigma$ ($q$-th power on the coefficients
in $\Fbar$) acts isometrically on $\mathfrak k_\infty$ and fixes $T$.

\begin{lemma}[slopes]\label{lem:25.4}
For $l=1,2$ let $\varphi_l=A_l\sigma$ on $\cG_w^{a_l}$ with
$A_l\in\GL_{a_l}(\mathcal O_w)$ (entries of $A_l$ and $A_l^{-1}$ in
$\mathcal O_w$).  Suppose there are $S_l\in\GL_{a_l}(\Fq(T))$ and real
$\alpha>\beta$ such that, for the norms $\|v\|_l=\|S_l^{-1}v\|$ on
$\mathfrak k_\infty^{a_l}$, the reductions $\bar\varphi_l=\bar A_l\bar\sigma$
satisfy $\|\bar\varphi_1v\|_1\ge\varrho^\alpha\|v\|_1$ and
$\|\bar\varphi_2v\|_2\le\varrho^\beta\|v\|_2$.  If $U\subseteq\cG_w^{a_1}$ is a
subspace with $\varphi_1(U)\subseteq U$ and $f\colon U\to\cG_w^{a_2}$ is
linear with $f\varphi_1=\varphi_2f$, then $f=0$.
\end{lemma}

\begin{proof}
Since $\varphi_1$ is injective and $\sigma$-semilinear, $\varphi_1(U)$ is a
subspace of the same dimension, so $\varphi_1(U)=U$.  Choose a maximal minor
of a basis matrix of $U$ of largest absolute value and normalize by it: this
gives a basis $u_1,\dots,u_d$ of $U$ with entries in $\mathcal O_w$ and an
identity block, so that $\|\sum c_ku_k\|=\max|c_k|$ and $U_0=U\cap\mathcal
O_w^{a_1}=\bigoplus\mathcal O_wu_k$.  Its reduction $\bar U$ has dimension
$d$, and $\varphi_1(U_0)\subseteq U_0$ gives $\bar\varphi_1(\bar U)=\bar U$.
Let $\mathbf u$ be the $a_1\times d$ matrix with columns $u_1,\dots,u_d$.
Since $\varphi_1(U_0)\subseteq U_0$, $A_1\sigma(\mathbf u)=\mathbf uM$ with
$M\in\Mat_d(\mathcal O_w)$; as $\bar\sigma$ is bijective on $\mathfrak k$,
$\bar\varphi_1(\bar U)=\bar U$ shows that $\bar M$ is invertible, so
$M\in\GL_d(\mathcal O_w)$.  If $f\ne0$, the $a_2\times d$ matrix $F$ with
columns $f(u_1),\dots,f(u_d)$ is nonzero, and applying $f$ to
$\varphi_1(u_k)=\sum_jM_{jk}u_j$ gives $FM=A_2\sigma(F)$.  Since $M$ and
$A_2$ are invertible over $\mathcal O_w$ and $\|\sigma(F)\|=\|F\|^q$
(Section~\ref{sec:2.1}; the identity passes to $\mathbb C_w(t)$ by
multiplicativity and to $\cG_w$ by continuity),
$\|F\|=\|FM\|=\|A_2\sigma(F)\|=\|F\|^q$, so $\|F\|=1$, that is,
$\max_k\|f(u_k)\|=1$.  Then $f(U_0)\subseteq
\mathcal O_w^{a_2}$, the reduction $\bar f\colon\bar U\to\mathfrak k^{a_2}$ is
nonzero, and $\bar f\bar\varphi_1=\bar\varphi_2\bar f$.  Extend scalars to
$\mathfrak k_\infty$; $\bar\varphi_1$ is bijective on
$\bar U_\infty=\mathfrak k_\infty\bar U$, and $\bar f$ is bounded,
$\|\bar fv\|_2\le c\|v\|_1$.  From $\bar f=\bar\varphi_2^{\,j}\bar f
\bar\varphi_1^{-j}$ and $\|\bar\varphi_1^{-1}v\|_1\le\varrho^{-\alpha}\|v\|_1$,
\[
  \|\bar fv\|_2\le \varrho^{\beta j}\,c\,\varrho^{-\alpha j}\|v\|_1\to0\qquad(j\to\infty),
\]
so $\bar f=0$, a contradiction.
\end{proof}

Let $\phi^w_\theta=\theta+\kappa^w_1\tau+\dots+\kappa^w_r\tau^r$ be a
Drinfeld module over $\mathbb C_w$ with $|\kappa^w_j|\le1$ and
$|\kappa^w_r|=1$, let $H^w$, $H'^w$ be its matrices as in
Lemma~\ref{lem:25.2}, and put $K_w=\mathbb C_w(t)$.  Let $V$ be the row
space $K_w^r$ with the semilinear bijection $\Theta(R)=\sigma(R)H^w$.  Let
$\mathcal M=\mathbb C_w\{\tau\}$, a $\mathbb C_w[t]$-module through
$c\cdot m=cm$ and $t\cdot m=m\phi^w_\theta$, on which $\tau$ acts by left
multiplication.

\needspace{5\baselineskip}
\begin{lemma}[the difference module]\label{lem:25.5}
\leavevmode
\begin{enumerate}[label=(\arabic*)]
\item $\mathcal M$ is free over $\mathbb C_w[t]$ on $1,\tau,\dots,\tau^{r-1}$,
and in these coordinates $\tau$ acts by $R\mapsto\sigma(R)H^w$; so
$V=K_w\otimes_{\mathbb C_w[t]}\mathcal M$ with $\Theta=\tau$.
\item $V$ is simple: its only $\Theta$-stable subspaces are $0$ and $V$.
\item If $S\in\Mat_r(K_w)$ satisfies $H^wS=\sigma(S)H^w$, then all poles of
the entries of $S$ are algebraic over $\Fq$, and for some $a\in\Fq[t]
\smallsetminus\{0\}$ the map $R\mapsto R\,aS$ is right multiplication on
$\mathcal M$ by an element $b\in\mathrm{End}_{\mathbb C_w}(\phi^w)$.
\item There is no $S\in\Mat_r(K_w)$ with $H^wS-\sigma(S)H^w=H'^w$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) The elements $\tau^a(\phi^w_\theta)^k$, $0\le a<r$, $k\ge0$, have the
distinct $\tau$-degrees $a+rk$ and nonzero leading coefficients, so they are
a left $\mathbb C_w$-basis of $\mathcal M$; that is the freeness, since
$t^k\cdot\tau^a=\tau^a(\phi^w_\theta)^k$.  Moreover
$\tau\cdot(p(t)\cdot\tau^a)=(\sigma p)(t)\cdot\tau^{a+1}$, and
$\tau\cdot\tau^{r-1}=\tau^r=\frac{t-\theta}{\kappa^w_r}\cdot1
-\sum_{j=1}^{r-1}\frac{\kappa^w_j}{\kappa^w_r}\cdot\tau^j$, because
$t\cdot1=\phi^w_\theta$.  So $\tau$ maps the row $R$ to $\sigma(R)H^w$.

(2) Let $W\ne0$ be a $\Theta$-stable subspace.  Then $W\cap\mathcal M$ is
stable under left multiplication by $\mathbb C_w$ and by $\tau$, so it is a
left ideal $\mathfrak a\ne0$ of $\mathbb C_w\{\tau\}$ (it is nonzero:
multiply an element of $W$ by a common denominator in $\mathbb C_w[t]$).
Division with remainder, $m=hg+m'$ with $\deg m'<\deg g$, by an element
$g\in\mathfrak a$ of least degree (possible because the leading coefficient
of $g$ is nonzero) shows $\mathfrak a=\mathbb C_w\{\tau\}g$, so $\mathcal M/(W\cap\mathcal M)$ is finite-dimensional over
$\mathbb C_w$.  Since $t$ acts $\mathbb C_w$-linearly on it, it is killed by
a nonzero polynomial in $t$, and $K_w\otimes(\mathcal M/W\cap\mathcal M)=0$;
by flatness, $V=K_w(W\cap\mathcal M)\subseteq W$.

(3) Let $o(\gamma)$ be the largest pole order of an entry of $S$ at
$\gamma\in\mathbb C_w$.  The entries of $H^w$ are polynomials, and those of
$(H^w)^{-1}$ have poles only at $\theta$.  At $\gamma\ne\theta$ the identities
$\sigma(S)=H^wS(H^w)^{-1}$ and $S=(H^w)^{-1}\sigma(S)H^w$ give
$o_{\sigma S}(\gamma)=o(\gamma)$, and $o_{\sigma S}(\gamma)=o(\gamma^{1/q})$;
so $o(\gamma)=o(\gamma^{1/q})$ for $\gamma\ne\theta$.  If $o(\gamma)>0$ and
$\gamma$ is not algebraic over $\Fq$, its two-sided orbit
$\{\gamma^{q^k}:k\in\mathbb Z\}$ is infinite.  If it does not contain $\theta$,
$o$ is constant and positive on it, which is impossible.  If it does,
$\gamma=\theta^{q^{k_0}}$ and $o(\theta^{q^k})$ is constant for $k\ge0$ and
constant for $k\le-1$, hence $0$ on both half-lines, again a contradiction.
Clearing the poles, all in $\Fbar$, by a product $a\in\Fq[t]\smallsetminus
\{0\}$ of minimal polynomials, $S_1=aS$ has polynomial entries and still
satisfies $H^wS_1=\sigma(S_1)H^w$, since $\sigma(a)=a$.  So $f(R)=RS_1$ maps
$\mathcal M$ into itself, is $\mathbb C_w[t]$-linear and commutes with
$\tau$.  With $b=f(1)$ and $m=\sum_kc_k\tau^k=\sum_kc_k\tau^k\cdot1$ we get
$f(m)=mb$; and $f(t\cdot1)=t\cdot f(1)$ reads $\phi^w_\theta b=b\phi^w_\theta$.

(4) Multiplying by $(H^w)^{-1}$ on the left and taking traces,
$\mathrm{tr}\,S-\sigma(\mathrm{tr}\,S)=\mathrm{tr}\bigl((H^w)^{-1}H'^w\bigr)
=(\det H^w)'/\det H^w=1/(t-\theta)$, by Jacobi's formula and
$\det H^w=\pm(t-\theta)/\kappa^w_r$.  Let $h=\mathrm{tr}\,S\in K_w$ and
$\mathcal P$ its finite set of poles.  Comparing principal parts in
$h-\sigma(h)=1/(t-\theta)$, and using that the principal part of $\sigma(h)$
at $\gamma$ is the twist of that of $h$ at $\gamma^{1/q}$: for $\gamma\ne\theta$,
$\gamma\in\mathcal P\iff\gamma^{1/q}\in\mathcal P$, and $\theta$ or
$\theta^{1/q}$ lies in $\mathcal P$.  If $\theta^{1/q}\in\mathcal P$, then
$\theta^{1/q^k}\in\mathcal P$ for all $k\ge1$; if $\theta\in\mathcal P$, then
$\theta^{q^k}\in\mathcal P$ for all $k\ge0$.  Both contradict finiteness,
since $\theta$ is transcendental over $\Fq$.
\end{proof}

For $u_1,\dots,u_n\in\mathfrak D$ let $\mathbf X\in\cG_v^N$, $N=nr(\eta+1)$, be
the column of the $X^{(j)}_{u_i}$, $1\le i\le n$, $0\le j\le \eta$.  By
Lemma~\ref{lem:25.2}(3), $\sigma\mathbf X=\mathbf H\mathbf X+\mathbf c$,
where $\mathbf H\in\GL_N(\Cv[t])$ is block diagonal in $i$ and block lower
bidiagonal in $j$, with diagonal blocks $H$ and subdiagonal blocks $H'$, and
$\mathbf c$ has the entries $z_i/\kappa_r$ in the last rows of the blocks
$(i,0)$ and $0$ elsewhere.

\begin{proposition}[functional exclusion]\label{prop:25.6}
If the coordinates of $\mathbf X$ are algebraically dependent over $\Cv(t)$,
there are $b_1,\dots,b_n\in\mathrm{End}_{\Cv}(\phi)$, not all zero, and
$a\in A\smallsetminus\{0\}$ with $\phi_a\bigl(\sum_ib_i(z_i)\bigr)=0$.
\end{proposition}

\begin{proof}
\emph{(a) Relations.}  Let $K=\Cv(t)$, let $d$ be the degree of a nonzero
relation, and $\mathcal J$ the $K$-space of polynomials of degree at most
$d$ over $K$ vanishing at $\mathbf X$.  The semilinear map
$\mathcal T(P)(Y)=(\sigma P)(\mathbf HY+\mathbf c)$ is injective and maps
$\mathcal J$ into itself, because $\sigma(P(\mathbf X))=(\sigma
P)(\sigma\mathbf X)$; so $\mathcal T(\mathcal J)=\mathcal J$.  The space
$\mathcal J\ne0$ contains no nonzero constant.  Fix a basis $P_\lambda$ and
write $\mathcal T(P_\lambda)=\sum_\mu c_{\lambda\mu}P_\mu$.

\emph{(b) An auxiliary place.}  Let $E\subseteq\Cv$ be the field generated
over $\Fq$ by $\theta$, the $\kappa_j$, $\kappa_r^{-1}$, the $z_i$, and the
coefficients of the rational functions of $t$ occurring in the $P_\lambda$
and the $c_{\lambda\mu}$.  Choose a transcendence basis $\theta,y_1,\dots,
y_e$ of $E/\Fq$ and $0\ne h\in\Fq[\theta,y]$ such that the $\kappa_j$,
$\kappa_r^{-1}$ and $z_i$ are integral over $\Fq[\theta,y][1/h]$.  Choose a
finite place $w$ of $k$ whose monic generator does not divide $h$, residues
$\bar y\in\Fbar^e$ with $\bar h(\bar\theta,\bar y)\ne0$, and lifts
$\tilde y_l\in\mathbb C_w$ of the $\bar y_l$ that are algebraically
independent over $k$; this is possible because every residue disc of
$\mathbb C_w$ is uncountable while an algebraic closure of a countable field
is countable.  Then $\theta\mapsto\theta$, $y_l\mapsto\tilde y_l$ maps
$\Fq[\theta,y][1/h]$ into the valuation ring of $\mathbb C_w$, and it extends
to an embedding $\varepsilon\colon E\to\mathbb C_w$.  As integral elements
go to integral elements, $|\varepsilon(\kappa_j)|\le1$,
$|\varepsilon(\kappa_r)|=1$ and $|\varepsilon(z_i)|\le1$.  Write
$\phi^w,H^w,\mathbf H^w,\mathbf c^w,z_i^w,P^w_\lambda,c^w_{\lambda\mu}$ for
the images.  The identities $\mathcal T(P_\lambda)=\sum c_{\lambda\mu}P_\mu$
are identities over $E(t)$ and are preserved by $\varepsilon$, which commutes
with $q$-th powers; ranks over $E(t)$ are preserved by $\varepsilon$ and by
extending scalars to $K_w=\mathbb C_w(t)$.  So
$\mathcal J^w=\sum_\lambda K_wP^w_\lambda\ne0$ is stable under
$\mathcal T^w(P)=(\sigma P)(\mathbf H^wY+\mathbf c^w)$ and contains no nonzero
constant.

\emph{(c) Slopes.}  The entries of $\mathbf H^w$ lie in
$\mathcal O_{\mathbb C_w}[t]$, and $\det H^w=\pm(t-\theta)/\kappa^w_r$ has
Gauss norm $1$, so $\mathbf H^w\in\GL_N(\mathcal O_w)$.  With
$S=\mathrm{diag}(1,T,\dots,T^{r-1})$, a direct computation gives
$T^{-1}S^{-1}\bar H S$: ones on the superdiagonal, $(1-\bar\theta T^{-r})/\bar
\kappa_r$ in the lower left corner, and entries
$-\bar\kappa_{b-1}T^{b-r-1}/\bar\kappa_r$, $2\le b\le r$, in the last row;
and $T^{-1}S^{-1}\bar H'S$ has the single entry $T^{-r}/\bar\kappa_r$.  With
$\mathbf S=\mathrm{diag}(S,\dots,S)$ it follows that $\mathbf S^{-1}\bar{\mathbf
H}\mathbf S=T\mathbf U$ with $\mathbf U\in\GL_N(\Fbar[[1/T]])$: it is block
lower triangular, and modulo $1/T$ its diagonal blocks are a cyclic shift
with corner $1/\bar\kappa_r\ne0$.  Two consequences.  (i) For $h\ge1$ and
$\bar{\mathbf H}_h=\bar\sigma^{h-1}(\bar{\mathbf H})\cdots\bar{\mathbf H}$, one
has $\mathbf S^{-1}\bar{\mathbf H}_h\mathbf S=T^h\mathbf U_h$ with $\mathbf
U_h$ invertible over $\Fbar[[1/T]]$, so
$\det(\bar{\mathbf H}_h-1)=\det(T^h(\mathbf U_h-T^{-h}))\ne0$.  (ii) Let
$\mathcal S_d$ be the space of homogeneous polynomials of degree $d$ in
$Y_1,\dots,Y_N$, and $\rho_d(P)(Y)=(\sigma P)(\mathbf H^wY)$ on
$\mathcal S_d\otimes\cG_w$.  In the monomial basis $\rho_d=A_d\sigma$ with
$A_d\in\GL(\mathcal O_w)$.  In the coordinates $P\mapsto P(\mathbf SZ)$,
whose matrix is diagonal with entries powers of $T$, the reduction is
$P\mapsto T^d(\bar\sigma P)(\mathbf UZ)$, and so
$\|\bar\rho_dP\|=\varrho^d\|P\|$.

\emph{(d) A distinguished solution at $w$.}  Let $\mathbb F_{q^h}$ contain the
coefficients of $\bar{\mathbf H}$ and $\bar{\mathbf c}$.  The affine map
$\mathfrak a(x)=\bar{\mathbf H}^{-1}(\bar\sigma x-\bar{\mathbf c})$ preserves
$\mathbb F_{q^h}(t)^N$, and $\mathfrak a^h$ is affine there with linear part
$\bar{\mathbf H}_h^{-1}$, since $\bar\sigma^h$ is the identity on
$\mathbb F_{q^h}(t)$.  By (i) it has a unique fixed point $\bar x$, and
$\mathfrak a(\bar x)$ is another, so $\mathfrak a(\bar x)=\bar x$.  Lift
$\bar x$ to $X_0\in\Fbar(t)^N\subseteq K_w^N$ and iterate
$\Psi(X)=(\mathbf H^w)^{-1}(\sigma X-\mathbf c^w)$: since
$\|\Psi(X)-\Psi(X')\|\le\|X-X'\|^q$ and $\|\Psi(X_0)-X_0\|<1$, the iterates
converge to $X^0\in\cG_w^N$ with $\sigma X^0=\mathbf H^wX^0+\mathbf c^w$.

\emph{(e) The transported relations hold at $X^0$.}  For $P\in\mathcal J^w$
put $P^\sharp(Y)=P(X^0+Y)$.  Since $\mathbf H^w(X^0+Y)+\mathbf c^w=\sigma
X^0+\mathbf H^wY$, one has $\mathcal T^w(P)^\sharp=\rho(P^\sharp)$ with
$\rho=\bigoplus_d\rho_d$.  The $\cG_w$-span $\mathcal J^\sharp$ of the
$P^\sharp$ is $\rho$-stable and contains no nonzero constant, translation
being an automorphism that fixes constants.  So the projection
$\pi_{>0}$ to positive degrees is injective on $\mathcal J^\sharp$, its image
$U$ is $\rho$-stable, and $f(\pi_{>0}Q)=\pi_0(Q)$ is a linear map
$U\to\cG_w$ with $f\rho=\sigma f$.  On
$\bigoplus_{1\le d'\le d}\mathcal S_{d'}$, (ii) gives
$\|\bar\rho v\|\ge\varrho\|v\|$; Lemma~\ref{lem:25.4} with $\alpha=1$, $\beta=0$
gives $f=0$.  So every $P\in\mathcal J^w$ vanishes at $X^0$, and $X^0$
satisfies a nonconstant polynomial relation over $K_w$.

\emph{(f) A rational linear relation.}  Let $d_0\ge1$ be the least degree of
a nonzero $P\in K_w[Y]$ with $P(X^0)=0$, and $\mathfrak J_0$ the space of such
$P$ of degree at most $d_0$; it is $\mathcal T^w$-stable.  Taking the top
homogeneous part is injective on $\mathfrak J_0$, with $\rho_{d_0}$-stable
image $U_{d_0}$.  For $1\le j<d_0$, $f_j(P_{d_0})=[P(X^0+Y)]_j$ (the part of
degree $j$) extends to a linear map $\cG_wU_{d_0}\to\mathcal
S_j\otimes\cG_w$ with $f_j\rho_{d_0}=\rho_jf_j$; Lemma~\ref{lem:25.4}
with $\alpha=d_0$, $\beta=j$ gives $f_j=0$.  The coefficient of $Y^\gamma$,
$1\le|\gamma|<d_0$, in $P(X^0+Y)$ is $(\partial_Y^{(\gamma)}P)(X^0)$, and
$\partial_Y^{(\gamma)}P$ has degree less than $d_0$; by minimality
$\partial_Y^{(\gamma)}P=0$.  Taylor's formula then gives
$P(Y+Y')=P(Y)+P_{d_0}(Y')$, so $P_{d_0}$ is additive and $P=P(0)+P_{d_0}$.
A nonzero additive homogeneous polynomial of degree $d_0$ is
$\sum_ic_iY_i^{d_0}$ with $d_0=p^a$ (the binomial coefficients
$\binom{d_0}{k}$, $0<k<d_0$, all vanish mod $p$ only for $d_0=p^a$, by
Lucas's theorem).  Since $\mathbb C_w$ is perfect, $1,t,\dots,t^{p^a-1}$ is a
basis of $K_w$ over $K_w^{p^a}$; write $c_i=\sum_lc_{i,l}^{p^a}t^l$ and
$P(0)=\sum_lc_{0,l}^{p^a}t^l$.  Then
$0=\sum_lt^l\bigl(c_{0,l}+\sum_ic_{i,l}X^0_i\bigr)^{p^a}$.  For
$g_l\in\cG_w$ one has $\|\sum_lg_l^{p^a}t^l\|=\max_l\|g_l\|^{p^a}$, by
reduction to $\Fbar(t)$, where $1,\dots,t^{p^a-1}$ are independent over
$\Fbar(t^{p^a})$.  Hence $c_{0,l}+\sum_ic_{i,l}X^0_i=0$ for each $l$, with
some $(c_{i,l})_i\ne0$, and the space $W_R$ of rows $R\in K_w^N$ with
$RX^0\in K_w$ is nonzero.  It is stable under
$\Theta_N(R)=\sigma(R)\mathbf H^w$, because $\sigma(RX^0)=\sigma(R)
(\mathbf H^wX^0+\mathbf c^w)$.

\emph{(g) Removing the jets.}  Write rows as $R=(R_{i,j})$ with blocks
$R_{i,j}\in K_w^r$.  Then $\Theta_N(R)_{i,j}=\sigma(R_{i,j})H^w+\sigma(R_{i,j+1})
H'^w$, with $R_{i,\eta+1}=0$.  So $F_k=\{R:R_{i,j}=0\text{ for }j>k\}$ is
$\Theta_N$-stable, and $F_k/F_{k-1}\cong V^n$ with $\Theta$ acting blockwise
($V$ as in Lemma~\ref{lem:25.5}).  Let $k_0$ be least with $W_R\cap
F_{k_0}\ne0$, and suppose $k_0\ge1$.  Then $W_R\cap F_{k_0}$ embeds into
$F_{k_0}/F_{k_0-1}\cong V^n$; a minimal nonzero stable subspace $N$ of its
image is simple, and some block projection $\mathrm{pr}_i$ is nonzero on $N$,
hence an isomorphism $N\to V$ by Lemma~\ref{lem:25.5}(2).  Let $\tilde N$
be the preimage of $N$ in $W_R\cap F_{k_0}$.  The map
$R\mapsto(R_{i,k_0},R_{i,k_0-1})$ is equivariant from $F_{k_0}$ to
$V\oplus V$ with $\Theta_2(A,B)=(\sigma(A)H^w,\sigma(B)H^w+\sigma(A)H'^w)$, and
the image of $\tilde N$ is a $\Theta_2$-stable subspace projecting
isomorphically onto the first summand.  So it is a graph
$\{(A,AS)\}$ with $S\in\Mat_r(K_w)$, and stability gives
$\sigma(A)\sigma(S)H^w+\sigma(A)H'^w=\sigma(A)H^wS$ for all $A$, that is
$H^wS-\sigma(S)H^w=H'^w$, against Lemma~\ref{lem:25.5}(4).  Hence
$W_0=W_R\cap F_0\ne0$.

\emph{(h) A torsion relation at $w$.}  On $F_0\cong V^n$ the operator
$\Theta_N$ acts blockwise, so, as in (g), $W_0$ contains a stable subspace
isomorphic to $V$; let $\iota\colon V\to W_0$ be an injective equivariant
map.  Its components $\mathrm{pr}_i\iota$ are endomorphisms of $V$, not all
zero, given by matrices $S_i$ with $H^wS_i=\sigma(S_i)H^w$.  By
Lemma~\ref{lem:25.5}(3) there are $a_1\in\Fq[t]\smallsetminus\{0\}$ and
$b_i\in\mathrm{End}_{\mathbb C_w}(\phi^w)$, not all zero, such that
$R\mapsto Ra_1S_i$ is right multiplication by $b_i$; and $a_1\iota$ still
maps into $W_0$, since $\sigma(a_1)=a_1$.  Applying $a_1\iota$ to the row of
$1\in\mathcal M$, the row $R_*$ whose block $(i,0)$ is the row of $b_i$ lies
in $W_0$, so $R_*X^0\in K_w$.  Let $F^0_i$ be the first coordinate of the
block $(i,0)$ of $X^0$.  The first $r-1$ rows of the system give that block
as $(F^0_i,\sigma F^0_i,\dots,\sigma^{r-1}F^0_i)$, and the last row gives
$\phi^w_\theta(F^0_i)=tF^0_i+z^w_i$.  The map
$e_i\colon\mathcal M\to\cG_w/K_w$, $m\mapsto m(F^0_i)\bmod K_w$, is
$\mathbb C_w$-linear, satisfies $e_i(\tau m)=\sigma e_i(m)$, and
$e_i(t\cdot m)=m(tF^0_i+z^w_i)\equiv t\,e_i(m)$, since
$m(z^w_i)\in\mathbb C_w$.  So $e_i(\sum_ap_a(t)\cdot\tau^a)\equiv
\sum_ap_a\sigma^aF^0_i$, and
$R_*X^0\equiv\sum_ie_i(b_i)=\sum_ib_i(F^0_i)\pmod{K_w}$.  Hence
$f=\sum_ib_i(F^0_i)\in K_w$, and, as the $b_i$ commute with
$\phi^w_\theta$,
\[
  \phi^w_\theta(f)-tf=\beta,\qquad\beta=\sum_ib_i(z^w_i)\in\mathbb C_w .
\]
If $f$ had a pole not algebraic over $\Fq$, its forward orbit under
$\gamma\mapsto\gamma^q$ would be infinite; take the last pole $\gamma_*$ on
that orbit.  Then $\kappa^w_r\sigma^r(f)$ has a pole at $\gamma_*^{q^r}$ and
none of $f$, $tf$, $\sigma^j(f)$ $(j<r)$ has one there, which is impossible.
So the poles of $f$ are algebraic over $\Fq$, and
$h=a_2f\in\mathbb C_w[t]$ for some $a_2\in\Fq[t]\smallsetminus\{0\}$, with
$\phi^w_\theta(h)-th=a_2\beta$.  The additive map
$\Lambda(\sum_jh_jt^j)=\sum_j\phi^w_{\theta^j}(h_j)$ kills $\phi^w_\theta(h)-th$
(both terms go to $\sum_j\phi^w_{\theta^{j+1}}(h_j)$) and sends $a_2\beta$ to
$\phi^w_{a_2(\theta)}(\beta)$.  So $\phi^w_{a_2(\theta)}\bigl(\sum_ib_i(z^w_i)\bigr)=0$.

\emph{(i) Return to $v$.}  Let $m_0$ bound the $\tau$-degrees of the $b_i$,
and fix $(i_0,k_0)$ with $\tau^{k_0}$-coefficient of $b_{i_0}$ nonzero.  The
conditions ``$\deg b_i\le m_0$, $b_i\phi_\theta=\phi_\theta b_i$,
$\phi_{a_2(\theta)}(\sum_ib_i(z_i))=0$, and $\beta_{i_0,k_0}u=1$'' are polynomial
equations in the coefficients of the $b_i$ and one variable $u$, with
coefficients in $E_0=\Fq(\theta,\kappa,z)$.  They have a solution in
$\mathbb C_w$ for the data $\varepsilon(\kappa),\varepsilon(z)$.  By the
Nullstellensatz a system over $E_0$ has a solution in one algebraically
closed field containing $E_0$ if and only if $1$ is not in the ideal it
generates, a condition on $E_0$ alone; as $\varepsilon$ is an isomorphism of
$E_0$ onto its image, the system for $\kappa,z$ has a solution in $\Cv$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:25.1}]
Since $G_{i,j}=\sigma X_{u_i}^{(j)}$ coordinatewise and $\sigma$ is an
automorphism of $\cG_v$ preserving $\Cv(t)$, the transcendence degree in the
theorem is that of the coordinates of $\mathbf X$.

\emph{Lower bound.}  Reorder so that $u_1,\dots,u_{\ell_\phi(u)}$ is an
$E_\phi$-basis of $\langle u_1,\dots,u_n\rangle$.  If the $r(\eta+1)\ell_\phi(u)$
coordinates of the $X^{(j)}_{u_i}$, $i\le\ell_\phi(u)$, were dependent,
Proposition~\ref{prop:25.6} would give $b_i$, not all zero, and
$a\ne0$ with $\phi_a(\sum_{i\le\ell_\phi(u)}b_i(z_i))=0$.  By
Lemma~\ref{lem:25.3}(1),(2), $|a\,\partial b_i|_v\le1$ and
$\phi_a(\sum_ib_i(\exp_\phi u_i))=\exp_\phi\bigl(a\sum_i\partial b_i\,u_i\bigr)$,
so Lemma~\ref{lem:25.3}(3) gives $\sum_i\partial b_i\,u_i=0$ with
$\partial b_i\in E_\phi$ not all zero, a contradiction.

\emph{Upper bound.}  Let $i>\ell_\phi(u)$.  Clearing denominators in $E_\phi=
\Frac\,\partial\mathrm{End}(\phi)$, there are $b\ne0$ and $b_{i'}$
($i'\le\ell_\phi(u)$) in $\mathrm{End}(\phi)$ with
$\partial b\,u_i=\sum_{i'}\partial b_{i'}u_{i'}$, and
Lemma~\ref{lem:25.3}(2) and additivity give
$b(F_{u_i})=\sum_{i'}b_{i'}(F_{u_{i'}})$.  Over $\Cv$, with $\mathcal
M_v=\Cv\{\tau\}$ as in Lemma~\ref{lem:25.5}, write
$b=\sum_ap_a(t)\cdot\tau^a$; since $\phi_\theta^k(F_u)=t^kF_u+\nu_k$ with
$\nu_k\in\Cv[t]$ (by $\phi_\theta(F_u)=tF_u+z$), one gets
$b(F_{u_i})=R_bX_{u_i}+\nu$ with $\nu\in\Cv[t]$ and $R_b=(p_a)\ne0$, and
likewise for the $b_{i'}$.  Put $K=\Cv(t)$.  Since
$\sigma(RX_u)=\Theta(R)X_u+\sigma(R)c_u$, every $\Theta^h(R_b)X_{u_i}$ lies in
$K(X_{u_1},\dots,X_{u_{\ell_\phi(u)}})$; by Lemma~\ref{lem:25.5}(2) over $\Cv$ (its
proof uses only that the field is algebraically closed and $\kappa_r\ne0$),
the $\Theta^h(R_b)$ span $K^r$, so the coordinates of $X_{u_i}$ lie in
$K(X_{u_1},\dots,X_{u_{\ell_\phi(u)}})$ and are affine-linear in them over $K$.  The
Leibniz rule for $\partial_t^{(j)}$ puts the jets $X^{(j)}_{u_i}$ in the
$K$-span of $1$ and the $X^{(j')}_{u_{i'}}$, $j'\le j$, $i'\le\ell_\phi(u)$.  Hence
the transcendence degree is at most $r(\eta+1)\ell_\phi(u)$.
\end{proof}

Put $P_{i,j,h}=\partial_t^{(j)}\sigma^hF_i(t)|_{t=\theta}$ for $0\le j\le \eta$
and $1\le h\le r$.  Evaluating \eqref{eq:25.1} at $t=\theta$, where
$(t-\theta)\alpha_0u_i/(\theta-t)=-u_i$ and every other series converges by
the bound $|\theta^{q^l}-\theta|\ge\delta$ $(l\ge1)$ of the proof of
Theorem~\ref{thm:25.7}, gives
\begin{equation}\label{eq:25.2}
  u_i=z_i-\sum_{h=1}^r\kappa_hP_{i,0,h}.
\end{equation}
Let $\xi=(\theta,\kappa_1,\dots,\kappa_r,u_1,\dots,u_n,z_1,\dots,z_n,
(P_{i,j,h}))$, to which any further numerical parameters may be added, and
let $X$ be its $\Fbar$-locus.  For $x$ near $\xi$ on the fixed-marking fibre $X_\theta$, let $\mathbf
G^{\mathrm{coh}}_x(\theta)$ be the coherent value at $\theta$
(Section~\ref{sec:5}) of the solution of the system displayed in
the proof below, with the coefficients $\kappa(x)$, $z(x)$ of $x$ (the system depends on
$x$ only through $\theta,\kappa(x),z(x)$); the
\emph{incidence} is the set of $x$ whose $P$-coordinates equal
$\mathbf G^{\mathrm{coh}}_x(\theta)$, and $p_{0,v}$ is its local dimension at
$\xi$.

\begin{theorem}[Drinfeld incidence at every finite place]
\label{thm:25.7}
\[
  \dim X=1+r(\eta+1)\dim_{E_\phi}\langle u_1,\dots,u_n\rangle+p_{0,v}.
\]
Equivalently, for $\xi$ as displayed,
\[
  \trdeg_kk\bigl(\kappa,u,z,(P_{i,j,h})\bigr)
  =r(\eta+1)\dim_{E_\phi}\langle u_1,\dots,u_n\rangle+p_{0,v}.
\]
The incidence is locally pure, and is cut out set-theoretically by as many
linear combinations of comparison equations as the functional degree on the
right.
\end{theorem}

\begin{proof}
Let $\mathbf X$ be as before Proposition~\ref{prop:25.6} and
$\mathbf G=\sigma\mathbf X$, whose coordinates are the $G_{i,j}$.  Applying
$\sigma$ to $\sigma\mathbf X=\mathbf H\mathbf X+\mathbf c$
(Lemma~\ref{lem:25.2}(3)) gives
\[
  \sigma\begin{pmatrix}\mathbf G\\1\end{pmatrix}=\mathfrak A
  \begin{pmatrix}\mathbf G\\1\end{pmatrix},\qquad
  \mathfrak A=\begin{pmatrix}\sigma\mathbf H&\sigma\mathbf c\\0&1\end{pmatrix},
  \qquad
  \det\mathfrak A=\Bigl(\pm\frac{t-\theta^q}{\kappa_r^q}\Bigr)^{n(\eta+1)} ,
\]
where $\sigma\mathbf H$, $\sigma\mathbf c$ have their coefficients raised to
the $q$-th power; $\mathfrak A$ is rational over $\Fq$ in $(\theta,\kappa,z,t)$.
We apply Theorem~B with $\mathbb F=\Fq$, $C=\mathbb P^1$, the marking $\theta$
(so $w=v$), the branch $g=(\mathbf G,1)\in\cG_v^{N+1}$, the tuple $\xi$
(which contains the marking, the coefficients $\kappa,z$, the further
parameters $u$ and any others), and the output $((P_{i,j,h}),1)$.

\emph{Goodness.}  The entries of $\mathfrak A$ are polynomial in $t$, and
those of $\mathfrak A^{-1}$ have poles only at $t=\theta^q$; since $\theta$ is
transcendental over $\Fq$, $\theta^{1/q^k}\ne\theta^q$ for all $k\ge0$.

\emph{The output is the coherent value.}  Let $\epsilon\in\Fbar$ be the
Teichm\"uller representative of the residue of $\theta$ at $v$ and
$\delta=|\theta-\epsilon|\in(0,1)$.  For $l\ge1$, $k\ge0$:
$\theta^{q^l}-\theta^{1/q^k}=(\epsilon^{q^l}-\epsilon^{1/q^k})+
((\theta-\epsilon)^{q^l}-(\theta-\epsilon)^{1/q^k})$; the first bracket is $0$
or a unit, and in the second $|\theta-\epsilon|^{q^l}<|\theta-\epsilon|^{1/q^k}$,
so $|\theta^{q^l}-\theta^{1/q^k}|\ge\delta$.  Every coordinate of $\mathbf G$ is
a series $\sum_m\alpha_m^{q^h}u_i^{q^{m+h}}(\theta^{q^{m+h}}-t)^{-(j+1)}$ with
$h\ge1$; it therefore converges at every $a_k=\theta^{1/q^k}$, uniformly in
$k$, with terms bounded by $\delta^{-(\eta+1)}|\alpha_mu_i^{q^m}|^{q^h}$.  Let
$\gamma_k$ be the column of these values, with last entry $1$; then
$\gamma_0=((P_{i,j,h}),1)$.  The identity $\sigma(\mathbf G,1)=\mathfrak
A(\mathbf G,1)$ is obtained (Lemma~\ref{lem:25.2}) by summing over $m$
identities between rational functions of $t$ with poles in
$\{\theta^{q^l}:l\ge1\}$, followed by a reindexing through the recursion of
the $\alpha_m$; at $t=a_k$ all the series involved are null families, so the
same computation gives $\gamma_{k+1}^{[q]}=\mathfrak A(\xi,a_k)\gamma_k$,
because the $q$-th power of the value at $a_{k+1}$ of such a series is the
value at $a_k$ of its twist.  Let $R^{(M)}$ be the truncation of
$(\mathbf G,1)$ to the terms $m\le M$, a rational vector.  Then
$\|R^{(M)}-g\|\to0$ and $\sup_k\|R^{(M)}(a_k)-\gamma_k\|\to0$ as $M\to\infty$,
so Lemma~\ref{lem:5.4}(4) gives $\gamma_k=g_{\xi,k}$ for all $k$; in
particular the output of $\xi$ is $g_{\xi,0}$.

\emph{Conclusion.}  By Theorem~\ref{thm:25.1},
$D=\trdeg_{\Cv(t)}\Cv(t)(\mathbf G,1)=r(\eta+1)\ell_\phi(u)$.  Theorem~B gives
$\dim X=1+D+p_{0,v}$ and local purity of the incidence, and its proof
(Section~\ref{sec:5.1}) gives the cut-out by $D$ of the
comparison coordinates.  Finally
$\dim X=\trdeg_{\Fbar}\Fbar(\theta,\kappa,u,z,P)=1+\trdeg_kk(\kappa,u,z,P)$,
because $\Fbar(\theta)$ is algebraic over $k$; this is the second form.
\end{proof}

\begin{remark}[the Carlitz module]
\label{rem:25.8}
For the Carlitz module, $r=1$, $\kappa_1=1$ and $E_\phi=k$.  Indeed, if
an endomorphism $b$ of $C$ has $\tau$-degree $m$ and leading coefficient
$\beta_m$, comparing the coefficients of $\tau^{m+1}$ in $bC_\theta=C_\theta b$
gives $\beta_m=\beta_m^q$, so $\beta_m\in\Fq^\times$, and $b-C_{\beta_m\theta^m}$
has lower degree; by induction on the degree every endomorphism is some
$C_a$ with $a\in A$, so $\mathrm{End}(C)=A$ and $\partial C_a=a$.  With $\eta=0$,
\eqref{eq:25.2} gives $u_i=z_i-P_{i,0,1}$, and
Theorem~\ref{thm:25.7} reads
$\trdeg_kk(u,e_{C,v}(u))=\dim_k\langle u\rangle_k+p_{0,v}$ for
$u_1,\dots,u_n$ in the convergence disc of $e_{C,v}$.  This contains
Theorem~\ref{thm:K}, by a second route that uses no Kummer arithmetic.
\end{remark}

\subsection{Credit for \texorpdfstring{Sections~\ref{sec:5}, \ref{sec:24}
and~\ref{sec:25}}{the results at every place}}

Theorem~B is the formula~\eqref{eq:4.3} of Theorem~A at
every place.  When the coefficient data are algebraic, $p_0=0$ and the
solution lies in the class of entire solutions to which Chen's $v$-adic
criterion \cite[Theorem~2.2.2]{Che25} applies, the equality of the
functional and the numerical transcendence degree is Matsuzuki's
\cite[Theorem~4.4]{Mat26}, at every finite place, derived from that
criterion; Theorem~B
adds transcendental data with the term $p_0$, general Gauss branches and
general curves, and its proof uses no criterion of
Anderson--Brownawell--Papanikolas type.  The nearest prior of
Theorem~\ref{thm:24.2} is Matsuzuki's comparison of functional
transcendence degrees across two places in one difference domain
\cite[\S5]{Mat26}, by Picard--Vessiot theory and for his class of motives;
Theorem~\ref{thm:24.2} allows arbitrary constant residual matrices.
Mishiba proved the $v$-adic functional theory of periods of $t$-motives,
for \'etale-normalized periods, and the $v$-adic criterion in rank one
\cite{Mis12}.  Theorem~\ref{thm:24.3} uses Papanikolas's functional theorem
\cite{Pap08}. For the algebraic independence of the specified CM
Carlitz periods see \cite[arXiv v3, Theorem~1.3.1]{CWY25}.
For results at infinity on periods, logarithms and their
hyperderivatives see \cite{CP12,Mau18,NP24,MN26}.
Theorem~B is deduced from
Theorem~A, whose proof in Appendix~\ref{sec:B} does not depend on the
place of the marking.

\section{The kernel of the finite-place map}
\label{sec:26}

For a nonempty index $\mathbf s=(s_1,\dots,s_r)$ of positive integers, of weight
$\mathrm{wt}(\mathbf s)=\sum s_i$, Thakur's multiple zeta value is
\[
  \zeta_A(\mathbf s)=\sum\frac{1}{a_1^{s_1}\cdots a_r^{s_r}}\in\ki,
\]
the sum over monic $a_i\in A$ with $\deg a_1>\dots>\deg a_r\ge0$
\cite{Tha04}.
Chang and Mishiba defined $v$-adic values $\zeta_A(\mathbf s)_v\in k_v$
through an $\infty$-adic presentation of $\zeta_A(\mathbf s)$ by Carlitz
multiple star polylogarithms at integral points, continued $v$-adically
\cite[Theorem~5.2.5, Definition~6.1.1]{CM21}.
Including $1$ as in Section~\ref{sec:1.8}, let
$\Zbar$ and $\Zbar_v$ be the $\kbar$-algebras they generate, and $\phi_v$ the homomorphism of
Section~\ref{sec:1.8} \cite[Theorem~1.2.3]{CCM22}.
Theorem~\ref{thm:N} is stated there.

The proof is given in Appendix~\ref{sec:E}. It uses the
Anderson--Brownawell--Papanikolas criterion at infinity, Chang's refined
criterion at the finite place, and the statements of Chang, Chen and
Mishiba and of Chang and Mishiba listed there as (E1)--(E4).

\emph{Credit.}  The map $\phi_v$, the inclusion
$(\zeta_A(q-1))\subseteq\ker\phi_v$ and the conjecture are due to Chang,
Chen and Mishiba \cite{CCM22}; the $v$-adic values to Chang and Mishiba
\cite{CM19,CM21}. Chen \cite[Remark~3.3.6]{Che25} gives homogeneity
over $\kbar$ in degree one. For the polynomial structure
at infinity see Lai \cite{Lai26}, and for weight grading and linear
descent at infinity see Chang \cite{Cha14}. The lifting criterion is
due to Anderson, Brownawell and Papanikolas \cite{ABP04}, with Chang's
refinement \cite{Cha09} and Chen's $v$-adic form \cite{Che25}.
Tsui \cite[v2, Theorems~1.2 and~1.3, Remark~1.5]{Tsu26a} and,
independently, Adam and Estienne
\cite[viXra:2609.0043v1, Th\'eor\`emes~3 and~5, p.~2]{AE26}
state weight grading and scalar extension from $k$ to $\kbar$ for
two algebras at every finite place $v$. One is generated by $v$-adic
Carlitz multiple polylogarithms at algebraic points in the convergence
domain with all coordinates nonzero. The other is generated by
$v$-adic multiple zeta values.
We adapt Tsui's finite-place Frobenius
column for strict sums \cite[v2, \S\S3.1--3.3]{Tsu26a}. Tsui states the
kernel conjecture over $k$ in \cite[v2, Conjecture~4.1]{Tsu26b}.
Appendix~\ref{sec:E} obtains
the reverse inclusion by descent through the infinite place.

\part{Formal periods and regular Frobenius modules}
\section{Regular Frobenius modules}
\label{sec:27}

\subsection{The Gauss field}
\label{sec:27.1}

Throughout, $w$ is a place of $k=\Fq(\theta)$, $|\cdot|$ is an absolute value
of $\Cw$ extending that of $k_w$, and $K\subset\Cw$ is an algebraically closed
field containing $\kbar$.  Since $\theta$ is transcendental over $\Fq$, the
points $a_i=\theta^{1/q^i}\in\kbar$ $(i\ge0)$ are pairwise distinct.  Put
\[
  E=K(t),\qquad F=\Fq(t),\qquad \cO_i=K[t]_{(t-a_i)}\quad(i\ge0).
\]
The Gauss norm of $f=\sum_jc_jt^j\in\Cw[t]$ is $\|f\|=\max_j|c_j|$; it is
multiplicative and extends to $\Cw(t)$.  Let $\cG$ be the completion of
$\Cw(t)$ for it; its residue field is $\Fbar(t)$.  The map $\tau$, which
raises the coefficients of a rational function to the $q$-th power and fixes
$t$, satisfies $\|\tau f\|=\|f\|^q$; since $\Cw$ is perfect it is an
automorphism of $\Cw(t)$, and it extends to a continuous automorphism of
$\cG$.  It maps $E$ onto $E$, because $K$ is perfect, and
$\tau(t-a_{i+1})=t-a_i$, so $\tau(\cO_{i+1})=\cO_i$.  For vectors and
matrices, $\|\cdot\|$ is the maximum of the norms of the entries, and $\tau$
acts entrywise.

\begin{lemma}\label{lem:27.1}
The fixed field of $\tau$ in $\cG$ is $F=\Fq(t)$.
\end{lemma}

\begin{proof}
Clearly $F$ is fixed.  If $f\in\cG$ is fixed and nonzero, then
$\|f\|=\|f\|^q$, so $\|f\|=1$.  Its residue $\bar f\in\Fbar(t)$ is fixed by
the coefficient Frobenius, hence lies in $\Fq(t)$, the fixed field of
$\operatorname{Gal}(\Fbar/\Fq)$ acting on coefficients.  Choose $r\in\Fq(t)$
with residue $\bar f$; then $\|r\|=1$ and $f-r$ is fixed with $\|f-r\|<1$,
so $f-r=0$.
\end{proof}

\begin{lemma}[threshold]\label{lem:27.2}
Let $D\in\GL_s(\Cw(t))$ and let $h\in\cG^s$ satisfy $h=D\,\tau h$.  If
$h\ne0$ then $\|h\|\ge\|D\|^{-1/(q-1)}$.
\end{lemma}

\begin{proof}
$\|h\|=\|D\,\tau h\|\le\|D\|\,\|h\|^q$, and $\|h\|>0$.
\end{proof}

\begin{lemma}\label{lem:27.3}
Let $B\in\GL_r(\Cw(t))$.  Solutions $\gamma_1,\dots,\gamma_m\in\cG^r$ of
$\gamma=B\,\tau\gamma$ that are linearly independent over $F$ are linearly
independent over $\cG$.  In particular the solutions form an $F$-vector
space of dimension at most $r$.
\end{lemma}

\begin{proof}
Take a nontrivial relation $\sum_jc_j\gamma_j=0$ over $\cG$ with the fewest
nonzero coefficients, normalized so that $c_1=1$.  Applying $B\tau$ gives
$\sum_j\tau(c_j)\gamma_j=0$, and subtracting gives a shorter relation
$\sum_j(\tau(c_j)-c_j)\gamma_j=0$.  So $\tau(c_j)=c_j$ for all $j$, and
$c_j\in F$ by Lemma~\ref{lem:27.1}.
\end{proof}

\subsection{Modules and morphisms}

\begin{definition}\label{def:27.4}
A \emph{regular Frobenius module} $V$ over $K$ of rank $r_V$ is a matrix
$B_V\in\GL_{r_V}(E)$ with $B_V,B_V^{-1}\in\Mat_{r_V}(\cO_i)$ for every
$i\ge0$.  A \emph{morphism} $H\colon V\to W$ is a matrix
$H\in\Mat_{r_W\times r_V}(E)$ with
\begin{equation}\label{eq:27.1}
  H\,B_V=B_W\,\tau(H).
\end{equation}
The \emph{Betti space} is $\cB_w(V)=\{\gamma\in\cG^{r_V}:\gamma=B_V\tau\gamma\}$,
an $F$-vector space of dimension at most $r_V$ (Lemma~\ref{lem:27.3});
$V$ is \emph{full} if equality holds.  The \emph{de~Rham fibre} is
$\cD(V)=K^{r_V}$, and $\cD(H)=H(\theta)$.
\end{definition}

Direct sums are block diagonal; the tensor product is
$B_{V\otimes W}=B_V\otimes B_W$ (Kronecker product), with
$\cD(V\otimes W)=\cD(V)\otimes\cD(W)$ and Betti vectors $\gamma\otimes\delta$;
the dual is $B_{V^\vee}=(B_V^{\top})^{-1}$; the unit $\mathbf 1$ is the rank-one
module $B=1$.  All are regular.  If $\gamma\in\cB_w(V)$ then
$H\gamma\in\cB_w(W)$ for every morphism $H$, because
$B_W\tau(H\gamma)=B_W\tau(H)\tau\gamma=HB_V\tau\gamma=H\gamma$.  For
$b\in F$, multiplication by $b$ is a morphism $V\to V$.  The evaluation map
$\mathrm{ev}\colon V\otimes V^\vee\to\mathbf 1$, $x\otimes y\mapsto y^\top x$,
is a morphism, because $(B_V^{-\top}y)^\top(B_Vx)=y^\top x$.

\begin{lemma}\label{lem:27.5}
Every morphism $H\colon V\to W$ has entries in $\cO_i$ for every $i\ge0$, and
the rank of $H(a_i)$ equals the rank of $H$ over $E$.
\end{lemma}

\begin{proof}
For a nonzero rational matrix $M$ let $\nu_i(M)$ be the least order at $a_i$
of its entries.  By~\eqref{eq:27.1}, $H=B_W\tau(H)B_V^{-1}$ and
$\tau(H)=B_W^{-1}HB_V$, and $B_V^{\pm1},B_W^{\pm1}$ are invertible over
$\cO_i$, so $\nu_i(H)=\nu_i(\tau H)$.  Since $\tau(t-a_{i+1})=t-a_i$,
$\nu_i(\tau H)=\nu_{i+1}(H)$.  Hence $\nu_i(H)$ does not depend on $i$; a
pole at one $a_i$ would be a pole at infinitely many distinct points, which
is impossible for a rational matrix.  For the rank, let $\rho$ be the rank of
$H$ over $E$.  The exterior power $\bigwedge^\rho H$ is a nonzero morphism
$\bigwedge^\rho V\to\bigwedge^\rho W$, and the same argument shows that the
least order of its entries at $a_i$ does not depend on $i$; a positive value
would be a zero of the nonzero entries at infinitely many points.  So for
every $i$ some $\rho\times\rho$ minor of $H$ is nonzero at $a_i$.
\end{proof}

In particular $\cD$ is a faithful functor: $H(\theta)=0$ forces $H=0$.

\begin{lemma}[subobjects]\label{lem:27.6}
Let $U\subseteq E^r$ be a subspace with $B_V\tau(U)=U$.  There is
$P\in\GL_r(K[t])$ whose first $\dim U$ columns form a basis of the
$K[t]$-module $U\cap K[t]^r$, and for every such $P$
\begin{equation}\label{eq:27.2}
  P^{-1}B_V\,\tau(P)=\begin{pmatrix}B_U&*\\0&B_Q\end{pmatrix}
\end{equation}
with regular Frobenius modules $B_U$ and $B_Q$.  The first columns $P_U$ of
$P$ form a morphism $U\to V$, and the last rows $H_Q$ of $P^{-1}$ a morphism
$V\to Q$.
\end{lemma}

\begin{proof}
$U\cap K[t]^r$ is a saturated submodule of the free $K[t]$-module $K[t]^r$,
hence a direct summand since $K[t]$ is a principal ideal domain; a basis of
it extends to a basis of $K[t]^r$, the columns of $P$.  The matrix
$P^{-1}B_V\tau(P)$ maps the span of the first $\dim U$ standard vectors to
itself, because $B_V\tau(U)=U$ and $\tau(P)$ has the same first-column span
property for $\tau(U)$; so it is block upper triangular.  It lies in
$\GL_r(\cO_i)$ for every $i$, since $P^{\pm1}$ and $\tau(P)^{\pm1}$ are
polynomial; the diagonal blocks of a block-triangular invertible matrix over
the local ring $\cO_i$ are invertible over $\cO_i$.  Comparing the first
columns of $B_V\tau(P)=P\cdot(P^{-1}B_V\tau P)$ gives
$B_V\tau(P_U)=P_UB_U$, which is~\eqref{eq:27.1}; comparing the last rows
of $(P^{-1}B_V\tau P)\,\tau(P)^{-1}=P^{-1}B_V$ gives $B_Q\tau(H_Q)=H_QB_V$.
\end{proof}

The \emph{least rational support} of a vector $z\in\cG^r$ is
\[
  U_z=\{x\in E^r:\ \ell x=0\ \text{for every row }\ell\in E^{1\times r}
  \text{ with }\ell z=0\}.
\]

\begin{lemma}\label{lem:27.7}
$U_z$ is the least $E$-subspace $U\subseteq E^r$ with $z\in U\otimes_E\cG$.  If
$z=B\,\tau z$ for some $B\in\GL_r(E)$ then $B\tau(U_z)=U_z$.
\end{lemma}

\begin{proof}
If $z\in U\otimes_E\cG$, every row vanishing on $U$ kills $z$, so $U_z\subseteq U$.
Conversely $U_z$ is the common kernel of the rows killing $z$, and kernels
commute with the flat extension $E\to\cG$, so $z\in U_z\otimes_E\cG$.  If
$z=B\tau z$, then $B\tau(U_z)$ is an $E$-subspace of the same dimension
(since $\tau$ is a semilinear bijection of $E^r$) and
$z=B\tau z\in B\tau(U_z)\otimes_E\cG$; by minimality $U_z\subseteq B\tau(U_z)$,
hence equality.
\end{proof}

\begin{lemma}\label{lem:27.8}
Let $0\to U\to V\to Q\to0$ be the sequence of Lemma~\ref{lem:27.6}.  If
$V$ is full then so are $U$ and $Q$, and $H_Q\colon\cB_w(V)\to\cB_w(Q)$ is
surjective.
\end{lemma}

\begin{proof}
The Betti vectors of $V$ in $U\otimes\cG$ are the vectors $P_U\gamma$ with
$\gamma\in\cB_w(U)$, and they form the kernel of $H_Q$ on $\cB_w(V)$.  Hence
$r_V=\dim\cB_w(V)\le\dim\cB_w(U)+\dim H_Q\cB_w(V)\le r_U+\dim\cB_w(Q)\le
r_U+r_Q=r_V$, and all inequalities are equalities.
\end{proof}

\section{Formal periods}
\label{sec:28}

A \emph{saturated tensor class} $\sC$ is a class of regular Frobenius modules
over $K$ that contains $\mathbf 1$, is closed under direct sums, tensor
products and duals, and contains $U$ and $Q$ whenever it contains $V$ in
Lemma~\ref{lem:27.6}.  The class $\sC(K)$ of all regular Frobenius
modules over $K$ is one.

\begin{definition}\label{def:28.1}
The \emph{formal-period algebra} $\widehat{\cP}_K(\sC,w)$ is the commutative $K$-algebra
generated by symbols $[V,\omega,\gamma]$, with $V\in\sC$,
$\omega\in\cD(V)^\vee=K^{1\times r_V}$ and $\gamma\in\cB_w(V)$, subject to the
following rules.
\begin{enumerate}[label=(P\arabic*),leftmargin=*]
\item \emph{Additivity and products.}  The symbol is $K$-linear in $\omega$
and additive in $\gamma$; $[V,\omega,b\gamma]=b(\theta)[V,\omega,\gamma]$
for $b\in F$; $[\mathbf 1,1,1]=1$;
$[V\oplus W,(\omega,\eta),(\gamma,\delta)]=[V,\omega,\gamma]+[W,\eta,\delta]$;
and
\[
  [V,\omega,\gamma]\,[W,\eta,\delta]=[V\otimes W,\omega\otimes\eta,
  \gamma\otimes\delta].
\]
\item \emph{Functoriality.}  For a morphism $H\colon V\to W$ in $\sC$ and
$\lambda\in\cD(W)^\vee$,
$[V,\lambda H(\theta),\gamma]=[W,\lambda,H\gamma]$.
\item \emph{Frobenius--Stokes.}  Let $V\in\sC$, $\gamma\in\cB_w(V)$,
$H\in\Mat_{s\times r_V}(\cO_0)$ and $D\in\GL_s(E)$ with $HB_V=D\,\tau(H)$.
If $\|H\gamma\|<\|D\|^{-1/(q-1)}$, then $[V,\lambda H(\theta),\gamma]=0$ for
every $\lambda\in K^{1\times s}$.
\end{enumerate}
We write $\widehat{\cP}_K$ for $\widehat{\cP}_K(\sC(K),w)$ when the place is clear.
\end{definition}

Here $b(\theta)$ and $H(\theta)$ are defined because elements of $F$ have no
pole at the transcendental point $\theta$ and morphisms are regular at
$a_0=\theta$ (Lemma~\ref{lem:27.5}).  The rule (P3) is a finite
condition on rational data and on an approximation of $\gamma$; it does not
impose any numerical equality.

\begin{lemma}[functional relations are formal]\label{lem:28.2}
Let $V\in\sC$, $z\in\cB_w(V)$, and let $\ell\in\cO_0^{1\times r_V}$ satisfy
$\ell z=0$ in $\cG$.  Then $[V,\ell(\theta),z]=0$ in $\widehat{\cP}_K(\sC,w)$.
\end{lemma}

\begin{proof}
Let $U=U_z$.  By Lemma~\ref{lem:27.7}, $B_V\tau(U)=U$; let $P$, $P_U$ and
$B_U$ be as in Lemma~\ref{lem:27.6}, so that $U\in\sC$ and $P_U\colon
U\to V$ is a morphism.  Since $z\in U\otimes\cG$ and $P^{-1}z$ has zero last
coordinates, $z=P_Uz_U$ where $z_U$ consists of the first $\dim U$
coordinates of $P^{-1}z$; the block form~\eqref{eq:27.2} gives
$z_U=B_U\tau z_U$, so $z_U\in\cB_w(U)$.  The row $\ell$ kills $z$, hence
vanishes on $U$, so $\ell P_U=0$.  By (P2),
\[
  [V,\ell(\theta),z]=[V,\ell(\theta),P_Uz_U]=[U,\ell(\theta)P_U(\theta),z_U]
  =[U,(\ell P_U)(\theta),z_U]=0.\qedhere
\]
\end{proof}

No semisimplicity is used: $U$ need not have a Frobenius-stable complement.

\section{Evaluation at the characteristic point}
\label{sec:29}

An element of $\cG$ cannot in general be evaluated at $\theta$.  Only Betti
vectors are evaluated, by continuation along the backward orbit.

\begin{lemma}\label{lem:29.1}
For every nonzero $f\in\Cw(t)$, $f$ has no zero or pole at $a_i$ for all
large $i$, and $\lim_{i\to\infty}|f(a_i)|=\|f\|$.
\end{lemma}

\begin{proof}
It suffices to treat $f=t-\alpha$, $\alpha\in\Cw$, for which
$\|f\|=\max(1,|\alpha|)$; the $a_i$ are distinct, so each zero and pole
occurs at most once.  If $w=\infty$, then $|a_i|=|\theta|^{1/q^i}>1$ and
$|a_i|\to1$.  If $|\alpha|>1$ then $|a_i-\alpha|=|\alpha|$ once
$|a_i|<|\alpha|$; if $|\alpha|\le1$ then $|a_i-\alpha|=|a_i|\to1$.  If $w$ is
finite, $\theta$ is integral at $w$; write $\theta=\beta+\delta$ with $\beta$
the Teichm\"uller representative of its residue (or $\beta=0$) and
$|\delta|<1$.  Then $a_i=\beta_i+\delta_i$ with $\beta_i=\beta^{1/q^i}$ in a
finite set of roots of unity and zero, and $|\delta_i|=|\delta|^{1/q^i}\to1$
from below, with $\delta\ne0$ because $\theta$ is not algebraic over $\Fq$.
If $|\alpha|>1$ then $|a_i-\alpha|=|\alpha|$.  If $|\alpha|\le1$, write
$\alpha=\gamma+\epsilon$ in the same way; if $\beta_i\ne\gamma$ then
$|a_i-\alpha|=1$, and if $\beta_i=\gamma$ then
$|a_i-\alpha|=|\delta_i-\epsilon|=|\delta_i|$ as soon as
$|\delta_i|>|\epsilon|$.  In all cases $|a_i-\alpha|\to1$.
\end{proof}

For a regular Frobenius module $V$ put $M_V=\max(1,\|B_V\|)$.  A \emph{seed}
for $\gamma\in\cB_w(V)$ is a vector $r\in\Cw(t)^{r_V}$ with
$\|r-\gamma\|<M_V^{-1/(q-1)}$.  Seeds exist, and may be chosen in
$\kbar(t)^{r_V}$ and arbitrarily close to $\gamma$, because $\kbar$ is dense in
$\Cw$ and $\Cw(t)$ is dense in $\cG$.  (The algebraic closure of $k_w$ is
dense in $\Cw$, and each of its elements $\alpha$ is a root of a monic
$f\in k_w[X]$ of some degree $n$; if $g\in k[X]$ is monic of degree $n$ with
coefficients close to those of $f$, its roots $\beta_1,\dots,\beta_n\in\kbar$
satisfy $\prod_j|\alpha-\beta_j|=|g(\alpha)-f(\alpha)|$, which is small, so
some $\beta_j$ is close to $\alpha$.)  For a rational $f$ and $j\ge0$ we have
$(\tau^jf)(a_i)=f(a_{i+j})^{q^j}$ wherever the right side is defined; for a
vector $y$ we write $y^{[q]}$ for the entrywise $q$-th power.

\begin{proposition}[evaluation]\label{prop:29.2}
Let $V$ be a regular Frobenius module, $\gamma\in\cB_w(V)$, and $r$ a seed for
$\gamma$; put $r_N=(B_V\tau)^Nr$.
\begin{enumerate}[label=(\alph*)]
\item $r_N\to\gamma$ in $\cG$.
\item There is $i_0$ such that for every $i\ge i_0$ the limit
$y_i=\lim_{N\to\infty}r_N(a_i)$ exists, and there are $\epsilon_N\to0$ with
$|y_i-r_N(a_i)|\le\epsilon_N$ for all $i\ge i_0$.
\item $y_i=B_V(a_i)\,y_{i+1}^{[q]}$ for $i\ge i_0$.  Define $y_i$ for
$0\le i<i_0$ by this formula.
\item The $y_i$ do not depend on the seed.  We write $y_i(\gamma)$ and
$\per_w(\gamma)=y_0(\gamma)$.
\item For a morphism $H\colon V\to W$, $y_i(H\gamma)=H(a_i)y_i(\gamma)$;
moreover $y_i(\gamma+\gamma')=y_i(\gamma)+y_i(\gamma')$,
$y_i(b\gamma)=b(a_i)y_i(\gamma)$ for $b\in F$,
$y_i(\gamma\otimes\delta)=y_i(\gamma)\otimes y_i(\delta)$, and $y_i$ is
compatible with direct sums.
\item Let $w=\infty$.  If $B_V$ has polynomial entries and the entries of
$\gamma$ are entire power series in $t$, then $y_i(\gamma)=\gamma(a_i)$ for
every $i\ge0$.
\end{enumerate}
\end{proposition}

\begin{proof}
Write $B=B_V$, $M=M_V$, $\rho=M^{-1/(q-1)}$.  The map $x\mapsto B\tau x$ is
additive and $\|B\tau x\|\le M\|x\|^q$.

(a) $r_N-\gamma=(B\tau)^N(r-\gamma)$ has norm at most
$M^{(q^N-1)/(q-1)}\|r-\gamma\|^{q^N}=\rho\,(\|r-\gamma\|/\rho)^{q^N}\to0$.

(b) Put $e=B\tau r-r=B\tau(r-\gamma)-(r-\gamma)$.  Then
$\|e\|\le\max(M\|r-\gamma\|^q,\|r-\gamma\|)=\|r-\gamma\|<\rho$.  Choose
$M'>M$ and $\eta'$ with $\|e\|<\eta'<M'^{-1/(q-1)}$.  By
Lemma~\ref{lem:29.1} there is $i_0$ such that for all $j\ge i_0$ the
entries of $B$, $e$ and $r$ are regular at $a_j$, $|B(a_j)|\le M'$ and
$|e(a_j)|\le\eta'$.  For $i\ge i_0$,
\[
  r_{N+1}(a_i)-r_N(a_i)=\bigl((B\tau)^Ne\bigr)(a_i)
  =B(a_i)\,B(a_{i+1})^{[q]}\cdots B(a_{i+N-1})^{[q^{N-1}]}\,
   e(a_{i+N})^{[q^N]},
\]
of absolute value at most
$M'^{(q^N-1)/(q-1)}\eta'^{q^N}=\rho'(\eta'/\rho')^{q^N}$ with
$\rho'=M'^{-1/(q-1)}$.  These bounds are summable and independent of $i$,
which gives (b) with $\epsilon_N=\rho'(\eta'/\rho')^{q^N}$.

(c) $r_{N+1}(a_i)=B(a_i)\,(\tau r_N)(a_i)=B(a_i)\,r_N(a_{i+1})^{[q]}$; let
$N\to\infty$.

(d) If $r'$ is another seed, then $(B\tau)^Nr-(B\tau)^Nr'=(B\tau)^N(r-r')$
with $\|r-r'\|<\rho$, and the estimate of (b), with $e$ replaced by $r-r'$,
shows that it tends to $0$ at $a_i$ for all large $i$.  So the two families
agree for large $i$, hence for all $i$ by (c).

(e) Choose a seed $r$ for $\gamma$ so close that $Hr$ is a seed for
$H\gamma$.  From~\eqref{eq:27.1}, $B_W\tau(Hx)=HB_V\tau x$, so
$(B_W\tau)^N(Hr)=H(B_V\tau)^Nr$.  By Lemma~\ref{lem:27.5}, $H$ is
regular at every $a_i$; evaluating at $a_i$ for large $i$ and letting
$N\to\infty$ gives $y_i(H\gamma)=H(a_i)y_i(\gamma)$ for large $i$.  For
smaller $i$, by descending induction,
\begin{align*}
  y_i(H\gamma)&=B_W(a_i)\,H(a_{i+1})^{[q]}\,y_{i+1}(\gamma)^{[q]}
  =\bigl(B_W\tau(H)\bigr)(a_i)\,y_{i+1}(\gamma)^{[q]}\\
  &=H(a_i)B_V(a_i)\,y_{i+1}(\gamma)^{[q]}=H(a_i)y_i(\gamma).
\end{align*}
Additivity follows from additivity of $B\tau$, and the case of $b\in F$ from
the morphism $b\colon V\to V$.  For tensor products, if $r$ and $s$ are seeds
close enough to $\gamma$ and $\delta$ then $r\otimes s$ is a seed for
$\gamma\otimes\delta$, and $(B_V\otimes B_W)\tau(r\otimes s)=(B_V\tau
r)\otimes(B_W\tau s)$, so the approximants and their values multiply.  Direct
sums are clear.

(f) Lemma~\ref{lem:29.6} proves this for rational $B_V$; for polynomial
$B_V$ there is a shorter argument.  Here $|a_i|\le|\theta|$ for all $i$.  Let $M_1=\max(1,\sup_{|x|\le|\theta|}
|B(x)|)$, and let $r$ be a truncation of $\gamma$ with
$\epsilon=\sup_{|x|\le|\theta|}|r(x)-\gamma(x)|<M_1^{-1/(q-1)}$.  The Gauss
norm is the supremum norm on the closed unit disc, so $\|r-\gamma\|\le\epsilon$
and $r$ is a seed, since $M\le M_1$.  The identity $\gamma=B\tau\gamma$ holds
between entire functions, and $(\tau f)(x)=f(x^{1/q})^q$ for entire $f$, so
$\gamma(a_i)=((B\tau)^N\gamma)(a_i)$ and
\[
  |r_N(a_i)-\gamma(a_i)|=\bigl|\bigl((B\tau)^N(r-\gamma)\bigr)(a_i)\bigr|
  \le M_1^{(q^N-1)/(q-1)}\epsilon^{q^N}\to0
\]
for every $i\ge0$.  Hence $y_i=\gamma(a_i)$ for large $i$; both sides satisfy
the recursion (c), so equality holds for all $i$.
\end{proof}

\begin{proposition}\label{prop:29.3}
Let $V$ be a regular Frobenius module, $g\in\cB_w(V)$, and
$f\in E[Z_1,\dots,Z_{r_V}]$.
\begin{enumerate}[label=(\alph*)]
\item If $f(t,g)=0$ in $\cG$ and the coefficients of $f$ lie in $\cO_i$, then
$f(a_i,y_i(g))=0$.
\item If $f(t,g)\ne0$, then $\lim_{i\to\infty}|f(a_i,y_i(g))|=\|f(t,g)\|$; in
particular $f(a_i,y_i(g))\ne0$ for all large $i$.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) Let $d=\deg f$ and let $z_d(Z)$ be the column
$1\oplus Z\oplus Z^{\otimes2}\oplus\cdots\oplus Z^{\otimes d}$, so that
$f(t,Z)=\ell(t)z_d(Z)$ for a row $\ell$ with entries in $\cO_i$, and
$z=z_d(g)$ is a Betti vector of $W=\bigoplus_{j\le d}V^{\otimes j}$.  As in
the proof of Lemma~\ref{lem:28.2}, $z=P_Uz_U$ with $P_U\colon
U\to W$ a polynomial morphism, $z_U\in\cB_w(U)$, and $\ell P_U=0$.  By
Proposition~\ref{prop:29.2}(e),
$y_i(z)=z_d(y_i(g))$ and $y_i(z)=P_U(a_i)y_i(z_U)$, so
$f(a_i,y_i(g))=(\ell P_U)(a_i)\,y_i(z_U)=0$.

(b) Let $c=\|f(t,g)\|>0$, choose a seed and use the notation of
Proposition~\ref{prop:29.2}.  Since $r_N\to g$, there is $N_0$ with
$\|f(t,r_N)\|=c$ for $N\ge N_0$.  Let $Y=\max(1,2\|g\|)$ and let $A$ bound
$|f_\alpha(a_i)|$ for the coefficients $f_\alpha$ of $f$ and all large $i$
(Lemma~\ref{lem:29.1}).  For $N\ge N_0$ and $i$ large,
$|r_N(a_i)|\le Y$ and $|y_i|\le Y$, so the ultrametric inequality gives
$|f(a_i,y_i)-f(a_i,r_N(a_i))|\le AY^d\epsilon_N$ with $d=\deg f$.  Fix $N$
with $AY^d\epsilon_N<c$.  Since $f(a_i,r_N(a_i))$ is the value at $a_i$ of the
nonzero rational function $f(t,r_N)$, Lemma~\ref{lem:29.1} gives
$|f(a_i,r_N(a_i))|\to c$, and therefore $|f(a_i,y_i)|=|f(a_i,r_N(a_i))|$ for
all large $i$.
\end{proof}

\begin{corollary}\label{cor:29.4}
The assignment $[V,\omega,\gamma]\mapsto\omega\,\per_w(\gamma)$ extends to a
$K$-algebra homomorphism $\per_w\colon\widehat{\cP}_K(\sC,w)\to\Cw$.
\end{corollary}

\begin{proof}
(P1) and (P2) hold by Proposition~\ref{prop:29.2}(e).  For (P3),
$h=H\gamma$ satisfies $D\tau h=D\tau(H)\tau\gamma=HB_V\tau\gamma=h$, so $h=0$
by Lemma~\ref{lem:27.2}; then Proposition~\ref{prop:29.3}(a),
applied to the linear form $\lambda H(t)Z$, gives
$\lambda H(\theta)\per_w(\gamma)=0$.
\end{proof}

\begin{lemma}\label{lem:29.5}
Let $L\subseteq\Cw$ be a complete subfield containing $\theta$.  If $B_V$ has
coefficients in $L$ and $\gamma$ has a seed in $L(t)^{r_V}$, then
$\per_w(\gamma)\in L^{r_V}$.
\end{lemma}

\begin{proof}
For $i\ge i_0$, Proposition~\ref{prop:29.2}(c) gives
$y_0=\prod_{j<i}(\tau^jB_V)(\theta)\cdot y_i^{[q^i]}$, and
$y_i^{[q^i]}=\lim_N(\tau^ir_N)(\theta)$.  The matrices $\tau^jB_V$ and
$\tau^ir_N$ have coefficients in $L$, and $L$ is closed.
\end{proof}

\begin{lemma}[entire solutions at $\infty$]\label{lem:29.6}
Let $w=\infty$, let $V$ be a regular Frobenius module over $K$, and let
$\gamma\in\cB_\infty(V)$ have entries that are entire power series in $t$.  Then
$y_i(\gamma)=\gamma(a_i)$ for every $i\ge0$; in particular
$\per_\infty(\gamma)=\gamma(\theta)$.
\end{lemma}

\begin{proof}
Write $B=B_V$, $M=M_V$ and $\gamma=\sum_{n\ge0}c_nt^n$ with
$c_n\in\Ci^{r_V}$ and $|c_n|^{1/n}\to0$.  Entire power series lie in the
completion of $\Ci[t]$ for the Gauss norm, the Tate algebra of the closed unit
disc, which is a subring of $\cG$.  Recall $|a_j|=|\theta|^{1/q^j}$, which
decreases to $1$.

\emph{The recursion for the values.}  Let $Q\in K[t]$ be the least common
denominator of the entries of $B$, written in lowest terms.  Since $B$ is
regular at every $a_i$, $Q(a_i)\neq0$.  The power series
$\tau\gamma=\sum_nc_n^{[q]}t^n$ is entire, so the entries of
$Q\gamma-(QB)\,\tau\gamma$ are entire power series.  Their image in $\cG$ is
$Q(\gamma-B\tau\gamma)=0$, so they vanish as power series, hence as functions
on $\Ci$.  Evaluate at $t=a_i$ and use
$(\tau\gamma)(a_i)=\sum_nc_n^{[q]}a_{i+1}^{qn}=\gamma(a_{i+1})^{[q]}$:
\begin{equation}\label{eq:29.1}
  \gamma(a_i)=B(a_i)\,\gamma(a_{i+1})^{[q]}\qquad(i\ge0).
\end{equation}

\emph{Large $i$.}  Choose $M'>M$, and by Lemma~\ref{lem:29.1} an $i_0$
with $|B(a_j)|\le M'$ for all $j\ge i_0$.  Put $\rho'=M'^{-1/(q-1)}$ and
$\rho_0=|a_{i_0}|\ge1$, so $|a_j|\le\rho_0$ for $j\ge i_0$.  Since $\gamma$ is
entire, $|c_n|\rho_0^n\to0$.  Choose $n_0$ with
$\epsilon:=\sup_{n>n_0}|c_n|\rho_0^n<\rho'$, and let
$r=\sum_{n\le n_0}c_nt^n$.  Then $e:=r-\gamma=-\sum_{n>n_0}c_nt^n$ satisfies
$|e(z)|\le\epsilon$ for $|z|\le\rho_0$, and
$\|e\|=\sup_{n>n_0}|c_n|\le\epsilon<\rho'<M^{-1/(q-1)}$.  So $r$ is a seed for
$\gamma$.  Put $r_N=(B\tau)^Nr$.  For $i\ge i_0$ and $N\ge1$, iterating
$r_{N'+1}(a_j)=B(a_j)\,r_{N'}(a_{j+1})^{[q]}$ (proof of
Proposition~\ref{prop:29.2}(c)) gives
$r_N(a_i)=B(a_i)\,B(a_{i+1})^{[q]}\cdots B(a_{i+N-1})^{[q^{N-1}]}\,r(a_{i+N})^{[q^N]}$,
and iterating~\eqref{eq:29.1} gives the same formula with $\gamma$ in
place of $r$; subtracting,
\[
  r_N(a_i)-\gamma(a_i)=B(a_i)\,B(a_{i+1})^{[q]}\cdots
  B(a_{i+N-1})^{[q^{N-1}]}\,e(a_{i+N})^{[q^N]} .
\]
Its absolute value is at most
$M'^{(q^N-1)/(q-1)}\epsilon^{q^N}=\rho'(\epsilon/\rho')^{q^N}$, which tends to
$0$.  Hence $\lim_Nr_N(a_i)=\gamma(a_i)$ for every $i\ge i_0$.  By
Proposition~\ref{prop:29.2}(b) and~(d), $y_i(\gamma)=\gamma(a_i)$ for all
large $i$.  Both families satisfy the recursion of
Proposition~\ref{prop:29.2}(c), by~(c) and by~\eqref{eq:29.1}
respectively, so by descending induction they agree for every $i\ge0$.
\end{proof}

\section{The structure of the formal-period algebra}
\label{sec:30}

\subsection{Packets}

A \emph{packet} is a finite family $g=(\gamma_1,\dots,\gamma_m)$ of Betti
vectors $\gamma_j\in\cB_w(V_j)$ of regular Frobenius modules over $K$; we
identify it with the concatenated column $g\in\cG^n$, $n=\sum r_{V_j}$, a
Betti vector of $V_g=\bigoplus_jV_j$.  Put
\begin{gather*}
  \cI(g)=\{f\in\cO_0[Z_1,\dots,Z_n]: f(t,g)=0\},\qquad
  R(g)=K[Z]/\operatorname{sp}\cI(g),\\
  A(g)=K[t][g]\subseteq\cG,\qquad R_i(g)=A(g)/(t-a_i)A(g),\qquad
  D(g)=\trdeg_{\Cw(t)}\Cw(t)(g),
\end{gather*}
where $\operatorname{sp}\colon\cO_0[Z]\to K[Z]$ sets $t=\theta$.  We call
$R(g)$ the \emph{packet algebra}.

\begin{lemma}\label{lem:30.1}
The map $Z\mapsto g$ induces an isomorphism $R(g)\cong R_0(g)$, and
$R_i(g)\cong K[Z]/\operatorname{sp}_{a_i}\{f\in\cO_i[Z]:f(t,g)=0\}$ for every
$i$.  The point $y_i(g)\in\Cw^n$ is a $\Cw$-point of $\Spec R_i(g)$.
\end{lemma}

\begin{proof}
$A(g)=K[t][Z]/\cI'$ with $\cI'=\{f\in K[t][Z]:f(t,g)=0\}$, so
$R_0(g)=K[Z]/\operatorname{sp}\cI'$.  Every $f\in\cI(g)$ is $f_1/c$ with
$f_1\in\cI'$ and $c\in K[t]$, $c(\theta)\ne0$; so $\operatorname{sp}\cI'=
\operatorname{sp}\cI(g)$.  The same argument works at $a_i$, and the last
assertion is Proposition~\ref{prop:29.3}(a).
\end{proof}

\subsection{Transport along the backward orbit}

The automorphism $\tau$ of $\cG$ maps $\cO_{i+1}$ onto $\cO_i$, $t-a_{i+1}$ to
$t-a_i$, and $g$ to $\tau g=B_{V_g}^{-1}g$, where $B_{V_g}^{\pm1}$ have
entries in $\cO_i$.  Hence it restricts to ring isomorphisms
$\cO_{i+1}[g]\to\cO_i[g]$ and induces ring isomorphisms
\begin{equation}\label{eq:30.1}
  \bar\tau\colon R_{i+1}(g)\xrightarrow{\ \sim\ }R_i(g),\qquad
  \bar\tau(cx)=c^q\,\bar\tau(x)\quad(c\in K),
\end{equation}
with $\bar\tau(\bar g)=B_{V_g}(a_i)^{-1}\bar g$ on the images $\bar g$ of the
coordinates.  Thus $R_i(g)\cong R_{i+1}(g)\otimes_{K,\varphi}K$, where
$\varphi(c)=c^q$, as $K$-algebras.  Extending by $x\otimes c\mapsto
\bar\tau(x)\otimes c^q$ gives a ring isomorphism
$R_{i+1}(g)\otimes_K\Cw\to R_i(g)\otimes_K\Cw$; the induced isomorphism of
schemes $\Spec(R_i(g)\otimes\Cw)\to\Spec(R_{i+1}(g)\otimes\Cw)$ maps the point
$y_i(g)$ to the point $y_{i+1}(g)$, because on coordinates it is
$y\mapsto(B_{V_g}(a_i)^{-1}y)^{[1/q]}$ and
$y_i(g)=B_{V_g}(a_i)\,y_{i+1}(g)^{[q]}$
(Proposition~\ref{prop:29.2}(c)).  The transports are compatible with
the maps $R_i(g)\to R_i(g,g')$ for a larger packet.

\subsection{The structure proposition}

\begin{proposition}\label{prop:30.2}
Let $g$ be a packet over $K$ and put $L=K(t)(g)$.
\begin{enumerate}[label=(\arabic*)]
\item $L/K(t)$ is a regular extension.
\item $\trdeg_{K(t)}L=D(g)$; more precisely, for every $d$ the space of
$\Cw(t)$-linear relations among the entries of $z_d(g)$ is spanned by
$K(t)$-linear relations.
\item $R(g)$ is a geometrically integral $K$-algebra of dimension $D(g)$.
\item The point $\per_w(g)=y_0(g)$ is a smooth point of
$\Spec(R(g)\otimes_K\Cw)$.
\item For every packet $g'$, the natural map $R(g)\to R(g,g')$ is injective.
\item For every $d$, the $K$-linear relations among the images in $R(g)$ of
the entries of $z_d(Z)$ are exactly the rows $\ell(\theta)$ with
$\ell\in\cO_0^{1\times N}$ and $\ell\,z_d(g)=0$.
\end{enumerate}
\end{proposition}

No incidence statement and no transcendence criterion is used in this
proposition.

\begin{proof}
Write $E=K(t)$, $V=V_g$ and $B=B_V$.

(1) Since $\tau E=E$ and $\tau g=B^{-1}g$, $g=B\tau g$, we have $\tau L=L$.
Let $H$ be the algebraic closure of $E$ in $L$; it is finite over $E$ and
$\tau H=H$.  The element $t$ is not a $p$-th power in $\cG$: a $p$-th root
would have norm $1$ and residue a $p$-th root of $t$ in $\Fbar(t)$.  Since
$K$ is perfect, $E^{1/p}=K(t^{1/p})$, so $E$ has no nontrivial purely
inseparable extension inside $\cG$.  Let $H_s$ be the separable closure of
$E$ in $H$; it is $\tau$-stable.  Let $\cO_H$ be the integral closure of
$K[t]$ in $H_s$ and $\Sigma$ the divisor of poles of $t$ on the smooth
projective curve over $K$ with function field $H_s$.  The automorphism
$\tau$ of $H_s$ permutes the places of $H_s$, fixes $t$, and hence preserves
$\Sigma$; so the Riemann--Roch spaces $\mathcal L(n\Sigma)$, which are
finite-dimensional over $K$ with union $\cO_H$, are $\tau$-stable.  On each,
$\tau$ is an injective $q$-semilinear map of a finite-dimensional space over
the perfect field $K$, hence bijective.  A finite-dimensional $K$-vector
space $X$ with a bijective $q$-semilinear map $\phi$ has a basis of
$\phi$-fixed vectors: in a basis, $\phi(x)=x$ reads $x_i=\sum_jc_{ij}x_j^q$
with $(c_{ij})$ invertible, a system whose quotient algebra
$K[X_1,\dots,X_m]/(X_i^q-\sum_jc'_{ij}X_j)$ has dimension $q^m$ (the leading
monomials $X_i^q$ are pairwise coprime) and invertible Jacobian, so it has
$q^m$ solutions over the algebraically closed $K$; they form an
$\Fq$-space of dimension $m$, and $\Fq$-independent fixed vectors are
$K$-independent by the argument of Lemma~\ref{lem:27.3}.  The fixed
vectors of $\tau$ in $H_s\subset\cG$ lie in $F$ (Lemma~\ref{lem:27.1}).  So
$\mathcal L(n\Sigma)\subseteq KF\subseteq E$ for all $n$, $\cO_H\subseteq E$,
and $H_s=E$; then $H=E$.  Finally $t\notin L^p$, so $L$ and
$E^{1/p}=E(t^{1/p})$ are linearly disjoint over $E$, and the finitely
generated extension $L/E$ is separable \cite[VIII, Proposition~4.1]{Lan02}.
Separable with $E$ algebraically closed in $L$ is regular.

(2) Let $z=z_d(g)\in\cG^N$; it is a Betti vector of
$W=\bigoplus_{j\le d}V^{\otimes j}$.  Let $\mathcal W\subseteq\Cw(t)^N$ be the
least $\Cw(t)$-subspace with $z\in\mathcal W\otimes\cG$; by
Lemma~\ref{lem:27.7} over $\Cw(t)$, $B_W\tau(\mathcal W)=\mathcal W$.
Choose a set $J$ of $\dim\mathcal W$ coordinates on which $\mathcal W$
projects isomorphically, and write $\mathcal W=\{x:x_{J^c}=Mx_J\}$ with $M$ a
matrix over $\Cw(t)$.  Then $\tau(\mathcal W)=\{x:x_{J^c}=\tau(M)x_J\}$, and
$\mathcal W=B_W\tau(\mathcal W)$ expresses $M$ as $YX^{-1}$, where $X$ and $Y$
are polynomial in the entries of $\tau(M)$ with coefficients in $E$.  Let
$J_0$ be the field generated over $K$ by the coefficients of the entries of
$M$, each written as a reduced quotient with monic denominator.  The formula
gives $J_0\subseteq K J_0^q=J_0^q$ (as $K=K^q$), so $J_0=J_0^q$.  If $J_0$
had transcendence degree $b$ over $K$, a separating transcendence basis
$z_1,\dots,z_b$ would give $[J_0:J_0^q]=[J_0:K(z)][K(z):K(z^q)]/
[J_0^q:K(z^q)]=q^b$; so $b=0$, and $J_0=K$ since $K$ is algebraically
closed.  Hence $\mathcal W=\mathcal W_0\otimes_E\Cw(t)$ with
$\mathcal W_0\subseteq E^N$, and the $E$-rows killing $z$ are exactly the
rows killing $\mathcal W_0$.  So for every $d$ the dimension of the span of
the monomials of degree at most $d$ in $g$ is the same over $E$ and over
$\Cw(t)$, and the two transcendence degrees agree.

(3) $A(g)$ is a domain, of finite type and flat over $K[t]$ (it is
torsion-free), and its generic fibre $A(g)\otimes E=E[g]$ is geometrically
integral of dimension $D(g)$ by (1) and (2).  The set of points of
$\Spec K[t]$ over which the fibre is geometrically integral is constructible
\cite[Th\'eor\`eme~9.7.7(iv)]{EGA4} and contains the generic point, so it
contains a dense open set; shrinking it, the fibres over it are nonempty of
dimension $D(g)$ \cite[II, Exercises~3.22(c), 3.19, 3.18(b) and 3.20(e)]{Har77}.
It contains $a_N$ for some $N$, because the $a_i$ are infinitely many
distinct points.  So $R_N(g)$ is geometrically integral of dimension
$D(g)$, and by~\eqref{eq:30.1} so is
$R_0(g)\cong R_N(g)\otimes_{K,\varphi^N}K$, which is $R(g)$ by
Lemma~\ref{lem:30.1}.

(4) The generic fibre is geometrically reduced, so its smooth locus is a
dense open set; since $A(g)$ is flat over $K[t]$, the smooth locus of
$\Spec A(g)\to\Spec K[t]$ is an open set meeting the generic fibre, and it
contains $D(h)$ for some nonzero $h\in A(g)$.  Write $h=f(t,g)$ with
$f\in K[t][Z]$.  By Proposition~\ref{prop:29.3}(b),
$f(a_i,y_i(g))\neq0$ for all large $i$, so the point $y_i(g)$ of
$\Spec(R_i(g)\otimes\Cw)$ lies in the base change of $D(h)$, which is smooth;
hence $\Spec(R_i(g)\otimes\Cw)$ is smooth at $y_i(g)$.  The scheme
isomorphisms of the transport map $y_0(g)$ to $y_i(g)$, and over the
algebraically closed field $\Cw$ smoothness at a rational point is
regularity of the local ring, which isomorphisms preserve.

(5) Put $A=A(g)\subseteq A'=A(g,g')$, domains with $A'$ of finite type over
$A$.  By generic freeness \cite[Theorem~14.4]{Eis95}, \cite[Tag~051R]{Stacks}
there is $0\ne b\in A$ with $A'_b$ free over $A_b$; it is nonzero, hence
faithfully flat, so $N\to N\otimes_{A_b}A'_b$ is injective for every
$A_b$-module $N$ \cite[(4.C)(i); for faithful flatness, Theorem~2]{Mat80}.
Write $b=f(t,g)$.  For all large $i$, $f(a_i,y_i(g))\ne0$
(Proposition~\ref{prop:29.3}(b)), so the image $\bar b$ of $b$ in
$R_i(g)$ is nonzero; we may take $i$ so large that $R_i(g)$ is a domain, by
(3) and its proof.  Then $R_i(g)\to R_i(g)_{\bar b}\to R_i(g,g')_{\bar b}$ is
injective, and it factors through $R_i(g)\to R_i(g,g')$, which is therefore
injective.  The transports carry this to $i=0$.

(6) Let $z=z_d(g)$ and $\rho=\dim_E\operatorname{span}_E(z_1,\dots,z_N)$.
The module $\Lambda=\{\ell\in\cO_0^{1\times N}:\ell z=0\}$ is saturated of
rank $N-\rho$ in $\cO_0^{1\times N}$, hence a direct summand over the
discrete valuation ring $\cO_0$, so $\Lambda(\theta)=\{\ell(\theta):\ell\in
\Lambda\}$ has dimension $N-\rho$; its elements are relations among the
images by Lemma~\ref{lem:30.1}.  It remains to see that the images span a
space of dimension at least $\rho$.  Choose entries $z_{j_1},\dots,z_{j_\rho}$
linearly independent over $E$.  By generic freeness there is $0\ne c\in K[t]$
with $A(g)_c$ free over $K[t]_c$; the coordinates of the chosen entries in a
basis involve finitely many basis elements and have a nonzero
$\rho\times\rho$ minor $\mu\in K[t]_c$.  For every $i$ with
$c(a_i)\mu(a_i)\neq0$ the images in $R_i(g)$, which is free over $K$ on the
reduced basis, are $K$-linearly independent.  Since $\tau z=B_W^{-1}z$, the
transport~\eqref{eq:30.1} maps the $K$-span of the images of the entries
of $z$ in $R_{i+1}(g)$ bijectively and semilinearly onto the corresponding
span in $R_i(g)$, preserving dimension; so the dimension at $i=0$ is at
least $\rho$.
\end{proof}

\subsection{The formal-period algebra as a union of packet algebras}

For a packet $g$ of Betti vectors of modules in a saturated tensor class
$\sC$, let $\iota_g\colon K[Z]\to\widehat{\cP}_K(\sC,w)$ send the coordinate $Z_\nu$
belonging to $\gamma_j$ to the symbol $[V_j,e_\nu^\vee,\gamma_j]$.

\begin{theorem}\label{thm:30.3}
Let $\sC$ be a saturated tensor class.  For every packet $g$ in $\sC$, the map
$\iota_g$ factors through an injective homomorphism
$\iota_g\colon R(g)\to\widehat{\cP}_K(\sC,w)$, and $\per_w\circ\iota_g$ is evaluation at
$\per_w(g)$.  The algebra $\widehat{\cP}_K(\sC,w)$ is the directed union of the images
$\iota_g(R(g))$; in particular it is a domain.
\end{theorem}

\begin{proof}
\emph{$\iota_g$ is defined on $R(g)$.}  Let $f\in\cI(g)$ have degree at most
$d$, and write $f=\ell(t)z_d(Z)$ with $\ell\in\cO_0^{1\times N}$.  Then
$\ell z_d(g)=0$, and $z_d(g)$ is a Betti vector of $W=\bigoplus_{j\le
d}V_g^{\otimes j}\in\sC$.  By Lemma~\ref{lem:28.2},
$[W,\ell(\theta),z_d(g)]=0$, and by (P1) this symbol equals
$\iota_g(\operatorname{sp}f)$.

\emph{Directed system.}  For packets $g\subseteq g'$ the maps
$R(g)\to R(g')$ are compatible with the $\iota$'s.  Let $\mathcal R$ be the
colimit, with $\iota\colon\mathcal R\to\widehat{\cP}_K(\sC,w)$.  Every symbol
$[V,\omega,\gamma]$ is $\iota_\gamma(\omega Z)$, and products of
$\iota$-images lie in the image of a larger packet, so $\iota$ is
surjective.

\emph{An inverse.}  Define $\psi$ on symbols by
$\psi[V,\omega,\gamma]=\omega\bar Z_\gamma\in R(\gamma)\to\mathcal R$, where
$\bar Z_\gamma$ is the image of the coordinates.  The rules hold in
$\mathcal R$, because each is the specialization at $t=\theta$ of a
functional identity with coefficients in $\cO_0$ in a suitable packet:
$\gamma+\gamma'-(\gamma+\gamma')=0$; $b\gamma-b\cdot\gamma=0$ for $b\in F$;
$1-1=0$ for the unit; $(\gamma\otimes\delta)-\gamma\otimes\delta=0$ for
products; $H\gamma-H\cdot\gamma=0$ with $H$ regular at $\theta$ for (P2); and
for (P3), $H\gamma=0$, which holds because $H\gamma$ is a solution of
$h=D\tau h$ below the threshold of Lemma~\ref{lem:27.2}.  So $\psi$ is a
homomorphism, and $\psi\circ\iota$ is the identity on generators; hence
$\iota$ is an isomorphism.  By Proposition~\ref{prop:30.2}(5) the
transition maps are injective, so each $R(g)\to\mathcal R$ is injective, and
$\mathcal R$ is a directed union of domains.  Finally
$\per_w(\iota_g(Z))=\per_w(g)$ by the definition of $\per_w$.
\end{proof}

\begin{corollary}\label{cor:30.4}
For every packet $g$, $P_g:=\ker(\per_w|_{R(g)})$ is a prime ideal with
$\height P_g=D(g)-\trdeg_KK(\per_w(g))$, and $\per_w$ is injective on
$\widehat{\cP}_K(\sC,w)$ if and only if $\trdeg_KK(\per_w(g))=D(g)$ for every packet
$g$ in $\sC$.
\end{corollary}

\begin{proof}
$R(g)/P_g\cong K[\per_w(g)]\subseteq\Cw$ is a domain of dimension
$\trdeg_KK(\per_w(g))$, and in a finitely generated $K$-domain
$\height P+\dim R/P=\dim R$ \cite[Corollary~14.5(1)]{Mat80}; by
Proposition~\ref{prop:30.2}(3), $\dim R(g)=D(g)$.  A prime of height
zero in a domain is zero.  The last assertion follows from
Theorem~\ref{thm:30.3}.
\end{proof}

\section{Dual \texorpdfstring{$t$}{t}-motives over \texorpdfstring{$\kbar$}{kbar}, and the Carlitz motive over a transcendental base}
\label{sec:31}

In this section $w=\infty$.  Let $\TT\subset\cG$ be the Tate algebra of
power series over $\Ci$ converging on the closed unit disc, and let $\EE$ be
the ring of power series $\sum_ia_it^i$ with $a_i\in\kbar$,
$\lim_i|a_i|^{1/i}=0$, and $[k_\infty(a_0,a_1,\dots):k_\infty]<\infty$.  For a
series $f$ we write $f^{(-1)}=\tau^{-1}f$.

\begin{definition}\label{def:31.1}
A \emph{rigid analytically trivial dual $t$-motive} over $\kbar$ is, for the
purposes of this paper, a matrix $\Phi\in\Mat_r(\kbar[t])$ with
$\det\Phi=c(t-\theta)^s$, $c\in\kbar^\times$, $s\ge0$, for which there is
$\Psi\in\GL_r(\TT)$ with $\Psi^{(-1)}=\Phi\Psi$.  Its regular Frobenius
module is $B_\Phi=\tau(\Phi)$.  Let $\sT$ be the smallest saturated tensor
class of regular Frobenius modules over $\kbar$ containing all $B_\Phi$.
\end{definition}

Applying $\tau$ to $\Psi^{(-1)}=\Phi\Psi$ gives $\Psi=B_\Phi\,\tau\Psi$, and
$\det B_\Phi=c^q(t-\theta^q)^s$ is nonzero at every $a_i$, because
$\theta$ is transcendental; so $B_\Phi$ is regular.  We use two results of
Anderson, Brownawell and Papanikolas.

\begin{theorem}[{\cite[Proposition~3.1.3, Theorem~3.1.1]{ABP04}}]
\label{thm:31.2}
Let $\Phi\in\Mat_\ell(\kbar[t])$ with $\det\Phi=c(t-\theta)^s$,
$c\in\kbar^\times$.
\begin{enumerate}[label=(\alph*)]
\item If $\psi\in\Mat_{\ell\times1}(\TT)$ satisfies $\psi^{(-1)}=\Phi\psi$, then
$\psi\in\Mat_{\ell\times1}(\EE)$.
\item If $\psi\in\Mat_{\ell\times1}(\EE)$ satisfies $\psi^{(-1)}=\Phi\psi$ and
$\rho\in\kbar^{1\times\ell}$ satisfies $\rho\,\psi(\theta)=0$, then there is
$P\in\kbar[t]^{1\times\ell}$ with $P(\theta)=\rho$ and $P\psi=0$.
\end{enumerate}
\end{theorem}

\begin{lemma}\label{lem:31.3}
Every $V\in\sT$ is full.  For a generator $B_\Phi$ with frame $\Psi$, the
Betti vectors are the $\Psi b$ with $b\in F^r$, and
$\per_\infty(\Psi b)=\Psi(\theta)\,b(\theta)$.  The Betti vectors of
$B_\Phi^\vee$ are the $\Psi^{-\top}b$, the matrix $\Psi(\theta)$ is
invertible, and $\per_\infty(\Psi^{-\top}b)=\Psi(\theta)^{-\top}b(\theta)$.
\end{lemma}

\begin{proof}
The columns of $\Psi$ are Betti vectors and are linearly independent over
$\cG$, so they form an $F$-basis of $\cB_\infty(B_\Phi)$
(Lemma~\ref{lem:27.3}).  By Theorem~\ref{thm:31.2}(a) they are entire,
and $B_\Phi$ is polynomial, so $\per_\infty$ of a column is its value at
$\theta$ (Proposition~\ref{prop:29.2}(f)); the formula for $\Psi b$
follows from Proposition~\ref{prop:29.2}(e).  From $\Psi=B_\Phi\tau\Psi$
we get $\Psi^{-\top}=B_\Phi^{-\top}\tau(\Psi^{-\top})$, so the columns of
$\Psi^{-\top}$ are an $F$-basis of $\cB_\infty(B_\Phi^\vee)$.  For columns
$\psi_i$ of $\Psi$ and $\psi'_j$ of $\Psi^{-\top}$, the morphism
$\mathrm{ev}$ sends $\psi_i\otimes\psi'_j$ to the constant
$\psi_j'^{\top}\psi_i=\delta_{ij}$; by Proposition~\ref{prop:29.2}(e),
$\per_\infty(\psi'_j)^\top\per_\infty(\psi_i)=\delta_{ij}$.  Hence $\Psi(\theta)$
is invertible with $\per_\infty(\Psi^{-\top})=\Psi(\theta)^{-\top}$.  The class of
full modules is a saturated tensor class: direct sums and tensor products of
full modules are full (Kronecker products of frames are invertible), the
dual of a full module with frame $\Psi_V$ is full with frame
$\Psi_V^{-\top}$, and subobjects and quotients are full by
Lemma~\ref{lem:27.8}.  It contains the generators and their duals, hence
contains $\sT$.
\end{proof}

In particular, for $\gamma=\Psi b$ the value $\per_\infty(\gamma)$ is the
value at $\theta$ of the entire function $\Psi b$ computed through the frame,
and it does not depend on the frame.  In the formal algebra, (P2) applied to
$\mathrm{ev}\colon V\otimes V^\vee\to\mathbf 1$ gives
$\Pi_{V^\vee}^{\top}\Pi_V=I$ for the matrices $\Pi_V=([V,e_i^\vee,\psi_j])_{i,j}$
and $\Pi_{V^\vee}$ of formal periods of the frames, so the formal determinant
of a frame is a unit.

\begin{proposition}[a reformulation of {\cite[Theorem~3.1.1]{ABP04}}]
\label{prop:31.4}
The evaluation map
\[
  \per_\infty\colon\widehat{\cP}_{\kbar}(\sT,\infty)\to\Ci
\]
is injective.
\end{proposition}

\begin{proof}
By Theorem~\ref{thm:30.3} it suffices to show that $\per_\infty$ is
injective on $R(g)$ for every packet $g$ in $\sT$.  The modules of $g$ are
built from finitely many generators $B_{\Phi_1},\dots,B_{\Phi_m}$ with frames
$\Psi_1,\dots,\Psi_m$ by finitely many direct sums, tensor products, duals,
subobjects and quotients.  Let $G_1$ be the packet of the columns of the
$\Psi_j$, let $G_0$ be $G_1$ together with the columns of the
$\Psi_j^{-\top}$, and let $g^*$ be the packet consisting of $g$, $G_0$ and the
columns of frames $\Psi_V$ of all intermediate modules $V$, chosen as
follows: Kronecker products of frames for tensor products, block sums for
direct sums, $\Psi_V^{-\top}$ for duals, and for a subobject $U$ and quotient
$Q$ of $V$ as in Lemma~\ref{lem:27.6} the blocks of
$P^{-1}\Psi_VC=\left(\begin{smallmatrix}\Psi_U&*\\0&\Psi_Q\end{smallmatrix}
\right)$, where $C\in\GL(F)$ makes the first columns of $\Psi_VC$ a basis of
the Betti vectors lying in $U\otimes\cG$ (Lemma~\ref{lem:27.8}).

Let $S\subseteq R(g^*)$ be the $\kbar$-subalgebra generated by the images of
the coordinates of $G_0$.  We claim that for every intermediate $V$ the
entries of $\bar\Pi_V$, the image of the frame $\Psi_V$ in $R(g^*)$, lie in
$S$ and $\det\bar\Pi_V$ is a unit of $S$.  For a generator,
$\bar\Pi_{V^\vee}^{\top}\bar\Pi_V=I$ in $R(g^*)$, as the specialization of the
functional identity $\Psi^{-1}\Psi=I$; so $\det\bar\Pi_V$ has inverse
$\det\bar\Pi_{V^\vee}\in S$.  The claim passes to block sums and Kronecker
products; to duals, since $\bar\Pi_{V^\vee}=\bar\Pi_V^{-\top}$; and to
subobjects and quotients, since the identity $P^{-1}\Psi_VC=
\left(\begin{smallmatrix}\Psi_U&*\\0&\Psi_Q\end{smallmatrix}\right)$ has
coefficients regular at $\theta$ and specializes to
$P(\theta)^{-1}\bar\Pi_VC(\theta)$, with $\det P(\theta)\in\kbar^\times$ and
$\det C(\theta)\neq0$, so that $\det\bar\Pi_U\det\bar\Pi_Q$ is a unit.  Every
Betti vector of an intermediate $V$ is $\Psi_Vb$ with $b\in F^{r_V}$
(Lemma~\ref{lem:31.3}), whose image is $\bar\Pi_Vb(\theta)$.  So $R(g^*)$ is
generated by $S$, which is the image of $R(G_0)$; since $R(g)\to R(g^*)$ and
$R(G_0)\to R(g^*)$ are injective (Proposition~\ref{prop:30.2}(5)), it
suffices to show that $\per_\infty$ is injective on $R(G_0)$.

The algebra $R(G_0)$ is generated by $R(G_1)$ and the inverse of
$\delta=\prod_j\det\bar\Pi_{\Psi_j}$, so every element is $\delta^{-n}f$ with
$f\in R(G_1)$, and $\per_\infty(\delta)\neq0$.  It remains to treat
$f\in R(G_1)$ with $\per_\infty(f)=0$.  Let $\psi$ be the column of all columns
of all $\Psi_j$; it satisfies $\psi^{(-1)}=\Phi'\psi$ with $\Phi'$ block
diagonal, the block $\Phi_j$ occurring once for each column of $\Psi_j$.  Write $f=\rho\,z_d(Z)$ with
$\rho\in\kbar^{1\times N}$.  The column $z_d(\psi)$ satisfies
$z_d(\psi)^{(-1)}=\Phi_d\,z_d(\psi)$ with
$\Phi_d=1\oplus\Phi'\oplus\Phi'^{\otimes2}\oplus\cdots\oplus\Phi'^{\otimes d}$,
a polynomial matrix whose determinant is a nonzero constant times a power of
$t-\theta$; its entries lie in $\EE$, which is a ring, by
Theorem~\ref{thm:31.2}(a).  By Lemma~\ref{lem:31.3},
$\per_\infty(f)=\rho\,z_d(\psi)(\theta)=0$.  Theorem~\ref{thm:31.2}(b) gives
$P\in\kbar[t]^{1\times N}$ with $P(\theta)=\rho$ and $P\,z_d(\psi)=0$.  Then
$P(t)z_d(Z)\in\cI(G_1)$ and its specialization is $\rho z_d(Z)$, so $f=0$ in
$R(G_1)$.
\end{proof}

\begin{remark}\label{rem:31.5}
The arithmetic inputs of Proposition~\ref{prop:31.4} are
Theorem~\ref{thm:31.2}(a) and~(b), that is,
\cite[Proposition~3.1.3 and Theorem~3.1.1]{ABP04}.  The deduction is the
tensor-power argument of \cite[proof of Theorem~5.2.2]{Pap08}; Anderson,
Brownawell and Papanikolas instead rule out the linear relations among
$\Gamma$-monomials with their Theorem~3.1.1 in the form of
\cite[Proposition~4.4.3]{ABP04} (see \cite[\S1.3.7]{ABP04}), and pass from
linear to algebraic relations through the group structure of the
$\Gamma$-monomials \cite[Proposition~6.2.3]{ABP04}.  The
rules (P1)--(P3) record that the lifted relation $P\,z_d(\psi)=0$ is a formal
relation.
\end{remark}

The base field cannot be enlarged without changing the rules.  The following
is the function-field form of the relation $Z-2\pi i=0$ for $\mathbb{G}_m$ over
$\overline{\mathbb{Q}(\pi)}$, which no rule of Kontsevich and Zagier produces
(Section~\ref{sec:1.1});
it is the obstruction of \cite[Remark~15]{Ayo14}, which is why the period
conjecture is stated over $\overline{\mathbb Q}$ and why the generalized and relative forms \cite[\S23.4]{And04},
\cite[Remark~24]{Ayo14}, \cite[Th\'eor\`eme~1.8 and Remarque~1.9]{Ayo15}
account for the base.

Fix a $(q-1)$-th root $c_0$ of $(-\theta)^{-q}$ and let
\[
  \Omega_C(t)=c_0\prod_{i\ge1}\Bigl(1-\frac{t}{\theta^{q^i}}\Bigr),
\]
an entire function, a unit of $\TT$, with $\Omega_C^{(-1)}=(t-\theta)\Omega_C$:
indeed $\Omega_C^{(-1)}=c_0^{1/q}(1-t/\theta)\prod_{i\ge1}(1-t/\theta^{q^i})$ and
$c_0^{1/q-1}(1-t/\theta)=t-\theta$ because $c_0^{(q-1)/q}=(-\theta)^{-1}$.  So
$\Phi=t-\theta$ (the Carlitz motive) is a generator of $\sT$ with frame
$\Omega_C$ \cite[\S3.1.2]{ABP04}.

\begin{proposition}\label{prop:31.6}
Let $u=\Omega_C(\theta)$ and let $K$ be the algebraic closure of $\kbar(u)$ in
$\Ci$.  Then $u$ is transcendental over $\kbar$, and in the formal-period
algebra $\widehat{\cP}_K$ of all regular Frobenius modules over $K$ at $\infty$, the
formal period $Z=[B_{t-\theta},1,\Omega_C]$ satisfies $Z-u\ne0$ and
$\per_\infty(Z-u)=0$.  The module $B'=u^{q-1}(t-\theta^q)$ over $K$, whose
coefficients generate $K$ algebraically over $\kbar$, has the Betti vector
$g'=u^{-1}\Omega_C$, and $Z'=[B',1,g']$ satisfies $Z'-1\ne0$ and
$\per_\infty(Z'-1)=0$.
\end{proposition}

\begin{proof}
$\Omega_C$ is transcendental over $\Ci(t)$: in a relation
$\sum_{j\le n}c_j\Omega_C^j=0$ with polynomial $c_j$ and $n$ minimal,
$c_0\ne0$, and evaluating at the zeros $\theta^{q^i}$ of $\Omega_C$ gives
$c_0(\theta^{q^i})=0$ for all $i\ge1$, so $c_0=0$, a contradiction.  Let
$G_0=(\Omega_C,\Omega_C^{-1})$, a packet over any $K\supseteq\kbar$, with
$\Omega_C^{-1}$ the Betti vector of the dual.  Over $K(t)$ the ideal of
relations of $(\Omega_C,\Omega_C^{-1})$ is generated by $ZW-1$, because
$K(t)[Z,Z^{-1}]\to K(t)(\Omega_C)$ is injective.  An integral relation
$f\in\cO_0[Z,W]$ is $(ZW-1)h$ with $h\in K(t)[Z,W]$, and $h$ has coefficients in
$\cO_0$ by Gauss's lemma, since $ZW-1$ has the unit coefficient $-1$.  Hence
$R(G_0)=K[Z,W]/(ZW-1)$.  Over $\kbar$, Proposition~\ref{prop:31.4} shows that
$\per_\infty$ is injective on $\kbar[Z,W]/(ZW-1)$, so $u=\per_\infty(Z)$ is
transcendental over $\kbar$ (Lemma~\ref{lem:31.3}).  Over $K$, $Z-u$ is
nonzero in $K[Z,W]/(ZW-1)$, hence in $\widehat{\cP}_K$ by Theorem~\ref{thm:30.3},
and $\per_\infty(Z-u)=u-u=0$.

For the second statement, $u\in K^\times$, $\kbar(u^{q-1})\subseteq\kbar(u)$
is algebraic, and $B'$ is regular since $\theta^q$ is not an $a_i$.  The
scalar $H=u^{-1}$ is a morphism $B_{t-\theta}\to B'$:
$u^{-1}(t-\theta^q)=u^{q-1}(t-\theta^q)\,\tau(u^{-1})$.  So $g'=H\Omega_C$ is a
Betti vector of $B'$ and $Z'=u^{-1}Z$ by (P2); thus $Z'-1=u^{-1}(Z-u)\ne0$,
and $\per_\infty(Z'-1)=0$.
\end{proof}

\section{The incidence formula, and algebraic coefficients at every place}
\label{sec:32}

\subsection{Families and continuation}
\label{sec:32.1}

Let $S\subseteq\mathbb A^e$ be an irreducible affine variety over $\kbar$, let
$q_1,\dots,q_l\in\kbar[s_1,\dots,s_e]$ generate its ideal, and let
$B(s,t)\in\GL_r(\kbar(S)(t))$.  We write each entry of $B$ and of $B^{-1}$ as
$P/Q$ with $P,Q\in\kbar[s,t]$ whose images in $\kbar(S)[t]$ are coprime.  For
$x\in S(\Cw)$ at which none of these denominators $Q(x,t)$ is the zero
polynomial, write $B_x=B(x,t)$; we say that $x$ is \emph{good} if $B_x$ and
$B_x^{-1}$ are regular at every $a_i$, $i\ge0$.  We use the coefficient
Frobenius on parameters as well: $\tau(B_s)=B^{\tau}(s^q,t)$, where $B^\tau$
has its coefficients in $\kbar$ raised to the $q$-th power.

Let $c=(c_1,\dots,c_f)$ be the coefficients, in $\kbar$, of these polynomials
$P$ and $Q$ and of the $q_j$; so $B$, $B^{-1}$ and the $q_j$ are rational over
$\Fq$ in $c$, $s$ and $t$.  For $x\in S(\Cw)$ let $X^\circ_x$ be the locus over
$\Fbar$ of the tuple $(\theta,c,x)$, and put
\[
  S_x=\{s\in\Cw^e:\ (\theta,c,s)\in X^\circ_x(\Cw)\}.
\]
Each $q_j$, written over $\Fq$ in $c$ and $s$, vanishes at $(\theta,c,x)$,
hence on $X^\circ_x$; so $S_x\subseteq S(\Cw)$.  We say that $x$ is
\emph{generic over $\kbar$ on $S$} if every polynomial over $\kbar$ that
vanishes at $x$ vanishes on $S$.  Then $S_x=S(\Cw)$: a polynomial over $\Fbar$
vanishing at $(\theta,c,x)$ becomes, after substituting $\theta$ and $c$, a
polynomial over $\kbar$ vanishing at $x$, hence on $S$.  If $S$ is a point,
then $S_x=S(\Cw)=\{x\}$.  For a complete field $L\subseteq\Cw$ we write
$T_n(L)=L\langle X_1,\dots,X_n\rangle$ for the Tate algebra of power series over
$L$ converging on the closed unit polydisc.

\begin{lemma}[continuation; see Lemma~\ref{lem:5.4}]\label{lem:32.1}
Let $x\in S(\Cw)$ be good, $\gamma\in\cB_w(B_x)$, and $r$ a seed for $\gamma$
in $\kbar(t)^r$.
\begin{enumerate}[label=(\alph*)]
\item There is $\rho>0$ such that on $N=\{s\in S_x:\|s-x\|\le\rho\}$ every
point $s$ is good, $r$ is a seed for a unique $\gamma_s\in\cB_w(B_s)$, the map
$s\mapsto\gamma_s$ is continuous for the Gauss norm with $\gamma_x=\gamma$,
and $s\mapsto\per_w(\gamma_s)$ is analytic on $N$.
\item Suppose that $x$ is generic over $\kbar$ on $S$.  There is
$\rho'\in(0,\rho]$ with the following property.  Let
$N_0=\{s\in\Cw^e:\|s-z\|\le|\lambda|\}$ be an affinoid polydisc containing $x$,
with $z$ and $\lambda$ algebraic over $k_w$ and $0<|\lambda|\le\rho'$, and
let $L$ be a finite extension of $k_w$ containing $c$, $z$, $\lambda$ and the
coefficients of $r$.  Let $\cA$ be the $L$-affinoid algebra of $S\cap N_0$,
the quotient of $T_e(L)$, in the coordinates $X_j=(s_j-z_j)/\lambda$, by the
ideal generated by the $q_j$, and let $\cA_{\mathrm{red}}$ be its reduction.
Then each coordinate of $s\mapsto\per_w(\gamma_s)$ on $S(\Cw)\cap N_0$ is
given by an element of $\cA_{\mathrm{red}}$: at the coordinates $X(s)$ of
each $s\in S(\Cw)\cap N_0$, every lift of this element to $T_e(L)$ takes the
value of that coordinate of $\per_w(\gamma_s)$.  In particular each
coordinate is the restriction to $S(\Cw)\cap N_0$ of an element of $T_e(L)$.
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{The setting of Section~\ref{sec:5}.}  For a tuple $\xi'=(\theta',c',s')$
let $\Phi(\xi',t)$ be the matrix of the chosen representatives $P/Q$ of the
entries of $B^{-1}$, with $c'$ in place of $c$; it is rational over $\Fq$ in
$\xi'$ and $t$.  Put $\xi_s=(\theta,c,s)$ and $\xi_0=\xi_x$.  Then
$\Phi(\xi_s,t)=B_s^{-1}$ for $s\in S(\Cw)$ at which no denominator vanishes
identically, and $\gamma$ satisfies $\tau\gamma=\Phi(\xi_0,t)\gamma$, with
$\Phi(\xi_0,t)$ and its inverse regular at every $a_i$ because $x$ is good.  This
is the setting of Section~\ref{sec:5} with the field $\mathbb F=\Fq$ of $q$ elements,
$C=\mathbb P^1$, marking $a=\theta$, $\sigma=\tau$, the place $w$, the tuple
$\xi_0$, whose locus over $\Fbar$ is $X^\circ_x$, and the Gauss branch
$\gamma$.  The output coordinates of that setting play no role in
Lemma~\ref{lem:5.4}, and its assertions concern Gauss norms on $\Cw(t)$ and
values at the points $a_i$, which do not depend on the affine chart of
$\mathbb P^1$.  (At $w=\infty$ its proof is Lemma~\ref{lem:B.4}, applied with
the regular parameter presentation of Lemma~\ref{lem:B.3}; at a finite place
the proof first transports the system to $\Ci$ by Lemma~\ref{lem:5.2}.)
Lemma~\ref{lem:5.4} gives $\rho_1>0$ and $K\ge1$ such that, with
$\kappa=K^{-1/(q-1)}$ and
$U=\{\xi'\in X^\circ_x(\Cw):\|\xi'-\xi_0\|\le\rho_1\}$:
\begin{enumerate}[label=(\roman*)]
\item for $\xi'\in U$ the matrices $\Phi(\xi',t)^{\pm1}$ are defined and
regular at every $a_i$, $\|\Phi(\xi',t)^{-1}\|\le K$, and
$|\Phi(\xi',a_i)^{-1}|\le K$ for all $i\ge0$;
\item for $\xi'\in U$ there is $g_{\xi'}\in\cG^r$ with
$\tau g_{\xi'}=\Phi(\xi',t)g_{\xi'}$, $g_{\xi_0}=\gamma$ and
$\|g_{\xi'}-\gamma\|<\kappa$; and for every $R\in\Cw(t)^r$ with
$\|R-\gamma\|<\kappa$ and every $i\ge0$ the limit
$g_{\xi',i}=\lim_{j\to\infty}\bigl((\Phi(\xi',t)^{-1}\tau)^jR\bigr)(a_i)$
exists and does not depend on $R$;
\item $g_{\xi',i}=\Phi(\xi',a_i)^{-1}\,g_{\xi',i+1}^{[q]}$ for $i\ge0$;
\item the $g_{\xi',i}$ are analytic functions of $\xi'$ on $U$.
\end{enumerate}
Shrinking $\rho_1$, we may also assume that for $\|s-x\|\le\rho_1$ no
denominator $Q(s,t)$ is the zero polynomial, that $\|B_s\|=\|B_x\|$, and that
$s\mapsto B_s$ is continuous for the Gauss norm: the coefficients of the
polynomials $P(s,t)$ and $Q(s,t)$ in $t$ are polynomials in $s$, and the Gauss
norm of a polynomial in $t$ is the largest absolute value of its
coefficients, which is locally constant where it is not zero.  Put
$M=\max(1,\|B_x\|)$; by~(i), $M\le K$, so $\kappa\le M^{-1/(q-1)}$.

(a) Take $\rho=\rho_1$ and let $s\in N$.  Then $\xi_s\in U$, because
$\|\xi_s-\xi_0\|=\|s-x\|$, and $B_s=\Phi(\xi_s,t)^{-1}$, because the identity
$BB^{-1}=1$ between the chosen representatives holds on $S$.  By~(i), $s$ is
good.  Put $\gamma_s=g_{\xi_s}$.  By~(ii), $\gamma_s\in\cB_w(B_s)$,
$\gamma_x=\gamma$, and
$\|r-\gamma_s\|\le\max(\|r-\gamma\|,\|\gamma-\gamma_s\|)<M^{-1/(q-1)}$, so $r$ is
a seed for $\gamma_s$, as $M_{B_s}=M$.  If $r$ is also a seed for
$\gamma'_s\in\cB_w(B_s)$, then $\gamma_s-\gamma'_s\in\cB_w(B_s)$ has norm less
than $\|B_s\|^{-1/(q-1)}$, and it vanishes by Lemma~\ref{lem:27.2}.  For
continuity let $s,s'\in N$ and $h=\gamma_s-\gamma_{s'}$.  Then
$\|h\|<\kappa\le M^{-1/(q-1)}$ and $h=B_s\tau h+(B_s-B_{s'})\tau\gamma_{s'}$.  If
$\|h\|$ exceeded $\|(B_s-B_{s'})\tau\gamma_{s'}\|$, then $h\ne0$ and
$\|h\|\le\|B_s\tau h\|\le M\|h\|^q$, so $\|h\|\ge M^{-1/(q-1)}$, which is false.
Hence $\|\gamma_s-\gamma_{s'}\|\le\|B_s-B_{s'}\|\,\|\gamma_{s'}\|^q$, where
$\|\gamma_{s'}\|\le\max(\|r\|,M^{-1/(q-1)})$; so $s\mapsto\gamma_s$ is
continuous.  Finally choose a seed $r'\in\kbar(t)^r$ for $\gamma$ with
$\|r'-\gamma\|<\kappa$ (Section~\ref{sec:29}).  For $s\in N$ it is a
seed for $\gamma_s$, since $\|r'-\gamma_s\|<\kappa$, so by
Proposition~\ref{prop:29.2}(b),(d)
$y_i(\gamma_s)=\lim_j\bigl((B_s\tau)^jr'\bigr)(a_i)$ for all large $i$, and
by~(ii) this limit is $g_{\xi_s,i}$.  Both families satisfy the recursion of
Proposition~\ref{prop:29.2}(c), the second by~(iii); so
$y_i(\gamma_s)=g_{\xi_s,i}$ for every $i\ge0$.  In particular
$\per_w(\gamma_s)=g_{\xi_s,0}$, which is analytic on $N$ by~(iv).

(b) Now let $x$ be generic over $\kbar$ on $S$, so that $S_x=S(\Cw)$ and
$N=\{s\in S(\Cw):\|s-x\|\le\rho\}$.  Evaluation at $x$ embeds $\kbar[S]$, hence
$\kbar(S)$, into $\Cw$.  Applying it to a relation $AP+A'Q=1$ in $\kbar(S)[t]$,
for a representative $P/Q$, shows that $P(x,t)$ and $Q(x,t)$ are coprime; as
$x$ is good, $Q(x,a_i)\ne0$ for every $i\ge0$.  By Lemma~\ref{lem:29.1},
$|Q(x,a_i)|\to\|Q(x,t)\|>0$, so $\delta=\min_Q\inf_i|Q(x,a_i)|>0$, the minimum
being over the finitely many denominators.  Since $|a_i|\le\max(1,|\theta|)$
for all $i$, there is $C\ge1$ with $|F(s,a_i)-F(x,a_i)|\le C\|s-x\|$ for all
$i\ge0$, all $s$ with $\|s-x\|\le1$, and every $F$ among the $P$ and $Q$.  For
$\|s-x\|<\min(1,\delta/C)$ we get $|Q(s,a_i)|=|Q(x,a_i)|\ge\delta$ for all $i$, and
hence a constant $C'$, independent of $i$ and $s$, with
\[
  |B_s(a_i)|\le C',\qquad |B_s(a_i)-B_x(a_i)|\le C'\|s-x\|\qquad(i\ge0).
\]

\emph{Uniform estimates.}  Put $e_s=B_s\tau r-r$.  As in the proof of
Proposition~\ref{prop:29.2}(b), $\|e_x\|\le\|r-\gamma\|<M^{-1/(q-1)}$, so
there are $M'>M$ and $\eta'$ with $\|e_x\|<\eta'<M'^{-1/(q-1)}$.  By
Lemma~\ref{lem:29.1}, applied to the entries of $B_x$, $e_x$ and $r$,
there is $i_1$ such that for $j\ge i_1$ the vector $r$ is regular at $a_j$,
$|B_x(a_j)|<M'$ and $|e_x(a_j)|<\eta'$; and $|r(a_j)|\le R$ for $j\ge i_1$, for
some $R\ge1$.  Since $e_s(a_j)-e_x(a_j)=(B_s(a_j)-B_x(a_j))\,r(a_{j+1})^{[q]}$,
there is $\rho'\in(0,\rho]$ with $\rho'<\min(1,\delta/C)$ such that
\[
  |B_s(a_j)|\le M'\quad\text{and}\quad|e_s(a_j)|\le\eta'\qquad
  (j\ge i_1,\ s\in S(\Cw),\ \|s-x\|\le\rho').
\]
For such $s$ and $j\ge i_1$, the computation in the proof of
Proposition~\ref{prop:29.2}(b) gives, with $r_n(s)=(B_s\tau)^nr$ and
$\rho''=M'^{-1/(q-1)}$,
\[
  |r_{n+1}(s)(a_j)-r_n(s)(a_j)|\le\rho''(\eta'/\rho'')^{q^n}\qquad(n\ge0).
\]
So for each $j\ge i_1$ the values $r_n(s)(a_j)$ converge uniformly in $s$.  The
limits satisfy the recursion of Proposition~\ref{prop:29.2}(c) for
$j\ge i_1$, and they equal $y_j(\gamma_s)$ for all large $j$
(Proposition~\ref{prop:29.2}(b),(d), $r$ being a seed for $\gamma_s$);
hence they equal $y_j(\gamma_s)$ for every $j\ge i_1$.  Now
\[
  \per_w(\gamma_s)=B_s(a_0)\,B_s(a_1)^{[q]}\cdots
  B_s(a_{i_1-1})^{[q^{i_1-1}]}\,y_{i_1}(\gamma_s)^{[q^{i_1}]}
\]
by Proposition~\ref{prop:29.2}(c), and $r_{n+i_1}(s)(\theta)$ is the same
product with $r_n(s)(a_{i_1})$ in place of $y_{i_1}(\gamma_s)$.  The factors are
bounded by $C'$, so $r_{n+i_1}(s)(\theta)\to\per_w(\gamma_s)$ uniformly for
$\|s-x\|\le\rho'$.

\emph{The affinoid algebra.}  For $m\ge i_1$,
\[
  r_m(s)(\theta)=B_s(a_0)\,B_s(a_1)^{[q]}\cdots
  B_s(a_{m-1})^{[q^{m-1}]}\,r(a_m)^{[q^m]} .
\]
The entries of $B_s(a_l)^{[q^l]}$ are $P(s,a_l)^{q^l}/Q(s,a_l)^{q^l}$, and
$F(s,a_l)^{q^l}=F^{(l)}(s^{q^l},\theta)$, where $F^{(l)}$ has the coefficients
of $F$ raised to the $q^l$-th power; these lie in $L$, and so does
$r(a_m)^{[q^m]}$.  So $r_m(s)(\theta)$ is a vector of rational functions of $s$
over $L$ whose denominators vanish at no $s$ with $\|s-x\|\le\rho'$.  Let $N_0$,
$L$ and $\cA$ be as in~(b); since $x\in N_0$ and $|\lambda|\le\rho'$, $N_0$ is the
set of $s$ with $\|s-x\|\le|\lambda|$.  Every maximal ideal of $T_e(L)$ is the
kernel of evaluation at a point of the closed unit polydisc with coordinates
algebraic over $L$ \cite[7.1.1, Proposition~1]{BGR84}, so every maximal ideal
of $\cA$ is that of a point of $S(\Cw)\cap N_0$.  Hence an element of $L[s]$
that vanishes at no point of $S(\Cw)\cap N_0$ is a unit of $\cA$, and a
rational function over $L$ whose denominator vanishes at no such point is an
element of $\cA$ with the same values there.  So the $r_m(\cdot)(\theta)$ give
elements $G_m$ of $\cA^r$ whose values converge uniformly on
$S(\Cw)\cap N_0$.  Their images in $\cA_{\mathrm{red}}$ are Cauchy for the
supremum norm over the maximal ideals, which on the reduced algebra
$\cA_{\mathrm{red}}$ is a complete norm, equivalent to every complete
$L$-algebra norm, in particular to the residue norm $|\cdot|_\alpha$ of
$\alpha\colon T_e(L)\to\cA_{\mathrm{red}}$ \cite[6.1.1, Proposition~3, and
6.2.4, Theorem~1]{BGR84}; let $G$ be their limit.  For
$s\in S(\Cw)\cap N_0$ and $F\in\cA_{\mathrm{red}}$, all lifts of $F$ to
$T_e(L)$ have the same value $F(s)$ at $X(s)$, since the elements of
$\ker\alpha$ have a power in the ideal of the $q_j$; and $|F(s)|\le|F|_\alpha$,
since $\|X(s)\|\le1$.  Hence $G(s)=\lim_mG_m(s)=\per_w(\gamma_s)$ for every
$s\in S(\Cw)\cap N_0$, which proves~(b).
\end{proof}

\subsection{The incidence formula}

Let $S\subseteq\mathbb A^e$, $B(s,t)$, the constants $c$ and the sets $S_x$
be as in Section~\ref{sec:32.1}.  Let $\xi$ be the tuple consisting of the marking $\theta$, the
constants $c$, the coordinates of a good point $x\in S(\Cw)$, and the
observation $y=\per_w(\gamma)$ of a Betti vector $\gamma\in\cB_w(B_x)$.  Let
$X$ be the irreducible locus of $\xi$ over $\Fbar$, $m=\dim X$, and
$D=\trdeg_{\Cw(t)}\Cw(t)(\gamma)$.  (The Zariski closure of $\xi$ over $\Fq$
has the same dimension and the same germ at $\xi$, because every irreducible
component over $\Fbar$ through $\xi$ contains the locus of $\xi$.)  Let $X_\theta$ be the fibre of $X$ over the
value $\theta$ of the marking coordinate.  The constants $c_j$ are algebraic
over $\Fq(\theta)$, so on $X_\theta$ their coordinates are constant near
$\xi$.  The projection of $X$ to the coordinates $(\theta,c,s)$ lies in the
locus $X^\circ_x$ of $(\theta,c,x)$, so the parameter coordinates $s'$ of a
point $\xi'$ of $X_\theta$ near $\xi$ lie in $S_x$, near $x$, and the matrix
at $\xi'$ is $B_{s'}$.  For such $\xi'$ with $s'$
in the neighbourhood $N$ of Lemma~\ref{lem:32.1}(a), put
$E(\xi')=y(\xi')-\per_w(\gamma_{s'})$, and let
$\cI=\{\xi'\in X_\theta^{\mathrm{an}}:E(\xi')=0\}$ near $\xi$.

\begin{theorem}[the incidence formula; Theorem~B (Section~\ref{sec:5},
proved in Section~\ref{sec:5.1}) for finite $w$; Theorem~A
(Section~\ref{sec:4}, proved in Appendix~\ref{sec:B}) for $w=\infty$]
\label{thm:32.2}
Every local irreducible component of $\cI$ through $\xi$ has dimension
$m-1-D$.  In particular, with $p_0=\dim_\xi\cI$,
\[
  m=1+D+p_0 .
\]
\end{theorem}

For finite $w$ this is Theorem~B with the field $\mathbb F=\Fq$ of $q$
elements, $C=\mathbb P^1$ in the $t$-chart, which contains the centre of $w$, marking
$a=\theta$, $\sigma=\tau$ and $\Phi=B^{-1}$; its coherent values
$g_{\xi',i}$ of~\eqref{eq:5.2} are the values $y_i(\gamma_{s'})$, as in the
proof of Lemma~\ref{lem:32.1}(a): for seeds in $\kbar(t)^r$ close
enough to $\gamma$ both are limits at $a_i$, for all large $i$, of the
iterates $(B_{s'}\tau)^Nr$ (Proposition~\ref{prop:29.2}(b),(d) and
Lemma~\ref{lem:5.4}(2)), and both satisfy the recursion of
Proposition~\ref{prop:29.2}(c) (Lemma~\ref{lem:5.4}(3)).  At $w=\infty$
the centre of the place is not in the $t$-chart, and we use
Theorem~A, which is stated in any affine chart containing the
$a_i$; by Remark~\ref{rem:5.1}(2) its formula~\eqref{eq:4.3} is~\eqref{eq:5.3} at $\infty$,
and its local continuation (Definition~\ref{def:4.2}) has the same values:
they are the limits at the $a_i$ of the iterates $(B_{s'}\tau)^NH$ of a seed
$H$ close to $\gamma$, which is also a seed in the sense of
Section~\ref{sec:29}, so Proposition~\ref{prop:29.2}(b),(d)
applies.  The locus of Theorem~A is taken over $\Fq$; by the remark
above it has the same dimension and germ at $\xi$ as $X$.

\subsection{Algebraic coefficients}

\begin{theorem}\label{thm:32.3}
For every place $w$ of $k$, the evaluation map
$\per_w\colon\widehat{\cP}_{\kbar}(\sC(\kbar),w)\to\Cw$ is injective.
\end{theorem}

\begin{proof}
By Corollary~\ref{cor:30.4} it suffices to show
$\trdeg_{\kbar}\kbar(\per_w(g))=D(g)$ for every packet $g$ over $\kbar$.  Apply
Theorem~\ref{thm:32.2} with $S$ a point and $B=B_{V_g}$, so that $\xi$
consists of $\theta$, constants $c\in\kbar$ and $y=\per_w(g)$.  The constants
are algebraic over $\Fq(\theta)$, so $m=1+\trdeg_{\kbar}\kbar(y)$.  Each $c_j$
is a root of a polynomial $F_j(\theta,C)$ over $\Fq$ whose leading coefficient
in $C$ does not vanish at $\theta$, and $F_j$ vanishes on $X$; so on
$X_\theta$ the coordinate of $c_j$ takes finitely many values and is constant
near $\xi$.  Near $\xi$ the matrix, hence the branch, is therefore that of
$\xi$, $E(\xi')=y(\xi')-y$, and $\cI=\{\xi\}$ near $\xi$.  So $p_0=0$ and
$\trdeg_{\kbar}\kbar(y)=m-1=D(g)$.
\end{proof}

At $w=\infty$, since $\sT\subseteq\sC(\kbar)$, Theorem~\ref{thm:30.3}
identifies $\widehat{\cP}_{\kbar}(\sT,\infty)$ with the union of the packet algebras of
packets in $\sT$, a subalgebra of $\widehat{\cP}_{\kbar}(\sC(\kbar),\infty)$; so
Theorem~\ref{thm:32.3} contains Proposition~\ref{prop:31.4}, by a
different proof.  At a finite place the packets are
arbitrary Betti vectors in the Gauss completion; they need not form a full
basis of solutions, and the theorem says nothing about fullness.

\section{Transcendental coefficients: a finite presentation}
\label{sec:33}

In this section $K\subseteq\Cw$ is algebraically closed, contains $\kbar$, and
has finite transcendence degree $d$ over $\kbar$; $\widehat{\cP}_K=\widehat{\cP}_K(\sC(K),w)$.  For
a packet $g$ over $K$ put $P_g=\ker(\per_w|_{R(g)})$, $\delta_g=\height P_g$ and
$r_g=\trdeg_KK(\per_w(g))$.

\subsection{Coefficient models and the defect}

A \emph{coefficient model} is a pair $(S,x)$ of a smooth irreducible affine
variety $S\subseteq\mathbb A^e$ over $\kbar$ of dimension $d$ and a point
$x\in S(K)$ such that $f\mapsto f(x)$ embeds $\kbar(S)$ into $K$ and $K$ is
algebraic over $\kbar(x)$.  A packet $g$ is \emph{defined on} $(S,x)$ if
$B_{V_g}=B(x,t)$ for some $B\in\GL(\kbar(S)(t))$ whose coefficients are
regular at $x$.  Since $x$ is generic over $\kbar$, it lies in every nonempty
open subset of $S$ defined over $\kbar$, and a rational identity over $\kbar$
in $x$ and $x^q$ that holds at $x$ holds on all of $S$.

\begin{lemma}\label{lem:33.1}
For every finite subset $\Sigma\subset K$ there is a coefficient model
$(S,x)$ with $\Sigma\subseteq\kbar(x)$.  If $(S,x)$ is a model and $\Sigma$ is
finite, there is a model $(S',x')$ with $\Sigma\subseteq\kbar(x')$ and a
morphism $\pi\colon S'\to S$ over $\kbar$, finite onto an open subset, with
$\pi(x')=x$.
\end{lemma}

\begin{proof}
Let $u_1,\dots,u_d$ be a transcendence basis of $K/\kbar$, contained in
$\kbar(x)$ in the second case.  The point $x'=(u,\Sigma)$, or $(x,\Sigma)$,
has a Zariski closure over $\kbar$ of dimension $d$, whose smooth locus is a
dense open set because $\kbar$ is perfect; an affine open subset containing
the generic point $x'$ is the model.  In the second case the projection to
the coordinates of $x$ is generically finite, and finite over an open
subset.
\end{proof}

\begin{proposition}[the defect formula]\label{prop:33.2}
Let $g$ be a packet defined on a model $(S,x)$, and let $\xi$, $X$, $m$ and
$\cI$ be as in Theorem~\ref{thm:32.2} for $B$, $x$ and $\gamma=g$; put
$p_g=\dim_\xi\cI$.  Then $m=1+d+r_g$ and
\[
  \delta_g=D(g)-r_g=d-p_g .
\]
In particular $0\le\delta_g\le d$.
\end{proposition}

\begin{proof}
The constants $c$ are algebraic over $\Fq(\theta)$ and $K$ is algebraic over
$\kbar(x)$, so
\[
  m=\trdeg_{\Fq}\Fq(\theta,x,y)=1+\trdeg_{\kbar}\kbar(x)
  +\trdeg_{\kbar(x)}\kbar(x)(y)=1+d+r_g .
\]
Theorem~\ref{thm:32.2} gives
$m=1+D(g)+p_g$, and Corollary~\ref{cor:30.4} gives
$\delta_g=D(g)-r_g$.
\end{proof}

Put
\[
  h=\max_g\delta_g\le d,
\]
the maximum over all packets over $K$; it is attained, since the values are
integers in $[0,d]$.

\subsection{Coefficient presentations}

\begin{definition}\label{def:33.3}
A \emph{coefficient presentation of length $j$} consists of a model $(S,x)$, a
packet $g$ defined on it with continuation $y(s)=\per_w(g_s)$ for $s$ near $x$
(Lemma~\ref{lem:32.1}), polynomials $f_1,\dots,f_j\in\kbar(S)[Y]$ and
functions $b_1,\dots,b_{d-j}\in\kbar(S)$, all with coefficients regular at $x$,
such that $x$ is an isolated point of the analytic set
\begin{equation}\label{eq:33.1}
  \{s\ \text{near}\ x:\ f_i(s,y(s))=0\ (i\le j),\ \ b_l(s)=b_l(x)\
  (l\le d-j)\}.
\end{equation}
No condition on derivatives is imposed.  Its \emph{formal equations} are the
images $\hat f_i$ of $f_i(x,Z)\in K[Z]$ in $R(g)\subseteq\widehat{\cP}_K$.
\end{definition}

Since $f_i(x,y(x))=0$, each $\hat f_i$ lies in $P_g$.

\begin{lemma}[spreading]\label{lem:33.4}
Let $g$ be a packet defined on a model $(S,x)$, and let $F_1,\dots,F_n\in K[Z]$
have zero image in $R(g)$.  There are a model $(S',x')$ and
$\pi\colon S'\to S$ as in Lemma~\ref{lem:33.1}, and polynomials
$\tilde F_\nu\in\kbar(S')[Z]$ with coefficients regular at $x'$ and
$\tilde F_\nu(x',Z)=F_\nu$, such that $\tilde F_\nu(s',y(\pi(s')))=0$ for all
$s'$ in a neighbourhood of $x'$.
\end{lemma}

\begin{proof}
By definition, for some degree $d'$, $F_\nu=\ell_\nu(\theta)z_{d'}(Z)$ with
$\ell_\nu\in\cO_0^{1\times N}$ and $\ell_\nu z=0$, where $z=z_{d'}(g)$ is a
Betti vector of $W=\bigoplus_{j\le d'}V_g^{\otimes j}$.  Let $U=U_z$ and let $P$, $P_U$, $H_Q$
and $B_Q$ be as in Lemma~\ref{lem:27.6}.  By Lemma~\ref{lem:33.1}
choose $(S',x')$ such that the coefficients of $\ell_\nu$, $P$ and $P^{-1}$
lie in $\kbar(x')$, and write $\ell_\nu(s',t)$, $P(s',t)$ for the
corresponding rational functions.  The identities
\[
  \text{the lower left block of }P^{-1}B_W\tau(P)\text{ vanishes},\qquad
  \ell_\nu P_U=0,
\]
hold at $x'$ and are rational identities over $\kbar$ in $x'$ and $x'^q$, so
they hold at every $s'$ where defined.  For $s'$ near $x'$ let
$z_{s'}=z_{d'}(g_{\pi(s')})$, a Betti vector of $W_{s'}$.  Then
$H_Q(s')z_{s'}$ is a Betti vector of $B_Q(s')$, it vanishes at $s'=x'$, its
Gauss norm is continuous in $s'$ (Lemma~\ref{lem:32.1}(a)), and
$\|B_Q(s')\|$ is bounded near $x'$; so by Lemma~\ref{lem:27.2} it
vanishes near $x'$.  Hence $z_{s'}$ lies in the span of the columns of
$P_U(s')$, and $\ell_\nu(s')z_{s'}=0$.  Since $\ell_\nu(s',t)$ is regular at
$t=\theta$ for $s'$ near $x'$, Proposition~\ref{prop:29.3}(a) gives
$\ell_\nu(s',\theta)z_{d'}(y(\pi(s')))=0$.  Put
$\tilde F_\nu=\ell_\nu(s',\theta)z_{d'}(Z)$.
\end{proof}

\begin{lemma}[the height bound]\label{lem:33.5}
Let $(S,x,g,f,b)$ be a coefficient presentation of length $j$, let $g'$ be a
packet over $K$, $R'=R(g,g')$ and $P'=\ker(\per_w|_{R'})$.  Every prime $Q$ of
$R'$ with $(\hat f_1,\dots,\hat f_j)\subseteq Q\subseteq P'$ has
$\height Q\ge j$.
\end{lemma}

\begin{proof}
Put $D'=\dim R'=D(g,g')$ and $c=\height Q$.

\emph{Step 1 (models).}  Let $F_1,\dots,F_n\in K[Z]$ generate the ideal
$\operatorname{sp}\cI(g,g')$ and $G_1,\dots,G_{n'}$ generate $Q$ modulo it.  By
Lemmas~\ref{lem:33.1} and~\ref{lem:33.4} there is a model $(S',x')$
with $\pi\colon S'\to S$ such that $g'$ is defined on it, the $G_\mu$ spread
to $\tilde G_\mu\in\kbar(S')[Z]$, and the $F_\nu$ spread to $\tilde F_\nu$
vanishing on the graph $\Gamma=\{(s',y(\pi(s')),y'(s'))\}$ near $x'$, where
$y'(s')=\per_w(g'_{s'})$.  Shrinking $S'$ (which keeps $x'$), we may assume
that all these polynomials have coefficients in $\kbar[S']$, and that
$\cA=\kbar[S'][Z]/(\tilde F_\nu)$ is flat over $\kbar[S']$ (generic flatness).
Its generic fibre $R'_0=\cA\otimes\kbar(S')$ satisfies
$R'_0\otimes_{\kbar(S')}K=R'$, since $\kbar(S')\cong\kbar(x')\subseteq K$ and
the $F_\nu$ generate; as $R'$ is geometrically integral of dimension $D'$
(Proposition~\ref{prop:30.2}(3)) and $K$ contains an algebraic closure
of $\kbar(x')$, $R'_0$ is geometrically integral of dimension $D'$.  So
$\cT=\Spec\cA$ is integral of dimension $d+D'$, and its fibre over the
$\Cw$-point $x'$ is $\Spec(R'\otimes_K\Cw)$.

\emph{Step 2 (smoothness at the point).}  Let $\mathbf y=\per_w(g,g')$.  By
Proposition~\ref{prop:30.2}(4) the fibre is smooth at $\mathbf y$; with
flatness, $\cT\to S'$ is smooth at $(x',\mathbf y)$, so
$\cT\otimes_{\kbar}\Cw$ is smooth of dimension $d+D'$ at that point.  The
graph $\Gamma$ lies in $\cT$ near the point (Step 1) and is a smooth analytic
germ of dimension $d$, the graph of an analytic map on the smooth
$d$-dimensional germ of $S'$ at $x'$ (Lemma~\ref{lem:32.1}(b), for
the packet $(g,g')$ on the model $(S',x')$).  So $\Gamma$ is cut out in the germ of
$\cT$ by $D'$ analytic functions.

\emph{Step 3 (the subvariety of $Q$).}  Let $Q_0\subseteq R'_0$ be the ideal
generated by the $\tilde G_\mu$; then $Q_0R'=Q$, $Q\cap R'_0=Q_0$, and
$R'_0/Q_0$ is geometrically integral of dimension $D'-c$, because
$(R'_0/Q_0)\otimes K=R'/Q$ is a domain of dimension $D'-c$.  Let $\cZ$ be the
closure in $\cT$ of $\Spec(R'_0/Q_0)$: an integral $\kbar$-variety of
dimension $e:=d+D'-c$, geometrically integral since $\kbar$ is algebraically
closed.  Its ideal maps into $Q\subseteq P'$ under specialization at $x'$, so
$(x',\mathbf y)\in\cZ(\Cw)$, and the analytic germ of $\cZ\otimes\Cw$ there has
dimension $e$: the local ring of $\cZ\otimes\Cw$ at this closed point has
dimension $e$ \cite[II, Exercise~3.20(a),(f)]{Har77}; its completion is that
of the analytic local ring \cite[Lemma~5.1.2(2)]{Con99}; and a noetherian
local ring and its completion have the same dimension \cite[(24.D)]{Mat80},
\cite[7.3.2, Proposition~8(ii)]{BGR84}.

\emph{Step 4 (the count).}  The polynomials $f_i(\pi(s'),Y)$ lie in $Q_0$
after shrinking, because $\hat f_i\in Q$, so they vanish on $\cZ$.  At a point
of $\cZ\cap\Gamma$ near $(x',\mathbf y)$ with $b_l(\pi(s'))=b_l(x)$ for all
$l$, the point $\pi(s')$ satisfies~\eqref{eq:33.1}, hence
$\pi(s')=x$, and $s'$ lies in the finite fibre $\pi^{-1}(x)$.  So the germ of
$\cZ$ cut by the $D'$ functions of Step 2 and the $d-j$ functions
$b_l\circ\pi-b_l(x)$ is zero-dimensional: on a small affinoid neighbourhood of
the point in $\cZ\otimes\Cw$ the point is their only common zero, and every
maximal ideal of the affinoid algebra is the ideal of a point
\cite[7.1.1, Proposition~1]{BGR84}; this algebra is a Jacobson ring
\cite[6.1.1, Proposition~3]{BGR84}, so the radical of the ideal $I$ that
these functions generate in it is the maximal ideal $\mathfrak m$ of the
point; hence the localization at $\mathfrak m$ modulo $I$ has dimension $0$,
and so has the local ring of the germ of $\cZ$ modulo $I$, which has the same
completion \cite[7.3.2, Proposition~3]{BGR84}.  By Krull's principal ideal
theorem in the local ring of the germ of $\cZ$, $e-D'-(d-j)\le0$, that is
$c\ge j$.
\end{proof}

\subsection{Maximal presentations}

\begin{theorem}\label{thm:33.6}
The integer $h=\max_g\delta_g$ is the maximum length of a coefficient
presentation.  In particular a coefficient presentation of length $h$ exists.
\end{theorem}

\begin{proof}
If a presentation of length $j$ has packet $g$, Lemma~\ref{lem:33.5} with
$g'$ empty and $Q=P_g$ gives $j\le\delta_g\le h$.

Conversely choose $g$ with $\delta_g=h$ and $p_1,\dots,p_n\in K[Z]$ generating
the ideal $J$ of $y=\per_w(g)$ in $K[Z]$.  By Lemmas~\ref{lem:33.1}
and~\ref{lem:33.4} choose a model $(S,x)$ on which $g$ is defined, the
$p_\nu$ spread to $\tilde p_\nu\in\kbar(S)[Z]$, and generators of
$\operatorname{sp}\cI(g)\subseteq J$ spread to polynomials vanishing on the
graph of $y(s)$ near $x$.  Let $Y\subseteq S\times\mathbb A^n$ be the Zariski
closure of $(x,y)$ over $\kbar$.  Its generic fibre over $S$ is defined by
$J\cap\kbar(x)[Z]$, which is generated by the spread polynomials, because they
generate $J$ over $K$; so after shrinking $S$, $Y$ is the zero set of the
spread polynomials, and near $x$ a point $(s,y(s))$ of the graph lies on $Y$
if and only if $\tilde p_\nu(s,y(s))=0$ for all $\nu$.

We identify this set with the incidence $\cI$ of
Proposition~\ref{prop:33.2}.  Every polynomial over $\Fbar$ vanishing at $\xi$,
with $\theta$ and the constants substituted, vanishes at $(x,y)$, hence on
$Y$; so $Y$, with the marking and the constants adjoined, lies in $X_\theta$.
Both have dimension $d+r_g$ near $\xi$, and every irreducible component of
$X_\theta\otimes\kbar$ through $\xi$ is defined over $\kbar$, contains $(x,y)$,
hence contains $Y$, and so equals it.  Thus, near $x$,
$\cI\cong\{s:\tilde p_\nu(s,y(s))=0\ \forall\nu\}$, a germ of dimension
$p_g$.  Up to this point the choice $\delta_g=h$ has not been used, so this
identification holds for every packet $g$ and every model chosen in this
way.  Here $p_g=d-h$ by Proposition~\ref{prop:33.2}.

Let $\cO$ be the local ring of the analytic germ of $S$ at $x$, a regular local
ring of dimension $d$, and $\mathfrak a$ the ideal generated by the
$\tilde p_\nu(s,y(s))$; then $\height\mathfrak a=d-\dim\cO/\mathfrak a=h$.  Choose
$\kbar$-linear combinations $f_1,\dots,f_h$ of the $\tilde p_\nu$ inductively:
if $(f_1,\dots,f_{i-1})$ has height $i-1<h$, its minimal primes all have
height $i-1$ (unmixedness in the regular ring $\cO$), none contains
$\mathfrak a$, and since $\kbar$ is infinite a linear combination outside all
of them exists; then $(f_1,\dots,f_i)$ has height $i$.  Next choose, in the
same way, $\kbar$-linear combinations $b_1,\dots,b_{d-h}$ of the coordinates of
$S\subseteq\mathbb A^e$ so that $(f_1,\dots,f_h,b_1-b_1(x),\dots,
b_{d-h}-b_{d-h}(x))$ has height $d$.  Then $x$ is isolated
in~\eqref{eq:33.1}, and this is a presentation of length $h$.
\end{proof}

\begin{theorem}[the finite coefficient presentation]\label{thm:33.7}
Let $(S,x,g_0,f,b)$ be a coefficient presentation of length $h$.  For every
packet $g'$ over $K$, the prime $\ker(\per_w|_{R(g_0,g')})$ has height $h$ and
is minimal over $(\hat f_1,\dots,\hat f_h)$.  Consequently
\[
  \ker(\per_w)=\widehat{\cP}_K\cap\sqrt{(\hat f_1,\dots,\hat f_h)\,\widehat{\cP}_K[\mathcal M^{-1}]},
  \qquad \mathcal M=\{s\in\widehat{\cP}_K:\per_w(s)\ne0\};
\]
equivalently, $R\in\widehat{\cP}_K$ has $\per_w(R)=0$ if and only if there are $m\ge1$,
$s\in\widehat{\cP}_K$ with $\per_w(s)\ne0$ and $A_1,\dots,A_h\in\widehat{\cP}_K$ with
\[
  sR^m=\sum_{i=1}^hA_i\hat f_i .
\]
\end{theorem}

\begin{proof}
Let $R'=R(g_0,g')$ and $P'=\ker(\per_w|_{R'})$; then $\height P'\le h$ by the
definition of $h$.  If $Q$ is a prime with $(\hat f)\subseteq Q\subsetneq P'$,
then $\height Q<\height P'\le h$, against Lemma~\ref{lem:33.5}.  So $P'$ is minimal
over $(\hat f)$, and $\height P'\ge h$ by Lemma~\ref{lem:33.5}.  In $R'_{P'}$ the
ideal $(\hat f)$ has radical $P'R'_{P'}$, so every $R\in P'$ satisfies
$sR^m\in(\hat f)R'$ for some $m\ge1$ and $s\notin P'$, that is
$\per_w(s)\ne0$.  Every element of $\widehat{\cP}_K$ lies in some $R(g_0,g')$
(Theorem~\ref{thm:30.3}).  Conversely $sR^m=\sum A_i\hat f_i$ gives
$\per_w(s)\per_w(R)^m=0$, since $\per_w(\hat f_i)=f_i(x,y(x))=0$.  The radical
form is the same statement in the domain $\widehat{\cP}_K$.
\end{proof}

The $h\le d$ equations are fixed once and serve for every packet over $K$,
however many modules are added.

\begin{remark}\label{rem:33.8}
Both the radical and the localization are needed.  Let $w=\infty$, $u$, $K$
and $Z$ be as in Proposition~\ref{prop:31.6}, so $d=1$, and take the model
$S=\mathbb A^1$, $x=u$, with the packet $G_0=(\Omega_C,\Omega_C^{-1})$, whose matrix
does not depend on $s$, so $y(s)=(u,u^{-1})$ is constant; below, $Y$ is the
coordinate of $\Omega_C$.  For $f=Y-s$, the point $s=u$ is isolated
in $\{u-s=0\}$: a presentation of length $1$, so $h=1$.  For $f=Y^p-s^p$ the
point $s=u$ is again isolated, and $\hat f=(Z-u)^p$; here $Z-u$ lies in
$\ker(\per_\infty)$ but not in $\widehat{\cP}_K\cap(\hat f)\,\widehat{\cP}_K[\mathcal M^{-1}]$, so the
radical cannot be omitted.  For $n>1$ prime to $p$ and $f=Y^n-s^n$, the point
$s=u$ is isolated, $\hat f=\prod_{\zeta^n=1}(Z-\zeta u)$, and $s(Z-u)=\hat f$
with $s=\prod_{\zeta\ne1}(Z-\zeta u)$, $\per_\infty(s)\neq0$; but
$Z-u\notin\sqrt{\hat f\,\widehat{\cP}_K}$, so the localization cannot be omitted.
\end{remark}

\begin{proof}[Proof of the two claims of Remark~\ref{rem:33.8}]
By Proposition~\ref{prop:31.6}, $\per_\infty(Z-u)=0$ and $Z-u\ne0$ in
$\widehat{\cP}_K$, which is a domain (Theorem~\ref{thm:30.3}).

\emph{The radical.}  Since $\widehat{\cP}_K$ is a domain, it embeds in
$\widehat{\cP}_K[\mathcal M^{-1}]$.  If $Z-u\in(\hat f)\,\widehat{\cP}_K[\mathcal M^{-1}]$, then
$s(Z-u)=A(Z-u)^p$ in $\widehat{\cP}_K$ for some $A\in\widehat{\cP}_K$ and $s\in\mathcal M$.
Cancelling $Z-u\ne0$ gives $s=A(Z-u)^{p-1}$, so
$\per_\infty(s)=\per_\infty(A)\cdot0^{p-1}=0$, which contradicts $s\in\mathcal M$.

\emph{The localization.}  Fix $\zeta\ne1$ with $\zeta^n=1$; there are $n$ such
roots of unity in $\Fbar\subseteq K$, since $p\nmid n$.  We show below that
$Z-\zeta u$ is not a unit of $\widehat{\cP}_K$.  Granting this, $Z-\zeta u$ lies in a
maximal ideal $\mathfrak Q$ of $\widehat{\cP}_K$.  Then $\mathfrak Q$ contains $\hat f$,
and it does not contain $Z-u$, for otherwise it would contain the unit
$(Z-u)-(Z-\zeta u)=(\zeta-1)u$; note that $u\neq0$, because $Z$ is a unit of
$\widehat{\cP}_K$.  Since $\sqrt{\hat f\,\widehat{\cP}_K}$ is the intersection of the primes
containing $\hat f$, $Z-u\notin\sqrt{\hat f\,\widehat{\cP}_K}$.

Suppose, to the contrary, that $Z-\zeta u$ is a unit of $\widehat{\cP}_K$.  By
Theorem~\ref{thm:30.3}, $\widehat{\cP}_K$ is the directed union of the subrings
$\iota_g(R(g))$, with injective transition maps, and $Z-\zeta u$ lies in
$\iota_{G_0}(R(G_0))$.  So there is a packet $g'=(G_0,g'')$ such that
$Z-\zeta u$ is a unit of $R(g')$, which we identify with $R_0(g')$ by
Lemma~\ref{lem:30.1}.  Write $\bar Z$ for the image of the coordinate of $\Omega_C$
in $R_i(g')$, and $y_i=y_i(\Omega_C)$; thus
$y_0=\per_\infty(\Omega_C)=\Omega_C(\theta)=u$ (Lemma~\ref{lem:31.3}).

\emph{(i) Units along the orbit.}  The block of $B_{V_{g'}}$ at the coordinate
of $\Omega_C$ is $B_{t-\theta}=t-\theta^q$, so the transport
$\bar\tau\colon R_{j+1}(g')\to R_j(g')$ of~\eqref{eq:30.1} satisfies
$\bar\tau(\bar Z)=(a_j-\theta^q)^{-1}\bar Z$ and $\bar\tau(c)=c^q$ for $c\in K$.
(Here $a_j\ne\theta^q$, as in the proof of Proposition~\ref{prop:31.6}.)  Hence the
composite $\bar\tau^i\colon R_i(g')\to R_0(g')$ is a ring isomorphism with
$\bar\tau^i(c)=c^{q^i}$ and $\bar\tau^i(\bar Z)=\beta_i^{-1}\bar Z$, where
$\beta_i=\prod_{j<i}(a_j-\theta^q)^{q^j}\in\kbar^\times$.  Iterating
Proposition~\ref{prop:29.2}(c) gives $u=y_0=\beta_iy_i^{q^i}$.  So $y_i$
is the unique $q^i$-th root of $u/\beta_i\in K^\times$, and lies in
$K^\times$ because $K$ is algebraically closed.  Put
$c_i=\zeta^{1/q^i}y_i\in K^\times$.  Then
\[
  \bar\tau^i(\bar Z-c_i)=\beta_i^{-1}\bar Z-\zeta y_i^{q^i}
  =\beta_i^{-1}(\bar Z-\zeta u),
\]
a unit of $R_0(g')$.  Therefore $\bar Z-c_i$ is a unit of $R_i(g')$ for every
$i\ge0$.

\emph{(ii) One equation for the exceptional points.}  The rings
$A(G_0)=K[t][\Omega_C,\Omega_C^{-1}]\subseteq A(g')$ are domains.
$A(G_0)\cong K[t][Z,Z^{-1}]$, with $\Omega_C\mapsto Z$, by the proof of
Proposition~\ref{prop:31.6}, and $A(g')$ is a finitely generated
$A(G_0)$-algebra.  By generic freeness \cite[Theorem~14.4]{Eis95} there is
$0\ne b\in A(G_0)$ such that $A(g')_b$ is a free $A(G_0)_b$-module; it is
nonzero, being a localization of a domain at a nonzero element.  View $b$ as a
Laurent polynomial $b(t,Z)$.  Suppose $b(a_i,c_i)\neq0$ for some $i$.  Let
$\mathfrak m\subset A(G_0)$ be the kernel of the $K$-algebra map
$t\mapsto a_i$, $\Omega_C\mapsto c_i$; then $b\notin\mathfrak m$ and
$A(G_0)_b/\mathfrak mA(G_0)_b=K$.  So
$A(g')_b/\mathfrak mA(g')_b=A(g')_b\otimes_{A(G_0)_b}K$ is a nonzero free
$K$-module, and $\mathfrak mA(g')\ne A(g')$.  As $t-a_i$ and $\Omega_C-c_i$ lie
in $\mathfrak m$, the element $\bar Z-c_i$ is not a unit of
$A(g')/(t-a_i)A(g')=R_i(g')$.  This contradicts~(i).  Hence $b(a_i,c_i)=0$ for
every $i\ge0$.

\emph{(iii) The contradiction.}  Since $\zeta\in\Fbar^\times$, there is $r\ge1$
with $\zeta^{q^r}=\zeta$, and then $\zeta^{1/q^i}=\zeta$ and $c_i=\zeta y_i$ for
every $i\in r\mathbb N$.  Write $b=\sum_{|k|\le N}b_k(t)Z^k$ and put
$G(t,Z)=Z^Nb(t,\zeta Z)\in K[t][Z]$, a nonzero polynomial.  Then
$G(a_i,y_i)=y_i^N\,b(a_i,c_i)=0$ for all $i\in r\mathbb N$.  But $\Omega_C$ is
transcendental over $\Ci(t)$ (proof of Proposition~\ref{prop:31.6}), so
$G(t,\Omega_C)\ne0$ in $\cG$.  Proposition~\ref{prop:29.3}(b), applied to the
regular module $B_{t-\theta}$ over $K$, its Betti vector $\Omega_C$ and
$G\in E[Z]$, then gives $G(a_i,y_i)\ne0$ for all large $i$, a contradiction.
So $Z-\zeta u$ is not a unit of $\widehat{\cP}_K$.
\end{proof}

\section{Explicit bases}
\label{sec:34}

\begin{definition}\label{def:34.1}
Elements $u_1,\dots,u_b\in\Cw$ (or an infinite sequence) form a
\emph{completion-independent tower} if each $u_i$ is transcendental over the
closure $L_{i-1}$ of $k_w(u_1,\dots,u_{i-1})$ in $\Cw$.
\end{definition}

The closure is that of the field generated, not of its algebraic closure.
If $L\supseteq k_w$ is a finite extension, the closure of
$L(u_1,\dots,u_{i-1})$ is finite over $L_{i-1}$, so a completion-independent
tower is also one over $L$.

\begin{lemma}\label{lem:34.2}
Let $L_0$ be a finite extension of $k_w$, let $\mathcal X$ be the zero set of
finitely many analytic functions defined over $L_0$ on an affinoid polydisc
over $L_0$, and let $x\in\mathcal X(\Cw)$.  If $b$ of the coordinates of $x$
form a completion-independent tower, then $\dim_x\mathcal X\ge b$.
\end{lemma}

\begin{proof}
\emph{Conventions.}  For a complete field $L$ with $k_w\subseteq L\subseteq\Cw$
and $n\ge0$ let $T_n(L)=L\langle X_1,\dots,X_n\rangle$ be the Tate algebra, with
the Gauss norm $\|\sum c_\nu X^\nu\|=\max_\nu|c_\nu|$, and for $j\le n$ regard
$T_j(L)$ as the subalgebra of series in $X_1,\dots,X_j$.  We use: $T_n(L)$ is a
noetherian factorial domain \cite[5.2.6, Theorem~1]{BGR84}; its Gauss norm is
multiplicative \cite[5.1.2, Proposition~1]{BGR84}; $\dim T_n(L)=n$
\cite[6.1.2, Remark after Corollary~2]{BGR84}.  Write
$f=\sum_\nu g_\nu X_n^\nu$ with $g_\nu\in T_{n-1}(L)$; $f$ is
\emph{$X_n$-distinguished of degree $s$} if $g_s$ is a unit of $T_{n-1}(L)$,
$\|g_s\|=\|f\|$ and $\|g_\nu\|<\|g_s\|$ for $\nu>s$
\cite[5.2.1, Definition~1]{BGR84}.  For such $f$, Weierstrass division
\cite[5.2.1, Theorem~2]{BGR84} writes every element of $T_n(L)$ uniquely as
$qf+r$ with $r\in T_{n-1}(L)[X_n]$ of degree $<s$; hence
\begin{equation}\label{eq:34.1}
  T_n(L)/(f)\ \text{is a free $T_{n-1}(L)$-module with basis }1,X_n,\dots,X_n^{s-1}.
\end{equation}
Call an $L$-algebra endomorphism of $T_n(L)$ \emph{elementary} if it is a
composite of substitutions $X_i\mapsto X_i\pm X_j^N$ ($i<j$, $N\ge1$, the other
variables fixed).  Each is an automorphism (the inverse substitution is again
elementary), and it preserves the Gauss norm: it does not increase $\|\cdot\|$, by multiplicativity and the
ultrametric inequality, since the variables go to elements of norm $\le1$, and
neither does its inverse.  Being given by the same integral formulas, it
extends to an elementary automorphism of $T_n(L')$ for every complete
$L'\supseteq L$ in $\Cw$.  For $f\ne0$ in $T_n(L)$ there is an elementary
automorphism $\sigma$ of the form $X_i\mapsto X_i+X_n^{N_i}$ ($i<n$) with
$\sigma(f)$ $X_n$-distinguished \cite[5.2.4, Propositions~1--2]{BGR84}.
An element of $T_n(L)$ that is $X_n$-distinguished of degree $s$ is still
$X_n$-distinguished of degree $s$ in $T_n(L')$, because the coefficients $g_\nu$
and their Gauss norms are unchanged and a unit of $T_{n-1}(L)$ is a unit of
$T_{n-1}(L')$.  For an ideal $\mathfrak a$ of $T_e(L)$ we write
$(T_e(L)/\mathfrak a)_{L'}=T_e(L')/\mathfrak aT_e(L')$.

\emph{The setting.}  Write the polydisc as
$\{s\in\Cw^e:|s_j-c_j|\le|\lambda_j|\}$ with $c_j\in L_0$ and
$\lambda_j\in L_0^\times$.  If its radii are only known to lie in
$|\overline{k_w}^\times|$, first replace $L_0$ by a finite extension containing
suitable $\lambda_j$; this is harmless, because a completion-independent tower
is one over every finite extension of $k_w$ (the remark after
Definition~\ref{def:34.1}) and the conclusion does not mention $L_0$.  Put
$X_j=(s_j-c_j)/\lambda_j$, so that the analytic functions over $L_0$ on the
polydisc are the elements of $T_e(L_0)$, and let $f_1,\dots,f_k\in T_e(L_0)$
cut out $\mathcal X$.  Then $A=T_e(L_0)/(f_1,\dots,f_k)$, and
$A_{\Cw}=T_e(\Cw)/(f_1,\dots,f_k)$ is the affinoid algebra of $\mathcal X$ over
$\Cw$.  The point $x$ has normalized coordinates $\xi_j=(x_j-c_j)/\lambda_j$,
$|\xi_j|\le1$, and evaluation at $\xi$ is a ring homomorphism
$T_e(L')\to\Cw$ for every complete $L'\subseteq\Cw$.  It kills the $f_l$,
since $x\in\mathcal X$; let $\mathfrak m_x$ be its kernel on $A_{\Cw}$, a
maximal ideal.  Here, as for $\dim_\xi\cI$ in Theorem~\ref{thm:32.2},
$\dim_x\mathcal X$ is the Krull dimension of the local ring of the
$\Cw$-analytic space $\mathcal X$ at $x$ \cite[p.~300]{BGR84}, which equals
$\dim (A_{\Cw})_{\mathfrak m_x}=\height\mathfrak m_x$
\cite[7.3.2, Proposition~8(ii)]{BGR84}; it is the largest dimension of a local
irreducible component of $\mathcal X$ through $x$.  Let $j_1,\dots,j_b$ be the
indices with $x_{j_i}=u_i$, where $u_1,\dots,u_b$ is the tower, and put
$U_i=s_{j_i}=c_{j_i}+\lambda_{j_i}X_{j_i}\in T_e(L_0)$, so $U_i(\xi)=u_i$.  Let
$L'_0=L_0$ and let $L'_i$ be the closure of $L_0(u_1,\dots,u_i)$ in $\Cw$.  By
the remark after Definition~\ref{def:34.1}, $L'_{i-1}$ is a finite extension of
$L_{i-1}$, so $u_i$ is transcendental over $L'_{i-1}$.

\emph{Claim 1 (normalization before base change).}  Let $L$ be as in the
conventions and $\mathfrak a\subsetneq T_e(L)$ an ideal, $D=T_e(L)/\mathfrak a$.
There are $m\le e$, an elementary automorphism $\sigma$ of $T_e(L)$, and for each
$m<j\le e$ an element $\omega_j\in\sigma(\mathfrak a)\cap T_j(L)$ that is
$X_j$-distinguished of some degree $s_j$, such that
$\sigma(\mathfrak a)\cap T_m(L)=0$.  For such data and every complete $L'$ with
$L\subseteq L'\subseteq\Cw$, let $\nu_{L'}\colon T_m(L')\to D_{L'}$ send $h$ to
the class of $\sigma^{-1}(h)$.  Then:
\begin{enumerate}[label=(\alph*)]
\item $\nu_{L'}$ is finite, $\nu_{L'}$ restricts to $\nu_L$ on $T_m(L)$
followed by $D\to D_{L'}$, and $D\otimes_{T_m(L)}T_m(L')\to D_{L'}$,
$\delta\otimes h\mapsto\delta\,\nu_{L'}(h)$, is an isomorphism;
\item $\nu_L$ is injective, and $\dim D=m$.
\end{enumerate}

\emph{Proof of Claim 1.}  Existence, by induction on $e$.  If $\mathfrak a=0$
take $m=e$ and $\sigma=\mathrm{id}$; this covers $e=0$.  Otherwise choose
$0\ne f\in\mathfrak a$ and an elementary $\sigma_e$ with $\sigma_e(f)$
$X_e$-distinguished.  The ideal $\mathfrak a'=\sigma_e(\mathfrak a)\cap
T_{e-1}(L)$ is proper, and by induction there are $m$, an elementary $\sigma'$
of $T_{e-1}(L)$ and $\omega_j\in\sigma'(\mathfrak a')\cap T_j(L)$ ($m<j\le
e-1$) as required for $\mathfrak a'$.  Extend $\sigma'$ to $T_e(L)$ by
$X_e\mapsto X_e$ and put $\sigma=\sigma'\sigma_e$ and
$\omega_e=\sigma'(\sigma_e(f))$.  The extended $\sigma'$ maps $T_{e-1}(L)$
onto itself (it restricts to the original $\sigma'$ there), so
$\sigma(\mathfrak a)\cap T_{e-1}(L)=\sigma'\bigl(\sigma_e(\mathfrak a)\cap
T_{e-1}(L)\bigr)=\sigma'(\mathfrak a')$, which gives
$\omega_j\in\sigma(\mathfrak a)\cap T_j(L)$ for $j<e$ and
$\sigma(\mathfrak a)\cap T_m(L)=\sigma'(\mathfrak a')\cap T_m(L)=0$.  Finally
$\sigma'$ acts on $\sum_\nu g_\nu X_e^\nu$ coefficientwise, preserving Gauss
norms and units, so $\omega_e$ is $X_e$-distinguished.

(a) Through the extension $\sigma_{L'}$ of $\sigma$, $D_{L'}\cong
T_e(L')/\sigma(\mathfrak a)T_e(L')$, and $\nu_{L'}$ becomes the map induced by
$T_m(L')\subseteq T_e(L')$.  Let
$F_{L'}=T_e(L')/(\omega_{m+1},\dots,\omega_e)$.  For $m<j\le e$, since
$\omega_{m+1},\dots,\omega_{j-1}\in T_{j-1}(L')$,
\[
  T_j(L')/(\omega_{m+1},\dots,\omega_j)\cong
  \bigl(T_j(L')/(\omega_j)\bigr)\otimes_{T_{j-1}(L')}
  T_{j-1}(L')/(\omega_{m+1},\dots,\omega_{j-1}),
\]
which by~\eqref{eq:34.1} over $L'$ is free over
$T_{j-1}(L')/(\omega_{m+1},\dots,\omega_{j-1})$ on $1,X_j,\dots,X_j^{s_j-1}$.
By induction on $j$, $F_{L'}$ is a free $T_m(L')$-module on the monomials
$X_{m+1}^{\mu_{m+1}}\cdots X_e^{\mu_e}$ with $0\le\mu_j<s_j$; the same holds
over $L$ with the same monomials, so $F_L\otimes_{T_m(L)}T_m(L')\to F_{L'}$ is an
isomorphism.  Let $\bar{\mathfrak a}$ be the image of $\sigma(\mathfrak a)$ in
$F_L$.  Because $F_{L'}$ is generated over $T_m(L')$ by monomials lying in $F_L$,
the ideal $\bar{\mathfrak a}F_{L'}$ is the $T_m(L')$-submodule generated by
$\bar{\mathfrak a}$.  Right exactness of $\otimes$ gives
\[
  D\otimes_{T_m(L)}T_m(L')\cong(F_L/\bar{\mathfrak a})\otimes_{T_m(L)}T_m(L')
  \cong F_{L'}/\bar{\mathfrak a}F_{L'}\cong D_{L'},
\]
and $D_{L'}$, a quotient of $F_{L'}$, is a finite $T_m(L')$-module.  The
compatibility with $\nu_L$ is clear from the definition.

(b) $\nu_L(h)=0$ means $\sigma^{-1}(h)\in\mathfrak a$, that is
$h\in\sigma(\mathfrak a)\cap T_m(L)=0$.  So $D$ is integral over the subring
$\nu_L(T_m(L))\cong T_m(L)$, and $\dim D=\dim T_m(L)=m$
\cite[Corollary~5.9 and Theorems~5.10--5.11]{AM69}.
This proves Claim~1.

\emph{Claim 2 (flatness).}  For complete fields
$k_w\subseteq L\subseteq L'\subseteq\Cw$ and every $n\ge0$, $T_n(L')$ is a flat
$T_n(L)$-module.

\emph{Proof of Claim 2.}  Write $T_n=T_n(L)$ and $T'_n=T_n(L')$.  We show by
induction on $n$ that $\operatorname{Tor}_1^{T_n}(N,T'_n)=0$ for every finitely
generated $T_n$-module $N$.  Flatness follows: if $M'\to M$ is an injection of
finitely generated modules, $\operatorname{Tor}_1^{T_n}(M/M',T'_n)=0$ makes
$M'\otimes T'_n\to M\otimes T'_n$ injective, which suffices
\cite[Proposition~2.19]{AM69}.
For $n=0$, $L'$ is a vector space over the field $L$.  Let $n\ge1$.  A finitely
generated $N$ has a finite filtration with cyclic quotients $T_n/\mathfrak a$,
and the long exact $\operatorname{Tor}$ sequence reduces us to
$N=T_n/\mathfrak a$.  If $\mathfrak a=0$ there is nothing to prove.  Otherwise
choose $0\ne f\in\mathfrak a$ and an elementary $\sigma$ with $\sigma(f)$
$X_n$-distinguished.  Since $\sigma$ extends to an automorphism of $T'_n$
restricting to $\sigma$ on $T_n$, transport of structure along this pair
identifies $\operatorname{Tor}_1^{T_n}(T_n/\mathfrak a,T'_n)$ with
$\operatorname{Tor}_1^{T_n}(T_n/\sigma(\mathfrak a),T'_n)$ (twisting the module
structures by $\sigma^{-1}$ is an exact autoequivalence of $T_n$-modules that
commutes with $\otimes$; it carries $T_n/\mathfrak a$ to a module isomorphic to
$T_n/\sigma(\mathfrak a)$, and carries $T'_n$ to a module isomorphic to $T'_n$
through $\sigma$ on $T'_n$, which restricts to $\sigma$ on $T_n$).  So we may
assume that $\mathfrak a$ contains an element $\omega$ that is
$X_n$-distinguished of some degree $s$.

Put $S=T_n/(\omega)$ and $S'=T'_n/(\omega)=S\otimes_{T_n}T'_n$.  Since $T'_n$
is a domain, $\omega$ is a nonzerodivisor on it, so
$\operatorname{Tor}_1^{T_n}(S,T'_n)=0$ (resolve $S$ by
$0\to T_n\xrightarrow{\omega}T_n$).  Let $N=T_n/\mathfrak a$, an $S$-module,
and choose an exact sequence $0\to K\to F\to N\to0$ of $S$-modules with $F$ free
over $S$.  Then $\operatorname{Tor}_1^{T_n}(F,T'_n)=0$, and
$M\otimes_{T_n}T'_n=M\otimes_SS'$ for every $S$-module $M$; so the long exact
sequences over $T_n$ and over $S$ give
\[
  \operatorname{Tor}_1^{T_n}(N,T'_n)=\ker\bigl(K\otimes_SS'\to F\otimes_SS'\bigr)
  =\operatorname{Tor}_1^{S}(N,S').
\]
By~\eqref{eq:34.1} over $L$ and over $L'$, $S$ is free over $T_{n-1}$ and
$S'$ is free over $T'_{n-1}$, both on $1,X_n,\dots,X_n^{s-1}$, so
$S\otimes_{T_{n-1}}T'_{n-1}\to S'$ is an isomorphism.  A free $S$-resolution
$P_\bullet\to N$ is a free $T_{n-1}$-resolution, and
$P_\bullet\otimes_SS'=P_\bullet\otimes_{T_{n-1}}T'_{n-1}$; hence
$\operatorname{Tor}_1^S(N,S')=\operatorname{Tor}_1^{T_{n-1}}(N,T'_{n-1})$.
This vanishes by induction, because $N$ is finite over $S$, hence over
$T_{n-1}$.  This proves Claim~2.

\emph{Claim 3 (the dimension at the point).}  Let $L$ be as in the conventions,
$\mathfrak P\subset T_e(L)$ a prime ideal, $B=T_e(L)/\mathfrak P$, and suppose
$h(\xi)=0$ for every $h\in\mathfrak P$.  Let $\bar{\mathfrak m}$ be the kernel
of evaluation at $\xi$ on $B_{\Cw}=T_e(\Cw)/\mathfrak PT_e(\Cw)$.  Then
$\height\bar{\mathfrak m}\ge\dim B$.

\emph{Proof of Claim 3.}  Apply Claim~1 to $\mathfrak a=\mathfrak P$, and
put $m=\dim B$, $T=T_m(L)$, $T_{\Cw}=T_m(\Cw)$ and $\nu=\nu_L$; the map
$\nu_{\Cw}$ is that of Claim~1 with $L'=\Cw$.  Then $B$ is a domain containing $\nu(T)\cong T$ and finite over
it, hence a finitely generated torsion-free $T$-module.  Choose $b_1,\dots,b_\rho$
in $B$ forming a basis of $B\otimes_T\Frac T$.  Clearing the denominators of the
coordinates of finitely many generators gives $0\ne c\in T$ such that
$\beta\mapsto$ (the coordinates of $c\beta$) is an injective $T$-linear map
$B\hookrightarrow T^\rho$.  By Claim~2, $T_{\Cw}$ is flat over $T$, so by
Claim~1(a)
\[
  B_{\Cw}\cong B\otimes_TT_{\Cw}\hookrightarrow T_{\Cw}^\rho ,
\]
and $B_{\Cw}$ is a torsion-free $T_{\Cw}$-module through $\nu_{\Cw}$: no nonzero
element of $\nu_{\Cw}(T_{\Cw})$ is a zero divisor of $B_{\Cw}$.

Every element $a$ of a minimal prime $\mathfrak Q$ of the noetherian ring
$B_{\Cw}$ is a zero divisor.  Indeed, $\mathfrak Q(B_{\Cw})_{\mathfrak Q}$ is
nilpotent, so $za^l=0$ for some $z\notin\mathfrak Q$ and $l\ge1$; with $l$
minimal, $a\cdot za^{l-1}=0$ and $za^{l-1}\ne0$.  Hence
$\nu_{\Cw}^{-1}(\mathfrak Q)=0$ for every minimal prime $\mathfrak Q$.  Choose a
minimal prime $\mathfrak Q\subseteq\bar{\mathfrak m}$, and put
$\Delta=B_{\Cw}/\mathfrak Q$.  This is a domain containing $T_{\Cw}$ through
$\nu_{\Cw}$, and finite over it by Claim~1(a).

Since $T_{\Cw}$ is factorial, hence normal, going down holds for
$T_{\Cw}\subseteq\Delta$ \cite[Theorem~5.16]{AM69}.
The contraction $\mathfrak n$ of $\bar{\mathfrak m}/\mathfrak Q$ to $T_{\Cw}$ is
the kernel of $h\mapsto(\sigma^{-1}h)(\xi)$, that is, of evaluation at the point
$\bar\xi=((\sigma^{-1}X_1)(\xi),\dots,(\sigma^{-1}X_m)(\xi))$, where
$|\bar\xi_l|\le1$ because $\|\sigma^{-1}X_l\|=1$.  Grouping the monomials of
$h\in T_{\Cw}$ according to the first variable that occurs gives
$h-h(0)\in(X_1,\dots,X_m)$, so $(X_1,\dots,X_m)$ is the kernel of evaluation at
$0$; in the same way $T_{\Cw}/(X_1,\dots,X_l)\cong T_{m-l}(\Cw)$, a domain, so
\[
  0\subsetneq(X_1)\subsetneq(X_1,X_2)\subsetneq\cdots\subsetneq(X_1,\dots,X_m)
\]
is a chain of primes.  The automorphism $h\mapsto h(X-\bar\xi)$ of $T_{\Cw}$
(a substitution by elements of norm $\le1$, with inverse $h\mapsto h(X+\bar\xi)$)
carries the kernel of evaluation at $0$ onto the kernel $\mathfrak n$ of
evaluation at $\bar\xi$, and the chain onto a chain of primes ending at
$\mathfrak n$.  So $\height\mathfrak n\ge m$.  Going down lifts this chain to a chain of length $m$
in $\Delta$ ending at $\bar{\mathfrak m}/\mathfrak Q$, and pulling back to
$B_{\Cw}$ gives $\height\bar{\mathfrak m}\ge m$.  This proves Claim~3.

\emph{Claim 4 (the tower).}  Let $\mathfrak p$ be a minimal prime of $A$
contained in the kernel of the point $x\colon A\to\Cw$, and let
$\tilde{\mathfrak p}\subset T_e(L_0)$ be its preimage, a prime ideal with
$h(\xi)=0$ for all $h\in\tilde{\mathfrak p}$.  For $0\le i\le b$ put
\[
  J_i=\tilde{\mathfrak p}\,T_e(L'_i)+(U_1-u_1,\dots,U_i-u_i),\qquad
  A_i=T_e(L'_i)/J_i ,
\]
so $A_0=A/\mathfrak p$.  Then $A_i\ne0$ and $\dim A_i\le\dim A/\mathfrak p-i$.

\emph{Proof of Claim 4.}  Evaluation at $\xi$ is a ring homomorphism
$T_e(L'_i)\to\Cw$ that kills $\tilde{\mathfrak p}$ and every $U_l-u_l$, so it
kills $J_i$ and $A_i\ne0$.  For the bound we use induction on $i$, the case
$i=0$ being trivial.  Let $1\le i\le b$.  The ring $A_{i-1}$ is a nonzero
noetherian $L'_{i-1}$-affinoid algebra.  Let
$\mathfrak q_1,\dots,\mathfrak q_k\subset T_e(L'_{i-1})$ be the minimal primes
over $J_{i-1}$, and put
\[
  D_j=T_e(L'_{i-1})/\mathfrak q_j,\qquad m_j=\dim D_j\le\dim A_{i-1},\qquad
  D_{j,L'_i}=T_e(L'_i)/\mathfrak q_jT_e(L'_i).
\]
We normalize \emph{before} adjoining $u_i$.  Claim~1 over $L=L'_{i-1}$, with
$\mathfrak a=\mathfrak q_j$, gives a finite injective
$\nu\colon T_{m_j}(L'_{i-1})\to D_j$ whose extension
$\nu_{L'_i}\colon T_{m_j}(L'_i)\to D_{j,L'_i}$ is finite and compatible with
$\nu$.  The image of $U_i$ in $D_j$ is integral over $\nu(T_{m_j}(L'_{i-1}))$:
there is a monic
\[
  P(Y)=Y^N+c_1Y^{N-1}+\cdots+c_N,\qquad c_l\in T_{m_j}(L'_{i-1}),
\]
with $\sum_l\nu(c_l)U_i^{N-l}=0$ in $D_j$, where $c_0=1$.  Map this relation to
$D_{j,L'_i}$ and reduce modulo $U_i-u_i$.  The element
\[
  P(u_i)=u_i^N+c_1u_i^{N-1}+\cdots+c_N\in T_{m_j}(L'_i)
\]
then satisfies $\nu_{L'_i}(P(u_i))=0$ in $D_{j,L'_i}/(U_i-u_i)$.  The constant
term of $P(u_i)$, its coefficient of $X^0$, is
$u_i^N+c_1(0)u_i^{N-1}+\cdots+c_N(0)$, where $c_l(0)\in L'_{i-1}$ is the
constant term of $c_l$.  This is a monic polynomial over $L'_{i-1}$ evaluated at
$u_i$, hence nonzero, since $u_i$ is transcendental over $L'_{i-1}$.  So
$P(u_i)\ne0$.

The ring $D_{j,L'_i}/(U_i-u_i)$ is a finite module over $T_{m_j}(L'_i)$
annihilated by $P(u_i)$.  It is therefore zero or integral over a quotient of
$T_{m_j}(L'_i)/(P(u_i))$, and by incomparability \cite[Corollary~5.9]{AM69} its
dimension is at most $\dim T_{m_j}(L'_i)/(P(u_i))$.  The latter is at most
$m_j-1$: every chain of primes containing $P(u_i)\ne0$ in the domain
$T_{m_j}(L'_i)$ of dimension $m_j$ extends downward by the prime $0$.  (If
$m_j=0$, then $P(u_i)$ is a nonzero constant and the ring is zero.)

Now $(\mathfrak q_1\cdots\mathfrak q_k)^M\subseteq J_{i-1}$ for some $M$,
because the nilradical of the noetherian ring $A_{i-1}$ is nilpotent.  So every
prime $\mathfrak Q$ of $T_e(L'_i)$ containing $J_i\supseteq J_{i-1}T_e(L'_i)$
contains the product of the ideals $\mathfrak q_jT_e(L'_i)$, hence one of them.
A chain of primes of $A_i$ is therefore a chain of primes containing
$\mathfrak q_jT_e(L'_i)+(U_i-u_i)$ for some $j$, that is, a chain in
$D_{j,L'_i}/(U_i-u_i)$, and its length is at most $m_j-1\le\dim A_{i-1}-1$.
Hence $\dim A_i\le\dim A_{i-1}-1\le\dim A/\mathfrak p-i$.  This proves Claim~4.

\emph{Conclusion.}  By Claim~4 with $i=b$, $0\le\dim A_b\le\dim A/\mathfrak p-b$,
so $\dim A/\mathfrak p\ge b$.  By Claim~3 for $L=L_0$ and
$\mathfrak P=\tilde{\mathfrak p}$, the kernel $\bar{\mathfrak m}$ of evaluation
at $\xi$ on $T_e(\Cw)/\tilde{\mathfrak p}T_e(\Cw)=A_{\Cw}/\mathfrak pA_{\Cw}$
has height at least $\dim A/\mathfrak p$.  A chain of primes descending from
$\bar{\mathfrak m}$ lifts to one descending from $\mathfrak m_x$, so
\[
  \dim_x\mathcal X=\height\mathfrak m_x\ge\height\bar{\mathfrak m}
  \ge\dim A/\mathfrak p\ge b.\qedhere
\]
\end{proof}

\begin{theorem}\label{thm:34.3}
If $K$ contains a completion-independent tower of length $b$, then
$\delta_g\le d-b$ for every packet $g$ over $K$.
\end{theorem}

\begin{proof}
Choose a model $(S,x)$ as in the proof of
Theorem~\ref{thm:33.6}, with its polynomials $\tilde p_\nu$,
and with the $u_i$ among the coordinates of $x$ (in the proof of
Lemma~\ref{lem:33.1} the new point is $(x,\Sigma)$, so putting the $u_i$ into
$\Sigma$ makes them coordinates, and shrinking $S$ to an affine open subset
keeps them), and let $q_1,\dots,q_l\in\kbar[s_1,\dots,s_e]$
generate the ideal of $S\subseteq\mathbb A^e$.  By the proof of
Theorem~\ref{thm:33.6}, the incidence $\cI$ is isomorphic near
$x$ to $\{s\in S:\tilde p_\nu(s,y(s))=0\ \forall\nu\}$.  The point $x$ is
generic over $\kbar$ on $S$, so Lemma~\ref{lem:32.1}(b) applies to
$g$, with a seed in $\kbar(t)^{r_{V_g}}$ (Section~\ref{sec:29}).  The
coefficients of the $\tilde p_\nu$ are quotients of polynomials over $\kbar$
whose denominators do not vanish at the generic point $x$.  Take an affinoid
polydisc $N_0=\{s\in\Cw^e:\|s-z\|\le|\lambda|\}$ containing $x$, with
$z\in\kbar^e$ and $\lambda\in\kbar^\times$, so small that
Lemma~\ref{lem:32.1}(b) applies to it and that these denominators
vanish nowhere on $N_0$.  Let $L_0$ be a finite extension of $k_w$ containing
$z$, $\lambda$, the constants $c$ of Section~\ref{sec:32.1} for $S$ and
the matrix of $g$, the coefficients of the seed, and the coefficients of the
$\tilde p_\nu$.  By Lemma~\ref{lem:32.1}(b) with $L=L_0$, and because a
rational function over $L_0$ whose denominator vanishes nowhere on
$S(\Cw)\cap N_0$ is an element of the $L_0$-affinoid algebra of $S\cap N_0$ (proof
of Lemma~\ref{lem:32.1}(b)), each $s\mapsto\tilde p_\nu(s,y(s))$ on
$S(\Cw)\cap N_0$ is given by an element of the reduction of that algebra, a
quotient of $T_e(L_0)$; let $F_\nu\in T_e(L_0)$ lift it.  Then
\[
  \mathcal X=\{s\in N_0:\ q_j(s)=0\ (j\le l),\ F_\nu(s)=0\ \forall\nu\}
  =\{s\in S(\Cw)\cap N_0:\ \tilde p_\nu(s,y(s))=0\ \forall\nu\}
\]
is the zero set of finitely many analytic functions over $L_0$ on an affinoid
polydisc over $L_0$, and $\dim_x\mathcal X=p_g$.  Lemma~\ref{lem:34.2}
gives $p_g\ge b$, and Proposition~\ref{prop:33.2} gives
$\delta_g=d-p_g\le d-b$.
\end{proof}

\needspace{5\baselineskip}
\begin{corollary}\label{cor:34.4}
\leavevmode
\begin{enumerate}[label=(\alph*)]
\item If $K$ is the algebraic closure in $\Cw$ of $\kbar(u_1,\dots,u_d)$ for a
completion-independent tower, then $\per_w$ is injective on $\widehat{\cP}_K$.  In
particular this holds for the algebraic closure of $\kbar(u)$ whenever $u$ is
transcendental over $k_w$.
\item If $K$ is the algebraic closure of $\kbar(u_1,u_2,\dots)$ for an
infinite completion-independent tower, then $\per_w$ is injective on
$\widehat{\cP}_K$.
\end{enumerate}
\end{corollary}

\begin{proof}
(a) By Theorem~\ref{thm:34.3}, $P_g=0$ for every packet.  (b) Let
$K_N$ be the algebraic closure of $\kbar(u_1,\dots,u_N)$.  For a packet $g$
defined over $K_N$ and $N'\ge N$, Proposition~\ref{prop:30.2}(2) and~(6)
show that, for every degree $d'$, the saturated lattice of functional linear
relations of $z_{d'}(g)$
over $K_{N'}$ has a basis over $K_N[t]$, so the relations of $R_K(g)$ are
spanned by those of $R_{K_{N'}}(g)$ and $R_{K_{N'}}(g)\to R_K(g)$ is
injective.  An element of $R_K(g)$ with value zero has its finitely many
coefficients in some $K_{N'}$, so it lies in the image of $R_{K_{N'}}(g)$, and
vanishes there by (a).
\end{proof}

\begin{lemma}\label{lem:34.5}
Write $k_w=\mathbb F_Q((\varpi))$ with a uniformizer $\varpi$.  Let
$\ell_1,\ell_2,\dots$ be distinct primes, choose
$c_{i,n}\in\mathbb F_{Q^{\ell_i^n}}$ of degree exactly $\ell_i^n$ over
$\mathbb F_Q$, and put $u_i=\sum_{n\ge1}c_{i,n}\varpi^n$.  Then $u_1,u_2,\dots$ is
an infinite completion-independent tower.
\end{lemma}

\begin{proof}
Let $E_{i-1}$ be the union of the finite fields $\mathbb F_{Q^m}$ with every
prime factor of $m$ among $\ell_1,\dots,\ell_{i-1}$.  The field
$E_{i-1}((\varpi))$ of Laurent series is complete, hence closed in $\Cw$, and
contains $k_w$ and $u_1,\dots,u_{i-1}$; so $L_{i-1}\subseteq
E_{i-1}((\varpi))$.  Each $\sigma\in\operatorname{Gal}(\Fbar/E_{i-1})$ acts on
$\Fbar((\varpi))$ coefficientwise by a field automorphism fixing
$E_{i-1}((\varpi))$.  Since $E_{i-1}\cap\mathbb F_{Q^{\ell_i^n}}=\mathbb F_Q$,
the orbit of $c_{i,n}$ under this group has $\ell_i^n$ elements, so the orbit
of $u_i$ is infinite.  An element algebraic over $E_{i-1}((\varpi))$ has
finitely many images under automorphisms fixing that field, so $u_i$ is
transcendental over it, hence over $L_{i-1}$.
\end{proof}

So Corollary~\ref{cor:34.4}(b) applies to coefficient fields of infinite
transcendence degree.

\begin{theorem}\label{thm:34.6}
Let $Y_1,\dots,Y_h\in\widehat{\cP}_{\kbar}(\sC(\kbar),w)$ be formal periods whose values
$y_i=\per_w(Y_i)$ are algebraically independent over $\kbar$, let
$u_1,\dots,u_b$ be a completion-independent tower, and let $K$ be the
algebraic closure of $\kbar(y_1,\dots,y_h,u_1,\dots,u_b)$ in $\Cw$.  Then $K$
has transcendence degree $h+b$ over $\kbar$, and
\[
  \ker(\per_w|_{\widehat{\cP}_K})=\widehat{\cP}_K\cap\sqrt{(Y_1-y_1,\dots,Y_h-y_h)\,
  \widehat{\cP}_K[\mathcal M^{-1}]},\qquad \mathcal M=\{s:\per_w(s)\ne0\}.
\]
The same formula holds if $u_1,u_2,\dots$ is an infinite
completion-independent tower and $K$ is the algebraic closure of
$\kbar(y_1,\dots,y_h,u_1,u_2,\dots)$.
\end{theorem}

\begin{proof}
The $Y_i$ lie in $R(g)$ for a packet $g$ over $\kbar$, and $\widehat{\cP}_{\kbar}\to\widehat{\cP}_K$
is injective by the argument of Corollary~\ref{cor:34.4}(b).  Choosing seeds
in $\kbar(t)$, Lemma~\ref{lem:29.5} puts every $y_i$ in a finite
extension $L_0$ of $k_w$, so the $u_j$ form a completion-independent tower over
every finite extension of $L_0$; hence they are algebraically independent
over $\kbar(y)$, and $d=h+b$.  Theorem~\ref{thm:34.3} gives
$\delta_{g'}\le h$ for every packet $g'$, so the maximum of the $\delta$'s is at
most $h$.  Take the model $S=\mathbb A^{h+b}$ with $x=(y,u)$, the packet $g$
(whose matrix does not depend on $s$, so $y(s)$ is constant), the polynomials
$f_i=F_i(Y)-s_i$ where $Y_i$ is the image of $F_i\in\kbar[Z]$, and
$b_l=s_{h+l}$.  The only solution of~\eqref{eq:33.1} is $x$, so this is
a presentation of length $h$; it has maximal length by
Theorem~\ref{thm:33.6}, and Theorem~\ref{thm:33.7}
applies with $\hat f_i=Y_i-y_i$.

For an infinite tower let $K_N$ be the algebraic closure of
$\kbar(y_1,\dots,y_h,u_1,\dots,u_N)$.  Generators and rules (P1)--(P3) over
$K_N$ are generators and rules over $K$, so sending each symbol to itself
defines a $K_N$-algebra homomorphism $j_N\colon\widehat{\cP}_{K_N}\to\widehat{\cP}_K$ with
$\per_w\circ j_N=\per_w$ and $j_N(Y_i)=Y_i$.  Let $R\in\widehat{\cP}_K$ have
$\per_w(R)=0$.  By Theorem~\ref{thm:30.3}, $R=\iota_{g'}(F)$ for a packet
$g'$ over $K$ and some $F\in K[Z]$; for $N$ large the matrices of $g'$ and the
coefficients of $F$ lie in $K_N$, and then $R=j_N(R_N)$ with
$R_N=\iota_{g'}(F)\in\widehat{\cP}_{K_N}$ and $\per_w(R_N)=0$.  The finite case and
Theorem~\ref{thm:33.7} give $m\ge1$, $s\in\widehat{\cP}_{K_N}$ with
$\per_w(s)\ne0$ and $A_i\in\widehat{\cP}_{K_N}$ with $sR_N^m=\sum_iA_i(Y_i-y_i)$;
applying $j_N$ gives the same relation in $\widehat{\cP}_K$, with
$\per_w(j_N(s))=\per_w(s)\neq0$, so $R$ lies in the right-hand side.  The
reverse inclusion holds because $\per_w$ extends to $\widehat{\cP}_K[\mathcal M^{-1}]$,
$\per_w(Y_i-y_i)=0$ and $\per_w$ is nonzero on $\mathcal M$.
\end{proof}

\begin{example}\label{ex:34.7}
For $K$ the algebraic closure of $\kbar(\Omega_C(\theta))$ at $w=\infty$,
Theorem~\ref{thm:34.6} with $h=1$, $b=0$ and $Y_1=Z$ (the formal
Carlitz period, Proposition~\ref{prop:31.6}) shows that the single
assignment $Z=\Omega_C(\theta)$ accounts for every relation among the periods of
all regular Frobenius modules over $K$, up to radical and localization.
\end{example}

\section{Algorithms}
\label{sec:35}

\emph{Input conventions.}  Elements of $\kbar$ are given by their minimal
polynomials over $k$ together with data singling out a root; we assume exact
arithmetic in finite extensions of $k$, factorization of polynomials over
them, computation of valuations at places of $k$ and their extensions,
and, at the place $w$, approximation of algebraic numbers in $\Cw$ to any
prescribed precision for a fixed embedding $\kbar\subset\Cw$.  A Betti vector is
given by a regular module $B$ over $\kbar$ and a vector $r\in\kbar(t)^n$ with
$\|B\tau r-r\|<M_B^{-1/(q-1)}$.  With $\rho=M_B^{-1/(q-1)}$ and
$\epsilon=\|B\tau r-r\|$, the differences
$(B\tau)^{N+1}r-(B\tau)^Nr=(B\tau)^N(B\tau r-r)$ have Gauss norm at most
$\rho(\epsilon/\rho)^{q^N}$, by the estimate in the proof of
Proposition~\ref{prop:29.2}(a); so the iterates $(B\tau)^Nr$ are Cauchy in
$\cG$, and their limit $\gamma$ is a Betti vector with
$\|\gamma-r\|\le\epsilon$ and $\|\gamma-(B\tau)^Nr\|\le\rho(\epsilon/\rho)^{q^N}$.
It is the only Betti vector at Gauss distance less than $\rho$ from $r$, by
Lemma~\ref{lem:27.2}.  No oracle for the vanishing
of a numerical period expression is used.

\begin{lemma}[zero test]\label{lem:35.1}
Let $v=D\tau v$ be a Betti vector of a known $D$, and let $\tilde v$ be an
approximation with $\|v-\tilde v\|<\|D\|^{-1/(q-1)}$.  Then $v=0$ if and only
if $\|\tilde v\|<\|D\|^{-1/(q-1)}$.
\end{lemma}

\begin{proof}
If $v\ne0$ then $\|v\|\ge\|D\|^{-1/(q-1)}>\|v-\tilde v\|$ by
Lemma~\ref{lem:27.2}, so $\|\tilde v\|=\|v\|$.
\end{proof}

\subsection{Rational solutions}

\begin{theorem}\label{thm:35.2}
There is an algorithm which, given $C\in\GL_n(\kbar(t))$, computes an
$F$-basis of $\mathrm{Sol}(C)=\{x\in\kbar(t)^n:x=C\,\tau x\}$.
\end{theorem}

The difficulty is that $\mathrm{Sol}(C)$ contains polynomials of unbounded
degree, already for $x=\tau x$; the algorithm bounds the coefficients of a
solution of least degree only.

\begin{proof}
\emph{Step A: non-constant poles.}  For $\beta\in\kbar\setminus\Fbar$ and
$j\in\mathbb Z$ put $\beta_j=\beta^{q^j}$, and for $0\ne x\in\mathrm{Sol}(C)$
let $m_j$ be the least order at $\beta_j$ of the nonzero coordinates of $x$.
Since $\tau$ maps $t-\beta_{j-1}$ to $t-\beta_j$, the equations $x=C\tau x$ and
$\tau x=C^{-1}x$ give
\[
  m_j\ge m_{j-1}+\ord_{\beta_j}C,\qquad m_{j-1}\ge m_j+\ord_{\beta_j}C^{-1},
\]
where $\ord$ of a matrix is the least order of its entries; so $m_j=m_{j-1}$
unless $\beta_j$ is a zero or pole of an entry of $C$ or $C^{-1}$.  There are
finitely many such singular points; membership of two of them in one orbit
is decidable, since heights satisfy $h(\beta^{q^j})=q^jh(\beta)$ and $h(\beta)>0$
for $\beta\notin\Fbar$.  On each orbit with singular indices
$j_-\le\dots\le j_+$ we have $m_j=0$ for $j<j_-$ (a rational vector has finitely
many zeros and poles), hence $m_j\ge-e_j$ with
$e_j=-\sum_{j_-\le i\le j}\min(0,\ord_{\beta_i}C)$.  Let $\Delta\in\kbar[t]$ be
the product of $(t-\beta_j)^{e_j}$ over the singular orbits and
$j_-\le j\le j_+$.  For $x\in\mathrm{Sol}(C)$, $\Delta x$ has poles only at
points of $\Fbar$, and multiplying by a suitable $\mu\in\Fq[t]$, which
satisfies $\tau\mu=\mu$, makes it polynomial.  So $\mathrm{Sol}(C)\neq0$ if and
only if
\begin{equation}\label{eq:35.1}
  w=C_1\,\tau w,\qquad C_1=\frac{\Delta}{\tau\Delta}\,C,
\end{equation}
has a nonzero polynomial solution, and then $x=w/\Delta\in\mathrm{Sol}(C)$.

\emph{Step B: a solution of least degree.}  Suppose a nonzero polynomial
solution exists, let $m$ be the least degree, and let $V_m$ be the
$\Fq$-space of polynomial solutions of degree at most $m$.  Elements of $V_m$
that are linearly independent over $\Fq$ are independent over $F$: from a
relation $\sum f_jw_j=0$ with $f_j\in\Fq[t]$, not all divisible by $t$, the
vector $\sum f_j(0)w_j$ is a nonzero element of $V_m$ divisible by $t$, and
dividing by $t$ (which commutes with $\tau$) gives a solution of smaller
degree.  So $\dim_{\Fq}V_m\le n$ by Lemma~\ref{lem:27.3}.  Let $L$ be a
finite extension of $k$ containing the coefficients of $C_1$ and let $w\in
V_m\setminus0$.  Every $\sigma\in\operatorname{Aut}(\kbar/L)$ maps $w$ into
$V_m$, so the field $L(w)$ generated by the coefficients of $w$ has at most
$q^n$ embeddings over $L$.  Writing $C_1=N_1/d_1$ with $d_1\in L[t]$, the
coefficients of $w$ are $L$-linear combinations of those of $\tau w$, so
$L(w)=L\cdot L(w)^q$, and $L(w)/L$ is separable.  Hence
$[L(w):k]\le N:=q^n[L:k]$.

\emph{Step C: a finite candidate set.}  For each place $v$ of $k$ let
$c_v\ge0$ be such that $v'_{\mathrm G}(C_1^{-1})\ge-c_v$ for every extension
$v'$ of $v$ to $\kbar$, where $v'_{\mathrm G}$ is the Gauss valuation in $t$;
writing the entries over monic denominators, $c_v$ can be computed from the
Newton polygons of the numerator coefficients, and $c_v=0$ for almost all
$v$.  If $\nu$ is the least $v'$-valuation of a coefficient of $w$, then
$\tau w=C_1^{-1}w$ gives $q\nu\ge\nu-c_v$, so every conjugate of every
coefficient of $w$ has valuation at least $-c_v/(q-1)$ at every place.  The
minimal polynomial over $k$ of a coefficient has degree at most $N$ and
coefficients in the finite, computable set
$\{\beta\in k:\ord_v\beta\ge-Nc_v\ \text{for all }v\}$.  Let $\mathcal U$ be the
finite set of roots of all monic polynomials of degree at most $N$ with
coefficients in this set, and $e_1,\dots,e_R$ an $\Fq$-basis of its span.  A
solution of least degree has the form $w=\sum_je_jf_j$ with
$f_j\in\Fq[t]^n$, and~\eqref{eq:35.1} becomes
$\sum_je_jd_1f_j=\sum_je_j^qN_1f_j$; expanding in an $\Fq$-basis of the span
of the products occurring gives a homogeneous linear system over $\Fq[t]$ for
the $f_j$, solvable by polynomial linear algebra.  A nonzero solution gives
$w\neq0$; if there is none, $\mathrm{Sol}(C)=0$.

\emph{Step D: induction on $n$.}  Given $0\ne x_0\in\mathrm{Sol}(C)$, take
$P\in\GL_n(\kbar(t))$ with first column $x_0$.  Then
$P^{-1}C\tau(P)=\left(\begin{smallmatrix}1&b\\0&C'\end{smallmatrix}\right)$,
and $x=P(x_1,z)$ lies in $\mathrm{Sol}(C)$ if and only if $z\in\mathrm{Sol}(C')$
and $x_1-\tau x_1=b\,\tau z$.  Compute an $F$-basis $z_1,\dots,z_e$ of
$\mathrm{Sol}(C')$ inductively and put $h_j=b\,\tau z_j$; for $z=\sum f_jz_j$
with $f_j\in F$ we need $x_1-\tau x_1=\sum f_jh_j$.  For a nonperiodic orbit
with representative $\beta$ and $h\in\kbar(t)$ let
$\partial_\beta(h)=\sum_{i\in\mathbb Z}\tau^{-i}\pp_{\beta_i}(h)$, a principal part
at $\beta$ (a finite sum), where $\pp_\gamma$ is the principal part at
$\gamma$.  Then $h=x_1-\tau x_1$ has a solution $x_1\in\kbar(t)$ if and only if
$\partial_\beta(h)=0$ for every nonperiodic orbit.  Necessity is telescoping,
since $\pp_\gamma(\tau x)=\tau\pp_{\gamma^{1/q}}(x)$.  For sufficiency, give $x_1$ the
principal parts $\sum_{j\le i}\tau^{i-j}\pp_{\beta_j}(h)$ at $\beta_i$, which vanish
for $i$ large because they equal $\tau^i\partial_\beta(h)$ there; at a periodic
orbit of length $e'$ the coefficient equations reduce to $c-c^{q^{e'}}=d$, and
for the polynomial part to $c-c^q=d$, all solvable in $\kbar$.  Elements of $F$
are regular at nonconstant points and $\partial_\beta(fh)$ is the principal
part of $f\,\partial_\beta(h)$, so the conditions
$\sum_jf_j\partial_\beta(h_j)=0$ are $F$-linear in $(f_j)$ with values in a
finite-dimensional $F$-space of principal parts of bounded order with
coefficients in a finite extension $L'$ of $\Fq(\beta)$.  (It is
finite-dimensional because multiplication by $f\in F$ acts on the successive
quotients of the filtration by pole order through $f(\beta)$, so that $F$ acts
on each of these quotients, a copy of $L'$, through the field
$\Fq(\beta)\cong F$, over which $L'$ is finite.)  Solving them and lifting
by the construction above, together with $x_0$, gives an $F$-basis of
$\mathrm{Sol}(C)$, because the solutions of $x_1=\tau x_1$ in $\kbar(t)$ are $F$.
\end{proof}

\subsection{The least rational support}

\begin{theorem}\label{thm:35.3}
There is an algorithm which, given a Betti vector $g$ of a regular module $B$
over $\kbar$ of rank $n$, computes its least rational support $U_g$.
\end{theorem}

\begin{proof}
Test $g=0$ by Lemma~\ref{lem:35.1}.  For $m=1,\dots,n$ let
$d_m\in\kbar[t]\setminus0$ clear the denominators of $\bigwedge^mB$ and
$A_m=d_m\bigwedge^mB$.  If $W$ is an $m$-dimensional subspace with
$B\tau(W)=W$ and $w$ is a Plücker vector of $W$ with coprime polynomial
coordinates, then $A_m\tau w=c\,w$ with $c\in\kbar[t]$: $\bigwedge^mB\tau w$ is a
Plücker vector of $B\tau(W)=W$; $c$ is a polynomial because $w$ is primitive;
$c$ divides $\det A_m$ because $\operatorname{adj}(A_m)c\,w=\det(A_m)\tau w$ and
$\tau w$ is primitive; and replacing $w$ by $\lambda w$ replaces $c$ by
$\lambda^{q-1}c$, so $c$ may be taken monic.  For each $m$ and each monic
divisor $c$ of $\det A_m$, compute by Theorem~\ref{thm:35.2} an
$F$-basis $w_1,\dots,w_s$ of $\mathrm{Sol}(c^{-1}A_m)$, and decide whether its
span contains $w\ne0$ with $g\wedge w=0$.  The vectors $g\wedge w_j$ are Betti
vectors of the single system $c^{-1}d_m\bigwedge^{m+1}B$, so their ranks over
$F$ and over $\cG$ agree (Lemma~\ref{lem:27.3}); the rank is the
largest $k$ for which some $k$-fold exterior product of them, a Betti vector of
a known system, is nonzero, which Lemma~\ref{lem:35.1} decides.  If the
rank is less than $s$, enumerating $f\in\Fq[t]^s$ and testing
$g\wedge\sum f_jw_j=0$ in the same way finds a nonzero $w=\sum f_jw_j$ with
$g\wedge w=0$.

For $w\ne0$ the space $W(w)=\{x\in E^n:x\wedge w=0\}$ has dimension at most
$m$ (a basis of $W(w)$ extended to a basis of $E^n$ divides every wedge
monomial occurring in $w$), and $g\wedge w=0$ means $g\in W(w)\otimes\cG$, so
$U_g\subseteq W(w)$ and $\dim U_g\le m$.  Conversely, at $m=\dim U_g$ the
normalized primitive Plücker vector of $U_g$, which is $B\tau$-stable by
Lemma~\ref{lem:27.7}, is found.  So the first $m$ at which the test
succeeds is $\dim U_g$, and then $U_g=W(w)$.
\end{proof}

\subsection{Relations of bounded degree}

\begin{theorem}\label{thm:35.4}
There is an algorithm which, given a packet $g$ of Betti vectors of regular
modules over $\kbar$ and an integer $d\ge0$, computes a $\kbar$-basis of
\[
  \{P\in\kbar[Z_1,\dots,Z_n]:\deg P\le d,\ P(\per_w(g))=0\}
\]
together with, for each basis element, matrices $H$ and $D$ with
$HB_W=D\,\tau(H)$ and $H\,z_d(g)=0$, where $W=\bigoplus_{j\le d}V_g^{\otimes j}$.
\end{theorem}

\begin{proof}
Apply Theorem~\ref{thm:35.3} to $z=z_d(g)$, a Betti vector of $W$, with an
approximation obtained from those of $g$, and compute $P\in\GL_N(\kbar[t])$
whose first columns are a basis of $U_z\cap\kbar[t]^N$; let $H$ be the last rows
of $P^{-1}$ and $D=B_Q$ as in Lemma~\ref{lem:27.6}.  The rows of $H$ span
the annihilator of $U_z$ over $E$, and since $P^{-1}(\theta)$ is invertible
they span the saturated lattice $\{\ell\in\cO_0^{1\times N}:\ell z=0\}$.  By
Proposition~\ref{prop:30.2}(6) the rows of $H(\theta)$ span the linear
relations among the images of the entries of $z_d(Z)$ in $R(g)$, and by
Theorem~\ref{thm:32.3} these are all the linear relations among the
entries of $z_d(\per_w(g))$.  Every $P$ of degree at most $d$ is
$\rho\,z_d(Z)$ for some $\rho\in\kbar^{1\times N}$, and $P(\per_w(g))=0$ exactly
when $\rho$ is in the row space of $H(\theta)$; a basis of the image of this
row space is the output.  The identity $Hz=0$ is certified by
Lemma~\ref{lem:35.1}.
\end{proof}

The algorithm computes all relations up to each prescribed degree; it gives
no bound on the degrees of generators of the whole ideal of relations, and no
complexity bound is claimed.

\part{A functional inequality}
\section{A functional Carlitz--Schanuel inequality}
\label{sec:36}

\begin{theorem}[a functional Carlitz--Schanuel inequality]
\label{thm:36.1}
Let $B$ be an algebraically closed field containing $k$, let $R$ be a
complete equicharacteristic local domain with residue field $B$, containing
$B$ as a coefficient field and a quotient of a formal power series ring in
finitely many variables, and let $L=\Frac R$.  Let $x_1,\dots,x_n$ in the
maximal ideal of $R$ be linearly independent over $k$, and let
$y_i=\eC(x_i)$ formally.  If $K/B$ is generated by the $x_i$, the $y_i$ and
any further finite list of formal functions, then
$\trdeg_BK\ge n+\rho_L(K)$, where $\rho_L$ is the Frobenius rank of
Definition~\ref{def:36.2}.
\end{theorem}

For $n\ge1$ and $R=B[[s]]$, the field $K=B(x_1,\dots,x_n,\eC(x_1),\dots,
\eC(x_n))$ contains a nonconstant element of $B((s))$, for instance
$x_1$, which is nonzero and lies in $sB[[s]]$; so $\rho_L(K)\ge1$
(Section~\ref{sec:36}), and Theorem~\ref{thm:36.1} gives
$\trdeg_BK\ge n+1$, the analogue of Ax's theorem \cite{Ax71} for the
Carlitz exponential.

\begin{definition}\label{def:36.2}
In the setting of Theorem~\ref{thm:36.1}, for a finitely generated subfield
$K/B$ of $L$ put
$\rho_L(K)=\limsup_{j\to\infty}\frac1j\log_p[L^{p^j}K:L^{p^j}]$.
\end{definition}

If $K$ contains the images of a set of coordinates generating $R$ as a
complete local $B$-algebra, then $\rho_L(K)=\dim R$; a nonconstant $p$-th
power is not assigned rank zero.  Indeed, if $f\in K$ is nonconstant,
Appendix~\ref{sec:G.1}(a) gives a largest $c$ with $f\in L^{p^c}$; write
$f=g^{p^c}$.  Then $g\notin L^p$, so $X^{p^i}-g^{p^i}$ is irreducible over
$L^{p^i}$ for every $i$, and applying $z\mapsto z^{p^c}$ gives
$[L^{p^j}(f):L^{p^j}]=p^{j-c}$ for $j\ge c$; hence $\rho_L(K)\ge1$.

The first statement follows from field degrees.  The $p^j$-th power map is an
isomorphism of $L$ onto $L^{p^j}$, and $B$ is perfect.  Put
$r=\dim R$.  By Cohen's structure theorem, $R$ is finite over a power
series subring $P=B[[y_1,\dots,y_r]]$ \cite[Tag~032D]{Stacks}, taking
$B$ as the coefficient field in the proof there.
The ring $P$ is free over $P^p=B[[y_1^p,\dots,y_r^p]]$ on the monomials
$y^\alpha$ with $0\le\alpha_\nu<p$.  These monomials therefore form a basis
of $L_P=\Frac P$ over $L_P^p$: they span, since $1/b=b^{p-1}/b^p$, and they
stay independent, by clearing denominators.  So $[L_P:L_P^p]=p^r$.  As
$[L:L_P]$ is finite and $[L^p:L_P^p]=[L:L_P]$, computing $[L:L_P^p]$
through $L_P$ and through $L^p$ gives $[L:L^p]=p^r$.  Hence
$[L:L^{p^j}]=p^{rj}$, and $\rho_L(K)\le r$ for every $K$.  Conversely,
write $R=B[[X_1,\dots,X_N]]/\mathfrak a$, with $X_\nu$ mapping to the given
coordinates $x_\nu$.  The ring $B[[X]]$ is spanned over
$B[[X]]^{p^j}=B[[X_1^{p^j},\dots,X_N^{p^j}]]$ by the monomials $X^\alpha$
with $0\le\alpha_\nu<p^j$, so $R=\sum_\alpha R^{p^j}x^\alpha$, and, since
$1/b=b^{p^j-1}/b^{p^j}$, $L=L^{p^j}(x_1,\dots,x_N)$.  If the $x_\nu$ lie
in $K$, then $L^{p^j}K=L$ for every $j$, and $\rho_L(K)=r$.

Write $q=p^e$, let $\tau$ act by $\tau u=u^p\tau$, and let
$\cD=B((\tau))$ and $\mathcal R=B[[\tau]]$, acting on formal functions by
additive series.  The Carlitz exponential is the element
$\mathbf E=\sum_{i\ge0}D_i^{-1}\tau^{ei}$ of $\mathcal R$.

\begin{theorem}[skew rank]
\label{thm:36.3}
Let $X$ and $Y$ be $n\times h$ matrices of finite additive $p$-polynomials
over $B$, and put $M=Y-\mathbf EX$.  Suppose there is a solution $w$ of
$Mw=0$ on a left $\cD$-vector space such that the entries of $Xw$ have no
nonzero $k$-linear relation.  Then $M$ has full row rank over $\cD$.
\end{theorem}

The proof is given in Appendix~\ref{sec:F}.

The proof of Theorem~\ref{thm:36.1} is given in Appendix~\ref{sec:G}.

Kowalski \cite[Theorem~1.1 and \S\S6.1--6.2]{Kow12} obtains the bound
$n+1$ for an additive series over $\mathbb F_p$ of algebraic degree greater
than $n$ over $\mathbb F_p(\mathrm{Fr})$, with inputs in
$s\mathbb F_p[[s]]$ linearly independent over $\mathbb F_p[\mathrm{Fr}]$.
He discusses an eigenvalue condition over the skew polynomial ring in
Frobenius and the role of the transcendental parameter $\theta$ in the
Carlitz coefficients.
Kowalski proved positive-characteristic Ax--Schanuel results for
formal maps \cite{Kow19}. His survey discusses proved additive cases
and describes joint work with Gogolok on Hasse--Schmidt differential
versions \cite[\S\S3 and~4B]{Kow24}.
For an irreducible formal germ $\mathcal W$ at the origin of
affine space, over an algebraically closed field containing $k$, with
coordinates $(X,Y,Z)$, where $X$ and $Y$ have length $n$ and $Z$ is a further
finite list, on which $Y=\eC(X)$ and no
nonzero $k$-linear combination of $X_1,\dots,X_n$ vanishes, the Zariski
closure of $\mathcal W$ has dimension at least $n+\dim\mathcal W$
\cite[Theorem~B]{Bak26e}.
Todorov's preprint \cite{Tod26c}, posted on December~22, 2026, states the
inequality of Theorem~\ref{thm:S} for inputs that generate~$R$ and
$K=B(x_1,\dots,x_n,\eC(x_1),\dots,\eC(x_n))$, together with a version for
several ranks and hyperderivatives.
Binyamini, Novikov and Saettone proved an Ax--Lindemann theorem for a
product of two Drinfeld modules of equal rank \cite{BNS26b}.
Di Vizio and Pellarin proved a differential
transcendence statement of Ax--Lindemann--Weierstrass type involving the
Carlitz module \cite{DVP25}.

\appendix
\pdfbookmark[0]{Appendices}{bm:appendices}

\section{Proofs for \texorpdfstring{Section~\ref{sec:3}}{the method}}
\label{sec:A}

\subsection{Proof of \texorpdfstring{Lemma~\ref{lem:3.3}}{Lemma G2}}

\emph{Step 1: residue independence.}  The residue field of $L$ is
$\kappa_L=\mathbb F'(\bar b)$ with $\bar b$ algebraically independent over
the finite field $\mathbb F'$, so $\bar b$ is a $p$-basis of $\kappa_L$.  The
residue field $\kappa_M$ is finite over $\kappa_L$, of degree at most
$f(M/L)\le[M:L]\le E_0$, so $\kappa_s$ is finite separable over $\kappa_L$;
hence $\kappa_s=\kappa_s^p\kappa_L$ and $\bar b$ is a $p$-basis of
$\kappa_s$.  Therefore $\{\bar b^{K/B}:K\in[0,B)^a\}$ is a basis of
$\kappa_s(\bar b^{1/B})=\kappa_s^{1/B}$ over $\kappa_s$.  By the choice of
$L_0$, $\kappa_M\subseteq\kappa_s^{1/L_0}=\kappa_s(\bar b^{1/L_0})$, and
$L_0\le[\kappa_M:\kappa_s]\le E_0$.  Suppose
$\sum_{J\in[0,B/L_0)^a}\gamma_J\bar b^{J/B}=0$ with $\gamma_J\in\kappa_M$,
and write $\gamma_J=\sum_{K\in[0,L_0)^a}\gamma_{JK}\bar b^{K/L_0}$ with
$\gamma_{JK}\in\kappa_s$.  Since $\bar b^{J/B}\bar b^{K/L_0}=
\bar b^{(J+K\cdot B/L_0)/B}$ and the exponents $J+K\cdot B/L_0$ are pairwise
distinct points of $[0,B)^a$ (mixed radix), every $\gamma_{JK}$ vanishes,
and so does every $\gamma_J$.

\emph{Step 2: orthogonality in $z$.}  Let $c_J\in M$ for
$J\in[0,D_z]^a$; since $L_0(D_z+1)\le B$, these $J$ lie in $[0,B/L_0)^a$.
Then $|\sum_Jc_Jb^{J/B}|=\max_J|c_J|$: divide by $\pi\in M$ with
$|\pi|=\max_J|c_J|$; the residue of $b^{J/B}$ is $\bar b^{J/B}$, because
$B$-th roots are unique in characteristic $p$, and by Step~1 the reduction
$\sum_J\overline{(c_J/\pi)}\,\bar b^{J/B}$ is not zero.

\emph{Step 3: separation in $t$.}  Put
$S_i=\sum_Jc_{iJ}b^{J/B}$, so that $G(\delta_N)=\sum_iS_i\theta^{i/B}$ and,
by Step~2, $|S_i|=\max_J|c_{iJ}|$.  The elements $S_i$ lie in the
compositum of $M$ with $L(b^{1/B})$, whose degree over $L(b^{1/B})$ is at
most $E_0$; adjoining $b^{1/B}$ does not change the value group of $L$,
which is $\vth^{\mathbb Z}$, so the absolute values of the nonzero $S_i$ lie
in $\vth^{(1/e_1)\mathbb Z}$ with $e_1\le E_0$.  If two nonzero terms
$S_i\theta^{i/B}$ and $S_{i'}\theta^{i'/B}$ with $i\ne i'$ had the same
absolute value, then $e_1(i-i')/B$ would be an integer; but
$0<e_1|i-i'|\le E_0D_t<B$.  So the nonzero terms have pairwise distinct
absolute values, and the ultrametric inequality is an equality:
$|G(\delta_N)|=\max_i|S_i|\vth^{i/B}=\max_i\vth^{i/B}\max_J|c_{iJ}|$.  The
last sentence of the lemma follows because $1\le\vth^{i/B}\le\vth^{D_t/B}$.
\qed

\subsection{Proof of \texorpdfstring{Lemma~\ref{lem:3.12}}{the approximate-locus lemma}}

We use the following elementary facts about the scale $l$ and the free
ultrafilter $\cU$.  A sequence $x_l\ge0$ is \emph{moderate} if for some $c$,
$\cU$-eventually $x_l\le\vth^{l^c}$.
\begin{enumerate}[label=(U\arabic*)]
\item Sums of negligible sequences are negligible, and a moderate sequence
times a negligible one is negligible.  If $k_l\le l^c$ and $x$ is negligible,
so is $x^{1/k_l}$.
\item A sequence with values in a fixed finite set of integers is
$\cU$-eventually constant.
\item If every sequence $P_l\in S_l$ satisfies $\varphi_l(P_l)$
$\cU$-eventually, then $\cU$-eventually $\varphi_l(P)$ holds for all
$P\in S_l$.  (Otherwise choose a witness on the set where it fails.)
\item If for every $c$, $\cU$-eventually some $P\in S_l$ has
$x(P)\le\vth^{-l^c}$, then some sequence $P_l\in S_l$ has $x(P_l)$
negligible.  (Let $c(l)$ be the largest $c\le l$ with $l$ in the set for
$c$, and choose a witness for $c(l)$.)
\item If $P$ has coefficients of absolute value at most $1$ and degree at
most $\Delta$, and $\|x\|\le R$ with $R\ge1$, then $|P(x)|\le R^\Delta$.
\end{enumerate}

\emph{Admissible systems.}  Call a sequence of finite sets
$G_l\subset\Fq[x]$ \emph{admissible} if for some $c$, $\cU$-eventually $G_l$
contains the fixed equations $G_X$ of $X$, $|G_l|\le l^c$, every $g\in G_l$
has degree at most $l^c$, and $\max_{g\in G_l}|g(\xi)|$ is negligible.  The
constant sequence $G_X$ is admissible.  By (U2) the dimension of the zero set
of $G_l$ is $\cU$-eventually a constant $\dim(G)\in\{-1,\dots,N\}$; fix an
admissible $G$ with $e:=\dim(G)$ minimal.

\emph{Evaluating a certificate.}  Let $G$ be admissible and first take $P_l\in\Fq[x]$ of bounded complexity vanishing on the zero set of $G_l$. Use the quadratic replacements of
Theorem~\ref{thm:3.9} only in applying that theorem, keeping $G_l$
as the admissible list. The auxiliary list has the same zero set and
negligible values, since $|x_ig(\xi)|\le R|g(\xi)|$. With
$d_l=\max(3,\max\deg G_l)\le l^c$,
Theorem~\ref{thm:3.9} gives $P_l^s=\sum_gh_gg$ with $s\le d_l^N$ and
$\deg(h_gg)\le(1+\deg P_l)d_l^N$, all over $\Fq$; by (U5),
$|P_l(\xi)|^s\le R^{(1+\deg P_l)d_l^N}\max_g|g(\xi)|$, and by (U1)
$|P_l(\xi)|$ is negligible.  With $P=1$ this shows that the zero set is
$\cU$-eventually nonempty, so $e\ge0$.

\emph{One component carries the smallness.}  Let $Z_l$ be the zero set of
$G_l$, with $\Fq$-irreducible components $Z_{l,1},\dots,Z_{l,k_l}$.
Work over $\Fbar$. Starting with $\Aff^N$, impose the equations
one at a time. At each stage sum $d_l^{\dim V}\deg V$ over the
irreducible components $V$ of the current closed set. A component
contained in the next zero set is retained. If the cut on $V$
is proper and nonempty, each component of the cut has dimension
$\dim V-1$ by the principal ideal theorem and the dimension formula
for affine domains. Their total degree is at most $d_l\deg V$ by
the two-set B\'ezout inequality \cite[Theorem~1]{Hei83}, with
the correction \cite{Hei85}, applied to closed sets. Here the
reduced hypersurface has degree at most the degree of the equation,
by factoring it. Empty cuts contribute zero and a zero equation
changes nothing. Removing repeated or contained pieces can only
decrease the sum. It follows that
\[
  k_l\le\deg Z_l\le\sum_V d_l^{\dim V}\deg V\le d_l^N\le d_l^{N+1},
\]
where $V$ now runs over the geometric components of $Z_l$ and
the ground-field components correspond to disjoint Frobenius
orbits of these components.

Put $D_i=\deg Z_{l,i}$. For each geometric component $W$ of
$Z_{l,i}$ take equations of degree at most $\deg W$ cutting it out
set-theoretically \cite[Proposition~3]{Hei83}. The products formed by
choosing one equation for each $W$ vanish on the union, and at any
point outside the union one can choose every factor nonzero.
Their degrees are at most $\sum_W\deg W=D_i$. For the whole affine
space take the single zero equation. Thus the space of all polynomials
of degree at most $D_i$ vanishing on $Z_{l,i}$ cuts it out. This space
is Frobenius-stable, so its reduced row echelon basis in the monomial
coordinates is fixed by Frobenius, by uniqueness. Take this basis
over $\Fq$ as $G_{l,i}$, using $\{0\}$ for the zero space. Then
$1\le |G_{l,i}|\le\binom{N+D_i}{N}$, polynomially bounded in $l$
since $N$ is fixed.
Let $g_{l,i}\in G_{l,i}$ attain
$\mu_{l,i}=\max_{G_{l,i}}|g(\xi)|$.  The product $\prod_ig_{l,i}$ vanishes on
$Z_l$ and has degree at most $\deg Z_l$, so $\prod_i\mu_{l,i}$ is negligible;
since $(\min_i\mu_{l,i})^{k_l}\le\prod_i\mu_{l,i}$, so is $\min_i\mu_{l,i}$.
Let $i(l)$ attain the minimum and put $V_l=Z_{l,i(l)}$ and
$G'_l=G_l\cup G_{l,i(l)}$.  Then $G'$ is admissible with zero set $V_l$;
minimality gives $\dim V_l\ge e$, and $V_l\subseteq Z_l$ gives equality.
Also $\deg V_l\le d_l^{N+1}\le l^{c(N+1)}=:l^{c_V}$, and $V_l\subseteq X$.

\emph{Parts (i)--(iii).}  Part (i) is the certificate argument for $G'$; its
uniform form follows by (U3).  For $P$ over $\mathbb F_{q^{m}}$ with
$m\le l^c$, write $P=\sum_{j<m}\omega_jP_j$ with an $\Fq$-basis $(\omega_j)$
of $\mathbb F_{q^m}$ and $P_j\in\Fq[x]$; every Frobenius conjugate of $P$
vanishes on $V_l$, which is defined over $\Fq$, and the matrix
$(\omega_j^{q^i})$ is invertible, so each $P_j$ vanishes on $V_l$ and
$|P(\xi)|\le\max_j|P_j(\xi)|$.  For (ii), if $P_l$ did not vanish on $V_l$
$\cU$-eventually, then, since the geometric components of $V_l$ are
conjugate of dimension $e$ and $P_l$ is defined over $\Fq$,
$\dim(V_l\cap\{P_l=0\})\le e-1$; but $G'\cup\{P_l\}$ is admissible,
contradicting minimality.  For (iii), if no $c'$ worked for some $c$, then
for every $c'$ there would be, $\cU$-eventually, a $P$ of degree at most
$l^c$ not vanishing on $V_l$ with $|P(\xi)|<\vth^{-l^{c'}}$; (U4) turns these
witnesses into one sequence with negligible values, against (ii).  \qed

\section{Proof of Theorem~A}
\label{sec:B}

We keep the notation of Section~\ref{sec:4}: $\mathbb F$ has $Q$
elements, $\sigma$ raises coefficients to the $Q$-th power and fixes the
curve variable, and the system is~\eqref{eq:4.1}.  For a matrix
$\Phi(x,T)$ whose entries are rational in $x$ and $T$ over $\mathbb F$ put
$\Phi^{[j]}(x,T)=\Phi(x^{[Q^j]},T)$, where $x^{[Q^j]}$ is the coordinatewise
$Q^j$-th power, and
\[
  \Phi_N=\Phi^{[N-1]}\cdots\Phi^{[1]}\Phi,\qquad
  \Phi^{-1}_{(N)}=\Phi^{-1}(\Phi^{-1})^{[1]}\cdots(\Phi^{-1})^{[N-1]},
\]
so that a solution of~\eqref{eq:4.1} at $x$ satisfies
$\sigma^Ng=\Phi_N(x,T)g$ and $g=\Phi^{-1}_{(N)}(x,T)\sigma^Ng$.  The
\emph{Frobenius map} on tuples and the \emph{numerical section} are
\begin{equation}\label{eq:B.1}
  \mathfrak F(x,T,Y)=\bigl(x^{[Q]},T,\Phi(x,T)Y\bigr),\qquad
  S(x)=\bigl(x,\mathbf a(x),y(x)\bigr),
\end{equation}
where $\mathbf a(x)$ is the tuple of marking coordinates of $x$ and $y(x)$
its observation coordinates.  For a power $J$ of $p$ and a column $Y$ we
write $Y^{\langle J\rangle}=(Y_1^J,\dots,Y_n^J)$; for a matrix $A$ of rational
functions, $A^{\langle J\rangle}$ is the entrywise $J$-th power, including the
powers of its variables, so $(AY)^{\langle J\rangle}=A^{\langle
J\rangle}Y^{\langle J\rangle}$.  This operation is different from $\sigma$.

Since $\mathbb F$ is a finite field, every lemma of Section~\ref{sec:3}
stated over $\Fq$ holds verbatim over $\mathbb F$; we use
Lemma~\ref{lem:3.12} in this form, with its free ultrafilter $\cU$ and the
terms ``negligible'' ($\Neg$), ``bounded complexity'' and ``moderate'' of
Section~\ref{sec:3.4} and Appendix~\ref{sec:A}.  We use the
following consequence of Lemma~\ref{lem:3.5} repeatedly: if $K\ge1$ and
$0\le\alpha\le K\alpha^Q$, then $\alpha=0$ or $\alpha\ge K^{-1/(Q-1)}$.

\subsection{The Gauss norm on a curve, and functional descent}

Fix an $\mathbb F$-basis $(e_k)_{k\ge1}$ of $\mathbb F(C)$ that extends an
$\mathbb F$-basis of the affine coordinate ring $\mathbb F[C^{\mathrm{aff}}]$
consisting of monomials in the affine coordinates.

\begin{lemma}\label{lem:B.1}
Let $M\supseteq\mathbb F$ be a complete non-archimedean field.  The rule
$\|\sum_k\alpha_ke_k\|=\max_k|\alpha_k|$, for finite sums with $\alpha_k\in
M$, does not depend on the choice of the basis, is multiplicative on
$M\otimes_{\mathbb F}\mathbb F(C)$, and extends to a multiplicative norm on
$M(C)$, the constant-curve Gauss norm; $\cG_M(C)$ is the completion.  The
same equality holds for every finite $\mathbb F'$-linearly independent list of elements of $\mathbb F'(C)=\mathbb F'\otimes_{\mathbb F}\mathbb F(C)$, for a finite extension $\mathbb F'\subseteq
M$ of $\mathbb F$.  If $M$ is perfect then $\|\sigma f\|=\|f\|^Q$.  If the residue field of $M$ is algebraic over $\mathbb F$ (for instance
$M=\Ci$), the subspace $M\otimes_{\mathbb F}\mathbb F(C)$ is dense in
$\cG_M(C)$.  For every $M$, the closure of $M\otimes_{\mathbb F}\mathbb F(C)$
in $\cG_M(C)$ contains every quotient $u/v$ of elements of
$M\otimes_{\mathbb F}\mathbb F(C)$ for which there are $\lambda\in M^\times$
and $v_0\in\mathbb F'(C)^\times$, $\mathbb F'\subseteq M$ a finite extension
of $\mathbb F$, with $\|v-\lambda v_0\|<\|v\|$.
\end{lemma}

\begin{proof}
A change of $\mathbb F$-basis is given by matrices with entries in
$\mathbb F$, whose inverses also have entries in $\mathbb F$, so both
change the maximum of the coefficient norms by a factor at most $1$; this
gives independence of the basis, and the statement for independent lists in
$\mathbb F'(C)$ follows after extending the constants, which does not change
$\max|\alpha_k|$.  For multiplicativity, scale $f$ and $g$ to norm $1$ and
reduce modulo the maximal ideal of the valuation ring of $M$: the
reductions are nonzero elements of $\kappa_M\otimes_{\mathbb F}\mathbb F(C)$,
which is a domain because $C$ is geometrically integral, so their product is
nonzero and $\|fg\|=1$.  The extension to quotients is then formal.  The
twist acts by $\sum\alpha_ke_k\mapsto\sum\alpha_k^Qe_k$.  For the closure statement, scale so that $\lambda=1$ and $\|v\|=1$, and write
$v=v_0+r$ with $\|r\|<1$; then $\|v_0\|=1$,
$f=uv_0^{-1}\sum_{m\ge0}(-r/v_0)^m$, and
$v_0^{-1}\in\mathbb F'(C)\subseteq M\otimes_{\mathbb F}\mathbb F(C)$.  If the
residue field of $M$ is algebraic over $\mathbb F$, every $v$ with $\|v\|=1$
has such a $v_0$, the Teichm\"uller lift of its reduction, and density
follows.  Without that assumption density fails: on $C=\mathbb P^1$, if
$b\in M$ is a unit whose residue is transcendental over $\mathbb F$, then
$1/(T-b)$ has distance $1$ from $M\otimes_{\mathbb F}\mathbb F(T)$, because
its reduction $1/(T-\bar b)$ has no denominator in $\mathbb F[T]$.
\end{proof}

Elements of the closure of $M\otimes_{\mathbb F}\mathbb F(C)$ in $\cG_M(C)$
(all of $\cG_M(C)$ when the residue field of $M$ is algebraic over
$\mathbb F$) are therefore the convergent sums $\sum_k\alpha_ke_k$ with
$\alpha_k\to0$, and we call the $\alpha_k$ their \emph{coordinates}.  Over a
general complete field we use coordinates only for such elements; the
iterates of Lemma~\ref{lem:B.4} and their limits are among them, by the
closure statement with $v_0=h_H(\Delta^\natural)_{(N)}$.

\begin{lemma}[functional descent]
\label{lem:B.2}
Let $K\subseteq\Ci$ be a subfield containing $\mathbb F$, let $\Phi\in\GL_n(K(C))$, and let
$g\in\cG_{\Ci}(C)^n$ satisfy $\sigma g=\Phi g$.  Then
$\trdeg_{K(C)}K(C)(g)=\trdeg_{\Ci(C)}\Ci(C)(g)$.
\end{lemma}

\begin{proof}
Let $K_1$ be the algebraic closure of $K$ in $\Ci$; it is perfect.  For
$H\ge0$ let $\mathcal L_H$ be the $\Ci(C)$-space of polynomials of degree at
most $H$ in $n$ variables, with coefficients in $\Ci(C)$, vanishing at $g$.
If $P(g)=0$ then $0=\sigma(P(g))=(\sigma P)(\Phi g)$, so the map
$P\mapsto(\sigma P)\circ\Phi$, which is $\sigma$-semilinear and injective,
maps $\mathcal L_H$ into itself; since $\sigma$ is an automorphism of
$\Ci(C)$, it maps $\mathcal L_H$ onto a subspace of the same dimension, so
$\mathcal L_H=(\sigma\mathcal L_H)\circ\Phi$.  Fix a nonconstant
$T_0\in\mathbb F(C)$ and a basis $\omega_1,\dots,\omega_d$ of $\mathbb F(C)$
over $\mathbb F(T_0)$.  Every element of $\Ci(C)$ is uniquely
$\sum_jr_j(T_0)\omega_j$ with $r_j\in\Ci(T_0)$, and we write each $r_j$ as a
quotient of coprime polynomials with monic denominator; the coefficients so
obtained are the \emph{coefficients} of the element.  Let $M_1$ be the field
generated over $K_1$ by the coefficients of the entries of the reduced row
echelon basis of $\mathcal L_H$, with respect to the monomial basis.  The
row echelon basis of $(\sigma\mathcal L_H)\circ\Phi$ is obtained from
$\sigma$ of that of $\mathcal L_H$ by a substitution with coefficients in
$K_1(C)$ and a reduction, so its coefficients lie in $M_1^Q$, because
$K_1=K_1^Q\subseteq M_1^Q$.  By uniqueness of the reduced row echelon form,
$M_1\subseteq M_1^Q$, so $M_1$ is perfect.  A finitely generated perfect
extension of the perfect field $K_1$ is algebraic, since
$[M_1:M_1^p]=p^{\trdeg_{K_1}M_1}$; hence $M_1=K_1$.  So every
$\mathcal L_H$ has a basis over $K_1(C)$, the ideals of relations of $g$ over
$K_1(C)$ and over $\Ci(C)$ have the same Hilbert function, and the two
transcendence degrees agree.  Finally $K_1(C)$ is algebraic over $K(C)$.
\end{proof}

\subsection{A denominator good along the whole backward orbit}

\begin{lemma}\label{lem:B.3}
Assume the marking is good for~\eqref{eq:4.1} at $\xi$, and let $X$ be
the locus of $\xi$ over $\mathbb F$.  Then $X$ carries a regular parameter
presentation (Definition~\ref{def:4.1}).
\end{lemma}

\begin{proof}
Let $K_{\mathrm{fin}}=\mathbb F(\xi)$; it contains the marking and the
coefficients of $\Phi(\xi,T)^{\pm1}$.  The ideal of common denominators of
the entries of $\Phi(\xi,T)^{\pm1}$ in $K_{\mathrm{fin}}[C^{\mathrm{aff}}]$
is generated by finitely many $d_1,\dots,d_r$, and by regularity at $a_i$
some $d_j$ does not vanish at $a_i$, for each $i$.  The nonzero elements of
$\Lambda=\sum_jK_{\mathrm{fin}}d_j$ have pole divisor bounded by a fixed
divisor, so their zeros are closed points of $C_{K_{\mathrm{fin}}}$ of degree
at most a fixed $B_0$ over $K_{\mathrm{fin}}$.  Let $T_0$ be a nonconstant
affine coordinate.  The element $z=T_0(a)\in K_{\mathrm{fin}}$ is
transcendental over $\mathbb F$, so $K_{\mathrm{fin}}$ has a discrete
valuation $v$ with $v(z)\ne0$ (extend the $z$-adic valuation of a purely
transcendental subfield containing $z$); since
$v(z^{1/Q^i})=v(z)/Q^i$, the ramification index, hence the degree, of
$K_{\mathrm{fin}}(T_0(a_i))$ over $K_{\mathrm{fin}}$ is at least
$Q^i/|v(z)|$.  So for $i\ge i_0$ the point $a_i$ has degree larger than
$B_0$, and no nonzero element of $\Lambda$ vanishes there.  For the finitely
many $i<i_0$ the conditions $\sum_j\lambda_jd_j(a_i)=0$ define proper
subspaces of $K_{\mathrm{fin}}^r$, and finitely many proper subspaces of a
vector space over an infinite field do not cover it.  So some
$\Delta_\xi=\sum_j\lambda_jd_j$ is nonzero at every $a_i$.  Since
$\mathbb F(\xi)$ is the function field of $X$, the entries of
$\Delta_\xi\Phi(\xi,T)^{\pm1}$ and $\Delta_\xi$ are rational functions on
$X\times C$; clearing denominators in $x$ that do not vanish at $\xi$ gives
$\Delta(x,T)$ and $\Phi^{\pm1}(x,T)=\Delta(x,T)^{-1}N^{\pm}(x,T)$ with
$N^\pm$ polynomial in $x$, inverse to each other on $X$, since this holds at
the generic point $\xi$.
\end{proof}

\subsection{The local continuation}

Let $X_0$ carry a regular parameter presentation
$\Phi^{\pm1}=\Delta^{-1}N^{\pm}$, where $\Delta$ and the entries of $N^\pm$
are finite sums $\sum_k(\cdot)(x)e_k$ with coefficients in $\mathbb F[x]$.
Multiplying $\Delta$ and $N^\pm$ by a common denominator in
$\mathbb F[C^{\mathrm{aff}}]$, which does not vanish at the generic points
$a_i$, we may and do assume that $\Delta$ and the entries of $N^\pm$ have
coefficients in $\mathbb F[x]$ and involve only $e_k\in\mathbb
F[C^{\mathrm{aff}}]$.
Write $\Delta(x,T)=\sum_{k\in K_\Delta}\Delta_k(x)e_k$, choose $\kappa$ with
$|\Delta_\kappa(\xi)|=\max_k|\Delta_k(\xi)|$, and put
$\widehat\Delta=\Delta/\Delta_\kappa$.  The reduction of $\widehat\Delta(\xi,T)$
is a nonzero element of $\mathbb F'(C)$ for a finite extension $\mathbb F'$
of $\mathbb F$; let $\Delta^\natural=\sum_k\tau_ke_k$ be its Teichm\"uller
lift, so that $\eta_0:=\max_k|\Delta_k(\xi)/\Delta_\kappa(\xi)-\tau_k|<1$.
The twists $(\Delta^\natural)^{[j]}$ run through finitely many nonzero
elements of $\mathbb F'(C)$, each nonzero at the generic point $a$, so
$c_3:=\min_j|(\Delta^\natural)^{[j]}(a)|>0$.  Let $c_e=\max(1,\max_{k\in
K_\Delta}|e_k(a)|)$, and let $j_\Delta$ be such that
$c_e\eta_0^{Q^j}<c_3$ for $j\ge j_\Delta$.  A seed is $H_w=\sum_{k\in
K_H}w_ke_k$, with the finitely many coordinates $w=(w_k)\in\Ci^{n\times
K_H}$ treated as parameters; $j_0$ denotes their number.

\begin{lemma}[local continuation]
\label{lem:B.4}
There are constants $R_0,s_\kappa,s_j\ (j<j_\Delta),M_0\ge1,L$, with
$L>\log_\vth M_0/(Q-1)+1$, and a seed $w_0$ with $\|H_{w_0}-g_\xi\|\le\vth^{-L}$,
such that the following holds.  Let $\mathcal P$ be the set of $(x,w)$, with
$x$ a point of $X_0$ and $w$ a seed vector, over a complete perfect field
$\mathcal K\supseteq\Ci$ or $\mathcal K\supseteq K_0$ for the field $K_0$
below, satisfying
\begin{enumerate}[label=(P\arabic*)]
\item $\|x\|\le R_0$ and $\|w\|\le R_0$;
\item $|\Delta_\kappa(x)|\ge s_\kappa$, and
$|\Delta_k(x)-\tau_k\Delta_\kappa(x)|\le\eta_0|\Delta_\kappa(x)|$ for
$k\in K_\Delta$;
\item $|\Delta^{[j]}(x,a)|\ge s_j|\Delta_\kappa(x)|^{Q^j}$ for $0\le j<j_\Delta$;
\item every coordinate $\rho_m(x,w)$ of $N^-(x,T)\sigma H_w-\Delta(x,T)H_w$
satisfies $|\rho_m(x,w)|\le\vth^{-L}|\Delta_\kappa(x)|$.
\end{enumerate}
Then $(\xi,w_0)\in\mathcal P$, and:
\begin{enumerate}[label=(\arabic*)]
\setcounter{enumi}{-1}
\item There is $\rho_{\mathcal P}>0$ such that every point of the box (P1)
at distance at most $\rho_{\mathcal P}$ from a point of $\mathcal P$ lies in
$\mathcal P$.
\item On $\mathcal P$, $\|\Phi(x,T)^{\pm1}\|\le M_0$; the iterates
$G_{x,w,N}=\Phi^{-1}_{(N)}(x,T)\sigma^NH_w$ converge in $\cG_{\mathcal K}(C)^n$
to a solution $g_{x,w}$ of~\eqref{eq:4.1} at $x$, with
$\|G_{x,w,N+1}-G_{x,w,N}\|\le\vth^{-Q^N}$; every $G_{x,w,N}$ is defined at
every $a_i$, and there is $c\ge1$ with
\begin{equation}\label{eq:B.2}
  |G_{x,w,N+1}(a_i)-G_{x,w,N}(a_i)|\le c^{N+1}\vth^{-Q^N}
  \qquad(i\ge0,\ (x,w)\in\mathcal P),
\end{equation}
so that $g_{x,w}(a_i)=\lim_NG_{x,w,N}(a_i)$ exists, uniformly in $i$ and
$(x,w)$.  The coordinates of $g_{x,w}$ and its values $g_{x,w}(a_i)$ are
uniform limits of rational functions of $(x,w)$ whose denominators are
bounded below on $\mathcal P$; in particular they are analytic and
Lipschitz on $\mathcal P$, with constants independent of $i$.
\item Let $h_H\in\mathbb F[C^{\mathrm{aff}}]\smallsetminus\{0\}$ be a common
denominator of the $e_k$, $k\in K_H$ ($h_H=1$ when they all lie in
$\mathbb F[C^{\mathrm{aff}}]$, as for polynomial seeds on $\mathbb P^1$).
Writing $G_{x,w,N}=\mathrm{Num}_N/(h_H\widehat\Delta_{(N)})$ with
$\widehat\Delta_{(N)}=\prod_{j<N}\widehat\Delta^{[j]}$, and
$(\Delta^\natural)_{(N)}=\prod_{j<N}(\Delta^\natural)^{[j]}\in\mathbb F'(C)$,
so that $\|\widehat\Delta_{(N)}-(\Delta^\natural)_{(N)}\|<1$ on (P2), the
numerator is a
polynomial of degree $O(N+1)$ in finitely many fixed elements of
$\mathbb F[C^{\mathrm{aff}}]$, $\|h_H\|=\|\widehat\Delta_{(N)}\|=1$,
$|\widehat\Delta_{(N)}(x,a_i)|\ge c^{-N}$, and
$\min(1,|h_H(a)|)\le|h_H(a_i)|\le\max(1,|h_H(a)|)$ for all $i$.
\item (Seed independence.)  If $(x,w),(x,w')\in\mathcal P$ and
$\|w-w'\|\le\vth^{-L}$, then $g_{x,w}=g_{x,w'}$ and
$g_{x,w}(a_i)=g_{x,w'}(a_i)$ for all $i$.
\item $g_{\xi,w_0}=g_\xi$.
\item (Continuation of identities.)  If $P(T,Y)$ is a polynomial in $Y$ whose
coefficients are finite sums $\sum_kc_ke_k$, and $P(T,g_{x,w})=0$ in
$\cG_{\mathcal K}(C)$, then $P(a_i,g_{x,w}(a_i))=0$ for every $i\ge0$.
\item $g_{x,w}(a_{i+1})^{[Q]}=\Phi(x,a_i)g_{x,w}(a_i)$ for $i\ge0$.
\item If $C=\mathbb P^1$ with coordinate $T$, the entries of $g_\xi$ are power
series converging on $|T|\le\rho$ with $\rho\ge\max(1,|a|)$, and
$\Phi(\xi,T)^{-1}$ has no pole on that disc, then $g_\xi(a_i)$ is the value
of the series at $a_i$.
\end{enumerate}
\end{lemma}

\begin{proof}
Choose $R_0=\max(1,\|\xi\|,\|g_\xi\|)$, which bounds the coordinates of
every seed within $\vth^{-L}$ of $g_\xi$,
$s_\kappa=|\Delta_\kappa(\xi)|$, and $s_j=|\widehat\Delta^{[j]}(\xi,a)|$;
$s_j\ne0$ because $\Delta^{[j]}(\xi,a)=\Delta(\xi,a_j)^{Q^j}\ne0$.  On the
set defined by (P1)--(P2), $\|\widehat\Delta(x,T)-\Delta^\natural\|\le\eta_0<1$,
so $\|\Delta(x,T)\|=|\Delta_\kappa(x)|\ge s_\kappa$ and
$\|\Phi(x,T)^{\pm1}\|\le\|N^\pm(x,T)\|/s_\kappa\le M_0$ for a constant $M_0$
depending on $R_0$.  Choose $L$ as stated.  By Lemma~\ref{lem:B.1} there
is a seed $w_0$ with $\|H_{w_0}-g_\xi\|\le\vth^{-L}$; since
$g_\xi=\Phi^{-1}\sigma g_\xi$,
$\Phi^{-1}\sigma H_{w_0}-H_{w_0}=\Phi^{-1}\sigma(H_{w_0}-g_\xi)-(H_{w_0}-g_\xi)$
has norm at most $\max(M_0\vth^{-LQ},\vth^{-L})=\vth^{-L}$, which is (P4) at
$(\xi,w_0)$.  So $(\xi,w_0)\in\mathcal P$.  All constants are values of
$|\cdot|$ on elements algebraic over the field $c$ of the marking, and we
let $K_0$ be a finite extension of the completion $K_a$ of $c$ containing
such elements and $\mathbb F'$.

(0) Each condition has the form $|F|\ge s|G|$ or $|F|\le r|G|$ with $F,G$
polynomial in $(x,w)$ over $K_0$ and $|G|$ either $1$ or a power of
$|\Delta_\kappa|$.  On the box these polynomials are Lipschitz with a common
constant $\Lambda$.  If $p_0\in\mathcal P$ and $\|p-p_0\|\le\rho_{\mathcal
P}:=\vth^{-1}\min(1,\sigma_{\min}/\Lambda)$, where $\sigma_{\min}>0$ is the smallest of the lower bounds that (P2)--(P4) impose on $|F(p_0)|$ in the conditions of the first kind and on $|G(p_0)|$, and of the numbers $r\,s_\kappa^{\,e}$ for the conditions $|F|\le r|G|$, $|G|=|\Delta_\kappa|^e$, of the second kind, then
$|F(p)-F(p_0)|<|F(p_0)|$ in a condition of the first kind, so
$|F(p)|=|F(p_0)|$; in particular $|\Delta_\kappa(p)|=|\Delta_\kappa(p_0)|$, and
the conditions of the second kind persist, since $|F(p)|\le\max(|F(p_0)|,\Lambda\rho_{\mathcal P})\le r|G(p_0)|=r|G(p)|$.

(1)--(2) Put $R_{x,w}=\Phi^{-1}\sigma H_w-H_w$; by (P4),
$\|R_{x,w}\|\le\vth^{-L}$.  Then $G_{N+1}-G_N=\Phi^{-1}_{(N)}\sigma^NR$, of
norm at most $M_0^{1+Q+\dots+Q^{N-1}}\vth^{-LQ^N}\le\vth^{-Q^N}$.  On (P2),
$\|\widehat\Delta^{[j]}(x,T)-(\Delta^\natural)^{[j]}\|\le\eta_0^{Q^j}$; evaluating
at $a$ costs at most the factor $c_e$, so $|\widehat\Delta^{[j]}(x,a)|=
|(\Delta^\natural)^{[j]}(a)|\ge c_3$ for $j\ge j_\Delta$, and (P3) gives
$|\widehat\Delta^{[j]}(x,a)|\ge s_j$ for $j<j_\Delta$.  Since $\widehat\Delta$
has coefficients in $\mathcal K$ and the $e_k$ coefficients in $\mathbb F$,
$\widehat\Delta^{[j]}(x,a_i)^{Q^i}=\widehat\Delta^{[i+j]}(x,a)$; hence
$|\widehat\Delta^{[j]}(x,a_i)|\ge c_{\mathrm{low}}:=\min(1,c_3,\min_js_j)$ for
all $i,j\ge0$.  Every fixed $f\in\mathbb F[C^{\mathrm{aff}}]$ satisfies
$f(a_i)=f(a)^{1/Q^i}$, so $|f(a_i)|\le\max(1,|f(a)|)$.  The difference
$G_{N+1}-G_N$ equals $\mathrm{Num}'_N/(h_H\widehat\Delta_{(N+1)})$, where
$\mathrm{Num}'_N$ is a polynomial of degree $O(N+1)$ in finitely many fixed
$f_l\in\mathbb F[C^{\mathrm{aff}}]$ (the $e_k$ occurring in $N^\pm$ and
$\Delta$, and the $h_He_k$, $k\in K_H$, since
$\sigma^NH_w=\sum_kw_k^{Q^N}e_k$), with
$\|\mathrm{Num}'_N\|=\|G_{N+1}-G_N\|$ by multiplicativity; the fixed factor
$|h_H(a_i)|^{-1}\le\max(1,|h_H(a)|^{-1})$ is absorbed into $c$.
Choose among the monomials in the $f_l$ of degree at most $d$ an
$\mathbb F$-basis of their span; expressing $\mathrm{Num}'_N$ in it does not
change its norm (Lemma~\ref{lem:B.1}), and each basis monomial has
absolute value at most $c_f^d$ at every $a_i$, with $c_f=\max_l\max(1,
|f_l(a)|)$.  This gives~\eqref{eq:B.2} and (2).  The coordinates of
$G_{x,w,N}$ (expanding $1/\widehat\Delta_{(N)}$ as a geometric series around
$(\Delta^\natural)_{(N)}$, as in the proof of Lemma~\ref{lem:B.1}) and its
values at $a_i$ are rational in $(x,w)$ over $K_0$, with denominators
bounded below on $\mathcal P$, and converge uniformly; this gives
analyticity.  For the Lipschitz bounds let $(x,w),(x',w')\in\mathcal P$,
$\delta=\|(x,w)-(x',w')\|$, $d_N=\|G_{x,w,N}-G_{x',w',N}\|$ and
$d'_N=\sup_i|G_{x,w,N}(a_i)-G_{x',w',N}(a_i)|$.  From
$G_{x,w,N+1}-G_{x',w',N+1}=\bigl(\Phi(x,T)^{-1}-\Phi(x',T)^{-1}\bigr)\sigma G_{x,w,N}
+\Phi(x',T)^{-1}\sigma\bigl(G_{x,w,N}-G_{x',w',N}\bigr)$
we get $d_{N+1}\le\max(\Lambda_1\delta,M_0d_N^{\,Q})$, where $\Lambda_1$ is a
Lipschitz constant of $x\mapsto\Phi(x,T)^{-1}=N^-(x,T)/\Delta(x,T)$ on
$\mathcal P$ in the Gauss norm (finite by (P1)--(P2), since
$\|\Delta(x,T)\|=|\Delta_\kappa(x)|\ge s_\kappa$) times $R_0^{\,Q}\ge\|\sigma G_{x,w,N}\|$.
Evaluating the same identity at $a_i$, with $(\sigma f)(a_i)=f(a_{i+1})^Q$, gives
$d'_{N+1}\le\max(\Lambda'_1\delta,M'_0d_N'^{\,Q})$, where $M'_0$ bounds
$|\Phi(x',a_i)^{-1}|$ and $\Lambda'_1$ is a Lipschitz constant of
$x\mapsto\Phi(x,a_i)^{-1}$ times $\sup_{i,N}|G_{x,w,N}(a_i)|^Q$, both uniform in
$i$ because $|\widehat\Delta(x,a_i)|\ge c_{\mathrm{low}}$ and every fixed
$f\in\mathbb F[C^{\mathrm{aff}}]$ satisfies $|f(a_i)|\le\max(1,|f(a)|)$; and
$d_0=\|w-w'\|$, $d'_0\le c'_f\|w-w'\|$ with $c'_f=c_f\max(1,|h_H(a)|^{-1})$.  With
$K=\max(1,c'_f,\Lambda_1,\Lambda'_1)$ and $M=\max(M_0,M'_0)$, if
$\delta\le(MK^{Q-1})^{-1/(Q-1)}$, then induction on $N$ gives
$d_N,d'_N\le K\delta$ for all $N$, so $\|g_{x,w}-g_{x',w'}\|\le K\delta$ and
$|g_{x,w}(a_i)-g_{x',w'}(a_i)|\le K\delta$ for every $i$.  Here
$\sup_{i,N}|G_{x,w,N}(a_i)|$ is finite, uniformly on $\mathcal P$,
by~\eqref{eq:B.2} and $|H_w(a_i)|\le c'_fR_0$.  For larger $\delta$ both
differences are bounded by $\max(R_0,\sup_{i,N}|G_{x,w,N}(a_i)|)$, since
$\|G_{x,w,N}\|\le R_0$; so the Lipschitz bounds hold on all of $\mathcal P$,
with a constant independent of $i$.
The limit satisfies $g=\Phi^{-1}\sigma g$ because $G_{N+1}=\Phi^{-1}\sigma
G_N$.

(3) By Lemma~\ref{lem:B.1}, $\|H_w-H_{w'}\|=\|w-w'\|\le\vth^{-L}$.  The difference $G_{x,w,N}-G_{x,w',N}=\Phi^{-1}_{(N)}
\sigma^N(H_w-H_{w'})$ has norm at most
$(M_0^{1/(Q-1)}\vth^{-L})^{Q^N}\le\vth^{-Q^N}$, and the evaluation estimate
of (1) applies to it; so the limits and the limits of the values coincide.
The condition $\|w-w'\|\le\vth^{-L}$ cannot be dropped: two seeds at the same
$x$ may approximate solutions of~\eqref{eq:4.1} that differ by a nonzero
solution $h$ of $\sigma h=\Phi(x,T)h$.  For the system of
Theorem~\ref{thm:6.1}, $h=(\omega^{(1)},0,\dots,0)$ with
$\omega^{(1)}=(t-\theta)\omega$ satisfies $\sigma h=\Phi h$, has
$\|h\|=\vth^{q/(q-1)}$, and $h(\theta)\ne0$; when $R_0\ge\vth^{q/(q-1)}$ and
$K_H$ contains the monomials $1,t,\dots,t^M$ for $M$ large, adding to $w_0$ a
fine truncation of $h$ gives a second seed at $\xi$ satisfying (P1)--(P4)
whose limit is $g_\xi+h$.

(4) $G_{\xi,w_0,N}-g_\xi=\Phi^{-1}_{(N)}\sigma^N(H_{w_0}-g_\xi)$ has norm at
most $\vth^{-Q^N}$.

(5) The coefficients of $P$ have bounded absolute value at every $a_i$, and
$|G_N(a_i)|,|g(a_i)|$ are bounded uniformly in $i$ and $N$.  The rational
function $P(T,G_N)=P(T,G_N)-P(T,g)$ has Gauss norm $O(\vth^{-Q^N})$ and the
shape of (2), so its value at $a_i$ is $O(c^{N+1}\vth^{-Q^N})$; and
$P(a_i,G_N(a_i))\to P(a_i,g(a_i))$.

(6) Evaluate $G_{N+1}=\Phi^{-1}\sigma G_N$ at $a_i$: since
$(\sigma f)(a_i)=f(a_{i+1})^Q$ for $f$ with coefficients in $\mathcal K$,
$G_{N+1}(a_i)=\Phi(x,a_i)^{-1}G_N(a_{i+1})^{[Q]}$, and let $N\to\infty$.

(7) For $\rho\ge1$ let $\|\cdot\|_\rho$ be the supremum norm on $|T|\le\rho$;
then $\|\sigma h\|_\rho\le\|h\|_\rho^Q$ and $\|h\|\le\|h\|_\rho$.  Let
$M_\rho=\max(1,\|\Phi(\xi,T)^{-1}\|_\rho)$.  Take the seed to be a polynomial
truncation of $g_\xi$ (enlarging $K_H$ if necessary) with $\|g_\xi-H\|_\rho<\min(\vth^{-L},
M_\rho^{-1/(Q-1)})$.  Then $\|G_N-g_\xi\|_\rho\le(M_\rho^{1/(Q-1)}
\|H-g_\xi\|_\rho)^{Q^N}\to0$, so $G_N(a_i)$ tends to the value of the series at
$a_i$, because $|a_i|\le\max(1,|a|)\le\rho$; by (3) it also tends to
$g_\xi(a_i)$.
\end{proof}

The local continuation of Definition~\ref{def:4.2} is
$g_x:=g_{x,w_0}$ for $x$ with $(x,w_0)\in\mathcal P$; by (0) these $x$ form a
neighbourhood of $\xi$ in $X_0$.

\begin{lemma}\label{lem:B.5}
For a nonzero $f\in\Ci(C)$, $|f(a_i)|\to\|f\|$ as $i\to\infty$.  If $P(T,Y)$
is as in Lemma~\textup{\ref{lem:B.4}(5)} and $P(T,g_\xi)\ne0$, then
$|P(a_i,g_\xi(a_i))|\to\|P(T,g_\xi)\|$; in particular
$P(a_i,g_\xi(a_i))\ne0$ for all large $i$.
\end{lemma}

\begin{proof}
Write $f=u/v$ with $u,v\in\Ci\otimes\mathbb F[C^{\mathrm{aff}}]$ and
normalize $\|u\|=1$.  Then $u=u_0+r$ with $u_0\ne0$ the Teichm\"uller lift of
the reduction, in $\mathbb F'(C)$, and $\|r\|<1$.  The twists of $u_0$ run
through a finite set of nonzero functions, nonzero at $a$, and
$u_0(a_i)^{Q^i}=u_0^{[i]}(a)$, so $|u_0(a_i)|\to1$; and $r$ lies in a fixed
finite-dimensional space, so $|r(a_i)|\le\|r\|\max_m|b_m(a)|^{1/Q^i}$ for a
fixed basis $(b_m)$ of monomials, which is eventually less than $1$.  So
$|u(a_i)|\to1$, and likewise for $v$.  For the second statement choose $N$
with $\|P(T,G_N)-P(T,g_\xi)\|<\|P(T,g_\xi)\|$ and with
$|P(a_i,G_N(a_i))-P(a_i,g_\xi(a_i))|<\|P(T,g_\xi)\|/2$ for all $i$, which is
possible by~\eqref{eq:B.2}; then $\|P(T,G_N)\|=\|P(T,g_\xi)\|$, and the
first statement applied to the fixed rational function $P(T,G_N)$ gives the
claim.
\end{proof}

\subsection{Vertical equations}

Let $V$ be an $\mathbb F$-irreducible closed set in an affine space with
coordinates $x$, let $\mathcal D$ be a geometrically integral affine
$\mathbb F$-variety with coordinates $T$, and let
$W\subseteq V\times\mathcal D\times\Aff^n$ be $\mathbb F$-irreducible and
dominant over $V\times\mathcal D$.  Put $\mathcal K=\mathbb F(V\times\mathcal
D)$, $b=\dim W-\dim V-\dim\mathcal D$ and $c_0=n-b$, and let $R$ be the
reduced geometric generic fibre, the reduced subscheme of
$\Aff^n_{\overline{\mathcal K}}$ underlying the generic fibre of $W$.

\begin{lemma}[vertical equations]
\label{lem:B.6}
There are a power $J$ of $p$, a degree $H$, and polynomials
$P_\lambda(x,T,Z)$, $\lambda\in\Lambda$, such that:
\begin{enumerate}[label=(\roman*)]
\item each $P_\lambda(x,T,Y^{\langle J\rangle})$ vanishes on $W$;
\item the coefficient rows of the $P_\lambda$ in the monomials $Z^\alpha$,
$|\alpha|\le H$, form a $\mathcal K$-basis of the space $\mathcal J$ of
$P\in\mathcal K[Z]_{\le H}$ such that $P(Y^{\langle J\rangle})$ vanishes on $R$,
and they also form a $\overline{\mathcal K}$-basis of the corresponding
space over $\overline{\mathcal K}$;
\item the matrix $\bigl(\partial P_\lambda/\partial Z_j\,(x,T,Y^{\langle
J\rangle})\bigr)_{\lambda,j}$ has a $c_0$-rowed minor that does not vanish
identically on $W$;
\item if $V$ and $W$ are cut out by polynomials of degree at most $\delta$,
then $J$, $H$, $|\Lambda|$, the degrees of the $P_\lambda$ after clearing
denominators in $(x,T)$, and the degree of the minor in~(iii), are bounded
by a polynomial in $p\delta$ depending only on the ambient
dimensions (the factor $p$ comes from rounding $J$ up to a power of $p$;
for $\delta\ge p$ the bound is a polynomial in $\delta$).
\end{enumerate}
\end{lemma}

\begin{proof}
The generic fibre of $W$ is irreducible of dimension $b$ over $\mathcal K$,
so every irreducible component $R_1,\dots,R_s$ of $R$ has dimension $b$, and
under the degree hypothesis in~(iv), $\deg R$ is bounded polynomially
in $\delta$ by the successive closed cuts of Appendix~\ref{sec:A}
over $\overline{\mathcal K}$, with the base coordinates specialized
to the generic point and the degree bound $\max(1,\delta)$.
By Theorem~\ref{thm:3.10} there are linear forms $\ell_1,\dots,\ell_b$ over
$\overline{\mathcal K}$ restricting to a separating transcendence basis of
each $\overline{\mathcal K}(R_i)$; complete them to linear coordinates
$\ell_1,\dots,\ell_n$.  For $b<j\le n$ the closure of the image of $R_i$ under
$(\ell_1,\dots,\ell_b,\ell_j)$ is an irreducible hypersurface with equation
$\varphi_{ij}$, and we let $h_j$ be the product of the distinct
$\varphi_{ij}$.  Since $\ell_j$ is separable algebraic over
$\overline{\mathcal K}(\ell_1,\dots,\ell_b)$ in $\overline{\mathcal K}(R_i)$,
$\partial\varphi_{ij}/\partial\ell_j$ does not vanish identically on $R_i$,
and the other factors of $h_j$ do not vanish identically on $R_i$ either,
being equations of different irreducible hypersurfaces; so
$\partial h_j/\partial\ell_j\ne0$ at a generic point of every $R_i$, while
$\partial h_j/\partial\ell_k=0$ for $k>b$, $k\ne j$.  Hence $h_{b+1},\dots,h_n$
have $c_0$ independent gradients at a generic point of each $R_i$, and $\deg
h_j\le\deg R$.  Let $H\ge\max_j\deg h_j$.

Let $f_1,\dots,f_t$ be polynomials of degree at most $\delta$ cutting out $W$;
over $\mathcal K$ they cut out $R$ set-theoretically.  Let $J$ be a power of
$p$ with $J\ge\max(3,\delta)^{\max(n,2)}$.  If $P\in\overline{\mathcal K}[Z]_{\le H}$
and $P(Y^{\langle J\rangle})$ vanishes on $R$, let $P^{[1/J]}$ be $P$ with its
coefficients replaced by their $J$-th roots; then
$P(Y^{\langle J\rangle})=(P^{[1/J]}(Y))^J$, and $P^{[1/J]}$ has degree at
most $H$ and vanishes on $R$, so Theorem~\ref{thm:3.9} (after the
replacement of degree-$2$ generators described there) gives
$(P^{[1/J]})^s=\sum_ig_if_i$ with $s\le J$ and
$\deg(g_if_i)\le(1+H)\max(3,\delta)^{\max(n,2)}$ (adding a dummy variable
if $n=1$); hence $P(Y^{\langle J\rangle})=(P^{[1/J]})^{J-s}\sum_ig_if_i$, with
multipliers of degree at most $D_1=JH+(1+H)\max(3,\delta)^{\max(n,2)}$.  Conversely such an identity makes
$P(Y^{\langle J\rangle})$ vanish on $R$.  So $\mathcal J\otimes\overline{\mathcal
K}$ and the corresponding space over $\overline{\mathcal K}$ are both the
projection to the $P$-coordinates of the solution space of one linear system
with coefficients in $\mathcal K$, whose unknowns are the coefficients of
$P$ and of multipliers of degree at most $D_1$; a linear system over
$\mathcal K$ has a basis of solutions over $\mathcal K$, which gives~(ii),
with $P_\lambda$ the rows of the reduced echelon basis.  By Cramer's rule
their coefficients are rational functions on $V\times\mathcal D$ of degree
polynomial in $p\delta$, since $J<p\max(3,\delta)^{\max(n,2)}$, which
gives~(iv) for them.

For~(iii), let $h_j^{[J]}$ be $h_j$ with its coefficients raised to the
$J$-th power.  Then $h_j^{[J]}(Y^{\langle J\rangle})=h_j^J$ vanishes on $R$,
so $h_j^{[J]}$ lies in the $\overline{\mathcal K}$-span of the $P_\lambda$,
and
\[
  \frac{\partial h_j^{[J]}}{\partial Z_k}(Y^{\langle J\rangle})
  =\Bigl(\frac{\partial h_j}{\partial Y_k}(Y)\Bigr)^J,
\]
because the exponents are integers, fixed by the $J$-th power.  So the matrix
of~(iii) has rank at least $c_0$ at a generic point of $R_1$, and some
$c_0$-rowed minor $\mu$, which has coefficients in $\mathcal K$, does not
vanish identically on $R_1$.  The group
$\mathrm{Aut}(\overline{\mathcal K}/\mathcal K)$ permutes the components of
$R$ transitively, because the generic fibre of $W$ is irreducible, and it
fixes $\mu$; so $\mu$ vanishes identically on no $R_i$, hence not on $W$.
\end{proof}

Suppose moreover that $\mathcal D$ is the argument space of a system
$\Phi(x,T)$ on $V$, and that $W$ is mapped into itself, dominantly, by the
map $\mathfrak F$ of~\eqref{eq:B.1}.  For a point $v$ of $V$ over a complete
perfect field $M\supseteq\mathbb F$ at which the coefficient matrix of the
$P_\lambda$ is defined, let $\mathcal J(v,T)$ be the $\cG_M(\mathcal D)$-span of
the specialized rows $P_\lambda(v,T,Z)$, normed by the maximum of the
coefficient norms, and for a solution $g_v$ of $\sigma g_v=\Phi(v,T)g_v$ in
the Gauss field put
\begin{equation}\label{eq:B.3}
  \alpha_v=\sup\bigl\{|P(T,g_v^{\langle J\rangle})|:\ P\in\mathcal
  J(v,T),\ \|P\|\le1\bigr\}.
\end{equation}

\begin{lemma}[contraction]
\label{lem:B.7}
Generically on $V\times\mathcal D$,
$\mathcal J(x,T)=\mathcal J(x^{[Q]},T)\circ\Phi(x,T)^{\langle J\rangle}$.  If at
$v$ the rows have full rank $|\Lambda|$ at $v$ and at $v^{[Q]}$, and
$\Phi(v,T)$ is invertible, then
\[
  \alpha_v\le\max\bigl(1,\|\Phi(v,T)^{-1}\|\bigr)^{JH}\alpha_v^{\,Q},
\]
so $\alpha_v=0$ or $\alpha_v\ge\max(1,\|\Phi(v,T)^{-1}\|)^{-JH/(Q-1)}$.
\end{lemma}

\begin{proof}
If $P'\in\mathcal J$, then $P'(x^{[Q]},T,(\Phi Y)^{\langle J\rangle})=
P'(x^{[Q]},T,\Phi^{\langle J\rangle}Y^{\langle J\rangle})$ vanishes on $W$
because $\mathfrak F(W)\subseteq W$, so $P'(x^{[Q]},T,\Phi(x,T)^{\langle
J\rangle}Z)\in\mathcal J$.  The map $P'\mapsto P'(x^{[Q]},T,\Phi^{\langle
J\rangle}Z)$ is injective, and the field endomorphism $x\mapsto x^{[Q]}$ of
$\mathbb F(V)$ is injective, so the image has dimension $|\Lambda|$; this
gives the identity.  As an identity of row spaces it says that all
$(|\Lambda|+1)$-minors of the stacked coefficient matrices vanish; this
holds on $V$, so at $v$, and with full ranks on both sides the specialized
row spaces coincide.  The rows at $v^{[Q]}$ are the twists of the rows at
$v$, because the $P_\lambda$ have coefficients in $\mathbb F$; so every
$P\in\mathcal J(v,T)$ is $(\sigma P')(T,\Phi(v,T)^{\langle J\rangle}Z)$ with
$P'\in\mathcal J(v,T)$.  For $\|P\|\le1$ the substitution
$Z\mapsto(\Phi(v,T)^{-1})^{\langle J\rangle}Z$ in degree at most $H$ gives
$\|P'\|^Q=\|\sigma P'\|\le\max(1,\|\Phi(v,T)^{-1}\|)^{JH}$, and
\[
  |P(T,g_v^{\langle J\rangle})|=|(\sigma P')((\sigma g_v)^{\langle
  J\rangle})|=|\sigma(P'(T,g_v^{\langle J\rangle}))|=|P'(T,g_v^{\langle
  J\rangle})|^Q\le\|P'\|^Q\alpha_v^Q .
\]
The dichotomy is Lemma~\ref{lem:3.5}.
\end{proof}

\begin{lemma}[coordinate control]
\label{lem:B.8}
Let $\mathcal P_1,\dots,\mathcal P_{c_0}$ be polynomials in $Z$ over a
complete field, vanishing at $Z=y^{\langle J\rangle}$ and at $Z=z^{\langle
J\rangle}$, where $y,z$ are columns of length $n$, and suppose the
$c_0\times c_0$ block of $\partial\mathcal P/\partial Z$ at $y^{\langle
J\rangle}$ in the columns outside a set $I$ of $n-c_0$ indices is invertible.
Put $E=y-z$.  There is $M\ge1$, depending on the inverse of that block and on
bounds for the coefficients of the Taylor expansion of the $\mathcal P_i$ at
$y^{\langle J\rangle}$, such that, if $\|E\|\le1$, $\max_{j\notin I}|E_j|^J\le M\max(\|E_I\|^J,\|E\|^{2J})$; and if
$M\|E\|^J<1$, then $\|E\|\le\max(1,M)\|E_I\|$.
\end{lemma}

\begin{proof}
Since $J$ is a power of $p$, $z^{\langle J\rangle}=y^{\langle J\rangle}-
E^{\langle J\rangle}$.  The Taylor expansion of $\mathcal P$ at
$y^{\langle J\rangle}$, with Hasse derivatives as coefficients, gives
$0=\mathcal P(z^{\langle J\rangle})=-\nabla\mathcal P\cdot E^{\langle
J\rangle}+O(\|E\|^{2J})$; solve for the columns outside $I$ with the inverse
block.  If $M\|E\|^J<1$ and the maximum of $|E_j|$ is attained outside $I$,
the alternative $\|E\|^J\le M\|E\|^{2J}$ is impossible unless $E=0$, so
$\|E\|^J\le M\|E_I\|^J$; if it is attained in $I$, $\|E\|=\|E_I\|$.
\end{proof}

\subsection{The lower bound and the germ statement}
\label{sec:B.5}

Let $X$ be the locus of $\xi$, with the regular parameter presentation of
Lemma~\ref{lem:B.3}, and $\mathcal P$ as in Lemma~\ref{lem:B.4}.
Let $W$ be the locus over $\mathbb F$ of the tuple $(\xi,T,g_\xi(T))$, that
is, the zero set of the polynomials $P(x,T,Y)$ over $\mathbb F$ with
$P(\xi,T,g_\xi)=0$ in $\cG_{\Ci}(C)$; it lies in $X\times
C^{\mathrm{aff}}\times\Aff^n$.

\emph{Dimension.}  By Lemma~\ref{lem:B.1}, $\Ci\otimes_{\mathbb F}
\mathbb F(C)\to\cG_{\Ci}(C)$ is injective, so $\mathbb F(\xi)(C)$ has
transcendence degree $m+1$ over $\mathbb F$ and $W$ dominates $X\times C$;
by Lemma~\ref{lem:B.2} with $K=\mathbb F(\xi)$,
\begin{equation}\label{eq:B.4}
  \dim W=m+1+D .
\end{equation}

\emph{Invariance.}  If $P$ vanishes on $W$, applying $\sigma$ to
$P(\xi,T,g_\xi)=0$ and using $\sigma g_\xi=\Phi(\xi,T)g_\xi$ gives
$P(\mathfrak F(\xi,T,g_\xi))=0$, so $\mathfrak F$ maps $W$ into $W$; it is
dominant onto $W$, because it is finite and radicial on the base and
invertible on the fibres.

\emph{The section.}  If $P$ vanishes on $W$, Lemma~\ref{lem:B.4}(5) gives
$P(\xi,a,g_\xi(a))=0$, that is $P(S(\xi))=0$, since $y(\xi)=g_\xi(a)$; as
$\xi$ is generic on $X$,
\begin{equation}\label{eq:B.5}
  S(X)\subseteq W .
\end{equation}

\emph{The equations hold on the deformed branch.}  Apply
Lemma~\ref{lem:B.6} to $(V,\mathcal D,W)=(X,C^{\mathrm{aff}},W)$; here
$b=D$ and $c_0=n-D$.  The coefficient matrix of the $P_\lambda$ has full rank
over $\mathbb F(X\times C)\cong\mathbb F(\xi)(C)$, so some maximal minor
$\mathrm m(x,T)$ satisfies $\mathrm m(\xi,T)\ne0$, and by continuity
$\|\mathrm m(x,T)\|=\|\mathrm m(\xi,T)\|$ for $x$ near $\xi$ in $X$; also
$\|\mathrm m(x^{[Q]},T)\|=\|\mathrm m(x,T)\|^Q\ne0$.  The rows satisfy
$P_\lambda(\xi,T,g_\xi^{\langle J\rangle})=0$, and $x\mapsto g_x$ is continuous
in the Gauss norm (Lemma~\ref{lem:B.4}(1)), so
$P_\lambda(x,T,g_x^{\langle J\rangle})\to0$ as $x\to\xi$.  Expressing a
polynomial of norm at most $1$ of $\mathcal J(x,T)$ in the rows by Cramer's
rule with the minor $\mathrm m$ shows $\alpha_x\to0$, while the separation of
Lemma~\ref{lem:B.7} is at least $\max(1,M_0)^{-JH/(Q-1)}$, uniformly on
$\mathcal P$.  Hence $\alpha_x=0$ for $x$ in a neighbourhood of $\xi$ in $X$:
\begin{equation}\label{eq:B.6}
  P_\lambda(x,T,g_x^{\langle J\rangle})=0\qquad\text{for all }\lambda.
\end{equation}
Applying $\sigma^N$ and $\sigma^Ng_x=\Phi_N(x,T)g_x$, the polynomials
$P_\lambda(x^{[Q^N]},T,\Phi_N(x,T)^{\langle J\rangle}Z)$ vanish at
$Z=g_x^{\langle J\rangle}$, and by Lemma~\ref{lem:B.4}(5) (after multiplying by $\prod_{j<N}\Delta^{[j]}(x,T)^{JH}$, a finite sum $\sum_kc_ke_k$ that does not vanish at $T=a$ on $\mathcal P$) at $T=a$ and
$Z=g_x(a)^{\langle J\rangle}$.

\emph{The minor at the section.}  Let $\mu$ be the minor of
Lemma~\ref{lem:B.6}(iii).  Since $\mu$ does not vanish on $W$,
$\mu(\xi,T,g_\xi^{\langle J\rangle})\ne0$ in the Gauss field, and
Lemma~\ref{lem:B.5} gives $\mu(\xi,a_N,g_\xi(a_N)^{\langle J\rangle})\ne0$
for some $N$.  By Lemma~\ref{lem:B.4}(6), iterated,
$g_\xi(a_N)^{[Q^N]}=\Phi_N(\xi,a)g_\xi(a)$, so
\begin{equation}\label{eq:B.7}
  \mathfrak F^N(S(\xi))=\bigl(\xi^{[Q^N]},a,\Phi_N(\xi,a)y(\xi)\bigr)
  =\bigl(\xi,a_N,g_\xi(a_N)\bigr)^{[Q^N]},
\end{equation}
and since $\mu$ has coefficients in $\mathbb F$, $\mu$ does not vanish at
$\mathfrak F^N(S(\xi))$.  For $x\in X_a$ near $\xi$ put
\[
  \mathcal P_\lambda(x,Z)=P_\lambda\bigl(x^{[Q^N]},a,\Phi_N(x,a)^{\langle
  J\rangle}Z\bigr).
\]
Its Jacobian in $Z$ at $Z=y(x)^{\langle J\rangle}$ is
$(\partial P_\lambda/\partial Z)(\mathfrak F^N(S(x)))\cdot\Phi_N(x,a)^{\langle
J\rangle}$, of rank at least $c_0$ at $x=\xi$, because $\Phi_N(\xi,a)$ is
invertible by goodness.  By the Cauchy--Binet formula we may choose $c_0$ of
the $\mathcal P_\lambda$ and a set $I$ of $D$ coordinates such that the
$c_0\times c_0$ block in the columns outside $I$ is invertible at $\xi$, hence
near $\xi$ with bounded inverse; the columns may differ from those of $\mu$.

\emph{Two zeros.}  At $Z=y(x)^{\langle J\rangle}$ the $\mathcal P_\lambda$
vanish for $x\in X$ near $\xi$, by~\eqref{eq:B.5} and
$\mathfrak F^N(W)\subseteq W$, the denominators of $\mathfrak F^N$ being nonzero
at $S(x)$ on $\mathcal P$; at $Z=g_x(a)^{\langle J\rangle}$ they vanish by the
last paragraph.  Lemma~\ref{lem:B.8}, with $E(x)=y(x)-g_x(a)$, which is
small near $\xi$, gives $\|E(x)\|\le M\|E_I(x)\|$ near $\xi$ in $X_a$.  This is
the germ statement $\{E=0\}=\{E_I=0\}$ of Theorem~A, with $|I|=D$.

\emph{The lower bound.}  The marking projection $X\to C$ is dominant, since
the marking of $\xi$ is generic, and $X_a\otimes_c\Ci$ is the base change of
its generic fibre, which is irreducible of dimension $m-1$; so
$X_a\otimes_c\Ci$ is equidimensional of dimension $m-1$.
Write $A_\xi$ for the algebraic local ring at the closed point
$\xi$. For every minimal prime $\mathfrak p$ of $A_\xi$ we have
$\dim(A_\xi/\mathfrak p)=m-1$ by the affine dimension formula
\cite[Corollary~14.5(1)]{Mat80}. This local ring $A_\xi$ is
excellent, hence universally catenary \cite[(34.A)--(34.B)]{Mat80}.
By Ratliff's theorem \cite[Tags~0AW2 and~0AW6]{Stacks}, each
\[
  \widehat{A_\xi}/\mathfrak p\widehat{A_\xi}
      \cong\widehat{A_\xi/\mathfrak p}
\]
is equidimensional, of dimension $m-1$ by
\cite[Tag~07NV]{Stacks}. These spectra form a finite closed cover
of $\operatorname{Spec}\widehat{A_\xi}$, since every prime
contracts to a prime containing some minimal prime of $A_\xi$.
Every irreducible component of the union is therefore a component
of a member of the cover. Thus $\widehat{A_\xi}$ is equidimensional.

The analytic local ring $\mathcal O=\mathcal O_{X_a^{\mathrm{an}},\xi}$
is the quotient of the ring of convergent germs in $x-\xi$ by
the fibre equations. Recall that the germ ring is noetherian by
Weierstrass division \cite[5.2.1, Theorem~2]{BGR84}. Indeed, for a
nonzero nonunit germ a linear change makes its lowest homogeneous
part nonzero on the last axis. After shrinking the last
radius and taking the other radii sufficiently small in comparison,
rescaling makes it distinguished in the last variable up to a scalar.
Division on such a polydisc common to the divisor and dividend
makes the quotient by this germ finite over the germ ring in one
fewer variable. Induction starting with the field now gives finite
generation of every ideal containing the germ.
Truncation in $x-\xi$ gives the same jets for polynomials and
convergent germs, hence both local rings have completion
$\Ci[[x-\xi]]$ modulo the extended fibre ideal. This complete
local ring is catenary \cite[(34.A)--(34.B)]{Mat80}. Along the
flat local map from $\mathcal O$ to its completion, catenarity
and equidimensionality descend, and dimension is preserved
\cite[Tags~00MC, 0AW4 and~07NV]{Stacks}. Thus for a minimal
prime $\mathfrak q$ over $(E_I)$ in $\mathcal O$ we obtain
\[
  \dim(\mathcal O/\mathfrak q)
   =m-1-\operatorname{ht}(\mathfrak q)\ge m-1-D
\]
by Krull's height theorem, since $|I|=D$.
By the germ statement and Theorem~\ref{thm:3.11}(b) on an affinoid neighbourhood of $\xi$, the ideals of $\mathcal O$ generated by $E$ and by $E_I$ have the same radical, so these are the local components of $\cI$ at $\xi$:
\begin{equation}\label{eq:B.8}
  \text{every local irreducible component of $\cI$ at $\xi$ has dimension}
  \ \ge m-1-D .
\end{equation}

\subsection{Backward interpolation over a discretely valued field}

The field $c$ of the marking carries the restriction of the absolute value
of $\Ci$; it is nontrivial, since otherwise $c$ would embed into the
algebraic residue field of $\Ci$.  It corresponds to a closed point $P_a$ of
$C$; let $K_a$ be the completion, $\vth_a>1$ the inverse absolute value of a
uniformizer at $P_a$, and $\mathbb F'$ a finite extension of $\mathbb F$
containing the residue field of $P_a$.  Let $K_0\supseteq K_a\mathbb F'$ be
a finite extension, $\zeta=(\zeta_1,\dots,\zeta_h)$ independent variables,
$\mathfrak L$ the completion of $K_0(\zeta)$ for the Gauss norm, and
$L\supseteq\mathfrak L$ a finite extension of degree at most $E_0$.  Let $e_1$
be the ramification index of $L$ over $K_a$, and $L_0$ the residue exponent of
$L$ over $\mathfrak L$ defined before Lemma~\ref{lem:3.3}.  Put $\mathcal
D=C^{\mathrm{aff}}\times\Aff^h$, with argument variables $(T,t)$, and
$\delta_N=(a_N,\zeta^{1/Q^N})$.  Fix a divisor $D_\infty$ on $C$ bounding the
poles of the affine coordinates, and put $c_C=\deg D_\infty$.

\begin{lemma}[backward interpolation]
\label{lem:B.9}
Let $B=Q^N$, and let $G=\sum_{J\in[0,D_z]^h}G_J(T)t^J$ with $G_J\in
L\otimes_{\mathbb F}\mathbb F[C^{\mathrm{aff}}]$ of degree at most $D_t$ in the
affine coordinates.  If $2e_1c_CD_t<B$ and $L_0(D_z+1)\le B$, then
\[
  \vth_a^{-c_CD_t/B}\|G\|\le|G(\delta_N)|\le\vth_a^{c_CD_t/B}\|G\| .
\]
\end{lemma}

\begin{proof}
For $f\in\mathbb F'(C)$, $f(a_N)^B=f^{[B]}(a)$, where $f^{[B]}$ is the
conjugate of $f$ under the $N$-th power of the Frobenius of $\mathbb
F'/\mathbb F$.  The embedding of $\mathbb F'(C)$ into $\Ci$ induces a place
$\Pi$ above $P_a$, unramified, and $|f(a)|=\vth_a^{-\ord_\Pi f}$; so
$|f(a_N)|=\vth_a^{-\ord_{\Pi_N}(f)/B}$ with $\Pi_N$ the conjugate place
$\varphi^{-N}\Pi$, which has residue field $\mathbb F'$.  The space of
elements of $\mathbb F'[C^{\mathrm{aff}}]$ of degree at most $D_t$ has an
$\mathbb F'$-basis $f_1,\dots,f_r$ with pairwise distinct orders $o_k$ at
$\Pi_N$, because the successive quotients of the order filtration embed into
the residue field $\mathbb F'$; and $|o_k|\le c_CD_t$, since the poles are
bounded by $D_tD_\infty$ and the number of zeros by the number of poles.
Write $G=\sum_k\sum_Jc_{kJ}f_kt^J$ with $c_{kJ}\in L$; by
Lemma~\ref{lem:B.1} applied over $L$, and the Gauss norm in $t$,
$\|G\|=\max_{k,J}|c_{kJ}|$.  Steps~1 and~2 of the proof of
Lemma~\ref{lem:3.3} (Appendix~\ref{sec:A}) apply verbatim with $K_0$ in
place of $\ki$, since the residue field of $\mathfrak L$ is $\kappa_{K_0}(\bar
\zeta)$ with $\kappa_{K_0}$ finite: so $S_k=\sum_Jc_{kJ}\zeta^{J/B}$ satisfies
$|S_k|=\max_J|c_{kJ}|$, using $L_0(D_z+1)\le B$.  Now
$G(\delta_N)=\sum_kS_kf_k(a_N)$.  Since $|S_k|=\max_J|c_{kJ}|$ with $c_{kJ}\in L$, the absolute values of the nonzero $S_k$ lie in the value group of $L$, which is $\vth_a^{(1/e_1)\mathbb Z}$.  If two nonzero terms $S_kf_k(a_N)$ and
$S_{k'}f_{k'}(a_N)$ with $k\ne k'$ had the same absolute value, then
$e_1(o_k-o_{k'})/B$ would be an integer, while $0<e_1|o_k-o_{k'}|\le
2e_1c_CD_t<B$.  So $|G(\delta_N)|=\max_k|S_k|\vth_a^{-o_k/B}$, which gives the
claim.
\end{proof}

For $C=\mathbb P^1$ with the marking $\theta$ this is a variant of Lemma~\ref{lem:3.3}.

\subsection{The isolated problem}
\label{sec:B.7}

\emph{Setting.}  Let $K_0,\zeta,\mathfrak L,L$ be as above, let $\mathcal M$
be the completion of an algebraic closure of $L$, and put $d=1+h$ and
$\delta_0=(a,\zeta)$.  Let $\eta$ be a finite tuple with coordinates in $L$
whose coordinates include those of $\delta_0$, with locus $X$ over
$\mathbb F$ of dimension $r$, and let $\delta(x)$ be the corresponding
coordinate projection, so $\delta(\eta)=\delta_0$.  Let $\Phi(x,T)$ be a
system with a regular parameter presentation on $X$ that is good along the
orbit at $\eta$, independent of $t$, and let $\mathcal P$ be a domain of Lemma~\ref{lem:B.4} over $K_0$ (in the application, the one built at $\xi$) whose seed coordinates are among the coordinates of $X$ and which contains $\eta$, so that the local continuation $x\mapsto g_x$, with the seed read off from the coordinates of $x$, is defined near $\eta$ over every complete perfect field containing $L$.  Assume that $y(\eta)=g_\eta(a)$ and that
$\eta$ is an isolated zero of $E(x)=y(x)-g_x(a)$ on the fixed-marking fibre
$X_{\delta_0}=\{x\in X:\delta(x)=\delta_0\}$, over $\mathcal M$.

\begin{proposition}\label{prop:B.10}
In this setting,
$r\ge d+\trdeg_{\mathcal M(\mathcal D)}\mathcal M(\mathcal D)(g_\eta)$.
\end{proposition}

\begin{proof}
Let $\cG$ be the completion of $\mathcal M(\mathcal D)$ for the Gauss norm,
put $D_{\mathcal M}=\trdeg_{\mathcal M(\mathcal D)}\mathcal M(\mathcal
D)(g_\eta)$ and $\mathfrak a=(\eta,T,t,g_\eta)\in\cG^{N'}$, and let
\[
  \mathfrak F(x,T,t,Y)=(x^{[Q]},T,t,\Phi(x,T)Y),\qquad
  S(x)=(x,\delta(x),y(x)).
\]
By Lemma~\ref{lem:B.4}(1)--(2) at $\eta$: the approximants $G_j$ of
$g_\eta$ have coefficients in $L$, are rational in $T$ of degree $O(j+1)$ with
normalized denominators whose values at $a$ and at every $a_i$ have inverse
at most $c^{j}$, and approximate $g_\eta$ to within $c^{j+1}\vth^{-Q^j}$ in
the Gauss norm, at $a$ and at every $a_i$.  The $N$-fold iterate
$\mathfrak F^N$ is rational of degree $O(Q^N)$, and its denominator
$\prod_{j<N}\Delta^{[j]}(x,a)$ has inverse at most $c^{O(Q^N)}$ at $S(\eta)$.

\emph{Step 1: two approximate loci.}  Apply Lemma~\ref{lem:3.12} to $\eta$
in $L$, with the closed set $X$, and to $\mathfrak a$ in $\cG$, with the
closed set $X\times\mathcal D\times\Aff^n$, with the same ultrafilter.  This
gives $\mathbb F$-irreducible $V_l\subseteq X$ and $W_l\subseteq X\times
\mathcal D\times\Aff^n$, of $\cU$-eventually constant dimensions $e$ and $w$,
and degrees at most $l^{c_V}$, $l^{c_W}$; each is cut out over $\mathbb F$ by
polynomials of degree at most its degree (Appendix~\ref{sec:A}).  All
statements below hold $\cU$-eventually.

\emph{Step 2: containment and dominance.}  An equation of $V_l$ of degree at
most $\deg V_l$ is negligible at $\eta$ by Lemma~\ref{lem:3.12}(i), hence
at $\mathfrak a$, hence vanishes on $W_l$ by Lemma~\ref{lem:3.12}(ii); so
$W_l\subseteq V_l\times\mathcal D\times\Aff^n$.
For either coordinate projection below, the closure of the image
has degree at most the degree of the source, by
\cite[Remark~2 and Lemma~2]{Hei83} applied componentwise to the
closed source. Indeed, for each irreducible geometric source
component a general complementary affine plane meets its image
closure in as many points as its degree, all in the image.
The plane can avoid the lower-dimensional complement of
a dense open subset contained in the image. Their nonempty
fibres are disjoint open and closed parts of the inverse cut on that
component, whose degree is at most the component degree by the
linear-section bound \cite[Remark~2(2)]{Hei83}, corrected in
\cite{Hei85}. Thus if the image closure is proper in the proposed
target, the bounded-degree equations and descent of
Appendix~\ref{sec:A} give an equation over $\mathbb F$
of degree at most the source degree which does not vanish
identically on that target.
In particular $\delta\colon V_l\to\mathcal D$ is dominant.
Otherwise such a polynomial $P$ of degree at most $\deg V_l$,
nonzero on $\mathcal D$, would vanish on $\delta(V_l)$, so $|P(a,\zeta)|$ would be negligible; but
writing $P=\sum_JP_J(T)t^J$ with some $P_J\ne0$ on $C^{\mathrm{aff}}$,
$|P(a,\zeta)|=\max_J|P_J(a)|\ge\vth_a^{-c_C\deg P}$, because $P_J(a)\ne0$
and the order of $P_J$ at $P_a$ is at most its number of poles.  The map
$W_l\to V_l\times\mathcal D$ is dominant: otherwise some $P(x,T,t)$ over
$\mathbb F$ of bounded complexity would vanish on $W_l$ and not on
$V_l\times\mathcal D$; writing $P=\sum_{k,J}P_{kJ}(x)e_kt^J$, some $P_{kJ}$ does
not vanish on $V_l$, while $\|P(\eta,T,t)\|=\max|P_{kJ}(\eta)|$ is negligible,
so every $P_{kJ}$ vanishes on $V_l$ by Lemma~\ref{lem:3.12}(ii).  Put
\[
  b=w-e-d,\qquad \nu=e-d;\qquad\text{then }b\ge0,\ \nu\ge0 .
\]

\emph{Step 3: invariance and the section.}  If $P$ is an equation of $W_l$
with coefficients in $\mathbb F$ and of bounded complexity, then $P(\mathfrak F(\mathfrak a))=\sigma(P(\mathfrak
a))$, because $P$ has coefficients in $\mathbb F$ and $\sigma g_\eta=
\Phi(\eta,T)g_\eta$; so $|P(\mathfrak F(\mathfrak a))|=|P(\mathfrak a)|^Q$ is
negligible, and after multiplication by $\Delta^{\deg P}$, which does not
vanish on $W_l$ (its Gauss norm at $\mathfrak a$ is a fixed positive number),
Lemma~\ref{lem:3.12}(ii) shows that $P\circ\mathfrak F$ vanishes on $W_l$.
So $\mathfrak F$ maps $W_l$ into itself, dominantly as in
Section~\ref{sec:B.5}.  Next let $P$ again be an equation of $W_l$
with coefficients in $\mathbb F$ and of bounded complexity, and substitute the approximant $G_l$: the rational
function $P(\eta,T,t,G_l)$ differs from $P(\mathfrak a)$ by a moderate
multiple of $c^{l+1}\vth^{-Q^l}$, so it has negligible Gauss norm; its
numerator has degree polynomial in $l$, so its value at $\delta_0$ is at most a
moderate multiple of its Gauss norm (evaluate a basis of monomials, as in
the proof of Lemma~\ref{lem:B.4}); and the denominator has moderate inverse
at $a$.  Since $G_l(a)$ is within $c^{l+1}\vth^{-Q^l}$ of $g_\eta(a)=y(\eta)$,
$|P(S(\eta))|$ is negligible, and Lemma~\ref{lem:3.12}(ii) gives
\begin{equation}\label{eq:B.9}
  \overline{\mathfrak F(W_l)}=W_l,\qquad S(V_l)\subseteq W_l .
\end{equation}

\emph{Step 4: one-iterate transfer.}  Let $U=l^{c_U}$, and let $B=Q^N$ be the
least power of $Q$ with $B>2e_1c_Cc_1U(l+1)$ and $B\ge L_0(U+1)$, where $c_1\ge2$ is such that $(c_1-1)(j+1)$ bounds the $T$-degrees of $\mathrm{Num}_j$ and of $h_H\widehat\Delta_{(j)}$; so $B$ is bounded by a polynomial
in $l$. For polynomials $P$ with coefficients in $\mathbb F$ we claim:
\begin{equation}\label{eq:B.10}
  \deg P\le U,\quad P\circ\mathfrak F^N\circ S\equiv0\ \text{on }V_l
  \quad\Longrightarrow\quad P\equiv0\ \text{on }W_l .
\end{equation}
Indeed, clearing the denominator of $\mathfrak F^N$, $P\circ\mathfrak F^N\circ
S$ becomes a polynomial over $\mathbb F$ of degree $O(BU)$ vanishing on $V_l$,
so its value at $\eta$ is negligible, and since the denominator has moderate
inverse at $\eta$, $|P(\mathfrak F^N(S(\eta)))|$ is negligible.  As
in~\eqref{eq:B.7},
\[
  \mathfrak F^N(S(\eta))=\bigl(\eta,\delta_N,g_\eta(a_N)\bigr)^{[B]},
\]
using $\delta_N^{[B]}=\delta_0$, $g_\eta(a_N)^{[B]}=\Phi_N(\eta,a)g_\eta(a)$ and
$y(\eta)=g_\eta(a)$.  Since $P$ has coefficients in $\mathbb F$,
$|P(\eta,\delta_N,g_\eta(a_N))|=|P(\mathfrak F^N(S(\eta)))|^{1/B}$ is
negligible.  Replace $g_\eta$ by $G_l$: the numerator $\mathrm{Num}$ of $P(\eta,T,t,G_l)$ over the denominator $(h_H\widehat\Delta_{(l)})^{\deg P}$ has $T$-degree at most $c_1U(l+1)$ and $t$-degree at most
$U$, and $|\mathrm{Num}(\delta_N)|$ is negligible, because the error and the
inverse denominator at $a_N$ are controlled uniformly in $N$.  By
Lemma~\ref{lem:B.9}, $\|\mathrm{Num}\|\le\vth_a|\mathrm{Num}(\delta_N)|$
is negligible, hence so is $\|P(\mathfrak a)\|$, and
Lemma~\ref{lem:3.12}(ii), in the uniform form given by~(U3) of
Appendix~\ref{sec:A}, gives~\eqref{eq:B.10}.

\emph{Step 5: the Hilbert count.}  For an $\mathbb F$-irreducible closed
$Z\subseteq\Aff^{n'}$ of dimension $e'$ and degree at most $\Delta$, let
$\mathrm{HF}_Z(H)$ be the dimension of the space of restrictions to $Z$ of
polynomials of degree at most $H$.  For every set $S$ of $e'+1$ coordinates
there is a nonzero relation among them on $Z$ of degree at most $\Delta$, an
equation of the closure of the projection; with a degree-compatible
monomial order, its leading monomial divides every monomial whose exponents
at the coordinates of $S$ are all at least $\Delta$.  So a standard monomial
has at most $e'$ exponents at least $\Delta$, and
\[
  \mathrm{HF}_Z(H)\le2^{n'}\Delta^{n'}(H+1)^{e'} .
\]
By~\eqref{eq:B.10}, $P\mapsto P\circ\mathfrak F^N\circ S$, with
denominators cleared, is injective from the restrictions of degree at most
$U$ to $W_l$ into the restrictions of degree $O(BU)$ to $V_l$, so
$\mathrm{HF}_{W_l}(U)\le2^{n'}l^{c_Vn'}(O(BU))^e$.  If $w\ge2e+1$, then $W_l$
has $2e+1$ coordinates algebraically independent on it, whose monomials give
$\mathrm{HF}_{W_l}(U)\ge U^{2e+1}/(2e+1)!$.  Since $B=O(Ul)$, this is impossible
once $c_U$ exceeds a constant depending only on $c_V$, $n'$ and $e$, which
are fixed before $c_U$ is chosen.  Hence $w\le2e$, that is,
\begin{equation}\label{eq:B.11}
  0\le b\le\nu .
\end{equation}

\emph{Step 6: a close point on the fixed-marking fibre.}  We show that there
is $\hat v\in V_l(\mathcal M)$ with $\delta(\hat v)=\delta_0$ and
$\|\hat v-\eta\|$ negligible.  Let $T_0$ be a nonconstant affine coordinate,
let $\beta(x)$ be the $d$ coordinates $(T_0,\zeta)$ of $\delta(x)$, and let
$z$ be the remaining coordinates of $x$, including the other marking
coordinates.  The coordinates of $\beta(\eta)=(T_0(a),\zeta)$ are
algebraically independent over $\Fbar$.  Each geometric component of $V_l$
maps dominantly to $\mathcal D$, the components being conjugate, and its
generic fibre over $\Fbar(\beta)$ has dimension $\nu$. Choose
$m=O(\log l)$ with $Q^m$ exceeding both $\deg V_l$ and the degree
of the following avoidance polynomial. Disjointness of the centre
$\{L=0\}$ at infinity from the parts at infinity of the projective
closures of the generic fibres suffices for finiteness of the
projection. The Chow forms give this avoidance condition with
degree polynomial in $\deg V_l$.  For an equidimensional affine variety
$V$ of dimension $\nu$, a Chow form of its projective closure is
multihomogeneous of degree $\deg V$ in each of $\nu+1$ groups of
variables, and it vanishes at given linear forms exactly when their common
zero set meets that closure \cite[arXiv v1, \S1.2.2, pp.~12--13]{KPS01}.
Taking the first form to be the hyperplane at infinity leaves a polynomial
of degree at most $\nu\deg V$ in the coefficients of $L_1,\dots,L_\nu$.
The generic fibres of the components of $V_l$ have total degree at most
$\deg V_l$: over an algebraic closure of $\Fbar(\beta)$ their union is the
intersection of $V_l$ with the linear space on which $\beta$ takes its
generic value, degree does not change when the algebraically closed ground
field is extended, and the B\'ezout inequality
\cite[arXiv v1, \S1.2.1]{KPS01} bounds the degree of that intersection by
$\deg V_l$.  So the product of their Chow forms has degree at most
$\nu\deg V_l$. Expanding the coefficients of
their product in an $\Fbar$-basis of $\Fbar(\beta)$, as in the proof of
Theorem~\ref{thm:3.10}, gives a nonzero polynomial over $\Fbar$ of at
most that degree whose nonvanishing ensures the avoidance. The grid
over $\mathbb F_{Q^m}$ therefore contains coefficients for linear
forms $L_1,\dots,L_\nu$ in $z$ making the projection finite on those
fibres. Because $\beta(\eta)$ is generic over $\Fbar$, the fibre
of $V_l$ over $\beta(\eta)$ is the base change of the generic
fibre, so the projection stays finite there and is surjective
onto $\Aff^\nu$. Its fibre over $(L_i(z(\eta)))_i$ is a nonempty
finite set $\{z'_1,\dots,z'_s\}$, with $s\le\deg V_l$ by the
closed linear-section bound of Appendix~\ref{sec:A}.
Choose one more linear form $L_*$ over $\mathbb F_{Q^m}$ such that
$|L_*(z'_i-z(\eta))|=\|z'_i-z(\eta)\|$ for all $i$.
For each $z'_i\ne z(\eta)$ the reduction of
$(z'_i-z(\eta))/\lambda_i$, with $|\lambda_i|=\|z'_i-z(\eta)\|$,
is nonzero. The resulting linear vanishing condition excludes
at most a $1/Q^m$ fraction of the coefficient grid, even over
an extension of the residue field. Since $s<Q^m$, some coefficient
vector avoids every such condition. The image of the generic fibre under
$(L_1,\dots,L_\nu,L_*)$ is a closed hypersurface; by integrality of $L_*$ over
$\Fbar(\beta)[L_1,\dots,L_\nu]$ its equation can be written
$\Psi(\beta,L,L_*)=c(\beta)L_*^{m'}+\dots$, with $c$ a nonzero polynomial in
$\beta$ alone, $\Psi$ over $\mathbb F_{Q^m}$, and degree polynomial in $l$.
Then $\Psi(\beta(x),L(z),L_*(z))$ vanishes on $V_l$, so its value at $\eta$ is
negligible by Lemma~\ref{lem:3.12}(i); and $|c(T_0(a),\zeta)|\ge
\vth_a^{-c_C\deg c}$ as in Step~2.  Writing
$\Psi(\beta(\eta),L(z(\eta)),Z)=c\prod_i(Z-\rho_i)$, some root $\rho_i$ is
negligibly close to $L_*(z(\eta))$; every root is $L_*(z'_j)$ for some $j$,
because the image of the finite fibre is the zero set of $\Psi$; and by the
choice of $L_*$, $\|z'_j-z(\eta)\|$ is negligible.  Finally the other marking
coordinates take only finitely many values over $T_0=T_0(a)$ on $X$, at
mutual distances bounded below, so negligible closeness forces equality;
thus $\hat v=(\beta(\eta),z'_j)$ satisfies $\delta(\hat v)=\delta_0$.

\emph{Step 7: two rank witnesses.}  Apply Lemma~\ref{lem:B.6} to
$(V_l,\mathcal D,W_l)$; the vertical dimension is $b$, so $c_0=n-b$, and $J$,
$H$, the rows $P_\lambda$ and the minor $\mu_W$ have degrees polynomial in $l$.
By~\eqref{eq:B.10}, applied with $U\ge\deg\mu_W$, there is $N_1$ with
$Q^{N_1}$ polynomial in $l$ such that $\mu_W$ does not vanish on $\mathfrak
F^{N_1}(S(V_l))$.  The polynomials
\[
  \mathcal P_\lambda(x,Z)=P_\lambda\bigl(x^{[Q^{N_1}]},\delta(x),
  \Phi_{N_1}(x,\delta(x))^{\langle J\rangle}Z\bigr),
\]
with denominators cleared, have bounded complexity, and their Jacobian in
$Z$ at $y(x)^{\langle J\rangle}$ has, by Cauchy--Binet, a $c_0$-minor $\nu_V$,
in the columns outside a set $I$ of $b$ coordinates, that does not vanish on
$V_l$; by Lemma~\ref{lem:3.12}(iii), $|\nu_V(\eta)|^{-1}$ is moderate.  Some
maximal minor $\mathrm m$ of the coefficient rows of the $P_\lambda$ does not
vanish on $V_l\times\mathcal D$; expanding it as $\sum\mathrm m_{kJ}(x)e_kt^J$,
some $\mathrm m_{kJ}$ does not vanish on $V_l$, so $\|\mathrm
m(\eta,T,t)\|^{-1}$ is moderate.  A polynomial of degree at most $l^{c}$ with
coefficients of absolute value at most $1$ is Lipschitz with constant
$\vth^{l^{c'}}$ on the box, so there is $c_3$ such that, with
$\gamma_l=\vth^{-l^{c_3}}$, both bounds persist, up to a factor $2$, for all
$v$ with $\|v-\eta\|\le\gamma_l$; we also take $\gamma_l$ smaller than the
radius $\rho_{\mathcal P}$ of Lemma~\ref{lem:B.4}(0).

\emph{Step 8: exact zeros at actual points.}  Let $v\in V_l(\mathcal M)$ with
$\delta(v)=\delta_0$ and $\|v-\eta\|\le\gamma_l$.  The rows
$P_\lambda(x,T,t,Y^{\langle J\rangle})$ vanish on $W_l$, so their values at
$\mathfrak a$ are negligible, and
$\|P_\lambda(v,T,t,g_v^{\langle J\rangle})\|$ is at most that plus
$\vth^{l^{c}}\|v-\eta\|$, by the Lipschitz bound of
Lemma~\ref{lem:B.4}(1).  With the moderate inverse of $\mathrm m$, $\alpha_v$
is at most a moderate multiple of this, while the separation of
Lemma~\ref{lem:B.7} is at least $\max(1,M_0)^{-JH/(Q-1)}\ge
\vth^{-l^{c''}}$.  Lemma~\ref{lem:B.7} applies at $v$: the rows have
full rank at $v$ and at $v^{[Q]}$ (by the witness $\mathrm m$ and
$\|\mathrm m(v^{[Q]},T,t)\|=\|\mathrm m(v,T,t)\|^Q$), $W_l$ is
$\mathfrak F$-invariant by Step~3, and $\Phi(v,T)$ is invertible.  Choosing
$c_3$ large enough, $\alpha_v=0$.  So $P_\lambda(v,T,t,g_v^{\langle
J\rangle})=0$ for all $\lambda$, and as in Section~\ref{sec:B.5} the
$\mathcal P_\lambda(v,Z)$ vanish at $Z=g_v(a)^{\langle J\rangle}$.  They also
vanish at $Z=y(v)^{\langle J\rangle}$, by~\eqref{eq:B.9} and invariance.

\emph{Step 9: the small-error coordinates.}  Lemma~\ref{lem:B.8}, with
the pivot block of Step~7, whose inverse is moderate, gives $M_l\le
\vth^{l^{c}}$ and, after shrinking $\gamma_l$ on the same scale so that
$M_l\|E(v)\|^J<1$,
\begin{equation}\label{eq:B.12}
  \|E(v)\|\le M_l\|E_I(v)\|\qquad(v\in V_l,\ \delta(v)=\delta_0,\
  \|v-\eta\|\le\gamma_l),\qquad |I|=b .
\end{equation}

\emph{Step 10: finiteness and membership.}  By isolation and
Theorem~\ref{thm:3.11}(b) there are $\rho_0,B_0,C_0$, independent of $l$,
with $\|x-\eta\|^{B_0}\le C_0\|E(x)\|$ for $x\in X_{\delta_0}$ with
$\|x-\eta\|\le\rho_0$: the coordinates $x_i-\eta_i$ have a power in the ideal
generated by the $E_j$ in the affinoid algebra of a neighbourhood on which
$\eta$ is the only zero.  Take $\gamma_l\le\rho_0$, choose
$\varepsilon_l=\vth^{-l^{c_4}}$ with $C_0M_l\varepsilon_l<\frac12\gamma_l^{B_0}$,
and let
\[
  \mathcal U_l=\bigl\{v\in V_l^{\mathrm{an}}:\ \delta(v)=\delta_0,\
  \|v-\eta\|\le\gamma_l,\ \|E_I(v)\|\le\varepsilon_l\bigr\}.
\]
On $\mathcal U_l$, $\|v-\eta\|^{B_0}\le C_0M_l\varepsilon_l<\frac12
\gamma_l^{B_0}$, so the rescaled coordinates $u_i=(v_i-\eta_i)/\gamma_l$ have
supremum norm at most $2^{-1/B_0}<1$.  The map
$E_I/\varepsilon_l\colon\mathcal U_l\to\mathbb B^b$ is finite: present the
affinoid algebra of $\mathcal U_l$ as a quotient of
$\mathcal M\langle w_1,\dots,w_b,u_1,\dots,u_k\rangle$, with $w=E_I/\varepsilon_l$;
by Theorem~\ref{thm:3.11}(c) there are $m'$ and series $f_i$ of Gauss norm
at most $\lambda<1$ with $u_i^{m'}\equiv f_i$ modulo the ideal; replacing
$u_i^{m'}$ by $f_i$ writes every series of norm at most $1$, modulo the ideal,
as an element of $\sum_{\alpha\in[0,m')^k}\mathcal M\langle w\rangle u^\alpha$
plus a series of norm at most $\lambda$, and iterating, the affinoid algebra
is generated over $\mathcal M\langle w\rangle$ by finitely many monomials.
The fibre $V_l\cap\{\delta=\delta_0\}$ is the base change of the generic fibre
of $V_l\to\mathcal D$, because $\delta_0$ is generic over $\mathbb F$, so it is
equidimensional of dimension $\nu$, and its analytic local ring at $\hat v$ is
equidimensional of dimension $\nu$ by the completed local ring argument in the lower bound of
Appendix~\ref{sec:B.5}, over $\mathcal M$ at $\hat v$; the point $\hat v$ lies in $\mathcal U_l$
with all inequalities strict, since $\|\hat v-\eta\|$ and
$\|E_I(\hat v)\|\le\|E(\hat v)-E(\eta)\|$ are negligible.  By
Theorem~\ref{thm:3.11}(d) there is an irreducible component $Z$ of
$\mathcal U_l$ through $\hat v$ of dimension at least $\nu$. The closed-image
formula following Theorem~\ref{thm:3.11}, applied to the restriction
to $Z$, gives
\[
  \nu\le\dim Z=\dim\operatorname{im}(Z)\le b\le\nu ,
\]
where the last inequality is~\eqref{eq:B.11}. The image is all of
$\mathbb B^b$, since the Tate algebra in $b$ variables is a domain
of dimension $b$. So some $v_0\in\mathcal U_l$ has $E_I(v_0)=0$, hence
$E(v_0)=0$ by~\eqref{eq:B.12}, hence $v_0=\eta$ by isolation.  (If $b=0$,
\eqref{eq:B.12} says $E=0$ near $\eta$ on the fibre, and $\hat v=\eta$.)  So
$\eta\in V_l$; as $\eta$ is generic on $X$ and $V_l\subseteq X$, $V_l=X$ and
$e=r$.

\emph{Step 11: conclusion.}  By~\eqref{eq:B.9}, $S(\eta)\in W_l$, and by
invariance $\mathfrak F^N(S(\eta))\in W_l$ for all $N$, the denominators being
nonzero by goodness.  Fix $l$ in the ultrafilter set and an equation $P$ of
$W_l$.  As in Step~4, $P(\eta,\delta_N,g_\eta(a_N))=0$ for every $N$.  With
the approximants $G_{\lfloor N/2\rfloor}$, the numerator of $P(\eta,T,t,G_{\lfloor N/2\rfloor})$ over $(h_H\widehat\Delta_{(\lfloor N/2\rfloor)})^{\deg P}$ has $T$-degree $O(N)$ and fixed $t$-degree,
and its value at $\delta_N$ tends to $0$; by Lemma~\ref{lem:B.9} its Gauss
norm tends to $0$, so $P(\mathfrak a)=0$.  Thus $W_l$ contains the locus of
$\mathfrak a$, whose dimension is
$r+d+\trdeg_{\mathbb F(\eta)(\mathcal D)}\mathbb F(\eta)(\mathcal D)(g_\eta)\ge
r+d+D_{\mathcal M}$.  With $w\le2e=2r$ this gives $r\ge d+D_{\mathcal M}$.
\end{proof}

\subsection{Reduction to the isolated problem}
\label{sec:B.8}

Let $X_0$ be an algebraic locus over $\mathbb F$ containing $\xi$, with a
regular parameter presentation, and put
\[
  h_0=\dim_\xi\{x\in(X_0)_a^{\mathrm{an}}:E(x)=0\}.
\]
We prove $\dim X_0\ge1+D+h_0$, which is~\eqref{eq:4.4}.

\emph{Step 1: the parameter domain.}  Let $\mathcal P$, $K_0$ and the seed
coordinates $w$, $j_0$ in number, be as in Lemma~\ref{lem:B.4} for $X_0$,
and $P_0=(\xi,w_0)$.  The conditions (P1)--(P4) define a rational domain over
$K_0$, whose affinoid algebra $\mathcal O(\mathcal P)$ is generated by the
rescaled coordinates and one inverse or quotient coordinate for each
condition.  Let $\mathcal Y_0\subseteq\mathcal P$ be the analytic subset defined
over $K_0$ by the equations of $X_0$, by setting the marking coordinates equal
to those of $a$ (which lie in $c\subseteq K_0$), and by
$y(x)=g_{x,w}(a)$; its algebra is a quotient $\mathcal O(\mathcal Y_0)$ of
$\mathcal O(\mathcal P)$.  Over $\Ci$, on the neighbourhood of $P_0$ where $\|x-\xi\|\le\rho_{\mathcal P}$
and $\|w-w_0\|\le\min(\rho_{\mathcal P},\vth^{-L})$, one has
$g_{x,w}=g_{x,w_0}=g_x$ by Lemma~\ref{lem:B.4}(0) and~(3); so there
$\mathcal Y_0$ is the product of the incidence of $X_0$ with a ball in the
$w$-coordinates, and its local dimension at $P_0$ is $h_0+j_0$.

\emph{Step 2: a component.}  Let $\mathfrak q_*$ be the kernel of evaluation
at $P_0$ on $\mathcal O(\mathcal Y_0)$, a prime ideal.  We claim that some
minimal prime $\mathfrak P\subseteq\mathfrak q_*$ has
$h:=\dim\mathcal O(\mathcal Y_0)/\mathfrak P\ge h_0+j_0$.  The minimal primes
not contained in $\mathfrak q_*$ contain an element not vanishing at $P_0$,
so they do not meet a neighbourhood of $P_0$; hence the germ of
$\mathcal Y_0\otimes\Ci$ at $P_0$ lies in the union of the
$V(\mathfrak P')\otimes\Ci$ with $\mathfrak P'\subseteq\mathfrak q_*$
minimal.  For each such $\mathfrak P'$, the quotient
$\mathcal O(\mathcal Y_0)/\mathfrak P'$ is a nonzero affinoid domain.
A finite injection $T_{h'}\to\mathcal O(\mathcal Y_0)/\mathfrak P'$ over $K_0$
(Theorem~\ref{thm:3.11}(a)) stays finite after completed base change to
$\Ci$, so $\dim(\mathcal O(\mathcal Y_0)/\mathfrak P'\widehat\otimes\Ci)\le h'$,
and local dimensions are bounded by the dimension of any affinoid
neighbourhood (Theorem~\ref{thm:3.11}(d)).  So $h_0+j_0\le\max h'$.

\emph{Step 3: normalization and the Gauss point.}  Let $\mathcal
Y=\operatorname{Sp}(\mathcal O(\mathcal Y_0)/\mathfrak P)$, an integral
affinoid of dimension $h$.  Its algebra is nonzero since $\mathfrak P$ is
prime.  By Theorem~\ref{thm:3.11}(a) there is a finite injection
$T_h=K_0\langle Z_1,\dots,Z_h\rangle\to\mathcal O(\mathcal Y)$ whose
coordinates $Z_i$ are polynomials in the presentation coordinates.
Let $\mathfrak L$ be the common Gauss completion of $\Frac T_h$ and
$K_0(Z)$: polynomials are dense in $T_h$ and inversion is continuous
on nonzero elements. Let $\zeta=(Z_1,\dots,Z_h)$ be the Gauss point,
and $\mathcal M$ the completion of an
algebraic closure of $\mathfrak L$.  The field $\Frac\mathcal O(\mathcal Y)$ is
finite over $\Frac T_h$; choose an embedding into $\mathcal M$ over
$\Frac T_h$.  This gives an injective ring homomorphism
\begin{equation}\label{eq:B.13}
  \iota\colon\mathcal O(\mathcal Y)\hookrightarrow\mathcal M,\qquad
  |\iota(f)|\le|f|_{\sup},
\end{equation}
where the bound holds because $f$ has a minimal polynomial
$f^m+c_1f^{m-1}+\dots+c_m$ over $\Frac T_h$ with $c_i\in T_h$, $T_h$ being
integrally closed; by lying over, every root of its specialization at a point
of the unit polydisc is a value of $f$, so $\|c_i\|\le|f|_{\sup}^i$, and
$|\iota(f)|\le\max_i\|c_i\|^{1/i}\le|f|_{\sup}$.  Let $p_*=(x_*,w_*)$ be the
point of $\mathcal Y(\mathcal M)$ with presentation coordinates $\iota(\cdot)$;
it satisfies (P1)--(P4), the equations of $X_0$, has marking $a$, and
$y(x_*)=g_{x_*,w_*}(a)$.  Let $L$ be the field generated over $\mathfrak L$ by
the coordinates of $p_*$; it is a finite extension of $\mathfrak L$.

Let $\eta$ be the tuple consisting of $x_*$, $w_*$, the finitely many
Teichm\"uller constants $\tau_k$ of (P2) and scalars of the presentation, and
$\zeta$.  Let $X$ be its locus over $\mathbb F$, $r=\dim X$, and $\delta(x)$
the projection to the marking coordinates and the $\zeta$-coordinates, so
$\delta(\eta)=(a,\zeta)=\delta_0$ and $d=1+h$.  The $\tau_k$ and the scalars
are algebraic over $\mathbb F(a)$, and $\zeta$ is a polynomial in the
presentation coordinates, which are rational in $(x_*,w_*)$ over the field
they generate; since $x_*\in X_0$,
\begin{equation}\label{eq:B.14}
  r\le\dim X_0+j_0 .
\end{equation}

\emph{Step 4: the hypotheses of the isolated problem.}  The system and its
presentation are those of $X_0$, pulled back to $X$; goodness at $\eta$ and the
estimates of Lemma~\ref{lem:B.4} hold because $p_*$ satisfies (P1)--(P4);
by Lemma~\ref{lem:B.4}(0) the points of $X_{\delta_0}$ near $\eta$ lie in
the domain.  It remains to show that $\eta$ is an isolated zero of $E$ on
$X_{\delta_0}$.  Let $v'\in X_{\delta_0}(\mathcal M)$ be close to $\eta$ with
$E(v')=0$, and let $p=(x(v'),w(v'))$.  (a) By Lemma~\ref{lem:B.4}(0),
$p\in\mathcal P(\mathcal M)$.  (b) The $\tau$- and scalar coordinates of $v'$
are roots of fixed polynomials, whose distinct roots are at mutual distance
bounded below, so they equal those of $\eta$; hence the relation expressing
$\zeta$ in the presentation coordinates gives $Z(p)=\zeta$.  (c) The point
$p$ lies in $\mathcal Y_0$, since $x(v')$ satisfies the equations of $X_0$, has
marking $a$, and $E(v')=0$.  Let $\gamma_*$ be an element of the product of
the minimal primes of $\mathcal O(\mathcal Y_0)$ other than $\mathfrak P$, not
in $\mathfrak P$; then $\iota(\gamma_*)\ne0$, so $\gamma_*(p)\ne0$ for $p$ close
to $p_*$, and since $(g\gamma_*)^k=0$ for every $g\in\mathfrak P$ and some $k$,
every $g\in\mathfrak P$ vanishes at $p$.  So $p\in\mathcal Y(\mathcal M)$ lies
in the fibre of the finite map $\mathcal Y\to\mathbb B^h$ over $\zeta$, which
is finite, because each presentation coordinate satisfies a monic equation
over $T_h$.  As $v'$ is determined by $p$ and the constants, $\eta$ is
isolated.

\emph{Step 5: the functional rank does not go down.}  Choose coordinates
$i_1,\dots,i_D$ with $g_{\xi,i_1},\dots,g_{\xi,i_D}$ algebraically independent
over $\Ci(C)$.  For $H\ge0$ let $\mathfrak M_H$ be the finite set of products
$e_kg^\mu$ with $k\le H$ and $|\mu|\le H$, $g^\mu=\prod_sg_{i_s}^{\mu_s}$.
At $P_0$ the elements of $\mathfrak M_H$ are $\Ci$-linearly independent.  By
Lemma~\ref{lem:B.4}(1), their coordinates are analytic functions on
$\mathcal P$, that is, elements of $\mathcal O(\mathcal P)$, and finitely many
linearly independent null sequences are already independent on a finite set
of coordinates; so some finite minor $\Delta_H$ of the coordinate matrix
satisfies $\Delta_H(P_0)\ne0$.  Then $\Delta_H\notin\mathfrak q_*\supseteq
\mathfrak P$, so $\iota(\Delta_H)\ne0$ by~\eqref{eq:B.13}, and
$\mathfrak M_H$ evaluated on $g_{p_*}$ is $\mathcal M$-linearly independent.
Since this holds for all $H$, the $g_{p_*,i_s}$ are algebraically independent
over $\mathcal M(C)$, and also over $\mathcal M(\mathcal D)=\mathcal
M(C)(t_1,\dots,t_h)$, because they do not involve $t$ and the $t$-monomials
are linearly independent over $\cG_{\mathcal M}(C)$.  Hence
\begin{equation}\label{eq:B.15}
  \trdeg_{\mathcal M(\mathcal D)}\mathcal M(\mathcal D)(g_\eta)\ge D .
\end{equation}

\emph{Step 6: conclusion.}  Proposition~\ref{prop:B.10}, with
\eqref{eq:B.14}, Step~2 and~\eqref{eq:B.15}, gives
\[
  \dim X_0+j_0\ge r\ge1+h+D\ge1+h_0+j_0+D,
\]
so $\dim X_0\ge1+D+h_0$.

\subsection{End of the proof of Theorem~A}
By Lemma~\ref{lem:B.3} the true locus $X$ carries a regular parameter
presentation, so~\eqref{eq:4.4} with $X_0=X$ gives $m\ge1+D+p_0$, where
$p_0=\dim_\xi\cI$ is the largest dimension of a local irreducible component of
$\cI$ at $\xi$.  By~\eqref{eq:B.8} every such component has dimension at
least $m-1-D$.  Hence every local irreducible component of $\cI$ at $\xi$ has
dimension exactly $m-1-D$, and $m=1+D+p_0$.  The germ statement was proved in
Section~\ref{sec:B.5}.  \qed

\emph{Where the hypotheses are used.}  Goodness of the marking is used in
Lemma~\ref{lem:B.3}, in the lower bounds (P3) and~\eqref{eq:B.2}, and
in~\eqref{eq:B.7}; genericity of the marking over $\mathbb F$ in
Lemmas~\ref{lem:B.3}, \ref{lem:B.5} and~\ref{lem:B.9} and in
Steps~2 and~6 of the isolated problem; the regular parameter presentation of
$X_0$ in the construction of $\mathcal P$.  Theorem~\ref{thm:3.9} enters
through Lemmas~\ref{lem:3.12} and~\ref{lem:B.6},
Theorem~\ref{thm:3.10} through Lemma~\ref{lem:B.6}, and
Theorem~\ref{thm:3.11} in Step~10 of the isolated problem and Steps~2--4
above.  In the application to Theorem~\ref{thm:C} (Section~\ref{sec:6}),
$C=\mathbb P^1$, $\mathbb F=\Fq$, the base field of every affinoid is a finite extension of $\ki$, a completed Gauss field over one or a finite extension of such a field, or $\Ci$ or $\mathcal M$, and the fields to
which Theorems~\ref{thm:3.9} and~\ref{thm:3.10} are applied are
$\Fq$ and algebraic closures of function fields over $\Fq$; the hypotheses of
the three cited statements hold in each case.

\section{Proof of \texorpdfstring{Proposition~\ref{prop:6.2}}{the Kummer input}}
\label{sec:C}

Throughout, $L=\Ci((t))$, $\sigma$ is the coefficientwise $q$-th power on
$L$, which fixes $t$, $B=\Ci(t)\subseteq L$, and $a=t-\theta$.  For $u\in\Ci$,
$f_u=\sum_{i\ge0}\eC(u/\theta^{i+1})t^i$, and $\sigma f_u=af_u+\eC(u)$
(Section~\ref{sec:1.2}).  The proof of~(a) has three parts: an
abstract statement about semi-invariants over a difference field, its
application over $B$, and a computation with the Carlitz exponential.  The
transcendence of a number is not used; the period $\pit$ enters only through
$\eC(\pit)=0$.

\subsection{Semi-invariants over a difference field of characteristic \texorpdfstring{$p$}{p}}

Let $B$ be any field of characteristic $p$ with a ring endomorphism $\sigma$,
let $a\in B^\times$, $n\ge0$ and $b\in B^n$, and write $B^\sigma$ for the fixed
field.  Say that $(B,\sigma,a)$ satisfies \emph{(NC)} if $a^r\sigma(h)=a^sh$
with $r\ne s$ in $\mathbb N$ and $h\in B$ forces $h=0$.  Let $\theta_b$ be the
ring endomorphism of $B[X_1,\dots,X_n]$ equal to $\sigma$ on $B$ with
$\theta_b(X_i)=aX_i+b_i$, and say that $b$ satisfies \emph{Rel} if there are
$e\ge0$, $c\in(B^\sigma)^n\smallsetminus\{0\}$ and $h\in B$ with
\begin{equation}\label{eq:C.1}
  \textstyle\sum_ic_ib_i^{p^e}=\sigma(h)-a^{p^e}h .
\end{equation}
For $G\in K[X]$ ($K$ a commutative ring) and $1\le i\le n$ let $\tau_iG\in
K[X][Y]$ be $G$ with $X_i$ replaced by $X_i+Y$, and $\partial_{i,j}G$ the
coefficient of $Y^j$.  Then $\partial_{i,0}G=G$; for $j\ge1$,
$\partial_{i,j}G$ is $0$ or of degree $\le\deg G-j$; over $B$,
$\partial_{i,j}(\theta_bG)=a^j\theta_b(\partial_{i,j}G)$, since the ring map
equal to $\theta_b$ on $B[X]$ with $Y\mapsto aY$ intertwines $\tau_i$ with
$\theta_b$; and substituting $X_i\mapsto0$, $Y\mapsto X_i$ in $\tau_iG$
returns $G$.  Consequently, if $\tau_iG=G+h_i(Y)$ with $h_i\in K[Y]$ for every
$i$, then $G=G(0)+\sum_ih_i(X_i)$ (substitute successively $X_1=\dots=X_k=0$).
If $(X+Y)^d=X^d+Y^d$ in $K[X,Y]$ for a field $K$ of characteristic $p$, then
$d$ is a power of $p$: writing $d=p^em$ with $p\nmid m$, the coefficient of
$X^{p^e}Y^{p^e(m-1)}$ in $(X^{p^e}+Y^{p^e})^m$ is $m\ne0$.

\begin{lemma}\label{lem:C.1}
Assume \textup{(NC)}.  If $F\in B[X]\smallsetminus B$ and
$a^m\theta_b(F)=a^wF$ for some $m,w\in\mathbb N$, then $b$ satisfies Rel.
\end{lemma}

\begin{proof}
Among all $(G,m',w')$ with $G\in B[X]\smallsetminus B$ and
$a^{m'}\theta_b(G)=a^{w'}G$ choose one with $\deg G$ minimal.  For $j\ge1$,
$a^{m'+j}\theta_b(\partial_{i,j}G)=a^{m'}\partial_{i,j}(\theta_bG)=
a^{w'}\partial_{i,j}G$, so by minimality $\phi_{i,j}:=\partial_{i,j}G\in B$, and
then $a^{m'+j}\sigma(\phi_{i,j})=a^{w'}\phi_{i,j}$; by (NC),
$\phi_{i,j}=0$ unless $m'+j=w'$, in which case $\phi_{i,j}\in B^\sigma$.  If
$w'\le m'$ all $\phi_{i,j}$ vanish, so $G=G(0)\in B$, a contradiction; so
$d:=w'-m'\ge1$, and with $c_i=\phi_{i,d}\in B^\sigma$ we get
$G=g_0+\sum_ic_iX_i^d$ with $g_0\in B$ and $c\ne0$.  Comparing $\tau_iG$ for
$c_i\ne0$ with $G+c_iY^d$ gives $(X_i+Y)^d=X_i^d+Y^d$, so $d=p^e$.  Now
$\theta_b(G)=\sigma(g_0)+\sum_ic_ib_i^{p^e}+a^{p^e}\sum_ic_iX_i^{p^e}$ and
$\theta_b(G)=a^{p^e}G$; comparing constant terms, \eqref{eq:C.1} holds with
$h=-g_0$.
\end{proof}

\begin{lemma}\label{lem:C.2}
Assume \textup{(NC)}.  Let $E\supseteq B$ be an integral domain with an
endomorphism extending $\sigma$, also written $\sigma$, and let
$\omega,f_1,\dots,f_n\in E$ with $\omega\ne0$, $\sigma\omega=a\omega$ and
$\sigma f_i=af_i+b_i$.  If $\omega,f_1,\dots,f_n$ are algebraically dependent
over $B$, then $b$ satisfies Rel.
\end{lemma}

\begin{proof}
Let $\Sigma$ be the endomorphism of $R=B[X_0,X_1,\dots,X_n]$ equal to $\sigma$
on $B$ with $\Sigma X_0=aX_0$ and $\Sigma X_i=aX_i+b_i$, and $I\ne0$ the
kernel of $X_0\mapsto\omega$, $X_i\mapsto f_i$.  Evaluation intertwines $\Sigma$
and $\sigma$, so $\Sigma(I)\subseteq I$.  The image under $\Sigma$ of
$X_0^mX^\mu$ is $a^{m+|\mu|}X_0^mX^\mu$ plus a combination of $X_0^mX^\nu$ with
$\nu\le\mu$, $\nu\ne\mu$.  Order exponents lexicographically and take $P\in
I\smallsetminus\{0\}$ whose largest exponent $(m_0,\mu_0)$ is minimal, with
coefficient $1$ there; with $w=m_0+|\mu_0|$, $\Sigma(P)-a^wP\in I$ has smaller
exponents, so $\Sigma(P)=a^wP$.  Write $P=\sum_mX_0^mP^{(m)}$ with
$P^{(m)}\in B[X_1,\dots,X_n]$; then $a^m\theta_b(P^{(m)})=a^wP^{(m)}$ for every
$m$.  If some $P^{(m)}\notin B$, Lemma~\ref{lem:C.1} applies.  Otherwise
$a^m\sigma(P^{(m)})=a^wP^{(m)}$ gives $P^{(m)}=0$ for $m\ne w$ by (NC), so
$P=P^{(w)}X_0^w$ and $0=P^{(w)}\omega^w$, impossible.
\end{proof}

\subsection{The base field \texorpdfstring{$\Ci(t)$}{C(t)}}

\needspace{5\baselineskip}
\begin{lemma}\label{lem:C.3}
\leavevmode
\begin{enumerate}[label=(\alph*)]
\item If $P,R,N\in\Ci[t]$, $P,R$ are coprime, $R$ is monic and
$\sigma(P)R=\sigma(R)N$, then $\sigma(R)=R$ and $N=\sigma(P)$.
\item $B^\sigma=\Fq(t)$.
\item $(B,\sigma,a)$ satisfies \textup{(NC)}.
\item If $x\in B$ and $\sigma(x)-ax\in\Ci[t]$, then the monic reduced
denominator of $x$ lies in $\Fq[t]$.
\item If $b\in B^n$ satisfies Rel, then there are
$c\in\Fq[t]^n\smallsetminus\{0\}$ and $h\in B$ with
$\sum_ic_i(t)b_i=\sigma(h)-(t-\theta)h$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) $\sigma(P)$ and $\sigma(R)$ are coprime, as $\sigma$ applied to a B\'ezout
identity shows, so $\sigma(R)\mid R$; both are monic of the same degree.
(b) is the second statement of Lemma~\ref{lem:3.6}.  (c) Let $x=P/R\ne0$ be in
reduced form.  If $\sigma(x)=a^mx$ with $m\ge1$, then
$\sigma(P)R=\sigma(R)a^mP$, and (a) gives $\sigma(P)=a^mP$, impossible by
degrees; if $a^m\sigma(x)=x$ with $m\ge1$, apply this to $1/x$.  (d) With
$\rho=\sigma(x)-ax$, $\sigma(P)R=\sigma(R)(aP+\rho R)$; apply (a) and
Lemma~\ref{lem:3.6}.  (e) First reduce $e$ to $0$.  Every $x\in B$ can be
written $x=\sum_{j<p}t^jx_j^p$ with $x_j\in B$: write $x=PR^{p-1}/R^p$ and
take $p$-th roots of the coefficients of $PR^{p-1}$ in residue classes of
exponents modulo $p$, $\Ci$ being perfect; and $\sum_{j<p}t^jz_j^p=0$ in $L$
forces every $z_j=0$, since the nonzero terms have $t$-orders in distinct
classes modulo $p$.  If~\eqref{eq:C.1} holds with $e\ge1$, write
$c_i=\sum_jt^jc_{ij}^p$ and $h=\sum_jt^jh_j^p$; then
$y_j=\sum_ic_{ij}b_i^{p^{e-1}}-\sigma(h_j)+a^{p^{e-1}}h_j$ satisfies
$\sum_jt^jy_j^p=0$, since $\sigma$ fixes $t$ and $a^{p^e}=(a^{p^{e-1}})^p$; so
every $y_j=0$, and similarly $\sigma(c_{ij})=c_{ij}$.  Choosing $j$ with
$(c_{ij})_i\ne0$ gives~\eqref{eq:C.1} with $e-1$.  With $e=0$, $c_i\in
B^\sigma=\Fq(t)$; multiply by a common denominator in $\Fq[t]$, which $\sigma$
fixes.
\end{proof}

\subsection{The Carlitz step}

We use: $|D_m|=\vth^{mq^m}$, so for $|z|\le1$ the terms $z^{q^m}/D_m$ with
$m\ge1$ have absolute value at most $\vth^{-q}|z|$, and $|\eC(z)|=|z|$;
hence, for $u\ne0$, the coefficient $\eC(u/\theta^{i+1})$ of $f_u$ has absolute
value $|u|\vth^{-(i+1)}$ for all large $i$, $f_u$ lies in the Tate algebra
$\Tate$ of power series converging on $|t|\le1$, and $f_u\ne0$.  Also
$f_{u+v}=f_u+f_v$, $f_{cu}=cf_u$ for $c\in\Fq$, $f_{\theta u}=tf_u+\eC(u)$,
and so, by induction on the degree, for $\alpha\in\Fq[t]$ there is
$r\in\Ci[t]$ with $f_{\alpha(\theta)u}=\alpha(t)f_u+r$.

\begin{lemma}[window lemma]
\label{lem:C.4}
If $\lambda\in\Fq[[t]]$, $g\in\Tate\smallsetminus\{0\}$ and $\lambda g\in\Tate$,
then $\lambda\in\Fq(t)$.
\end{lemma}

\begin{proof}
Write $g=\sum\beta_jt^j$, $\lambda=\sum c_mt^m$ and $\lambda g=\sum\alpha_Nt^N$.
Let $\mathsf M=\max_j|\beta_j|$ and $J$ the last index with $|\beta_J|=\mathsf
M$; choose $N_0\ge J$ with $|\alpha_N|<\mathsf M$ for $N\ge N_0$.  The set
$W$ of $w\in\Fq^{J+1}$ with $|\sum_{j\le J}\beta_jw_j|<\mathsf M$ is an
$\Fq$-subspace not containing the $J$-th basis vector, so some nonzero
$(\ell_0,\dots,\ell_J)\in\Fq^{J+1}$ annihilates $W$.  For $N\ge N_0$,
$\sum_{j\le J}\beta_jc_{N-j}=\alpha_N-\sum_{J<j\le N}\beta_jc_{N-j}$ has
absolute value less than $\mathsf M$, so $(c_{N-j})_{j\le J}\in W$ and
$\sum_j\ell_jc_{N-j}=0$.  So $\ell(t)\lambda$ is a polynomial, with
$\ell=\sum\ell_jt^j\ne0$.
\end{proof}

It plays the role of the first statement of Lemma~\ref{lem:3.6} here, with a direct proof.

\begin{lemma}\label{lem:C.5}
If $w\in\Ci$ and $f_w\in B$, then $w=0$.
\end{lemma}

\begin{proof}
By $\sigma f_w-af_w=\eC(w)\in\Ci$ and Lemma~\ref{lem:C.3}(d), $Rf_w=P$ with
$P\in\Ci[t]$ and $R=\sum_{j\le d}\kappa_jt^j\in\Fq[t]$ monic.  If $w\ne0$, let
$x_i$ be the coefficients of $f_w$; for $N>\deg P$ large, $0=\sum_{j\le
d}\kappa_jx_{N-j}$, while $|\kappa_jx_{N-j}|<|x_{N-d}|$ for $j<d$ because
$|x_i|=|w|\vth^{-(i+1)}$ and $|\kappa_j|\le1$.  This is a contradiction.
\end{proof}

\begin{lemma}\label{lem:C.6}
Let $u_1,\dots,u_n\in\Ci$, $c\in\Fq[t]^n$ and $h\in B$ with
$\sum_ic_i(t)\eC(u_i)=\sigma(h)-(t-\theta)h$.  Then there are $\alpha,\alpha_0\in A$
with $\alpha\ne0$ and $\alpha\sum_ic_i(\theta)u_i=\alpha_0\pit$.
\end{lemma}

\begin{proof}
Put $g=\sum_ic_if_{u_i}-h$; then $\sigma g=ag$, and $\sigma\omega=a\omega$ with
$\omega=f_{\pit}\ne0$.  So $\lambda=g/\omega\in L$ is fixed by $\sigma$, its
coefficients lie in $\Fq$, and $t^m\lambda\in\Fq[[t]]$ for some $m$.  Choose
$R\in\Ci[t]\smallsetminus\{0\}$ with $Rh\in\Ci[t]$; then $(t^m\lambda)(R\omega)
=t^mRg\in\Tate$ and $R\omega\in\Tate\smallsetminus\{0\}$, so by
Lemma~\ref{lem:C.4} there is $\ell\ne0$ in $\Fq[t]$ with
$\lambda_N:=\ell t^m\lambda\in\Fq[t]$.  With $\lambda_D=\ell t^m$,
$\sum_i(\lambda_Dc_i)(t)f_{u_i}-\lambda_N(t)\omega=\lambda_Dh\in B$.  Let
$\alpha=\lambda_D(\theta)$, $\alpha_0=\lambda_N(\theta)$ and
$w=\alpha\sum_ic_i(\theta)u_i-\alpha_0\pit$.  By the linearity properties above,
$f_w$ differs from the left side by a polynomial, so $f_w\in B$ and $w=0$ by
Lemma~\ref{lem:C.5}; $\alpha\ne0$ because $\theta$ is transcendental over
$\Fq$.
\end{proof}

\subsection{Proof of \texorpdfstring{Proposition~\ref{prop:6.2}}{the Kummer input}}

(a) Let $\pit,u_1,\dots,u_n$ be linearly independent over $k$; then $\pit\ne0$
and $\omega=f_{\pit}\ne0$.  Apply Lemma~\ref{lem:C.2} with $B=\Ci(t)$, which
satisfies (NC) by Lemma~\ref{lem:C.3}(c), $E=L$, $b_i=\eC(u_i)\in B$ and
$f_i=f_{u_i}$.  If $\omega,f_{u_1},\dots,f_{u_n}$ were algebraically dependent
over $B$, then $b$ would satisfy Rel, Lemma~\ref{lem:C.3}(e) would give $c\in
\Fq[t]^n\smallsetminus\{0\}$ and $h\in B$ with
$\sum_ic_i(t)\eC(u_i)=\sigma(h)-(t-\theta)h$, and Lemma~\ref{lem:C.6} would give
$\alpha\sum_ic_i(\theta)u_i=\alpha_0\pit$ with $\alpha\ne0$; as some
$c_i(\theta)\ne0$, this is a nontrivial $k$-linear relation among
$\pit,u_1,\dots,u_n$.

(b) For $u\in\Ci$ the definition gives $f_{\theta u}=\eC(u)+tf_u$, and by
$\Fq$-linearity and induction on $\deg\alpha$, $f_{\alpha u}-\alpha(t)f_u\in
\Ci[t]$ for every $\alpha\in A$.  Let $W=\langle u_1,\dots,u_n\rangle_k$.  If
$w=\sum_j(\alpha_j/\beta)w_j$ with $\alpha_j,\beta\in A$ and $\beta\ne0$, then
$\beta(t)f_w\equiv f_{\beta w}=\sum_jf_{\alpha_jw_j}\equiv\sum_j\alpha_j(t)f_{w_j}$
modulo $\Ci[t]$, so $\Ci(t)(f_w:w\in W)$ is generated over $\Ci(t)$ by
$f_{w_1},\dots,f_{w_n}$ for any $k$-basis $(w_j)$ of $W$.  If $\pit\notin W$,
apply~(a) to $u_1,\dots,u_n$.  If $\pit\in W$, choose a $k$-basis
$w_1=\pit,w_2,\dots,w_n$ of $W$; then $\pit,w_2,\dots,w_n$ are linearly
independent over~$k$, and~(a) shows that $\omega=f_{\pit},f_{w_2},\dots,
f_{w_n}$ are algebraically independent over $\Ci(t)$.  In both cases
$\trdeg_{\Ci(t)}\Ci(t)(f_{u_1},\dots,f_{u_n})=n$.  \qed

\section{Proof of \texorpdfstring{Theorem~\ref{thm:K}}{Theorem K}}
\label{sec:D}

We use the notation of Section~\ref{sec:23}: $v$ is the place of a monic
irreducible $P$ of degree $d$, $v(P)=1$, $c_v=1/(q^d-1)$.  Fix a finite field
$\kappa\supseteq\mathbb F_{q^d}$; all exponents $q^N$ below are taken with
$[\kappa:\Fq]\mid N$, so that $q^N$-th powers fix $\kappa$.  Let $\zeta\in\kappa$
be the Teichm\"uller lift of $\theta\bmod P$, so $v(\theta-\zeta)=1$.  For
vectors, $v$ is the minimum of the coordinate valuations.

\subsection{The leg function at \texorpdfstring{$v$}{v}}

Put $A_i(T)=\prod_{\nu=1}^i(T-\theta^{q^\nu})$, $A_0=1$, and for $v(y)>0$
\[
  F_y(T)=\sum_{i\ge0}\frac{y^{q^i}}{A_i(T)} .
\]
Since $A_i^{(1)}=A_{i+1}/(T-\theta^q)$, one has
$F_y^{(1)}=(T-\theta^q)(F_y-y)$, and $F_y(\theta)=\sum_iy^{q^i}/L_i=
\log_{C,v}(y)$ (Lemma~\ref{lem:23.1}).  Iterating, for $i\ge0$,
\begin{equation}\label{eq:D.1}
  F_y^{(i)}(T)=\mathcal L_i(T;F_y(T),y),\qquad
  \mathcal L_i(T;W,y)=A_i(T)W-\sum_{\nu<i}y^{q^\nu}\frac{A_i(T)}{A_\nu(T)},
\end{equation}
a polynomial; and $F_y^{(i)}(\theta)=F_y(\theta^{1/q^i})^{q^i}$, because
$A_\nu^{(i)}(\theta)=A_\nu(\theta^{1/q^i})^{q^i}$.  Also
$F_{C_\theta(y)}=TF_y+(\theta-T)y$, so for $a\in A$
\begin{equation}\label{eq:D.2}
  F_{C_a(y)}(T)=a(T)F_y(T)+Q_a(T,y),\qquad Q_a\in k[T,y],
\end{equation}
of total degree $q^{O(\deg a+1)}$; $C_a$ preserves $\{v(y)>0\}$.

It suffices to prove Theorem~\ref{thm:K} for $k$-linearly independent
$u_1,\dots,u_n$: for a general list, the field generated by a $k$-basis chosen
among the $u_i$ and their exponentials is contained in the field of the whole
list. If the basis is empty the inequality is immediate. So let $u_1,\dots,u_n$ be $k$-independent with $v(u_i)>c_v$, put
$y_i=e_{C,v}(u_i)$, so $v(y_i)=v(u_i)>0$ and $u_i=F_{y_i}(\theta)$, and
$p=(y,x)$ with $x_i=u_i$.  We must show $d_0:=\trdeg_kk(p)\ge n$.

\subsection{The effective distance lemma}

Let $\mathcal C$ be an algebraically closed valued field containing $\Fbar$,
with valuation trivial on $\Fbar$, and let $\mathbf b=(\theta,z_1,\dots,z_h)$
be a point with $0\le v(g(\mathbf b))\le\deg g$ for every nonzero polynomial
$g$ over $\Fbar$ (a \emph{Gauss marking}).

\begin{lemma}[effective distance]
\label{lem:D.1}
Let $Y\subseteq\Aff^{h+1+a}_\kappa$ be irreducible over the finite
field $\kappa$, of degree $H$ and dominant over the base coordinates
$B$. Write $X$ for the other coordinates. Let $f\in\kappa[B,X]$
have degree at most $D\ge1$ and be nonzero on $Y$. For
$p=(\mathbf b,x)\in Y(\mathcal C)$ put $R=\max(0,-v(x))$ and
$M=HD$. If $T=v(f(p))>M+(M-1)R$, there is a point
$p'=(\mathbf b,x')\in(Y\cap V(f))(\mathcal C)$ with
$v(x'-x)\ge(T-(M-1)R)/M$ on a component irreducible over
$\kappa$, dominant over the base and of degree at most $HD$.
\end{lemma}

\begin{proof}
Every ground-field component of the cut through a point over
$\mathbf b$ dominates the base by genericity of $\mathbf b$,
and has degree at most $HD$ by the closed intersection bound
below. Thus if $f(p)=0$ take $p'=p$, with $v(0)=+\infty$.
Choose a geometric component $Y^0$ through $p$. It dominates
the base and $f$ is nonzero on it, since the geometric components
are conjugate over $\kappa$ and $f$ is defined there.
As $\mathbf b$ is algebraically
independent over $\Fbar$, its fibre $X=Y^0_{\mathbf b}$ is a base change of the
geometric generic fibre; put $r=\dim X$ and $Z=X\cap V(f)$, of dimension at
most $r-1$.  The reductions of the points of a projective
set of dimension $s$ lie in a closed set over the residue field of dimension
at most $s$ (reduce a row-echelon basis of its equations in each degree,
normalized at a maximal minor).  Choose an $r\times a$ matrix $L$ over $\Fbar$
whose projective kernel misses the directions at infinity of $X$ and whose
reduced kernel misses the reductions of the directions $[x'-x]$, $x'\in Z$;
both are nonempty open conditions, satisfiable over the infinite field $\Fbar$.
Then $L\colon X\to\Aff^r$ is finite, and $v(Lx'-Lx)=v(x'-x)$ for every $x'\in
Z$.  The closure of the image of $(B,X)\mapsto(B,LX,f(B,X))$ on $Y^0$ is an
irreducible hypersurface with equation $G(B,U,S)$ of degree at most $M$, and
$g(U)=G(\mathbf b,U,0)$ is a nonzero polynomial, since $G$ is not a multiple of
$S$ and $\mathbf b$ is generic.  Every zero of $g$ is $Lx'$ for some $x'\in Z$,
by finiteness and lying over.  With $u=Lx$, expanding $G(\mathbf b,u,f(p))=0$
in $S$ gives $v(g(u))\ge T-(M-1)R$.  If $\deg g=0$ this contradicts
$v(g(u))\le M$; otherwise choose a direction $\xi\in\Fbar^r$ of norm one in
which the top coefficient of $g(u+t\xi)$ has valuation at most $M-l$, $l=\deg
g$; a root $t_0$ of this polynomial has $v(t_0)\ge(T-(M-1)R-(M-l))/l$, and
the zero $x'$ with $Lx'=u+t_0\xi$ satisfies the required inequality, since $A'=T-(M-1)R>M$ and
$(A'-(M-l))/l\ge A'/M$ for $1\le l\le M$. Take a
ground-field component of the cut through this point as above.
The degree bound is
B\'ezout's inequality \cite[Theorem~1]{Hei83}, with the correction \cite{Hei85}.
\end{proof}

\subsection{Isolation, normalization and the approximation locus}
\label{sec:D.3}

Let $V$ be the locus of $p$ over $\kbar$, of dimension $d_0$, and let $h$ be
the local analytic dimension at $p$ of the set of points of $V$ near $p$ with
$\Phi(y,x):=x-F_y(\theta)=0$.  Steps~\ref{sec:D.3}.1--\ref{sec:D.3}.8 below construct a point
$p_*$ over a field $E$ with the following properties: (i) $p_*$ is an isolated
zero of $\Phi$ in its algebraic locus after fixing $\theta$ and $z$, over every
complete field containing $E$; (ii) the $x_{*,i}=\log_{C,v}(y_{*,i})$ are
$k$-linearly independent; (iii) with $Y_0$ the locus over $\kappa$ of
$(\theta,z,\alpha,p_*)$ defined in Step~\ref{sec:D.3}.2,
$e_{Y_0}:=\trdeg_{\kappa(\theta,z)}\kappa(\theta,z,\alpha,p_*)\le d_0-h$; (iv)
the base $\mathbf b=(\theta,z)$ is a Gauss marking; (v) $E$ is finite over the
completed Gauss field $E_0$ of $K_0(z)$, for a finite extension $K_0$ of $k_v$,
and has discrete value group.  They follow Steps~1--5 of
Appendix~\ref{sec:B.8} and Step~10 of
Appendix~\ref{sec:B.7}, and each names the step it follows and the
change it needs: here there is no seed and there are no Teichm\"uller
constants, the incidence is $x=F_y(\theta)$, the base field is a finite
extension of $k_v$, and the new base point must be a Gauss marking.

\emph{Step \ref{sec:D.3}.1: the incidence algebra} (Step~1 of
Appendix~\ref{sec:B.8}, with a polydisc about $p$ in place of the
domain $\mathcal P$).  Fix $\gamma_0=P^{s_0}$ with $s_0\ge1$, so that
$|\gamma_0|<1$, and a point $\mathbf c\in\kbar^{2n}$ with $|p-\mathbf
c|\le|\gamma_0|$.  Such a point exists because $\kbar$ is dense in $\Cv$: an
element of $\Cv$ is a limit of roots $\beta$ of monic polynomials $f$ over
$k_v$, and if $f_1$ is monic over $k$, of the same degree $N_f$ and with
coefficients close to those of $f$, then $f_1(\beta)=\prod_i(\beta-\beta_i)$
over the roots $\beta_i$ of $f_1$, so some $\beta_i$ satisfies
$|\beta-\beta_i|\le|f_1(\beta)-f(\beta)|^{1/N_f}$.  Let $\alpha$ be a finite
list of elements of $\kbar$ containing the coordinates of $\mathbf c$, a
generator of $\kappa$, and the coefficients of finitely many polynomials over
$\kbar$ that cut out $V$; put $K_\alpha=k(\alpha)$, which contains $\kappa$, and
$K_0=k_v(\alpha)\subseteq\Cv$, which is finite over $k_v$ and hence complete.
Let $\mathcal T=K_0\langle X_1,\dots,X_{2n}\rangle$ with the Gauss norm, and
read a polynomial in the coordinates $w=(y,x)$ as an element of $\mathcal T$
through $w=\mathbf c+\gamma_0X$.  For a complete field $\mathcal K\supseteq K_0$
and $w\in\mathcal K^{2n}$ with $|w-\mathbf c|\le|\gamma_0|$, every
$g\in\mathcal T$ has the value $g(w):=g((w-\mathbf c)/\gamma_0)$; evaluation is
a ring homomorphism, $|g(w)|\le\|g\|$, and $|g(w)-g(w')|\le\|g\|\,
|w-w'|/|\gamma_0|$, because $|\lambda^\beta-\lambda'^\beta|\le\|\lambda-\lambda'\|$ when
$\|\lambda\|,\|\lambda'\|\le1$.  The functions $\Phi_i$ lie in $\mathcal T$: writing
$y_i=\mathbf c_{y_i}+\gamma_0X_{y_i}$, additivity of $q^j$-th powers gives
$F_{y_i}(\theta)=\sum_{j\ge0}\bigl(\mathbf c_{y_i}^{\,q^j}+\gamma_0^{\,q^j}
X_{y_i}^{q^j}\bigr)/L_j$, and $v(\mathbf c_{y_i}^{\,q^j}/L_j)=q^jv(\mathbf
c_{y_i})-\lfloor j/d\rfloor\to\infty$ by Lemma~\ref{lem:23.1}, because
$v(\mathbf c_{y_i})>0$ (as $v(y_i)>0$ and $|\gamma_0|<1$); the same holds with
$\gamma_0$ in place of $\mathbf c_{y_i}$.  Let $I_\theta\subseteq K_\alpha[w]$
be the ideal of the polynomials vanishing at $p$; its zero set is $V$, which is
defined over $K_\alpha$.  Let
$J=I_\theta\mathcal T+(\Phi_1,\dots,\Phi_n)\mathcal T$ and
$\mathfrak q_p=\{g\in\mathcal T:g(p)=0\}$, a prime ideal containing $J$.  The
points of $V$ near $p$ at which $\Phi$ vanishes are the zeros of $J$ in
$\Cv^{2n}$ near $p$.

\emph{Step \ref{sec:D.3}.2: a component, its normalization and its Gauss point}
(Steps~2 and~3 of Appendix~\ref{sec:B.8}, with $\Cv$ in place of
$\Ci$ and without seed coordinates).  The ring $\mathcal T$ is noetherian
(Theorem~\ref{thm:3.11}(b)), so $J$ has finitely many minimal primes.
Those not contained in $\mathfrak q_p$ contain an element not vanishing at
$p$, so their zero sets do not meet a neighbourhood of $p$.  For each minimal
prime $\mathfrak P'\subseteq\mathfrak q_p$, the quotient
$\mathcal T/\mathfrak P'$ is a nonzero affinoid domain.  A finite injection
$T_{h'}\to\mathcal T/\mathfrak P'$ over $K_0$ (Theorem~\ref{thm:3.11}(a))
stays finite after completed base change to $\Cv$, so the base change has
dimension at most $h'$, and local dimensions are bounded by the dimension of
any affinoid neighbourhood (Theorem~\ref{thm:3.11}(d)).  Hence some minimal
prime $\mathfrak P\subseteq\mathfrak q_p$ of $J$ has $\dim\mathcal T/\mathfrak
P\ge h$.  We fix it, and from now on $h$ denotes $\dim\mathcal T/\mathfrak P$;
this can only increase $h$.  By Theorem~\ref{thm:3.11}(a), applied to the
nonzero affinoid domain $\mathcal T/\mathfrak P$ with the generators
$X_1,\dots,X_{2n}$, there is a finite injection
$T_h=K_0\langle Z_1,\dots,Z_h\rangle\to\mathcal T/\mathfrak P$ with
$Z_\nu\mapsto\Pi_\nu(X)$, where the $\Pi_\nu$ are polynomials with
coefficients in $\Fp$. Let $E_0$ be the common Gauss completion of
$\Frac T_h$ and $K_0(Z)$, since polynomials are dense in $T_h$ and
inversion is continuous on nonzero elements. Put $z=(Z_1,\dots,Z_h)\in E_0^h$,
and let $\mathcal M$ be the
completion of an algebraic closure of $E_0$.  As in~\eqref{eq:B.13},
an embedding of $\Frac(\mathcal T/\mathfrak P)$ into $\mathcal M$ over $\Frac
T_h$ gives an injective homomorphism $\iota\colon\mathcal T/\mathfrak
P\to\mathcal M$ over $T_h$ with $|\iota(f)|\le|f|_{\sup}$.  Put
$X_*=\iota(X)$, so that $\|X_*\|\le1$, put $p_*=\mathbf
c+\gamma_0X_*=(y_*,x_*)$, and let $E=E_0(p_*)$.  For $g\in\mathcal T$ the maps
$g\mapsto g(p_*)$ and $g\mapsto\iota(g\bmod\mathfrak P)$ agree on polynomials
and are both bounded by the Gauss norm, so
\begin{equation}\label{eq:D.3}
  g(p_*)=\iota(g\bmod\mathfrak P)\quad(g\in\mathcal T),\qquad\text{hence}\quad
  g(p_*)=0\iff g\in\mathfrak P .
\end{equation}
In particular every element of $J$ vanishes at $p_*$, and $\Pi_\nu(X_*)=z_\nu$,
that is, $z_\nu=\Pi_\nu((p_*-\mathbf c)/\gamma_0)$; this lies in
$K_\alpha[p_*]$, because the $\Pi_\nu$ have coefficients in $\Fp$ and $\mathbf
c$ and $\gamma_0$ lie in $K_\alpha$.  Put $\mathbf b=(\theta,z)$, and let $Y_0$
be the locus over $\kappa$ of $(\theta,z,\alpha,p_*)$, in coordinates
$(T,Z,A,w)$; the coordinates $A$ of $\alpha$, which are algebraic over
$\kappa(\theta)$, are carried as further coordinates of the fibre over the
base $\mathbf b$.

\emph{Step \ref{sec:D.3}.3: claim (i)} (Step~4 of Appendix~\ref{sec:B.8}; the
change is that the other minimal primes are separated by an explicit radius, so
that the conclusion holds over every complete field).  Let $\mathfrak
P_1,\dots,\mathfrak P_s$ be the minimal primes of $J$ other than $\mathfrak P$.
Distinct minimal primes are incomparable, so we may choose
$\gamma_i\in\mathfrak P_i\smallsetminus\mathfrak P$; put
$\gamma_*=\prod_i\gamma_i$, and $\gamma_*=1$ if $s=0$.  Then
$\gamma_*\notin\mathfrak P$, so $\gamma_*(p_*)\ne0$ by~\eqref{eq:D.3}; and
for $g\in\mathfrak P$ the product $g\gamma_*$ lies in every minimal prime of
$J$, hence in $\sqrt J$, so $(g\gamma_*)^M\in J$ for some $M\ge1$.  Since
$\mathcal T/\mathfrak P$ is finite over $T_h$, each $X_j$ satisfies a relation
$X_j^{s_j}+\sum_{i=1}^{s_j}g_{ji}(\Pi(X))X_j^{s_j-i}\in\mathfrak P$ with
$g_{ji}\in T_h$, where $g_{ji}(\Pi(X))$ is the series obtained by substituting
$\Pi_\nu(X)$ for $Z_\nu$ (this converges, as $\|\Pi_\nu(X)\|\le1$).  Put
$r_\gamma=|\gamma_0|\,|\gamma_*(p_*)|/\max(1,\|\gamma_*\|)$.

Let $\mathcal K$ be a complete field containing $\mathcal M$, and let
$w\in\mathcal K^{2n}$ be a zero of $J$ with
$|w-p_*|<\min(|\gamma_0|,r_\gamma)$ and $\Pi((w-\mathbf c)/\gamma_0)=z$.  Then
$|w-\mathbf c|\le|\gamma_0|$, the Lipschitz bound of Step~\ref{sec:D.3}.1 gives
$|\gamma_*(w)|=|\gamma_*(p_*)|\ne0$, and so every $g\in\mathfrak P$ vanishes
at $w$.  Evaluating the relations above at $w$, where
$g_{ji}(\Pi((w-\mathbf c)/\gamma_0))=g_{ji}(z)$ is the element $g_{ji}$ of
$T_h\subseteq E_0$ ($z$ being the Gauss point), shows that each coordinate of
$(w-\mathbf c)/\gamma_0$ is a root of a fixed monic polynomial over $E_0$; as
$\mathcal M$ is algebraically closed, these roots lie in $\mathcal M$.  So
these points $w$ form a finite subset of $\mathcal M^{2n}$, the same for every
$\mathcal K$, and it contains $p_*$.  Let $r_{\mathrm{iso}}>0$ be less than
$|\gamma_0|$, $r_\gamma$ and the distances from $p_*$ to the other points of
this set.

For each coordinate of $\alpha$ take the distances between distinct
roots of its minimal polynomial over $\kappa(\theta)$. Let $r_c$
be the minimum of the union of these finite sets, or $1$ if the
union is empty. Suppose $(\theta,z,\alpha',w)\in Y_0(\mathcal K)$
with $|\alpha'-\alpha|<r_c$, $|w-p_*|<r_{\mathrm{iso}}$ and
$\Phi(w)=0$. The minimal polynomials with denominators cleared
vanish on $Y_0$, and their denominators do not vanish at $\theta$.
Consequently $\alpha'=\alpha$.
Every $g\in I_\theta$ can be written
$G(\theta,\alpha,w)/D_g$ with $G\in\Fq[T,A,w]$ and $0\ne D_g\in\Fq[\theta]$;
since $g\in J$, $g(p_*)=0$ by~\eqref{eq:D.3}, so $G$ is an equation of
$Y_0$, and $g(w)=0$.  The polynomials
$P(T)^{m_\nu}\bigl(Z_\nu-\Pi_\nu((w-\mathbf c(A))/P(T)^{s_0})\bigr)$, where
$\mathbf c(A)$ is the coordinate projection giving $\mathbf c$ from $\alpha$
and $m_\nu$ is large enough that they are polynomials over $\Fq$, vanish at
$(\theta,z,\alpha,p_*)$ and are therefore equations of $Y_0$; at
$(\theta,z,\alpha,w)$ they give $\Pi((w-\mathbf c)/\gamma_0)=z$, since
$P(\theta)\ne0$.  So $w$ is a zero of $I_\theta$ and of $\Phi$ with
$|w-\mathbf c|\le|\gamma_0|$, hence a zero of $J$, with $\Pi((w-\mathbf
c)/\gamma_0)=z$; by the last paragraph $w=p_*$.  This is claim~(i): for every
complete field $\mathcal K\supseteq\mathcal M$, the only point of the fibre of
$Y_0$ over $\mathbf b$ within $r_c$ of $\alpha$ and within $r_{\mathrm{iso}}$ of
$p_*$ at which $\Phi$ vanishes is $(\alpha,p_*)$.  A complete field containing
$E$ has a completed algebraic closure that contains a copy of $\mathcal M$ over
$E$, so the same holds over every complete field containing $E$.  Write $V_0$
for the fibre of $Y_0$ over $(\mathbf b,\alpha)$, a closed subscheme of
$\Aff^{2n}_{\mathcal M}$; near $(\alpha,p_*)$ the fibre of $Y_0$ over
$\mathbf b$ is $\{\alpha\}\times V_0$, and we identify its points there with
points of $V_0$.

\emph{Step \ref{sec:D.3}.4: claim (ii)} (Step~5 of Appendix~\ref{sec:B.8}, in
which a nonvanishing minor survives at the Gauss point; here it is a linear
form).  If $g\in\mathcal T$ and $g(p)\ne0$, then $g\notin\mathfrak
q_p\supseteq\mathfrak P$, so $g(p_*)\ne0$ by~\eqref{eq:D.3}.  A nonzero
$k$-linear form $\ell=\sum_ic_ix_i$ lies in $K_\alpha[w]\subseteq\mathcal T$,
and $\ell(p)=\sum_ic_iu_i\ne0$, because the $u_i$ are linearly independent over
$k$; so $\ell(x_*)\ne0$, and the $x_{*,i}$ are linearly independent over $k$.
Since $\Phi_i(p_*)=0$, the expansion of Step~\ref{sec:D.3}.1 gives
$x_{*,i}=\sum_jy_{*,i}^{q^j}/L_j=\log_{C,v}(y_{*,i})$, where
$|y_{*,i}|\le\max(|\mathbf c_{y_i}|,|\gamma_0|)<1$.

\emph{Step \ref{sec:D.3}.5: claim (iii)} (inequality~\eqref{eq:B.14} of Step~3 of
Appendix~\ref{sec:B.8}; here it is an equality).  For $g\in
K_\alpha[w]$, $g(p)=0$ gives $g\in I_\theta\subseteq\mathfrak P$, hence
$g(p_*)=0$; and $g(p_*)=0$ gives $g\in\mathfrak P\subseteq\mathfrak q_p$, hence
$g(p)=0$.  So the $K_\alpha$-algebra homomorphisms $K_\alpha[w]\to\Cv$,
$w\mapsto p$, and $K_\alpha[w]\to\mathcal M$, $w\mapsto p_*$, have the same
kernel, and $\trdeg_{K_\alpha}K_\alpha(p_*)=\trdeg_{K_\alpha}K_\alpha(p)=d_0$.
The $z_\nu$ lie in $K_\alpha[p_*]$ (Step~\ref{sec:D.3}.2), and they are algebraically
independent over $K_0\supseteq K_\alpha$, because $|g(z)|=\|g\|>0$ for every
nonzero $g\in K_0[Z]$.  Hence $\trdeg_{K_\alpha(z)}K_\alpha(z,p_*)=d_0-h$.
Since $\kappa(\theta,z,\alpha,p_*)=K_\alpha(z,p_*)$ and $K_\alpha(z)$ is
algebraic over $\kappa(\theta,z)$,
\[
  e_{Y_0}=\trdeg_{\kappa(\theta,z)}\kappa(\theta,z,\alpha,p_*)=d_0-h .
\]
The coefficients of the $\Pi_\nu$ lie in $\Fp$ by the normalization of
the nonzero affinoid domain in Step~\ref{sec:D.3}.2 (Theorem~\ref{thm:3.11}(a)).
For normalizing coordinates with coefficients
outside $K_\alpha$ the $z_\nu$ need not be algebraic over $K_\alpha(p_*)$, and
the count would fail.  Also $Y_0$ dominates the base, because $\theta$ is
transcendental over $\kappa$ and $z$ is algebraically independent over
$K_0\ni\theta$.

\emph{Step \ref{sec:D.3}.6: claim (iv)} (no analogue in Appendix~\ref{sec:B}, where no
such property of the base is needed).  The residue classes $\bar z$ of the
$z_\nu$ are algebraically independent over the residue field of $K_0$, because
$|g(z)|=\|g\|$ for $g\in K_0[Z]$; hence also over every algebraic extension of
it.  Let $g=\sum_\beta g_\beta(T)Z^\beta\in\Fbar[T,Z]$ be nonzero, with
coefficients in a finite field $\mathbb F_{q^m}$.  As $\theta$ is
transcendental over $\Fbar$, $g_\beta(\theta)\ne0$ whenever $g_\beta\ne0$;
choose $\beta_0$ with $|g_{\beta_0}(\theta)|=\max_\beta|g_\beta(\theta)|$.  The
quotients $g_\beta(\theta)/g_{\beta_0}(\theta)$ lie in the valuation ring of
$k_v(\mathbb F_{q^m})$, their residues $r_\beta$ are algebraic over $\Fq$, and
$r_{\beta_0}=1$; so $\sum_\beta r_\beta\bar z^\beta\ne0$, and
$|g(\theta,z)|=\max_\beta|g_\beta(\theta)|$.  Each nonzero $g_\beta(\theta)$ is
a nonzero element of $\Fbar$ times a product of $\deg g_\beta$ factors
$\theta-\zeta'$ with $\zeta'\in\Fbar$, and $v(\theta-\zeta')\in\{0,1\}$: if
$v(\theta-\zeta')>0$, then $v(\zeta'-\zeta)>0$, so $\zeta'=\zeta$, the nonzero
elements of $\Fbar$ being units, and $v(\theta-\zeta)=1$.  Hence $0\le
v(g(\theta,z))=\min_\beta v(g_\beta(\theta))\le\deg g$, so $\mathbf b$ is a
Gauss marking.

\emph{Step \ref{sec:D.3}.7: claim (v)} (no analogue in Appendix~\ref{sec:B}).  The value
group of $E_0$ is that of $K_0$, because the Gauss norm of a polynomial is the
absolute value of one of its coefficients and a nonzero limit has eventually
constant absolute value; it is discrete, as $K_0$ is finite over $k_v$.  Each
$X_{*,j}=\iota(X_j)$ is integral over $T_h$, so $E=E_0(X_*)$ is finite over
$E_0$, hence complete.  Elements of $E$ whose absolute values lie in distinct
cosets of the value group of $E_0$ are linearly independent over $E_0$, so this
value group has finite index in that of $E$, which is therefore discrete.

\emph{Step \ref{sec:D.3}.8: the finite neighbourhood} (Step~10 of
Appendix~\ref{sec:B.7}, with $\Phi$ in place of $E_I$ and $V_0$ in
place of $\mathcal U_l$; here the finite map is built directly over $\mathcal
M$).  Choose $\rho\in k^\times$ with $|\rho|\le|\gamma_0|$ and
$|\rho|<r_{\mathrm{iso}}$, put $\xi=(w-p_*)/\rho$, and let $\mathcal
T'=\mathcal M\langle\xi_1,\dots,\xi_{2n}\rangle$.  Let $G_1,\dots,G_t$ generate
the ideal of $V_0$, put $\widehat G_k(\xi)=G_k(p_*+\rho\xi)$, let
$\widehat\Phi_i\in\mathcal T'$ be the series obtained from $\Phi_i$ by
substituting $X_*+(\rho/\gamma_0)\xi$ for $X$, so that
$\widehat\Phi_i((w-p_*)/\rho)=\Phi_i(w)$ for $|w-p_*|\le|\rho|$, and let
$\mathfrak a=(\widehat G_1,\dots,\widehat G_t,\widehat\Phi_1,\dots,
\widehat\Phi_n)\subseteq\mathcal T'$.  By Theorem~\ref{thm:3.11}(b), a
maximal ideal of $\mathcal T'$ is the ideal of a point $\xi_0$ with
$\|\xi_0\|\le1$, $\mathcal M$ being algebraically closed; it contains
$\mathfrak a$ exactly when $p_*+\rho\xi_0\in V_0$ and
$\Phi(p_*+\rho\xi_0)=0$, and then $\xi_0=0$ by Step~\ref{sec:D.3}.3.  By the
Nullstellensatz, $\sqrt{\mathfrak a}=(\xi_1,\dots,\xi_{2n})$, and as $\mathcal
T'$ is noetherian there are $e\ge1$ and $\hat a_{ji},\hat b_{jk}\in\mathcal
T'$ with
\begin{equation}\label{eq:D.4}
  \xi_j^e=\sum_i\hat a_{ji}\widehat\Phi_i+\sum_k\hat b_{jk}\widehat G_k
  \qquad(1\le j\le2n).
\end{equation}
Put $M_1=\max(1,\max_{j,i}\|\hat a_{ji}\|)$, choose $\varepsilon_0\in
k^\times$ with $c_0:=|\varepsilon_0|M_1<1$, let
$U=\{w\in V_0:|w-p_*|\le|\rho|,\ \|\Phi(w)\|\le|\varepsilon_0|\}$, with affinoid
algebra $\mathcal O(U)=\mathcal M\langle\xi,\eta_1,\dots,\eta_n\rangle/
(\widehat G_k,\varepsilon_0\eta_i-\widehat\Phi_i)$, and let $\mathbb
B=\{y:\|y\|\le|\varepsilon_0|\}$, on which $\eta=y/\varepsilon_0$.  The
elements $g_j=\xi_j^e-\sum_i\varepsilon_0\hat a_{ji}\eta_i$ lie in the ideal
of $\mathcal O(U)$, by~\eqref{eq:D.4}, and
$\|\varepsilon_0\hat a_{ji}\|\le c_0<1$.  For a series $F$ in
$\mathcal M\langle\xi,\eta\rangle$, sorting its monomials by the first index $j$
at which the $\xi$-exponent is at least $e$ gives
$F=\sum_jq_j(F)\xi_j^e+r(F)$, with $r(F)$ of $\xi$-exponents less than $e$ and
$\|q_j(F)\|,\|r(F)\|\le\|F\|$; so
$F=\sum_jq_j(F)g_j+r(F)+F'$ with $\|F'\|\le c_0\|F\|$.  Iterating on $F'$ and
summing the convergent series shows that $\mathcal O(U)$ is generated over
$\mathcal M\langle\eta\rangle$ by the classes of the $\xi^\beta$,
$\beta\in[0,e)^{2n}$.  So $\Phi\colon U\to\mathbb B$ is finite: by
Theorem~\ref{thm:3.11}(b) the maximal ideals of $\mathcal O(U)$ correspond
to the points of $U$ over $\mathcal M$, the induced map to the maximal ideals
of $\mathcal M\langle\eta\rangle$ is $w\mapsto\Phi(w)/\varepsilon_0$, and by
lying over its image is the zero set of the kernel of $\mathcal
M\langle\eta\rangle\to\mathcal O(U)$.  For every complete field $\mathcal
K\supseteq\mathcal M$ and $w\in V_0(\mathcal K)$ with $|w-p_*|\le|\rho|$,
evaluating~\eqref{eq:D.4} at $(w-p_*)/\rho$ gives
$|w-p_*|^e\le|\rho|^eM_1\|\Phi(w)\|$; in particular
$U\cap\Phi^{-1}(0)=\{p_*\}$ over every such $\mathcal K$.  By the Lipschitz
bound, $U$ contains every point of $V_0$ within
$|\rho|\min(1,|\varepsilon_0|/\max(1,\max_i\|\widehat\Phi_i\|))$ of $p_*$.
These data are fixed by $(V_0,\Phi,p_*)$, before anything that follows.

We prove $e_{Y_0}\ge n$; then $d_0\ge n+h\ge n$.
Suppose instead $e_{Y_0}<n$.

\emph{Dimension compensation.}  Let $Y\subseteq Y_0$ be $\kappa$-irreducible,
dominant over $\mathbf b$, with a point $p_Y$ of its fibre in $U$, and suppose
that on $Y$ there are $n-r$ independent relations
$\sum_iC_{d_{\lambda i}}(y_i)=0$, $d_{\lambda i}\in A$, together with the
corresponding relations $\sum_i(d_{\lambda i}(\theta)x_i+Q_{d_{\lambda
i}}(\theta,y_i))=0$.  By~\eqref{eq:D.2}, $\Phi(Y\cap U)$ lies in the
$r$-dimensional subspace $H_Y=\{w:\sum_id_{\lambda i}(\theta)w_i=0\}$.
The fibre over $\mathbf b$ is obtained by field extension from the
generic fibre of the integral variety $Y$, so it is equidimensional
of dimension $e_Y$. Fixing the algebraic coordinates $\alpha$ selects
an open and closed part on the underlying space, since there are only
finitely many possible values. At $p_Y$ the local dimension is
therefore $e_Y$, also on the affinoid neighbourhood in this fibre
by the completion argument of Appendix~\ref{sec:B.5}
and Theorem~\ref{thm:3.11}(d).
The restriction to $Y\cap U$ is finite onto its image, since
the affinoid algebra is a quotient of a finite module over the
target algebra. By the image formula following
Theorem~\ref{thm:3.11} this image is closed analytic of
dimension $\dim(Y\cap U)\ge e_Y$.
If $e_Y\ge r$, the image fills
$H_Y\cap\mathbb B$. Indeed this intersection is a closed
$r$-polydisc (solve for pivot coordinates using a maximal minor
of largest absolute value, so all coefficients have norm at most
one), and its Tate algebra is a domain of dimension $r$.
The image thus contains $0$, whence $p_*\in Y$ by isolation,
impossible for proper $Y$ by the definition of $Y_0$. So
\begin{equation}\label{eq:D.5}
  e_Y<r\quad\text{for every such proper }Y,
\end{equation}
and also for $Y=Y_0$ with $r=n$, by (ii) and the assumption.

\emph{Selection of the approximation locus.}  Let $R_0\to\infty$, $a_0$ larger
than the ambient dimension, $B_0>10\cdot10^{a_0}+a_0$, and for $0\le j\le a_0$
choose multiples $N_j$ of $[\kappa:\Fq]$ with
$N_j\asymp R_0^{10^j}$, and put
$D_j^{\mathrm{test}}=q^{N_j^6}$, $T_j=q^{R_0^{B_0-j}}$.
Let $\xi_*=(\mathbf b,\alpha,p_*)$ and $R_*=\max(0,-v(\xi_*))$.
Start on $Y_0$ at $\xi_*$. At stage $j$ the current locus $Y$
has a point $\xi_Y$ over $\mathbf b$ with
$v(\xi_Y-\xi_*)\ge T_j^2$, in particular with the same $\alpha$
and remaining coordinates $p_Y$ in $U$ for large $R_0$.
Ask whether every $g\in\kappa[\text{coordinates}]$ of degree at
most $D_j^{\mathrm{test}}$ with $v(g(\xi_*))\ge T_j$ vanishes
on $Y$. For an offending $g$, telescoping each monomial gives
\[
 v(g(\xi_Y)-g(\xi_*))\ge
 T_j^2-(D_j^{\mathrm{test}}-1)R_*>T_j .
\]
Apply Lemma~\ref{lem:D.1} there. With
$M=(\deg Y)D_j^{\mathrm{test}}$ we have
$\log_q M\le\log_q\deg Y_0+\sum_{i\le j}N_i^6=O(N_j^6)$.
Thus $(T_j-(M-1)R_*)/M>T_{j+1}^2$ for large $R_0$ by the
choice of $B_0$. This gives the next point and a proper dominant
component of degree at most $M$. Every failure drops dimension,
so the test succeeds by stage $a_0$. Write $N=N_j$, $T=T_j$,
$H=\deg Y$, $F=\kappa(Y)$ at that stage. For $j>0$ the preceding
cuts cost $\log_q H=O(1+N_{j-1}^6)=o(N_j)$, and for $j=0$
the degree is fixed. We suppress the fixed coordinates in the
point notation below.
Then
\begin{equation}\label{eq:D.6}
  \log_qH=o(N),\quad v(p_Y-p_*)\ge T^2,\quad q^{N^6}\ll T,\quad
  \log_qT=o(q^{\eta N})\ \text{for every fixed }\eta>0,
\end{equation}
and every $g$ of degree at most $q^{N^6}$ with $v(g(p_*))\ge T$ vanishes on $Y$.

\emph{Short-relation-free coordinates.}  Take a maximal subset of size $r$ of
the $y_i$ with no nonzero Carlitz relation on $Y$ with coefficients of degree at
most $3N^2$.
For each omitted coordinate maximality gives a relation using it
with nonzero coefficient and otherwise only selected coordinates.
These $n-r$ rows are independent. Each vanishes at $p_Y$, hence
its Carlitz sum at $p_*$ has valuation at least $T^2$ by additivity
and integrality of the coefficients at $v$. The logarithm is an
isometry at this valuation. By~\eqref{eq:D.2} and
$Q_a(\theta,y)=0$ identically (iterate the $C_\theta$ identity
at $T=\theta$), the corresponding sum in the $x_{*,i}$ also has
valuation at least $T^2$. The linear row in the $x_i$ with
coefficients $d_{\lambda i}(\theta)$ is a polynomial over $\kappa$
in the full coordinates of degree at most $3N^2+1$, so the test
makes it vanish on $Y$. Thus~\eqref{eq:D.5} gives $e_Y<r$,
in particular $r>0$.
From now on only the $r$ selected
coordinates are used; put $g=r$.

\subsection{Transfer between two scales}

Fix $0<\eta<1/(2n)$, and put $Q=q^N$, $L=\lfloor Q^{1-\eta}\rfloor$, $s=N^5$.
We use the following analogue of Lemma~\ref{lem:B.9}.  Let $e_E$ be the
ramification index of $E$ over $k_v$ (so the value group of $E$ is
$\frac1{e_E}\mathbb Z$), let $L_0$ be the residue exponent of $E$ over $E_0$
defined before Lemma~\ref{lem:3.3}, and fix $\delta>0$ with $\delta e_E<1$ and
$2\delta L_0<1$.  Since $[\kappa:\Fq]\mid N$ we have $\zeta^Q=\zeta$, so
$v(\theta^{1/Q}-\zeta)=v(\theta-\zeta)/Q=1/Q$.  For $c_{i\beta}\in E$ put
$S_i=\sum_\beta c_{i\beta}z^{\beta/Q}$.  Steps~1 and~2 of the proof of
Lemma~\ref{lem:3.3}, with $K_0$ in place of $\ki$ and $E$ in place of $M$,
give $v(S_i)=\min_\beta v(c_{i\beta})$ once
$L_0(\delta Q+1)\le Q$. For $S_i\ne0$ this valuation belongs to
$\frac1{e_E}\mathbb Z$, since the coefficients lie in $E$.
For a zero sum we use $v(0)=+\infty$.
If two nonzero terms $S_i(\theta^{1/Q}-\zeta)^i$ and
$S_{i'}(\theta^{1/Q}-\zeta)^{i'}$ with $i\ne i'$ had the same valuation, then
$e_E(i-i')/Q$ would be an integer, while $0<e_E|i-i'|<e_E\delta Q<Q$.  So the
valuation of the sum is $\min_i(v(S_i)+i/Q)\le\min_{i,\beta}v(c_{i\beta})+\delta$;
that is, with $C_0=\delta$, for $c_{i\beta}\in E$, $0\le i<\delta Q$ and
$0\le\beta_j<\delta Q$,
\begin{equation}\label{eq:D.7}
  v\Bigl(\sum_{i,\beta}c_{i\beta}(\theta^{1/Q}-\zeta)^iz^{\beta/Q}\Bigr)
  \le\min_{i,\beta}v(c_{i\beta})+C_0 .
\end{equation}

\begin{lemma}\label{lem:D.2}
There is a relation on $Y$
\[
  \sum_{\alpha,\beta,\nu}\theta^\alpha z^\beta B_{\alpha\beta\nu}^{\,Q}\,
  \mathcal L_N(\theta;x,y)^\nu=0,\qquad 0\le\alpha,\beta_j<\delta'Q,\ |\nu|\le
  L,\ \deg B_{\alpha\beta\nu}\le L,
\]
with $B_{\alpha\beta\nu}\in\kappa[Y]$ not all zero on $Y$, for a fixed small
$\delta'>0$.
\end{lemma}

\begin{proof}
The coefficients of the $B$ in a $\kappa$-basis of the polynomials of degree at
most $L$ on $Y$ are unknowns; the left side is $\kappa$-linear in them, since
$c^Q=c$ on $\kappa$.  Their number is $\gg Q^{h+1}L^{D_F+g}$, with
$D_F=\trdeg_\kappa F=e_Y+h+1$.  The left side has degree $O(QL)$, and the space
of polynomials of degree at most $U$ on $Y$ has dimension at most
$H^{O(1)}(U+1)^{D_F}$ (the Hilbert count of Step~5 of
Appendix~\ref{sec:B.7}).  The ratio is $Q^{(1-\eta)g-e_Y-o(1)}$, with
positive exponent because $e_Y\le g-1$ and $\eta<1/(2g)$.
\end{proof}

\begin{lemma}\label{lem:D.3}
There is a nonzero polynomial over $F$, of degree $q^{O(N)}$ in a coefficient
variable $T_0$ and the $g$ output variables $W$, vanishing at the backward point
$\mathcal B_s(p)=(\theta^{1/q^s},\mathcal L_s(\theta;x,y)^{[-s]})$, where
$[-s]$ takes $q^s$-th roots of the coordinates.
\end{lemma}

\begin{proof}
In $\mathcal B_s(p)$, $p$ denotes the generic point of $Y$.
Dominance over the base identifies $\kappa(\theta,z)$ with a subfield
of $F$.  Write $\mathbf X$ for all the absolute coordinates, with
first coordinate $\Theta$ and selected coordinates $x,y$.
Let $\xi_*=(\theta,z,\alpha,p_*)$ and let $\xi_Y$ be the full
tuple at the nearby point of $Y$ in \eqref{eq:D.6}.
Use Lemma~\ref{lem:D.2} with $0<\delta'<\delta$ (its count works
for every such fixed choice).  Write $a$ for the exponent of $\theta$
and choose representatives $B_{a\beta\nu}\in\kappa[\mathbf X]$ of
degree at most $L$ before evaluating at $\xi_*$, which need not lie
on $Y$.  Put
\[
  P_\beta(\mathbf X,U,W)=
    \sum_{a,\nu} B_{a\beta\nu}(\mathbf X)U^a W^\nu .
\]
Choose a fixed $r_0\ge0$ with $v(\xi_*)\ge-r_0$.  Then
$v(B_{a\beta\nu}(\xi_*))\ge-r_0L$, and $v(\xi_Y)\ge-r_0$ by
\eqref{eq:D.6}.  For each monomial of degree $D\ge1$, the
difference of its values has valuation at least $T^2-(D-1)r_0$,
by changing one factor at a time.  Thus the left side of
Lemma~\ref{lem:D.2}, of degree $O(QL)$ and zero at $\xi_Y$,
has valuation at least $T^2-O(QL)$ at $\xi_*$.

Put $R=q^s$, $t_k=\theta^{1/q^k}$ for $k=N,s$, and
$f(U)=F_{y_*}(U)$ coordinatewise on the selected indices.  Write
$S_{\beta,k}=P_\beta(\xi_*,t_k,f(t_k))$.  Since
$x_*=F_{y_*}(\theta)$, \eqref{eq:D.1} gives
$f(t_k)^{[q^k]}=\mathcal L_k(\theta;x_*,y_*)$.
At $\xi_*$ the sum in Lemma~\ref{lem:D.2} is the $Q$-th power of
$\sum_\beta z^{\beta/Q}S_{\beta,N}$, whence for a fixed $C\ge r_0$
\[
  v\Bigl(\sum_\beta z^{\beta/Q}S_{\beta,N}\Bigr)\ge T^2/Q-CL .
\]

Take $M=\lfloor cQ^\eta\rfloor$ with $0<c<\delta-\delta'$ and
let $f_{<M}$ retain the terms of indices $0\le j<M$ in $f$.
For $i\ge1$, the $q^k$-th power of $t_k-\theta^{q^i}$ is
$\theta-\theta^{q^{k+i}}$.  As $[\kappa:\Fq]\mid N\mid s$ and $d\mid[\kappa:\Fq]$,
we have $d\mid k$.  The proof of Lemma~\ref{lem:23.1} therefore gives
\[
  v(A_j(t_k))=\lfloor j/d\rfloor/q^k,\qquad
  b_k:=v(A_M(t_k)^L)=L\lfloor M/d\rfloor/q^k .
\]
In particular the denominators are nonzero and $b_N\ge b_s\ge0$.
Fix $\lambda>0$ bounding all $v(y_{*,i})$ from below before the
selection of coordinates (Step~\ref{sec:D.3}.4).  For large $N$, each term
of index $j$ at either point has valuation at least
$\lambda q^j-j/Q\ge(\lambda/2)q^j$, since $j\le q^j$.
Thus $f(t_k)$ and $f_{<M}(t_k)$ are integral and their difference
has valuation at least $\tau_M=(\lambda/2)q^M$.
Telescoping the factors of each
monomial $W^\nu$ preserves this bound, with zero difference for
$\nu=0$.  As $t_k$ is integral, we obtain
\[
  v\bigl(S_{\beta,k}-P_\beta(\xi_*,t_k,f_{<M}(t_k))\bigr)
     \ge \tau_M-r_0L .
\]

Clear denominators separately for each $\beta$, writing
\[
  D_\beta(U)=A_M(U)^L P_\beta(\xi_*,U,f_{<M}(U))
            =\sum_i d_{i\beta}(U-\zeta)^i .
\]
Here $D_\beta\in E[U]$ since the entries of $\xi_*$ lie in $E$
and $A_j$ divides $A_M$ for $j<M$.  Each $A_M f_{<M}$ entry has
degree at most $M$, so $|\nu|\le L$ and $ML\le cQ$ give
$\deg_U D_\beta\le\delta'Q+ML<\delta Q$.
Put $\Lambda_N=\min(T^2/Q,\tau_M)-CL$.  Since $v(z_i)=0$ for each
Gauss variable and $C\ge r_0$, the two bounds at $t_N$ give
\[
  v\Bigl(\sum_\beta z^{\beta/Q}D_\beta(t_N)\Bigr)\ge \Lambda_N+b_N .
\]
Since also $\beta_j<\delta Q$ and $d_{i\beta}\in E$, \eqref{eq:D.7}
gives $v(d_{i\beta})\ge \Lambda_N+b_N-C_0$ for every $i,\beta$.

Now fix $\beta$.  Since $(t_s-\zeta)^R=\theta-\zeta$ has valuation
one, $v((t_s-\zeta)^i)=i/R\ge0$.  Hence
$v(D_\beta(t_s))\ge \Lambda_N+b_N-C_0$.  Dividing by $A_M(t_s)^L$ gives
\[
  v\bigl(P_\beta(\xi_*,t_s,f_{<M}(t_s))\bigr)
      \ge \Lambda_N+b_N-b_s-C_0\ge \Lambda_N-C_0 .
\]
Restoring the tails preserves this bound since $\tau_M-r_0L\ge \Lambda_N$.
Thus $v(S_{\beta,s})\ge \Lambda_N-C_0$.  We have $\Lambda_N/T\to\infty$ by
\eqref{eq:D.6}, since $T/Q\to\infty$, $L=o(T)$ and
$\log_q T=o(Q^\eta)$ while $M\sim cQ^\eta$.

Taking the $R$-th power and using \eqref{eq:D.1} gives
$S_{\beta,s}^R=G_\beta(\xi_*)$, where
\[
  G_\beta(\mathbf X)=
    \sum_{a,\nu}\Theta^a B_{a\beta\nu}(\mathbf X)^R
                  \mathcal L_s(\Theta;x,y)^\nu
    \in\kappa[\mathbf X] .
\]
Here $\Theta$ replaces $\theta$ throughout, including in every factor
$\Theta-\Theta^{q^i}$.  In \eqref{eq:D.1} the term indexed by
$j<s$ has degree $q^j+\sum_{i=j+1}^s q^i$, at most the bound
$1+\sum_{i=1}^s q^i=O(R)$ for the term $A_s(\Theta)x$.  Hence
$\deg G_\beta\le\delta'Q+RL+O(RL)<q^{N^6}$ since $s=N^5$, and
$v(G_\beta(\xi_*))=R\,v(S_{\beta,s})\ge R(\Lambda_N-C_0)>T$ for large $N$.
The test following \eqref{eq:D.6} gives $G_\beta|_Y=0$.

Choose $\beta$ for which some $B_{a\beta\nu}(p)\ne0$.
Then $P_\beta(p,T_0,W)\in F[T_0,W]$ is nonzero by distinctness
of the monomials, and has degree at most $\delta'Q+L=q^{O(N)}$.
In $F^{1/R}$ we have
\[
  P_\beta\bigl(p,\mathcal B_s(p)\bigr)^R=G_\beta(p)=0 ,
\]
so injectivity of Frobenius gives the required vanishing.
\end{proof}

\subsection{Bounded equations and a plateau}

\begin{lemma}[Cartier presentation]
\label{lem:D.4}
Let $F=\kappa(Y)$ with $Y\subseteq\Aff^a$ irreducible of degree $H$, let $R'$ be
a power of $p$, and let $u_1,\dots,u_{m'}\in F^{1/R'}$ with each $u_i^{R'}$
represented by a polynomial of degree at most $R'B$ on $Y$.  The $F$-space of
linear relations among the $u_i$ has a basis whose entries are polynomials of
degree at most $20(a+1)m'(H+1)^7(B+H+1)$ on $Y$, with no factor $R'$.
\end{lemma}

\begin{proof}
Choose a separating transcendence basis $t_1,\dots,t_D$ of $F/\kappa$ among the
coordinates (\cite[\S27]{Mat80};
$\kappa$ is perfect), $K=\kappa(t)$, $e=[F:K]$, and a $K$-basis $e_1=1,\dots,e_e$
of monomials of degree less than $e$.  Traces of polynomials of degree $b'$ are
rational in $t$ of degree at most $H\max(1,b')$, by the hypersurface image of
$(t,g)$, so the trace Gram matrix and the multiplication matrices of the
coordinates have a common denominator $\Delta(t)$ with all degrees at most
$C_0'=4(a+1)(H+1)^5$.  The $e_i^{R'}$ are again a $K$-basis, $F/K$ being separable.
By Cramer's rule $u_j^{R'}=\Delta_1(t)^{-1}\sum_ia_{ij}(t)e_i^{R'}$ with degrees
at most $eC_0'R'(B+H)$; write $a_{ij}=\sum_{0\le\alpha_\nu<R'}t^\alpha
a_{ij,\alpha}^{R'}$, with $\deg a_{ij,\alpha}\le eC_0'(B+H)$.  As the $t^\alpha$
with $0\le\alpha_\nu<R'$ form a basis of $F$ over $F^{R'}$, $\sum_jc_ju_j=0$ if
and only if $\sum_jc_j\sum_ia_{ij,\alpha}e_i=0$ for all $\alpha$, linear
equations of bounded degree; maximal minors give the basis.
\end{proof}

\begin{lemma}[bounded inseparability]
\label{lem:D.5}
There is a fixed $p^{a}$, independent of $N$ and $Y$, with $\theta\notin
F^{p^{a}}$.  Hence, writing $\theta=\theta_0^{p^c}$ with $\theta_0\notin F^p$ and
$c<a$, $[F(\theta^{1/q^i}):F]=q^i/p^c\ge q^i/p^a$ for $q^i\ge p^c$.
\end{lemma}

\begin{proof}
$E$ has discrete value group contained in $\frac1{e_E}\mathbb Z$; take
$p^a>e_E$, with $\zeta^{1/p^a}\in E$.  No $u\in E$ has $v(u^{p^a}-\theta)>1$,
since that would give $v(u-\zeta^{1/p^a})=1/p^a$.  If $\theta\in F^{p^a}$,
Lemma~\ref{lem:D.4} gives $\theta^{1/p^a}=A(p)/B(p)$ on $Y$ with $A,B$ of
degree $H^{O(1)}$ and $B\ne0$ on $Y$; the test property gives $v(B(p_*))<T$, and
$A^{p^a}-\theta B^{p^a}=0$ on $Y$ has valuation at least $T^2-H^{O(1)}$ at $p_*$,
so $v((A/B)(p_*)^{p^a}-\theta)>1$, a contradiction.  For the second statement,
$X^{p^j}-\theta_0$ is irreducible over $F$ when $\theta_0\notin F^p$: a monic
factor $(X-\beta)^{r'}$ with $r'=p^wr''<p^j$, $p\nmid r''$, would put
$\beta^{p^w}$ in $F$.
\end{proof}

Let $V$ be an irreducible affine closed set over a perfect field $K$,
let $t$ be a tuple of algebraically independent coordinates on $V$,
and let a coordinate $u$ be algebraic over $K(t)$. The closure
of the projection to $(t,u)$ is a hypersurface over $K$, and its
primitive equation has degree $[K(t,u):K(t)]$ in $u$ by Gauss's
lemma. This is at most the degree of the image closure, which
is at most $\deg V$ by the linear projection bound of
Appendix~\ref{sec:A} \cite[Remark~2 and Lemma~2]{Hei83}.
These field degrees include inseparable parts.

\emph{Absolute models.}  For an orbit point $\mathcal B_i$ and a bound $B$, let
$Z(i,B)\subseteq\Aff^1_F\times\Aff^g_F$ be the common zero set of the polynomials
over $F$ of degree at most $B$ vanishing at $\mathcal B_i$.  By
Lemma~\ref{lem:D.4} and~\eqref{eq:D.1} the whole equation space has a
basis represented by polynomials in the absolute coordinates of degree
$(HB)^{C_4}$; their zero set in $Y\times\Aff^1\times\Aff^g$ over $\kappa$ has
dominant components whose generic fibres are the components of $Z(i,B)$, and,
by the weighted degree bound of Appendix~\ref{sec:A}
starting with $Y\times\Aff^1\times\Aff^g$ and imposing the
closed equations successively, each has degree at most
$(HB)^{C_5}$, independently of the number of equations.

\emph{Plateau.}  Let $q^{CN}$ bound the degree of the equation of
Lemma~\ref{lem:D.3}, put $m=N^2$, $\ell=N^4$, $i_j=s-j\ell$ for $0\le
j\le g+1$, $B_0'=q^{CN}$, $B_{j+1}'=C_6(\ell+1)B_j'$, and $Z_j=Z(i_j,B_j')$.  Let
$H_\ell$ be the map fixing $T_0$ and replacing $W$ by $\mathcal
L_\ell(T_0;W,y)$; then $H_\ell(\mathcal B_{i-\ell})=\mathcal B_i^{[q^\ell]}$, and
twisting equations gives $H_\ell(Z_{j+1})\subseteq Z_j^{(\ell)}$ on the open set
where $H_\ell$ is invertible. Every component through the orbit point
dominates the $T_0$-line. Otherwise its image is a closed point with
coordinate $u=\theta^{1/q^i}$, of degree $[F(u):F]\ge q^i/p^a$ by
Lemma~\ref{lem:D.5}. Choose a coordinate transcendence basis
$t$ of $Y/\kappa$ and let $V_{\rm abs}$ be the corresponding dominant
absolute component over $\kappa$. Here $u$ is algebraic over $F$,
hence over $\kappa(t)$. Applying the degree bound to the projection
of $V_{\rm abs}$ over $\kappa$ and extending the coefficients of the
minimal polynomial to $F$ gives
\[
  [F(u):F]\le[\kappa(t,u):\kappa(t)]\le\deg V_{\rm abs}
  \le (HB)^{C_5}=q^{O(N)} .
\]
This is impossible at $i\ge s-(g+1)\ell$. Following components forward, the
dimensions do not decrease, lie between $1$ and $g$ (the last one is proper by
Lemma~\ref{lem:D.3}), and there are $g+1$ steps; so for some consecutive
components $V_0,V_1$,
\begin{equation}\label{eq:D.8}
  H_\ell(V_0)=V_1^{(\ell)}\quad\text{on the open set of invertibility},
\end{equation}
both proper, dominant over the line, with absolute models of degree
$q^{O(N)}$.  Base change along $c\mapsto c^{q^\ell}$ is a universal
homeomorphism, so components correspond.

\subsection{Arithmetic inputs}
\label{sec:D.6}

In this subsection $\log=\log_q$, $|\theta|_\infty=q$ and
$|a|=q^{\deg a}$ for $0\ne a\in A$, with $|0|=0$, and $h$ is the height on
$\kbar$ with $h(\theta)=1$.

For $x\in\kbar$ let $\widehat h(x)=\lim_{j\to\infty}
q^{-j}h(C_{\theta^j}x)$. At finite places $\log^+|x|_v$ scales
by $q$ under $C_\theta$. At infinity with $|\theta|_v=q$,
$s=\log^+|x|_v>1/(q-1)$ gives exact escape, and otherwise
both $qs$ and $\log^+|C_\theta x|_v$ are at most $q/(q-1)$.
Telescoping gives existence and $|h-\widehat h|\le q/(q-1)^2$.
Commuting $C_a$ with the iterates and using
$h(C_a z)=|a|h(z)+O_a(1)$ for fixed $a\ne0$ (leading term
dominance outside a bounded disc at each bad place) gives
$\widehat h(C_ax)=|a|\widehat h(x)$. Additivity of the iterates
gives $\widehat h(x+y)\le\widehat h(x)+\widehat h(y)$.
By the finite-place formula a non-integral $x$ of degree
$D$ has $\widehat h(x)\ge1/D$.

For a monic irreducible $P$ of degree $l$ one has
$C_P(X)\equiv X^{q^l}\pmod P$. Indeed for $0\le i<l$ the
coefficient $[P,i]$ is the divided difference of $P$ at
$\theta,\theta^q,\ldots,\theta^{q^i}$, by the recursion
$[\theta a,i]=\theta^{q^i}[a,i]+[a,i-1]$ with $[a,-1]=0$.
The nodes are distinct roots modulo $P$, and the top coefficient
is one. In particular $C_P(X)/X$ is Eisenstein at $P$.

We recall the all-moduli degree calculation
\cite[Proposition~12.4 and Theorem~12.8]{Ros02}.
For monic $a$ of positive degree a point $x$ of exact order $a$
generates $C[a]\simeq A/(a)$ by cardinality, since $C_a$ has
degree $|a|$ and derivative $a$. For $P^j\Vert a$,
$C_{a/P^j}x$ has exact order $P^j$ and satisfies the monic
Eisenstein equation
\[
 \left.(C_P(Z)/Z)\right|_{Z=C_{P^{j-1}}(X)}=0
\]
of degree $|P|^{j-1}(|P|-1)$. It stays Eisenstein at any place
over $P$ after adjoining torsion of order prime to $P$, since
those monic division polynomials have unit derivative there and
their splitting fields are unramified there by Hensel lifting over
the unramified extension splitting the reductions. Adjoining the
prime-power components successively and using B\'ezout in $A$
to recover $x$ gives
\[
 [k(x):k]=\Phi(a)=|(A/a)^\times|.
\]
The factor of $\Phi(a)^2/|a|$ at $P^j\Vert a$ is
$|P|^{j-2}(|P|-1)^2$, at least one except for $|P|=2$, $j=1$,
when it is $1/2$. There are at most two such primes. Thus
$|a|\le4[k(x):k]^2$, also for $x=0$ of order $1$.

\begin{lemma}[a polynomial Lehmer bound]
\label{lem:D.6}
If $x\in\kbar$ is not torsion and $D=[k(x):k]$, then
$\widehat h(x)\ge1/(8192q^2D^5)$.
\end{lemma}

\begin{proof}
We may assume $x$ integral over $A$.  Let $x_1,\dots,x_s$ be its conjugates,
$D=sd_i$, and $F(X)=\prod_j(X-x_j)^{d_i}\in A[X]$.  Put
$t_0=\lceil16q/(q-1)\rceil$, $T=d_it_0$, $L=4t_0D^2$ and take
the least positive $l$ with $q^l\ge2lL$. At most
$\sum_{j=1}^{\lfloor l/2\rfloor}q^j\le q^l/2$ elements of
$\mathbb F_{q^l}$ have smaller degree (for $l=1$ the sum is
empty, for $l=2,3$ use $q\le q^l/2$, and for $l\ge4$ use
$2q^{\lfloor l/2\rfloor}$). Choose $L$ monic irreducibles of
degree $l$ as $\mathcal P$. For distinct labels
$P,Q\in\mathcal P\cup\{1\}$ an equality $C_Px_j=C_Qx_i$,
iterated under a conjugation taking $x_j$ to $x_i$ around its
cycle of length $b$, gives $C_{P^b-Q^b}x_j=0$, impossible.
For equal prime labels distinct conjugates would differ by
nonzero $P$-torsion, of degree $q^l-1>D^2$. Hence the original
nodes $x_j$ with multiplicity $T$ and the $C_Px_j$,
$P\in\mathcal P$, with multiplicity one are distinct as labelled.
Use their confluent Vandermonde determinant $\Delta$, with Hasse
derivatives, in the monic basis
$f_r=\prod_{v\le I}C_{\theta^v}(X)^{d_v}$, $r=\sum d_vq^v$, $I=\lfloor\log N\rfloor$,
$N=s(T+L)$; it is a nonzero integral element.  Since $F(C_Px_j)\equiv
F(x_j)^{q^l}=0\bmod P$, the cross factors between $C_Px_j$ and the original nodes
have product $F(C_Px_j)^{t_0}$ up to sign, and the normalized finite-place
vanishing of $\Delta$ is at least $Lst_0l$. At each infinite
place the disc of radius $q^{-I}$ about $z$ maps under
$C_{\theta^v}$ for $0\le v\le I$ into the unit disc about
$C_{\theta^v}z$, by iteration. The Hasse coefficient of order
$\nu$ thus costs at most $\nu I$ plus the logarithm of the
Gauss bound for the basis element. If $\widehat h_w$ denotes
the local escape rate, each digit factor costs at most
$q^v\widehat h_w(z)+1/(q-1)$ by the escape threshold above.
Since $\sum d_vq^v<N$ and $\sum d_v\le(q-1)(I+1)$, after
summing the normalized infinite-place contributions a column costs
at most $\nu I+qN\widehat h(z)+(I+1)q/(q-1)$. Applying the
product formula and dividing by $s$ gives
$qN(T+Lq^l)\widehat h(x)\ge Lt_0l-(T+L)(I+1)\frac q{q-1}-IT^2/2$; with
$T\le L$, $N\le2sL$, $I+1\le2l$, the two subtracted terms are each at most
$Lt_0l/4$, and $q^l\le2qlL$, so $\widehat h(x)\ge t_0l/(8qsLq^l)\ge
1/(8192q^2D^5)$.
\end{proof}

\subsection{Carlitz arithmetic over the moving field}

Choose a transcendence basis of coordinates
$t_1=\theta,t_2,\ldots,t_{D_F}$ of $F=\kappa(Y)$ over $\kappa$.
Write $\mathbf t=(t_2,\ldots,t_{D_F})$ and $e=[F:\kappa(\theta,\mathbf t)]$,
including inseparability.
Apply the degree bound over $\kappa$ to $Y$ for each remaining coordinate
and adjoin them successively. The tower gives $e\le H^{N_{\mathrm{amb}}}$,
where $N_{\mathrm{amb}}$ is the number of coordinates,
so $e=q^{o(N)}$.
For each $j$ put $K_j=\kappa(t_i:i\ne j)$ and use
\[
 h_j(x)=\frac1e\sum_w[\kappa(w):K_j]\ord_w^-(x),
 \qquad h=\sum_jh_j ,
\]
where $w$ runs over the closed points of the normal projective
$K_j$-curve of $F$, with zero pole degree for $x=0$.
Thus $h(\theta)=1$. Projecting to the basis and one further
coordinate gives a primitive equation of degree at most $H$.
By the Gauss norm formula in $t_j$, its $t_j$-degree divided
by its degree in that coordinate bounds $h_j$ (use the
primitive irreducible factor over $K_j[t_j]$). Hence each
coordinate has $h\le D_FH$, including the basis coordinates.

For $j>1$ the coefficients of $C_a$ are constant for $h_j$,
so $h_j(C_a x)=q^{\deg a}h_j(x)$ for $a\ne0$ by pole orders.
For $a=0$ the image is zero and has height zero. If $x$ is
transcendental over $k$, extend $\theta,x$ to a transcendence
basis by exchange with some $t_j$, $j>1$, keeping all other
basis entries. Then $x$ is nonconstant over $K_j$, so
$h_j(x)\ge1/e$. For $j=1$ the finite places give exact scaling for the local
positive parts. At $w$ above infinity, writing $a_w=-\ord_w\theta$,
the one-step error is at most $qa_w/(q-1)$ by the escape
threshold $a_w/(q-1)$. Since
$\sum_{w\mid\infty}[\kappa(w):K_1]a_w=e$, telescoping bounds
the discrepancy for $h_1$ by $C_q=q/(q-1)^2$. Thus
$\widehat h(x)=\lim_{l\to\infty}q^{-l}h(C_{\theta^l}x)$ satisfies
$|\widehat h-h|\le C_q$, $\widehat h(C_ax)=q^{\deg a}\widehat h(x)$
for $a\ne0$ (and $\widehat h(C_0x)=0$),
and $\widehat h(x+y)\le\widehat h(x)+\widehat h(y)$, by
commutation with the iterates and additivity. In the transcendental
case the unchanged $j$-th summand gives $\widehat h(x)\ge1/e$.

\begin{lemma}[small heights]
\label{lem:D.7}
There are $c,C>0$, depending only on $q$ and $\kappa$, with $\widehat h(x)\ge
c(2e)^{-C}$ for every non-torsion $x\in F$.
\end{lemma}

\begin{proof}
For $x$ transcendental over $k$ this was just shown.  If $x$ is algebraic
over $k$, then $x\in\kbar$, $[k(x):k]\le e[\kappa:\Fq]$ (as
$[\kappa(\theta,\mathbf t)(x):\kappa(\theta,\mathbf t)]\le e$ and $\mathbf t$ is algebraically
independent over $\kappa(\theta,x)$),
and $\widehat h(x)$ is its usual Carlitz canonical height.
Indeed $x$ and its iterates are algebraic over each $K_j$ with
$j>1$, so those heights vanish. For $j=1$ the normalized height
on $F\cap\kbar$ is the absolute height with $h(\theta)=1$,
by invariance under finite extension and adjoining the independent
variables $\mathbf t$ to the constants (equivalently by the primitive
equation formula).
Lemma~\ref{lem:D.6}, whose
proof uses only the arithmetic of the Carlitz module over $\kbar$, gives
$\widehat h(x)\ge1/(8192q^2[\kappa:\Fq]^5e^5)$.  Both lower bounds are at least
$c(2e)^{-5}$ with $c=1/(256q^2[\kappa:\Fq]^5)$.
\end{proof}

\begin{lemma}[auxiliary coefficient point]
\label{lem:D.8}
There is $b\in\mathbb F_{q^m}$ of degree exactly $m$ over $\Fq$ such that the
fibres $U_i=V_i(b)$, $i=0,1$, are nonempty and proper in $\Aff^g$, and
\eqref{eq:D.8} specializes to $H_\ell(b,U_0)=U_1^{[q^\ell]}$.
\end{lemma}

\begin{proof}
Properness fails at the zeros of a nonzero coefficient of one equation of
$V_i$, at most $q^{O(N)}$ points.  For nonemptiness, extend $T_0$ by output
coordinates $W_J$ to a transcendence basis of a dominant geometric component;
the remaining coordinates satisfy equations of degree at most the degree, and
away from the zeros of the product of their leading coefficients, a polynomial
in $W_J$ vanishing identically at at most $q^{O(N)}$ points $b$, the projection
is integral and surjective.  The coefficient divisors of $H_\ell$ involve
$\theta^{q^\nu}$ and are avoided at constant points.  Since $m\mid\ell$, $b$ is
fixed by $q^\ell$.  At least $q^m-2q^{m/2}$ elements of $\mathbb F_{q^m}$ have
degree exactly $m$, which exceeds $q^{O(N)}$ for $m=N^2$.
\end{proof}

Let $\mathfrak p$ be the minimal polynomial of $b$ and $F^c=F\Fbar$.

\emph{Division equations.} For $M=t^{d_M}+\sum_{i<d_M}c_it^i$
in $\Fq[t]$, $d_M>0$, write $g=\sum_{i<d_M}g_it^i$ and
$z=g_{d_M-1}$. Comparing coefficients in
$g^{(1)}=(t-\theta)g-y\bmod M$ gives
\[
 g_{i-1}=C_\theta(g_i)+c_i z\quad(1\le i<d_M),\qquad
 C_\theta(g_0)+c_0z=-y .
\]
The recursion determines $g$ from $z$, and the constant equation
becomes $C_M(z)=-y$. For $M=1$ the quotient is zero and there
is no top coefficient. In the homogeneous case the top coefficient
identifies the solutions with $C[M]$, since multiplication by $t$
modulo $M$ sends that coefficient to $C_\theta(z)$.
For $M=\mathfrak p$, evaluation at $b$ identifies $A/\mathfrak p$
with $\mathbb F_{q^m}$. If a homogeneous $g$ vanishes at $b$,
then $g^{(1)}(b^q)=g(b)^q=0$ and $b^q-\theta\ne0$, so $g(b^q)=0$.
Iteration gives all $m$ conjugate roots and hence $g=0$.
Finally $G=(t-\theta)g$ satisfies
$G^{(1)}=(t-\theta^q)(G-y)$ modulo $\mathfrak p$, and evaluation
of a primitive homogeneous solution gives a nonzero scalar.

\emph{The cyclotomic scalar group.} Identify $\Fq[t]$ with $A$
by $t\mapsto\theta$ for the Carlitz action. Over
$K'=\Fbar(\theta,t_2,\ldots,t_{D_F})$, a simple linear factor of
$\mathfrak p(\theta)$ is an Eisenstein place for
$C_{\mathfrak p}(X)/X$ by the prime congruence in
Section~\ref{sec:D.6}, Arithmetic inputs. A nonzero root has
degree $q^m-1$ and generates all of $C[\mathfrak p]$ as an
$A$-module. Thus the Galois action is the full scalar group
$(A/\mathfrak p)^\times$. Since $[F^c:K']\le e$, its image
over $F^c$ has index at most $e$.

Separately, any torsion point $x\in F$ is algebraic over $k$,
so $[k(x):k]\le e[\kappa:\Fq]$ as in Lemma~\ref{lem:D.7}.
The all-moduli calculation in the same arithmetic paragraph of
Section~\ref{sec:D.6} gives $q^{\deg a}\le4(e[\kappa:\Fq])^2$ for
its exact monic order $a$. In particular $\deg a=O(\log_q(2e))$.

\begin{lemma}[full Kummer translations]
\label{lem:D.9}
For the $r$ selected coordinates, the group of translations of their
$\mathfrak p$-division points over the $\mathfrak p$-torsion field of $F^c$ is
$(A/\mathfrak p)^r$.
\end{lemma}

\begin{proof}
Put $L'=F^c(C[\mathfrak p])$, $D'=A/\mathfrak p$, and choose
$v_i$ with $C_{\mathfrak p}(v_i)=y_i$. Their differences under
Galois over $L'$ give an additive $\Fp$-subgroup of
$C[\mathfrak p]^r\simeq(D')^r$, stable by conjugation under
$G'=\mathrm{Gal}(L'/F^c)\subseteq(D')^\times$. Indeed the
division fields together with the torsion are splitting fields
of separable polynomials, and conjugation acts on differences
by the torsion action. For large $N$,
$|G'|\ge(q^m-1)/e>q^{m/2}-1$, larger than the unit group of
any proper subfield of $D'$. Thus $G'$ generates $D'$ as a
ring and the subgroup is a $D'$-space.

If it is proper, choose a nonzero annihilating row over $D'$,
with representatives $b_i\in A$. Then
$x_0=\sum_i C_{b_i}v_i$ is fixed by the translations, so
$x_0\in L'$ and $C_{\mathfrak p}x_0=Z:=\sum_i C_{b_i}y_i$.
Write $f_0(g)=gx_0-x_0\in C[\mathfrak p]$ for $g\in G'$.
Choose $c\ne1$ in $G'$. Since $G'$ is abelian the cocycle
identity gives $(c-1)f_0(g)=(g-1)f_0(c)$. Therefore for
$\delta=(c-1)^{-1}f_0(c)\in C[\mathfrak p]$ the point
$x=x_0-\delta$ lies in $F^c$ and satisfies $C_{\mathfrak p}x=Z$.
There is only one such point in $F^c$, since $c$ fixes no
nonzero $\mathfrak p$-torsion. As $Z\in F$ and $F^c/F$ is
Galois (a union of finite constant Galois extensions), uniqueness
gives $x\in F$.

Put $k_0=\lfloor(m-1)/r\rfloor$. On $u\in D'$ impose the
vanishing of the top $k_0$ coefficients of each standard
representative $b_i'$ of $ub_i\bmod\mathfrak p$. There are
$rk_0<m$ homogeneous $\Fq$-linear conditions, so take $u\ne0$
and lift it to $A$. Write $ub_i=b_i'+\mathfrak p d_i$. Then
\[
 x'=C_u x-\sum_i C_{d_i}y_i\in F,\qquad
 C_{\mathfrak p}x'=Z':=\sum_i C_{b_i'}y_i .
\]
The row is still nonzero modulo $\mathfrak p$ and
$\deg b_i'<m-k_0$ for its nonzero entries. Hence
\[
 \widehat h(x')\le q^{-k_0}r(D_FH+C_q)=q^{-\Omega(N^2)},
\]
where $m=N^2$, $1\le r\le n$ and $H=q^{o(N)}$.
Lemma~\ref{lem:D.7} gives a lower bound $q^{-o(N)}$
for a nontorsion point since $e=q^{o(N)}$. Thus $x'$ and
$Z'$ are torsion. The monic order of $Z'\in F$ has degree
$O(\log_q(2e))$ by the all-moduli bound above. Multiplying
the row by that order yields a nonzero exact relation with
coefficient degrees less than $3N^2$, contrary to selection.
\end{proof}

\subsection{The joint slice and the contradiction}

For each selected coordinate take the value at $b$ of an
inhomogeneous $G$ as above, giving a tuple $f$. Use the same
nonzero homogeneous value $\omega$ for all coordinates. The
division point for $+y_i$ is the negative of the corresponding
top coefficient.
Since $b$ is fixed by
$q^m$ and $m\mid\ell$, $H_\ell(b,f+\omega z)=f^{[q^\ell]}+\omega^{[q^\ell]}z$ and
$f^{[q^m]}=H_m(b,f)$, with the corresponding homogeneous equation for $\omega$.
Put $Z_i=\omega^{-1}(U_i-f)$; Lemma~\ref{lem:D.8} becomes $Z_0=Z_1^{[q^\ell]}$.
Choose affine-linear equations over $\Fbar$ cutting $Z_1$ in a nonempty finite
set and an isolated point $z_1$ of the slice; then $z_0=z_1^{[q^\ell]}$ lies in
the corresponding slice of $Z_0$.

\begin{lemma}[joint slice]
\label{lem:D.10}
The coordinates of $z_1$ lie in $\Fbar$.
\end{lemma}

\begin{proof}
Work over the generic point of a geometric component $Y^0$ of $Y$, with $F$
embedded in $\overline F\supseteq\Fbar(Y^0)$.  Form one algebraic set over $\Fbar$
in the variables $p$ (on $Y^0$), $f,\omega,z_0,z_1$ and the two outputs
$u_0,u_1$, imposing $(p,b,u_i)\in\overline V_i$ (the absolute models),
$u_i=f+\omega z_i$, the $m$-step equations for $f$ and $\omega$, and the slice
equations on $z_1$ and their powered forms on $z_0$; do \emph{not} impose
$z_0=z_1^{[q^\ell]}$.  All conditions have degree $q^{O(m+N)}$.  Over the generic
$p$ the selected tuple is isolated in its fibre, because the $m$-step
equations express $q^m$-th powers affine-linearly, $\omega$ is invertible, and
the slices are finite.  So the locus $W$ of the selected tuple over $\Fbar$ is a
component of dimension $D_F$, of degree $q^{O(m+N)}$.  If a coordinate $u$ of $z_1$
were nonconstant on $W$, extend it to a transcendence basis $u,u_2,\dots,u_{D_F}$ of
coordinates; the matching coordinate of $z_0$ is $u'=u^{q^\ell}$ on $W$, and
$X^{q^\ell}-u'$ is irreducible over $\Fbar(u',u_2,\dots,u_{D_F})$.
The degree bound for the projection of $W$ over $\Fbar$ to
$(u',u_2,\dots,u_{D_F},u)$ gives $q^\ell\le\deg W=q^{O(m+N)}$,
false for $\ell=N^4$, $m=N^2$.
\end{proof}

Thus $z_1\in\Fbar^r$ is fixed over $F^c$. Over
$F^c(C[\mathfrak p])$ the homogeneous value $\omega$ is fixed,
and Lemma~\ref{lem:D.9} and the evaluation isomorphism
give every translation of $f$ by $\omega\mathbb F_{q^m}^{\,r}$.
The minus sign on division points permutes this same grid.
Since $U_1$ is defined over $F^c$ and contains $f+\omega z_1$,
it contains $f+\omega z_1+\omega\mathbb F_{q^m}^{\,r}$.
But $U_1$ is contained in
the zero set of a nonzero polynomial of degree $q^{O(N)}<q^m$
(Lemma~\ref{lem:D.8}), which cannot vanish on such a grid.  This contradiction
shows $e_{Y_0}\ge n$, hence $d_0\ge n+h\ge n$, and proves
Theorem~\ref{thm:K}.  \qed

\emph{Remarks on the inputs.}  The fields to which the cited statements are
applied are the finite field $\kappa$, its algebraic closure, function fields
over them, and finite extensions of the complete discretely valued fields
$K_0$ and $E_0$; Weil's bound is not needed for the case treated here, where
the coefficient curve is the line.  Nothing in the argument requires $q\ge3$ or
excludes a degree of $P$.

\section{Proof of \texorpdfstring{Theorem~\ref{thm:N}}{Theorem N}}
\label{sec:E}

Throughout, $k=\Fq(\theta)$, $A=\Fq[\theta]$, and $v=(P)$ with
$P\in A$ monic irreducible of degree $d$.  Fix embeddings
$\iota_\infty\colon\kbar\to\Ci$ and $\iota_v\colon\kbar\to\Cv$ over $k$;
relations ``over $\kbar$'' are vectors in $\kbar^m$, acting at each place
through its embedding.  Twists act on coefficients and fix $t$:
$f^{(i)}$ raises the coefficients of $f$ to the $q^i$-th power, and here
$\sigma f=f^{(-1)}$.  Put $\Delta=t-\theta$ and
$\mathcal L_i(t)=\prod_{j=1}^i(t-\theta^{q^j})$, so $\mathcal L_i(\theta)=L_i$
and $\mathcal L_i^{(-1)}=\Delta\mathcal L_{i-1}$ for $i\ge1$.

\subsection{The Anderson--Thakur column}
Let $D_i=\prod_{j=0}^{i-1}(\theta^{q^i}-\theta^{q^j})$,
$\Pi(m)=\prod_iD_i^{m_i}$ for $m=\sum_im_iq^i$ in base $q$,
$\Gamma_n=\Pi(n-1)$ and $\Gamma_{\mathbf s}=\prod_a\Gamma_{s_a}$.
Put $\mathrm{wt}(\varnothing)=0$ and $\Gamma_\varnothing=1$.
For the empty word both readings of $F_\varnothing$ below are $1$,
so Definition~\ref{def:E.3} gives $z^\diamond_{\varnothing,v}=1$. The star expansions and their
domain conditions below concern positive depth.
The
Anderson--Thakur polynomials $H_m\in A[t]$ are defined by
\begin{equation}\label{eq:E.1}
  \sum_{m\ge0}\frac{H_m(t)}{\Pi(m)|_{\theta=t}}X^m
  =\Bigl(1-\sum_{j\ge0}\frac{\prod_{a=1}^j(t^{q^j}-\theta^{q^a})}
  {D_j|_{\theta=t}}X^{q^j}\Bigr)^{-1}.
\end{equation}
They satisfy, for $n\ge1$ and $j\ge0$,
\begin{equation}\label{eq:E.2}
  H_{n-1}^{(j)}(\theta)=\Gamma_nL_j^{\,n}S_j(n),\qquad
  S_j(n)=\sum_{a\in A_+,\ \deg a=j}a^{-n}.
\end{equation}
The interpolation identity is \cite[(3.7.4), p.~186]{AT90},
in the notation of \cite[\S\S2.4.1--2.4.3]{AT09}
and \cite[arXiv v2, (5.1.4)]{CM21}.
We use a slight sharpening of \cite[(3.7.3)]{AT90}.
For $m\ge1$ each coefficient of $H_m$ has $\theta$-degree at most
$(m-1)q/(q-1)$. Indeed, a product contributing to $X^m$ in
\eqref{eq:E.1} has $r\ge1$ factors with $\sum_i q^{j_i}=m$.
Its $\theta$-degree over $\Fq(t)$ is at most
$\sum_i q(q^{j_i}-1)/(q-1)=q(m-r)/(q-1)$.
The factor $\Pi(m)|_{\theta=t}$ is independent of $\theta$.

For an index $\mathbf s=(s_1,\dots,s_r)$ put
\begin{equation}\label{eq:E.3}
  F_{\mathbf s}(t)=\sum_{i_1>\dots>i_r\ge0}\ \prod_{a=1}^r
  \frac{H_{s_a-1}^{(i_a)}(t)}{\mathcal L_{i_a}(t)^{s_a}},\qquad F_\varnothing=1 .
\end{equation}
It has two readings: $F_{\mathbf s,\infty}$, the $\infty$-adic series,
which converges uniformly on $|t|<|\theta|^q$ (there
$|\mathcal L_i(t)|=|\theta|^{q(q^i-1)/(q-1)}$, and by the degree bound the
$a$-th factor of a term is at most
$|\theta|^{\frac q{q-1}(s_a-2q^{i_a})+O(1)}$ for $s_a\ge2$ and
$|\theta|^{-\frac q{q-1}(q^{i_a}-1)}$ for $s_a=1$),
and $F_{\mathbf s,*}\in k((1/t))$, the formal Laurent series at $t=\infty$
(each term has $1/t$-order at least $\sum_as_ai_a-\sum_a\deg_tH_{s_a-1}$).  For
a word $u$ of weight $a$ and a letter $m$, splitting according to whether
the last index is $0$ or positive gives, in both readings,
\begin{equation}\label{eq:E.4}
  \sigma F_{um}=\Delta^{-(a+m)}F_{um}+H_{m-1}^{(-1)}\Delta^{-a}F_u ,
\end{equation}
and by \eqref{eq:E.2}, $F_{\mathbf s,\infty}(\theta)=\Gamma_{\mathbf s}
\zeta_A(\mathbf s)$.  For a finite prefix-closed set $\mathcal I$ of
indices, the column $F=(F_u)_{u\in\mathcal I}$ satisfies
\begin{equation}\label{eq:E.5}
  \sigma F=\mathsf A(t)F,\qquad \mathsf A=\mathsf B\,\mathrm{diag}_{u}
  (\Delta^{-\mathrm{wt}(u)}),
\end{equation}
with $\mathsf B$ lower unitriangular (for an order refining the prefix
order), polynomial, with $\mathsf B^{-1}$ polynomial.  Let
$\Omega(t)=(-\theta)^{-q/(q-1)}\prod_{i\ge1}(1-t/\theta^{q^i})$, so that
$\sigma\Omega=\Delta\Omega$ and $\Omega(\theta)\ne0$, and
$x=\Omega^{-1}$, $x(\theta)=-\pit$.  For $M\ge\max_u\mathrm{wt}(u)$,
$\Omega^MF_\infty$ is entire: in each term the factors $(t-\theta^{q^j})$
of the denominator, at most $M$ for each $j$, cancel against $\Omega^M$.

\subsection{Evaluation of formal series at the finite place}
Put $T=1/P(t)$ and $\Theta=1/P(\theta)$, so $|\Theta|_v>1$.  The ring
$R=\{f/P^a:\deg f\le ad\}$ of functions on $\mathbb P^1\smallsetminus V(P)$ is
free over $\Fq[T]$ on $e_0=1$, $e_j=t^j/P(t)$ ($1\le j<d$): division by $P$
gives spanning, and the orders $\mathrm{ord}_{1/t}(e_jT^n)=nd+o_j$
($o_0=0$, $o_j=d-j$) are distinct, which gives independence and shows that
$(g_j)\mapsto\sum_je_jg_j(T)$ is a bijection $\Cv[[T]]^d\to\Cv[[1/t]]$
without cancellation between monomials.  Write $e_ie_j=\sum_mc_{ijm}(T)e_m$,
$c_{ijm}\in\Fq[T]$.  Let $\mathcal O_v$ be the ring of entire power series in
$T$ over $\Cv$, $\mathcal E_v=\bigoplus_je_j\mathcal O_v\subset\Cv[[1/t]]$ (a
subring), with the norms $\|\sum e_jg_j\|_{R_0}=\max_j\sup_{|T|\le R_0}|g_j|$,
and $\mathrm{ev}_\theta(\sum_je_jg_j)=\sum_je_j(\theta)g_j(\Theta)$.  Since
$e_ie_j=\sum c_{ijm}e_m$ holds at $t=\theta$ (where $P(\theta)\ne0$) and
$T(\theta)=\Theta$, $\mathrm{ev}_\theta$ is a continuous ring homomorphism.
Let $V_v=\{g/h:g,h\in\mathcal E_v,\ \mathrm{ev}_\theta(h)\ne0\}\subset\Cv((1/t))$
and $(g/h)|_{v,\theta}=\mathrm{ev}_\theta(g)/\mathrm{ev}_\theta(h)$.

\begin{lemma}\label{lem:E.1}
(1) $V_v$ is a ring, $|_{v,\theta}$ is a well defined ring homomorphism, and
$\kbar(t)_{(t-\theta)}\subseteq V_v$ (rational functions expanded at
$t=\infty$, coefficients through $\iota_v$) with $f|_{v,\theta}=f(\theta)$
there.  (2) Let $M,D\ge0$ and $l$ with $ld\ge D$.  If
$\tau=N(t)/\prod_{m=1}^n(t-\theta^{q^m})^{c_m}$ with $N\in\kbar[t]$ of degree
at most $D$, coefficients of absolute value at most $\eta$, and denominator multiplicities $c_m\in\{0,\ldots,M\}$,
then $\Omega_\Theta^MT^l\tau\in\mathcal E_v$ with
$\|\Omega_\Theta^MT^l\tau\|_{R_0}\le C(R_0)^{n+1}\eta$, where
$\Omega_\Theta(T)=(-\Theta)^{-q/(q-1)}\prod_{j\ge1}(1-T/\Theta^{q^j})$ and $C(R_0)$
depends only on $R_0,P,q,M,D,l$.  (3) If $(\tau_\alpha)$ is a countable family as
in (2), with common $M,D,l$, such that $C(R_0)^{n_\alpha+1}\eta_\alpha\to0$ for
every $R_0$ and $\mathrm{ord}_{1/t}\tau_\alpha\to\infty$, then
$f=\sum_\alpha\tau_\alpha\in V_v$ and $f|_{v,\theta}=\sum_\alpha\tau_\alpha(\theta)$.
\end{lemma}

\begin{proof}
(1) is the universal property of localization; for $f=n/m\in\kbar(t)$ with
$m(\theta)\ne0$, $nT^l,mT^l\in R\otimes\kbar\subseteq\mathcal E_v$ for large $l$,
with values $n(\theta)\Theta^l$, $m(\theta)\Theta^l\ne0$.  (2) For
$|c|\le1$ put $\kappa(c)=(P(t)-P(c))/(P(t)(t-c))$, an element of $R\otimes\Cv$.
In the basis $(e_j)$ its $e_0$-coefficient is a multiple of $T$
and its other coefficients are constants, with the scalar coefficients
of norm at most $1$. Thus $\|\kappa(c)\|_{R_0}\le\max(1,R_0)$.
Since $P(\theta)^{q^m}=P(\theta^{q^m})$, $(1-T/\Theta^{q^m})/(t-\theta^{q^m})=
\kappa(\theta^{q^m})$, and
$\Omega_\Theta^M\tau=(-\Theta)^{-\frac{Mq}{q-1}}N\prod_{m\le n}
\kappa(\theta^{q^m})^{c_m}(1-T/\Theta^{q^m})^{M-c_m}\prod_{m>n}(1-T/\Theta^{q^m})^M$.
The scalar products of the $(1-T/\Theta^{q^m})$ are entire and bounded on
$|T|\le R_0$ independently of $n$; $T^lN\in R\otimes\kbar$ has norm
$O_{R_0}(\eta)$; and each of the at most $Mn+4$ products in $\mathcal E_v$
costs a factor $\max(1,\max\sup|c_{ijm}|)$.  (3) The sum
$\sum\Omega_\Theta^MT^l\tau_\alpha$ converges in $\mathcal E_v$; its limit is
the formal sum, because Fr\'echet convergence controls each $T$-coefficient
and $\mathrm{ord}_{1/t}\to\infty$ makes each formal coefficient a finite sum.
Continuity of $\mathrm{ev}_\theta$ and (1) give the value.
\end{proof}

More generally, for signed integers $c_m\le M$ the conclusions
of parts (2) and (3) hold under the exact regularity condition
$\deg N\le ld+\sum_m c_m$ for each nonzero numerator. Indeed,
the cleared order at $1/t=0$ is $ld+\sum_m c_m-\deg N$ since
$\Omega_\Theta$ is a formal unit, so this condition is necessary
for (2). Move the negative powers into the numerator, obtaining
$N'$ of degree at most $ld+s$ with $s=\sum_m\max(c_m,0)\le Mn$.
Its coefficients still have norm at most $\eta$ since $|\theta|_v\le1$.
In the factorization in (2) with these nonnegative multiplicities
there are $s$ factors $\kappa(c)$. For a monomial $t^h$ of $N'$,
assign each of the $\max(0,h-ld)$ excess powers of $t$ to a
different such factor. Both $\kappa(c)$ and
$t\kappa(c)=1-P(c)T+c\kappa(c)$ have norm at most $\max(1,R_0)$.
The remaining factor $T^lt^{\min(h,ld)}$ ranges over a fixed
finite set in $R$. The same product estimate and the ultrametric
inequality give the bound of (2), and the proof of (3) is unchanged.

\emph{Star polylogarithms at $v$-integral points.}  For an index
$\mathbf s$ and $\mathbf z\in\kbar^r$ put
\[
  \mathrm{Li}^\star_{\mathbf s}(\mathbf z;t)=\sum_{i_1\ge\dots\ge i_r\ge0}
  \prod_az_a^{q^{i_a}}/\mathcal L_{i_a}(t)^{s_a},
\]
read in $\kbar((1/t))$.
In reversed order, $a_b=s_{r+1-b}$, $u_b=z_{r+1-b}$, $d_j=a_j+\dots+a_r$,
put $L=k(\mathbf z)$ with the place induced by $\iota_v$, and let
$\rho$ be the $t$-module on $\bigoplus_j\{X_j\in L[t]:\deg X_j<d_j\}$
given by $\rho_tX=tX-\mathcal D\mathbf x_1+E\mathbf x_1^{(1)}$, where
$\mathcal D=\mathrm{diag}(\Delta^{d_j})$, $\mathbf x_1$ is the column of
leading coefficients $X_{j,1}$ in $X_j=\sum_hX_{j,h}\Delta^{d_j-h}$, and
$E_{jk}=(-1)^{k-j}u_j\cdots u_{k-1}$ ($j\le k$).
Take $E_{jk}=0$ for $j>k$. In the expression $Ee_ru_r$ below,
$e_r$ denotes the last standard column of length $r$.
Put
$\mathscr L(X;t)=\sum_{i\ge0}B_iX^{(i)}$ with $B_0=1$,
$B_{i+1}=B_iE^{(i)}(\mathcal D^{(i+1)})^{-1}$.  Then
$\mathrm{ord}_{1/t}B_i\ge i$; $\mathscr L(\rho_tX)=t\mathscr L(X)-\mathcal
D\mathbf x_1$ (the twisted terms telescope); hence
$a(t)\mathscr L(X)=\mathscr L(\rho_aX)+\mathcal DR_{a,X}$ with $R_{a,X}$
polynomial, for $a\in\Fq[t]$; and for $X=Ee_ru_r$,
$\mathscr L(X;t)_j=(-1)^{r-j}\mathrm{Li}^\star_{\mathbf s_{\le r+1-j}}
(\mathbf z_{\le r+1-j};t)$, because both sides are the unique solution of
$Z=X+E(\mathcal D^{(1)})^{-1}Z^{(1)}$ (split off the trailing zero indices in the displayed weakly decreasing
order, or equivalently the initial zeros in the reversed order).

\begin{lemma}\label{lem:E.2}
If $|\iota_vz_a|\le1$ for all $a$, every prefix series
$\mathrm{Li}^\star_{\mathbf s_{\le j}}(\mathbf z_{\le j};t)$ lies in $V_v$.  If
moreover $|z_1|_v<1$, its value is the $v$-adically convergent series
$\sum\prod_az_a^{q^{i_a}}/L_{i_a}^{s_a}$.
\end{lemma}

\begin{proof}
Assume the arguments are $v$-integral. The $\Delta$-coordinates
of $X=Ee_ru_r$ are integral. The formula for $\rho_t$ preserves
integrality, since $t=\Delta+\theta$, the leading terms cancel
and $E$ has integral entries. It therefore induces an $\Fq$-linear
endomorphism on $\bigoplus_j\kappa_L^{d_j}$, where $\kappa_L$
is the residue field at the chosen place of $L$. This is a finite
$\Fq$-space since $L/k$ is finite. Let $a\in\Fq[t]$ be the
characteristic polynomial of this endomorphism. Then $a\ne0$
and Cayley--Hamilton gives
$Y=\rho_aX$ with $\varepsilon=\max_{j,h}|Y_{j,h}|_v<1$.
The $i$-th term of $\mathscr L(Y;t)$ is a sum
of at most $r^i$ terms $\tau$ as in Lemma~\ref{lem:E.1}(2) with $n=i$,
$c_m\le d_1$, $\deg N<d_1$ and $\eta=\varepsilon^{q^i}$, and
$\mathrm{ord}_{1/t}\tau\ge i-d_1$; so Lemma~\ref{lem:E.1}(3) applies.
Then $\mathscr L(X)=a(t)^{-1}(\mathscr L(Y)+\mathcal DR_{a,X})$ with
$a(\theta)\ne0$.  For the second assertion apply Lemma~\ref{lem:E.1}(3)
directly to the terms, with $\eta\le|z_1|^{q^{i_1}}$.
\end{proof}

Write $H_{s_a-1}=\sum_ju_{a,j}t^j$ with $u_{a,j}\in A$.  Expanding the
$H^{(i)}$ in \eqref{eq:E.3} and passing from strict to weak inequalities by
inclusion--exclusion over consecutive partitions $\mathcal B$ of
$\{1,\dots,r\}$ gives the finite identity, in $\kbar((1/t))$ and for the
$\infty$-adic sums,
\begin{equation}\label{eq:E.6}
  F_{\mathbf s}=\sum_{\mathbf j}t^{|\mathbf j|}\sum_{\mathcal B}
  (-1)^{r-|\mathcal B|}\mathrm{Li}^\star_{\mathbf s_{\mathcal B}}
  (\mathbf u_{\mathbf j,\mathcal B};t),
\end{equation}
where $\mathbf s_{\mathcal B}$ adds and $\mathbf u_{\mathbf j,\mathcal B}$
multiplies within blocks.  The arguments lie in $A$.  By
Lemmas~\ref{lem:E.1}(1) and~\ref{lem:E.2}, every $F_{u,*}$ lies in
$V_v$.

\begin{definition}\label{def:E.3}
$z^\diamond_{\mathbf s,v}=\Gamma_{\mathbf s}^{-1}F_{\mathbf s,*}|_{v,\theta}$.
\end{definition}

\subsection{Transfer from the infinite place}
Call $(\mathbf s,\mathbf z)$, $\mathbf z\in\kbar^r$, \emph{admissible} if
$|\iota_vz_a|_v\le1$ for all $a$ and, for every $j$, the terms of the
$\infty$-adic series $\mathrm{Li}^\star_{\mathbf s_{\le j}}(\mathbf z_{\le j})$
tend to $0$.
This holds if $|z_1|_\infty<|\theta|_\infty^{s_1q/(q-1)}$
and $|z_a|_\infty\le|\theta|_\infty^{s_aq/(q-1)}$ for $a\ge2$.
Fix a prefix of length $h$. If one of its arguments is zero, all
its terms vanish. Otherwise put $Q=|\theta|_\infty>1$ and
$c_a=\log_Q|z_a|_\infty-s_aq/(q-1)$.
Since $|L_i|_\infty=Q^{q(q^i-1)/(q-1)}$, the logarithm to base $Q$
of the norm of a term is
\[
  \sum_{a=1}^h q^{i_a}c_a+\frac q{q-1}\sum_{a=1}^h s_a
  \le q^{i_1}c_1+\frac q{q-1}\sum_{a=1}^h s_a .
\]
Here $c_1<0$ and only finitely many tuples have bounded $i_1$.
By the degree
bound for $H_m$, the data $(\mathbf s_{\mathcal B},\mathbf u_{\mathbf
j,\mathcal B})$ of \eqref{eq:E.6} are admissible at every finite $v$.

\begin{proposition}\label{prop:E.4}
Let $(\mathbf s_\ell,\mathbf z_\ell)$, $1\le\ell\le n$, be admissible and
$b_0,\dots,b_n\in\kbar$.  If
$b_0+\sum_\ell b_\ell\mathrm{Li}^\star_{\mathbf s_\ell}(\mathbf z_\ell)=0$ in
$\Ci$, then $b_0+\sum_\ell b_\ell\,\mathrm{Li}^\star_{\mathbf s_\ell}
(\mathbf z_\ell;t)|_{v,\theta}=0$ in $\Cv$.
\end{proposition}

\begin{proof}
Let $G$ be the column of $1$ and of all prefix series
$\mathrm{Li}^\star_{(\mathbf s_\ell)_{\le j}}((\mathbf z_\ell)_{\le j};t)$, in
either reading.  Splitting by whether the last index is positive,
$\sigma G_j=\sum_{k\le j}(z_{k+1}\cdots z_j)^{(-1)}\Delta^{-w_k}G_k$ within each
block ($w_k$ the prefix weights), so $\sigma G=\mathsf A G$ with
$\mathsf A=\mathsf B\,\mathrm{diag}(\Delta^{-w})$ and $\mathsf B$ lower
unitriangular with constant entries.  Let $M$ be the largest weight.  In the
$\infty$-reading $\psi=\Omega^MG_\infty$ is entire (each factor
$(t-\theta^{q^m})$ of a denominator occurs at most $M$ times and cancels
against $\Omega^M$, and the terms tend to $0$ uniformly on discs by
admissibility: on $|t|\le R$, after the cancellation each term of $\psi$ is at
most $C_R$ times the absolute value of the corresponding term at $t=\theta$,
which tends to $0$ by admissibility), $\sigma\psi=\Phi\psi$ with
$\Phi=\Delta^M\mathsf A\in\Mat(\kbar[t])$, $\det\Phi$ a power of $\Delta$,
and the Taylor coefficients of $\psi$ lie in a finite extension of $\ki$.
The relation $\lambda=(b_0,\dots)$ (with $0$ at the proper prefixes)
satisfies $\lambda\psi(\theta)=0$, since $G_\infty(\theta)$ is the column of
values.  By the criterion of Anderson, Brownawell and Papanikolas
\cite[Theorem~3.1.1]{ABP04},
there is $\varrho\in\kbar[t]^{1\times|G|}$ with $\varrho G_\infty=0$ and
$\varrho(\theta)=\lambda$.  The space $\mathcal V$ of rows
$r\in\kbar(t)^{1\times|G|}$ with $rG_\infty=0$ is stable under
$r\mapsto r^{(-1)}\mathsf A$.  On $\kbar((1/t))^{|G|}$ the map
$Z\mapsto\mathsf A^{(1)}Z^{(1)}$ preserves
$\mathcal V^\perp\otimes\kbar((1/t))$ (a closed subspace) and contracts
differences with zero first coordinate, each diagonal step raising the
$1/t$-order by at least $1$ and the off-diagonal entries being constants
times powers of $\Delta^{-1}$; it fixes $G_*$, the unique formal solution with
first coordinate $1$; and $\mathcal V^\perp$ contains a rational vector with
first coordinate $1$ (otherwise $e_\varnothing^*\in\mathcal V$, i.e.\ $1=0$).
So $G_*\in\mathcal V^\perp\otimes\kbar((1/t))$, $\varrho G_*=0$, and
Lemma~\ref{lem:E.1}(1) gives $\lambda\,G_*|_{v,\theta}=0$.
\end{proof}

So $\Phi^\diamond_v\colon b_0+\sum b_\ell\mathrm{Li}^\star_{\mathbf
s_\ell}(\mathbf z_\ell)\mapsto b_0+\sum b_\ell\mathrm{Li}^\star_{\mathbf
s_\ell}(\mathbf z_\ell;t)|_{v,\theta}$ is a well-defined $\kbar$-linear map on the
$\kbar$-span $\mathbb L^{\mathrm{adm}}_\infty$ of $1$ and the admissible
$\mathrm{Li}^\star$-values.  By \eqref{eq:E.6} at both readings and
$F_{\mathbf s,\infty}(\theta)=\Gamma_{\mathbf s}\zeta_A(\mathbf s)$,
\begin{equation}\label{eq:E.7}
  \zeta_A(\mathbf s)\in\mathbb L^{\mathrm{adm}}_\infty,\qquad
  \Phi^\diamond_v(\zeta_A(\mathbf s))=z^\diamond_{\mathbf s,v}.
\end{equation}

\subsection{The values of Chang and Mishiba}
For each finite place $v$ we use the following statements of Chang, Chen
and Mishiba and of Chang and Mishiba, with the embeddings $\iota_\infty$
and $\iota_v$ fixed above and in the notation of \cite{CCM22}:
$D^{\mathrm{Def}}_{\mathbf s,\kbar}$ is the set of $\mathbf x\in\kbar^r$ with
$|x_1|_\infty<|\theta|^{s_1q/(q-1)}$, $|x_a|_\infty\le|\theta|^{s_aq/(q-1)}$
$(a\ge2)$ and $|x_a|_v\le1$ for \emph{all} $1\le a\le r$.
The subset $D^{\mathrm{Conv}}_{\mathbf s,\kbar}$ additionally
requires $|x_1|_v<1$. The spans in \textup{(E1)} include $1$ and range over
all indices of positive depth.
\begin{enumerate}[label=(E\arabic*)]
\item The $\kbar$-spans of $1$ and the $\infty$-adic star values at
$D^{\mathrm{Conv}}$ and at $D^{\mathrm{Def}}$ coincide
\cite[arXiv v1, (1.3.1)--(1.3.5), Definition~1.3.6 and
Theorem~4.2.1]{CCM22}.
\item There is a $\kbar$-algebra homomorphism $\varphi_v$ from this span
to $\Cv$ taking $\mathrm{Li}^\star_{\mathbf s}(\mathbf x)$ to
$\mathrm{Li}^\star_{\mathbf s}(\mathbf x)_v$
\cite[arXiv v1, Theorem~5.1.5, Proposition~2.2.3 and \S5.2]{CCM22}.
\item On $D^{\mathrm{Def}}$ these are the continued values of Chang
and Mishiba. On $D^{\mathrm{Conv}}$ they agree with the convergent
$v$-adic series, including when some later coordinates have norm $1$
\cite[Definition~4.1.2 and Remark~4.1.3(1)]{CM19},
\cite[arXiv v1, (1.3.2)--(1.3.5) and \S2.3]{CCM22}.
\item Write $b_\ell=(-1)^{\mathrm{dep}(\mathbf s_\ell)-1}
b_\ell^{\mathrm{CM}}/\Gamma_{\mathbf s}$, where
$b_\ell^{\mathrm{CM}}\in A$ denotes the coefficient in
\cite[arXiv v2, Theorem~5.2.5]{CM21}. Then
\[
 \zeta_A(\mathbf s)=\sum_\ell b_\ell
 \mathrm{Li}^\star_{\mathbf s_\ell}(\mathbf u_\ell),\qquad
 \zeta_A(\mathbf s)_v=\sum_\ell b_\ell
 \mathrm{Li}^\star_{\mathbf s_\ell}(\mathbf u_\ell)_v
\]
by \cite[arXiv v2, \S6.1.2 and Definition~6.1.1]{CM21}.
For these very triples we have
\textup{(E4(H))} $\mathbf u_\ell\in D^{\mathrm{Def}}_{\mathbf s_\ell,\kbar}$.
Indeed Chang and Mishiba state that every $\mathbf u_\ell$ is an integral
point, in $A^{\mathrm{dep}(\mathbf s_\ell)}$, and that each coordinate
$x_a$ of $\mathbf u_\ell$ satisfies $|x_a|_\infty<|\theta|^{s_aq/(q-1)}$,
where $s_a$ is the $a$-th entry of $\mathbf s_\ell$
\cite[arXiv v2, Remark~4.1.3, Theorem~5.2.5 and \S5.3, p.~28]{CM21}; this
is \textup{(E4(H))}.  In detail, \cite[arXiv v2, (5.1.7)--(5.1.8),
Proposition~5.2.2 and Remark~5.2.6, (5.2.7)]{CM21} indexes the terms, with
multiplicity,
by the coefficient choices $\mathbf j$ and consecutive partitions
$\mathcal B$ of \eqref{eq:E.6}, using the identity partition in
depth one. In a block $B$ the argument $\prod_{a\in B}u_{a,j_a}$
belongs to $A$, hence has norm at most $1$ at $v$, and its norm
at infinity is strictly less than
$|\theta|_\infty^{(\sum_{a\in B}s_a)q/(q-1)}$.
Moreover $b_\ell^{\mathrm{CM}}=(-1)^{r-1}\theta^{|\mathbf j|}$,
so $b_\ell=(-1)^{r-|\mathcal B|}\theta^{|\mathbf j|}/\Gamma_{\mathbf s}$.
The same coefficients occur at both places. We divide in $k$ by
$\Gamma_{\mathbf s}\ne0$, which need not be a unit at $v$.
\end{enumerate}

\begin{proposition}\label{prop:E.5}
Assume \textup{(E1)--(E4)}.  Then $z^\diamond_{\mathbf s,v}=\zeta_A(\mathbf s)_v$
for every index $\mathbf s$ and every finite place $v$.
\end{proposition}

\begin{proof}
The empty index gives $1$ on both sides. Fix $v$ and a nonempty
index $\mathbf s$. Every point of $D^{\mathrm{Def}}$ is admissible by the
prefix estimate above. On $1$ and on each generator from
$D^{\mathrm{Conv}}$, the maps $\Phi^\diamond_v$ and $\varphi_v$
agree by Lemma~\ref{lem:E.2} and \textup{(E2)--(E3)}.
By linearity and \textup{(E1)} they agree on the whole
$D^{\mathrm{Def}}$ span. The convergent presentation in this
argument may depend on $v$ and may involve other indices.

By \eqref{eq:E.6} and the coefficient bounds, $\zeta_A(\mathbf s)$
belongs to this span. On the zeta algebra we have
$\varphi_v|_{\Zbar}=\phi_v$ by
\cite[arXiv v1, (2.3.4)--(2.3.5) and the opening of \S5.2]{CCM22}.
Indeed, \textup{(E4(H))} places each term of the specified first
expansion in \textup{(E4)} in the domain of the generator rule
\textup{(E2)}. Its image is the corresponding continued term in
the second expansion with the same coefficient. Thus
\eqref{eq:E.7} gives
\[
 z^\diamond_{\mathbf s,v}
 =\Phi^\diamond_v(\zeta_A(\mathbf s))
 =\varphi_v(\zeta_A(\mathbf s))
 =\phi_v(\zeta_A(\mathbf s))=\zeta_A(\mathbf s)_v .\qedhere
\]
\end{proof}

\subsection{An entire column at the finite place}
Fix a finite prefix-closed set $\mathcal I$ containing $\varnothing$,
put $m=|\mathcal I|$, $J=\sum_{u\in\mathcal I}\mathrm{wt}(u)$,
and take an integer $M\ge\max_u\mathrm{wt}(u)$.
For all the finitely many terms of \eqref{eq:E.6} for this
family, let $b\in\Fq[t]$ be the product of the nonzero multipliers
$a$ from Lemma~\ref{lem:E.2}, with empty product $1$.
Since $B_{i+1}\mathcal D^{(i+1)}=B_iE^{(i)}$, the cancellation
in the multiplier identity gives
\[
 b\mathscr L(X)=(b/a)\mathscr L(Y)+(b/a)\mathcal D R_{a,X}.
\]
Thus $bF_{u,*}$ is a polynomial plus a finite sum of polynomial
multiples of coordinates of $\mathscr L(Y)$. Each such $Y$ has
$\varepsilon<1$. At level $i$ the denominator multiplicities are
bounded by the weight of the term, hence by $M$. The fixed
polynomial factors add only a bounded numerator degree and a
constant factor to the coefficient bound $\varepsilon^{q^i}$
for the terms from $\mathscr L(Y)$.
The orders at $1/t=0$ are at least $i-O(1)$ since each
successive factor of $B_i$ contributes at least one denominator
power.
For $l$ large enough to clear all these numerator degrees and
polynomial remainders, Lemma~\ref{lem:E.1}(2) gives, on each
disc of radius $R_0$, a bound
$C(R_0)^{i+1}\varepsilon^{q^i}$ after multiplication by
$\Omega_\Theta^MT^l$, enlarging $C(R_0)$ if necessary.
This tends to zero, and there are finitely many terms at each
level. By the ultrametric inequality and the formal convergence
argument of Lemma~\ref{lem:E.1}(3),
$\Omega_\Theta^MbT^l F_{u,*}\in\mathcal E_v$ for all $u$
and all sufficiently large $l$.
Choose sufficiently large integers $l_u$, increasing with the weight,
such that $d(l_u-l_{u'})\ge\deg_t\mathsf B_{uu'}$ whenever
$\mathsf B_{uu'}\ne0$. This is possible since every off-diagonal
nonzero entry comes from a proper prefix and the diagonal is $1$.
Write
$S_u=\Omega_\Theta^MbT^{l_u}F_{u,*}=\sum_je_j\Psi_{u,j}(T)$ with $\Psi_{u,j}$
entire.  Since $\sigma$ fixes $t$, $T$, $e_j$ and $b$, and
$\sigma\Omega_\Theta=(T-\Theta)\Omega_\Theta$,
\[
  \sigma S=\mathfrak A\,S,\qquad
  \mathfrak A=(T-\Theta)^M\,\mathbf D_l\mathsf A\mathbf D_l^{-1},\quad
  \mathbf D_l=\mathrm{diag}(T^{l_u}).
\]
Put $R_{\kbar}=R\otimes_{\Fq}\kbar$. In fact
$H_m\in\Fq[\theta^q,t]$, since $H_m\in A[t]$ and
\eqref{eq:E.1} expresses it in $\Fq(t)[\theta^q]$.
Thus $H_m^{(-1)}\in A[t]$ and \eqref{eq:E.4} gives
$\mathsf B_{uu'}\in A[t]$. For a nonzero entry put
$w=\mathrm{wt}(u')$. We have
\[
 \mathfrak A_{uu'}=
 \bigl(T^{l_u-l_{u'}}\mathsf B_{uu'}\bigr)
 \left(\frac{T-\Theta}{t-\theta}\right)^w
 (T-\Theta)^{M-w}\in R_{\kbar}.
\]
Indeed the first factor lies in $R\otimes_{\Fq}A$ by the
degree inequality, $w\le M$, and
\[
 \frac{T-\Theta}{t-\theta}
  =\frac{P(\theta)-P(t)}{P(t)P(\theta)(t-\theta)}
  \in R\otimes_{\Fq} k
\]
since the divided difference has $t$-degree at most $d-1$.
Taking multiplication matrices in the basis $(e_j)$ of the free
$\kbar[T]$-module $R_{\kbar}$ gives
\begin{equation}\label{eq:E.8}
  \sigma\Psi_v=\Phi_v(T)\Psi_v,\qquad \Phi_v\in\Mat_{dm}(\kbar[T]),\qquad
  \det\Phi_v=c\,T^J(T-\Theta)^{dmM-J},\ c\in\kbar^\times ,
\end{equation}
because $\det\Phi_v$ is the norm from $\kbar(t)$ to $\kbar(T)$ of
$\det\mathfrak A=(T-\Theta)^{mM}\Delta^{-J}$, and, $t$ being a root of the monic
$P(X)-1/T$, the norm of $t-\theta$ is $(-1)^d(T-\Theta)/(\Theta T)$.  In
particular $\det\Phi_v(\Theta^{1/q^i})\ne0$ for $i\ge1$.  Let $\mathcal P(t)$ be
the matrix $(X_{u,j})\mapsto(\sum_je_j(t)X_{u,j}/(b(t)T^{l_u}))_u$, with
entries in $\Fq(t)$, regular at every $\theta_i=\theta^{1/q^i}$, $i\ge0$.  Then
\begin{equation}\label{eq:E.9}
  \mathcal P\Phi_v=(T-\Theta)^M\mathsf A\,\mathcal P,\qquad
  \mathcal P\Psi_v=\Omega_\Theta^MF_*,\qquad
  F_*|_{v,\theta}=\Omega_\Theta(\Theta)^{-M}\mathcal P(\theta)\Psi_v(\Theta),
\end{equation}
the last by Lemma~\ref{lem:E.1}.
The coordinates of $\Psi_v/\Omega_\Theta^M$ belong to $k[[T]]$,
since $bT^{l_u}F_{u,*}\in k[[1/t]]$ and
$(g_j)\mapsto\sum_je_jg_j$ is a bijection $k[[T]]^d\to k[[1/t]]$.
Write $\Omega_\Theta=\sum_{n\ge0}a_nT^n$ and put $a_{-1}=0$.
The twist equation gives
$a_n=(a_{n-1}-\Theta a_n)^q$, so $a_n\in\kbar$ by induction.
The product for $\Omega_\Theta$ puts all $a_n$ in
$\Fq((1/\Theta))((-\Theta)^{1/(q-1)})$.
Thus the Taylor coefficients of $\Psi_v$ are algebraic over
$\Fq(\Theta)$ and lie together in a finite extension of
$\Fq((1/\Theta))$, since $k/\Fq(\Theta)$ is finite.
We adapt the finite-place construction of
\cite[v2, Definition~2.3, (6), Propositions~3.3 and~3.5, (11)]{Tsu26a}.
Tsui uses strict sums with nonzero algebraic arguments, the first
of $v$-norm less than $1$ and the others of norm at most $1$,
and a column with one scalar and $rd$ trace coordinates for an
index of depth $r$. Here we use $dm$ basis coordinates for the
prefix family. The multiplier argument above supplies the extension
to the $v$-integral star arguments of \eqref{eq:E.6}.

\subsection{Lifting at the finite place}
Use Chang's refined criterion \cite[Theorem~1.2(1)]{Cha09}
in the entire-series form of
\cite[arXiv v1, \S2.1 and Theorem~2.2.1]{Che25}, with rational
parameter $\Theta$, variable $T$ and evaluation point $\Theta$.
Indeed $k/\Fq(\Theta)$ is finite since $P(\theta)=1/\Theta$.
The place below $v$ is infinity for $\Fq(\Theta)$, so $k_v$ is
finite over $\Fq((1/\Theta))$. We may therefore use $\kbar$ and
$\Cv$ as the algebraic closure and the completed local algebraic
closure, respectively, rescaling the absolute value by a positive
power to give $|\Theta|=q$. This preserves infinite radius.
The $dm$ entries of $\Psi_v$ are entire with algebraic coefficients
in a common finite local extension as just proved. They satisfy
\eqref{eq:E.8} with a square polynomial matrix and coefficientwise
inverse $q$-Frobenius. Since $\Theta$ is nonzero and transcendental
over $\Fq$, each $\Theta^{1/q^i}$ for $i\ge1$ avoids both $0$ and
$\Theta$, hence is not a zero of the determinant.
Thus for every $\rho\in\kbar^{1\times dm}$ with $\rho\Psi_v(\Theta)=0$
there is $r\in\kbar[T]^{1\times dm}$ with $r(\Theta)=\rho$ and $r\Psi_v=0$.

For a subspace $W$ of $\kbar(t)^N$ and $a\in\kbar$, the fibre $W[a]$ is the
reduction modulo $t-a$ of $W\cap\kbar[t]_{(t-a)}^N$; it has dimension $\dim W$,
and $(W^\perp)[a]=W[a]^\perp$.  Let $W_0\subseteq\kbar(T)^{dm}$ be the smallest
subspace whose scalar extension contains $\Psi_v$, let
$W=\kbar(t)\otimes_{\kbar(T)}W_0$ and $U=\mathcal PW\subseteq\kbar(t)^m$.

\begin{lemma}\label{lem:E.6}
\textup{(1)} $\sigma W=\Phi_vW$ and $\sigma U=\mathsf AU$; $W_0$ is defined over
$k(T)$ and $U$ over $k(t)$.  \textup{(2)} If $\lambda\in\kbar^{1\times m}$
satisfies $\lambda\,F_*|_{v,\theta}=0$, then $\lambda\,U[\theta]=0$.
\end{lemma}

\begin{proof}
(1) The row relations $r$ of $\Psi_v$ satisfy $r\mapsto\sigma(r)\Phi_v$, with
equality of dimensions, so $\sigma W_0=\Phi_vW_0$; apply $\mathcal P$, which is
$\sigma$-fixed, and \eqref{eq:E.9}.  A relation over $\kbar[T]$, with
coefficients expanded in a $k$-basis $(\varepsilon_\beta)$ of a finite extension,
splits into relations over $k[T]$, because $\Psi_v/\Omega_\Theta^M$ has
coordinates in $k[[T]]$ and $\sum\varepsilon_\beta f_\beta=0$ with $f_\beta\in
k[[T]]$ forces every $f_\beta=0$.

(2) By \eqref{eq:E.9}, $\lambda\mathcal P(\theta)\Psi_v(\Theta)=0$; the
criterion gives $r$ with $r\Psi_v=0$, $r(\Theta)=\lambda\mathcal P(\theta)$, so
$r\in W^\perp$ is regular at $t=\theta$ with value $\lambda\mathcal P(\theta)$,
and $\lambda\mathcal P(\theta)W[\theta]=0$.  Put
$\delta_i=\dim\mathcal P(\theta_i)W[\theta_i]$.  Since $(\sigma f)(a^{1/q})=
f(a)^{1/q}$, taking fibres in $\sigma W=\Phi_vW$ at $\theta_i$ ($i\ge1$), where
$\Phi_v(T(\theta_i))$ and $\mathsf A(\theta_i)$ are invertible and
$T(\theta_i)\ne\Theta$, gives
$\overline\sigma\bigl(\mathcal P(\theta_{i-1})W[\theta_{i-1}]\bigr)=
(T(\theta_i)-\Theta)^M\mathsf A(\theta_i)\mathcal P(\theta_i)W[\theta_i]$, with
$\overline\sigma$ the coordinatewise $q$-th root; so $\delta_{i-1}=\delta_i$.  The
$\theta_i$ are pairwise distinct (Lemma~\ref{lem:3.1}), and outside finitely many points
$\mathcal P(a)W[a]$ has dimension $\dim U$; hence $\delta_0=\dim U=\dim U[\theta]$.
Since $\mathcal P$ is regular at $\theta$, $\mathcal P(\theta)W[\theta]\subseteq
U[\theta]$, hence equality, and $\lambda U[\theta]=0$.
\end{proof}

\subsection{Descent through the infinite place}
Let $\mathcal K_\infty$ be the fraction field of $\Ci\langle t\rangle$.  For
$u,j\in\mathcal I$ put $Y_{u,j}=x^{\mathrm{wt}(j)}F_{\beta,\infty}$ if
$u=j\beta$, and $Y_{u,j}=0$ if $j$ is not a prefix of $u$.
Here $\beta$ may be empty, and $F_\beta$ is defined for all
suffixes whether or not they belong to $\mathcal I$.
By
\eqref{eq:E.4} applied to the tail $\beta$, each column of $Y$ solves
$\sigma Z=\mathsf AZ$, so $\sigma Y=\mathsf AY$; $Y$ is triangular with
diagonal entries $x^{\mathrm{wt}(j)}\ne0$, so $Y\in\GL_m(\mathcal K_\infty)$,
and its row $\varnothing$ is $e_\varnothing$.

\begin{proposition}\label{prop:E.7}
There is $c\in\Fq(t)^m$ with $c_\varnothing=1$, $c_j=0$ unless
$(q-1)\mid\mathrm{wt}(j)$, such that every $\lambda\in\kbar^{1\times m}$ with
$\lambda\,F_*|_{v,\theta}=0$ satisfies $\lambda\,(Yc)(\theta)=0$ in $\Ci$.
\end{proposition}

\begin{proof}
Let $U_{\mathcal K}=\mathcal K_\infty\otimes U$ and $C=Y^{-1}U_{\mathcal K}$.  By
Lemma~\ref{lem:E.6}(1), $\sigma C=(\mathsf AY)^{-1}\mathsf AU_{\mathcal K}=C$.
The reduced echelon basis of a $\sigma$-stable subspace is $\sigma$-fixed, by
uniqueness; by Lemma~\ref{lem:3.6} its entries lie in $\Fq(t)$, so
$C=\mathcal K_\infty\otimes C_0$ with $C_0\subseteq\Fq(t)^m$.  The
$\varnothing$-coordinate is nonzero on $U$, because the scalar extension of
$W_0$ contains $\Psi_v$ and so $U$ contains $\Omega_\Theta^MF_*$ after scalar
extension, with $\varnothing$-coordinate $\Omega_\Theta^M\ne0$; since row
$\varnothing$ of $Y$ and of $Y^{-1}$ is $e_\varnothing$, it is nonzero on $C$,
hence on $C_0$.  This gives $c\in C_0$ with $c_\varnothing=1$, and $Yc\in
U_{\mathcal K}$.

The extension $\ki((-\theta)^{1/(q-1)})/\ki$ is cyclic of degree $q-1$; for
$\lambda\in\Fq^\times$ let $\gamma_\lambda$ be an automorphism of $\Ci$ over
$\ki$ with $\gamma_\lambda((-\theta)^{1/(q-1)})=\lambda(-\theta)^{1/(q-1)}$,
acting on $\mathcal K_\infty$ through the coefficients.  It commutes with
$\sigma$, fixes $t$, $k$, the $F_{\beta,\infty}$ (whose coefficients lie in
$\ki$) and $c$, and maps $x$ to $\lambda x$ (as $\lambda^q=\lambda$).  Since $U$
is defined over $k(t)$, $\gamma_\lambda(U_{\mathcal K})=U_{\mathcal K}$, and
$\gamma_\lambda(Yc)=Y\,\mathrm{diag}(\lambda^{\mathrm{wt}(j)})c\in U_{\mathcal
K}$.  Averaging over $\Fq^\times$, with $q-1$ invertible in $\Fq$, replaces
$c_j$ by $0$ when $(q-1)\nmid\mathrm{wt}(j)$ and keeps $c_\varnothing=1$.

The entries of $Yc$ are meromorphic on $|t|<|\theta|^q$ and regular at
$t=\theta$ ($c$ has its poles in $\Fbar$, $\Omega(\theta)\ne0$).  Let
$r_1,\dots,r_s$ be a basis of $U^\perp\cap\kbar[t]_{(t-\theta)}^{1\times m}$
over $\kbar[t]_{(t-\theta)}$; their values at $\theta$ span
$U[\theta]^\perp$.  Each $r_i(Yc)$ vanishes in $\mathcal K_\infty$, hence on
the disc, hence at $\theta$; so $(Yc)(\theta)\in U[\theta]\otimes\Ci$.  By
Lemma~\ref{lem:E.6}(2), $\lambda\,(Yc)(\theta)=0$.
\end{proof}

\subsection{End of the proof of \texorpdfstring{Theorem~\ref{thm:N}}{Theorem N}}
Let $K'$ be either $k$ or $\kbar$, and write $\mathcal Z(K')$
for $\cZ$ or $\Zbar$, respectively. Take $f\in\mathcal Z(K')$
with $\phi_v(f)=0$. By \cite[Theorem~3(ii)--(iii)]{Tha10}
the $\Fp$-span of the positive-depth values at infinity is closed
under products. Adjoining $1$ and taking the $K'$-span inside
$\Ci$ gives a $K'$-algebra by distributivity, hence precisely
$\mathcal Z(K')$. Write
$f=\sum_{u\in\mathcal I}a_u\zeta_A(u)$ with $a_u\in K'$,
taking $\mathcal I$ to be the prefix closure of the finitely
many indices used together with $\varnothing$ and setting unused
coefficients to zero.
Set $\lambda=(a_u/\Gamma_u)_{u\in\mathcal I}$. Using
Proposition~\ref{prop:E.5} for nonempty $u$ and
$F_\varnothing=1=\phi_v(1)$ for the empty index, we obtain in $\Cv$
\[
  \lambda\, F_*|_{v,\theta}
    =\sum_{u\in\mathcal I}\iota_v(a_u)\zeta_A(u)_v
    =\phi_v(f)=0 ,
\]
where the row on the left acts via $\iota_v$.
By Proposition~\ref{prop:E.7}, $\lambda(Yc)(\theta)=0$ at
infinity. The terms with $j=\varnothing$ sum to $f$ since
$c_\varnothing=1$. Moving the other terms to the opposite side
and using $x(\theta)=-\pit$ and
$F_{\beta,\infty}(\theta)=\Gamma_\beta\zeta_A(\beta)$,
including $\beta=\varnothing$ when $j=u$, gives
\[
  f=-\sum_ua_u\Gamma_u^{-1}\sum_{\substack{u=j\beta,\ j\ne\varnothing\\
  (q-1)\mid\mathrm{wt}(j)}}c_j(\theta)\,(-\pit)^{\mathrm{wt}(j)}\,
  \Gamma_\beta\,\zeta_A(\beta),
\]
with $c_j(\theta)\in k$, since $c_j\in\Fq(t)$ and $\theta$ is
transcendental over $\Fq$. Write $q=p^e$. For $n=q-1>0$ the
Euler--Carlitz formula \cite[\S4.4.1, Theorem~4.4.2, (11)]{CPY11}
gives
\[
 \zeta_A(q-1)=\gamma\,\pit^{\,q-1},
 \qquad \gamma\in\Fp(\theta)\subseteq k .
\]
Here the monic sum is for $\mathbb F_{p^e}[\theta]$, and changing
the generator of the period lattice by an element of $\Fq^\times$
does not change its $(q-1)$st power. The unique monic term of
degree zero is $1$, while the entire positive-degree tail has norm
at most $|\theta|_\infty^{-(q-1)}<1$. Hence $\gamma\ne0$.
For each nonempty prefix in the sum put
$h=\mathrm{wt}(j)/(q-1)\in\mathbb Z_{\ge1}$. Then
\[
 (-\pit)^{\mathrm{wt}(j)}
 =\zeta_A(q-1)\,(-1)^{h(q-1)}\gamma^{-h}\zeta_A(q-1)^{h-1}.
\]
All remaining scalar factors belong to $K'$, so
$f\in\zeta_A(q-1)\mathcal Z(K')$.
Conversely $\phi_v$ kills $\zeta_A(q-1)$ by
\cite[Theorem~1.2.3(2)]{CCM22} and is an algebra homomorphism
on both algebras. This proves the two equalities. \qed

\section{Proof of \texorpdfstring{Theorem~\ref{thm:36.3}}{the skew rank theorem}}
\label{sec:F}

Notation: $[i]=\theta^{q^i}-\theta$, $D_0=1$, $D_i=[i]D_{i-1}^q$, $c_i=D_i^{-1}$,
so $\mathbf E=\sum_ic_i\tau^{ei}$.  For $f=\sum f_r\tau^r\in\cD$ let
$\mathrm{low}(f)=\min\{r:f_r\ne0\}$.  It suffices that $B$ is perfect.  A
prime is a monic irreducible $P\in A$, of degree $m$, with $Q_m=q^m$.  We prove:
\emph{if $N\in\cD^{h\times h'}$ satisfies $MN=0$ and the rows of $XN$ are
$k$-linearly independent, then every $b\in\cD^{1\times n}$ with $bM=0$ is
zero.}  This implies Theorem~\ref{thm:36.3}: by Gaussian elimination over
the division ring $\cD$ there is $N$ with $MN=0$ such that every solution of
$Mw=0$ in a left $\cD$-module is $Nw'$; if $c\in k^n$ and $cXN=0$ then
$c(Xw)=0$, so $c=0$.

\subsection{Reductions}
(a) $\cD$ is a division ring, $\mathrm{low}(fg)=\mathrm{low}f+\mathrm{low}g$,
and $\mathbf E\in\mathcal R^\times$ since $c_0=1$.  (b) Replacing $b$ by
$\tau^sb$ and $N$ by $N\tau^{s'}$ we may assume $b\in\mathcal R^{1\times n}$,
$N\in\mathcal R^{h\times h'}$, so $Z=XN\in\mathcal R^{n\times h'}$.  (c) The
$k$-independence of the rows of $Z=(\sum_sz_{ijs}\tau^s)$ is witnessed by a
finite set $\mathcal W$ of pairs $(j,s)$: the subspaces
$\{c\in k^n:\sum_ic_iz_{ijs}=0\ \forall(j,s)\in\mathcal W\}$ decrease with
$\mathcal W$, have intersection $0$, and stabilize.  (d) Since
$X^{q^j}-X$ is separable with root set $\mathbb F_{q^j}$, $[j]$ is the product
of the primes of degree dividing $j$, each once: $v_P([j])=1$ if $m\mid j$
and $0$ otherwise; hence
$v_P(D_i)=\sum_{j\le i,\,m\mid j}q^{i-j}$, $c_i$ is $P$-integral iff $i<m$,
and $D_i\mid D_{i+1}$.

\subsection{Tame series and transport to a global field}
For a finitely generated $A$-subalgebra $R\subseteq B$ put $R\langle
I\rangle=R[D_I^{-1}]$ ($I\ge0$), $R\langle I\rangle=R$ ($I<0$), and call
$f\in\cD$ \emph{$(R,s,t)$-tame} if $f_r^{p^s}\in R\langle\lfloor(r+t)/e
\rfloor\rangle$ for all $r$.  Elements of $B\{\tau\}$ and $\mathbf E$ are tame;
sums, products and inverses of tame series are tame (for a product, with
$s_1+s_2+\max(0,-\mathrm{low}f)$ and pole shift
$\max(t_1-\mathrm{low}g,t_2-\mathrm{low}f)$; for $f^{-1}$, with the ring $R\langle I_0\rangle[a^{-p^s}]$,
$I_0=\lfloor(\mathrm{low}f+t)/e\rfloor$, $a=f_{\mathrm{low}f}$, depth
$s+\max(0,\mathrm{low}f)$ and pole shift $t+2\,\mathrm{low}f$, from the
explicit inverse $f^{-1}=(1+g)^{-1}\tau^{-\mathrm{low}f}a^{-1}$; in
$(1+g)^{-1}=\sum_k(-g)^k$ the coefficient of $\tau^n$ is a finite sum of
products of coefficients of $g$ raised to nonnegative powers of $p$, so
the depth does not grow with $k$); so the tame series form a
division subring $\mathcal T\subseteq\cD$ containing the entries of $M$.
Gaussian elimination over $\mathcal T$ computes the same rank as over $\cD$,
so if a nonzero $b$ with $bM=0$ exists, one exists over $\mathcal T$, and the
right kernel has a basis $\tilde N$ over $\mathcal T$ with $N=\tilde NC$; the
rows of $X\tilde N$ are still $k$-independent.  Fix one $(R,s,t)$ for the
finitely many series involved.

\emph{Specialization.}  Let $R_k=R[(A\smallsetminus0)^{-1}]$, a finitely
generated $k$-domain, $V$ the $k$-span of the $z_{ijs}^{p^s}$, $(j,s)\in
\mathcal W$, and $f_1$ the $p^s$-th power of a nonzero coefficient of $b$.
There is a $k$-algebra map $\psi\colon R_k\to\kbar$, injective on $V$ and with
$\psi(f_1)\ne0$: take a Noether normalization $k[t_1,\dots,t_\delta]\subseteq
R_k$, the norm form $\Phi(c,t)=N(\sum c_\mu v_\mu)\in k[t][c]$ and
$\prod_iN(f_i)$, a point $\xi$ of $\kbar^\delta$ with
$\xi_\ell=\beta^{(\Delta+1)^{\ell-1}}$ for $\beta$ of degree
$>(\Delta+1)^\delta$ over $k$ ($\Delta$ a bound for the partial degrees in $t$ of $\Phi(c,t)$, uniform in $c$, and of the $N(f_i)$), at which no
nonzero polynomial of partial degrees $\le\Delta$ vanishes, and a maximal
ideal of $R_k$ over $(t-\xi)$; Cayley--Hamilton shows that $\psi(x)=0$ forces
$N(x)(\xi)=0$.  Applying $\psi$ coefficientwise (extended to $p$-power roots
and to the $R\langle I\rangle$, which is possible since $\psi(D_I)=D_I\ne0$)
preserves $bM=0$, $M\tilde N=0$, $b\ne0$, and the witnesses of independence.
So we may assume $B=\kbar$, with all coefficients in $L^{1/p^{s}}$ for a
finite extension $L/k$; let $L_0$ be the Galois closure of the separable
closure of $k$ in $L$, $L^{p^{t'}}\subseteq L_0$, $s_1=s+t'$, and replace $b$
by $\tau^{s_1}b$.  Then: \emph{the coefficients of $b$ and of $b\mathbf E$ lie
in $L_0$, those of $X,N,Z$ in $L'=L_0^{1/p^{s_1}}$; and there are a finite set
$S_{\mathrm{bad}}$ of primes, containing the primes ramified in $L_0$, and
$s_0\ge1$ such that for every prime $P\notin S_{\mathrm{bad}}$ of degree $m$
every coefficient of index $r\le em-s_0$ of $b,N,Z,b\mathbf E,X,Y$ is integral
at every place above $P$} (the coefficient of index $r$ of a tame series has
denominators dividing $D_{\lfloor(r+t)/e\rfloor}$, a $P$-unit when
$\lfloor(r+t)/e\rfloor<m$).

\subsection{The polar identity}
Write $B_{ir}=(b_i\mathbf E)_r\in L_0$ and $z_{ijs}$ for the coefficients of
$Z=XN$.

\begin{lemma}\label{lem:F.1}
Let $P$ be a prime of degree $m$.  (1) $c_m+P^{-1}$ is $P$-integral.
(2) For $0\le j<m$, $c_{m+j}-c_m^{q^j}c_j$ is $P$-integral.
\end{lemma}

\begin{proof}
(1) $[m]=PR_m$ with $P\nmid R_m$; differentiating in $\theta$,
$-1=[m]'=P'R_m+PR_m'$, so $R_m\equiv-1/P'\pmod P$.  With
$\bar\alpha=\theta\bmod P$,
$D_{m-1}^q=\prod_{j<m}[j]^{q^{m-j}}\equiv\prod_{j<m}(\bar\alpha-
\bar\alpha^{q^{m-j}})=P'(\bar\alpha)$.  So $D_m/P=R_mD_{m-1}^q\equiv-1$.
(2) $D_{m+j}=D_m^{q^j}\prod_{i\le j}[m+i]^{q^{j-i}}$ and $[m+i]=[i]+[m]^{q^i}$;
for $1\le i\le j<m$, $[m+i]/[i]=1+\varepsilon_i$ with
$v_P(\varepsilon_i)\ge q^i$, so $D_{m+j}/(D_m^{q^j}D_j)=1+O(P^{q^j})$ and
$c_{m+j}-c_m^{q^j}c_j=c_m^{q^j}c_j\cdot O(P^{q^j})$ is integral.
\end{proof}

\begin{lemma}\label{lem:F.2}
Let $l\ge0$, let $j$ be a column, and let $P\notin S_{\mathrm{bad}}$ have degree
$m$ with $em\ge l+2s_0$.  Then
$F_{l,j}=\sum_{r=0}^l\sum_ic_m^{p^r}B_{ir}z_{ij,l-r}^{p^rQ_m}$ is integral at
every place above $P$.
\end{lemma}

\begin{proof}
Let $T_0=\lfloor(em+l)/2\rfloor+1$, so $2T_0>em+l$, $T_0-1\le em-s_0$ and
$T_0>l$, and let $\bar b,\bar N$ be the truncations of $b,N$ to exponents
$<T_0$.  Since
$bM=0$ and $MN=0$, $\bar bM\bar N=(\bar b-b)M(\bar N-N)$, whose exponents are
at least $2T_0$; so its coefficient of index $em+l$ vanishes.  In
$\bar bY\bar N$ all coefficients that occur are integral.  In
$\bar b\mathbf E(X\bar N)$ the coefficient of index $em+l$ is
$\sum b_{i,r}c_{i'}^{p^r}W_{ij,s}^{p^{r+ei'}}$ over $r+ei'+s=em+l$, $r<T_0$, with
$W=X\bar N$ integral.  The terms with $i'<m$ are integral.  For $i'=m+j'$,
$r+s=l-ej'<T_0$, so $b_{i,r}$ and $W_{ij,s}=z_{ijs}$ are true coefficients, and
$j'<m$; by Lemma~\ref{lem:F.1}(2),
$c_{m+j'}^{p^r}=c_m^{p^{r+ej'}}c_{j'}^{p^r}+(\text{integral})$, and
$p^{r+e(m+j')}=p^{r+ej'}Q_m$.  Collecting by $r'=r+ej'$ and using
$B_{ir'}=\sum_{r+ej'=r'}b_{i,r}c_{j'}^{p^r}$, the non-integral candidates add
up to $F_{l,j}$.
\end{proof}

\subsection{Local expansion at a place with Frobenius \texorpdfstring{$\sigma$}{sigma}}
Let $G=\mathrm{Gal}(L_0/k)$, $O$ the integral closure of $A$ in $L_0$, and
$\zeta_{ijs}=z_{ijs}^{p^{s_1}}\in L_0$.  For $P\notin S_{\mathrm{bad}}$ and
$\mathfrak P\mid P$, the completion of $L_0$ at $\mathfrak P$ is
$\kappa(\mathfrak P)((z))$ with $z=\theta-\hat\alpha$, $\hat\alpha$ the lift of
$\theta\bmod\mathfrak P$ to the coefficient field \cite[II~\S4, Theorem~2]{Ser79};
$P$ is unramified, so $z$ is a uniformizer.  Write $\iota$ for this embedding
and $\mathrm{coeff}_c$ for the coefficient of $z^c$.  If $\sigma\in G$ is a
Frobenius at $\mathfrak P$ ($\sigma x\equiv x^{Q_m}\bmod\mathfrak P$ on $O$), then
$\mathrm{coeff}_0\iota(\sigma\zeta)=(\mathrm{coeff}_0\iota\zeta)^{Q_m}$ for
$\mathfrak P$-integral $\zeta$.  Since $L_0/k$ is separable, $1,\theta,\dots,
\theta^{p^r-1}$ is a basis of $L_0$ over $L_0^{p^r}$; write
$B_{ir}=\sum_{a<p^r}d_{ira}^{p^r}\theta^a$ and
$\Delta^{[c]}B_{ir}=\sum_{a\ge c}\binom ac\theta^{a-c}d_{ira}^{p^r}$.  Then for
$c<p^r$, $\mathrm{coeff}_c\iota(B_{ir})=\mathrm{coeff}_0\iota(\Delta^{[c]}B_{ir})$,
because $\iota(d^{p^r})$ has no terms $z^{c}$ with $0<c<p^r$ and
$\iota(\theta^a)=(\hat\alpha+z)^a$.

For $\sigma\in G$, $l$, $j$ and $1\le b_0$ put
\[
  \widetilde G_{\sigma,l,j,b_0}(T)=\sum_{r\le l,\ p^r\ge b_0}\
  \sum_i\bigl(\Delta^{[p^r-b_0]}B_{ir}\bigr)^{p^{s_1}}\sigma(\zeta_{ij,l-r})^{p^r}
  \,T^{p^{r+s_1}}\in L_0[T].
\]
Enlarge $S_{\mathrm{bad}}$ to $S'_{\mathrm{bad}}$ by the finitely many primes at
which some $d_{ira}$ ($r\le l$) or $\zeta_{ijs}$ ($s\le l$) is not integral.

\begin{lemma}\label{lem:F.3}
If $P\notin S'_{\mathrm{bad}}$ has degree $m$ with $em\ge l+2s_0$ and $em\ge
s_1$, and $\sigma$ is a Frobenius at $\mathfrak P\mid P$, then
$v_{\mathfrak P}\bigl(\widetilde G_{\sigma,l,j,b_0}(-1/P'(\theta))\bigr)\ge1$.
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:F.2}, $\iota(F_{l,j})$ has no negative powers of $z$.
By Lemma~\ref{lem:F.1}(1) and $\iota(P)=z(P'(\hat\alpha)+O(z))$,
$\iota(c_m)^{p^r}=(-1/P'(\hat\alpha))^{p^r}z^{-p^r}+O(1)$, and
$\iota(z_{ijs}^{p^rQ_m})=\bar\zeta^{p^{r+em-s_1}}+O(z^{p^{r+em-s_1}})$ with
$\bar\zeta=\mathrm{coeff}_0\iota\zeta_{ijs}$.  The coefficient of $z^{-b_0}$ in
$\iota(F_{l,j})$ is therefore
\[
  \sum_{r,\,p^r\ge b_0}(-1/P'(\hat\alpha))^{p^r}\sum_i\mathrm{coeff}_{p^r-b_0}
  \iota(B_{ir})\,\bar\zeta_{ij,l-r}^{p^{r+em-s_1}}=0.
\]  Raise it to the
$p^{s_1}$-th power and use the two formulas above and
$\bar\zeta^{p^{r+em}}=\mathrm{coeff}_0\iota(\sigma\zeta)^{p^r}$: it becomes
$\mathrm{coeff}_0\iota\bigl(\widetilde G(-1/P'(\theta))\bigr)=0$.
\end{proof}

\begin{lemma}\label{lem:F.4}
Every $\widetilde G_{\sigma,l,j,b_0}$ is zero.
\end{lemma}

\begin{proof}
If $\widetilde G\ne0$, its norm $\prod_{\gamma\in G}\gamma\widetilde G\in k[T]$ is
nonzero; clearing denominators and reversing gives $0\ne H\in A[S]$ and a
finite set $S_G$ of primes such that, for $P\notin S_G$,
$v_{\mathfrak P}(\widetilde G(-1/P'(\theta)))\ge1$ implies $P\mid
H(\theta,P'(\theta))$.  The number of primes $P$ of degree $m$ with $P\mid
H(\theta,P'(\theta))$ is at most
$(a+b)q^{(m-1)-\lfloor(m-1)/p\rfloor}+bq^{\lfloor(m-1)/p\rfloor+1}=o(q^m/m)$,
where $a,b$ bound the degrees of $H$ in $\theta$ and in $S$: the map
$P\mapsto P'$ on monic polynomials of degree $m$ has fibres of size
$q^{\lfloor(m-1)/p\rfloor+1}$, and for a fixed derivative $H(\theta,P')$ is
either nonzero of degree at most $a+b(m-1)$ or zero for at most $b$ values.
Let $C$ be the conjugacy class of $\sigma$ in $G$. Write
$L_0\cap\Fbar=\mathbb F_{q^{\nu}}$ and let $\sigma$ act there
by $\mathrm{Frob}_q^{a_\sigma}$, where $\mathrm{Frob}_q(x)=x^q$.
For sufficiently large $m\equiv a_\sigma\pmod{\nu}$, the number
of unramified monic primes of degree $m$ with Frobenius class $C$
is
\[
 \frac{\nu|C|}{|G|}\frac{q^m}{m}+O_{L_0}(q^{m/2}/m)
\]
by \cite[arXiv:1810.06201v2, \S1.2, p.~4, (4)--(5)]{BGKS20}, the Chebotarev
density theorem for function fields in a form that allows an arbitrary
field of constants $\mathbb F_{q^\nu}$ and counts on the degrees
$m\equiv a_\sigma\pmod{\nu}$, those with
$\mathrm{Frob}_q^m=\mathrm{Frob}_q^{a_\sigma}$ on $\mathbb F_{q^\nu}$;
see also \cite[Proposition~6.4.8]{FJ05}, cited there for the error term.
Here $L_0/k$
is finite Galois and only finitely many primes ramify. If $\sigma'$
is Frobenius at $\mathfrak P'$ and
$\gamma\sigma'\gamma^{-1}=\sigma$, apply $\gamma$ to the
Frobenius congruence for $\gamma^{-1}x$. This gives
$\sigma x\equiv x^{q^m}\pmod{\gamma\mathfrak P'}$ for $x\in O$,
so $\mathfrak P=\gamma\mathfrak P'$ is a place as required.
Thus at least $\kappa q^m/m$ primes have such a place, with
$\kappa=\nu|C|/(2|G|)$.
For large such $m$, one of
them lies outside $S'_{\mathrm{bad}}\cup S_G$ and does not divide
$H(\theta,P'(\theta))$; Lemma~\ref{lem:F.3} contradicts this.
\end{proof}

\subsection{Descent}
Fix $j$, $r$, $s$ and $\sigma$.  Lemma~\ref{lem:F.4} with $l=r+s$ and
$b_0=1,\dots,p^r$ gives, with $c=p^r-b_0$,
$\sum_{a\ge c}\binom ac\theta^{(a-c)p^{s_1}}W_a=0$ for all $0\le c<p^r$, where
$W_a=\sum_id_{ira}^{p^{r+s_1}}\sigma(\zeta_{ijs})^{p^r}$.  The system is
unitriangular, so every $W_a=0$, that is
$\sum_id_{ira}\,\sigma(z_{ijs})=0$ in $L'$, with $\sigma$ extended to $L'$ by
$p^{s_1}$-th roots.  This holds for every $\sigma\in G$, so under
$L_0\otimes_kL'\cong\prod_{\sigma\in G}L'$, $x\otimes y\mapsto(\sigma(x)y)_\sigma$,
the element $\sum_id_{ira}\otimes z_{ijs}$ vanishes, for every $(j,s)$.  The
$k$-linear map $c\mapsto(\sum_ic_iz_{ijs})_{(j,s)\in\mathcal W}$ is injective,
and so is its tensor product with $L_0$; hence $d_{ira}=0$ for all $i,r,a$.
So $b\mathbf E=0$, and $b=0$ since $\mathbf E$ is a unit.  \qed

\section{Proof of \texorpdfstring{Theorem~\ref{thm:36.1}}{Theorem S}}
\label{sec:G}

Let $d=\trdeg_BK$, $\rho=\rho_L(K)$, and suppose $n>d-\rho$; we derive a
contradiction.  Put $K_l=K\cap L^{p^l}$ and
$B_j=\bigcap_{l\ge j}K^{p^j}K_l$ (composita in $L$), and for $j<0$ let
$K^{p^j}$ be the set of $x\in L^{\mathrm{perf}}$ with $x^{p^{-j}}\in K$.

\subsection{The stationary filtration}
\label{sec:G.1}
(a) We have $\bigcap_{j\ge0}L^{p^j}=B$.
The ring $R$ is a complete noetherian local domain, hence Nagata.
As $L=\Frac R$ is a reduced localization of $R$, its subring
$\tilde R$ of elements integral over $R$ is finite over $R$
\cite[Tags~032W and~03GH]{Stacks}. A finite algebra over a complete
noetherian local ring is a product of complete noetherian local
rings \cite[Tag~0325]{Stacks}. Here there is just one factor since
$\tilde R$ is a domain. Its maximal ideal $\mathfrak m$ lies over
$\mathfrak m_R$, and its residue field is finite over $B$, hence
equals $B$ via the coefficient field since $B$ is algebraically closed.

Take $0\ne x\in\bigcap_{j\ge0}L^{p^j}$ and write
$x=y_j^{p^j}$ with $y_j\in L$. At every height-one prime of
$\tilde R$ the normalized order of $x$ is divisible by every
$p^j$, hence zero. Thus each $y_j$ also has order zero there.
The noetherian normal domain $\tilde R$ is the intersection in
$L$ of its height-one localizations, which are discrete valuation
rings \cite[Tags~031T and~00PD]{Stacks}. Applying this to the
elements and their inverses gives $x,y_j\in\tilde R^\times$.
Write $\bar x,\beta_j\in B$ for the residues of $x,y_j$,
viewed as constants. Then $\beta_j^{p^j}=\bar x$ and
\[
 x-\bar x=(y_j-\beta_j)^{p^j}\in\mathfrak m^{p^j}
 \qquad(j\ge0).
\]
By Krull's intersection theorem \cite[Tag~00IP]{Stacks},
$x=\bar x\in B$. Zero is immediate and the reverse inclusion
follows from perfection of $B$.

(b) The
chain $(K^{p^j}K_l)_l$ is eventually constant (intermediate fields of the
finite extension $K/K^{p^j}$); $K^{p^j}\subseteq B_j\subseteq K_j$;
$B_j=B_{j+1}K^{p^j}$; $B_{j-1}^p\subseteq B_j\subseteq B_{j-1}$; $B\subseteq
B_j$ and $\bigcap_jB_j=B$ by (a).  (c) So
$B_{j+1}^p\subseteq B_j^p\subseteq B_{j+1}$, and
$a_j=\log_p[B_{j+1}:B_j^p]\in[0,d]$ (as $[B_{j+1}:B_{j+1}^p]=p^d$) is
nondecreasing (from $B_{j+1}=B_{j+2}K^{p^{j+1}}$ and
$[EG:FG]\le[E:F]$), hence equal to some $a$ for $j\ge J$.  Also
$\log_p[B_j:K^{p^j}]=\sum_{i<j}a_i$, and since $B_j\subseteq L^{p^j}$,
$[L^{p^j}K:L^{p^j}]\le[K:B_j]=p^{dj-\sum_{i<j}a_i}$; so
\begin{equation}\label{eq:G.1}
  a\le d-\rho<n .
\end{equation}
(d) For $j>J$, $[B_jB_J^p:B_J^p]=[B_{J+1}:B_J^p]=p^a=[B_j:B_{j-1}^p]$ (by
$B_{j+i}B_j^p=B_{j+1}$), so $B_j$ and $B_J^p$ are linearly disjoint over
$B_{j-1}^p$, and $B_j\cap B_J^p=B_{j-1}^p$.

\subsection{Admissible rows and differentials}
Write $y_i=\sum_lc_lx_i^{q^l}$, $c_l=D_l^{-1}$, and
$\varphi_{i,j}=y_i-\sum_{el<j}c_lx_i^{q^l}$.  Then
$\varphi_{i,j}=(\sum_{el\ge j}c_l^{p^{-j}}x_i^{p^{el-j}})^{p^j}\in R^{p^j}$, and
$\varphi_{i,j}-\varphi_{i,l'}\in K^{p^j}$ for $l'\ge j$; hence
$\varphi_{i,j}\in B_j$.  For $U\in\mathcal R^{1\times n}$ put
$[U]_j=\sum_i\sum_{r\le j}u_{ir}\varphi_{i,j-r}^{p^r}\in B_j$; then
$[U]_{j+1}-[U]_j\in K^{p^j}$ and $[\tau^cU]_j=[U]_{j-c}^{p^c}$.  For
$G\in\cD^{1\times n}$ let $[G]_j=([\tau^bG]_{j+b})^{1/p^b}$ for any $b$ with
$\tau^bG\in\mathcal R^{1\times n}$; call $G$ \emph{admissible} if
$[G]_j\in B_j$ for $j\ge J$; then $[G]_{j+1}-[G]_j\in K^{p^j}$ for all $j$.
For admissible $G$ and $j>J$, $d[G]_j\in\Omega_{B_J/B}$ is independent of $j$
(the differences lie in $K^{p^{J+1}}\subseteq B_J^p$); call it $\partial G$.
By the differential criterion for $p$-bases \cite[(38.B), Theorem~86(i)--(ii)]{Mat80}, \cite[Tag~07P2]{Stacks}
and (d): for $j>J$ let $t_1,\dots,t_a$ be a $p$-basis of $B_j$ over $B_{j-1}^p$; by
(d) it stays $p$-independent over $B_J^p$, so $dt_1,\dots,dt_a$ are
$B_J$-independent and span the $B_J$-span of $d(B_jB_J^p)=d(B_{J+1})$,
which contains every $\partial G$; and for $x\in B_j$,
$dx=\sum_\mu(\partial x/\partial t_\mu)\,dt_\mu$ with coefficients in $B_j$.  Hence
\emph{the $\partial G$ span a $B_J$-space of dimension at most $a$};
\emph{if $\partial G^{(1)},\dots,\partial G^{(c')}$ are independent and
$\partial G^{(0)}=\sum\lambda_\nu\partial G^{(\nu)}$, then $\lambda_\nu\in B$}
(the $\lambda_\nu$ solve a linear system over $B_j$ for every $j>J$, and
$\bigcap B_j=B$); and \emph{if $\partial G=0$ then $\tau^{-1}G$ is admissible}
($d[G]_j=0$ gives $[G]_j\in B_J^p\cap B_j=B_{j-1}^p$).  The standard rows
$e_i$ are admissible.

\subsection{A formal relation}
Choose admissible $G_1,\dots,G_{c'}$ with $\partial G_\nu$ a maximal
independent family; $c'\le a<n$, so some $e_{i_0}$ is not in the left $\cD$-span of the
$G_\nu$.  Put $v_0=e_{i_0}$ and, recursively, $c_{m\nu}\in B$ with
$\partial v_m=\sum_\nu c_{m\nu}\partial G_\nu$ and
$v_{m+1}=\tau^{-1}(v_m-\sum_\nu c_{m\nu}G_\nu)$, admissible.  With $h$ such that
$\tau^hG_\nu\in\mathcal R^{1\times n}$ and $\gamma_\nu=\sum_m\tau^mc_{m\nu}$, put
$U=\tau^h(e_{i_0}-\sum_\nu\gamma_\nu G_\nu)\in\mathcal R^{1\times n}$, nonzero.
For each $j$, with $N_j=j+1$, $U=\tau^{h+N_j}v_{N_j}+(\text{an element of }\tau^{N_j}
\mathcal R^{1\times n})$, so $[U]_j=([v_{N_j}]_{i_*})^{p^{h+N_j}}$ with
$i_*=j-h-N_j<0$; and $[v_{N_j}]_{i_*}=[v_{N_j}]_J-\sum_{i=i_*}^{J-1}([v_{N_j}]_{i+1}-[v_{N_j}]_i)
\in K^{p^{i_*}}$.  Hence $[U]_j\in K^{p^j}$ for all $j$.

Let $S=B[x,y]\subseteq R$, $\mathfrak m_0=\mathfrak m_R\cap S$, $\hat S$ the
completion of $S_{\mathfrak m_0}$, and
$F=\sum_i\sum_ru_{ir}(Y_i-\sum_lc_lX_i^{q^l})^{p^r}\in B[[X,Y]]$.  Then
$F-[U]^{\mathrm{poly}}_j\in(X,Y)^{p^j}$, and $[U]_j=g^{p^j}$ with $g\in K$
integral over $S$, so $g$ lies in the integral closure $\tilde S$ of $S$ in $K$, which is
finite over $S$ (it lies in the algebraic closure of $\operatorname{Frac}S$
in the finitely generated field $K$, a finite extension), and $g$ lies in
every maximal ideal $\mathfrak n$ of $\tilde S$ above $\mathfrak m_0$; so the image of $F$ in
each completion at $\mathfrak n$ lies in $\bigcap_j\mathfrak n^{p^j}=0$, and,
completion being exact on finite modules, $F\mapsto0$ in $\hat S$.

\subsection{The additive subgroup}
Let $\Lambda'\subseteq\Ga^{2n}$ be the Zariski closure of the image of
$\mathrm{Spec}\,S$ under $(x,y)$, an irreducible variety through $0$, and $W$
the closed connected subgroup it generates; $W$ is the closure of the image
of $\Lambda'^{2N}$ under $\mu_N(u,u')=\sum u_\iota-\sum u'_\iota$ for some $N$
\cite[I.2.2]{Bor91}.
Here zero belongs to $\Lambda'$, so shorter lists can be padded
with zeros. Give the closed subgroup $W$ its reduced structure.
It is smooth since $B$ is perfect and translations carry the
nonempty smooth locus to all closed points. Put $h=\dim W$.
Over the algebraically closed field $B$, the closed connected
subgroup $W\subseteq\Ga^{2n}$ is isomorphic to $\Ga^h$ as an
algebraic group by \cite[arXiv:1812.08692v2, Lemma~2.2, p.~6]{BCD22},
taking $G=\Ga$ and $e=1$ in that lemma; see also
\cite[Lemma~B.1.10]{CGP10}, to which its proof refers in this case.
The composite $\Ga^h\simeq W\hookrightarrow\Ga^{2n}$ is a closed
immersion given by a $2n$ by $h$ matrix over $B\{\tau\}$.
Indeed each coordinate is the sum of its restrictions to the
individual factors, which are finite additive $p$-polynomials
\cite[arXiv:1003.5683v1, Theorem~1 and (3), p.~3]{Kuh06}.

Since $B$ is perfect, both division algorithms hold in $B\{\tau\}$
by \cite[arXiv:1003.5683v1, Theorem~2, p.~4]{Kuh06}. Move a nonzero
entry to the pivot position. Divide the other entries in its
column with quotients on the left, and those in its row with
quotients on the right. Elementary row and column operations
replace the entries by the remainders. A nonzero remainder gives
a pivot of strictly smaller $\tau$-degree, so eventually the
column and row can be cleared. Repeat on the smaller matrix.
These operations are automorphisms of the target and source vector
groups. The scheme kernel is trivial, hence no source column is
zero and each nonzero diagonal polynomial has ordinary degree one,
since its kernel has length equal to its degree. Rescaling and
permuting gives the inclusion of the last $h$ coordinates.

Thus $W=Q(0\times\Ga^h)$ for an invertible additive matrix $Q$.
Taking $\Phi$ to be the first $2n-h$ rows of $Q^{-1}$ gives
$W=\ker\Phi$ and $\Phi Q=(I_{2n-h}\ \ 0)$. Let
$\binom{X}{Y}$ be the last $h$ columns of $Q$. The point
$(x,y)$ factors through $\Lambda'\subseteq W$ and reduces to
zero. Its last $h$ coordinates under $Q^{-1}$ therefore form
$t_0\in\mathfrak m_R^h$ with $\binom{x}{y}=\binom{X}{Y}t_0$.

\subsection{The relation on the subgroup}
The map $\mu_N\circ(x,y)^{2N}\colon(\mathrm{Spec}\,S)^{2N}\to W$
is dominant by construction and sends $o=(\mathfrak m_0,\ldots,
\mathfrak m_0)$ to zero. Each summand sends the marked point
to zero, so the pullback is defined on completions. Additivity
and the vanishing of $F$ in $\hat S$ give
$\sum_\iota\mathrm{pr}_\iota^*F-\sum_\iota
(\mathrm{pr}'_\iota)^*F=0$ in the completed local ring at $o$.

The product $(\mathrm{Spec}\,S)^{2N}$ is integral since $S$ is
a finitely generated domain over the algebraically closed field
$B$. Dominance and the indicated base points give a local inclusion
$\mathcal O_{W,0}\hookrightarrow\mathcal O_o$ of domains, both
essentially of finite type over $B$. Smoothness at the $B$-point
$0$ makes $\widehat{\mathcal O}_{W,0}$ a power series ring
over $B$, so the source is analytically irreducible.
By Zariski's subspace theorem in the form given in
\cite[MSRI Publications~67, Theorem~2.3, p.~143]{Cut15}
(see also \cite[10.6]{Abh98}, cited there),
the map $\widehat{\mathcal O}_{W,0}\to\widehat{\mathcal O}_o$
is injective. This form allows the fraction fields to differ.
Thus $F$ vanishes in $\widehat{\mathcal O}_{W,0}$.
Pulling back by $t\mapsto(Xt,Yt)$ and using
$[fg](T)=[f]([g](T))$ for $[f](T)=\sum_r f_r T^{p^r}$ gives
$\sum_\ell[(U(Y-\mathbf EX))_\ell](t_\ell)=0$ in $B[[t]]$.
Set all variables but one to zero in turn and compare the
coefficients of $t_\ell^{p^r}$. We get
\[
  U(Y-\mathbf EX)=0,\qquad U\ne0 .
\]

\subsection{The contradiction}
Let $V=\bigcup_N\mathfrak m_{R^{1/p^N}}\subseteq L^{\mathrm{perf}}$, a left
$\cD$-module by $f\cdot v=\sum_rf_rv^{p^r}$ (the series converges in the complete
local ring $R^{1/p^{N+s}}$ when $\mathrm{low}f\ge-s$, and the composition rule
gives associativity).  Then $\mathbf E\cdot x_i=\sum_lc_lx_i^{q^l}=y_i$, so
$t_0\in V^h$ satisfies $(Y-\mathbf EX)t_0=y-\mathbf E\cdot x=0$, and the entries of
$Xt_0=x$ have no nonzero $k$-linear relation.  By
Theorem~\ref{thm:36.3}, $Y-\mathbf EX$ has full row rank, against $U\ne0$.
So $n\le d-\rho$, that is $\trdeg_BK\ge n+\rho_L(K)$.  \qed

\pdfbookmark[0]{Declaration and references}{bm:backmatter}
\section*{Declaration of generative AI assistance}

The author used Claude (Anthropic) and ChatGPT/Codex (OpenAI) as research and
software-assistance tools for exploratory mathematics, drafting, manuscript
organization, citation checking and language editing.  The author reviewed
and approved the final manuscript and accepts full responsibility for its
contents.

\end{document}